\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  english,
  10pt,
  openany]{book}
\usepackage{xcolor}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage[bidi=default,shorthands=off]{babel}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\usepackage{fvextra}
\DefineVerbatimEnvironment{Highlighting}{Verbatim}{breaklines,breakanywhere,commandchars=\\\{\},fontsize=\small}
\RecustomVerbatimEnvironment{verbatim}{Verbatim}{breaklines,breakanywhere,fontsize=\small}
\usepackage{microtype}
\usepackage{newunicodechar}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{≥}{\ensuremath{\geq}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{⇒}{\ensuremath{\Rightarrow}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{⊂}{\ensuremath{\subset}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{√}{\ensuremath{\sqrt{\vphantom{x}}}}
\newunicodechar{𝒪}{\ensuremath{\mathcal O}}
\newunicodechar{□}{\ensuremath{\square}}
\allowdisplaybreaks

\AtBeginDocument{\hypersetup{breaklinks=true}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\makeatletter
\@ifundefined{xmpquote}{}{}
\makeatother
\hypersetup{
  pdftitle={Integral metrics{,} tensor tags{,} and exact lattice readout},
  pdfauthor={Alexander Kolpakov --- Advent 2026},
  pdflang={en},
  colorlinks=true,
  linkcolor={blue},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\title{Integral metrics, tensor tags, and exact lattice readout}
\usepackage{etoolbox}
\makeatletter
\providecommand{\subtitle}[1]{
  \apptocmd{\@title}{\par {\large #1 \par}}{}{}
}
\makeatother
\subtitle{Quantum and classical algorithms for shortest vectors in
structured lattices}
\author{Alexander Kolpakov --- Advent 2026}
\date{}

\usepackage{amsthm,mathtools,enumitem}
\theoremstyle{plain}
\newtheorem{refDecodingTheorytheorem}{Theorem}[section]
\theoremstyle{plain}
\newtheorem{refDecodingTheorylemma}[refDecodingTheorytheorem]{Lemma}
\theoremstyle{plain}
\newtheorem{refDecodingTheoryproposition}[refDecodingTheorytheorem]{Proposition}
\theoremstyle{plain}
\newtheorem{refDecodingTheorycorollary}[refDecodingTheorytheorem]{Corollary}
\theoremstyle{remark}

\theoremstyle{plain}

\theoremstyle{plain}

\theoremstyle{plain}

\theoremstyle{plain}

\theoremstyle{plain}
\newtheorem{refCyclotomicBallstheorem}{Theorem}[section]
\theoremstyle{plain}
\newtheorem{refCyclotomicBallslemma}[refCyclotomicBallstheorem]{Lemma}
\theoremstyle{plain}
\newtheorem{refCyclotomicBallsproposition}[refCyclotomicBallstheorem]{Proposition}
\theoremstyle{plain}
\newtheorem{refCyclotomicBallscorollary}[refCyclotomicBallstheorem]{Corollary}
\theoremstyle{plain}
\newtheorem{refCodeLatticestheorem}{Theorem}[section]
\theoremstyle{plain}
\newtheorem{refCodeLatticeslemma}[refCodeLatticestheorem]{Lemma}
\theoremstyle{plain}
\newtheorem{refCodeLatticescorollary}[refCodeLatticestheorem]{Corollary}
\theoremstyle{plain}
\newtheorem{refRandomPrincipalIdealstheorem}{Theorem}[section]
\theoremstyle{plain}
\newtheorem{refRandomPrincipalIdealslemma}[refRandomPrincipalIdealstheorem]{Lemma}
\theoremstyle{plain}
\newtheorem{refRandomPrincipalIdealsproposition}[refRandomPrincipalIdealstheorem]{Proposition}
\theoremstyle{plain}
\newtheorem{refRandomPrincipalIdealscorollary}[refRandomPrincipalIdealstheorem]{Corollary}
\theoremstyle{plain}

\theoremstyle{plain}
\usepackage{iftex}
  \usepackage{newpxtext,newpxmath}
\usepackage{xcolor}
\definecolor{PublicationLink}{HTML}{154B64}
\hypersetup{colorlinks=true,allcolors=PublicationLink}
\usepackage{titlesec}
\titleformat{\section}{\normalfont\Large\bfseries\raggedright}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalfont\large\bfseries\raggedright}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .6ex minus .3ex}{.9ex plus .2ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex minus .2ex}{.6ex plus .2ex}
\makeatletter
\@ifclassloaded{book}{%
  \usepackage{fancyhdr}%
  \pagestyle{fancy}\fancyhf{}%
  \fancyhead[LE,RO]{\small\thepage}%
  \fancyhead[RE]{\small\itshape\nouppercase{\leftmark}}%
  \fancyhead[LO]{\small\itshape\nouppercase{\rightmark}}%
  \setlength{\headheight}{14pt}%
  \titleformat{\chapter}[hang]{\normalfont\huge\bfseries\raggedright}{\thechapter}{.65em}{}%
  \titlespacing*{\chapter}{0pt}{1.25\baselineskip}{1.15\baselineskip}%
}{}
\makeatother
\AtBeginDocument{%
  \setlength{\parindent}{1.15em}%
  \setlength{\parskip}{0pt plus .4pt}%
  \setlength{\abovedisplayskip}{8pt plus 3pt minus 3pt}%
  \setlength{\belowdisplayskip}{8pt plus 3pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}
\let\symbfit\boldsymbol
\begin{document}
\frontmatter
\maketitle

{
\setcounter{tocdepth}{0}
\tableofcontents
}
\mainmatter
\chapter{Established results and the remaining exact-search
problem}\label{established-results-and-the-remaining-exact-search-problem}

Given a positive definite rational Gram matrix \(G\), the
shortest-vector problem asks for a nonzero integer column \(x\)
minimizing its squared length \(q(x)=x^{\mathsf T}Gx\). We call \(x\) a
\emph{word}, the minimum \(\mu\), and the set of all words attaining it
the \emph{first shell}. For example, the binary form
\(q(x,y)=x^2+y^2+(x+y)^2\) takes positive even integer values away from
the origin. Its minimum is \(2\). A word of that length has
\(|x|,|y|\le1\), so checking those coordinates gives the whole shell,
consisting of the two signs of \((1,0)\), \((0,1)\) and \((1,-1)\).
Finding the first of those six words gives an upper bound. The parity
argument proves optimality, and the coordinate check proves
completeness.

Many results here concern a lattice carrying a specified symmetry. A
\emph{mark} gives the integer matrix for multiplication by \(X\) in the
ring \(R=\mathbb Z[X]/(X^n+1)\), where \(n\) is a power of two. The
action preserves \(q\). If the ordinary dimension is \(N=nr\), then
\(r\) is the rank over the field of fractions of \(R\), called the
\emph{native rank}. The least squared slope \(s_1\) measures the
smallest determinant per dimension among sublattices. For a sublattice
with \(k\) basis columns in the matrix \(U\), the quantity minimized is
\(\det(U^{\mathsf T}GU)^{1/k}\). Rank one gives the squared length of a
word, so \(s_1\le\mu\).

Theorem C lists every lattice point within squared distance \(C s_1\) of
a given rational center. For fixed \(r\) and \(C\), its certified
version takes expected quantum time quasipolynomial in \(n\) and
polynomial in the input bit length \(\beta\). At the origin, retaining
the shortest nonzero entries gives the entire first shell whenever
\(\mu\le C s_1\). Proving an equally fast exact search when the first
shell lies farther out is the open question.

\textbf{Where to begin.}
\hyperref[introduction-and-theorem-statements]{Chapter 1} states
Theorems A--E. For the ordinary integral algorithm, read
\hyperref[integral-lattices-boolean-projections-and-the-finite-group-behind-the-decoder]{Chapters
2--6}. For decoding with a cyclotomic mark,
\hyperref[canonical-filtration-vanishing-equations-and-the-quantum-sampling-interface]{Chapter
19} introduces slopes and
\hyperref[exact-canonical-filtrations-by-elementary-modifications]{Chapter
31} computes their filtration. Chapter 47 uses the filtration to prove
the \hyperref[h.-complete-affine-balls-in-every-fixed-native-rank]{list
theorem in Section 19H} and the
\hyperref[i.-uniform-approximation-through-canonical-quotients-and-height-reduction]{approximation
bound in Section 19I}.
\hyperref[o.-exact-shortest-word-search-on-a-calibrated-score-graph]{Section
19O} specifies the additional hypothesis for exact search. For
measurements, see \hyperref[practical-evidence]{Practical evidence}, the
\hyperref[ref:decoding-theory:bench:darmstadt]{Darmstadt comparison} and
the \hyperref[ref:decoding-theory:sec:experiments]{decoding experiments
in Section 48.8}.

\section{What is established}\label{what-is-established}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Input and task
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Guarantee
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Scope and cost
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Ordinary positive integral Gram matrix & Complete unit-vector and
indecomposable unimodular-summand recovery, with declared confidence &
Unconditional quasipolynomial quantum algorithm; this is not arbitrary
shortest-vector recovery.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTRODUCTION.md\#unconditional-results-and-the-separate-coverage-premise}{Theorem
A} \\
Fixed native rank \(r\), rational invariant metric and rational center &
Complete affine list through any rational squared radius \(B\le C s_1\),
including boundary ties and empty lists & For fixed \(C\), the certified
algorithm takes expected time
\(2^{O_{r,C}(\log^2(2n))}\beta^{O_{r,C}(1)}\). With bounded error the
time is \(2^{O_{r,C}(\log^2(2n))}\operatorname{poly}_r(\beta)\), with
the polynomial exponent independent of \(C\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTRODUCTION.md\#unconditional-results-and-the-separate-coverage-premise}{Theorem
C} \\
Every fixed-rank cyclotomic module & Length approximation \(o_r(n)\) for
every rational-target CVP and all ordinary successive minima & One
uniform algorithm, with time
\(2^{O_r(L^2w(n))}\operatorname{poly}_r(\beta)\),
\(L=\lceil\log_2(2n)\rceil\), for any efficiently computable integer
\(1\le w(n)\le L\) tending to infinity. This is an approximation
guarantee.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTRODUCTION.md\#unconditional-results-and-the-separate-coverage-premise}{Theorem
D} \\
\end{longtable}
}

At fixed rank the zero-error list gives the full first shell when an
integral native frame has Gram--Schmidt squared lengths at most a fixed
multiple of the squared determinant scale. This includes fixed-rank
dyadic ModFalcon lattices meeting the exact quality test. For a rank-two
public NTRU graph, a primitive pair of squared coefficient length \(a\)
suffices when both \(a/q\) and \(a\,\operatorname{av}(1/H)\) are
bounded, where \(H=f\bar f+g\bar g\). The pair may be unknown. The exact
Falcon tests put its squared-length cutoff below \(2s_1\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#19h-complete-affine-balls-in-every-fixed-native-rank}{Frame
and primitive-pair proofs}

The complete-ball theorem yields exact SVP whenever its homogeneous list
contains a nonzero word, and exact CVP whenever its affine list is
nonempty. The uniform wrapper also reports completed exact-ball cutoffs
whose worst-case normalized lower bound tends to infinity. No numerical
growth rate for that cutoff is proved, and it is not shown to reach
every input's minimum. A timeout gives no empty-ball conclusion.

\textbf{Exact search on a priced source.} The calibrated prefix tree in
ordinary dimension \(N=rn\) costs
\(2^{O_r(\log^2(2N))}\operatorname{poly}(\beta)[1+T(\mu_H)]\) at the
working minimum; quantum backtracking square-roots the bracket. On a
polynomial-size graph of original words, assume every allowed price
covers a shortest word through its grade or one is cached.
Quasipolynomial search also suffices if one admissible price admits only
\(O(\log n)\) distinct squared lengths above the minimum through the
minimum price cutoff, with polynomially many additional Galois orbits of
Hermitian energies. Another search learns a residue reading along a
shortest word's own digit path. When the competing next digits satisfy
low-degree equations excluding its digit at each visited rank, every
named affine fiber is either discarded or loses native rank. The cost
includes false branches and the price search. Existence of such a source
on every input remains open.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#19o-exact-shortest-word-search-on-a-calibrated-score-graph}{Original-word
search bounds}

\textbf{Tensor sections and readout.} At degree \(16N\), a proper
canonical section contains every shortest-word tag on a rational
quarter-turn lattice of rank \(N\ge128\). At sufficiently large
polynomial degree, a circuit tests the span at a specified original
grade and reads a verified word on acceptance. On every positive
rational Gram, an aligned orthogonal section gives an explicit source
covering the shortest words. Nearest-integer corrections remove its tail
coordinates while retaining polynomial-cost preparation of raw tensor
powers with the specified polynomial weights. The cost includes their
numerical degrees. The expected time to read a shortest word still
depends on its acceptance probability.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#a-shortest-vector-tag-below-the-tensor-determinant-scale}{Physical
tensor preparation and original readout}

\section{A universal approximation family and its exact-search
requirement}\label{a-universal-approximation-family-and-its-exact-search-requirement}

Every positive rational marked lattice of fixed native rank \(r\) and
dyadic degree \(n\ge2\) reduces to a Euclidean lattice of the same rank
and degree with one split-prime congruence. An expected classical
polynomial-bit construction supplies a prime \(p\equiv1\pmod{2n}\), an
element \(a\) of order \(2n\) modulo \(p\), and an explicit module
isomorphism \(A\) onto \[
 P=\left\{z\in\mathbb Z[\zeta_{2n}]^r:
          \sum_{i=1}^r c_i z_i(a)\equiv0\pmod p\right\}.
\] The objective on \(P\) is the sum of the squares of its ordinary
integer coefficients. After clearing a common denominator in the source
Gram, write \(q\) for the resulting integral squared-length form,
\(\mu\) for its minimum, and \(B\ge1\) for the grade of a known nonzero
source word. With \(\epsilon=1/[16(B+1)]\), the construction gives a
common scale \(s>0\) such that \[
       (1-\epsilon)sq(x)\le\|Ax\|^2\le(1+\epsilon)sq(x).
\] Since \(\mu\le B\) and the next distinct source grade is at least
\(\mu+1\), every shortest target vector decodes to an original shortest
vector. A target vector within the factor \(1+1/[2(B+1)]\) of the target
minimum in \textbf{squared length} also suffices: \[
 \left(1+\frac1{2(B+1)}\right)(1+\epsilon)\mu
                    <(1-\epsilon)(\mu+1).
\] The required precision has polynomial binary length. The prime can
also be chosen so that any one coefficient magnitude of a shortest
target word recovers an original shortest word up to signed rotation,
even when the track and position are unknown. Obtaining one such
magnitude remains part of the search.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SAME_RANK_EUCLIDEAN_SPLIT_PRIME_REDUCTION.md\#recovering-a-word-from-one-physical-coefficient}{Single-coefficient
decoder}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SAME_RANK_EUCLIDEAN_SPLIT_PRIME_REDUCTION.md\#binary-height-and-the-source-grade-gap}{Same-rank
Euclidean reduction and grade-gap proof}

Thus a universal approximation family is already acquired. The open
complexity question is whether homogeneous, zero-centered
shortest-vector search on these actual congruence lattices has uniformly
quasipolynomial cost at binary prime height. A separate
winner-preserving height compression makes the written target polynomial
in \(n\) at fixed \(r\), independently of the original input length
\(\beta\). That compression preserves exact shortest-word recovery; a
general approximation-ratio transfer uses the direct metric sandwich
above. For unary targets and sufficiently large \(p\), verified
expected-quasipolynomial setup gives a radius
\(\Delta=\Omega(p^{1/n}/n^3)\). At each threshold through the target
incumbent, one polynomial-bit call tests the interval of radius
\(\Delta\) about any specified normalized residue at the sibling root
\(-a\). Rotated anchors give a search costing
\(p^{1/2-1/n}\operatorname{poly}(n,\log p)\) after setup for
sufficiently large \(p^{1/n}\). A rank-\(k\) projection gives an
alternative with an explicitly counted address box. On inputs with
\(\mu(P)\ge c n p^{2/n}\) and sufficiently large \(p^{1/n}\ge\sqrt n\)
satisfying its decoding conditions, every such box has
\(\exp(\Omega(n\log n))\) addresses even at the minimum.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SAME_RANK_EUCLIDEAN_SPLIT_PRIME_REDUCTION.md\#intervals-at-the-sibling-root}{Sibling-root
interval test} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SAME_RANK_EUCLIDEAN_SPLIT_PRIME_REDUCTION.md\#prime-height-independent-of-the-original-presentation}{Prime-height
bound and original inverse}

The sandwich also preserves the difficulty measured by normalized
minimum. If \(g(L)\) and \(g(P)\) are squared covolume roots in ordinary
dimension \(nr\), restriction to the full determinant gives, with
\(D_\epsilon=(1+\epsilon)/(1-\epsilon)\), \[
 D_\epsilon^{-1}\frac{\mu(L)}{g(L)}
 \le \frac{\mu(P)}{g(P)}
 \le D_\epsilon\frac{\mu(L)}{g(L)}.
\] A solver restricted to bounded normalized minima therefore cannot
become universal merely through this near-isometry. A proposed tractable
target family must cover the large normalized minima as well.

On \textbf{each original input}, fix an accepted split-prime
determinant. Among \(S=n^{O_r(\log n)}\) phase and ordering seeds, at
most \(\eta S\) miss a fixed original shortest word under the balanced
coordinate and prefix-energy tests, for
\(\eta=2^{-\lceil A(\log_2 n)^2\rceil}\) and any fixed \(A>0\). Thus one
verified original word settles a positive cap test, and
\(\lfloor\eta S\rfloor+1\) distinct certified negative seeds settle a
negative test on that determinant. A timeout supplies no certificate.
The remaining expected-time question is how often enough searches finish
within budget, at every cap through the minimum on the given input.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SAME_RANK_EUCLIDEAN_SPLIT_PRIME_REDUCTION.md}{Chart
construction} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#19o-exact-shortest-word-search-on-a-calibrated-score-graph}{Coverage
and search costs}

\section{What remains to close exact
search}\label{what-remains-to-close-exact-search}

Two estimates would each suffice for uniform quasipolynomial exact
search: a bound on \(T(\mu_H)\), or an affordable operation on every
unresolved sublattice that returns a first or yields a proper child and
prices all exceptions. The tensor reader needs sufficient first-shell
weight. For an unshifted unary value \(b=\alpha x\bar x\) with
\(0<q(x)<2\mu\), the primitive positive generator of its rational ray in
\(\alpha I\bar I\) fixes \(b\). Search by this route still requires a
first-bearing ray and a word representing its value. Several shifted
readings can instead specify a low-dimensional original affine section.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/AFFINE_HERMITIAN_PROFILE_SEARCH.md\#original-sections-from-shifted-projective-values}{Shifted
projective readings} The alternative correction
\(tI\subseteq wR\subseteq I\) has parameters of polynomial bit length,
although in almost every ideal class even the least parameter for a
first exceeds \(\exp(\Omega(n\log\log n))\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#19-integral-content-supplies-a-second-cap-test}{Hermitian
content} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FOURIER_CARRY_SAMPLING_AND_EQUATIONS_ON_AN_ORIGINAL_MINIMUM.md\#an-affine-correction-containing-every-unary-shortest-word}{Unary
corrections}

\section{Practical evidence}\label{practical-evidence}

In supplied coordinates, algebraic descriptions can give exact classical
answers at growing rank. In the Craig lattice at prime \(p\) and depth
\(s\mid p+1\), two split polynomial fibers give an explicit shortest
word of squared length \(2s\) when \((p+1)/s\ge4\). At rank 10,008 and
depth 2,002, binary evaluation and independent moment checks took a
median 26.46 ms in C++, compared with 272.46 ms using the defining
recurrence. Both counted every field moment. The timed region begins
after parameter selection.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/craig_dickson_compare.json}{All
24 timing records} On a signed Newton evaluation grid with the stated
divisibility-chain scales, scanning the scaled basis gives a shortest
word in polynomial time. Listing its entire first shell takes
\(2^{O(\log^4(2N))}\) times a polynomial in the input length, or
\(2^{O(\log^2(2N))}\) for Boolean grids with power-of-two scales.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/CRAIG_LATTICE_MINIMA.md}{Craig
construction} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/HIDDEN_RATIONAL_TENSOR_FACTORS.md\#signed-newton-grids-and-tensor-purity}{Signed
Newton formula and equality cases}

The known Hermitian divisor lattice illustrates how the input
coordinates can determine a whole shell. On \(y^q+y=x^{q+1}\), with all
\(q^3+1\) rational places over \(\mathbb F_{q^2}\) in valuation
coordinates, its squared minimum is \(2q\). Each ordered pair of
distinct secants through a rational point gives a shortest divisor by
cancellation of that point. The classification by ratios of lines makes
this an exhaustive list of \((q^3+1)q^2(q^2-1)\) words. The two supports
determine their lines and hence their common point, so every word occurs
once. For norm--trace curves of extension degree at least three,
supplying at least two complete finite fibers suffices. The ordered
differences of those fiber indicators give the entire shell.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/REPOSITORY_AUDIT.md\#complete-fibers-of-algebraic-curves}{Norm--trace
count and proof} ·
\href{https://www1.cmc.edu/pages/faculty/lenny/papers/lattices_hermitian.pdf\#page=7}{Minimum
theorem} ·
\href{https://www1.cmc.edu/pages/faculty/lenny/talks/oberwolfach_2016.pdf\#page=21}{Classification
of the minimal vectors}

At the previously tested radius factor 32, the interpolation branch of
the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#parameters-confidence-and-the-actual-limitation}{general
quantum construction} uses at least nine primes and 512 slots. The
official rank-256 Darmstadt ideal \(I\) falls in its ordinary
closest-vector fallback. The Blichfeldt cap \(33{,}499{,}932\) lies
below \(32s_1\). At the radial packing cap \(B=31{,}197{,}725\), the
identity \(s_1=P^{1/128}\) gives \(29s_1<B<30s_1\). The squared minimum
is at least \(L=1{,}440{,}001\), and \(86L\le4B<87L\). Multiplication by
\((1+\sqrt{-2})(5+2i)\) has squared scale 87 at every embedding. Two
distinct points in one coset of its image have squared separation at
least \(87L\), so a closed ball of radius \(\sqrt B\) contains at most
one. The index is \(87^{128}\). One exact closest-vector call per coset
recovers the ball. Scalar multiplication by 10 gives the same guarantee
in \(10^{256}\) calls.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md\#rank-256-enumeration-bounds}{Classical
alternatives on the same ball}

Classical coefficient-ideal searches have been checked at ordinary rank
1,024. They certified the squared minimum at all 1,056 places above the
137 primes in \([1024,2048]\). A separate panel took the first prime at
or above \(2^{127}\) in each odd residue class modulo 64. The
rank-at-most-16 search settled 29 of the 32 primes. Separate searches
for the three exceptions completed all 192 places, with squared minimum
1,068 in the last case. The archive gives original words, exact
lower-bound methods and replay commands. On a 41-bit rank-64 ideal with
three checks in one split fiber, packet search returned all 128 firsts
of squared length 52 in a median 5.34 s, including cap discovery. At a
42-bit split prime, 15, 31 and 63 checks define full rank-256, 512 and
1,024 ideals of squared minimum 55, with 512, 1,024 and 2,048 signed
firsts.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/multi-evaluation/README.md}{Defining
equations and complete shells} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/punctured-compare.json}{Matched
C++ benchmarks} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/README.md}{Prime-ideal
certificates}

On the official rank-64 ideals the complete first shells have 128 signed
vectors at squared lengths \textbf{4,906,283} on seed zero and
\textbf{4,832,793} on seed two. At ranks 58 and 60 the tested seed-zero
first shells each consist of two signs. At rank 60 the organizer-basis
proof took 23.65 CPU seconds, and a rotation of Christopher Smith's
listed word attains the optimum \textbf{4,363,319}. At rank 54,
conductor 81, Hooiwagen recovered the seed-eight minimum
\textbf{3,612,681}, which stock fplll had independently proved. Its
rounded length is 1,901 against the 17 December SVP listing of 1,937.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md}{Low-rank
benchmarks}

At ranks 128, 256, 512 and 1,024 the seed-zero squared-minimum intervals
are \textbf{{[}2,304,501, 8,757,825{]}}, \textbf{{[}1,440,001,
31,197,725{]}}, \textbf{{[}1,149,899, 59,525,669{]}} and
\textbf{{[}1,092,159, 115,466,117{]}}. The 2013 rank-128 submission
attains its upper endpoint. Packing supplies the other three ceilings.
On the conductor-512 rank-256 input our \textbf{299,135,891} improves
Gauraha's \textbf{601,161,490} on the same seed. At rank 512 two
qualifying Approx-SVP words generate the full ideal on each of seeds
zero and one. The shortest exhibited rank-1,024 words on these seeds
have squared lengths \textbf{33,715,925,071,433,049,071} and
\textbf{33,272,215,304,152,020,619}, both above the organizer cutoffs.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank256-cold/README.md}{Rank-256
comparisons} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md\#official-ranks-512-and-1024}{High-rank
witnesses} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/whole-ideal-current.json}{Whole-input
bounds}

OpenAI Codex assisted with the mathematical arguments, drafting and
computational checks in this volume.

\chapter{1. Introduction and theorem
statements}\label{introduction-and-theorem-statements}

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RESULTS_AND_REMAINING_GAP.md}{Current
results, remaining exact-search gap, and practical resource limits}
gives a short guide to the theorem statements below.

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RESULTS_AND_REMAINING_GAP.md\#a-universal-approximation-family-and-its-exact-search-requirement}{Euclidean
prime-kernel reduction} transfers every target minimum to an original
shortest word. Chapter 47 gives exact homogeneous search at a
computable, input-dependent cost. A uniform quasipolynomial bound for
that search remains open.

\section{Abstract}\label{abstract}

We develop quantum algorithms for two exact structural tasks: finding
unit vectors and unimodular orthogonal summands in an ordinary integral
lattice, and computing the canonical filtration of a lattice with an
isometric action of a power-of-two cyclotomic ring. The filtration
organizes the lattice into successive pieces ordered by normalized
determinant. The exposition includes the required short-vector advice,
finite Gaussian and Fourier states, exact verification, failure
probabilities, and dependence on the original binary input. It also
derives Gaussian preparation at arbitrary rational centers and
independent short vectors from the proved canonical-filtration
algorithm.

For every fixed cyclotomic module rank and every fixed constant, we list
the complete affine ball whose squared radius is at most that constant
times the least squared canonical slope. The target and rational
invariant metric are arbitrary, and all boundary ties are retained. A
nonzero word in the complete homogeneous ball gives exact shortest-word
recovery; a nonempty complete affine ball gives exact closest-word
recovery. Canonical quotient lists, Gaussian lifts and height reduction
also give an unconditional sublinear length-approximation factor in the
field degree, for every rational target and all ordinary successive
minima. The running time is quasipolynomial in the field degree and
polynomial in the original binary input, with the exact clocks stated
below.

Polynomial maps connect these structural algorithms to the original
shortest-vector problem. We construct their actual integer value
lattices, search finite families of integral metrics, and give complete
recovery algorithms from accepted polynomial values or equations back to
original lattice words. A metric family that protects one original
minimum yields exact recovery. Simultaneous equations and their complete
finite root lists can be processed coherently, with every candidate
checked in the original metric.

For marked inputs of fixed module rank, compact free frames preserve
every original minimum and its grade. Fourier samples give scalar or
joint tag sections with explicit probability and determinant bounds, and
several sampling steps admit classical algorithms. Chapter 47 gives a
circuit that tests the span of tensor tags at a specified original grade
and reads a word on acceptance. It also constructs a centered source
containing every shortest word. Restricting its quotient by Voronoi
tests preserves a shortest word among the surviving classes or the saved
candidates. Another search fits subspaces to original grade and score
data, then solves integer sections at their measured dimensions. These
costs include setup and readout. End-to-end performance remains
unmeasured.

\section{Unconditional results and the separate coverage
premise}\label{unconditional-results-and-the-separate-coverage-premise}

\textbf{Theorem A (the primary ordinary integral unit/summand
algorithm).} The algorithm of the
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
manuscript}, whose proof is developed in full in the following chapters,
has this unconditional guarantee. Given a positive-definite integral
Gram matrix of rank \(P\) and rational \(0<\epsilon\le 1/2\), it always
returns valid pairwise orthogonal unimodular summands, and with
probability at least \(1-\epsilon\) returns all indecomposable
unimodular summands. Selecting the rank-one summands gives a sound list
of unit vectors; on the same completeness event this is the complete
list, of size at most \(2P\). Short dual advice is acquired from the
original Gram by a Las Vegas procedure, not supplied by an oracle. The
expected total cost is

\[
\max(2,P)^{O(\log(2P)+\log\log(4P))}\operatorname{poly}(\beta,\log(1/\epsilon)),
\]

where \(\beta\) is the original written input size and the polynomial
exponent is absolute. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md\#7-what-the-complete-pipeline-now-establishes}{Fourier/bootstrap
chapter, Section 7} gives the explicit sum of the two copy budgets and
closes the proof. Every returned summand and unit is valid even on an
incomplete run; failure of completeness is not a certificate of absence.

\textbf{Theorem B (conditional original shortest-word recovery).} The
theorem in Section 1 applies Theorem A to an acquired finite bank of
ordinary integral metrics on an actual tag lattice. It recovers an
original shortest word if one of the written source-derived or supplied
cones protects one original minimum. The original lattice may have any
written positive rational Gram; its tag, portfolio, generated metrics
and all heights must satisfy the charged input assumptions below. No
cyclotomic mark or marked preprocessing is needed in this rational-tag
composition.

The quantum part of this composition is the repeated ordinary
unit/summand extraction subroutine, including its advice bootstrap and
probability amplification. It is not one quantum gate or one call. Exact
tag acquisition, the elementary two-form bank, projective inversion and
original-energy comparison are classical. Separately stated marked
preprocessing in other research notes is not silently imported here.

\textbf{Theorem C (complete affine balls at every fixed least-slope
multiple).} Let \(R=\mathbb Z[\zeta_{2n}]\), where \(n\) is a power of
two. Fix the native module rank \(r\) and a constant \(C\ge1\). Let
\(P\) be a projective marked \(R\)-lattice with an arbitrary positive
rational invariant Gram matrix, and let \(s_1(P)\) be its least
canonical squared determinant slope. Given a rational center \(z\) and a
rational cap \(B\le C s_1(P)\), a bounded-error quantum algorithm lists
every \(x\in P\) with \(q(x-z)\le B\), including all ties, in

\[
             2^{O_{r,C}(\log^2(2n))}\operatorname{poly}_r(\beta)
\]

time at fixed success probability. Here \(\beta\) is the original
written input length; Section 19I's height reduction makes its
polynomial exponent independent of \(C\). At fixed \(r,C\), a second
implementation certifies the complete closed list, including an empty
list, in zero-error expected time
\(2^{O_{r,C}(\log^2(2n))}\beta^{O_{r,C}(1)}\). It verifies the
filtration answers and replays every deterministic branch. A recognized
failure triggers a retry. A nonzero word in the complete homogeneous
ball gives exact SVP by minimizer selection; a nonempty complete affine
ball gives exact CVP. The theorem does not assert that either ball is
nonempty. The proof, including all false branches and nonfree modules,
is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#19h-complete-affine-balls-in-every-fixed-native-rank}{Chapter
47, Section 19H}.

\textbf{Theorem D (uniform sublinear approximation at fixed module
rank).} Put \(L=\lceil\log_2(2n)\rceil\). For every efficiently
computable integer schedule \(1\le w(n)\le L\) tending to infinity, one
algorithm on every such fixed-rank marked input achieves a
length-approximation factor \(o_r(n)\) for CVP at every rational target
and simultaneously for all ordinary successive minima, with clock

\[
             2^{O_r(L^2w(n))}\operatorname{poly}_r(\beta).
\]

The successive-minimum output is an ordinary independent frame: its
\(k\)-th vector has length at most the claimed factor times
\(\lambda_k(P)\). CVP at distance zero is recovered exactly. These
guarantees hold with the declared bounded error. The same
height-reduction wrapper reports completed normalized exact-ball
cutoffs, measured in multiples of \(s_1(P)\), whose worst-case lower
bound diverges uniformly over original input heights; it gives no
numerical growth rate for that multiplier and does not identify it with
\(w(n)\). Timed-out trials supply no empty-ball certificate.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#19i-uniform-approximation-through-canonical-quotients-and-height-reduction}{Chapter
47, Section 19I} proves these statements and the stronger explicit unary
approximation obtained from Section 19E. Neither the approximation
guarantee nor a widening bounded-radius window proves unrestricted exact
SVP.

\textbf{Theorem E (logarithmic affine balls from a dense integral
embedding).} Fix the native rank \(r\) and positive constants \(C,b\).
Write \(d=rn\) and \(g=(\det G)^{1/d}\). Suppose there exist a
full-column-rank integer matrix \(A\) and \(a>0\) with
\(aA^tA\preceq G\) and \(g\le Ca\). The matrix may have more than \(d\)
rows and need not respect the mark. Without being given \(A\) or \(a\),
a bounded-error quantum algorithm lists the entire original affine ball
at any rational center through squared cap
\(B\le b g\lceil\log_2(2n)\rceil\), including ties, in
\(2^{O_{r,C,b}(\log^2(2n))}\operatorname{poly}_r(\beta)\) time.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#19m-logarithmic-radius-lists-from-hidden-integral-embeddings}{Chapter
47, Section 19M} proves the dual-list acquisition and exact original
readout. It also gives a rational matrix certificate that remains sound
on a partial acquired list. The embedding condition is a substantive
restriction; the universal cubic-section representation does not
establish its fixed determinant ratio.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#19k-connected-supports-acquired-banks-and-an-original-grade-cutoff}{Sections
19K--19L} give additional exact algorithms with checked input-dependent
budgets. Connected-support groups determine a largest affordable
original grade; one final search returns the minimum and all ties if
they occur by that cutoff, or certifies the nonzero ball empty through
it. Physical split indices, compatible histograms and integral
difference maps retain their actual lower-dimensional solve costs. A
six-state Smith-width certificate replaces a specified \(2^{50}\)-state
residue recurrence on the reviewed example. These are analytical
guarantees, not practical benchmarks or a universal first-covering
budget.

On an integral marked parent,
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#19n-ordinary-readings-and-the-cost-of-their-integral-fibers}{Section
19N} retains complete fixed-numerical-radius lists and approximation
after ordinary linear constraints destroy the mark on a fiber. Its clock
charges the actual incoming index and Gram determinant numerically.
Exact integral quotient costs can also reduce a large original cap to an
affordable residual. On a high-minimum unimodular source, one computed
ordinary plane handles every successful score of a supplied short row;
the theorem does not supply a row that succeeds on every input.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/ORIGINAL_CARRY_CHAMBERS_AND_COMPATIBLE_POLYNOMIAL_METRICS.md}{Chapter
43} develops a cap-sensitive route: input-built singleton chambers at
fixed native rank, compatible polynomial metrics, and complete recovery
from a measured canonical prefix. Its scalar-packing extension also
constructs the coefficient module and root terminal for arbitrary
ordinary rational lattices. The original energy and all
quantum/classical costs remain explicit; geometric isolation alone does
not establish the required nonzero prefix, and the energy cap is
supplied.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/ELLIPSE_METRICS_AND_EXACT_ENERGY_SEARCH.md}{Chapter
44} gives a sufficient ellipse determinant test for that cap route and
an exact search over original energy grades. Its compatible field metric
combines independently acquired local orientations without an
exponential choice bank. Passing branches have complete original-word
recovery; the argument does not assert that every input has a passing
first-bearing branch.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/ACQUIRING_RECTANGLE_METRICS_AND_RECOVERING_ORIGINAL_WORDS.md}{Chapter
45} acquires the best rectangle coefficient metric up to a specified
ordinary-determinant margin, with an elementary degree-two
specialization and exact original-energy search. The separate
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/CERTIFIED_SMALL_PROJECTIONS_AND_OPTIMAL_ORIGINAL_CAP_METRICS.md}{projection
certificate} permits the same measured optimization on an exact small
projected cap when its minimum-energy lift meets every omitted
inequality. These metric suppliers retain the original objective and
complete passing-branch readout; a first-bearing passing domain is still
required.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CONVEX_ORIGINAL_CAPS_AND_ACQUIRED_EQUATIONS.md}{Chapter
46} replaces the enclosing rectangle by the actual projection of a
convex original cap, retaining arbitrarily many written linear
inequalities. Actual support points, conditioned outer polygons and a
uniform polynomial bound yield a compatible metric within a prescribed
relative ordinary-determinant margin. Robust original-energy search
tolerates nonmonotone approximate certificates. Complete original-word
recovery still requires a first-bearing cap with the stated optimum
margin; the chapter does not establish that margin for every input.

\section{1. Original words, actual values, and the coverage
premise}\label{original-words-actual-values-and-the-coverage-premise}

Let \(L\) have an actual basis \(b_1,\ldots,b_N\) and positive rational
Gram \(G\). Its words are \(x=\sum_i z_i b_i\) for \(z\in\mathbb Z^N\),
and \(q(x)=z^{t}Gz\). Exact SVP minimizes this ORIGINAL \(q\) over
nonzero words. Taking the integer span of polynomial tags never changes
the original word set: general elements of that span need not be
individual tags.

Use one of the following rational-coordinate tags.

\begin{itemize}
\tightlist
\item
  Full degree \(h\ge 1\): \(\Phi(z)=(z^\alpha)_{\lvert\alpha\rvert=h}\),
  \(P=\binom{N+h-1}{h}\), and
  \(\Lambda=\operatorname{span}_{\mathbb Z}\{\Phi(z):z\in\mathbb Z^N\}\subset\mathbb Z^P\).
\item
  Compressed odd degree \(h\ge 1\): \(\Phi(z)=(z_1^h,\ldots,z_N^h)\),
  \(P=N\), and \(\Lambda=\mathbb Z^N\) exactly.
\end{itemize}

The actual \(\Lambda\) is acquired, not replaced by a saturation. Both
maps are nonzero on every nonzero word. Every primitive word has a
primitive tag in \(\Lambda\). A supplied rational line can be tested for
a nonzero tag and, if it passes, decoded to one primitive original
integer direction. The full tag permits both degree parities and all
mixed monomials. The compressed tag retains \(P=N\) while allowing a
much larger numerical degree.

A form \(Q\) on \(\Lambda\) is integral when its entire bilinear Gram in
an actual basis of \(\Lambda\) has integer entries. Its positivity is
positive definiteness on the full rational feature space.

\textbf{Coverage premise.} A fully charged source-derived or supplied
portfolio consists of pairs of rational positive-semidefinite forms
\((A_j,B_j)\) on \(\Lambda\), with \(A_j+B_j\) positive definite. For
one pair, positive rational weights \(u,v\) give a form \(Q=uA_j+vB_j\)
that is integral on \(\Lambda\) and satisfies
\(Q(\Phi(z_*),\Phi(z_*))=1\) for at least one original shortest nonzero
word \(z_*\).

Neither that word nor the successful weights are supplied. The premise
is a property of the portfolio, not a promise that an unsuccessful
quantum run can test. Section 3 proves that the premise is unchanged if
one instead permits totally positive weights in a dyadic real field,
requires integrality on the actual scalar extension, and asks for a
local product below two. This equivalence applies to the stated
homogeneous rational family. It does not apply automatically to affine
parameter slices, nonrational matrix dictionaries, or arbitrary
cap-dependent value modules.

\textbf{Theorem B (exact recovery under cone coverage).} Given the
original lattice, either tag, the written portfolio and rational
\(0<\epsilon\le 1/2\), a quantum-classical algorithm returns verified
original lattice words or reports failure. Under the coverage premise,
it returns an original shortest word with probability at least
\(1-\epsilon\). It requires no determinant gap, proper tensor section,
first-shell list, successful-weight oracle or evaluation of the unknown
target.

Tag arithmetic and original readers are classical. Each cone supplies a
finite integral metric bank of polynomial written-bit size. Every bank
metric is processed as an ordinary integral lattice in dimension \(P\).
On the completeness event all its unit vectors are listed; there are at
most \(2P\). The full bank, every rejected unit vector and the
original-coordinate tests are paid.

Writing \(T(P,\beta)=P^{4\log_2 P+4\log_2\log_2(4P)}\beta^C\) for the
primary bound, the cost is the sum of the ordinary \(T\)-costs,
including expected short-dual advice and completeness amplification,
plus polynomial numerical acquisition/readout work. All generated metric
heights and error parameters enter \(\beta\). Full degree
\(h=\log^{O(1)}(2N)\) has general quasipolynomial coordinate and node
counts. The compressed odd tag has quantum dimension \(N\) independently
of \(h\) and permits general quasipolynomial numerical \(h\), charging
power heights and all reader work. A fully charged quasipolynomial
portfolio preserves general quasipolynomial dimension dependence and a
fixed polynomial exponent on original written height. These are
asymptotic bounds, not claims of practical quantum efficiency.

\section{2. Exact tag arithmetic and original-line
readers}\label{exact-tag-arithmetic-and-original-line-readers}

For the full tag, evaluate at the \(Q=\binom{N+h}{h}\) integer simplex
nodes \(a\ge 0\), \(\sum a_i\le h\). The vector Newton identity is

\[
\Phi(z)=\sum_{\lvert a\rvert\le h}\binom{z}{a}\Delta^a\Phi(0).
\]

Every difference is an integer combination of these actual node values.
Every \(\binom{z}{a}\) is integral, also for negative coordinates. Thus
the node lattice equals \(\Lambda\). Its rational rank is \(P\): a
homogeneous polynomial zero at all nodes has all its Newton coefficients
zero. Column HNF acquires an actual basis without saturation. Node
entries have \(O(1+h\log(h+1))\) bits; HNF, inverses and transport have
polynomial cost in \(N,h,P,Q\) and the charged heights. For the
compressed tag, \(\Phi(e_i)=e_i\) gives \(\Lambda=\mathbb Z^N\)
directly.

A shortest original word is primitive. If \(z\) is primitive, choose
integers \(a_i\) with \(\sum a_i z_i=1\). The monomial coefficients of
\((\sum a_i X_i)^h\) define an integer linear functional on \(\Lambda\)
taking \(\Phi(z)\) to one. Thus
\(\Lambda\cap\mathbb Q\Phi(z)=\mathbb Z\Phi(z)\). For compressed powers
use \(\gcd(z_1^h,\ldots,z_N^h)=1\). These Bezout functionals prove
primitivity; the acquisition algorithm does not require the unknown word
or its functional.

For a full-tag line represented by \(w\), find a nonzero pure-power
coordinate \(w_{h e_i}\), put \(r_j=w_{(h-1)e_i+e_j}/w_{h e_i}\), and
test every identity

\[
w_\alpha=w_{h e_i}\prod_j r_j^{\alpha_j}.
\]

If they hold, clearing denominators and the integer coordinate gcd gives
a primitive direction \(z_0\). These tests are necessary and sufficient
for a nonzero tag on the line, and the original integer fiber is exactly
\(\mathbb Z z_0\). They work for even \(h\) and for \(h=1\). For
compressed odd powers require each rational ratio \(w_j/w_i\) to be a
perfect \(h\)-th power in \(\mathbb Q\), and take its unique signed
rational root. Oddness removes independent sign choices. Clear
denominators and gcd in the same way. No \(h^N\) root enumeration is
needed.

Vectors returned in an acquired arithmetic basis are first transported
to the raw tag coordinates. Every accepted primitive direction is lifted
through the original actual basis and evaluated in \(G\). Its two signs
minimize original \(q\) along that direction. The finite tests include
all coordinates and their actual heights; no transformed tensor norm
chooses the final original word.

\section{3. Field-product certificates descend to ordinary unit
metrics}\label{field-product-certificates-descend-to-ordinary-unit-metrics}

This section proves why the artificial number-field dimension is
unnecessary for the rational-family algorithm. Fix a dyadic \(n\ge 4\),
\(K=\mathbb Q(\zeta_{2n})\), \(R=\mathbb Z[\zeta_{2n}]\), \(F=K^+\), and
\(\tau=\operatorname{Tr}_{K/\mathbb Q}/n\). The actual scalar extension
is \(\Gamma=R\otimes_{\mathbb Z}\Lambda\). It is not a saturation of the
value image.

Let \(h\) be a positive \(K\)-Hermitian form with integral ordinary form
\(\tau(h)\) on \(\Gamma\). For a nonzero rational tag \(w\in\Lambda\)
suppose

\[
\prod_{\text{real embeddings }\sigma\text{ of }F}h_\sigma(w,w)<2.
\]

In an actual \(\mathbb Z\)-basis of \(\Lambda\), all \(h_{ij}\) lie in
\(R\). Indeed integrality of all pairings after multiplying a basis
vector by each \(r\in R\) gives \(\tau(rh_{ij})\) integral; the
normalized-trace dual of \(R\) is \(R\), because its power basis is
orthonormal. Put \(a=h(w,w)\). It lies in \(\mathcal O_F\) and is
totally positive. Its norm is the displayed product, a positive integer
strictly below two, hence one. Therefore \(a\) is a unit. The form
\(h/a\) remains positive and integral over \(R\). Now define

\[
Q(x,y)=\tau(h(x,y)/a),\qquad x,y\in\Lambda\otimes\mathbb Q.
\]

This is rational, symmetric, positive definite and integral on
\(\Lambda\), with \(Q(w,w)=1\). The trace removes any imaginary skew
part. Conversely any rational integral \(Q\) giving \(w\) unit norm
extends by scalar multiplication to an integral marked metric on
\(\Gamma\) with local product one.

If \(h=\sum_i\alpha_i M_i\) for a fixed rational symmetric dictionary
\(M_i\), then

\[
Q=\sum_i\tau(\alpha_i/a)M_i.
\]

Thus descent preserves the homogeneous rational linear family. When the
\(M_i\) are PSD and the \(\alpha_i\) totally positive, the descended
weights are positive rational. No bound on the unknown unit or its
coordinates is required: descent proves an existence implication, while
the separate rational metric search supplies and prices its own witness.
It is not a trace estimate on the original \(h\).

For the two-form coverage premise, this proves the exact equivalence
between ordinary unit existence and field-product existence in its
homogeneous cone. More general field-valued dictionaries can still
require the marked-line machinery in the classical-foundations chapter.
The simplification here must not be transferred beyond its stated
rational-family hypotheses.

\section{4. Why an ordinary unit is returned, even with sound incomplete
outputs}\label{why-an-ordinary-unit-is-returned-even-with-sound-incomplete-outputs}

For a positive integral Gram on \(\Lambda\) of rank \(P\), each unit
vector \(w\) spans a rank-one unimodular orthogonal summand: projection
\(x\mapsto Q(x,w)w\) preserves \(\Lambda\), since all pairings are
integral. Conversely every rank-one unimodular summand has exactly two
unit generators.

The primary integral-lattice algorithm has two relevant outputs. First,
a Las Vegas quantum stage acquires \(P\) independent dual vectors of
lengths at most \(12P\), at expected cost \(T(P,\beta)\). Second, using
that advice and \(\epsilon\), a uniform quantum stage returns pairwise
orthogonal valid unimodular summands; with probability at least
\(1-\epsilon\) these are all indecomposable unimodular summands. Select
rank-one outputs and their two unit generators. There are at most
\(2P\); every returned unit is valid even on an incomplete run. An
omitted unit need not be detectable.

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLASSICAL_FOUNDATIONS.md}{classical
chapter} proves the projection algebra, exact extraction,
incomplete-list soundness and amplification. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/GAUSSIAN_CLASS_STATE.md}{Gaussian
chapter} supplies the actual finite class state and its preparation
error. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/SUBGROUP_RECOVERY.md}{subgroup
chapter} constructs coherent conversion and generator recovery with
explicit copy and error counts; the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_DECODER.md}{integral
decoder} fixes their simultaneous parameters and proves strict
half-radius decoding. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{Fourier/bootstrap
chapter} proves the finite Fourier step and acquires short dual advice
from the original Gram. These give a complete proof of Theorem A,
including its quantum subroutine, rather than an HSP or Gaussian oracle
substitution.

Allocate error across the finite metric bank and use fresh circuits.
Unit tests, original-line readers and original-coordinate checks never
turn a false tag into a nonlattice word. They do not certify absence
after incomplete output. Minimum correctness follows from coverage and
the joint completeness event.

\section{5. An elementary finite bank hits every unit success in a
two-form
cone}\label{an-elementary-finite-bank-hits-every-unit-success-in-a-two-form-cone}

Let \(A\) and \(B\) be independent rational PSD forms on the actual
lattice \(\Lambda\), with \(A+B\) positive definite. Generate the
rational row lattice \(C\) from all pairs \((A_{ij},B_{ij})\) in an
actual basis of \(\Lambda\). A weight vector \(w=(u,v)\) gives an
integral form exactly when \(w\) belongs to \(W=C^\#\), because
integrality requires every bilinear Gram entry to be an integer.
Rational normal forms acquire a basis of this full rank-two lattice.

Choose a positive integer \(D_0\) clearing the denominators of that
basis, and put \(M=D_0 W\subset\mathbb Z^2\). This is the actual scaled
weight lattice, not a saturation. Let \(\Delta=[\mathbb Z^2:M]\). Its
binary length is polynomial in the input size, although \(\Delta\)
itself need not be small. The adjugate identity gives
\(\Delta e_1,\Delta e_2\in M\).

We construct a finite bank without knowing any successful weight or
target. Partition the integer interval \([1,\Delta]\) into

\[
I_j=[2^j,\min(2^{j+1}-1,\Delta)],\qquad 0\le j\le\lfloor\log_2\Delta\rfloor.
\]

For every rectangle \(I_i\times I_j\) meeting \(M\), acquire one actual
point \(p\) in that intersection and include the metric
\(Q_p=(p_1/D_0)A+(p_2/D_0)B\). There are at most
\((1+\lfloor\log_2\Delta\rfloor)^2\) metrics. They are positive definite
and integral; their weight heights are polynomial in the written input.

\textbf{Why the bank preserves every unit success simultaneously.}
Suppose some positive \(w\in W\) gives a nonzero \(v\in\Lambda\) squared
norm one. Set \(z=D_0 w\in M\). Reducing each \(z_i\) to the
representative \(z_i'\in\{1,\ldots,\Delta\}\) modulo \(\Delta\) gives
\(z'\in M\) with \(0<z_i'\le z_i\). Since \(A(v,v),B(v,v)\ge 0\), the
corresponding metric has norm at most one on \(v\). It is positive
integral, so that norm is exactly one.

Let \(p\) be the bank point in the dyadic rectangle containing \(z'\).
Each \(p_i<2z_i'\). At least one of \(A(v,v),B(v,v)\) is positive
because \(A+B\) is positive definite. Therefore

\[
0<Q_p(v,v)<2Q_{z'/D_0}(v,v)=2.
\]

The left side is a positive integer, hence one. This proves simultaneous
preservation for every successful nonzero lattice vector, including
every tag. Neither the reductions of \(z\) nor the evaluations on \(v\)
are performed by the algorithm; they prove that its target-independent
bank works.

Here is an elementary exact construction of the points \(p\). Write the
integer column HNF of \(M\) as the basis \((a,0),(b,c)\), with \(a,c>0\)
and \(0\le b<a\). Thus \(\Delta=ac\), and its points are
\((a s+b t,c t)\). For an integer rectangle
\([L_1,U_1]\times[L_2,U_2]\), put

\[
t_0=\lceil L_2/c\rceil,\qquad t_1=\lfloor U_2/c\rfloor,\qquad n=t_1-t_0+1.
\]

If \(n\le 0\) the rectangle is empty. Otherwise the number of its
\(M\)-points is

\[
F(n,a,-b,U_1-b t_0)-F(n,a,-b,L_1-1-b t_0),\tag{5.1}
\]

where \(F(n,m,A,B)=\sum_{i=0}^{n-1}\lfloor(Ai+B)/m\rfloor\). This
expression counts the allowed integers \(s\) separately for each
\(t=t_0+i\). It is an exact integer count, not a lattice-volume
approximation.

For completeness, \(F\) is computed by a Euclidean recursion. For
\(n=0\) return zero. Write \(A=q_A m+A_0\) and \(B=q_B m+B_0\) with
\(0\le A_0,B_0<m\), using mathematical floor division even when \(A\) or
\(B\) is negative. Then

\[
F(n,m,A,B)=q_A n(n-1)/2+q_B n+F(n,m,A_0,B_0).
\]

The last term is zero if \(A_0=0\). Otherwise let
\(Y=\lfloor(A_0(n-1)+B_0)/m\rfloor\). Counting the integer levels
\(y=1,\ldots,Y\) under each column gives

\[
F(n,m,A_0,B_0)=nY-F(Y,A_0,m,m-B_0+A_0-1).\tag{5.2}
\]

Indeed the contribution of a fixed level \(y\) is
\(n-\lceil(my-B_0)/A_0\rceil\). Summing these contributions is (5.2),
with the new summation index \(y-1\). The modulus has decreased from
\(m\) to \(A_0\); after the next division the moduli follow the
Euclidean algorithm. This proves termination in \(O(\log(2m))\)
divisions. All counts and intermediate integers here have polynomial
binary length; no loop runs over the numerical \(\Delta\) or over all
\(t\).

A positive count in (5.1) yields a witness by binary search on the
integer \(t\) interval, retaining a half whose exact count is positive.
After \(O(\log(2\Delta))\) count calls, one \(t\) remains. The least
integer \(x\ge L_1\) satisfying \(x\equiv b t\pmod a\) is then
\(x=L_1+((b t-L_1)\bmod a)\), and positivity of the count ensures
\(x\le U_1\). Return \(p=(x,c t)\). The HNF, all dyadic cells, each
count recursion and every witness thus have polynomial written-bit cost.
This replaces an integer-hull oracle by an explicit algorithm.

If \(A\) and \(B\) are dependent, their positive combinations lie on the
ray through \(Q_0=A+B\). If \(Q_0\) is positive definite, divide it by
the rational gcd of all its bilinear Gram entries to obtain the
primitive integral form on that ray. Every other positive integral form
on the ray is a positive integer multiple of this one, so it alone
preserves all unit successes. If \(A+B\) is singular, no positive
combination is positive definite.

Apply ordinary unit listing and the exact original-line reader to every
bank metric. Under the coverage premise one original minimum has a unit
tag for a cone, and hence for a bank metric. The completeness event
supplies that tag, and the reader returns its original direction. Every
accepted output is checked in the original lattice and metric; selecting
the least original energy gives an original minimum. This proves the
conditional recovery theorem without an integer-hull import. It does not
prove that some source-derived cone succeeds on every input.

\section{Provenance and working
status}\label{provenance-and-working-status}

Chapters 2--6 develop the ordinary integral algorithm of
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{\emph{Galactic
quasi-polynomial quantum algorithms for integral and module lattices}}.
The proof begins with the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLASSICAL_FOUNDATIONS.md}{finite
group} and the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/GAUSSIAN_CLASS_STATE.md}{Gaussian
class state}, then uses
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/SUBGROUP_RECOVERY.md}{subgroup
recovery} in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_DECODER.md}{integral
decoder}. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{dual
Gaussian construction} supplies the decoder's short-vector advice. The
standard algorithmic prerequisites are finite-gate compilation and
polynomial-time exact integer linear algebra.

The descent in this introduction uses §0 of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FINITE_READING_LABELS_AND_ONE_SIGN_INTEGRAL_SHEAR_METRICS.md}{Finite
reading labels and one-sign integral shear metrics}. The two projective
constructions are developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FULL_COORDINATE_VERONESE_VALUES_AND_PRIMITIVE_ORIGINAL_LINE_READOUT.md}{Full-coordinate
Veronese values} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/COMPRESSED_ODD_POWER_TAGS_PRIMITIVITY_AND_PROJECTIVE_READOUT.md}{Compressed
odd-power tags}. To apply either construction to unrestricted exact
search, one still needs to prove that its hypotheses hold for some
shortest vector of every input.

\chapter{2. Integral lattices, Boolean projections, and the finite group
behind the
decoder}\label{integral-lattices-boolean-projections-and-the-finite-group-behind-the-decoder}

\textbf{WORKING MANUSCRIPT CHAPTER --- 10 December 2026.} This chapter
proves the classical structural and extraction results used by the
proposed quantum exposition. It also gives the exact finite group
supplied to that exposition. It does not yet construct the quantum
hidden-subgroup procedure, prove its success probability, or establish
unrestricted shortest-vector coverage.

Throughout, a lattice is a free abelian group of finite rank in a real
Euclidean space, with positive definite inner product \(b\). Write
\(\|x\|^2=b(x,x)\). A lattice is \textbf{integral} if
\(b(L,L)\subseteq\mathbb Z\). All algorithmic statements use binary
coordinates and exact rational arithmetic. A numerical bound on a
vector's length is distinct from the bit length of its coordinates.

\section{1. Integral duals and the correct matrix
convention}\label{integral-duals-and-the-correct-matrix-convention}

Let \(L=\bigoplus_{i=1}^d\mathbb Z e_i\) be integral, and let
\(G=(b(e_i,e_j))\) be its positive definite integral Gram matrix. Put
\(V=L\otimes_{\mathbb Z}\mathbb Q\). The dual lattice is

\[
L^\#=\{v\in V:b(v,L)\subseteq\mathbb Z\}.
\]

Its dual basis \(e_1^*,\ldots,e_d^*\) satisfies
\(b(e_i,e_j^*)=\delta_{ij}\). Thus \(L^\#=\bigoplus_j\mathbb Z e_j^*\),
and

\[
e_j=\sum_iG_{ij}e_i^*,\qquad
L^\#=G^{-1}\mathbb Z^d
\quad\text{in the original basis.}                         \tag{1}
\]

In particular \(L\subseteq L^\#\), \((L^\#)^\#=L\), and
\([L^\#:L]=\det G\). We call \(L\) \textbf{unimodular} when \(L=L^\#\);
equivalently \(\det G=1\). The covolume measured with \(b\) is
\(\sqrt{\det G}\).

An orthogonal summand is an actual decomposition \(L=P\perp Q\) of
abelian groups and inner products. Merely having orthogonal rational
subspaces does not imply this lattice decomposition. If an integral
sublattice \(P\subseteq L\) is unimodular in its own rational span, it
is automatically an orthogonal summand: the orthogonal projection of
\(x\in L\) onto \(P_{\mathbb Q}\) pairs integrally with \(P\), hence
lies in \(P^\#=P\). Subtracting this projection gives

\[
L=P\perp(L\cap P_{\mathbb Q}^{\perp}).                       \tag{2}
\]

Let \(O(L)\) be the group of rational linear isometries preserving
\(L\). Duality gives \(O(L)=O(L^\#)\). This group is finite: each basis
vector must go to a lattice vector of its prescribed length, and there
are finitely many lattice points in a bounded ball. More quantitatively,
if \(h e_j=\sum_i h_{ij}e_i\), Cauchy--Schwarz gives

\[
|h_{ij}|=|b(he_j,e_i^*)|
\leq\sqrt{G_{jj}(G^{-1})_{ii}}.
\]

The integral additive group needed below is

\[
\mathfrak n=\operatorname{Hom}_{\mathbb Z}(L^\#,L)
=\{X\in\operatorname{End}_{\mathbb Q}(V):XL^\#\subseteq L\}.
\]

It is free of rank \(d^2\) and closed under composition, because
\(L\subseteq L^\#\). It generally has no identity: \(1\in\mathfrak n\)
holds exactly when \(L\) is unimodular.

For \(X\in\mathfrak n\), use its \textbf{mixed matrix}
\(x\in\mathbb Z^{d\times d}\), defined by

\[
Xe_j^*=\sum_i x_{ij}e_i.
\]

The input coordinates are in the dual basis, and the output coordinates
are in the original basis. This convention accounts for the Gram matrix
in every product:

\[
\begin{array}{c|c}
\text{description of }X&\text{matrix}\\ \hline
\text{mixed coordinates}&x\\
\text{original basis on both sides}&xG\\
\text{dual basis on both sides}&Gx
\end{array}
\qquad
\operatorname{matrix}_{\rm mixed}(XY)=xGy.                   \tag{3}
\]

Indeed, substitute \(e_k=\sum_lG_{lk}e_l^*\) when evaluating
\(XYe_j^*\). If \(X^{\dagger}\) denotes the adjoint for \(b\), its mixed
matrix is \(x^{\mathsf T}\). For example, if \(u=\sum_i u_i e_i\in L\)
has squared norm one, the orthogonal projection \(v\mapsto b(v,u)u\) has
mixed matrix \(u u^{\mathsf T}\).

For later verification, an ordinary rational matrix \(p\) represents an
orthogonal projection belonging to \(\mathfrak n\) precisely when

\[
p^2=p,\qquad p^{\mathsf T}G=Gp,\qquad pG^{-1}\in\mathbb Z^{d\times d}.       \tag{4}
\]

Equivalently its mixed matrix \(x=pG^{-1}\) is integral and satisfies
\(x^{\mathsf T}=x\) and \(xGx=x\). These are exact tests, with no
numerical tolerance.

\section{2. The modulus-four lemma and the involutions it
forces}\label{the-modulus-four-lemma-and-the-involutions-it-forces}

\textbf{Lemma 1 (Minkowski's modulus-four lemma).} Let \(M\) be any
lattice and let \(h\in O(M)\). If \((h-1)M\subseteq4M\), then \(h=1\).

\textbf{Proof.} If \(h\ne1\), choose a moved vector \(y\in M\) of least
length. Write \(hy-y=4v\), with \(v\in M\setminus\{0\}\). The triangle
inequality gives \(4\|v\|\leq2\|y\|\), so \(v\) is shorter than \(y\)
and therefore fixed by \(h\). Isometry then gives

\[
b(y,v)=b(hy,hv)=b(y+4v,v)=b(y,v)+4b(v,v),
\]

contradicting positive definiteness. \(\square\)

The argument does not require integrality of the metric. It also proves
the usual matrix formulation: a finite-order integral matrix congruent
to the identity modulo four is the identity. To reduce that formulation
to the lemma, average any positive definite inner product over the
finite cyclic group generated by the matrix.

Applied to \(M=L^\#\), the lemma says

\[
h\in O(L),\quad h-1\in4\mathfrak n\quad\Longrightarrow\quad h=1,          \tag{5}
\]

since \(4\mathfrak n L^\#\subseteq4L\subseteq4L^\#\).

Define

\[
\mathcal B(L)=\{p\in\mathfrak n:p^2=p=p^{\dagger}\},\qquad
\mathcal H(L)=\{h\in O(L):h-1\in2\mathfrak n\}.
\]

\textbf{Proposition 2.} The map \(p\mapsto1-2p\) is a bijection from
\(\mathcal B(L)\) to \(\mathcal H(L)\). Every element of
\(\mathcal H(L)\) is an involution, and this finite group is abelian.

\textbf{Proof.} If \(p\in\mathcal B(L)\), then \(1-2p\) is a
self-adjoint isometry whose square is the identity. It maps \(L^\#\)
into itself, hence onto itself, and therefore belongs to \(O(L)\).

Conversely, write \(h=1+2X\in\mathcal H(L)\). Closure of \(\mathfrak n\)
under composition gives \(h^2-1=4(X+X^2)\in4\mathfrak n\). Equation (5)
applied to \(h^2\) yields \(h^2=1\). Thus \(p=-X=(1-h)/2\) is
idempotent. Since \(h^{\dagger}=h^{-1}=h\), it is self-adjoint as well.

Products preserve the congruence condition, and every such element is
its own inverse. Consequently \(\mathcal H(L)\) is a subgroup of the
finite group \(O(L)\), with exponent at most two. For \(g,h\) in this
group, \(gh=(gh)^{-1}=hg\). \(\square\)

In particular, \textbf{all} the projections in \(\mathcal B(L)\)
commute. This conclusion is special to the integral dual-to-primal
condition; arbitrary orthogonal projections need not commute.

\section{3. Boolean projections and the unimodular part of a
lattice}\label{boolean-projections-and-the-unimodular-part-of-a-lattice}

For \(p,q\in\mathcal B(L)\), commutativity shows that

\[
pq,\qquad p-pq,\qquad p+q-pq
\]

are orthogonal projections. They belong to \(\mathfrak n\) by its
additive and multiplicative closure. With the order \(q\leq p\) defined
by \(pq=q\), these operations are intersection, relative complement, and
union. Moreover

\[
(1-2p)(1-2q)=1-2(p+q-2pq),                                \tag{6}
\]

so multiplication of involutions corresponds to symmetric difference.

The set \(\mathcal B(L)\) is finite by Proposition 2. Let \(u\) be the
union of all its elements. Its complement operation is \(p\mapsto u-p\);
the identity map on \(V\) need not belong to \(\mathcal B(L)\). Thus
\(\mathcal B(L)\), with top element \(u\), is a finite Boolean algebra.

An \textbf{atom} is a nonzero element with no smaller nonzero element.
Two distinct atoms have product zero, since their product lies below
each of them. Their ranges are therefore orthogonal. There are at most
\(d\) atoms. Every nonzero projection contains an atom, and subtracting
that atom decreases rank; iteration proves that every
\(p\in\mathcal B(L)\) is the sum of the atoms below it.

\textbf{Proposition 3.} The map \(p\mapsto pL^\#\) is a bijection
between \(\mathcal B(L)\) and the unimodular orthogonal summands of
\(L\). Atoms correspond to indecomposable unimodular orthogonal
summands. In particular these summands, as actual sublattices of \(L\),
are uniquely determined.

\textbf{Proof.} Let \(p\in\mathcal B(L)\) and \(P=pL^\#\subseteq L\).
Since \(p\) is a projection, \(pP=P\). The inclusions
\(L\subseteq L^\#\) and \(P\subseteq L\) give
\(pL\subseteq P\subseteq pL\); hence \(pL=P\). Also \(1-p\) preserves
\(L^\#\), because \(pL^\#\subseteq L\subseteq L^\#\). We obtain
orthogonal lattice decompositions

\[
L=P\perp(1-p)L,\qquad L^\#=P\perp(1-p)L^\#.
\]

Dualizing the first decomposition and comparing its projection onto
\(P_{\mathbb Q}\) with the second gives \(P^\#=P\).

Conversely, if \(L=P\perp Q\) with \(P=P^\#\), then
\(L^\#=P\perp Q^\#\), and the projection onto \(P_{\mathbb Q}\) lies in
\(\mathcal B(L)\). These constructions are inverse. The order of
projections agrees with inclusion of summands. Every orthogonal summand
of a unimodular lattice is unimodular, by dualizing its orthogonal
decomposition. Consequently an atom corresponds exactly to an
indecomposable unimodular summand. The preceding Boolean decomposition
proves uniqueness. \(\square\)

The \textbf{unimodular core} \(U(L)=uL^\#\) is the sum of all these
atoms. It is an actual orthogonal summand. It equals \(L\) exactly when
\(L\) is unimodular. A vector \(v\in L\) of squared norm one gives the
atom \(p_v(x)=b(x,v)v\); conversely a rank-one unimodular summand is
generated by such a vector, up to sign.

For a small example, take the Gram matrix \(\operatorname{diag}(1,2)\).
The only unit vectors are \(\pm e_1\). The whole rank-two lattice has
determinant two and is not unimodular. Hence its Boolean algebra
consists of zero and the projection onto \(\mathbb Qe_1\). Its top is a
proper projection. This example also explains why replacing \(u-p\) by
\(1-p\) would be wrong in general.

\section{4. Exact extraction, including incomplete or unsuccessful
outputs}\label{exact-extraction-including-incomplete-or-unsuccessful-outputs}

The preceding results give a classical certification and refinement
procedure. Suppose a preceding computation supplies rational matrices
intended to represent projections. Test each by (4), discarding any
failure. A passing matrix always gives a genuine unimodular orthogonal
summand. This validity statement has no probability attached to it.

Refine the passing projections into a pairwise orthogonal list. Start
with the empty list. When a new passing projection \(q\) arrives, split
each current member \(p\) into \(pq\) and \(p-pq\), omitting zeros. If
\(u_0\) was the sum of the old list, also add \(q-qu_0\), if nonzero.
Every expression belongs to \(\mathcal B(L)\), and all the new members
are pairwise orthogonal. Their sum is \(u_0+q-u_0q\). At most \(d\)
nonzero members can occur.

The result is the atom decomposition of the Boolean algebra generated by
the supplied projections, with top their union. If the supplied
projections generate all of \(\mathcal B(L)\), the result is the
complete list from Proposition 3. With fewer inputs, a returned member
may be a sum of several true atoms, and some atoms may be absent. It is
still a valid unimodular orthogonal summand. No claim of completeness
follows from the local tests alone.

For an ordinary projection matrix \(p\), the columns of its integral
mixed matrix \(pG^{-1}\) generate \(pL^\#\) in the original basis.
Integer normal form therefore supplies an actual lattice basis; it is
not a saturation of a rational span. All these operations have
polynomial binary cost in the written matrices and their dimensions.
There is also an intrinsic height bound on every passing projection. Its
mixed entry satisfies

\[
|x_{ij}|=|b(pe_j^*,e_i^*)|
\leq\sqrt{(G^{-1})_{jj}(G^{-1})_{ii}},                       \tag{7}
\]

because orthogonal projection does not increase length. Entries of
\(G^{-1}\) have polynomial bit length in the written integral Gram
matrix. Thus repeated refinement does not introduce an uncontrolled
height recurrence.

Here is the exact lifting step needed later. Suppose
\(\chi_1,\ldots,\chi_d\in L^\#\) are independent and
\(\|\chi_i\|^2\leq R\). Choose \(\kappa\geq2\) with \(2^{\kappa-2}>R\).
Suppose a residue class of a mixed matrix \(x\), modulo
\(2^{\kappa-1}\), is intended to represent \(-p\in\mathfrak n\). Let
\(X\) be any integral mixed-matrix lift and form the integers

\[
-b(X\chi_i,\chi_j)\pmod {2^{\kappa-1}}.
\]

These residues are well defined: changing \(X\) by \(2^{\kappa-1}Y\),
\(Y\in\mathfrak n\), changes each pairing by an integer multiple of
\(2^{\kappa-1}\). Choose their centered integer representatives
\(a_{ij}\), and solve the rational linear equations
\(b(p\chi_i,\chi_j)=a_{ij}\) for \(p\). Independence of the \(\chi_i\)
makes the solution unique. Apply (4) to it.

If the residue was genuinely \(-p\) for a member of \(\mathcal B(L)\),
Cauchy--Schwarz gives \(|b(p\chi_i,\chi_j)|\leq R<2^{\kappa-2}\), so
centered lifting recovers it exactly. If the residue was incorrect, the
test either rejects it or returns a genuine projection. Therefore
arbitrary residue inputs cannot create an invalid accepted summand.
Their coordinates, the original Gram, and \(\kappa\) determine the
complete classical bit cost.

The eventual quantum theorem must supply sufficiently many correct
residue classes with a stated joint success probability. Its short dual
frame is another algorithmic input, not a consequence of having written
\(G\). On the event that those classes generate the required subgroup,
the refinement is complete. Off that event, local validity survives but
omissions need not be detectable. The quantum construction and its
probability estimate belong to the following chapter.

The classical amplification rule is also exact. Suppose independent runs
of the forthcoming subroutine return complete atom lists with
probability at least \(3/4\), and always return valid pairwise
orthogonal nonzero unimodular summands. Let \(a\) be the unknown true
number of atoms. Each returned member uses a nonempty set of atoms,
disjoint from the sets used by the other members, so every list has at
most \(a\) members. A list of length \(a\) must be the complete atom
list. Run the subroutine \(t\) times and retain a list of maximum
length, with any fixed tie rule. If at least one run was complete, the
retained list is complete; hence its failure probability is at most
\(4^{-t}\). For \(0<\varepsilon<1\), taking
\(t=\lceil\log_4(1/\varepsilon)\rceil\) gives failure at most
\(\varepsilon\). The claimed single-run success probability is an input
to this implication, not a quantum result proved in this chapter.

\section{5. Grouping ordinary summands into marked
lines}\label{grouping-ordinary-summands-into-marked-lines}

We now add the mark used in the tensor pipeline. Let \(n\geq4\) be a
power of two, \(R=\mathbb Z[\zeta]\cong\mathbb Z[X]/(X^n+1)\), and
\(K=\mathbb Q(\zeta)\). Suppose an integral lattice \(\Gamma\), of
ordinary rank \(D=nP\), is equipped with a written integral isometry
\(J\) satisfying \(J^n=-1\). Since \(X^n+1\) is irreducible over
\(\mathbb Q\), \(J\) makes \(\Gamma_{\mathbb Q}\) a \(K\)-vector space,
with \(\zeta\) acting as \(J\). Every nonzero \(J\)-stable rational
subspace has ordinary dimension a positive multiple of \(n\).

Conjugating a projection by \(J\) preserves \(\mathcal B(\Gamma)\). Thus
\(J\) permutes its unique atoms. Each orbit of atoms has an orthogonal
sum that is \(J\)-stable and unimodular.

\textbf{Proposition 4 (sound marked-line extraction).} From any finite
list of verified unimodular orthogonal summands \(Q_i\subseteq\Gamma\),
form the actual lattice sums

\[
C_i=\sum_{a=0}^{n-1}J^aQ_i.                               \tag{8}
\]

Keep the distinct \(C_i\) of ordinary rank \(n\). Every kept lattice is
a \(J\)-stable unimodular orthogonal summand and spans a \(K\)-line.
Distinct kept lattices are orthogonal, and there are at most \(P\) of
them. These conclusions hold even if the input list is incomplete or
contains sums of several true atoms.

\textbf{Proof.} Each \(Q_i\) is the sum of some atoms. Its images under
\(J\) are also sums of atoms, so (8) is the sum of precisely the atom
orbits that meet \(Q_i\). There is no distinction here between the
actual lattice sum and the sum of those orthogonal lattices. The \(n\)
powers suffice because \(J^n=-1\) fixes every sublattice. Consequently
\(C_i\) is \(J\)-stable and unimodular. Every atom-orbit sum has
positive rank divisible by \(n\). A \(C_i\) of rank \(n\) therefore
consists of exactly one such orbit. Two distinct kept sums use disjoint
orbits, hence are orthogonal. The total dimension bounds their number by
\(D/n=P\). \(\square\)

This gives a stronger guarantee than taking the closure of the entire
output list. A coarse \(Q_i\) that meets two atom orbits closes to rank
at least \(2n\) and is discarded; it cannot become a false rank-\(n\)
answer. A \(Q_i\) supported in one orbit closes to the correct line.
Duplicate closures are removed by exact lattice comparison. HNF computes
(8), and all matrices and checks have polynomial cost in their actual
written heights.

\textbf{Completeness for a protected line.} Suppose
\(Rv\subseteq\Gamma\), \(v\ne0\), is unimodular. Its atoms must form a
single \(J\)-orbit. Otherwise one orbit would span a nonzero proper
\(J\)-stable rational subspace of its \(K\)-line, contradicting
irreducibility. A complete ordinary atom list therefore produces \(Rv\)
in (8). An incomplete list still produces it whenever that list contains
a nonzero summand made entirely of its atoms. The general completeness
guarantee uses the upstream complete-list event; failure of that event
cannot be converted into a certificate that no protected line exists.

For example, consider \(\Gamma=R^2\) with the normalized trace metric in
each coordinate. The ordinary atoms are the power-basis axes. The mark
has one orbit in each coordinate copy of \(R\). Closing any one axis
yields that whole coordinate line. Closing a summand consisting of one
axis from each copy yields rank \(2n\), which the rank-\(n\) filter
discards. This remains valid regardless of which axes a preceding
computation happened to return.

\subsection{Why a product-small tag is
protected}\label{why-a-product-small-tag-is-protected}

The arithmetic product threshold can also be proved here without
converting it into a trace bound. Put \(m=n/2\), \(F=K\cap\mathbb R\),
and

\[
q_0(r,s)=\frac1n\operatorname{Tr}_{K/\mathbb Q}(r\bar s).
\]

The power basis \(1,\zeta,\ldots,\zeta^{n-1}\) is orthonormal for
\(q_0\): its off-diagonal trace sums are zero. Hence \(R\) is self-dual
for \(q_0\).

On the free rank-one lattice \(Rv\subseteq\Gamma\), \(J\)-invariance
implies that there is a unique totally positive \(a\in F\) with

\[
b(rv,sv)=\frac1n\operatorname{Tr}_{K/\mathbb Q}(a r\bar s).                \tag{9}
\]

To see this, represent the functional \(t\mapsto b(tv,v)\) by the
nondegenerate field trace. The adjoint of multiplication by \(\zeta\) is
multiplication by \(\zeta^{-1}\), so the functional gives (9); symmetry
makes \(a=\bar a\). On \(K\otimes\mathbb R\cong\mathbb C^m\), positivity
of \(b\) makes every real embedding of \(a\) positive. Integral pairings
\(b(v,\zeta^jv)\), together with the self-duality of \(R\), force
\(a\in R\cap F\).

The ordinary Gram determinant in (9) is
\(N_{K/\mathbb Q}(a)=N_{F/\mathbb Q}(a)^2\). Consequently

\[
\operatorname{covol}_b(Rv)=N_{F/\mathbb Q}(a)
=\prod_{\sigma:F\hookrightarrow\mathbb R}\sigma(a)
\quad\text{is a positive integer}.                         \tag{10}
\]

If this product is strictly less than two, it equals one. Equation (2)
then makes \(Rv\) a unimodular orthogonal summand, and Proposition 4
recovers it on the complete-list event. Here the local rank-one values
are precisely the \(\sigma(a)\) in the fixed normalization (9).
Rescaling a proposed metric changes them and must be paid before
applying (10).

This is a sufficient arithmetic certificate for an actual tag and an
actual integral metric. It does not assert that a desired shortest word
has such a tag for a metric we have acquired. That minimum-coverage
premise is separate. Given a kept line, the tensor pipeline must also
perform its exact original-word reader, test original lattice membership
and nonzeroness, and compare the original quadratic form. Those
deterministic checks preserve soundness; shortest-word coverage requires
both the coverage premise and successful completeness upstream.

\section{6. The finite two-group: coordinates, action, and
filtration}\label{the-finite-two-group-coordinates-action-and-filtration}

Return to an arbitrary integral lattice \(L\) of rank \(d\), with Gram
matrix \(G\). Fix \(\kappa\geq2\), and set \(M=2^{\kappa-1}\). Define

\[
\mathcal G^{(\kappa)}=(\mathbb Z/M\mathbb Z)^{d\times d},\qquad
x*y=x+y+2xGy\pmod M.                                     \tag{11}
\]

Its identity will be the zero matrix. It is usually not an abelian
group, despite its additive-looking coordinates.

\textbf{Proposition 5.} Formula (11) defines a group of order
\(2^{d^2(\kappa-1)}\). It acts faithfully on \(L^\#/2^\kappa L\), with
\(x\) acting by \(1+2X\), where \(X\) is any mixed-matrix lift of \(x\).

\textbf{Proof.} Since \(X L\subseteq L\), the map \(1+2X\) preserves the
subgroup \(2^\kappa L\) and acts on the quotient. Two lifts \(X,X'\)
give the same action exactly when \(2(X-X')L^\#\subseteq2^\kappa L\), or
equivalently \(x\equiv x'\pmod M\). This proves both well-definedness
and faithfulness.

Composition gives

\[
(1+2X)(1+2Y)=1+2(X+Y+2XY),
\]

whose mixed matrix is (11), by (3). Moreover
\((2X)^\kappa L^\#\subseteq2^\kappa L\), so the inverse on the quotient
is the finite geometric series

\[
(1+2X)^{-1}=\sum_{j=0}^{\kappa-1}(-2X)^j.
\]

It has the form \(1+2Y\) with \(Y\in\mathfrak n\). Associativity and the
group laws follow from this faithful action. The order is the number of
mixed-matrix residue strings. \(\square\)

No assumption that \(1\in\mathfrak n\) was used: the identity in
\(1+2X\) is a rational endomorphism, whereas the correction \(X\)
belongs to \(\mathfrak n\).

An element of \(\mathcal G^{(\kappa)}\) is encoded by exactly
\(d^2(\kappa-1)\) bits. Products use modular matrix multiplication.
Inverses can use the preceding finite series, whose mixed terms are
\(x(Gx)^{j-1}\). Their bit cost is polynomial in \(d,\kappa\) and the
bit length of \(G\), with reductions modulo \(M\) throughout. This
encoding does not enumerate the group, whose order is exponential in its
encoding length.

For precision about the action register, in dual-basis coordinates

\[
L^\#/2^\kappa L\cong\mathbb Z^d/(2^\kappa G\mathbb Z^d),\qquad
u\longmapsto(1+2Gx)u.                                    \tag{12}
\]

Smith normal form of \(G\) gives a product of cyclic groups of orders
\(2^\kappa s_i\), where \(s_i\) are its positive Smith invariants. The
order of this action space is \(2^{\kappa d}\det G\). It need not be a
power of two: it is the \textbf{acting group} \(\mathcal G^{(\kappa)}\)
that is a two-group. Coordinate conversion, reduction, and the action in
(12) have polynomial binary cost. Preparing quantum states on such
registers, with clean workspace and a quantified approximation error, is
an additional circuit obligation.

Define a descending filtration

\[
\mathcal G_i=\{x\in\mathcal G^{(\kappa)}:x\equiv0\pmod{2^i}\},
\qquad 0\leq i\leq\kappa-1.                               \tag{13}
\]

Thus \(\mathcal G_0=\mathcal G^{(\kappa)}\) and
\(\mathcal G_{\kappa-1}=\{0\}\). The superscript on the ambient group
records its modulus parameter.

\textbf{Proposition 6.} Every \(\mathcal G_i\) is normal, its left and
right cosets agree with additive cosets, and

\[
\mathcal G_i/\mathcal G_{i+1}\cong\mathbb F_2^{d\times d}
\quad(0\leq i\leq\kappa-2).
\]

This quotient is central in \(\mathcal G^{(\kappa)}/\mathcal G_{i+1}\).

\textbf{Proof.} For \(z\in\mathcal G_i\),

\[
x*z=x+(1+2xG)z,\qquad z*x=x+z(1+2Gx).
\]

Both matrices multiplying \(z\) are invertible modulo \(M\): they are
the identity plus an even matrix, so again have finite geometric-series
inverses. They permute the matrices divisible by \(2^i\). Hence

\[
x*\mathcal G_i=x+\mathcal G_i=\mathcal G_i*x.
\]

The group law and inverses preserve divisibility by \(2^i\), giving the
subgroup and normality claims. The extra terms \(2xGz\) and \(2zGx\) are
divisible by \(2^{i+1}\). Thus \(x*z\) and \(z*x\) agree with \(x+z\)
modulo \(\mathcal G_{i+1}\). On the \(i\)-th layer the law is addition,
and \(z\mapsto2^i z\) identifies the binary matrix space with that
layer. \(\square\)

Each layer is therefore a vector space on which elementary binary linear
algebra is available. The difficulty is acquiring the correct hidden
subspace and its lifts, not writing these ambient layers.

\section{7. The hidden subgroup and the interface to the quantum
chapter}\label{the-hidden-subgroup-and-the-interface-to-the-quantum-chapter}

Inside (11) define

\[
H_\kappa=\{-p\pmod {2^{\kappa-1}}:p\in\mathcal B(L)\},       \tag{14}
\]

where the residue uses the mixed matrix of \(p\). Under the faithful
action, the class \(-p\) acts as the isometry \(1-2p\).

\textbf{Proposition 7.} The subgroup \(H_\kappa\) consists exactly of
those elements of \(\mathcal G^{(\kappa)}\) whose action on
\(L^\#/2^\kappa L\) is induced by an isometry of \(L\). It is elementary
abelian, isomorphic to \(\mathcal H(L)\), and generated by at most \(d\)
elements. Its reduction modulo two is injective:

\[
H_\kappa\cap\mathcal G_1=\{0\}.                           \tag{15}
\]

\textbf{Proof.} If \(h\in O(L)\) induces the same quotient action as
\(1+2X\), then

\[
(h-1-2X)L^\#\subseteq2^\kappa L.
\]

Consequently \(h-1\in2\mathfrak n\), so Proposition 2 gives \(h=1-2p\)
with \(p\in\mathcal B(L)\). Equality of the quotient actions says
exactly that \(x\equiv-p\pmod {2^{\kappa-1}}\). The converse follows
directly from (14).

Equation (6) makes the map from \(\mathcal H(L)\) to \(H_\kappa\) a
homomorphism. If the class of \(-p\) lies in \(\mathcal G_1\), all
entries of its actual mixed matrix are even. Then \(p\in2\mathfrak n\),
and \(1-2p\in1+4\mathfrak n\). Equation (5) forces \(p=0\), proving (15)
and injectivity. Finally every projection is a sum of its distinct
atoms, and the corresponding involution is the product of their
reflections. There are at most \(d\) atoms. \(\square\)

Thus the reduction of \(H_\kappa\) is a binary linear subspace of
\(\mathbb F_2^{d\times d}\), of dimension at most \(d\); every member
has exactly one lift in \(H_\kappa\). These are structural facts, not an
algorithm for finding that subspace. In particular, enumerating the
ambient binary matrix space would cost \(2^{d^2}\), and is not part of
the intended algorithm.

The rank-one case makes the distinction between the hidden group and all
lattice isometries transparent. Let \(L=\mathbb Z e\),
\(b(e,e)=g\geq1\). Then \(e=g e^*\), and a mixed integer \(x\) acts by
\(1+2gx\). The automorphism \(-1\) has the required congruence exactly
when \(x=-1/g\) is integral, namely when \(g=1\). Therefore
\(O(L)=\{\pm1\}\) for every \(g\), whereas \(H_\kappa\) is nontrivial
only for \(g=1\). The hidden group selects the unimodular structure
rather than arbitrary lattice symmetry.

The next chapter has the following precise task. From the written
integral Gram matrix and suitably short independent dual vectors,
construct finite quantum states whose translates by
\(\mathcal G^{(\kappa)}\) agree on cosets of \(H_\kappa\) and are
orthogonal on distinct cosets; then acquire generators and their unique
lifts through the central filtration, with explicit gate, register,
approximation, and joint-failure bounds. The centered lifting in §4
converts correct generators to exact projections. Exact tests make every
accepted projection valid, including on a failed quantum run.
Completeness with high probability then implies complete atom extraction
and, by §5, retention of every protected marked line. This chapter
proves the classical implications and the group encoding only; the
stated state construction, hidden-subgroup algorithm, and short-dual
acquisition remain obligations of that next chapter.

\section{Sources and review scope}\label{sources-and-review-scope}

The lattice decomposition and finite two-group follow Propositions
2.1--2.3, Definition 2.4 and Lemma 2.5 of
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{\emph{Galactic
quasi-polynomial quantum algorithms for integral and module lattices}}.
Section 5.2 of that paper uses the projection to lift a vector back to
the lattice.

The arguments for marked lines and products are given above. They also
appear in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/PRODUCT_SMALL_MARKED_LINES_AND_DIRECT_ORIGINAL_WORD_RECOVERY.md}{Product-small
marked lines and direct original-word recovery} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/INTEGRAL_VALUE_METRICS_AND_PART_ONE_UNIMODULAR_TENSOR_SECTIONS.md}{Integral
value metrics and Part One unimodular tensor sections}.

\chapter{3. Finite circuits, Gaussian amplitudes, and the lattice class
state}\label{finite-circuits-gaussian-amplitudes-and-the-lattice-class-state}

\textbf{WORKING MANUSCRIPT CHAPTER --- 10 December 2026.} This chapter
constructs the actual class-state interface used by the integral-lattice
decoder. Its mathematical state construction, normalization, and error
estimates are proved below. It does not yet give the subgroup-conversion
and generator-recovery algorithm, the acquisition of the short dual
input, or unrestricted shortest-vector coverage.

The preceding chapter is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLASSICAL_FOUNDATIONS.md}{Integral
lattices, Boolean projections, and the finite group behind the decoder}.
We recall its notation when needed. Parameter bit bounds use base-two
logarithms; \(\ln\) denotes the natural logarithm. Lengths refer to the
specified Euclidean metric. Our Gaussian convention is \[
 \rho_s(x)=e^{-\pi\|x\|^2/s^2},\qquad
 \rho_s(S)=\sum_{x\in S}\rho_s(x),\qquad
 D_{L,s,c}(x)=\frac{\rho_s(x-c)}{\rho_s(L-c)}\quad(x\in L).
 \tag{1}
\] The amplitude associated with this probability is its positive square
root, not \(\rho_s(x-c)\) itself.

\section{1. What a finite circuit has to
implement}\label{what-a-finite-circuit-has-to-implement}

A register with \(b\) qubits has the computational basis indexed by
\(b\)-bit strings. A quantum state is a unit vector; computational-basis
measurement returns a label with probability equal to the squared
absolute value of its amplitude. A unitary circuit is a product of gates
on bounded numbers of qubits. We fix a finite universal gate set closed
under inverses, containing reversible Boolean gates, Hadamards, and
their necessary bounded controls. No operation is supplied by quantum
random access to a classical table.

A family is uniform here when a classical algorithm, given the written
size and precision parameters, writes its gates in polynomial time per
gate. Input integers and rational matrices occupy fixed-length registers
used as controls. Branches, list lengths and work-register sizes are
bounded in advance from those parameters; unused entries are padded.
This permits coherent execution on superpositions of inputs of the
prescribed length.

Three circuit facts will be used.

\textbf{Reversible arithmetic.} A deterministic \(T\)-step bit
computation has a reversible simulation with polynomial overhead. Record
its successive Boolean gate outputs, copy the answer, and reverse the
computation to erase the history. It implements \[
 |x\rangle|0\rangle|0\rangle\longmapsto
 |x\rangle|F(x)\rangle|0\rangle.
\] If \(F\) is a bijection with an efficiently computable inverse,
compute \(F(x)\), recover and subtract \(x\) using \(F^{-1}\), and swap
registers. Integer normal forms, rational linear algebra, comparisons,
modular arithmetic and sorting below are used this way.

\textbf{Numerically specified rotations.} A one-qubit rotation or phase
specified to \(j\) binary angle bits can be approximated to operator
error \(\delta\) with \(\operatorname{poly}(j,\log(1/\delta))\) gates.
We use the standard constructive finite-gate approximation theorem for
one-qubit unitaries for this compilation step. Its controlled
implementation must preserve relative phases. For one angle bit, express
the operation as \(UXU^{-1}X\), with \(X\) a controlled NOT and \(U\) a
half-angle rotation, or a phase on an auxiliary qubit. An arbitrary
global phase in an approximation to \(U\) cancels against its inverse.
Apply this construction to the angle bits. Angles, square roots and
exponentials are computed to the required binary precision, used, and
uncomputed. This general compilation theorem is explicitly a standard
circuit foundation; it is not reproved here.

\textbf{Error bookkeeping.} A sequence of unitary or isometric steps
with errors \(\delta_i\), uniformly on their intended input subspaces,
has total error at most \(\sum_i\delta_i\), by telescoping. The same
holds for controlled steps when the bound is uniform in every control
value. Unit vectors within \(\delta\) have measurement distributions
within statistical distance \(\delta\). For a basis measurement this
follows by Cauchy--Schwarz on \(\sum_j\big||a_j|^2-|b_j|^2\big|\); for a
general measurement include its implementing isometry first.

These facts provide no Gaussian or subgroup oracle. Below we specify the
arithmetic and rotations for the states actually used. Infinite sums
such as \(\sum_{x\in L}\sqrt{D(x)}|x\rangle\) are sometimes reference
vectors in a countable Hilbert space. Actual registers represent finite
label sets, with the norm of the omitted part charged as error. The
class state in (9), unlike the untruncated Gaussian, is itself finite.

\section{2. Gaussian estimates with the normalizers
retained}\label{gaussian-estimates-with-the-normalizers-retained}

These estimates hold for Euclidean lattices without an integral-metric
hypothesis. Let \(L\) be a full-rank lattice in its Euclidean real span
\(V\), of dimension \(r\), with dual \(L^*\) and covolume \(\det L\).
Every center \(c\) in this section belongs to \(V\).

\textbf{Lemma 1 (Gaussian mass).} For \(s>0\) and \(c\in V\), \[
 \rho_s(L+c)=\frac{s^r}{\det L}
 \sum_{y\in L^*}e^{-\pi s^2\|y\|^2}e^{2\pi i\langle y,c\rangle}.
 \tag{2}
\] Consequently \(\rho_s(L+c)\leq\rho_s(L)\),
\(\rho_s(L)\geq s^r/\det L\), and, with
\(\delta=\rho_{1/s}(L^*\setminus\{0\})\), \[
 \frac{1-\delta}{1+\delta}\rho_s(L)
 \leq\rho_s(L+c)\leq\rho_s(L).
\]

\textbf{Proof.} Periodize \(e^{-\pi\|x\|^2/s^2}\) over \(L\). Its
Fourier coefficients on a fundamental domain are its Euclidean Fourier
transform at \(L^*\), divided by \(\det L\). The one-dimensional
Gaussian integral and multiplication in orthonormal coordinates give
that transform as \(s^r e^{-\pi s^2\|y\|^2}\). Absolute convergence
permits the Fourier expansion and evaluation at \(c\), giving (2). The
triangle inequality bounds the sum by its value at zero. The
zero-frequency term and the total \(\delta\) of the other absolute
values give the lower bounds. \(\square\)

For \(t\geq1\), \[
 2\sum_{\ell\geq1}e^{-\pi t^2\ell^2}
 \leq\frac{2e^{-\pi t^2}}{1-e^{-3\pi}}
 <2.01e^{-\pi t^2},                                      \tag{3}
\] since \(\ell^2-1\geq3(\ell-1)\). Thus, uniformly in real \(c\),
\((1-\theta)t\leq\rho_t(\mathbb Z+c)\leq(1+\theta)t\), where
\(\theta=2.01e^{-\pi t^2}\).

\textbf{Lemma 2 (quadratic tail).} Let \(A\ne0\) be positive
semidefinite and self-adjoint, \(x\geq0\), and \(Y\sim D_{L,s,c}\). Then
\[
 \Pr\!\left[
 \langle Y-c,A(Y-c)\rangle\geq
 \frac{s^2}{2\pi}
 \left(\sqrt{\operatorname{Tr}A}+\sqrt{2x\|A\|}\right)^2
 \right]
 \leq\frac{\rho_s(L)}{\rho_s(L-c)}e^{-x}.                  \tag{4}
\] The threshold can be increased to
\(s^2(\operatorname{Tr}A+2x\|A\|)/\pi\).

\textbf{Proof.} For \(0\leq u<1/\|A\|\), put \(T=(1-uA)^{-1/2}\). The
identity \(\rho_s(z)e^{\pi u\langle z,Az\rangle/s^2}=\rho_s(T^{-1}z)\)
and (2) imply \[
 \mathbb E e^{\pi u\langle Y-c,A(Y-c)\rangle/s^2}
 \leq\det(T)\frac{\rho_s(L)}{\rho_s(L-c)}.
\] The dual of \(T^{-1}L\) is \(TL^*\), whose vectors are no shorter, so
its centered dual Gaussian mass is no larger. Write \(a=\|A\|\),
\(\tau=\operatorname{Tr}A\). The inequality \(-\log(1-v)\leq v/(1-v)\)
gives \(\log\det T\leq u\tau/[2(1-ua)]\). For \(x>0\), set
\(\vartheta=\sqrt\tau+\sqrt{2xa}\) and \(u=\sqrt{2x/a}/\vartheta\).
Markov's inequality has exponent at most \[
 \frac{u\tau}{2(1-ua)}-\frac{u\vartheta^2}{2}=-x.
\] The case \(x=0\) is immediate. Finally \((a+b)^2\leq2a^2+2b^2\) gives
the weaker threshold. \(\square\)

\textbf{Lemma 3 (dual and subspace mass).} If \(L\) has a basis whose
Gram--Schmidt lengths are at most \(R_1\), and \(s\geq R_1\), then \[
 \rho_{1/s}(L^*)\leq
 \left(1+2.01e^{-\pi s^2/R_1^2}\right)^r.                 \tag{5}
\] For every proper real subspace \(E\), \[
 D_{L,s}(L\cap E)\leq\tfrac12\rho_{2/s}(L^*).              \tag{6}
\]

\textbf{Proof.} For a basis \(v_i\), write
\(\sum_i z_i v_i=\sum_i(z_i+c_i)\widetilde v_i\), where \(c_i\) depends
only on \(z_{i+1},\ldots,z_r\), and put \(s_i=s/\|\widetilde v_i\|\).
Sum over \(z_1\), then \(z_2\), and so on. Equations (2)--(3) bound each
shifted sum by \(s_i(1+2.01e^{-\pi s^2/R_1^2})\). Since
\(\prod_i s_i=s^r/\det L\), another application of (2) proves (5).

For (6), choose a unit vector perpendicular to \(E\), and let \(T\)
double that direction and fix its orthogonal complement. It fixes \(E\),
has determinant two, and \(\|T^{-1}y\|\geq\|y\|/2\). Therefore \[
 \rho_s(L\cap E)\leq\rho_s(TL)
 =\frac{s^r}{2\det L}\rho_{1/s}(T^{-1}L^*)
 \leq\frac{s^r}{2\det L}\rho_{2/s}(L^*).
\] Divide by \(\rho_s(L)\geq s^r/\det L\). \(\square\)

The norms and widths in these statements use the same specified metric.
No covariance normalization or replacement of the original form is
implicit.

\section{3. Coherent Gaussian preparation from a short
basis}\label{coherent-gaussian-preparation-from-a-short-basis}

\textbf{Theorem 4 (finite Gaussian preparation).} Let \(v_1,\ldots,v_r\)
be a lattice basis with rational Gram. Suppose \(a^2,s^2>0\) are
rational, \[
 e^{-\pi a^2}\leq\frac1{24r},\qquad
 s\geq a\|\widetilde v_i\|\quad\text{for all }i,
\] and \(0<\varepsilon\leq1/2\). With total written input length at most
\(\beta\), a finite unitary circuit prepares, with clean work, a state
within \(5r e^{-\pi a^2}+\varepsilon\) of \[
 |\mathsf G_{L,s}\rangle=
 \sum_{z\in\mathbb Z^r}
 \sqrt{D_{L,s}\!\left(\sum_i z_i v_i\right)}\,|z\rangle.
 \tag{7}
\] Its construction and size are
\(\operatorname{poly}(\beta,a^2,\log(1/\varepsilon))\), with an absolute
exponent. The cost is polynomial in numerical \(a^2\), not only its bit
length.

\textbf{Exact conditional arithmetic.} Write
\(\sum_i z_i v_i=\sum_i(z_i+c_i)\widetilde v_i\) and
\(s_i=s/\|\widetilde v_i\|\geq a\), where \(c_i\) is a rational linear
function of the later coordinates. The hypothesis implies \(a\geq1\).
Choose \(k_i\geq0\) with \(s'_i=s_i/2^{k_i}\in[a,2a)\). Rational-square
comparisons compute \(k_i\), whose numerical value is polynomial in
\(\beta\).

Proceed for \(i=r,r-1,\ldots,1\). Compute \(c_i\), prepare \(u_i\)
uniformly on \(0,\ldots,2^{k_i}-1\) using Hadamards, and put
\(c'_i=(c_i+u_i)/2^{k_i}\). Ideally prepare the one-dimensional
distribution proportional to \(\rho_{s'_i}(y_i+c'_i)\), and pack
\(z_i=2^{k_i}y_i+u_i\). Packing is a bijection by Euclidean division, so
its old coordinates and the computed centers can be uncomputed exactly.

The ideal probabilities produced are \[
 p(z)=\frac{\rho_s(\sum_i z_i v_i)}
 {\prod_i2^{k_i}\rho_{s'_i}(\mathbb Z+c'_i)}.
\] This denominator depends on the suffix and residue; it is not
silently replaced by a constant. Put \(\theta=2.01e^{-\pi a^2}\), so
\(r\theta<1/10\). Each denominator factor lies between \((1-\theta)s_i\)
and \((1+\theta)s_i\). Hence the ratios of
\(p(z)/D_{L,s}(\sum_i z_iv_i)\) at two points differ by at most
\(\gamma=((1+\theta)/(1-\theta))^r\). Both probabilities sum to one, so
each ratio lies in \([\gamma^{-1},\gamma]\). The positive-amplitude
vector distance is therefore at most \[
 \sqrt\gamma-1\leq e^{1.1r\theta}-1
 \leq2r\theta<5r e^{-\pi a^2}.
\] This accounts for conditional normalization in (7).

\textbf{Finite truncation and rotations.} Set
\(\eta=\varepsilon/(32r)\), \(L_0=\lceil\log_2(16/\eta^2)\rceil\), and
take the least integer \(K\geq2\) satisfying \((K-2)^2\geq16a^2L_0\).
Retain only the \(2K\) integers \[
 -K<y_i+\lfloor c'_i\rfloor\leq K .
\] Outside them \(|y_i+c'_i|\geq K-1\). Lemma 2 at \(x=L_0\), with
\(s'_i<2a\) and the mass ratio from Lemma 1, bounds the omitted
conditional probability by \(2e^{-L_0}\leq\eta^2/8\). Indeed its
one-dimensional length threshold is less than \(4a\sqrt{L_0}<K-1\). The
normalized truncated state is within \(\eta\) of the full state.

Approximate the positive weights on these integers by rationals with
relative error at most \(\eta\). After normalization their probability
ratios lie between \((1-\eta)/(1+\eta)\) and its reciprocal, so the
positive-amplitude state changes by at most \(3\eta\). Truncation and
rational weights therefore cost at most \(4r\eta\leq\varepsilon/2\).

Prepare this finite distribution by a binary tree of partial sums. For
each prefix, rotate the next qubit using the ratio of the masses of its
two children; zero child masses are handled exactly. These masses and
angles are computed reversibly and uncomputed. There are
\(\lceil\log_2(2K)\rceil\) sequential rotations on a path. Computing
their partial sums may scan the \(2K\) weights; that polynomial cost is
included. Give all rotations total error at most \(\varepsilon/2\). The
uniform conditional error bounds and telescoping yield the additional
\(\varepsilon\) in (7).

\textbf{Heights and uniformity.} The numbers \(s_i^2,(s'_i)^2\) and
coefficients of \(c_i\) have polynomial bit length. Exponentially large
widths are handled by the \(k_i\) low bits, without enumerating
\(2^{k_i}\) residues. The number \(2K\) is polynomial in \(a^2\) and
\(\log(1/\varepsilon)\). On the retained interval the exponential's
exponent has polynomial magnitude, so relative approximation requires
only polynomially many bits. Binary-large center integer parts are
stored, not enumerated. The reverse recurrence for \(z_i\) has \(r\)
steps with rational coefficients of polynomial height, so all coordinate
registers need polynomially many bits. Bounds for these registers can be
chosen in advance.

The controlled rotations have the common phase convention of §1. Packing
and its inverse are exact. Reversible simulation and finite-gate
compilation thus give the claimed size and construction bounds, with no
input-dependent unknown phase left in the work. \(\square\)

A short independent set can replace the basis input when the lattice
itself is written. Given independent \(\chi_1,\ldots,\chi_r\in L\), use
integer kernels and normal forms to choose a basis \(v_i\) whose first
\(i\) vectors generate
\(L\cap\operatorname{span}_{\mathbb Q}(\chi_1,\ldots,\chi_i)\). In each
successive one-dimensional quotient, \(\chi_i\) is a nonzero integer
multiple of \(v_i\). Thus
\(\|\widetilde v_i\|\leq\|\widetilde\chi_i\|\leq\|\chi_i\|\). Size
reduction leaves these Gram--Schmidt lengths unchanged. The flag
operations, coordinate maps and resulting Gram have polynomial bit
length in the original data. The independent vectors are not assumed to
generate the lattice.

\section{4. The class state and its exact
stabilizer}\label{the-class-state-and-its-exact-stabilizer}

Let \(J\) be an integral rank-\(r\) lattice with written Gram \(G\).
Recall \[
 \mathcal G^{(\kappa)}
 =(\mathbb Z/2^{\kappa-1}\mathbb Z)^{r\times r},
 \qquad x*y=x+y+2xGy.
\] The mixed matrix \(x\) represents \(X:J^\#\to J\), acting by \(1+2X\)
on \(J^\#/2^\kappa J\). The subgroup \(H_\kappa\) consists of the
classes of mixed matrices \(-p\) for projections onto unimodular
summands. By the preceding chapter it is exactly the subgroup whose
quotient actions are induced by isometries of \(J\).

We need a canonical description of a spanning tuple
\(Y=(y_1,\ldots,y_\nu)\in(J^\#)^\nu\), \(\nu\geq r\). Write \(Y=EM\) in
a fixed dual basis. Row HNF gives the unique
\(U\in\operatorname{GL}_r(\mathbb Z)\) for which \(T=U^{-1}M\) is in row
HNF: positive pivots, increasing pivot positions, zeros before each
row's pivot, and entries above a pivot between zero and that pivot minus
one. Full row rank makes \(U\) unique. Set \(B_Y=EU\), \(T_Y=T\). Then
\[
 Y=B_YT_Y,\qquad B_Y\text{ is a basis of }J^\# .            \tag{8}
\] Conversely each such basis and full-row-rank HNF matrix gives a
spanning tuple. Both directions are polynomial-time integer
computations. The basis \(B_Y\) belongs to the entire dual lattice, not
necessarily to the subgroup generated by the tuple.

Choose \(s,s_*>0\) such that dual vectors of length at most \(s_*\)
span. Let \(\mathcal Y\) be the finite set of spanning \(\nu\)-tuples
whose individual lengths are at most \(s_*\). Put \[
 F(Y)=(B_Y\bmod2^\kappa J,\operatorname{Gram}(B_Y),T_Y),
\] and define \[
 Z=\sum_{Y\in\mathcal Y}\prod_{j=1}^{\nu}\rho_s(y_j),\qquad
 |\Theta\rangle=Z^{-1/2}
 \sum_{Y\in\mathcal Y}\prod_{j=1}^{\nu}\rho_s(y_j)^{1/2}|F(Y)\rangle .
 \tag{9}
\] The spanning assumption ensures \(Z>0\). Its value is not supplied by
a counting oracle.

The action \(\Delta(x)\) changes the first label by \(1+2X\) and leaves
its Gram and HNF components fixed. Quotient representatives can use
Smith or Hermite normal form of \(2^\kappa G\). Fix strings with invalid
first component, giving a permutation representation on the whole finite
register. The norm cutoff bounds coordinates, so all valid Gram and HNF
labels have polynomial height in the original data and the cutoff's bit
length.

\textbf{Proposition 5 (exact hiding).} The labels \(F(Y)\) for
\(Y\in\mathcal Y\) are distinct, the state (9) is normalized, and \[
 \langle\Theta,\Delta(x)\Theta\rangle=
 \begin{cases}1,&x\in H_\kappa,\\0,&x\notin H_\kappa.\end{cases}
 \tag{10}
\]

\textbf{Proof.} If a support label overlaps its translate, its bases
\(B,B'\) have the same Gram. The map \(hB=B'\) is therefore an isometry
of \(J^\#\), hence of \(J\). The congruence of their first labels says
that its quotient action is \(1+2X\), so \(x\in H_\kappa\). For \(x=0\),
\((h-1)J^\#\subseteq2^\kappa J\subseteq4J^\#\). Minkowski's lemma forces
\(h=1\), and then the bases, HNF matrices and tuples coincide. This
proves injectivity and normalization.

If \(x\notin H_\kappa\), the support sets are disjoint, proving the
zero. If \(x\in H_\kappa\), its isometry \(h\) sends \(Y\) to \(hY\),
preserving cutoff, rank and weight. Uniqueness in (8) sends \(B_Y\) to
\(hB_Y\) and leaves \(T_Y\) unchanged. Thus it permutes the summands
with unchanged positive amplitudes and fixes \(\Theta\). \(\square\)

The Gram label makes support overlap imply a genuine isometry; the HNF
label makes the tuple description canonical and injective. This is a
specific state with a computable action, not a generic hidden-subgroup
oracle.

\section{5. Preparing the class state without
postselection}\label{preparing-the-class-state-without-postselection}

The inputs are \(G\), independent \(\chi_1,\ldots,\chi_r\in J^\#\), and
rational \(R\geq2\) with \(\|\chi_i\|^2\leq R\). Choose integers \[
 d\geq9+4\ln r,\qquad 2^\kappa\geq2dR,\qquad
 \nu=4rd,\quad s^2=dR,\quad
 s_*^2=\tfrac13s^2(r+2d).                                 \tag{11}
\] The \(\chi_i\) lie inside the cutoff, so \(\Theta\) is defined.

\textbf{Theorem 6 (class-state preparation).} For
\(0<\varepsilon\leq1/2\), a finite unitary circuit prepares, with work
included in the error, a state within \[
 \sqrt{3(\nu+r+r\nu)e^{-d}}+\varepsilon                    \tag{12}
\] of \(|0\rangle\otimes|\Theta\rangle\). If \(G,\chi_i,R,\varepsilon\)
have total bit length at most \(\beta\), construction and size are
\(\operatorname{poly}(\beta,d,\kappa,\log(1/\varepsilon))\), with an
absolute exponent. There is no postselection or division by an unknown
tiny success probability.

\textbf{Sampling amplitudes.} Construct a basis of \(J^\#\) with
Gram--Schmidt lengths at most \(\sqrt R\), as after Theorem 4. Apply
that theorem with \(a^2=d\), \(s^2=dR\), and error \(\varepsilon/\nu\)
to each of \(\nu\) registers. The result is within
\(\varepsilon+5r\nu e^{-\pi d}\) of \[
 |\Psi\rangle=\sum_Y\sqrt{\mathsf P(Y)}|Y\rangle,\qquad
 \mathsf P(Y)=\prod_{j=1}^{\nu}D_{J^\#,s}(y_j).
\] All coordinate changes to the written dual basis are reversible. The
assumption \(e^{-\pi d}\leq1/(24r)\) follows from (11).

Compute \(F(Y)\) for tuples in \(\mathcal Y\); for others set
\(F(Y)=\star\), a reserved string. Membership in \(\mathcal Y\) uses
exact rank and rational norm comparisons. Define a recovery function
\(F'\) on all labels. For valid first component \(a=(a_1,\ldots,a_r)\)
and HNF-shaped last component \(T\), the class of \(y_j\) is
\(\sum_l a_lT_{lj}\). It determines each \(b(y_j,\chi_i)\) modulo
\(2^\kappa\), since \(b(2^\kappa J,\chi_i)\subseteq2^\kappa\mathbb Z\).
Take the representative \(\alpha_{ij}\in(-2^{\kappa-1},2^{\kappa-1}]\)
and solve \[
 b(y'_j,\chi_i)=\alpha_{ij}\qquad(1\leq i\leq r).
\] If every \(y'_j\) lies in \(J^\#\), return this tuple; otherwise
return zero. Return zero on \(\star\) and malformed strings. The
recovery does not need the Gram label.

Let \(\mathcal Y'\) consist of tuples with
\(|b(y_j,\chi_i)|<2^{\kappa-1}\) for all \(i,j\). For
\(Y\in\mathcal Y\cap\mathcal Y'\), centered lifting gives
\(F'(F(Y))=Y\). Compute \(F(Y)\) into a fresh register, then subtract
\(F'(F(Y))\) from the original tuple register. This is reversible
subtraction, not many-to-one erasure. On the ideal input it gives \[
 |\Xi\rangle=\sum_Y\sqrt{\mathsf P(Y)}
 |Y-F'(F(Y))\rangle|F(Y)\rangle .                          \tag{13}
\]

\textbf{Overlap and the unknown normalizer.} The amplitudes in (9) also
equal \(\sqrt{\mathsf P(Y)/\mathsf P(\mathcal Y)}\). Put
\(\delta=1-\mathsf P(\mathcal Y\cap\mathcal Y')\). All amplitudes in (9)
and (13) are nonnegative. The good recovered terms have zero first
register and the correct label, so \[
 \langle0,\Theta\mid\Xi\rangle
 \geq\frac{\mathsf P(\mathcal Y\cap\mathcal Y')}
 {\sqrt{\mathsf P(\mathcal Y)}}\geq1-\delta.
\] It follows that \(\|\Xi-|0,\Theta\rangle\|\leq\sqrt{2\delta}\). The
normalizer cancels from the bound. It is neither evaluated nor replaced
by a volume approximation.

\textbf{The three failure events.} A tuple member exceeds \(s_*\) with
probability at most \(e^{-d}\), by Lemma 2 with \(A=1\), \(x=d\), and
\(s^2(r+2d)/\pi\leq s_*^2\). Their total contribution is \(\nu e^{-d}\).

Next (5) at width \(s/2\) gives \[
 \rho_{2/s}(J)\leq(1+2.01e^{-\pi d/4})^r\leq3/2,
\] because (11) implies \(\pi d/4\geq7+\ln r\). Equation (6) therefore
bounds the probability of any fixed proper subspace by \(3/4\). Divide
the samples into \(r\) blocks of \(4d\). Unless the preceding span is
full, a block fails to increase it with conditional probability at most
\((3/4)^{4d}\leq e^{-d}\). If the final span is proper, some block had
this failure. The rank contribution is at most \(r e^{-d}\).

Finally apply (4) to \(A(y)=b(\chi_i,y)\chi_i\), whose trace and norm
are at most \(R\). For each pair \(i,j\), its length threshold is \[
 \frac{s\sqrt R}{\sqrt{2\pi}}(1+\sqrt{2d})
 =\frac{R\sqrt d}{\sqrt{2\pi}}(1+\sqrt{2d})
 <dR\leq2^{\kappa-1}.
\] Thus failure of any centered pairing contributes at most
\(r\nu e^{-d}\). We obtain \(\delta\leq(\nu+r+r\nu)e^{-d}\).

Including preparation error gives \[
 \sqrt{2(\nu+r+r\nu)e^{-d}}+5r\nu e^{-\pi d}+\varepsilon.
\] This is at most (12). To check the constants, divide the second term
by \(\sqrt{r\nu e^{-d}}\), obtaining \(10r\sqrt d\,e^{-(\pi-1/2)d}\).
Use \(r\leq e^{(d-9)/4}\), \(\sqrt d\leq e^{d/2}\), \(d\geq9\),
\(\pi>3\). The result is less than
\(10e^{-9/4}e^{-7d/4}\leq10e^{-18}<1/4<\sqrt3-\sqrt2\). Since
\(r\nu\leq\nu+r+r\nu\), (12) follows.

\textbf{Finite work and height.} In the written dual basis the \(i\)-th
coordinate of \(y\) is \(b(y,e_i)\), bounded by \(s_*\|e_i\|\) on the
cutoff. This has polynomial bit length. HNF transforms, Gram labels,
quotient representatives and exact linear recovery also have polynomial
heights. The finite Gaussian supports of Theorem 4 have polynomial
coordinate height even outside the cutoff. Fixed registers can therefore
accommodate all actual arithmetic and recovered tuples.

Complete the unitary on other bit strings by fixed reversible arithmetic
conventions. To compare with the countable Gaussian reference, embed the
actual registers in its label space and extend the same exact mapping to
the other reference labels. Only finite supported inputs are physically
computed. Every classical function on those registers has the stated
polynomial-time reversible implementation. Nonzero residual registers on
failed recovery are retained in (13); their norm contribution is already
in (12). No unpriced measurement removes them. \(\square\)

\section{6. The supplied interface and the remaining
obligations}\label{the-supplied-interface-and-the-remaining-obligations}

The ideal state (9) is finite and hides \(H_\kappa\) exactly. Theorem 6
prepares an approximation by an actual uniform circuit. The controlled
group action is concrete modular multiplication and quotient reduction
on its first register, fixing invalid labels. Preparations and inverses
have a consistent phase convention.

For a subsequent use of \(N\) independent copies, a sufficient budget is
vector error at most \(\eta/N\) per copy, giving at most \(\eta\) for
their tensor product. Parameters \(d,\kappa,\varepsilon\) must meet this
through (12), with the numerical \(d\) cost included. The next chapter
must determine the actual \(N\), construct subgroup conversion and
generator recovery along the central filtration, and prove their joint
success. No generic hidden-subgroup oracle, arbitrary-width Gaussian
sampler, normalized cold-shell state or unexplained quantum memory has
been used here.

The short independent dual frame is still an input. This chapter
constructs the Gaussian from it and pays its written height; later
integral decoding and iterative short-dual acquisition must provide it.
The classical marked-line implication remains conditional on a
product-small actual tag and an acquired integral metric covering a
desired word.

\section{Sources and review scope}\label{sources-and-review-scope-1}

The construction starts with the finite group in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLASSICAL_FOUNDATIONS.md}{preceding
chapter}. The Gaussian state and its tail estimates follow
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{§§3.1--3.2
and Appendix A.1--A.4 of the primary paper}. We use a wider
one-dimensional cutoff; the calculation above shows that it achieves the
same error in polynomial time. Section 1 states the finite-gate
compilation theorem used to implement the circuit.

\chapter{4. From lattice class states to generators of the hidden
two-group}\label{from-lattice-class-states-to-generators-of-the-hidden-two-group}

\textbf{WORKING MANUSCRIPT CHAPTER --- 10 December 2026.} This chapter
proves the subgroup-conversion and recovery step for the concrete finite
group and class state constructed in the preceding chapters. It gives
the circuits, copy counts, approximation budget and lifting proof. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_DECODER.md}{integral
decoder} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{short-dual
bootstrap} supply the subsequent steps; no unrestricted exact-SVP
coverage is claimed.

\section{1. The input is a state with a concrete
action}\label{the-input-is-a-state-with-a-concrete-action}

Let \(L\) be an integral lattice of rank \(r\geq1\), with written
integral Gram matrix \(G\). Fix \(\kappa\geq2\) and put \(k=\kappa-1\).
In the mixed matrix convention of the classical chapter, use the finite
group \[
 \Gamma=\operatorname{Mat}_r(\mathbb Z/2^k\mathbb Z),
 \qquad x*y=x+y+2xGy,\qquad
 \Gamma_i=2^i\operatorname{Mat}_r(\mathbb Z/2^k\mathbb Z)
 \quad(0\leq i\leq k).
 \tag{1}
\] Its identity is the zero matrix, not the identity matrix. Every
\(\Gamma_i\) is normal, \(\Gamma_k=\{0\}\), and
\(\Gamma_i/\Gamma_{i+1}\) is the additive binary matrix space, central
in \(\Gamma/\Gamma_{i+1}\). The hidden subgroup is \[
 H=\{-p\bmod 2^k:p\in\mathcal B(L)\}.
\] The classical chapter proves that \(H\) is elementary abelian,
generated by at most \(r\) elements, and \[
 H\cap\Gamma_1=\{0\}.
 \tag{2}
\] In particular reduction modulo two is injective on \(H\).

A \textbf{\(\Gamma\)-register} is a finite qubit register with a
specified unitary representation \(\Delta\) of \(\Gamma\). Its
controlled action is the circuit \[
 |g\rangle|\xi\rangle\longmapsto |g\rangle\Delta(g)|\xi\rangle.
\] A unit vector \(\Phi\) \textbf{hides} a subgroup \(K\leq\Gamma\) when
\[
 \langle\Phi,\Delta(g)\Phi\rangle=
 \begin{cases}1&g\in K,\\0&g\notin K.\end{cases}
 \tag{3}
\] For \(g\in K\), the value one implies \(\Delta(g)\Phi=\Phi\);
different left translates therefore give identical or orthogonal vectors
according to their \(K\)-cosets.

Here the input is the actual finite lattice class state \(\Theta\) of
the Gaussian chapter, which hides \(H\), together with its explicit
modular action. Let \(\mathrm{Prep}\) be a unitary circuit preparing a
vector within \(\varepsilon_1\) of \(\Theta\) with zero work qubits.
Work qubits are included in the register, with trivial group action when
appropriate. We do not assume an oracle deciding coset equality, an
arbitrary hidden-subgroup solver, or a Fourier transform over the
nonabelian group \(\Gamma\).

Write \[
 t=r^2,\qquad w=t+1,\qquad
 \mu=t+\left\lceil\log_2(16\kappa(r+1))\right\rceil .
 \tag{4}
\] Let \(Q\) bound the size of \(\mathrm{Prep}\), the controlled action
on the initial class-state register, modular group arithmetic, and
binary row reduction for matrices with at most \(\mu\) rows and \(w\)
columns. We may increase \(Q\) to bound the input/register lengths and
\(k\). All these are explicit finite circuits; the earlier Gaussian
chapter supplies the first one under its stated short-dual input.

\section{2. Removing one central layer
coherently}\label{removing-one-central-layer-coherently}

Identify binary matrices with \(\mathbb F_2^t\), with dot product given
by the sum of corresponding entries. Fix \(0\leq i<k\), and suppose
\(\Phi\) hides \(K=H\Gamma_{i+1}\). For \(\eta\in\mathbb F_2^t\), set \[
 P_\eta=2^{-t}\sum_{z\in\mathbb F_2^t}(-1)^{\eta\cdot z}\Delta(2^iz).
 \tag{5}
\] These operators need not be projections on the entire register. They
are projections on the subspace fixed by \(\Gamma_{i+1}\), which
contains \(\Phi\). Normality makes that subspace \(\Gamma\)-stable. On
it, the operators \(\Delta(2^iz)\) represent the elementary abelian
quotient \(\Gamma_i/\Gamma_{i+1}\), and commute with every
\(\Delta(g)\). Character orthogonality then proves that \(P_\eta\Phi\)
are mutually orthogonal and sum to \(\Phi\).

We need more than orthogonality. For \(g\in\Gamma\), \[
 \langle P_\eta\Phi,\Delta(g)P_\eta\Phi\rangle
 =
 \begin{cases}
 (-1)^{\eta\cdot v}\|P_\eta\Phi\|^2,
       &g\in K*2^iv,\quad v\in\mathbb F_2^t,\\
 0,&g\notin H\Gamma_i .
 \end{cases}
 \tag{6}
\] To prove this, use the projection and commutation properties to write
the left side as \[
 2^{-t}\sum_z(-1)^{\eta\cdot z}
       \langle\Phi,\Delta(g*2^iz)\Phi\rangle.
\] The only nonzero terms have \(g*2^iz\in K\), which is impossible
outside \(K\Gamma_i=H\Gamma_i\). Put \(S=\{z:2^iz\in K\}\), a binary
subspace. If \(g\in K*2^iv\), the nonzero indices form \(v+S\), so the
sum is \((-1)^{\eta\cdot v}2^{-t}\sum_{z\in S}(-1)^{\eta\cdot z}\). At
\(g=0,v=0\) the last expression is \(\|P_\eta\Phi\|^2\), proving (6).
Possible choices of \(v\) cause no ambiguity on a nonzero component.

Now take \(w=t+1\) states \(\Phi_j\), each hiding \(H\Gamma_{i+1}\), in
registers with their respective representations \(\Delta_j\). Perform
the following finite unitary computation.

\begin{enumerate}
\tightlist
\item
  On \(t\) fresh qubits for each \(j\), apply Hadamards, controlled
  \(\Delta_j(2^iz)\), and Hadamards again. The result on that factor is
  \(\sum_{\eta_j}|\eta_j\rangle P_{\eta_j}\Phi_j\).
\item
  Reversibly compute a deterministic nonzero vector
  \(y(\eta)\in\mathbb F_2^w\) satisfying \(\sum_j y_j\eta_j=0\). Such a
  vector always exists because \(w>t\). Binary row reduction and a fixed
  choice of a nonzero kernel basis vector suffice; no search through
  \(2^w\) vectors is used.
\end{enumerate}

Retain both the \(\eta\) and \(y\) registers. No measurement or
postselection is made. Give the combined register the action that fixes
these labels and applies \(\Delta_j(g)\) exactly to the factors with
\(y_j=1\): \[
 \Delta_{\mathrm{new}}(g)
  =\sum_y|y\rangle\langle y|\otimes
       \bigotimes_{j=1}^w \Delta_j(g)^{\,y_j}.
 \tag{7}
\] The exponent here means selecting identity or the stated operator; it
is not a power computation in \(\Gamma\). For each label this is a
representation, hence so is the whole controlled operator. Define it on
all computational labels, including labels of zero amplitude.

\textbf{Proposition 1.} The resulting unit vector hides \(H\Gamma_i\).

\textbf{Proof.} It is \[
 \Psi=\sum_{\eta_1,\ldots,\eta_w}
 |\eta_1,\ldots,\eta_w\rangle|y(\eta)\rangle
       \bigotimes_j P_{\eta_j}\Phi_j.
\] In its overlap with \(\Delta_{\mathrm{new}}(g)\Psi\), distinct label
tuples are orthogonal. For each tuple the overlap is the product of the
expressions in (6) on selected factors, and squared component norms on
the other factors. Outside \(H\Gamma_i\), at least one selected factor
is present, so the product vanishes. Inside that subgroup write
\(g\in H\Gamma_{i+1}*2^iv\). The selected signs multiply to
\((-1)^{(\sum_jy_j\eta_j)\cdot v}=1\). The remaining sum is
\(\sum_\eta\prod_j\|P_{\eta_j}\Phi_j\|^2
=\prod_j\|\Phi_j\|^2=1\). This is exactly (3). \(\square\)

For a one-dimensional central quotient the cancellation is easy to see.
With two character bits, select the first factor if its bit is zero, the
second if only its bit is zero, and both if both bits are one. The
chosen character sum is always zero. The general construction uses the
same cancellation in a \(t\)-dimensional character space.

\section{3. Recursive circuits and their
errors}\label{recursive-circuits-and-their-errors}

For \(1\leq i\leq k\), construct a preparation circuit \(U_i\) and a
controlled action on its output register. Start with
\(U_k=\mathrm{Prep}\), since \(H\Gamma_k=H\). Given \(U_{i+1}\), use it
on \(w\) disjoint registers and apply Proposition 1 to obtain \(U_i\).

Let \(\Psi_i\) denote the ideal output obtained by starting with exact
copies of \(\Theta\) and applying the same finite conversions. Then
\(\Psi_i\) hides \(H\Gamma_i\), and \[
 \#\mathrm{Prep}\text{ calls in }U_i=w^{k-i},
 \qquad
 \|U_i|0\rangle-\Psi_i\|\leq w^{k-i}\varepsilon_1.
 \tag{8}
\] Indeed replacing \(w\) unit input vectors by vectors within
\(\delta\) changes their tensor product by at most \(w\delta\), by
telescoping. The subsequent exact unitary does not increase this
distance. This proves the error recurrence without normalizing
individual character components or discarding a failed branch.

The new controlled action is also concrete. For each \(j\), reversibly
compute \(g\) or the identity \(0\) according to \(y_j\), call the
child's controlled action, and uncompute that temporary group element.
Its register still includes every character and kernel label created at
lower levels.

Let \(a_i,p_i\) bound the controlled-action and preparation sizes, and
let \(q=\operatorname{poly}(Q)\) pay for the elementary reversible
arithmetic at a level. Then \[
 a_i\leq w(a_{i+1}+q),\qquad
 p_i\leq w(p_{i+1}+a_{i+1}+q).
 \tag{9}
\] With \(a_k,p_k\leq q\), induction gives \[
 a_i\leq (k-i+1)w^{k-i}\operatorname{poly}(Q),\qquad
 p_i\leq (k-i+1)^2w^{k-i}\operatorname{poly}(Q).
 \tag{10}
\] Register lengths obey the same kind of bound. There is a complete
finite circuit at every level; the exponential factor in \(k-i\) is
displayed rather than hidden in a state-preparation primitive.

\section{4. Binary Fourier sampling with a nonhomomorphic label
map}\label{binary-fourier-sampling-with-a-nonhomomorphic-label-map}

Let \(\Phi\) hide a subgroup \(K\) in a \(\Gamma\)-register, and let
\(F:\mathbb F_2^a\to\Gamma\) be any efficiently computed map. Suppose a
binary subspace \(S\) satisfies \[
 F(v)^{-1}*F(v')\in K\quad\Longleftrightarrow\quad v+v'\in S.
 \tag{11}
\] There is no requirement that \(F\) be a homomorphism.

Prepare \(a\) uniform Hadamard qubits, compute and apply the controlled
action of \(F(v)\), uncompute the temporary group element, apply
Hadamards again, and measure only these \(a\) qubits. The outcome \(o\)
is uniformly distributed on \(S^{\perp}\). In fact the state before
measurement is \[
 \sum_o|o\rangle\,2^{-a}\sum_v(-1)^{o\cdot v}\Delta(F(v))\Phi,
\] so its outcome probability is \[
 4^{-a}\sum_{v,v'}(-1)^{o\cdot(v+v')}
  \langle\Phi,\Delta(F(v)^{-1}*F(v'))\Phi\rangle
 =2^{-a}\sum_{z\in S}(-1)^{o\cdot z}.
 \tag{12}
\] This is \(|S|/2^a\) on \(S^{\perp}\) and zero elsewhere. Only a binary
Hadamard transform appears.

If \(\operatorname{codim}S\leq d\), then
\(d+\lceil\log_2(1/\epsilon)\rceil\) independent samples span
\(S^{\perp}\) with probability at least \(1-\epsilon\). When
\(S^{\perp}=\{0\}\) this is immediate. Otherwise any proper span lies in a
hyperplane of \(S^{\perp}\). There are fewer than \(2^d\) such
hyperplanes, and a fixed one contains all \(s\) uniform samples with
probability \(2^{-s}\). The union bound proves the claim. Taking the
orthogonal nullspace of the sample rows recovers \(S\), using binary row
reduction.

This is the required form of the Simon sampling argument, proved
directly for arbitrary subspaces. It uses the supplied hiding state and
its actual controlled representation, rather than an unexplained oracle
returning a coset name.

\section{5. Recovering the unique
lifts}\label{recovering-the-unique-lifts}

We first find \(H\) modulo two, and then lift each of at most \(r\)
generators through the central filtration.

At the first stage use the state \(\Psi_1\), which hides \(H\Gamma_1\),
and the map \(F(z)=z\) from binary matrices to their standard
representatives in \(\Gamma\). Reduction modulo two identifies
\(\Gamma/\Gamma_1\) with \(\mathbb F_2^t\), so (11) holds for \[
 S_1=H\bmod2,\qquad \dim S_1\leq r.
 \tag{13}
\] The kernel has codimension at most \(t\).

For a lifting stage let \(2\leq i\leq k\) and suppose
\(g\in H\Gamma_{i-1}\). There is exactly one binary matrix \(z_g\) such
that \[
 g*2^{i-1}z_g\in H\Gamma_i.
 \tag{14}
\] For existence, write \(g=h*\gamma\) with
\(h\in H,\gamma\in\Gamma_{i-1}\); the class of \(\gamma\) on the binary
layer determines a cancelling \(z_g\). For uniqueness, observe \[
 H\Gamma_i\cap\Gamma_{i-1}=\Gamma_i,
 \tag{15}
\] because an \(h\) occurring in such an intersection lies in
\(H\cap\Gamma_{i-1}\subseteq H\cap\Gamma_1=\{0\}\). Two successful
corrections differ by an element of this intersection and hence give the
same binary matrix.

Set \(K=H\Gamma_i\) and define a map on one extra bit by \[
 F_g(a,z)=g^a*2^{i-1}z,\qquad
 g^0=0,\quad g^1=g .
 \tag{16}
\] Then (11) holds for the one-dimensional subspace \[
 S_g=\{(0,0),(1,z_g)\}\subseteq\mathbb F_2^{1+t}.
 \tag{17}
\] Indeed the layer \(\Gamma_{i-1}/\Gamma_i\) is central. Modulo
\(\Gamma_i\), the difference \(F_g(a,z)^{-1}*F_g(a',z')\) is
\(2^{i-1}(z+z')\) when \(a=a'\), and \(g^{\pm1}*2^{i-1}(z+z')\) when
\(a\ne a'\). Equations (14)--(15), with closure of \(K\) under inverses,
give the asserted two cases. The codimension of \(S_g\) is exactly
\(t\), including when \(g=0\).

The recovery algorithm has fixed-size lists and a fixed number of
samples.

\begin{enumerate}
\tightlist
\item
  Prepare \(\mu\) fresh outputs of \(U_1\), Fourier-sample with the
  first-stage map, and find the common orthogonal nullspace. Use a
  deterministic basis of that nullspace; retain its first \(r\) members
  if there are too many, and pad by zero if there are too few. Regard
  the resulting list \(L_1\) as \(r\) elements of \(\Gamma\).
\item
  For each \(i=2,\ldots,k\) and each \(g\in L_{i-1}\), prepare \(\mu\)
  fresh outputs of \(U_i\) and Fourier-sample with \(F_g\). If the
  orthogonal nullspace contains exactly one vector with leading bit one,
  call it \((1,z)\) and append \(g*2^{i-1}z\) to \(L_i\). Otherwise
  append \(0\).
\item
  Output the \(r\)-entry list \(L_k\).
\end{enumerate}

The test in the second step needs no enumeration: a binary subspace has
exactly one vector with leading bit one precisely when it is
one-dimensional and its nonzero basis vector has that bit. On a failed
run the algorithm remains defined and bounded in size. Its raw group
output need not lie in \(H\); exact projection certification in the
classical chapter is what later provides every-output lattice safety.

On a successful run, the first list lies in \(H\Gamma_1\) and its
nonzero residues form a basis of \(H\bmod2\). Equation (14) lifts the
list at each stage without changing any residue modulo two. At the end
all entries lie in \(H\Gamma_k=H\). Injectivity (2) shows that the
residues generate \(H\) if and only if their unique lifts do. Thus the
final list generates the entire hidden subgroup.

\section{6. Total copy count, success and finite
work}\label{total-copy-count-success-and-finite-work}

Put \[
 \mathcal N=2\mu w^{k-1}=2\mu w^{\kappa-2}.
 \tag{18}
\] This symbol counts preparation calls; it is unrelated to an original
lattice rank in a later tag application.

The number of leaf \(\mathrm{Prep}\) calls used by the recovery
algorithm is at most \[
 \mu w^{k-1}+r\mu\sum_{i=2}^k w^{k-i}
 \leq \mu w^{k-1}\left(1+\frac r{w-1}\right)
 \leq\mathcal N ,
 \tag{19}
\] since \(w-1=r^2\). This includes \(k=1\), when the sum is empty and
there are no lifting stages. Equations (9)--(10), the binary row
operations and the computation of (16) give total circuit size
\(\mathcal N\operatorname{poly}(Q)\); factors polynomial in \(k\) are
absorbed because \(k\leq Q\). All group registers have \(r^2k\) bits,
and their arithmetic reduces modulo \(2^k\) throughout.

In the ideal computation, the sample bound of §4 with
\(\epsilon=(16\kappa(r+1))^{-1}\) applies to every stage, conditional on
success at its predecessors. There are at most
\(1+r(k-1)\leq\kappa(r+1)\) sample groups. The probability of any
failure is therefore at most \(1/16\), without an unjustified
independence assumption between adaptively chosen lifting maps.

Approximate preparation changes this probability by at most
\(\mathcal N\varepsilon_1\). To see this precisely, the states \(U_i\)
depend on the stage but not on previous measured group elements.
Conceptually prepare all their disjoint registers first, and only then
perform the adaptive Fourier measurements. The total vector distance
from the product of their ideal hiding states is bounded by the sum in
(8), hence by (19) times \(\varepsilon_1\). The subsequent adaptive
computation is a fixed quantum channel once classical outcomes are
included in registers. Trace distance cannot increase under that
channel, and the change in any event probability is at most the initial
vector distance. Equivalently the same bound follows by replacing the
leaf preparations one at a time.

We have proved the following interface.

\textbf{Theorem 2.} From the actual class-state preparation circuit and
controlled modular action described in §1, the algorithm returns \(r\)
elements generating \(H\) with probability at least \[
 1-\frac1{16}-\mathcal N\varepsilon_1,
 \tag{20}
\] using at most \(\mathcal N\) preparations and
\(\mathcal N\operatorname{poly}(Q)\) gates. All loops, group encodings,
state conversions and classical sample processing are explicit. No
exponential group table or nonabelian Fourier transform is used.

For example, if the preceding Gaussian construction supplies
\(\varepsilon_1\leq1/(8\mathcal N)\), this probability is at least
\(13/16>3/4\). If the short-dual squared-length bound also satisfies
\(R<2^{\kappa-2}\), as it does under that Gaussian construction, exact
centered projection lifting and Boolean atom extraction give the
complete list of indecomposable unimodular summands on that event. On
every other event the exact tests still yield valid pairwise orthogonal
unimodular summands. Taking the largest list among repeated independent
runs is justified by the atom-count argument already proved in the
classical chapter, rather than by guessing which group output was
correct.

The class-state theorem supplies \[
 \varepsilon_1\leq
 \sqrt{3(\nu+r+r\nu)e^{-d}}+\varepsilon_{\mathrm G},
\] under its explicit Gaussian width, cutoff and short-dual hypotheses.
For the displayed \(3/4\) conclusion it suffices to make each of the two
terms at most \(1/(16\mathcal N)\). This is a concrete parameter
inequality, not permission to ignore the dependence of \(\mathcal N\) on
\(\kappa\). The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_DECODER.md}{budget/decoder
chapter} chooses \(d,\kappa,\nu\) simultaneously, and the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{Fourier/bootstrap
chapter} acquires the short dual frame. For \(\kappa=O(\log(rR))\), (4)
and (18) already show
\(\log\mathcal N=O(\log(rR)\log(2r)+\log\log(4rR))\). The remaining
input-height and advice bounds must come from that next construction;
this chapter does not assume that a suitable short frame was already
cheaply available from an arbitrary Gram.

\section{Sources and exact scope}\label{sources-and-exact-scope}

Section 4 of the
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
paper} derives subgroup recovery from its central-character projection.
Here the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLASSICAL_FOUNDATIONS.md}{group
construction} and the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/GAUSSIAN_CLASS_STATE.md}{Gaussian
class state} give the input to that projection. When the recursive
circuit needs a nonzero kernel vector, any deterministic choice
suffices. The cancellation argument above explains why. Sections
5.2--5.3 of the primary paper use the recovered generators to lift a
lattice vector.

\chapter{5. The summand circuit and the strict half-radius integral
decoder}\label{the-summand-circuit-and-the-strict-half-radius-integral-decoder}

\textbf{WORKING MANUSCRIPT CHAPTER --- 10 December 2026.} We now choose
the parameters of the preceding state-preparation and subgroup-recovery
chapters simultaneously. This gives a complete unimodular-summand
circuit \textbf{given short dual advice}. A concrete integral embedding
then yields an always-safe decoder for a rational target at distance
strictly less than one half. The next
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{Fourier/bootstrap
chapter} obtains that short advice from an arbitrary input Gram.

Throughout this chapter \(\log\) means \(\log_2\), while \(\ln\) is the
natural logarithm. A norm bound refers to length unless its square is
displayed.

\section{1. A simultaneous parameter
choice}\label{a-simultaneous-parameter-choice}

Let \(J\) be an integral lattice of rank \(r\geq1\), supplied with \(r\)
independent vectors \(\chi_i\in J^\#\) satisfying
\(\|\chi_i\|^2\leq R\), where \(R\geq2\) is rational. All coordinates
and Gram entries are written in binary; let \(\beta\) bound their total
height, the dimension and the height of \(R\). Use the following
parameters, in the displayed order: \[
\begin{aligned}
 \lambda&=\lceil\log(4rR)\rceil,& d&=16\lambda^2,\\
 \kappa&=\min\{a\in\mathbb Z:2^a\geq2dR\},&
 s^2&=dR,\\
 s_*^2&=\tfrac13s^2(r+2d),& \nu&=4rd,\\
 w&=r^2+1,& \mu&=r^2+\lceil\log(16\kappa(r+1))\rceil,\\
 \mathcal N&=2\mu w^{\kappa-2}.&&
\end{aligned}
\tag{1}
\] Square roots in Gaussian notation specify positive widths; their
squares and every arithmetic comparison in this table are rational. The
integer ceilings can be computed by exact rational comparisons. There is
no numerical real-root oracle in this parameter choice.

\textbf{Lemma 1.} These parameters satisfy \[
 d\geq9+4\ln r,\qquad 2^{\kappa-2}>R,\qquad
 \log\mathcal N\leq7\lambda^2,\qquad
 \sqrt{3(\nu+r+r\nu)e^{-d}}\leq\frac1{16\mathcal N}.
 \tag{2}
\]

\textbf{Proof.} Since \(R\geq2\), we have \(\lambda\geq3\),
\(\log r\leq\lambda-3\) and \(\log R\leq\lambda-2\). These give
\(16\lambda^2\geq9+4\ln r\) directly; for instance
\(\ln r\leq\log r\leq\lambda-3\). Also \(2^{\kappa-2}\geq dR/2>R\).

Minimality of \(\kappa\) gives \[
 \kappa\leq\log(4dR)\leq\lambda+2\log\lambda+4\leq4\lambda.
\] Here \(\log\lambda\leq2\lambda/3\) for \(\lambda\geq3\): the
inequality holds at three, and the derivative of its right side minus
its left side is positive thereafter. Consequently \[
 \log(16\kappa(r+1))\leq\lambda+\log\lambda+4.
\] It follows that
\(\mu\leq2^{2\lambda-6}+\lambda+\log\lambda+5\leq2^{2\lambda}\); the
last elementary inequality holds at integer \(\lambda=3\) and is
preserved when \(\lambda\) increases by one, since the exponential term
grows by a factor four. Moreover \(\log w\leq2\lambda-5\). Therefore \[
 \log\mathcal N
 \leq1+2\lambda+2\lambda(\lambda+2\log\lambda+2)
 =2\lambda^2+4\lambda\log\lambda+6\lambda+1
 \leq7\lambda^2.
\] For the last step use \(\log\lambda\leq2\lambda/3\) and
\(6\lambda+1\leq7\lambda^2/3\), valid for \(\lambda\geq3\).

Because \(\nu\geq r\geq1\), \(3(\nu+r+r\nu)\leq9r\nu=576r^2\lambda^2\).
The bounds \(\log576<10\), \(\log e>7/5\), and the preceding logarithmic
inequalities yield \[
 \log\!\left(3(\nu+r+r\nu)e^{-d}\right)
 \leq4+\tfrac{10}{3}\lambda-\tfrac{112}{5}\lambda^2
 \leq-8-14\lambda^2.
\] The last inequality follows from \(12+10\lambda/3\leq42\lambda^2/5\)
for \(\lambda\geq3\). For completeness, \(\log e>7/5\) follows from
\(e>1+1+1/2+1/6=8/3\) and \((8/3)^5>2^7\). Taking a square root gives at
most \(2^{-4-7\lambda^2}\), which is at most \(1/(16\mathcal N)\).
\(\square\)

Choose the finite Gaussian circuit accuracy
\(\varepsilon_{\mathrm G}=1/(16\mathcal N)\). The class-state chapter
then gives preparation error \(\varepsilon_1\leq1/(8\mathcal N)\). The
subgroup chapter recovers generators of \(H\) with probability at least
\(13/16>3/4\). The second inequality in (2) is exactly the bound needed
for centered projection lifting using the supplied dual frame.

All numerical parameters and \(\log\mathcal N\) have polynomial height
in \(\beta\). The Gaussian and reversible arithmetic circuits therefore
have per-copy size \(\operatorname{poly}(\beta)\), with an absolute
polynomial exponent. The total cost is
\(\mathcal N(r,R)\operatorname{poly}(\beta)\). The factor
\(\mathcal N\), including all copies, remains explicit.

A useful dimensional estimate will later control the decoder. If
\(r\leq m+1\) and \(R\leq145m^2\), then \[
 \mathcal N(r,R)\leq
 m^{\,4\log m+4\log\log(4m)}(4m)^C
 \tag{3}
\] for an absolute constant \(C\). Indeed \(\lambda=O(\log(4m))\),
\(\kappa-2\leq2\log m+2\log\log(4m)+O(1)\), \(\log w\leq2\log m+O(1)\),
and \(\log\mu=O(\log(4m))\). Multiplying the two bounds in the exponent
of \(w^{\kappa-2}\) gives (3), absorbing the remaining linear and
logarithmic terms into \(C\log(4m)\). This is a bound on the dimension
dependence; original bit height remains in a fixed polynomial factor.

\section{2. From a group output to always-valid
summands}\label{from-a-group-output-to-always-valid-summands}

For clarity we spell out the final classical stage in the same input
convention. Let \(x\in\Gamma\) be one of the \(r\) group elements
returned by the subgroup circuit, and let
\(X\in\operatorname{Hom}_{\mathbb Z}(J^\#,J)\) be the map represented by
any integer mixed-matrix lift of \(x\). For every pair \(i,j\), compute
the integer \(b(X\chi_i,\chi_j)\) modulo \(2^{\kappa-1}\). Let
\(n_{ij}\) be the centered representative of its negative in
\((-2^{\kappa-2},2^{\kappa-2}]\), and define the unique rational linear
map \(p\) by \[
 b(p\chi_i,\chi_j)=n_{ij}\quad\text{for every }i,j.
 \tag{4}
\] The \(\chi_i\) form a rational basis, so this is an exact rational
linear system.

Retain \(p\) only after testing \(p^2=p=p^{\dagger}\) and
\(pJ^\#\subseteq J\). These finite tests do not depend on quantum
correctness. If \(x\) is the class of \(-p_0\) for a genuine Boolean
projection, then \[
 |b(p_0\chi_i,\chi_j)|
 \leq\|\chi_i\|\|\chi_j\|\leq R<2^{\kappa-2},
\] so centered lifting gives exactly \(p=p_0\).

Refine the retained projections by their Boolean intersections and
differences, as proved in the classical chapter, to obtain pairwise
orthogonal nonzero projections. Return the corresponding lattices
\(pJ^\#\), each in an actual HNF basis and in a deterministic order. The
output consists of valid unimodular summands on \textbf{every} run. When
the group generators are correct, the retained projections generate the
entire Boolean algebra and refinement gives all its atoms, hence all
indecomposable unimodular summands.

This proves a uniform circuit with cost
\(\mathcal N(r,R)\operatorname{poly}(\beta)\), always-valid output, and
completeness probability at least \(3/4\). Lists and intermediate
operations can be padded to fixed lengths. The parameters depend on
\(r,R,\beta\), while the actual Gram and dual vectors are circuit
inputs. Matrix inversion, lattice containment and HNF have polynomial
written-bit cost.

To raise completeness to \(1-\epsilon\), repeat independently \[
 a=\left\lceil\tfrac12\log(1/\epsilon)\right\rceil
 \tag{5}
\] times and choose a list with the largest number of members. Each
output member is a sum of a nonempty set of Boolean atoms, and different
members use disjoint sets. Thus no list has more members than the full
atom list, and equality forces the full list itself. The chance that
every run is incomplete is at most \(4^{-a}\leq\epsilon\). This
amplification does not require recognizing a correct quantum group
output.

\section{3. A rational coset embedded in an integral
lattice}\label{a-rational-coset-embedded-in-an-integral-lattice}

Let \(\Lambda'\) be an integral lattice with bilinear form \(b\).
Suppose \(x_0\in\Lambda'^\#\), and choose a rational \(\vartheta>0\)
with \(b(x_0,x_0)+\vartheta\in\mathbb Z\). Extend the rational space by
an orthogonal vector \(e_0\) of squared norm \(\vartheta\), and define
\[
 J=\Lambda'\oplus\mathbb Z(x_0+e_0).
 \tag{6}
\] The displayed direct sum is an abelian-group statement. In the actual
basis consisting of a basis of \(\Lambda'\) followed by \(x_0+e_0\), the
Gram is integral: its mixed entries are \(b(y,x_0)\in\mathbb Z\), and
the last diagonal is integral by choice of \(\vartheta\).

The map \(x\mapsto x+e_0\) identifies \[
 \{x\in x_0+\Lambda':\|x\|^2=1-\vartheta\}
 \quad\text{with the unit vectors in }x_0+e_0+\Lambda'.
 \tag{7}
\] This is a fixed coset inside \(J\); not every unit vector of \(J\) is
asserted to have vertical coordinate one.

Short dual advice is transported explicitly. Suppose
\(\chi_i\in\Lambda'^\#\) are independent. Put \(\chi_0=e_0/\vartheta\),
choose an integer \(a_i\) nearest to \(b(\chi_i,x_0)\), and set \[
 \chi_i'=\chi_i+(a_i-b(\chi_i,x_0))\chi_0.
 \tag{8}
\] For \(y\in\Lambda'\) and \(a\in\mathbb Z\), \[
 b(\chi_0,y+a(x_0+e_0))=a,\qquad
 b(\chi_i',y+a(x_0+e_0))=b(\chi_i,y)+aa_i.
\] Thus these \(m+1\) vectors lie in \(J^\#\) and are independent.
Orthogonality gives \[
 \|\chi_0\|^2=1/\vartheta,\qquad
 \|\chi_i'\|^2\leq\|\chi_i\|^2+1/(4\vartheta).
 \tag{9}
\] This is the full advice cost of the extra dimension.

\section{4. Rounding a general target without changing the decoder's
metric}\label{rounding-a-general-target-without-changing-the-decoders-metric}

Fix a rational error bound \(0<\epsilon\leq1/2\). Let \(\Lambda\) be an
integral lattice of rank \(m\), with independent \(\chi_i\in\Lambda^\#\)
of lengths at most \(12m\), and let \(t\in\Lambda_{\mathbb Q}\) be
rational. We seek a residual \(z\in t+\Lambda\) with \(\|z\|<1/2\), in
the original metric \(b\). There is at most one: the difference of two
such residuals is a lattice vector of length less than one, while every
nonzero integral-lattice vector has squared norm at least one.

Reduce \(t\) modulo the submitted basis if desired; this leaves
\(t+\Lambda\) unchanged and can keep its coordinates in \([0,1)\). Set
\[
 q=\lceil48m^{3/2}\rceil.
 \tag{10}
\] This integer can be found by comparing integer squares, and is
polynomial in \(m\). Apply exact nearest-plane rounding in the basis
\(\chi_1/q,\ldots,\chi_m/q\). If \(\widetilde\chi_i\) are its unscaled
Gram--Schmidt vectors, the resulting point
\(t'\in q^{-1}\sum_i\mathbb Z\chi_i\) satisfies \[
 t-t'=q^{-1}\sum_i a_i\widetilde\chi_i,\quad |a_i|\leq1/2,
 \qquad
 \|t-t'\|\leq\frac{12m\sqrt m}{2q}\leq1/8.
 \tag{11}
\] This follows directly from the orthogonal expansion and
\(\|\widetilde\chi_i\|\leq\|\chi_i\|\). All dot products and
nearest-integer choices are exact rational operations.

Define the actual sublattice \[
 \Lambda'=\{y\in\Lambda:b(y,t')\in\mathbb Z\}.
 \tag{12}
\] Since \(qt'\in\Lambda^\#\), the map
\(y\mapsto b(y,t')\bmod\mathbb Z\) embeds \(\Lambda/\Lambda'\) in
\(q^{-1}\mathbb Z/\mathbb Z\). The quotient is cyclic of order dividing
\(q\). Integer normal forms acquire its kernel basis and a vector
\(v\in\Lambda\) whose residue generates it. Consequently the list \[
 x_j=t'-jv,\qquad 0\leq j<q
 \tag{13}
\] covers all cosets in \(t'+\Lambda\), allowing harmless repetitions if
the quotient order is smaller than \(q\).

For every \(j\), \(x_j\in\Lambda'^\#\): its pairing with \(\Lambda'\) is
integral by (12) and integrality of \(\Lambda\). Also
\(\Lambda^\#\subseteq\Lambda'^\#\), so the original advice vectors
remain dual vectors of this smaller lattice. Choose the unique
\(\vartheta_j\in[1/2,3/2)\) with \(\|x_j\|^2+\vartheta_j\in\mathbb Z\),
and form \(J_j\) by (6). Formula (8) supplies a full dual frame of
squared norms at most \[
 \max\{2,144m^2+1/2\}\leq145m^2.
 \tag{14}
\] Every auxiliary lattice is integral, has rank \(m+1\), and is given
in an actual basis. Normal forms, the centers, the rational
\(\vartheta_j\), Gram entries and transported dual coordinates have
polynomial height in the original written input. The number \(q\) is
polynomial; there is no quotient of unpriced cardinality.

\section{5. The strict half-radius
decoder}\label{the-strict-half-radius-decoder}

For each \(j<q\), run the summand circuit of §2 on \(J_j\), with
\(r=m+1\) and \(R=145m^2\), independently \(a\) times as in (5). Inspect
its rank-one summands. An actual generator of such a summand has squared
norm one. Test both signs and retain it only if its vertical coefficient
is exactly one, so it is \(x+e_0\) with \(x\in x_j+\Lambda'\). Compute
\[
 z=x+t-t',
 \tag{15}
\] and return the first candidate whose original squared norm is
strictly less than \(1/4\). If there is none, return ``none''. All tests
use exact rational arithmetic. Even a quantum failure cannot produce an
invalid accepted residual: its actual membership and original norm are
checked.

Suppose a true \(z\in t+\Lambda\) with \(\|z\|<1/2\) exists. Then
\(z_+=z+t'-t\in t'+\Lambda\) has length less than \(5/8\). For some
\(j\), it belongs to \(x_j+\Lambda'\). Since \(x_j\in\Lambda'^\#\),
\(\|z_+\|^2-\|x_j\|^2\) is an integer. Thus \(1-\|z_+\|^2\) differs from
\(\vartheta_j\) by an integer. But \[
 39/64<1-\|z_+\|^2\leq1,
\] and both quantities lie in \([1/2,3/2)\); they are equal. Equation
(7) makes \(z_++e_0\) a unit vector of \(J_j\). Its span is an
indecomposable rank-one unimodular summand, so each complete run returns
it. The chance that all \(a\) runs for this particular \(j\) omit it is
at most \(4^{-a}\leq\epsilon\). No union bound over all \(q\) cosets is
needed for recovering the unique desired residual; all their
computational costs are still charged.

\textbf{Theorem 3.} Given an integral rank-\(m\) lattice, a full
independent dual frame of lengths at most \(12m\), and a rational target
\(t\), there is a uniform circuit that always returns either ``none'' or
the unique residual \(z\in t+\Lambda\) of length strictly less than
\(1/2\). If that residual exists it is returned with probability at
least \(1-\epsilon\). Its size is \[
 \mathcal N(m+1,145m^2)\operatorname{poly}(\beta,\log(1/\epsilon)),
 \tag{16}
\] where \(\beta\) is the original written input height and the
polynomial exponent is absolute. Equivalently the corresponding nearby
lattice word is \(t-z\in\Lambda\).

The rational-target rounding and cyclic sublattice cover are part of the
circuit. They neither scale the original decoding radius nor change the
final norm test. The boundary \(\|z\|=1/2\) is intentionally excluded.
This theorem is not the later closed radius-one list theorem.

Uniformity follows because dimensions, sample counts and repetition
counts are fixed by the declared parameters. Targets and auxiliary
lattice data enter as input registers; all loops are padded to their
bounds. The advice is still supplied. The next task is to use the actual
decoder coherently inside the dual-Gaussian step and then acquire the
short dual frame from the original Gram, with its full width,
normalization and bootstrap budget.

\section{Sources and exact scope}\label{sources-and-exact-scope-1}

The integral embedding and the decoder follow
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{§§5.1--5.3
and 6.1--6.2 of the primary paper}. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLASSICAL_FOUNDATIONS.md}{lattice
decomposition},
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/GAUSSIAN_CLASS_STATE.md}{Gaussian
class state} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/SUBGROUP_RECOVERY.md}{subgroup
algorithm} supply their inputs. The parameter estimates above justify
rational target rounding and show that every required coset occurs on
the list. The next chapter constructs the short vectors the decoder
takes as advice.

\chapter{6. The finite Fourier step and acquisition of short dual
advice}\label{the-finite-fourier-step-and-acquisition-of-short-dual-advice}

\textbf{WORKING MANUSCRIPT CHAPTER --- 10 December 2026.} This chapter
closes the apparent circularity in the integral-lattice algorithm: the
decoder uses short dual vectors, but those vectors are acquired by
repeated Gaussian improvement on integer rescalings of the original
form. We prove the finite Fourier construction, its full
residual-register error estimate, the Gaussian sampling interface, and
the advice bootstrap. Together with the preceding chapters this supplies
the ordinary integral-lattice quantum algorithm used for unit-vector
extraction. It does not supply the separate one-minimum metric-coverage
premise needed for unrestricted SVP.

We retain \(\rho_s(x)=e^{-\pi\|x\|^2/s^2}\) and normalized discrete
Gaussians from the Gaussian chapter. Covolumes are denoted
\(\det\Lambda\), not confused with Gram determinants. All finite
arithmetic has written rational inputs and binary registers.

\section{1. Finite cosets, phases and the decoder
register}\label{finite-cosets-phases-and-the-decoder-register}

For this section let \(\Lambda\) be a rank-\(m\) Euclidean lattice with
rational Gram matrix for an inner product \(\langle\ ,\ \rangle\), and
let \(c\) be a rational point in its real span. Write \(\Lambda^*\) for
its dual in this metric. Let \(0<\epsilon\leq1/2\) be rational. Increase
a total input-height bound \(\beta\geq2\), if necessary, so that \[
 m\leq\beta,\quad \|e_i\|^2\leq2^\beta,\quad
 \epsilon\geq2^{-\beta},
\] and all Gram entries and numbers \(\langle c,e_i\rangle\) are
included.

Choose the least power of two satisfying \[
 M\geq 2^{\beta+6}(\beta+1),\qquad L=M^{-1}\Lambda.
 \tag{1}
\] This slightly larger fine-grid parameter simplifies the finite error
accounting. Its logarithm is \(O(\beta)\); we never enumerate its
\(M^m\) cosets. The coset \(z+\Lambda\), for \(z=M^{-1}\sum_i k_i e_i\),
is encoded by \(k_i\bmod M\).

Let \(C\) be a finite circuit which, on such a coset, outputs either
``none'' or an element of \(L\) with a polynomial-height coordinate
encoding. It may use measurements and leave arbitrary work. Replace it
by its deferred-measurement unitary \(C^{\circ}\), keeping every measured
outcome register. The coset input is retained and used only as control.
On that register, \[
 C^{\circ}|t\rangle|0\rangle
  =|t\rangle\sum_o |o\rangle|\xi_{t,o}\rangle .
 \tag{2}
\] For \(z\in L\), let \(P(z)=\|\xi_{z+\Lambda,z}\|^2\), the probability
that the decoder returns exactly \(z\).

The sampling circuit performs five concrete operations.

\begin{enumerate}
\tightlist
\item
  Prepare a finite approximation to \[
   \|f\|^{-1}\sum_{z\in L}f(z)|z\rangle,\qquad
   f(z)=\rho_{1/\sqrt2}(z)e^{2\pi i\langle c,z\rangle},
   \quad \|f\|^2=\rho_{1/2}(L).
   \tag{3}
  \] Prepare the Gaussian first and then compute, apply and uncompute
  its phase.
\item
  Compute \(z+\Lambda\) in a second register by reducing the \(m\)
  coordinates modulo \(M\).
\item
  Apply \(C^{\circ}\) to that register, subtract its output from the first
  register unless the output is ``none'', and apply \((C^{\circ})^{-1}\).
\item
  Apply the Fourier transform on \((\mathbb Z/M)^m\) to the coset
  register, with kernel \(M^{-m/2}e^{-2\pi i k\cdot j/M}\).
\item
  Replace \(j\) by the unique \(y\in\Lambda^*\) satisfying \[
   \langle y,e_i\rangle\equiv j_i\pmod M,\qquad
   \langle y-c,e_i\rangle\in(-M/2,M/2].
   \tag{4}
  \] This is exact rational centered reduction of the dual integer
  labels.
\end{enumerate}

The first register is not measured or discarded in step 3. Its residual
and all decoder work remain in the final state. The proof will bound
their joint contribution; no success-probability normalization is
assumed.

Here are finite implementation details for step 1. In the basis
\(e_i/M\), the Gram--Schmidt lengths are at most \(2^{\beta/2}/M\). For
width \(1/2\), the Gaussian preparation theorem of the earlier chapter
applies with \(a^2=4(\beta+1)\), since \(a\,2^{\beta/2}/M\leq1/2\). Its
intrinsic error is \(5m e^{-4\pi(\beta+1)}\leq\epsilon/128\); using
\(\pi>3\), \(e>2\) reduces this to an immediate inequality in powers of
two. Give that preparation an additional error \(\epsilon/128\), so its
total is at most \(\epsilon/64\). Assign the center phase and the
Fourier transform error at most \(\epsilon/64\) each.

Because \(M\) is a power of two, its Fourier transform is a circuit of
Hadamards and controlled binary-angle rotations, with \(O(m(\log M)^2)\)
elementary rotation positions. The earlier phase-consistent compiler and
telescoping error bound apply after assigning the total tolerance across
these positions. Gaussian cutoff coordinates, the centered dual labels
in (4), and all phase arithmetic have polynomial bit height. Choose the
signed first-register range large enough for every supported \(z\) minus
every possible finite decoder output. There is then no unintended
wraparound in the subtraction. The whole construction uses \(C^{\circ}\),
its inverse, and \(\operatorname{poly}(\beta)\) additional gates; the
description is constructed with polynomial overhead per gate of \(C\).

\section{2. Why subtracting and uncomputing actually
works}\label{why-subtracting-and-uncomputing-actually-works}

Define two measured errors: \[
 \delta_C=\frac{\sum_{z\in L}(1-P(z))\rho_{1/2}(z)}
                     {\rho_{1/2}(L)},\qquad
 \delta_\Lambda=\rho_1(\Lambda\setminus\{0\}).
 \tag{5}
\] Assume \(\delta_C\leq1/2\) and \(\delta_\Lambda\leq1/3\).

For the mathematical comparison, extend the finite first register to the
countable basis \(|z\rangle\), \(z\in L\), and extend subtraction by
each decoder output to the corresponding translation. Only finite
supported vectors are physically computed. With ideal input (3), the
exact vector after step 3 is \[
 \Upsilon=\|f\|^{-1}\sum_{z\in L}
 f(z)(C^{\circ})^{-1}\mathrm{Sub}\,C^{\circ}
       |z\rangle|z+\Lambda\rangle|0\rangle .
 \tag{6}
\] The inner product of the summand's last two operations with
\(|0\rangle|z+\Lambda\rangle|0\rangle\) is \(a(z)\), where \[
 a(z)=P(z)\ (z\ne0),\qquad P(0)\leq a(0)\leq1.
 \tag{7}
\] Indeed before uncomputation the zero-residual overlap is the squared
norm of the decoder branch whose output is \(z\). For \(z=0\), a
``none'' output also leaves zero residual. No assumption about the work
state's phase or cleanliness is needed; applying the exact inverse is
what turns this overlap into a probability.

Let the unnormalized coset vector be \[
 F=\sum_{z\in L}f(z)|z+\Lambda\rangle.
\] Cross terms between \(z\) and \(z+v\), \(v\in\Lambda\), are
controlled by \[
 \sum_{z\in L}|f(z)f(z+v)|
 =\rho_1(v)\rho_{1/2}(L+v/2)
 \leq\rho_1(v)\|f\|^2.
 \tag{8}
\] The identity follows by completing the square; the inequality is the
shifted Gaussian-mass bound proved earlier by Poisson summation. Thus \[
 (1-\delta_\Lambda)\|f\|^2\leq\|F\|^2
 \leq(1+\delta_\Lambda)\|f\|^2.
 \tag{9}
\] In particular \(F\ne0\), with an explicit normalizer.

The overlap with \(|0\rangle(F/\|F\|)|0\rangle\) in its first argument
and \(\Upsilon\) in its second is \[
 \frac{1}{\|F\|\,\|f\|}
 \sum_{\substack{z\in L\\v\in\Lambda}}\overline{f(z+v)}\,a(z)f(z).
\] The complex conjugation is essential; only the subsequent absolute
bound discards phase information. Its diagonal contribution is at least
\((1-\delta_C)\|f\|/\|F\|\), by (7). The absolute sum of its
off-diagonal contributions is at most \(\delta_\Lambda\|f\|/\|F\|\), by
(8) and \(0\leq a(z)\leq1\). Since \(1-\delta_C-\delta_\Lambda\geq0\),
its real part is at least \[
 \frac{1-\delta_C-\delta_\Lambda}{\sqrt{1+\delta_\Lambda}}
 \geq(1-\delta_C-\delta_\Lambda)(1-\delta_\Lambda/2)
 \geq1-\delta_C-\tfrac32\delta_\Lambda.
\] The vector distance is therefore at most \[
 \sqrt{2\delta_C+3\delta_\Lambda}.
 \tag{10}
\] This estimate concerns the complete pure state, including the
residual and all ancillas. It is not a postselected fidelity statement.

\section{3. The finite Fourier output and its
normalization}\label{the-finite-fourier-output-and-its-normalization}

Let \(Q\) be the representative set specified by (4), and put
\(g(y)=\rho_{\sqrt2}(y-c)\). For a Fourier output label corresponding to
\(y\), the coefficient in the transform of \(F\) is \[
 M^{-m/2}\sum_{z\in L}
   \rho_{1/\sqrt2}(z)e^{2\pi i\langle c-y,z\rangle}
 =\frac{(M/2)^{m/2}}{\det\Lambda}
       \sum_{y'\in y+M\Lambda^*}g(y').
 \tag{11}
\] This is Poisson summation for \(L\), whose dual is \(M\Lambda^*\).
The prefactor is positive and cancels when the vector is normalized. The
output after step 5 is consequently the normalization of \[
 \Phi'=\sum_{y\in Q}\left(\sum_{y'\in y+M\Lambda^*}g(y')\right)|y\rangle.
\] The desired Gaussian amplitude vector is \[
 \Phi=\sum_{y\in\Lambda^*}g(y)|y\rangle,\qquad
 \|\Phi\|^2=\rho_1(\Lambda^*-c).
 \tag{12}
\] Thus \(\Phi/\|\Phi\|\) has squared amplitudes exactly
\(D_{\Lambda^*,1,c}\).

Write \(\delta'=\sum_{y\notin Q}g(y)\). Folding an outside coefficient
into its representative changes the sum of absolute coefficients by at
most twice that coefficient, so \(\|\Phi'-\Phi\|\leq2\delta'\). For
nonzero vectors, normalization changes distance by at most twice the
unnormalized distance divided by \(\|\Phi\|\); hence \[
 \left\|\frac{\Phi'}{\|\Phi'\|}-\frac{\Phi}{\|\Phi\|}\right\|
 \leq\frac{4\delta'}{\|\Phi\|}.
 \tag{13}
\]

We verify a finite bound rather than pass to an infinite-grid limit. Put
\(x=9\beta^2\). If \(y\notin Q\), then
\(|\langle y-c,e_i\rangle|\geq M/2\) for some \(i\). Equation (1)
ensures \[
 M^2/4\geq(2/\pi)(1+2x)\|e_i\|^2.
\] Apply the earlier quadratic-tail lemma, in its weaker trace-plus-norm
form, to the rank-one operator \(v\mapsto\langle v,e_i\rangle e_i\),
width \(\sqrt2\), and center \(c\). Multiplying by the shifted Gaussian
mass cancels the mass ratio in that lemma, giving \[
 \delta'\leq m e^{-x}\rho_{\sqrt2}(\Lambda^*).
\] Poisson summation gives \[
 \rho_{\sqrt2}(\Lambda^*)\leq2^{m/2}\det\Lambda(1+\delta_\Lambda),
 \qquad
 \|\Phi\|^2\geq\det\Lambda(1-\delta_\Lambda).
\] Hadamard's bound gives \(\det\Lambda\leq2^{m\beta/2}\). As
\(\delta_\Lambda\leq1/3\), \[
 4\delta'/\|\Phi\|
 \leq8m e^{-9\beta^2}2^{m/2+m\beta/4}
 \leq2^{-\beta}/8\leq\epsilon/8.
 \tag{14}
\] For the middle inequality, take base-two logarithms, use
\(m\leq\beta\), \(\log_2m\leq\beta\), and \(\log_2e>7/5\). The resulting
upper bound \(3+3\beta/2-(247/20)\beta^2\) is at most \(-\beta-3\) for
\(\beta\geq2\).

Adding the Gaussian, phase and Fourier circuit errors \(3\epsilon/64\),
the folding error \(\epsilon/8\), and (10), proves the following
full-state statement.

\textbf{Theorem 1 (finite Fourier sampling step).} The finite circuit of
§1 prepares a vector within \[
 \sqrt{2\delta_C+3\delta_\Lambda}+\epsilon/2
 \tag{15}
\] of
\(\sum_{y\in\Lambda^*}D_{\Lambda^*,1,c}(y)^{1/2}|y\rangle|0\rangle\). It
uses one coherent decoder, its inverse, and polynomial additional finite
work. The same bound applies to the statistical distance of its measured
dual output. Neither an unknown partition function nor a successful
decoder branch is supplied as an oracle.

\section{4. Applying the integral half-radius
decoder}\label{applying-the-integral-half-radius-decoder}

Now distinguish two inner products on the same rational space. Let \(b\)
be the integral original form on \(\Lambda\), and let
\(\langle\ ,\ \rangle\) be a rational Euclidean form used for Gaussian
sampling. Let \(A\) be the positive self-adjoint operator determined by
\[
 b(u,v)=\langle u,Av\rangle.
\] The integral dual is \(\Lambda^\#\), and the Gaussian dual is
\(\Lambda^*\). The map \(u\mapsto Au\) identifies them, because
\(\langle Au,e_i\rangle=b(u,e_i)\). Thus their integer dual-coordinate
encodings agree under this map.

We need two elementary bounds. If \(s>0,x\geq1\) satisfy \[
 \sqrt{\operatorname{Tr}A}+\sqrt{2x\|A\|}
 \leq\sqrt{2\pi}\,s,
 \tag{16}
\] then \[
 \Pr_{z\sim D_{L,1/(2s)}}[b(z,z)\geq1/4]\leq e^{-x},
 \qquad
 \rho_{1/s}(\Lambda\setminus\{0\})\leq2e^{-x}.
 \tag{17}
\] The first is the quadratic-tail lemma with width \(1/(2s)\). For the
second apply the same lemma to \(D_{\Lambda,1/s}\). Every nonzero
\(\Lambda\)-vector has \(b\)-squared norm at least one, so, writing
\(u=\rho_{1/s}(\Lambda\setminus\{0\})\), the bound gives
\(u/(1+u)\leq e^{-x}\). Therefore
\(u\leq e^{-x}/(1-e^{-x})\leq2e^{-x}\), since \(x\geq1\). No Gaussian
mass estimate is inferred from a lattice determinant alone.

Suppose a full independent \(b\)-dual frame of lengths at most \(12m\)
is supplied, with written rational \(s^2>0\), rational center \(c\), and
rational \(0<\eta\leq1/2\). If \[
 \sqrt{\operatorname{Tr}A}
 +\sqrt{4\ln(8/\eta)\|A\|}
 \leq\sqrt{2\pi}\,s,
 \tag{18}
\] we can prepare the amplitude state for \(D_{\Lambda^*,s,c}\) within
vector error \(\eta\), at cost
\(\mathcal N(m+1,145m^2)\operatorname{poly}(\beta)\), where \(\beta\)
includes the complete rational input and \(\eta\).

First reduce to \(s=1\) by replacing the Euclidean inner product by
\(s^2\langle\ ,\ \rangle\). Its dual is \(s^{-2}\Lambda^*\), its center
is \(s^{-2}c\), and its operator is \(s^{-2}A\). The encoded integers
remain \(s^2\langle s^{-2}y,e_i\rangle=\langle y,e_i\rangle\). Thus this
reduction changes neither the output labels nor their intended
distribution.

In the width-one setting, use the preceding strict half-radius decoder
on each fine-grid coset, with its failure parameter
\(\delta=\eta^2/16\). Its accepted output is always an actual residual,
and for every \(z\) with \(b(z,z)<1/4\) its probability of returning
that \(z\) is at least \(1-\delta\). Set \(x=2\ln(8/\eta)\) in
(16)--(17). Then \[
 \delta_C\leq\delta+e^{-x},\qquad
 \delta_\Lambda\leq2e^{-x},\qquad
 2\delta_C+3\delta_\Lambda
 \leq2\delta+8e^{-x}=\eta^2/4.
 \tag{19}
\] These bounds satisfy the hypotheses of Theorem 1. Use its
finite-circuit tolerance \(\eta\); (15) is at most \(\eta\).

All decoder inputs are rational cosets with \(m\log M\) bits. Its finite
output has polynomial height. Writing fixed input data into clean
registers and undoing that writing afterward gives a unitary preparation
with the claimed zero ancillary reference. The total circuit contains
the decoder and its inverse once, not an unbounded number of oracle
queries. Its output distribution has the same statistical-error bound,
conditional on any fixed valid short frame and on preceding executions
using fresh registers.

For covariance notation, the same construction samples on \(\Lambda^\#\)
with covariance \(\Sigma\) when \(\langle u,v\rangle=b(u,\Sigma v)\),
\(s=1\), and the Gaussian center is \(\Sigma^{-1}c\). Then
\(A=\Sigma^{-1}\), and returning the vector with the measured integer
\(b\)-dual coordinates gives \(D_{\Lambda^\#,\sqrt\Sigma,c}\). This is
the exact metric transport, not a silently rescaled original-lattice
call.

\section{5. Improving an existing dual
frame}\label{improving-an-existing-dual-frame}

We only need centered isotropic sampling for advice acquisition. Here
\(\langle\ ,\ \rangle=b\), so \(A=1\) and \(\Lambda^*=\Lambda^\#\).
Choose the simple rational width \[
 s^2=18m.
 \tag{20}
\] It is slightly larger than the primary's minimal-width choice, but
still yields the same output-length bound \(6m\). The inequality \[
 (\sqrt m+\sqrt{17})^2
 \leq m(1+\sqrt{17})^2<27m<9\pi m
 =2\pi(s/2)^2
 \tag{21}
\] uses only \(\sqrt{17}<9/2\) and \(\pi>3\). Thus (18) holds for
approximation error \(1/8\), since \(4\ln64<17\); the stronger
width-\(s/2\) bound in (21) will control proper subspaces.

Take samples from the resulting distribution, each within statistical
distance \(1/8\) of \(D_{\Lambda^\#,s}\). Accept a sample only when its
exact original length is at most \(s\sqrt{2m}=6m\) and it is linearly
independent of earlier accepted samples.

For an exact Gaussian sample, the earlier proper-subspace lemma gives \[
 \Pr[y\in E]\leq\tfrac12\rho_{2/s}(\Lambda)
 \leq\tfrac12(1+2e^{-17/2})
\] for any proper real subspace \(E\): apply (17) with \(s/2\) and
\(x=17/2\), using (21). The norm-tail lemma with \(x=3\) gives \[
 \Pr[\|y\|>s\sqrt{2m}]\leq e^{-3},
\] because \((\sqrt m+\sqrt6)^2\leq m(1+\sqrt6)^2<12m<4\pi m\). Here
\(2e^{-17/2}<1/1000\) and \(e^{-3}<1/16\); the first follows already
from \(e>8/3\) and \((8/3)^8>2000\). Subtracting these two failure
bounds and the sampling error \(1/8\) shows that, whenever the accepted
span is proper, the next sample extends it with probability at least
\(3/10\), conditional on all preceding outcomes.

Use \(m\) successive blocks of \[
 \ell=4\left\lceil\log_2(m/\epsilon)\right\rceil
 \tag{22}
\] fresh samples, where \(0<\epsilon\leq1/2\). If fewer than \(m\)
independent samples are accepted, some block began with proper span and
made no progress. The probability of that event is at most \[
 m(7/10)^\ell
 \leq m(\epsilon/m)^2\leq\epsilon,
\] using \((7/10)^4<1/4\). Return the accepted full frame if it has rank
\(m\), and ``failure'' otherwise. Every returned vector really belongs
to \(\Lambda^\#\) and has original length at most \(6m\); both
assertions are checked exactly. The cost is
\(\mathcal N(m+1,145m^2)\operatorname{poly}(\beta,\log(1/\epsilon))\).

This proves a genuine improvement routine: a supplied valid
\(12m\)-frame gives a verified \(6m\)-frame or an explicitly signaled
failure. Its analysis does not assume that a likely Gaussian sample is
automatically an independent short vector.

\section{6. Acquiring the advice from the written
Gram}\label{acquiring-the-advice-from-the-written-gram}

Begin with the basis \(X_0\) of \(\Lambda^\#\) dual to the submitted
basis of \(\Lambda\), obtained by rational inversion of the original
integral Gram. Let \(\ell_0\) be the maximum length of its vectors. The
squared length \(\ell_0^2\) is rational, and \(\log\max(1,\ell_0)\) is
polynomial in the original input height by adjugate/determinant bounds.

Given a full frame \(X_i\subseteq\Lambda^\#\) of maximum length
\(\ell_i>12m\), compute the positive integer \[
 a=\left\lceil\frac{\ell_i^2}{(12m)^2}\right\rceil.
 \tag{23}
\] The form \(ab\) is integral. Its dual is \(a^{-1}\Lambda^\#\), and
the frame \(a^{-1}X_i\) has lengths at most \(12m\) in that form,
because \(\|y/a\|_{ab}=\|y\|_b/\sqrt a\). Apply §5 to this integral form
and advice. If it signals failure, signal failure for the whole run.
Otherwise multiply its returned vectors by \(a\) to obtain
\(X_{i+1}\subseteq\Lambda^\#\). Their original lengths satisfy \[
 \ell_{i+1}\leq6m\sqrt a\leq\ell_i/\sqrt2,
 \tag{24}
\] since \(\ell_i^2/(12m)^2>1\) implies \(a\leq2\ell_i^2/(12m)^2\).

If \(\ell_0\leq12m\), return \(X_0\) immediately. Otherwise
\(K=\lceil2\log_2\ell_0\rceil\) is a polynomial upper bound on the
number of iterations needed. It can be obtained by comparisons with the
rational \(\ell_0^2\), without computing a transcendental logarithm.
Give every improvement call failure bound \(\epsilon/K\). The total
probability of any signaled failure is at most \(\epsilon\).

The original-height reset is essential. Every intermediate vector has
original length at most \(\ell_0\), and its integer encoding satisfies
\[
 |b(y,e_j)|\leq\ell_0\|e_j\|.
 \tag{25}
\] Thus every such coordinate has polynomial bit length in the
\textbf{original} Gram input. The integers \(a\) have the same bound,
and the rescaled Grams \(aG\) and fractional dual inputs have polynomial
original height. The polynomial number of iterations cannot compound
auxiliary output heights into an iterated exponential. Each returned
frame is verified by exact rank and norm tests.

We have obtained a bounded-time quantum algorithm that returns a valid
full \(12m\)-frame, or with probability at most \(\epsilon\) signals
failure, within \[
 \mathcal N(m+1,145m^2)\operatorname{poly}(\beta,\log(1/\epsilon))
 \tag{26}
\] steps and qubits. Repeating with \(\epsilon=1/2\) until it succeeds
gives a Las Vegas acquisition algorithm with at most two expected runs.
Every returned advice string is valid; later bounded-error statements
hold for every such string.

\section{7. What the complete pipeline now
establishes}\label{what-the-complete-pipeline-now-establishes}

Combine the advice acquisition with the supplied-advice summand circuit,
whose parameter is \(R=144m^2\). For an ordinary integral Gram in
dimension \(m\), the expected advice cost and the subsequent
bounded-error decomposition cost are bounded by \[
 \bigl(\mathcal N(m+1,145m^2)+\mathcal N(m,144m^2)\bigr)
 \operatorname{poly}(\beta,\log(1/\epsilon)).
 \tag{27}
\] The preceding parameter estimate makes this
\(m^{O(\log m+\log\log(4m))}\operatorname{poly}(\beta,\log(1/\epsilon))\)
with a fixed exponent on original bit height. The decomposition always
gives valid pairwise orthogonal unimodular summands, and gives all
indecomposable ones with the prescribed completeness probability.
Rank-one summands yield every ordinary unit vector on that event.

The rational-tag manuscript can therefore apply this algorithm directly
to each acquired ordinary integral metric on its exact value lattice.
Its projective readers and exact original-energy comparison are
classical. The general marked-line construction remains available with
its own paid ordinary dimension. None of these quantum proofs turns
completeness within a declared metric family into a proof that some
acquired family protects an original minimum on every input.

Standard finite-gate compilation and polynomial-time exact integer
linear algebra remain explicitly identified foundations. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTRODUCTION.md\#5-an-elementary-finite-bank-hits-every-unit-success-in-a-two-form-cone}{introduction,
Section 5} supplies an elementary classical metric-bank construction by
dyadic rectangles and Euclidean floor sums. The finite class-state
construction, subgroup recovery, integral decoder, Fourier sampling step
and short-advice bootstrap are now supplied as proof chapters rather
than substituted by an HSP or Gaussian oracle.

\section{Sources and exact scope}\label{sources-and-exact-scope-2}

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_DECODER.md}{integral
decoder} takes short dual vectors as advice. Appendix B and §§7.1--7.3
of the
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
paper} construct that advice. The estimates above use the Gaussian mass
and tail bounds from Appendix A, including Lemmas A.5--A.6. Equations
(1), (20) and (22) give the grid and sampling constants used here.

\chapter{7. Acquired integral metrics on explicit source
families}\label{acquired-integral-metrics-on-explicit-source-families}

\textbf{WORKING MANUSCRIPT ADDENDUM.} These results supply actual metric
acquisition and minimum retention on the stated classes. They complement
the conditional recovery theorem in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTRODUCTION.md}{introduction};
they do not establish its coverage premise for unrestricted inputs.

\section{1. A correction can preserve a pure value without annihilating
its
tag}\label{a-correction-can-preserve-a-pure-value-without-annihilating-its-tag}

For the original form
\(C=a\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)\),
where \(a\) is a positive written integer, use the actual quadratic
value lattice \(\mathbb Z^3\) with tag \((x^2,xy,y^2)\). The complete
Gram family with pure value \((x^2-xy+y^2)^2\) is

\[
H(t)=\begin{pmatrix}
1 & -1 & t\\
-1 & 3-2t & -1\\
t & -1 & 1
\end{pmatrix}.
\]

Its integral positive members satisfy \(t\in\mathbb Z\) and
\(-1/2<t<1\), so \(H(0)\) is acquired uniquely. The normalized tensor
metric \(H_C/(2a)^2\) is \(H(1/4)\). Their difference has zero pure
diagonal but does not annihilate the tag of \((1,0)\). The factorization

\[
(x^2-xy+y^2)^2=(x^2-xy)^2+(y^2-xy)^2+(xy)^2
\]

is unimodular on feature coordinates. Thus all six units and the three
original minimum lines are explicit, with original grade \(2a\). The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/NONANNIHILATING_VERONESE_CORRECTION_AND_AN_EXACT_A2_UNIT_METRIC.md}{complete
\(A_2\) proof} checks arithmetic, positivity and readout at polynomial
cost in the binary length of \(a\). This class already has a classical
minimum reader.

\section{2. A finite, exact correction
processor}\label{a-finite-exact-correction-processor}

For an acquired integral positive form \(C\) on the same original
\(\mathbb Z^N\) source, the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ONE_VERONESE_IDEAL_DIRECTION_AND_EXACT_INTEGRAL_POSITIVE_METRIC_ACQUISITION.md}{one-direction
processor} acquires \(O(N^4)\) primitive quadratic-Veronese relation
matrices \(K\), each of rank at most four. It searches each family
\(H_C/c^2+\theta K\) separately. Extended gcd gives the exact affine
integrality coset; a degree-at-most-four determinant gives the open
positivity interval. An exact first-integer comparison decides the
family without a numerical parameter scan.

The only grade that can support an actual unit tag is the acquired value
content \(g=\gcd(C_{ii},2C_{ij})\). Therefore even binary-large \(g\)
requires no grade enumeration. If an original minimum has \(C\)-grade
\(g\) and one dictionary direction passes, ordinary unit listing in
feature dimension \(P=N(N+1)/2\) and the complete projective reader
retain that minimum. The processor decides its stated families; it does
not assert that one passes on every input. The \(A_2\) family supplies a
verified passing branch.

\section{3. Anisotropic metrics for paths and graph
cuts}\label{anisotropic-metrics-for-paths-and-graph-cuts}

For a written positive weighted path, all minimum words are signed
interval indicators. The tags of all interval indicators form a
unimodular basis \(V\), so \(H=V^{-t}V^{-1}\) is an acquired positive
integral metric making every interval tag a unit. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/WEIGHTED_PATH_LATTICES_AND_UNIMODULAR_QUADRATIC_TAG_METRICS.md}{weighted-path
proof} gives the dual interpolation functions explicitly. Already on
unweighted paths of ranks at least three, its pure quartic differs from
the fixed radial quartic, which is why the positive result is not a
same-diagonal extension of the rank-two example. A supplied or
independently acquired coordinate change is verified and fully charged.

For every written connected graph Dirichlet form, the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/GRAPH_CUT_TENSOR_METRICS_AND_VERIFIED_ANISOTROPIC_PERTURBATIONS.md}{graph
construction} acquires a polynomial tree portfolio by exact rational
multiplicative updates. Its feasible packing has total weight greater
than one third of the unknown minimum-cut weight. Consequently every
minimum cut crosses at most two edges of some acquired tree. For each
tree those cut tags form an actual unimodular quadratic basis, giving an
integral metric on the same value lattice. Coarea proves that the
original first words are exactly the signed minimum-cut indicators. Thus
this input-derived metric bank protects every original minimum without a
supplied cut, first grade or finite-shell oracle.

The same bank handles a verified perturbation \(G\) of an acquired
integer graph form \(C_0\) when
\((1-\varepsilon)C_0\le G\le(1+\varepsilon)C_0\), where
\(\varepsilon=1/(4U+4)\) and \(U\) is the smallest weighted vertex
degree. The integer gap above the \(C_0\) first grade forces every
\(G\)-minimum into that first shell. A deterministic entry-rounding
attempt acquires \(C_0\) on the stated class, and the final reader
compares ORIGINAL \(G\)-energies. Some such perturbations have positive
off-diagonal entries.

\section{4. What the quantum step contributes
here}\label{what-the-quantum-step-contributes-here}

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{ordinary
integral algorithm} applies to every acquired integral positive feature
metric, including its short-dual bootstrap and completeness
amplification. Full quadratic projective consistency and original-energy
checks remain classical. In the path and graph families the unit lists
are already given by the interpolation bases, so the entire minimum
reader is also deterministic classical polynomial time. These are proved
source-derived metric families, not new complexity claims for path or
graph minimum cuts.

The graph normalized squared minimum is at most \(2\); the verified
perturbations have bound \(2(1+\varepsilon)/(1-\varepsilon)\). The
rank-two family likewise has bounded normalized minimum.
Growing-normalized-minimum and unrestricted one-minimum coverage remain
open. The falling-factorial filters and later local arithmetic
investigations are not part of this addendum.

\chapter{8. Acquired primitive suspension
tags}\label{acquired-primitive-suspension-tags}

\textbf{WORKING MANUSCRIPT.} This chapter proves an acquired tag-bank
theorem for every ordinary positive integral unimodular lattice. It also
proves a complete original-word reader, conditional on acquiring an
integral positive metric that makes a protected tag a unit. The first
statement is unconditional apart from the quantified quantum
preprocessing error. The second metric-supply condition remains open on
unrestricted inputs.

The quantum results used here are already proved in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{the
short-dual bootstrap chapter}: acquisition of independent short dual
vectors and complete ordinary integral unit listing. The tag arithmetic,
anchor bank, source intersections and final rank-two reader below are
classical. No cyclotomic mark, supplied shortest word or finite-shell
oracle is assumed.

\section{1. The theorem and the reason for using a
suspension}\label{the-theorem-and-the-reason-for-using-a-suspension}

Write the original lattice as \(L=\mathbb Z^N\), with positive symmetric
integral Gram \(G\), determinant one and \(N\ge5\). Put \[
 \langle x,z\rangle=x^tGz,\qquad q(x)=\langle x,x\rangle.
\] The minimum \(\mu(L)\) means the least positive value of \(q\) on
integer words. An integral lattice is \textbf{even} if every \(q(x)\) is
even, and \textbf{odd} otherwise. This parity is read from the diagonal
of \(G\). A primitive word is not a proper integer multiple of another
integer word.

\textbf{Primitive suspension-bank theorem.} Given \(G\) and a failure
budget \(0<\varepsilon<1\), there is a quasipolynomial procedure that,
on its verified preprocessing-success event, acquires a bank
\(\mathcal U\) of primitive integer anchors. Its size is
\(\exp(O(\log^2(2N)))\). For every primitive \(x\) with \(q(x)\le N\),
some anchor has \(\langle u,x\rangle=1\); on an odd lattice that anchor
also has odd norm. For each anchor define \[
 \Psi_u(x)=2\langle u,x\rangle x-q(x)u,
 \qquad M_u=\operatorname{span}_{\mathbb Z}\{\Psi_u(x):x\in L\}.
 \tag{1}
\] The actual value lattice is acquired exactly: \[
 M_u=\mathbb Zu+2L\quad\hbox{on an odd lattice},
 \qquad M_u=2L\quad\hbox{on an even lattice}.
 \tag{2}
\] In the odd case every bank anchor is chosen with odd norm. Every
protected tag \(\Psi_u(x)\) with \(\langle u,x\rangle=1\) is primitive
\textbf{in \(M_u\)}. All original minima are covered by these
assertions. Heights have a fixed polynomial exponent on the original bit
length; no scan over the unknown minimum occurs.

Here ``actual value lattice'' means the integer span of evaluations on
the whole integer source. It is neither a rational saturation nor the
span of an unknown first shell. Primitivity is the necessary arithmetic
prerequisite for making a tag a unit in an integral positive metric. The
theorem supplies that prerequisite without supplying the unknown tag
itself.

The map (1) has only \(N\) output coordinates. If \(a=q(u)\) and
\(b=\langle u,x\rangle\), direct expansion gives \[
 q(\Psi_u(x))=4b^2q(x)-4b^2q(x)+a q(x)^2=a q(x)^2.
 \tag{3}
\] Thus it preserves the norm up to the displayed scale. More
importantly for readout, when \(b=1\) and \(c=q(x)\), \[
 x=(\Psi_u(x)+cu)/2\in\operatorname{span}_{\mathbb Q}\{u,\Psi_u(x)\}.
 \tag{4}
\] The final reader will use this plane without knowing \(c\).

\section{2. Acquiring anchors without knowing a
minimum}\label{acquiring-anchors-without-knowing-a-minimum}

Unimodularity gives \(L^\#=L\). The proved short-dual algorithm supplies
\(N\) verified independent vectors \(v_i\in L\) of Euclidean norm at
most \(12N\); this conservative bound suffices. Membership, independence
and norms are checked exactly. Allocate at most \(\varepsilon/2\) to
failure of this preprocessing, and report a failure if the required
verified advice was not produced.

Independent advice need not be a basis of the whole lattice. In the
rational frame \((v_i)\), the actual lattice contains \(\mathbb Z^N\).
Clear a common denominator \(D\), obtaining an integer lattice between
\(D\mathbb Z^N\) and \(\mathbb Z^N\). A reduced Hermite basis has all
entries of absolute value at most \(D\). Dividing by \(D\) therefore
gives an actual basis \(w_i\) with frame coefficients at most one, and
hence \[
 \|w_i\|\le\sum_j\|v_j\|\le12N^2.
 \tag{5}
\] The rational inversion, denominator, normal forms and
original-coordinate transport have polynomial bit cost. Verify that the
resulting vectors are an actual basis, not merely another independent
frame.

Minkowski's elementary volume bound gives \(\mu(L)\le N\): a cube in
orthonormal coordinates with side just greater than two has volume
greater than \(2^N\), so contains a nonzero lattice point; decrease the
side to two. For any primitive \(x\) with \(q(x)\le N\), its labels \[
 a_i=\langle w_i,x\rangle\in\mathbb Z,
 \qquad |a_i|\le M:=12N^3
 \tag{6}
\] form a primitive tuple. Indeed evaluation on a dual basis identifies
\(L\) with \(\mathbb Z^N\), and \((w_i)\) is also a dual-lattice basis
because \(L=L^\#\).

A primitive tuple bounded by \(M\) has a gcd-one subtuple of size at
most \[
 k=\min\{N,1+\lfloor\log_2 M\rfloor\}.
\] Start at a nonzero coordinate. Whenever the current gcd exceeds one,
some unused coordinate strictly lowers it; a proper positive divisor is
at most half its predecessor. This proves the bound.

Enumerate all subsets of at most \(k\) labels and all integer tuples in
\([-M,M]\) on them. Retain those with gcd one. Extended gcd produces
integers \(\beta_i\) with \(\sum_i\beta_i a_i=1\), and the corresponding
anchor is \[
 u=\sum_i\beta_i w_i.
 \tag{7}
\] Discard zero or nonprimitive anchors. A genuine label branch has
\(\langle u,x\rangle=1\), so it is never discarded. The number of trials
is at most \((1+N(2M+1))^{k+1}\), and coefficients bounded
conservatively by \(M^k\) suffice. Thus both bank size and anchor norms
are numerically quasipolynomial, while original-coordinate bit heights
retain a fixed polynomial exponent on original input height.

If \(L\) is odd, some acquired basis vector \(w_j\) has odd norm:
reduction of \(q\) modulo two is a nonzero linear functional. Keep
odd-norm anchors. For each even-norm anchor try every integer
\(t\in[-M,M]\) and form \[
 u'=w_j+(1-t)u.
 \tag{8}
\] Keep primitive nonzero odd-norm results. On a protected word the
choice \(t=\langle w_j,x\rangle\) gives \(\langle u',x\rangle=1\), and
its norm is odd. The additional factor \(2M+1\) is polynomial. All
minimum words are primitive, so this one acquired bank covers every
original minimum, without learning any of them.

\section{3. The exact value lattice}\label{the-exact-value-lattice}

First, polarization of (1) gives \[
 \Psi_u(x+z)-\Psi_u(x)-\Psi_u(z)
 =2(\langle u,x\rangle z+\langle u,z\rangle x-\langle x,z\rangle u).
 \tag{9}
\] At \(z=u\), the right side is \(2a x\), while \(\Psi_u(u)=a u\). In
particular \(M_u\) has full rank.

We use a finite-field fact whose proof is included to avoid an
arithmetic oracle. If \(p\) is odd, a nonsingular quadratic form \(q\)
of rank at least five over \(\mathbb F_p\) divides every polynomial of
degree at most two vanishing at all nonzero points of \(q=0\). To prove
this, a nonsingular ternary form is isotropic because its two
square-value sets of size \((p+1)/2\) intersect. Split a hyperbolic
plane and repeat in the nonsingular complement. In suitable coordinates
write \(q=\det X+q'(z)\), with \(X\) a two-by-two matrix. For fixed
\(z\), elementary left multiplication by \(\mathrm{SL}_2\) covers a
nonzero determinant fibre, and left/right multiplication covers the
nonzero rank-one part of the zero fibre. Give every elementary unipotent
in a word its own parameter. Substitution has degree at most two in each
parameter, strictly less than \(p\), so vanishing at all residue
parameters implies a polynomial identity. Over the algebraic closure the
same elementary operations are transitive; taking closure covers the
zero matrix. Thus \(\det X+q'(z)\) divides the polynomial on each fixed
fibre. Divide using its diagonal-product leading term. The remainder
coefficients have degree at most two in \(z\), so a second grid
interpolation makes them zero. This proves the fact.

At any odd prime, \(G\) remains nonsingular and the primitive anchor
makes \(b=\langle u,\cdot\rangle\) nonzero. Null vectors with
\(b(x)\ne0\) span the residue space. Otherwise a nonzero linear form
\(\ell\) would make \(b\ell\) vanish on every nonzero null vector,
including those with \(b=0\). The preceding fact would give
\(q\mid b\ell\), impossible because a nonsingular quadratic of rank at
least three is irreducible. On these null vectors, \(\Psi_u(x)=2b(x)x\).
Therefore the image of \(M_u\) in \(L/pL\) spans all of it, and \(p\)
does not divide \([L:M_u]\).

For an odd lattice with odd \(a\), every value modulo two lies in the
line generated by \(u\). Conversely (9) and \(\Psi_u(u)=a u\) show,
locally at two, that the values contain \(2L\) and \(u\), because \(a\)
is a unit there. Together with the odd-prime equality this proves
\(M_u=\mathbb Zu+2L\). Its index is \(2^{N-1}\).

For an even lattice write \(q=2Q\). Then \(\Psi_u=2F\), where \[
 F(x)=b(x)x-Q(x)u.
\] On \(L/2L\), \(Q\) has nonsingular alternating polar form
\(\langle\cdot,\cdot\rangle\). There is a vector \(w\in u^{\perp}\) with
\(Q(w)=1\). If \(Q(u)=1\), use \(w=u\); otherwise split a hyperbolic
plane containing \(u\), and use its nonsingular complement, whose
dimension is at least two. That complement cannot have identically zero
quadratic form because its polar form is nonzero. Hence \(F(w)=u\)
modulo two. Modulo the line generated by \(u\), the images of the affine
hyperplane \(b(x)=1\) agree with \(x\). That hyperplane spans the
residue vector space, so the \(F\)-images span it too. The odd-prime
calculation and this dyadic calculation give \(M_u=2L\), of index
\(2^N\).

These formulas acquire actual bases by Hermite reduction of \([u,2I]\),
or directly by \(2I\). The residue arguments prove equality; the
algorithm does not enumerate finite-field points or factor a large
index.

\section{4. Why the protected tag is primitive in that
lattice}\label{why-the-protected-tag-is-primitive-in-that-lattice}

Fix a protected word \(x\), with \(b(x)=1\), and put \(c=q(x)\),
\(y=2x-cu\). At an odd prime, if \(y\) vanished modulo \(p\), then
\(2x=cu\). Pairing with \(u\) gives \(ac=2\), and taking norms gives
\(ac^2=4c\). These equations force \(c=0\), contradicting \(ac=2\). Thus
no odd prime divides \(y\) in \(M_u\).

For odd \(L\), the anchor has odd \(a\). If \(c\) is odd,
\(y\equiv u\ne0\pmod2\), so \(y\notin2M_u\). If \(c\) is even,
\(y/2=x-(c/2)u\) lies in the original lattice. Its membership in
\(M_u=\mathbb Zu+2L\) would put \(x\bmod2\) in the span of \(u\). The
zero case contradicts \(b(x)=1\); the other case contradicts the
different parities of \(q(x)\) and \(q(u)\). Thus \(\!y\notin2M_u\) here
as well.

For even \(L\), use its actual basis \(2L\). The corresponding
coordinate vector is \(y/2=x-(c/2)u\). If it vanished modulo two,
pairing with \(u\) would give \(1=(c/2)a=0\pmod2\). It is therefore
primitive. Combining all primes proves the asserted actual-module
primitivity. In particular, an ambient factor of two in \(y\) is
harmless when the whole value lattice is \(2L\).

\section{5. A complete original reader and its elementary
cost}\label{a-complete-original-reader-and-its-elementary-cost}

Suppose a positive rational bilinear form \(H\) on the output space has
integral pairings on an actual basis of \(M_u\). This integrality is an
exact matrix-entry condition. Suppose further that a protected tag
\(y=\Psi_u(x_*)\), for an original minimum \(x_*\), has \(H[y]=1\). The
proved ordinary integral algorithm lists all units on its completeness
event. Every output is valid even off that event. An integral positive
lattice of rank \(N\) has at most \(2N\) units: distinct unit lines are
orthogonal, because their integral inner products have absolute value
strictly less than one.

For every nonzero unit output \(z\), compute \[
 L_z=L\cap\operatorname{span}_{\mathbb Q}\{u,z\}.
 \tag{10}
\] Clearing denominators and integer normal forms acquire this saturated
original sublattice, of rank one or two. No assertion that \(z\) is a
genuine suspension value is needed. Restrict the ORIGINAL Gram \(G\) and
return a shortest nonzero word of \(L_z\). Every such output is a valid
original word. For the protected output \(z=y\), equation (4) puts
\(x_*\) in \(L_z\), so its shortest word has exactly the original
minimum energy.

Here is a complete rank-two algorithm, including its bit bound. Given a
rational positive Gram on an integer basis \((r,s)\), order the basis so
that \(U=\|r\|^2\le\|s\|^2\). Replace \(s\) by \(s-kr\), where \(k\) is
a nearest integer to \(\langle r,s\rangle/U\). If its new squared norm
is less than \(U\), swap the two basis vectors and repeat; otherwise
stop. All operations are rational and unimodular. At termination, \[
 \|r\|\le\|s\|,\qquad |\langle r,s\rangle|\le\|r\|^2/2.
 \tag{11}
\] To see that \(r\) is shortest, write a word as \(ar+bs\). For
\(|b|\ge2\), its component perpendicular to \(r\) alone has squared norm
at least \(4(\|s\|^2-\|r\|^2/4)\ge3\|r\|^2\). For \(b=\pm1\), the
nearest integer \(a\) is zero, with possible ties at the endpoints of
(11), so its norm is at least \(\|s\|\). For \(b=0\), a nonzero word has
norm at least \(\|r\|\). This proves exact shortest-word recovery.

For termination, consider a swap after size reduction, and write \(V<U\)
for the new shorter squared norm. The old/new pairing has absolute value
at most \(U/2\). If \(V>U/2\), the next reduction coefficient is zero or
\(\pm1\). In the latter case the reduced old vector has squared norm at
least \(U+V-U=V\); in the former it remains longer. Hence there is no
next swap. Every swap followed by another therefore at least halves the
shorter squared norm. Clear the input Gram denominator to an integral
positive Gram. Every nonzero squared norm is then at least one, so the
number of swaps is logarithmic in the initial squared-norm bound, apart
from a final swap. Size reduction never increases either basis norm.
Coordinate bounds from the fixed inverse input Gram therefore keep every
intermediate basis vector at polynomial bit height. Nearest-integer
arithmetic has polynomial bit cost, giving a polynomial-time exact
rank-two algorithm. Rank one is immediate.

The same bounds, together with exact integer normal forms, charge (10),
every false unit output, and the final comparison of original energies.
No nonlinear inversion, unknown grade or special-function root
computation appears in this reader.

\section{6. The exact remaining metric
condition}\label{the-exact-remaining-metric-condition}

Primitivity implies that each protected \(y\) can be completed to an
integer basis of \(M_u\). Declaring that basis orthonormal would give an
integral unimodular metric making \(y\) a unit. This is target-dependent
existence: the construction knows neither \(y\) nor that completion.

A sufficient effective condition is the following. From the original
input and acquired anchors, construct a finite portfolio of positive
metrics \(H_{u,j}\), each verified integral on the exact \(M_u\). Charge
their number, construction and written heights within the desired
quasipolynomial budget. Prove that for at least one original minimum
\(x_*\), some portfolio member satisfies \[
 \langle u,x_*\rangle=1,\qquad H_{u,j}[\Psi_u(x_*)]=1.
 \tag{12}
\] Then run unit listing for the entire portfolio, allocate the
remaining failure budget across all calls, apply (10) to every output,
and compare original energies. On the joint completeness event the least
result is the original minimum. An empty or unsuccessful portfolio does
not certify that the input has no short words. The anchor theorem proves
the first part of (12) simultaneously for all minima; it does not prove
the metric part.

The ordinary quantum dimension is \(N\), rather than the number of all
quadratic monomials. Its dependence is \(N^{O(\log N+\log\log(4N))}\),
with polynomial dependence on the written metric/advice heights and
failure logarithms. The bank size is \(\exp(O(\log^2(2N)))\);
multiplying these costs remains quasipolynomial. An additional metric
portfolio must be paid separately, with a fixed polynomial exponent on
original input height. The canonical norm identity (3) alone does not
verify bilinear integrality or condition (12).

There is a precise limitation on one tempting portfolio. For an original
minimum of grade \(c\ge2\), let \(a=q(u)\ge c\), and consider only axial
forms \(H=sG+t(Gu)(Gu)^t\). Positivity requires \(s>0\) and
\(\delta=s+ta>0\). On a protected tag, \[
 H[y]=Xs+Y\delta,\quad X=4(c-1/a),\quad Y=(ac-2)^2/a.
\] Under \(H[y]\le1\), maximization of \(s^{N-1}\delta\) gives a
determinant at most \(((N-1)/N)^{N-1}/(NX^{N-1}Y)\). Multiplying by the
square of the exact index in (2), the actual-basis determinant is at
most \[
 \frac{4}{N(c-1/a)^{N-1}Y}<1,
\] because \(c-1/a\ge3/2\) and \(Y\ge ac^2/4\ge2\). A positive integral
Gram has positive integer determinant. Thus this particular axial family
cannot supply (12) at those grades. General anisotropic metrics and
other acquired families remain outside this calculation.

\section{7. Higher-degree relatives and source
scope}\label{higher-degree-relatives-and-source-scope}

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/CHEBYSHEV_SUSPENSION_VALUES_AND_ORIGINAL_TWO_PLANE_READOUT.md}{Chebyshev
suspension companion} defines \(\Psi_1=x\), \(\Psi_2=2bx-qu\), and
\(\Psi_{h+1}=2b\Psi_h-aq\Psi_{h-1}\). It proves
\(q(\Psi_h)=a^{h-1}q(x)^h\), acquires the whole actual module using only
\(O(Nh^2)\) special quadratic-argument features, and gives a two-plane
reader for odd \(h\) not divisible by three. Numerical degree and
coefficient heights are explicitly charged. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/EVEN_UNIMODULAR_CHEBYSHEV_SUSPENSION_VALUE_LATTICES.md}{even-unimodular
companion} proves its exact value lattice \(2^{h-1}L\) and the
corresponding primitive-tag criterion. These higher-degree results are
additional companions; the complete quadratic bank proof above does not
depend on them.

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SPARSE_BEZOUT_ANCHORS_AND_PRIMITIVE_QUADRATIC_SUSPENSION_TAGS.md}{sparse-anchor
theorem} records the same uniform bank and module result. The
manuscript's earlier chapters prove the quantum short-dual and
unit-listing operations used here. Exact rational arithmetic and integer
normal forms are the standard classical foundations. The chapter proves
a uniform primitive tag supplier and a paid original reader on ordinary
integral unimodular inputs; unrestricted successful metric supply, and
therefore unrestricted exact SVP, remains unproved.

\chapter{9. Integral neighbors, coherent advice, and finite isometry
fibers}\label{integral-neighbors-coherent-advice-and-finite-isometry-fibers}

\textbf{Working manuscript companion --- 10 December 2026.}

This chapter proves three algorithmic constructions. First, a primitive
vector of a specified norm becomes a unit in an explicitly written
integral neighbor, with an exact readout in the original lattice.
Second, short-vector advice can be acquired coherently and then removed
because the target Gaussian class state does not depend on the advice.
Third, isometry with a prescribed residue modulo four can be recovered
from an ordinary orthogonal decomposition; combined with a small
discriminant group, this gives an explicit list of all original class
labels above a supplied coarse label.

These constructions do not presume a shortest vector, a successful
neighbor, or an isometry oracle. They also do not select a successful
neighbor among all neighbors. A conversion of the shared-group states
into an unrestricted shortest-vector algorithm would require an
additional argument.

\section{1. Conventions and the quantum results
used}\label{conventions-and-the-quantum-results-used}

A lattice is a free abelian group with a positive definite rational
inner product. It is integral if all pairings are integers, and
unimodular if its integral Gram matrix has determinant one. We write

\[
 b(x,y)=x^{\mathsf T}Gy,\qquad q(x)=b(x,x),\qquad
 L^\#=\{y:b(y,L)\subseteq\mathbb Z\}.
\]

All bases and coordinate maps below are actual lattice bases and maps.
In particular, replacing a lattice by the saturation of its rational
span is not permitted. Determinants refer to Gram determinants, so an
index-\(d\) sublattice has Gram determinant multiplied by \(d^2\). A
vector is primitive if its integer coordinates have greatest common
divisor one.

We use the following proved bounded quantum interfaces from the existing
manuscript chapters.

\begin{itemize}
\tightlist
\item
  A positive integral Gram in dimension \(D\), of bit height \(\beta\),
  admits acquisition of \(D\) independent dual vectors of norms at most
  \(12D\). Membership, independence and bounds are verified exactly.
  Failure is explicitly signaled with probability at most \(\epsilon\),
  within
  \(D^{O(\log D+\log\log(4D))}\operatorname{poly}(\beta,\log(2/\epsilon))\)
  time and qubits.
\item
  Given suitable short independent vectors in a written lattice, the
  Gaussian construction prepares the specified finite class state with a
  positive-amplitude phase convention and a vector-norm error bound
  including all work registers. The normalizing Gaussian sum is not a
  supplied oracle.
\item
  The explicit central-character tensor conversion and binary Fourier
  sampling recover a hidden elementary abelian subgroup of the matrix
  two-group, provided it has at most \(D\) generators and intersects the
  next central layer trivially. The number of preparations is displayed
  below; a generic hidden-subgroup oracle is not assumed.
\item
  The ordinary integral unit algorithm always returns verified units and
  returns the complete unit list with the stated completeness
  probability. A positive integral lattice has at most \(2D\) units.
\end{itemize}

Their proofs are in the published Gaussian/class-state,
subgroup-recovery and short-dual-bootstrap chapters identified in §8.
The new arguments here specify the input lattices, verify the needed
group hypotheses and make all coordinate recovery and normalization
explicit. Polynomial-time integer normal forms and finite-gate
compilation retain their stated foundational role.

\section{2. An original short line in an integral
neighbor}\label{an-original-short-line-in-an-integral-neighbor}

Let \(L=\mathbb Z^N\) have positive integral unimodular Gram \(G\). Fix
an integer \(c\geq2\). An address is a cyclic direct summand
\(A\subseteq L/cL\) of order \(c\), generated by a residue \(a\)
satisfying

\[
 \gcd(c,a_1,\ldots,a_N)=1,\qquad q(a)\equiv0\pmod c.
\]

Addresses are cyclic submodules, rather than a choice among their
unit-multiple generators. Integer normal forms give canonical encodings.
Define

\[
 J_A=cL+\mathbb Za\quad\text{with metric }b/c,
 \qquad K_A=\{y\in L:b(y,a)\equiv0\pmod c\}.
 \tag{1}
\]

\textbf{Proposition 1.} The lattice \(J_A\) is integral in its stated
metric, and

\[
 [L:J_A]=c^{N-1},\qquad
 \det\operatorname{Gram}(J_A,b/c)=c^{N-2},\qquad
 J_A^\#=K_A,\qquad [L:K_A]=c.
 \tag{2}
\]

If \(x\in L\) is primitive with \(q(x)=c\), then
\(A_x=\mathbb Zx\bmod cL\) is a valid address and \(x\) is a unit in
\(J_{A_x}\). Every unit in any \(J_A\) is an actual original vector of
norm squared \(c\).

\textbf{Proof.} Pairings of the generators of \(J_A\), in the metric
\(b/c\), have the three forms \(c b(v,w)\), \(b(v,a)\) and \(q(a)/c\);
all are integers. The quotient \(J_A/cL\) has order \(c\), giving the
first index formula. Changing from the original metric to \(b/c\)
divides a rank-\(N\) Gram determinant by \(c^N\), proving the
determinant formula.

To be dual to \(cL\) in \(b/c\) is to belong to \(L\), by unimodularity.
Pairing integrally with \(a\) imposes exactly the congruence defining
\(K_A\). The functional \(b(a,\cdot)\bmod c\) is onto, because \(G\) is
invertible over the integers and \(a\) is primitive modulo \(c\); its
kernel therefore has index \(c\).

A primitive integer vector has order \(c\) modulo \(cL\). If \(q(x)=c\),
its residue is isotropic and its norm in \(b/c\) is one. Conversely
\(J_A\subseteq L\), so a unit there is an original vector with
\(q(x)/c=1\). \(\square\)

All data in (1) are acquired by HNF from \([cI,a]\). HNF basis entries
may be bounded by \(c\); the resulting Gram and coordinate maps have
polynomial bit height in \(N\), the original height and \(\log c\). The
index \(c^{N-1}\) is not enumerated. Applying the bounded ordinary unit
algorithm to this written integral Gram therefore costs quasipolynomial
time in \(N\) and polynomial time in the original height and \(\log c\).
False addresses and empty unit lists are paid calls.

There is also an exact splitting at a successful address:

\[
 K_{A_x}=\mathbb Zx\ \perp\ (L\cap x^{\perp}).
 \tag{3}
\]

Indeed \(b(x,y)/c\) is integral for \(y\in K_{A_x}\), and subtracting
that multiple of \(x\) gives the perpendicular component. This formula
describes the successful address; it does not supply that address to the
algorithm.

\section{3. Coherent acquisition and removal of
advice}\label{coherent-acquisition-and-removal-of-advice}

The quantum preparation of a class state uses a short independent frame.
Different valid frames must lead to the same target vector, rather than
target vectors differing by an uncontrolled phase.

For a written integral lattice \(J\), fix \(R_0=(12N)^2\) and common
parameters

\[
 d\geq9+4\ln N,\quad 2^\kappa\geq2dR_0,\quad
 \nu=4Nd,\quad s^2=dR_0,\quad
 s_*^2=dR_0(N+2d)/3.
 \tag{4}
\]

For each full-row-rank tuple \(Y\in(J^\#)^\nu\), canonical row HNF gives
\(Y=B_YT_Y\), where \(B_Y\) is a basis of the entire dual lattice. The
tuple need not generate that lattice. The finite ideal class state is

\[
 |\Theta_J\rangle=Z_J^{-1/2}
 \sum_{\substack{Y\text{ spanning}\\\|y_i\|\leq s_*}}
 \prod_i e^{-\pi\|y_i\|^2/(2s^2)}
 |B_Y\bmod2^\kappa J,\operatorname{Gram}(B_Y),T_Y\rangle.
 \tag{5}
\]

The parameters, written lattice and canonical labels fix this
positive-amplitude vector independently of the short frame. Its finite
normalizer \(Z_J\) is not computed by a counting oracle.

\textbf{Lemma 2 (coherent advice cleanup).} Suppose a bounded advice
circuit \(U\) returns verified valid advice except on a subspace of
squared norm at most \(\epsilon\). Suppose that for every valid record
\(r\), a controlled preparation \(P_r\) produces the same target
\(|\Theta\rangle\), with zero work, to vector error at most \(\delta\).
Then one can prepare that target with clean advice registers to error at
most

\[
 \delta+2\sqrt\epsilon.
 \tag{6}
\]

The bound holds uniformly on superpositions of input addresses,
including entangled inputs.

\textbf{Proof.} Retain every random choice, measurement outcome, flag
and work bit of the bounded advice computation, making \(U\) a unitary
circuit. Verify its record reversibly. On valid records apply \(P_r\);
on invalid records prepare a fixed dummy vector. Orthogonality of the
retained records bounds the error on the valid part by \(\delta\). Two
unit vectors differ by at most two, so the invalid part contributes at
most \(2\sqrt\epsilon\). The comparison vector is
\(U|0\rangle\otimes|0,\Theta\rangle\). Applying the inverse of the
implemented \(U\) clears its advice and histories on that comparison
vector, without increasing the error.

Distinct input addresses remain orthogonal throughout the controlled
computation. Hence the pointwise error bound is an operator bound on
their span, with no factor equal to the number of addresses. The inverse
is the inverse finite circuit, so its use does not require guessing an
additional independent approximation phase. \(\square\)

The bounded bootstrap supplies \(U\), and the Gaussian theorem supplies
the uniform vector approximation to (5). Taking \(\delta=\tau/2\) and
\(\epsilon=\tau^2/16\) gives error at most \(\tau\). For the neighbors
of §2, this yields clean old-quotient class preparation in

\[
 N^{O(\log N+\log\log(4N))}
 \operatorname{poly}(\beta_{\rm original},\log c,\log(2/\tau)).
 \tag{7}
\]

The bound uses a freshly acquired short dual frame in the actual
neighbor metric; it does not use a numerical-\(c\) bound on a reused
physical frame.

The same principle applies to the canonical complete unit list. Sort and
pad the list of both signs of every unit; it has at most \(2N\) entries.
Amplified verified unit listing computes this unique finite list with
high probability. Compute, copy the list, and reverse the computation to
obtain a clean approximate list register. A clean occupancy bit has the
same price. This construction does not increase the probability mass
assigned to occupied addresses.

\section{4. All ordinary summands from a short primal
frame}\label{all-ordinary-summands-from-a-short-primal-frame}

We need a decomposition result for a different purpose: the summands
need not be unimodular.

\textbf{Theorem 3.} Let \(M\) be a positive integral lattice of rank
\(D\), with \(D\) supplied independent primal vectors \(\chi_i\) of
norms at most an integer \(P\geq2\). There is a bounded quantum
algorithm acquiring its full ordinary orthogonal atom decomposition with
failure at most \(\epsilon\), at cost

\[
 (DP)^{O(\log(2D))}\operatorname{poly}(\beta,\log(2/\epsilon)).
 \tag{8}
\]

Every output is a genuine orthogonal decomposition of \(M\). Off the
completeness event it may be a coarsening of the atom decomposition.

\textbf{Proof.} The basis-flag Gaussian construction uses the
independent primal frame to obtain a basis with Gram--Schmidt lengths at
most \(P\). It samples the Gaussian on \(M\), at \(s^2=dP^2\). Take
\(\nu=4Dd\) samples and cutoff \(s_*^2=dP^2(D+2d)/3\). The Gaussian mass
and proper-subspace arguments apply to this written lattice and its
dual; the dual is not assumed integral.

Use the label \((B_Y\bmod2^\kappa M,\operatorname{Gram}(B_Y),T_Y)\).
Integrality makes every pairing with the supplied \(\chi_i\) an integer.
From the first label and \(T_Y\), centered pairings recover a tuple
except on the already bounded Gaussian tail. The same reversible
subtraction proof gives vector error

\[
 \eta\leq\sqrt{3(\nu+D+D\nu)e^{-d}}+\epsilon_G
 \quad\text{when }2^\kappa\geq2dP^2.
 \tag{9}
\]

The finite group
\(\Gamma_I=\operatorname{Mat}_D(\mathbb Z/2^{\kappa-1}\mathbb Z)\), with
law \(X*Y=X+Y+2XY\), acts on the first label by \(I+2X\). A support
overlap is exactly an isometry of \(M\) congruent to identity modulo
two. Gram equality gives the isometry; the canonical HNF label makes it
transport the entire weighted tuple set. Thus this state hides the image
of \(O(M)[2]\).

We recall why this group describes all ordinary summands. The orthogonal
group of a positive lattice is finite. Its kernel modulo four is
trivial: if a nonidentity element in that kernel had prime order
\(\ell\), write it \(I+2^aA\), \(a\geq2\), with \(A\not\equiv0\pmod2\).
For odd \(\ell\), expansion of its \(\ell\)-th power, divided by \(2^a\)
and reduced modulo two, contradicts \(A\not\equiv0\). For \(\ell=2\),
divide by \(2^{a+1}\) instead. A nontrivial finite kernel would contain
such a prime-order element, so no kernel exists.

Reduction modulo four therefore embeds \(O(M)[2]\) into the additive
group of matrices \(I+2A\pmod4\). It consists of commuting involutions.
The maps \(p=(I-h)/2\) are exactly the integral self-adjoint idempotents
of \(M\). Their commuting products and complements form a finite Boolean
algebra with top \(I\). Its minimal nonzero projections are mutually
orthogonal, sum to \(I\), and are precisely the indecomposable ordinary
summands. There are at most \(D\) of them. The hidden finite subgroup
has at most \(D\) generators and intersects the next central layer
trivially.

The proved central-conversion algorithm consequently applies. With \[
 w=D^2+1,\quad
 \mu=D^2+\lceil\log_2(16\kappa(D+1))\rceil,
 \quad T=2\mu w^{\kappa-2},
\] it uses at most \(T\) preparations and fails with probability at most
\(1/16+T\eta\). This is the explicit tensor conversion and binary
Fourier algorithm of the subgroup chapter, not an additional
hidden-subgroup oracle.

A genuine output gives \(-p\) modulo \(2^{\kappa-1}\) in the actual
basis of \(M\). The integer readings \(b(p\chi_i,\chi_j)\) have absolute
value at most \(P^2\); centered lifting recovers them when
\(2^{\kappa-2}>P^2\). The independent-frame systems recover \(p\). On
arbitrary outputs, test \(p^2=p\), self-adjointness and actual integral
endomorphism membership. Every accepted projection is sound. Refine
\(I\) by these commuting projections, acquire their actual images by
HNF, and keep the longest valid list over repeated trials.

For a concrete simultaneous budget, start with \(d\geq9+4\ln D\), choose
the least \(\kappa\) satisfying \(2^\kappa\geq2dP^2\) and the lifting
bound, and double \(d\) until \[
 3072(\nu+D+D\nu)T^2\leq2^d.
\] Set \(\epsilon_G\leq1/(32T)\). Then (9) is at most \(1/(16T)\),
giving success at least \(7/8\). The loop reaches \(d=O(\log^2(2DP))\)
and \(\kappa=O(\log(2DP))\), because
\(\log T=O(\log(2D)(\log(2DP)+\log d))\). Repetition gives (8). The
primal frame and written Gram bound all recovered coordinates and
normal-form heights polynomially in the original \(\beta\); its exponent
does not grow through the construction. \(\square\)

\section{5. Isometry with a prescribed residue modulo
four}\label{isometry-with-a-prescribed-residue-modulo-four}

\textbf{Theorem 4.} Let \(L_1,L_2\) be positive integral lattices of
rank \(N\), with written Grams \(G_1,G_2\), and supplied independent
primal frames of norm at most \(P\). Given \(F\pmod4\), one can acquire
the unique isometry

\[
 U\in\operatorname{GL}_N(\mathbb Z),\qquad
 U^{\mathsf T}G_1U=G_2,\qquad U\equiv F\pmod4,
 \tag{10}
\] if it exists, within the cost of Theorem3 in dimension \(2N\) and
primal bound \(2P\). Every nonempty answer is exactly verified. There is
no existence promise.

\textbf{Proof.} Reject immediately unless \(F\) is invertible modulo two
and \(F^{\mathsf T}G_1F\equiv G_2\pmod4\). Form the integral parity-glue
lattice

\[
 M_F=\{(u,v)\in L_1\oplus L_2:u\equiv Fv\pmod{2L_1}\}
 \tag{11}
\] in the sum metric. It contains twice the direct sum, so the doubled
supplied frames give \(2N\) short independent primal vectors. HNF gives
its actual basis.

Suppose first that an isometry \(U\equiv F\pmod2\) exists. The
involution \(S(u,v)=(Uv,U^{-1}u)\) preserves \(M_F\). If \(u-Uv=2a\),
then \((I-S)(u,v)/2=(a,-U^{-1}a)\) belongs to \(M_F\). Its complementary
graph projection is integral as well, and

\[
 M_F=\{(a,U^{-1}a):a\in L_1\}
       \perp\{(a,-U^{-1}a):a\in L_1\}.                  \tag{12}
\]

Each graph has twice the \(L_1\) metric. By uniqueness of ordinary
atoms, each atom of \(M_F\) lies in one graph. Its projections to the
two factors are injective isometric images, and each atom of \(L_1\)
occurs twice as a first-factor image, once from each graph.

Apply Theorem3, compute actual coordinate images of its atoms and group
equal first-factor image lattices by HNF. Choose one graph per group
using a deterministic order. Their coordinate relations assemble an
integral isometry \(U'\equiv F\pmod2\). On every output, verify
injectivity, equality of the two coordinate norms, orthogonal direct-sum
coverage of both factors, and the resulting integral unimodular
isometry. Reject any failed reconstruction. On a complete decomposition
these tests succeed whenever a mod-two isometry exists.

Let \(p_i\) be the integral orthogonal projections onto the recovered
first-factor atoms. Any other isometry agreeing with \(U'\) modulo two
differs by signs on these atoms. For each \(i\), choose
\(\varepsilon_i\in\{1,-1\}\) satisfying
\(\varepsilon_i p_iU'\equiv p_iF\pmod4\). At most one sign works: a
nonzero direct summand is not contained in \(2L_1\). If all signs exist,
assemble \(U=\sum_i\varepsilon_i p_iU'\) and verify (10); otherwise
reject. Two verified solutions would differ by an isometry congruent to
identity modulo four, which is impossible by the lemma in Theorem3.
Complete decomposition finds the solution if one exists; incomplete
outputs can only give a verified solution or a false negative.
\(\square\)

This proof also explains the supplied-information boundary. The
algorithm uses a prescribed parity matching between the two lattices. It
does not search over all such matchings or provide an unrestricted
lattice-isomorphism oracle.

\section{6. A finite discriminant fiber above a coarse class
label}\label{a-finite-discriminant-fiber-above-a-coarse-class-label}

Return to the original unimodular \(L\), and assume \(c\geq3\) is odd.
In the common physical labeling of the neighbors, a full label contains
a physical basis \(B\) of \(K_A\), its Gram and a full-row-rank HNF
matrix \(T\). We now retain only \(B\pmod{2^j}\), with \(j\geq2\), while
keeping its original Gram \(Q=B^{\mathsf T}GB\) and \(T\). A Gram
originally expressed in \(b/c\) is first multiplied by \(c\).

Fix the common original cutoff \(\rho^2\). The fiber consists of all
integer matrices \(B\) satisfying

\[
 B^{\mathsf T}GB=Q,\qquad B\equiv\overline B\pmod{2^j},
 \qquad B\mathbb Z^N=K_A\text{ for a valid address }A,
 \qquad q((BT)_i)\leq\rho^2.
 \tag{13}
\]

The cutoff is tested from \(T^{\mathsf T}QT\). Reject malformed HNF
data, nonintegral or nonpositive \(Q\), \(\det Q\ne c^2\), singular
\(\overline B\pmod2\), or a failed cutoff. These are polynomial exact
tests.

\textbf{Theorem 5.} The complete fiber (13) can be acquired, with
failure at most \(\epsilon\), at cost

\[
 \exp\!\bigl(O(\log^2(2N)+\log^2(2c))\bigr)
 \operatorname{poly}(\beta,\log(2/\epsilon)).             \tag{14}
\]

Here \(\beta\) includes the original and coarse-label heights, with a
fixed polynomial exponent. Every listed matrix is exactly verified. The
number of fiber members is at most \[
 S(c)=(c^2+1)^{1+\lfloor\log_2(c^2)\rfloor}.
 \tag{15}
\]

\textbf{Proof.} Let \(K_0=\mathbb Z^N\) with Gram \(Q\). Its
discriminant group \(K_0^\#/K_0\) has \(c^2\) elements. Smith normal
form gives its elements and group operations. Every subgroup is
generated by at most \(\lfloor\log_2(c^2)\rfloor\) elements, because
adjoining a needed generator doubles the generated subgroup's order.
Enumerate these tuples, form their subgroups and deduplicate them. This
costs at most (15) times a polynomial in numerical \(c\), \(N\) and
\(\beta\), without a factorization assumption.

For each subgroup of order \(c\), acquire its preimage
\(E\subseteq K_0^\#\). Retain it only if its Gram is integral. Then
\([E:K_0]=c\) and \(\det E=\det Q/c^2=1\). Thus we have acquired all
integral unimodular overlattices of \(K_0\) of index \(c\).

Write \(T_E\) for an acquired basis of \(E\) in \(K_0\)-coordinates. The
matrices \(cT_E\) and \(T_E^{-1}\) are integral. Since \(c\) is odd, the
prescribed residue extends uniquely to \[
 F_E=\overline B T_E\pmod4.                              \tag{16}
\] Equivalently, \(K_0/4K_0\to E/4E\) is an isomorphism at odd index.

Acquire verified independent dual vectors of length at most \(12N\) in
\(E\); they are primal because \(E\) is unimodular. Do the same once for
\(L\). Theorem4 now tests the unique prescribed mod-four isometry
\(U_E:E\to L\). For every returned isometry put \(B=U_ET_E^{-1}\) and
test all of (13), including the full modulus \(2^j\). Test that
\(L/B\mathbb Z^N\) is cyclic of order \(c\), recover its primitive
annihilator line under \(G\), and test its isotropy modulo \(c\). These
last two tests are necessary at composite \(c\); they are not inferred
from the order of the discriminant subgroup.

Every true fiber member appears: its inverse image of \(L\) is one of
the enumerated overlattices, and the corresponding isometry satisfies
(16). Conversely all accepted outputs satisfy the exact physical
conditions. Each extension has at most one matching isometry modulo
four, so the list length is bounded by (15).

There is also at most one full \(B\) in the fiber for a fixed physical
address. Two such bases would give an isometry of that \(K_A\) congruent
to identity modulo four, because \(4L\cap K_A=4K_A\) at odd index. Hence
they coincide. We list and deduplicate full physical matrices; we do not
identify different embeddings without proof. In particular,
principal-two automorphisms cannot create an unaccounted multiplicity in
this mod-four fiber. This uniqueness is not asserted for a merely
mod-two label.

All lattice transports have polynomial bit height. Each per-extension
isometry test has a fresh short primal frame on the unimodular \(E\), so
its cost is independent of the numerical size of the tuple cutoff. Apply
the failure union bound over (15) and the bounded number of
advice/isometry subcalls, and sort the verified outputs. Their
individual quasipolynomial dimension cost multiplied by (15) gives (14).
No enumeration of the much larger set of all possible physical addresses
occurs. \(\square\)

\section{7. Coherent normalization of the acquired
fiber}\label{coherent-normalization-of-the-acquired-fiber}

The sorted full list in Theorem5 is a deterministic classical function
of the coarse label. A failed quantum run may return a verified partial
list, but with probability at least \(1-\epsilon\) the entire list is
the same canonical correct list. All loops and registers are bounded by
the input-height bound and (15).

A useful general cleanup fact is the following. If a bounded quantum
computation outputs a fixed classical function \(f(z)\) with error
probability at most \(\epsilon\) on every input \(z\), retain all work,
copy the output and run the inverse computation. The resulting clean
function register has vector error at most \(2\sqrt\epsilon\). Indeed
copying the computed value differs from copying the fixed correct value
only on the bad subspace, whose norm is at most \(\sqrt\epsilon\). The
inverse preserves that distance. Because the input register remains,
this is again uniform for arbitrary entangled input superpositions.

Apply this fact to the entire fiber list. If its acquired length is
\(f>0\), bounded controlled rotations prepare a uniform index in
\(\{1,\ldots,f\}\); reversible lookup gives the corresponding matrix
\(B\). Distinctness permits uncomputing the index from the list and
\(B\), and inverse clean computation removes the list. All numerical
list sizes are bounded by (15), so the lookup and rotations, without
assuming quantum random-access memory, have polynomial cost in that
displayed size and in the required bit accuracy. For an empty list
retain an explicit empty flag. This prepares a normalized uniform fiber
state with all approximation errors charged, without postselection or a
counting oracle.

The Gaussian weights are compatible with this finite normalization. If
\(B,B'\) lie in one fiber, then \(B'B^{-1}:K_A\to K_{A'}\) is an
isometry. It gives a weight-preserving bijection of the entire cutoff
tuple sets, so their class-state normalizers are exactly equal. The
particular tuples \(BT\) and \(B'T\) also have identical weights, since
both tuple Grams equal \(T^{\mathsf T}QT\). Thus a positive uniform
address superposition has equal conditional amplitudes on this fiber. An
arbitrary nonuniform superposition retains its actual coefficients; it
is not replaced by a uniform one.

The listed physical matrices determine their old labels and every finite
central-translation residue in a supplied orbit test. Computable
character phases can therefore be attached to the finite fiber. Proving
that a subsequent shared-group tensor construction has the required
action and cancellation is a separate task. The theorems here acquire
the fiber above a supplied label; they do not acquire all such labels,
find an unknown reflection, or supply a shortest-vector success
probability.

\section{8. Sources and exact scope}\label{sources-and-exact-scope-3}

The operative published chapters are in manuscript/advent-2026-working
at commit112dda06\allowbreak{}ebd5e998\allowbreak{}d6a3217f\allowbreak{}d7bb4b88\allowbreak{}3e730ffe:

\begin{itemize}
\tightlist
\item
  \href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/GAUSSIAN_CLASS_STATE.md}{Gaussian
  and class-state preparation}, SHA256
  f8b53630\allowbreak{}4273aac7\allowbreak{}7aa72a28\allowbreak{}93e0b812\allowbreak{}49a316bb\allowbreak{}d402d4ea\allowbreak{}fc29c208\allowbreak{}b9d53d31,
  especially the basis-flag construction and Sections4-5.
\item
  \href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/SUBGROUP_RECOVERY.md}{Subgroup
  conversion and recovery}, SHA256
  347d96b0\allowbreak{}acdf1e05\allowbreak{}92159ed1\allowbreak{}a018ff1c\allowbreak{}a8cb6fa9\allowbreak{}3ea0608d\allowbreak{}b0384135\allowbreak{}cd33e1a5,
  including its complete central-character conversion and
  preparation-count proof.
\item
  \href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{Fourier
  sampling and short-dual bootstrap}, SHA256
  46fa7ba3\allowbreak{}482be671\allowbreak{}128827f3\allowbreak{}2d7525e0\allowbreak{}44eba3ea\allowbreak{}63241625\allowbreak{}02c52e86\allowbreak{}6badb63a,
  especially the bounded acquisition in Section6 and ordinary unit
  pipeline in Section7.
\end{itemize}

These complete chapters retain their independent full reviews; the
operative bodies were refreshed for the constructions here. The
analytical predecessors, reviewed at the following private source
snapshots, are the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/COMMENSURABLE_SHORT_LINES_AND_COMMON_ACTION_CLASS_STATES.md}{common-action
state}
(e18c6a4e\allowbreak{}dd25e3c4\allowbreak{}596c9d59\allowbreak{}b3a08ff7\allowbreak{}8c31e3fe\allowbreak{}c471de88\allowbreak{}e5d32209\allowbreak{}c4019bc3),
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ORDINARY_SUMMANDS_OF_LOW_MODULUS_SUBLATTICES_AND_REFLECTION_INCIDENCE.md}{ordinary
low-modulus summands}
(c1821904\allowbreak{}779e36f5\allowbreak{}1c3a7949\allowbreak{}30015131\allowbreak{}12bed7da\allowbreak{}3811645c\allowbreak{}d8a635c0\allowbreak{}b5901e74),
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/COHERENT_SHORT_ADVICE_CLEANUP_AND_BINARY_HEIGHT_NEIGHBOR_COSTS.md}{coherent
advice cleanup}
(9d000c7c\allowbreak{}001aef8a\allowbreak{}b45d6158\allowbreak{}870986d8\allowbreak{}54f4ecda\allowbreak{}bf45a772\allowbreak{}621d56c4\allowbreak{}2f384e6c), and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/PARITY_GLUE_ISOMETRY_AND_DISCRIMINANT_FIBER_ACQUISITION.md}{parity-glue/fiber
acquisition}
(25cb3dc9\allowbreak{}0df475cb\allowbreak{}93771475\allowbreak{}e2686ea8\allowbreak{}9997f0a6\allowbreak{}0fddaee6\allowbreak{}438de1c3\allowbreak{}65466184).

The new proofs explain the concrete lattice inputs, coherent cleanup,
ordinary-summand transfer, prescribed-residue isometry decoder and
finite-fiber normalization. Shared-group tensor conversion and
unrestricted shortest-vector coverage are not asserted. No mathematical
program, experiment, test or build was used to prepare this chapter.

\chapter{10. Square-norm neighbors and exact original-coset
search}\label{square-norm-neighbors-and-exact-original-coset-search}

\textbf{Working manuscript companion --- 10 December 2026.}

The preceding chapter constructs integral neighbors and computes their
ordinary orthogonal factors. This chapter explains how to use a neighbor
without losing the original lattice problem. The essential point is to
process both finite quotients: the original lattice modulo its
intersection with the neighbor, and the neighbor modulo that same
intersection. A shortest vector of the neighbor need not be an original
vector, and an original shortest vector need not belong to the neighbor.
Neither difficulty requires a minimum-retention assumption when both
quotients are affordable.

We then construct a polynomial-size family of unimodular neighbors from
the input. Every neighbor has an explicit unit direction. The exact
algorithm has quasipolynomial cost when at least one acquired neighbor
has only polylogarithmic-dimensional orthogonal factors. This is a
measured sufficient condition, not a theorem that all inputs satisfy it.

\section{1. Two lattices in the same rational metric
space}\label{two-lattices-in-the-same-rational-metric-space}

Let \(L\) and \(E\) be full lattices in the same positive definite
rational inner-product space. Write \(q(x)=b(x,x)\), and put

\[
 C=L\cap E,\qquad a=[L:C],\qquad b_0=[E:C].
 \tag{1}
\]

The subscript in \(b_0\) distinguishes the index from the inner product.
Rational HNF computes the actual intersection and both finite quotient
groups. All norms below use the original inner product. Suppose a
verified orthogonal direct sum is supplied:

\[
 E=E_1\perp\cdots\perp E_m,
 \qquad R=\max_i\operatorname{rank}E_i.
 \tag{2}
\]

The factors need not be indecomposable. Let \(A=E/C\), and let
\(\rho:E\to A\) be the quotient map. For each factor define

\[
 K_i=E_i\cap C,\qquad A_i=\rho(E_i).
\]

The lattice \(K_i\) has full rank in \(E_i\), with index
\(|A_i|\le b_0\). Compute a representative \(z_i(\alpha)\in E_i\) for
each \(\alpha\in A_i\). Also choose representatives
\(\ell_1,\ldots,\ell_a\) of \(L/C\), taking one representative to be
zero.

\textbf{Theorem 1 (exact search through a commensurable orthogonal
lattice).} Given the data above, exact closest-vector search in \(L\),
for any rational target \(t\), and exact shortest-nonzero-vector search
in \(L\), have deterministic cost

\[
 \operatorname{poly}(a,b_0,m,\beta,\operatorname{bits}(t))\,2^{O(R)}.
 \tag{3}
\]

Here \(\beta\) includes the written bases, Gram and coordinate maps; the
exponent on their bit length is absolute. There is no assumption that a
shortest vector of \(L\) lies in \(E\).

\textbf{Proof.} Fix an outer representative \(\ell_j\), and project
\(t-\ell_j\) orthogonally onto each factor, obtaining \(t_i\). For every
attained residue \(\alpha\in A_i\), compute

\[
 d_i(j,\alpha;t)
   =\min_{k\in K_i}q\bigl(t_i-z_i(\alpha)-k\bigr).
 \tag{4}
\]

This is one ordinary exact CVP in rank at most \(R\). Store an actual
minimizing vector \(u_i=z_i(\alpha)+k\), not only its distance.

Orthogonality gives the exact identity

\[
 \operatorname{dist}(t,L)^2
   =\min_{1\le j\le a}\ %
      \min_{\alpha_1+\cdots+\alpha_m=0\text{ in }A}
          \sum_{i=1}^m d_i(j,\alpha_i;t).
 \tag{5}
\]

Indeed the zero residue condition says precisely that
\(\sum_i u_i\in C\), so \(\ell_j+\sum_i u_i\) belongs to the original
lattice. Conversely every original vector lies in exactly one outer
coset and has a unique orthogonal component decomposition in that coset.
A dynamic program over the accumulated element of \(A\) computes the
inner minimum. It has \(b_0\) states and at most \(m b_0^2\) transitions
for each \(j\). Predecessor pointers recover an actual closest vector of
\(L\).

For SVP set \(t=0\). A nonzero outer coset cannot produce the zero
vector. In the zero outer coset, add a Boolean state recording whether a
nonzero component was selected. For a nonzero residue every component
representative is nonzero. At residue zero retain two alternatives: the
zero vector and a shortest nonzero vector of \(K_i\). The latter
requires one SVP call. Orthogonality makes the total vector nonzero
exactly when at least one component is nonzero. Selecting the terminal
state with zero total residue and a nonzero component therefore gives
exact SVP.

There are at most \(a m b_0\) CVP calls, at most \(m\) additional SVP
calls, and \(O(a m b_0^2)\) transitions. Exact rank-\(r\) SVP and CVP
take \(2^{O(r)}\) times a polynomial in the basis and target bit
lengths. This proves (3). In particular a large numerical target
distance does not cause a numerical scan. \(\square\)

This theorem is finite-group dynamic programming on actual lattice
cosets. It neither prepares a normalized shell state nor assumes
knowledge of a shell. Only one least-cost representative per component
residue is needed; exponentially many tied words need not be listed.

\section{2. A primitive square-norm
direction}\label{a-primitive-square-norm-direction}

Now assume \(L\) is integral unimodular of rank \(N\). Suppose
\(u\in L\) is primitive and

\[
 q(u)=s^2,\qquad s\in\mathbb Z_{>0}.
\]

Unimodularity and primitivity imply that \(b(u,L)=\mathbb Z\). Choose
\(v\in L\) with \(b(u,v)=1\), and set

\[
 B=L\cap u^{\perp},\quad z=v-u/s^2,\quad
 M=B+\mathbb Z(sz),\quad E=\mathbb Z(u/s)\perp M.
 \tag{6}
\]

\textbf{Proposition 2.} The lattice \(E\) is integral unimodular, and

\[
 T=L\cap E=B+\mathbb Z(sv),\qquad
 [L:T]=[E:T]=s.
 \tag{7}
\]

Both quotients are cyclic; \(v\) generates \(L/T\), and \(u/s\)
generates \(E/T\).

\textbf{Proof.} The vector \(z\) is in the metric dual \(B^\#\). Its
class modulo \(B\) has order exactly \(s^2\): if \(nz\in B\), then
\((n/s^2)u\in L\), so primitivity forces \(s^2\mid n\). Since
\([L:\mathbb Zu+B]=s^2\), taking Gram determinants gives
\(\det\operatorname{Gram}(B)=s^2\). Thus \(z\) generates the whole
discriminant group \(B^\#/B\).

The extension \(M/B\) has order \(s\). It is integral because its
generator pairs integrally with \(B\) and

\[
 q(sz)=s^2q(v)-1\in\mathbb Z.
\]

Its Gram determinant is therefore one. Adjoining the perpendicular unit
\(u/s\) proves the first assertion. Finally \(sz=sv-u/s\) shows that
\(E=T+\mathbb Z(u/s)\). An element \(t+k u/s\), with \(t\in T\), lies in
\(L\) exactly when \(s\mid k\). This proves the intersection and index
formulas, including \(s=1\). \(\square\)

All these lattices are computed by rational linear algebra and integer
normal forms. Constructing them does not enumerate an index. Theorem 1
applies with \(a=b_0=s\); every word it returns is checked in the
original lattice and original metric.

\section{3. Acquiring a polynomial family from the
input}\label{acquiring-a-polynomial-family-from-the-input}

The quantum short-dual bootstrap proved earlier supplies \(N\)
independent vectors of length at most \(P=12N\). They belong to \(L\)
itself because \(L=L^\#\). Their membership, independence and length
bounds are verified. For \(N<5\), fixed-dimensional exact lattice
algorithms already suffice, so assume \(N\ge5\).

Choose five of these vectors \(w_1,\ldots,w_5\). The unimodular
Minkowski bound gives \(\mu(L)\le N\), where \(\mu\) denotes the squared
minimum. Consequently every first vector \(x\) has integer readings

\[
 |b(w_i,x)|\le P\sqrt N.
\]

Enumerate all five-tuples \(a\in[-M_0,M_0]^5\cap\mathbb Z^5\), where
\(M_0=\lceil P\sqrt N\rceil\). If \(a\ne0\), choose a nonzero pivot
\(a_j\) and take the four vectors

\[
 v_i=a_jw_i-a_iw_j\qquad(i\ne j).
 \tag{8}
\]

They are independent, have length at most \(2M_0P\), and are
perpendicular to any vector with readings \(a\). For \(a=0\), use the
first four \(w_i\). Their positive integral Gram \(H_a\) has entries
bounded by \(H=4M_0^2P^2\).

We use two classical quadratic-form theorems. Meyer's theorem says that
an indefinite rational quadratic form in at least five variables has a
nontrivial rational zero. Cassels' bound says that an isotropic integral
form \(\sum f_{ij}X_iX_j\) in five variables has a nonzero integer zero
with maximum coordinate at most \((3\sum|f_{ij}|)^2\). Applied to

\[
 F_a(y,t)=y^{\mathsf T}H_a y-t^2,
\]

these give a zero in the box of radius \(C_0=[3(16H+1)]^2\). A search of
this fixed five-dimensional box is polynomial in the numerical dimension
\(N\). Positivity gives \(t\ne0\) and \(u_0=\sum y_i v_i\ne0\). Divide
\(u_0\) by the gcd of its original coordinates. The primitive result
\(u\) has an integral norm which is a rational square, hence
\(q(u)=s^2\) for an integer \(1\le s\le C_0\).

Every branch therefore produces an actual square-norm neighbor. For each
original first vector, its true five readings occur, and that branch
produces a perpendicular \(u\). This proves a covering statement without
supplying a first vector. The stronger two-quotient reader does not
require perpendicularity: any tractable neighbor from the family can be
used.

\section{4. The precise resulting
algorithm}\label{the-precise-resulting-algorithm}

Acquire a verified ordinary orthogonal decomposition of each neighbor
\(E\), using the earlier quantum summand algorithm. A verified
coarsening is sufficient; an undecomposed remainder may be kept as one
block. Let \(R_*\) be the least maximum block rank among the acquired
decompositions. Select a neighbor achieving it and apply Theorem 1 to
that neighbor alone.

The numerical family size and its indices \(s\le C_0\) are polynomial in
\(N\). All original-coordinate heights remain polynomial in the original
input bit length: short physical vectors have coordinate sizes
controlled by the cofactors of the original Gram, and the subsequent
kernels, gcds and HNF operations preserve polynomial bit height. Fresh
short advice on each unimodular neighbor has the same proved bit
contract. Exact CVP on the component cosets depends on target bits
rather than target magnitude.

The total cost is quasipolynomial quantum preprocessing, followed by

\[
 2^{O(R_*)}\operatorname{poly}(N,\beta,\operatorname{bits}(t),\log(2/\epsilon)).
 \tag{9}
\]

Failure probabilities are allocated over the polynomial family. Every
decomposition and every returned original vector is verified; an
incomplete decomposition affects the measured cost, not the validity of
exact processing. With a declared block budget the algorithm may stop at
the first verified neighbor meeting it. Thus
\(R_*=\operatorname{polylog}N\) gives quasipolynomial exact search, and
\(R_*=O(\log N)\) gives a polynomial classical search phase.

The guaranteed unit direction removes one dimension. It does not bound
the other factor's indecomposable rank. No all-input bound on \(R_*\) is
proved here.

\section{5. The residual problem is one cyclic
packet}\label{the-residual-problem-is-one-cyclic-packet}

The algebra of Proposition 2 also identifies the remaining high-rank
calculation exactly. Since \(L=B+\mathbb Zv\) and \(v=u/s^2+z\),

\[
 q(b+mv)=m^2/s^2+q(b+mz).
\]

Changing \(m\) by \(s^2\) changes \(mz\) by a vector of \(B\). Hence

\[
 \mu(L)=\min\left\{\mu(B),s^2,
   \min_{1\le j<s^2}\left[
     \frac{\operatorname{dist}(j,s^2\mathbb Z)^2}{s^2}
       +\operatorname{dist}(jz,B)^2\right]\right\}.
 \tag{10}
\]

The terms \(\mu(B)\) and \(s^2\) handle the two nonzero possibilities in
the zero residue. Thus all remaining affine targets lie on one known
rational line, in a cyclic discriminant group of order \(s^2\), whose
pairing is \(b(jz,kz)=-jk/s^2\pmod{\mathbb Z}\). Its Fourier phases are
explicit. Computing that finite transform does not by itself compute the
closest vectors in (10); a coherent use of the packet must specify its
physical states and their preparation costs.

\section{6. Sources and relation to the
repository}\label{sources-and-relation-to-the-repository}

The full quantum short-advice and ordinary summand constructions are
developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{the
bootstrap chapter} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_NEIGHBORS_AND_FINITE_ISOMETRY_FIBERS.md}{the
preceding neighbor chapter}. The classical quadratic-form imports are
stated in Fukshansky's
\href{https://www1.cmc.edu/pages/faculty/lenny/papers/cassels.pdf}{survey
of Cassels' theorem}, introduction and Theorem 1.1. The exact
\(2^{O(r)}\) lattice-search interface, including polynomial basis and
target bit dependence, is
\href{https://cseweb.ucsd.edu/~pvoulgar/files/voronoi.pdf}{Micciancio--Voulgaris},
Theorem 3.1 and Corollaries 3.2--3.3.

The detailed research proofs are the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SQUARE_LINE_NEIGHBOR_BANKS_AND_EXACT_CYCLIC_RESIDUE_MINIMIZATION.md}{square-line
bank and all-coset processor} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SQUARE_LINE_CYCLIC_DISCRIMINANT_PACKETS_AND_RECURSIVE_SYNDROMES.md}{cyclic
discriminant packets}. The ordinary five-reading construction and the
proposal to process both quotients arose in the recorded collaboration
with the companion
\href{https://github.com/sashakolpakov/hooiwagen/blob/9db5675a80ded2314718e71f5a45589998ca8313/research-audits/dyadic-single-row/UNIMODULAR_NEIGHBORS_ALONG_A_SUPPLIED_FIELD_LINE.md}{field-line
neighbor research}; the first note records that provenance and its
reviewed source identity. The proof above concerns the actual ordinary
square-line construction; it does not assume a supplied shortest field
line or a generic bound on the remaining block ranks.

\chapter{11. Coherent Gaussians on attained
projections}\label{coherent-gaussians-on-attained-projections}

\textbf{WORKING MANUSCRIPT.} This chapter gives the complete preparation
proof for a written rational cold subspace, with its exponential rank
and inverse-accuracy costs. It does not establish unrestricted exact
SVP. The remaining orthogonal lattice must satisfy its stated
broad-width guard.

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/GAUSSIAN_CLASS_STATE.md}{Gaussian
chapter} fixes the positive-amplitude convention and finite-register
model. The separately proved
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FIXED_WIDTH_GAUSSIAN_CORRECTION_AND_ELEMENTARY_POSITIVE_POLAR_PREPARATION.md}{fixed-width
correction and positive polar circuit} supplies the one constant-success
cleanup used below. Deterministic exact CVP in the cold dimension is an
explicit classical input theorem. The counting reduction is proved here,
rather than importing a clean classical sampler.

\section{1. Two statements}\label{two-statements}

\textbf{Low-rank preparation.} Let \(G\) be a positive rational \(k\) by
\(k\) Gram matrix, \(k\ge 1\), let \(t\) be rational, and let
\(0<\epsilon <1/4\). There is a finite quantum circuit preparing the
positive state on \(\mathbb Z^{k}\) with amplitudes proportional to

\begin{align*}
 & \exp (-\pi  (z-t)^{t} G (z-t)/2)
\end{align*}

to vector-norm error \(\epsilon\), with all work registers clean to the
same error. Its cost is

\begin{align*}
 & 2^{O(k)} \operatorname{poly}(\beta ,1/\epsilon ), \tag{1}
\end{align*}

where \(\beta\) is the complete input bit length and the polynomial
exponents are absolute. The circuit is uniform on bounded-height
coherently controlled inputs. The inverse-polynomial precision
dependence in (1) is intentional: this is not the fixed-width
\(\operatorname{poly}(\log (1/\epsilon ))\) theorem.

\textbf{Projected cooling.} Let \(L\) be a written rational lattice in a
positive rational metric \(q\), and let \(U\) be a written rational
subspace of its span, of dimension \(k\). Put

\begin{align*}
 & P=\operatorname{pr}_{U} L,       K=L \cap  U^{\perp}.
\end{align*}

Give \(U\) any positive rational quadratic form \(A\). On \(K\) give the
form \(q/w^{2}\), where the written basis of \(K\) satisfies the fixed
broad-width guard of the fixed-width correction note. Then the positive
original-word state with amplitudes proportional to

\begin{align*}
 & \exp (-\pi  [ A(\operatorname{pr}_{U}(x-t)) \\
 & + q(\operatorname{pr}_{U^{\perp}}(x-t))/w^{2} ]/2), x \in  L, \tag{2}
\end{align*}

can be prepared at cost (1), times a polynomial in the full original
input, the fixed-width guard parameter and \(\log (1/\epsilon )\). There
is no enumeration of an index between an auxiliary orthogonal lattice
and \(L\). The lattice \(P\) is the actual attained projection, and
every \(p \in  P\) has an actual original lift. No claim that the broad
residual contains a minimum with useful probability is made.

For \(k=O(\log  N)\), inverse-quasipolynomial \(\epsilon\) and
polynomial additional data, these costs are quasipolynomial in \(N\).
More generally the exponent in (1), and \(1/\epsilon\), are charged
literally. Taking \(k=N\) gives an exponential algorithm, not an
unrestricted quasipolynomial one.

\section{2. Classical counting, with the affine-hash
proof}\label{classical-counting-with-the-affine-hash-proof}

Stephens-Davidowitz, *Discrete Gaussian Sampling Reduces to CVP and
\(\mathrm{SVP}^{*}\), arXiv:\(1506.07490v4\), Theorem 3.5, establishes
the dimension-preserving approximate-counting reduction. We give the
elementary independent-affine-hash version needed here, including its
closed-ball convention. The deterministic exact CVP algorithm of
Micciancio--Voulgaris supplies each query in \(2^{O(k)}\) times a fixed
polynomial in written bits. No quantum state-preparation conclusion is
imported from either classical algorithm.

The first source was checked at
\url{https://arxiv.org/pdf/1506.07490v4}, pages 13--16; the second is
\url{https://cseweb.ucsd.edu/~pvoulgar/files/voronoi.pdf}, with its
exact CVP interface reviewed in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SQUARE_LINE_NEIGHBOR_BANKS_AND_EXACT_CYCLIC_RESIDUE_MINIMIZATION.md}{square-line
neighbor note}. For any rational positive Gram, rational affine shift
and rational squared radius, a nonempty ball's count can be approximated
multiplicatively within \(\exp (\eta )\), with failure at most \(\nu\),
in

\begin{align*}
 & 2^{O(k)} \operatorname{poly}(\beta ,1/\eta ,\log (1/\nu )). \tag{3}
\end{align*}

Here is a proof of that counting interface. Write source points as
\(Bz\) with \(z \in  \mathbb Z^{k}\), and order them by increasing
squared distance to the target, breaking ties by any fixed order. The
first \(M<p\) points have distinct residues modulo \(p\). Otherwise two
of these points differ by \(p\) times a nonzero lattice word. The
\(p-1\) internal division points on their segment are lattice points,
and strict convexity of squared distance makes ALL their distances
smaller than the larger endpoint distance. The other endpoint is no
later than that endpoint. The latter therefore has rank at least
\(p+1\), a contradiction. The order and the first \(M\) points are only
used in the proof; they are not acquired.

Choose independent uniform \(a\in\mathbb F_p^k\) and
\(c \in  \mathbb F_p\), and test the affine condition \(a\cdot z=c\).
Each fixed word satisfies it with probability \(1/p\). Two words with
distinct residues satisfy it together with probability \(1/p^{2}\),
since their two augmented vectors \((z,1)\) are linearly independent. If
\(a\) is nonzero, the condition defines an explicitly computed affine
coset of an index-\(p\) full-rank sublattice; exact CVP tests its
intersection with the CLOSED ball. If \(a=0,c=0\), test the full source;
if \(a=0,c\ne 0\), the test is false. Thus the exceptional zero normal
is handled exactly, rather than conditioning the hash and changing its
probabilities.

Let \(C_{\mathrm{ball}}\) be the unknown count, let \(N_0\ge 1\) be a
rational comparison threshold, and let \(0<\eta \le 1/4\). Choose a
prime

\begin{align*}
 & 100N_0/\eta  \le  p \le  200N_0/\eta ,
\end{align*}

with harmless integer rounding of the endpoints. If
\(C_{\mathrm{ball}}\le N_0\), a union bound gives hit probability at
most \(N_0/p\), without any distinctness assumption. If
\(C_{\mathrm{ball}}>(1+\eta )N_0\), select its first
\(M=\lceil (1+\eta )N_0\rceil <p\) points. They are distinct modulo
\(p\) by the segment argument. The first two Bonferroni terms give hit
probability at least

\begin{align*}
 & M/p - M(M-1)/(2p^{2}) \\
 & \ge  (1+\eta )N_0/p - 9N_0^{2}/(2p^{2}) \\
 & \ge  N_0/p + (9/10)\eta  N_0/p.
\end{align*}

We used \(M\le 3N_0\) and \(p\ge 100N_0/\eta\). The gap between the low
and high cases is at least a fixed multiple of \(\eta ^{2}\), because
\(p\le 200N_0/\eta\). \(O(\eta ^{-4} \log (1/\nu ))\) independent exact
closed-ball tests therefore distinguish these cases with failure at most
\(\nu\), by the elementary bounded-variable concentration inequality. A
frequency below the middle threshold means LOW count, and a frequency
above it means HIGH count; answers in the promise gap may be arbitrary.
These conventions avoid the reversed displayed decision label and
boundary inequality in the cited paper's pseudocode; its probability
argument and theorem agree with this comparison.

Empty balls are detected by exact CVP. The coordinate box containing the
ball bounds the binary length of \(C_{\mathrm{ball}}\). A geometric
sequence of rational count thresholds converts the comparison to (3),
with a union-bound failure allocation; its length is polynomial in that
bit bound and \(1/\eta\). Every CVP query has the same rank and metric.
This proof works also in rank one; no auxiliary dimension or assumed
independent distribution of more than two hash events is needed.

For clarity about uniform circuit costs, prime searches and
probabilistic loops in this interface are capped with an explicit
additional failure allocation. Candidate primes have polynomial binary
length, are checked exactly, and can be sought by independent trials
with a polynomially bounded expected waiting time. The capped algorithm
has a fixed polynomial bound on random bits and operations. Exact CVP is
deterministic. Thus (3) is a bounded classical circuit with random bits,
not an expected-time subroutine silently inserted into a unitary.

\section{3. Relative Gaussian mass from positive ball
counts}\label{relative-gaussian-mass-from-positive-ball-counts}

We derive the mass interface needed below. Let
\(Q(z)=(z-t)^{t} G(z-t), d^{2}=\min _{z \in  \mathbb Z^{k}} Q(z)\), and

\begin{align*}
 & Z=\sum _{z} \exp (-\pi  Q(z)).
\end{align*}

Exact CVP obtains \(d^{2}\). A rational lower bound \(\ell >0\) on the
lattice minimum is available from
\(\ell ^{2}\le 1/\operatorname{trace}(G^{-1})\). Its binary length is
polynomial. Packing disjoint \(\ell /2\)-balls gives

\begin{align*}
 & \#\{z:Q(z)\le r^{2}\} \le  (1+2r/\ell )^{k}. \tag{4}
\end{align*}

Consequently there is a polynomial numerical cutoff \(T\) in \(k\), the
written bit length and \(\log (1/\delta )\) such that

\begin{align*}
 & \sum _{Q(z)>d^{2}+T} \exp (-\pi  Q(z)) \le  \delta  \exp (-\pi  d^{2}). \tag{5}
\end{align*}

Here only logarithms of \(\ell ^{-1}\) and \(d\) occur. For an explicit
coarse choice, choose an integer \(A\ge 1\) with \(\ell ^{-1}\le 2^{A}\)
and \(d\le 2^{A}\), and set

\begin{align*}
 & T=100 (k+1)^{2} (A+\lceil \log _{2}(1/\delta )\rceil +2)^{2}.
\end{align*}

To verify (5), divide the tail into excess-energy intervals
\([T+j,T+j+1]\). After dividing by \(\exp (-\pi  d^{2})\), the \(j\)-th
interval contributes at most

\begin{align*}
 & (1+2 \sqrt{d^{2}+T+j+1}/\ell )^{k} \exp (-\pi (T+j)).
\end{align*}

The logarithm of its polynomial factor is at most

\begin{align*}
 & k[3+2A+\log (T+2)+\log (j+1)]
\end{align*}

after enlarging harmless absolute constants. Using
\(k \log (j+1)\le j+O(k \log (k+1))\) bounds the sum by a constant times
\(\exp (-\pi  T+O(k(A+\log (T+2)+\log (k+1))))\). The displayed \(T\)
exceeds this bound with the required margin. This deliberately loose
cutoff has polynomial numerical size and avoids any scan to the possibly
binary-large number \(d^{2}\).

For the requested log accuracy \(\eta\), use
\(\delta \le \eta /100 \in (5)\), choose the rational
\(\Delta =\eta /100\), put
\(M=\lceil T/\Delta \rceil , r_{i}^{2}=d^{2}+i \Delta\), and
\(N_{i}=\#\{z:Q(z)\le r_{i}^{2}\}\). With exact counts put

\begin{align*}
 & W=\sum _{i=0}^{M-1} N_{i} [\exp (-\pi  i \Delta )-\exp (-\pi (i+1)\Delta )] \\
 & +N_{M} \exp (-\pi  M \Delta ). \tag{6}
\end{align*}

Every point through \(r_{M}\) contributes
\(\exp (-\pi  \lceil (Q(z)-d^{2})/\Delta \rceil  \Delta )\), with an
exact grid point assigned its exact index. Thus its contribution differs
from \(\exp (-\pi (Q(z)-d^{2}))\) by a factor between
\(\exp (-\pi  \Delta )\) and 1. Equation (5) controls the omitted tail
relative to \(Z\), because \(Z\ge \exp (-\pi  d^{2})\). Replacing all
\(N_{i}\) by multiplicative \(\eta /20\) approximations and using the
positivity of every weight in (6) gives log \(W\) to additive
\(O(\eta )\), with failure at most \(\nu\) after a union bound.

In particular we compute

\begin{align*}
 & \log  Z=-\pi  d^{2}+\log  W+O(\eta ) \tag{7}
\end{align*}

in the cost (3), with a larger fixed polynomial. Large \(d^{2}\) causes
no numerical loop and no loss of relative significance: retain the large
term \(-\pi  d^{2}\) separately, evaluate (6) with positive scaled
weights, and request enough binary digits of \(\pi\) for an additive
\(\eta\) error in its product with \(d^{2}\). That requires polynomially
many bits. The binary length of every \(N_{i}\) is polynomial by (4).
Differences of adjacent exponentials in (6) are evaluated with a
relative-error expm1 calculation or the elementary power series, not by
an unguarded subtraction.

This gives a randomized additive-log-mass estimator uniform for every
bounded-height shifted lattice and positive rational metric. It is not a
multidimensional exact \(\theta\) evaluator, and its accuracy cost is
polynomial in \(1/\eta\).

\section{4. Preparing residue bits using mass
ratios}\label{preparing-residue-bits-using-mass-ratios}

We now give the quantum construction, including removal of the
estimator's random coins. First choose a centered integer coordinate
cube

\begin{align*}
 & C=\{z:-2^{m-1}\le z_{i}<2^{m-1}, \text{ all } i\}
\end{align*}

containing the ball \(Q(z)\le d^{2}+T\) from (5), with
\(\delta \le \epsilon ^{2}/100\). Rational Cauchy gives

\begin{align*}
 & |z_{i}|\le |t_{i}|+\sqrt{(d^{2}+T)(G^{-1})_{ii}},
\end{align*}

so \(m\) is polynomial in \(\beta\) and \(\log (1/\epsilon )\). The
bound need not be numerically small. Let \(J=km\) be the number of
residue bits.

Prepare the low-to-high bits of each coordinate modulo \(2^{m}\). At any
prefix, the compatible integer vectors form an ACTUAL full-rank affine
lattice \(a+\operatorname{diag}(2^{\ell _{i}})\mathbb Z^{k}\). Its two
children are disjoint cosets whose union is the parent. Write their
Gaussian masses \(Z_{0},Z_{1}\). An ideal controlled rotation appends

\begin{align*}
 & \sqrt{Z_{0}/(Z_{0}+Z_{1})}\lvert 0\rangle +\sqrt{Z_{1}/(Z_{0}+Z_{1})}\lvert 1\rangle. \tag{8}
\end{align*}

The products telescope. After all \(J\) bits, the amplitude at residue a
is exactly the square root of the FULL Gaussian probability of that
residue. No finite box count or artificial truncation is used in (8).

Use (7) for both child masses, each with additive error \(\eta\) and
failure probability \(\nu\). On a good estimator seed, the two-component
vector in (8) changes in norm by at most \(3\eta\) for
\(\eta \le 1/10\): both normalized probabilities change multiplicatively
by at most \(\exp (2\eta )\). On a bad seed, the norm error is at most
2. Numerical rotations use an additional small uniform error; a very
large log-mass difference may be clipped once the discarded amplitude is
below that allocation.

For each stage introduce fresh uniformly superposed random bits \(R\).
Reversibly compute the two estimators, perform (8) using their outputs,
and reverse the complete estimator computation. Its work registers
return to zero. The random register is still present; apply its inverse
uniform preparation. We do NOT assert that its state is exactly zero.
Instead compare this whole operation to the ideal one, which is
independent of \(R\) and therefore returns \(R\) exactly to zero. For
any fixed prefix the squared norm error, averaged over \(R\), is at most

\begin{align*}
 & 9\eta ^{2}+4(2\nu ). \tag{9}
\end{align*}

The factor two accounts for the two mass estimators. Prefix labels are
retained and orthogonal. Therefore the SAME bound holds on any
superposition of prefixes and under external entanglement. This is the
needed clean-state argument: it uses approximate evaluation of the
probabilities, not reversible execution of a sampling algorithm.

Choose \(\eta =\epsilon /(100(J+1))\) and
\(\nu =\epsilon ^{2}/(10^{6}(J+1)^{2})\), and allocate the same order of
error to finite gates. A hybrid argument through the \(J\) controlled
rotations bounds the total vector error by \(O(\epsilon )\). The capped
classical circuits have uniform size on every prefix because their bit
lengths grow only polynomially with \(m\). All random, arithmetic and
CVP work registers are clean to that error.

Finally convert each residue to its unique centered representative in
\(C\), reversibly. If \(p_{a}\) is the probability of that
representative and \(o_{a}\) the probability of its outside aliases, the
prepared amplitude is \(\sqrt{p_{a}+o_{a}}\). Since

\begin{align*}
 & (\sqrt{p_{a}+o_{a}}-\sqrt{p_{a}})^{2}\le o_{a},
\end{align*}

the squared distance to the full Gaussian, embedded in
\(\ell^2(\mathbb Z^k)\), is at most twice its probability outside \(C\).
Equation (5) bounds this by \(2\delta\). Registers contain the finite
cube, but the comparison to the infinite ideal state is explicit. This
proves the low-rank preparation statement with its charged polynomial
\(1/\epsilon\) dependence.

\section{5. Actual attained projections remove quotient
enumeration}\label{actual-attained-projections-remove-quotient-enumeration}

Rational orthogonal projection, HNF and integer preimage solving acquire
bases of \(P=\operatorname{pr}_{U} L\) and \(K=L \cap  U^{\perp}\),
together with \(a Z\)-linear section \(\iota :P\to L\). Such a section
exists because \(P\) is free. Thus

\begin{align*}
 & (p,z) |\to  \iota (p)+z, p \in  P, z \in  K \tag{10}
\end{align*}

is a bijection onto \(L\). This is not a saturation or a list of
arbitrary ambient projected points. All matrices and lifted basis
vectors have polynomial written height.

Prepare the positive Gaussian on \(P\) with exponent
\(A(p-\operatorname{pr}_{U} t)\), using Sections 2--4. Conditional on
\(p\), prepare the RAW sequential finite Gaussian proposal on the coset

\begin{align*}
 & \operatorname{pr}_{U^{\perp}}\iota (p)-\operatorname{pr}_{U^{\perp}}t+K
\end{align*}

at width \(w\). The fixed-width note supplies its explicit finite
denominator \(D_{\mathrm{fin}}(p,z)\) and one common rational envelope
\(\widehat{K}\), satisfying

\begin{align*}
 & 1/2 \le  D_{\mathrm{fin}}(p,z)/\widehat{K} \le 1 \tag{11}
\end{align*}

uniformly in \(p\) and in all branch centers. The envelope depends on
the \(K\) basis and \(w\), not on the affine shift \(p\). Before
correction, the joint probability is proportional to

\begin{align*}
 & \exp (-\pi  A(p-\operatorname{pr}_{U} t)) \\
 & \exp (-\pi  q(\operatorname{pr}_{U^{\perp}}(\iota (p)+z-t))/w^{2}) / D_{\mathrm{fin}}(p,z).
\end{align*}

Multiplying a success amplitude by
\(\sqrt{D_{\mathrm{fin}}/\widehat{K}}\) removes the only variable
denominator. There is ONE constant-success correction, followed by the
positive polar construction already proved in the fixed-width note. Its
successful state is the globally normalized state (2), with positive
phase. Neither a conditional multidimensional mass nor the total mass of
(2) is evaluated.

For the infinite reference, the residual denominator lies between
\(q0 K\) and \(K\), with \(q0>0.97\). Accordingly the desired joint
probability divided by the product of the projected Gaussian and the
infinite sequential residual proposal is at most \(1/q0\). This controls
both the projected truncation tail and all residual conditional tails.
Replacing the projected ideal state by its finite approximation changes
the pre-correction vector by the same error, since the raw proposal and
flag circuit are unitary. Projection to success is contractive, and
normalization changes this error by at most an absolute constant because
both success probabilities are bounded below. Apply the polar lemma to
the ACTUAL finite circuit; it prepares that circuit's normalized
successful vector. This comparison does not assume that two different
preparers and their inverses are close on arbitrary work states. Its
finite precision errors have already been charged. Equation (10) packs
the actual original word and erases \(p\) and \(z\) using the inverse
map.

The resulting cost has no numerical factor \([L:C]\) or \([E:C]\). The
only new exponential factor is in \(k\). In particular a binary-large
gluing index does not, by itself, obstruct cooling a logarithmic number
of attained projected directions. The residual width must still satisfy
its actual \(K\)-basis guard; replacing \(K\) by a smaller-index lattice
or an unacquired short basis is not permitted.

If \(K=0\), the residual correction is unnecessary and (1) is the full
low-dimensional Gaussian algorithm. If \(k=0\), this is exactly the
prior broad-width theorem. For intermediate \(k\), no statement here
bounds the probability of an original minimum inside a remaining broad
fiber, or guarantees a sequence of subspaces that makes \(k\) reach
\(N\) at quasipolynomial total cost.

\section{6. Relation to the finite-group construction and the main
objective}\label{relation-to-the-finite-group-construction-and-the-main-objective}

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/JOINT_LOW_RANK_COOLING_THROUGH_TWO_FINITE_QUOTIENTS.md}{simultaneous
orthogonal-line construction} uses one finite-group weighted DP and one
correction, thereby avoiding a product of acceptance probabilities. It
can cool many lines when its measured congruence indices are affordable,
with \(\operatorname{poly}(\log (1/\epsilon ))\) precision. The present
theorem instead pays exponential dependence on the total cold rank and
polynomial dependence on \(1/\epsilon\), while removing quotient
cardinalities. These are complementary contracts.

The construction is unconditional on its explicitly stated metric/width
inputs. It does not establish unrestricted exact SVP, an occupied
first-shell relation, or a quantum advantage over exact CVP in the small
projected dimension. Its contribution is an actual coherent composition
usable by tensor and equation procedures: a logarithmic-rank projected
Gaussian can be normalized and attached to the original lattice without
an unpriced congruence projection, without unknown relative \(\theta\)
factors, and without retained sampler history.

\section{7. Three complementary acquired
constructions}\label{three-complementary-acquired-constructions}

The following results use actual original lattices or actual value
lattices. Their separate proofs retain their numerical parameters and
original-height bounds.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Construction
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Proved operation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Quantitative scope
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/JOINT_LOW_RANK_COOLING_THROUGH_TWO_FINITE_QUOTIENTS.md}{Joint
cooling through two finite quotients} & A weighted finite-group dynamic
program cancels all one-dimensional normalizers; one final correction
prepares the original-word state. & Polynomial in both numerical
quotient sizes and polylogarithmic in inverse accuracy, for a supplied
orthogonal-line chart and a broad residual basis. \\
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/AFFINE_GRADE_TWO_HARMONIC_KERNELS_AND_ACTUAL_CONGRUENCE_VALUE_LATTICES.md}{Affine
grade-two harmonic kernels} & An exact congruence value lattice has an
integral positive harmonic metric; its unit list recovers every
grade-two word in a tested slice through constant and linear
coordinates. & Ordinary feature dimension \(O(N^{3})\), polynomial
numerical congruence modulus, and explicit positive coefficients. Some
occupied slices have perpendicular squared residual greater than one; an
occupied passing branch is not guaranteed on every input. \\
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/LARGE_ODD_ROW_TAGS_EXACT_PARITY_VALUES_AND_INTEGRAL_PRODUCT_METRICS.md}{Large
odd row tags} & \(N^{2}\) actual values acquire the complete
parity-coupled lattice at every odd degree \(h\ge 3\); a nonzero row
gives an exact original-line reader. & Degree and metric bits are
charged. The stated product metrics cannot protect an original grade
above one; that limitation does not extend to arbitrary nonproduct
metrics. \\
\end{longtable}
}

Gaussian normalization and original-word recovery are distinct
operations. Sections 2--5 acquire a clean physical state without an
unpriced congruence projection or unknown relative \(\theta\) factor.
The harmonic construction instead proves a finite integral unit-list
readout on its measured slice. Neither statement supplies unrestricted
minimum coverage by itself.

This chapter reproduces the complete proof of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/COHERENT_LOW_RANK_GAUSSIANS_AND_INDEX_FREE_PROJECTED_COOLING.md}{coherent
low-rank Gaussians and index-free projected cooling}. Its standard
classical CVP dependency remains identified in Section 2; the earlier
ordinary quantum decoder exposition is unchanged.

\chapter{12. Closed radius-one list decoding in an integral
lattice}\label{closed-radius-one-list-decoding-in-an-integral-lattice}

\textbf{WORKING MANUSCRIPT CHAPTER --- 10 December 2026.} An integral
lattice can have several points at distance at most one from a rational
target. We give a quantum algorithm that returns only valid points on
every run and returns the complete list with a prescribed probability.
The construction includes the boundary of the ball. It uses the
supplied-advice summand circuit proved in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_DECODER.md}{integral
decoder chapter} and the advice acquisition proved in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{Fourier/bootstrap
chapter}. We reproduce the new rounding, cyclic extensions and
boundary-covering argument in full.

Write \(b\) for a positive definite integral bilinear form on a
rank-\(m\) lattice \(\Lambda\), where \(m\geq1\). Norms throughout this
chapter are those of \(b\), and \(\Lambda^\#\) is its dual. A rational
target is given in the submitted lattice basis. We use base-two
logarithms. For \(0\leq\tau\leq1/2\), put \[
 E_\tau(t)=\{z\in t+\Lambda:\|z\|\leq1-\tau\}.
 \tag{1}
\] The corresponding lattice points are \(t-z\). Both membership and the
final squared-norm inequality are checked exactly.

\section{1. The previously proved quantum
input}\label{the-previously-proved-quantum-input}

We use the following precise contract. Given an integral rank-\(r\)
lattice \(J\) and \(r\) independent vectors of \(J^\#\) with squared
norms at most a rational \(R\geq2\), the summand circuit returns
pairwise orthogonal nonzero unimodular summands. Every returned summand
is valid. With probability at least \(3/4\), the output is exactly the
set of all indecomposable unimodular summands. Its cost is \[
 \mathcal N(r,R)\operatorname{poly}(\beta),
 \qquad \log\mathcal N(r,R)=O(\log^2(4rR)),
 \tag{2}
\] where \(\beta\) bounds the written input height and the polynomial
exponent is absolute. All summands are given in actual integer bases. In
particular, an integral rank-one unimodular summand has two generators,
each of squared norm one, and every unit vector spans such a summand.
These facts, including always-valid extraction from an unsuccessful
quantum run, were proved in the preceding chapters.

For completeness, the numerical function in (2) is the one already used
there: with \(\lambda=\lceil\log(4rR)\rceil\), \(d=16\lambda^2\),
\(\kappa\) the least integer satisfying \(2^\kappa\geq2dR\),
\(w=r^2+1\), and \(\mu=r^2+\lceil\log(16\kappa(r+1))\rceil\), it is
\(\mathcal N=2\mu w^{\kappa-2}\). We do not assume a new summand oracle.

In an integral lattice, two distinct unit lines are orthogonal. Indeed,
the pairing of unit vectors is an integer of absolute value at most one;
equality in Cauchy--Schwarz makes their lines identical. There are
therefore at most \(r\) unit lines in rank \(r\). The proof below uses
this bound to control actual output size.

\section{2. Rounding and the cyclic integral
extensions}\label{rounding-and-the-cyclic-integral-extensions}

First suppose an independent dual frame
\(\chi_1,\ldots,\chi_m\in\Lambda^\#\) is supplied, with lengths at most
\(R_1>0\), and \(R_1^2\in\mathbb Q\). Fix rational \(0<\tau\leq1/2\).
Define \[
 q=\min\{n\in\mathbb Z_{>0}:n^2\tau^2\geq4mR_1^2\},
 \qquad R=\max\{1/\tau,\ R_1^2+1/(4\tau)\}.
 \tag{3}
\] Here \(R\geq2\), and both parameters are acquired by exact rational
comparisons. The numerical factor \(q\) will be charged explicitly.

Reduce the coordinates of \(t\) modulo \(\mathbb Z\), if convenient;
this leaves its coset unchanged. Let \(\widetilde\chi_i\) be the
rational Gram--Schmidt vectors of the dual frame. Nearest-plane rounding
in the basis \((\chi_i/q)\) gives \(t'\in q^{-1}\sum_i\mathbb Z\chi_i\)
such that \[
 t-t'=q^{-1}\sum_i a_i\widetilde\chi_i,
 \quad |a_i|\leq\tfrac12,
 \qquad \|t-t'\|\leq\frac{\sqrt mR_1}{2q}\leq\frac\tau4.
 \tag{4}
\] This is an exact rational algorithm: in reverse order, round the
residual coefficient along \(\widetilde\chi_i/q\) to an integer and
subtract that integer multiple of the original vector \(\chi_i/q\). The
final error has the displayed Gram--Schmidt coefficients. Orthogonality
gives (4), since \(\|\widetilde\chi_i\|\leq\|\chi_i\|\).

Acquire the actual sublattice \[
 \Lambda'=\{y\in\Lambda:b(y,t')\in\mathbb Z\}.
 \tag{5}
\] Because \(qt'\in\Lambda^\#\), the image of
\(y\mapsto b(y,t')\bmod\mathbb Z\) lies in
\(q^{-1}\mathbb Z/\mathbb Z\). Integer normal forms compute its kernel
and a vector \(v\in\Lambda\) generating the image. Its order divides
\(q\). Consequently the \(q\) cosets \[
 x_j+\Lambda',\qquad x_j=t'-jv,\quad 0\leq j<q,
 \tag{6}
\] cover \(t'+\Lambda\); repetitions are harmless. Every \(x_j\) belongs
to \(\Lambda'^\#\), and the original dual frame also belongs to this
dual lattice.

For each \(j\), choose the unique rational
\(\vartheta_j\in[\tau,1+\tau)\) such that \(b(x_j,x_j)+\vartheta_j\) is
an integer. Introduce a rational orthogonal direction \(e_0\) of squared
norm \(\vartheta_j\), and form the rank-\(m+1\) lattice \[
 J_j=\Lambda'\oplus\mathbb Z(x_j+e_0).
 \tag{7}
\] The direct sum in (7) is a statement about abelian groups. Its Gram
on the displayed actual basis is integral: the mixed entries are
\(b(y,x_j)\in\mathbb Z\), and its final diagonal is integral by
construction. Its metric is positive definite because \(\vartheta_j>0\).

The required dual advice is explicit. Put \(\chi_0=e_0/\vartheta_j\),
choose an integer \(n_i\) nearest to \(b(\chi_i,x_j)\), and set \[
 \chi_i'=\chi_i+(n_i-b(\chi_i,x_j))\chi_0.
 \tag{8}
\] For \(y\in\Lambda'\) and \(a\in\mathbb Z\), the pairings of
\(\chi_0\) and \(\chi_i'\) with \(y+a(x_j+e_0)\) are respectively \(a\)
and \(b(\chi_i,y)+an_i\), hence integers. These vectors are independent,
and orthogonality gives \[
 \|\chi_0\|^2=1/\vartheta_j\leq1/\tau,
 \qquad \|\chi_i'\|^2\leq R_1^2+1/(4\tau)\leq R.
 \tag{9}
\] Thus (2) applies to every \(J_j\) with exactly the declared parameter
\(R\).

\section{\texorpdfstring{3. The complete list inside radius
\(1-\tau\)}{3. The complete list inside radius 1-\textbackslash tau}}\label{the-complete-list-inside-radius-1-tau}

For each \(j<q\), make \[
 a=\left\lceil\tfrac12\log(q/\epsilon)\right\rceil
 \tag{10}
\] independent summand-circuit calls, where \(0<\epsilon\leq1/2\). For
each rank-one summand returned, inspect both signs of its unit
generator. Keep a sign only if its coefficient along \(e_0\) is exactly
one. It then has the form \(x+e_0\), where \(x\in x_j+\Lambda'\).
Compute \[
 z=x+t-t'
 \tag{11}
\] and retain it only if \(b(z,z)\leq(1-\tau)^2\). Sort all retained
vectors and remove repetitions. Equation (6) proves membership in
\(t+\Lambda\) on every run, and the final test proves the radius
condition. Unsuccessful quantum calls can omit answers but cannot create
a false accepted answer.

Conversely let \(z\in E_\tau(t)\). Then \(z_+=z+t'-t\) belongs to one of
the cosets (6), and \[
 \|z_+\|\leq1-3\tau/4,
 \qquad
 \tau\leq\tfrac32\tau-\tfrac9{16}\tau^2
 \leq1-\|z_+\|^2\leq1<1+\tau.
 \tag{12}
\] Since \(z_+-x_j\in\Lambda'\) and \(x_j\in\Lambda'^\#\), the
difference \(\|z_+\|^2-\|x_j\|^2\) is an integer. Therefore
\(1-\|z_+\|^2\) and \(\vartheta_j\) differ by an integer. They both lie
in the same half-open interval \([\tau,1+\tau)\), so they are equal.
This proves that \(z_++e_0\in J_j\) has norm one. A complete summand
output for this \(j\) returns its line, and the sign test and (11)
return \(z\).

For fixed \(j\), there are at most \(m+1\) unit vectors with vertical
coefficient one: no two are opposite, so they belong to distinct unit
lines. Consequently \[
 |E_\tau(t)|\leq q(m+1).
 \tag{13}
\] For each \(j\), the probability that all \(a\) independent calls are
incomplete is at most \(4^{-a}\leq\epsilon/q\). A union bound over the
\(q\) indices proves completeness probability at least \(1-\epsilon\).
Sorting is performed on a padded list of at most \(aq(m+1)\) entries, so
its cost is also charged.

All auxiliary arithmetic has polynomial original bit height. Rational
Gram--Schmidt and nearest-plane coefficients are bounded by minors of
the written frame and Gram. Equations (5)--(9) use normal forms,
rational inverses and integers of polynomial bit length in the original
data and \(\log q\). The height of \(R\) is polynomial in that of
\(R_1^2,\tau\). Unit vectors of an acquired Gram have coordinate lengths
bounded by its inverse Gram, so their output coordinates also have
polynomial height. These observations apply independently to each \(j\);
the numerical number of indices is not hidden in the bit bound.

\textbf{Theorem 1.} With supplied dual advice as above, the algorithm
lists \(E_\tau(t)\), always soundly and completely with probability at
least \(1-\epsilon\), at cost \[
 q\,\mathcal N(m+1,R)\operatorname{poly}(\beta,\log(1/\epsilon)).
 \tag{14}
\] Here \(\beta\) includes the original Gram, frame, target, \(\tau\)
and \(R_1^2\). Loops and lists are padded to their declared bounds, so
this is a uniform circuit family.

\section{4. Rational shifts covering the closed unit
ball}\label{rational-shifts-covering-the-closed-unit-ball}

Set \(\tau=1/(10m)\). Let \(\widetilde e_i\) be the Gram--Schmidt
vectors of the submitted basis of \(\Lambda\), and write
\(\ell_i=\|\widetilde e_i\|^2>0\). Define rational shifts by \[
 D_i=8\lceil4m\ell_i\rceil,
 \quad k_i=\min\{k\in\mathbb Z_{>0}:4mk^2\ell_i\geq D_i^2\},
 \quad w_i=(k_i/D_i)\widetilde e_i.
 \tag{15}
\] These are exact rational constructions. The elementary inequality
\(\lceil x\rceil\geq\sqrt x\) for \(x>0\) gives
\(D_i/\sqrt{4m\ell_i}\geq8\). Rounding this last quantity upward to
\(k_i\) changes it by a factor at most \(9/8\). Hence \[
 \frac1{4m}\leq\|w_i\|^2
 \leq\frac{(9/8)^2}{4m}<\frac1{3m}.
 \tag{16}
\]

We claim that every \(z\in E_0(t)\) has \(z+w\in E_\tau(t+w)\) for some
\(w\in\{0,\pm w_1,\ldots,\pm w_m\}\). If \(\|z\|\leq1/2\), use \(w=0\).
Otherwise orthogonality and
\(\sum_i b(z,\widetilde e_i)^2/\ell_i=\|z\|^2\) give an index and sign
for which \[
 b(z,w)\leq-\|z\|\|w\|/\sqrt m
 \leq-\|w\|/(2\sqrt m).
\] Put \(\gamma=\sqrt m\|w\|\). By (16),
\(1/2\leq\gamma\leq1/\sqrt3<3/5\), so \(\gamma(1-\gamma)>1/5\). It
follows that \[
 \|z+w\|^2\leq1-\gamma(1-\gamma)/m
 <1-1/(5m)<(1-1/(10m))^2.
 \tag{17}
\] This proves the covering claim, including points with \(\|z\|=1\).

Run Theorem 1 for each of the \(2m+1\) targets \(t+w\), with failure
allowance \(\epsilon/(2m+1)\). For each returned \(z'\), form
\(z=z'-w\), check \(b(z,z)\leq1\), and sort and deduplicate. The result
is sound on every run. The covering claim and a union bound prove
completeness with probability at least \(1-\epsilon\). The shifts have
polynomial original height by (15) and rational Gram--Schmidt; there is
no irrational center or square-root rounding assumption.

\textbf{Theorem 2.} Closed radius-one decoding with the supplied frame
costs \[
 (2m+1)q\,\mathcal N(m+1,R)
 \operatorname{poly}(\beta,\log(1/\epsilon)),
 \tag{18}
\] where (3) uses \(\tau=1/(10m)\). Every output is a subset of
\(E_0(t)\), and it is the entire set with probability at least
\(1-\epsilon\).

In particular, a frame of lengths at most \(12m\) gives \[
 q=\lceil240m^{5/2}\rceil,
 \qquad R=\max\{10m,144m^2+5m/2\}\leq147m^2.
 \tag{19}
\] Formula (2) then makes (18)
\(\exp(O(\log^2(4m)))\operatorname{poly}(\beta,\log(1/\epsilon))\), with
a fixed exponent on original bit height. The integer \(q\) is found by
squared comparisons, not numerical evaluation of \(m^{5/2}\).

\section{5. Acquired advice, list size and affine
applications}\label{acquired-advice-list-size-and-affine-applications}

The bootstrap chapter supplies a bounded-time, explicitly verified full
\(12m\) dual frame from the original integral Gram, or signals failure
with any prescribed probability. Its cost has the same quasi-polynomial
dimensional bound and fixed polynomial dependence on original height.
Allocate failure \(\epsilon/2\) to this acquisition and \(\epsilon/2\)
to Theorem 2. On a signaled advice failure return the empty list. This
remains sound, and gives the complete list with probability at least
\(1-\epsilon\). Advice can be acquired once and reused for a finite
family of rational targets on the same lattice; the failure allowances
for their completeness are summed explicitly. The bootstrap uses only
the earlier strict half-radius decoder, so this use introduces no
circular dependency.

A dimension-only output bound is also elementary: \[
 |E_0(t)|\leq\binom{m+5}{4}.
 \tag{20}
\] Indeed, for distinct \(v,w\in E_0(t)\), their difference is a nonzero
lattice vector of squared norm in \(\{1,2,3,4\}\). For each \(v\) form
\(f_v(y)=\prod_{j=1}^4(\|y\|^2-2b(v,y)+\|v\|^2-j)\). Its value at \(v\)
is \(24\), and at every other \(w\) is zero. These evaluation functions
are linearly independent. Each is a polynomial of degree at most four in
the \(m+1\) formal variables \((\|y\|^2,y_1,\ldots,y_m)\), a vector
space of dimension \(\binom{m+5}{4}\). Possible algebraic relations
among those formal variables can only reduce the dimension. This proves
(20), independently of the covering construction.

We finally record the scaling needed for a rational affine lattice
application. Let \(K\) be an acquired integer lattice in a rational
vector space with positive rational form \(Q\). Its content \(c>0\) is
the positive rational generator of the group generated by all entries of
its Gram; equivalently, if \(DQ\) is integral on an actual basis with
entry gcd \(g\), then \(c=g/D\). The form \(Q/c\) is integral. Theorem 2
therefore lists exactly the lattice points within squared \(Q\)-distance
\(c\) of any rational center, on its completeness event.

For an affine lattice \(H_*+K\) and ambient rational reference \(H_0\),
compute the \(Q\)-orthogonal projection \(t\) of \(H_0-H_*\) onto
\(K_{\mathbb Q}\), and the perpendicular squared distance \(\delta^2\).
For \(k\in K\), \[
 Q(H_*+k-H_0)=Q(k-t)+\delta^2.
 \tag{21}
\] Decode the kernel lattice at \(t\) in \(Q/c\), and filter by the
exact total-distance condition desired. In particular, all completions
of total squared distance at most \(c\) are found; the perpendicular
term cannot be discarded. If \(\delta^2>c\), there are none in that
ball. Rank zero is a direct test of the sole affine point. Further
conditions, such as a prescribed polynomial coefficient identity or
positive definiteness of a Gram matrix, are exact classical tests on
each output. Their truth is not inferred from the decoder's
probabilistic completeness.

\section{Sources and scope}\label{sources-and-scope}

Proposition 27.1 and Corollary 27.2 of the
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
paper} extend decoding to the closed ball. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_DECODER.md}{integral
decoder} develops the integral extension and summand algorithm of Lemma
6.1 and Theorem 5.2; the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{short-dual
construction} supplies their advice. The argument above also bounds the
number of returned points and gives the affine radius needed for Gram
completion. To use the resulting list for a shortest-vector problem in a
different metric, one must still prove that it contains a shortest
vector in that metric.

\chapter{13. Integral quadratic kernels on affine
caps}\label{integral-quadratic-kernels-on-affine-caps}

This chapter constructs an integral positive tensor metric from a
measured affine section of the original lattice. The construction works
at every specified integer grade and uses only quadratic features. Every
original point of that grade in a passing section is recovered. The
numerical condition on the section is explicit; a uniformly successful
choice of sections on every input is a separate problem.

\section{1. The geometric information supplied by a
reading}\label{the-geometric-information-supplied-by-a-reading}

Let \(L\) be a positive integral unimodular lattice of rank \(N\geq5\).
Write \(b\) for its bilinear form and \(q(x)=b(x,x)\). Integral means
\(b(L,L)\subseteq\mathbb Z\); unimodular means that the Gram determinant
is one. Fix a primitive vector \(u\in L\), an integer grade \(c\geq2\),
and an integer reading \(k\ne0\). Put

\[
A=q(u),\qquad d=N-1,\qquad a=\frac{k^2}{A},\qquad
\delta=c-a.
\]

The affine hyperplane \(b(u,x)=k\) has nearest real point \((k/A)u\) to
the origin. Accordingly write

\[
x=\frac{k}{A}u+y,\qquad y\perp u.
\]

Then \(q(x)=a+q(y)\). Thus \(\delta\) is the squared radius left for
\(y\) when \(q(x)=c\). The theorem applies when

\[
0<\delta\leq1+\frac1d. \tag{1}
\]

If \(a>c\), the section has no grade-\(c\) point. If \(a=c\), its only
possible point is \((k/A)u\), and lattice membership decides that case
directly.

Primitivity and unimodularity make the reading surjective onto
\(\mathbb Z\). Indeed, in an integral basis the row defining the reading
is the product of a primitive coordinate vector with a unimodular Gram
matrix, so its entries have greatest common divisor one. Extended gcd
therefore supplies \(v\in L\) with \(b(u,v)=1\). Integer kernel
computation supplies a basis \(B\) of \(L\cap u^{\perp}\). Every integral
point of the affine source is uniquely

\[
x=kv+Bn,\qquad n\in\mathbb Z^d. \tag{2}
\]

All these operations are classical exact rational and integer linear
algebra.

\section{2. A positive kernel agreeing with an integer-valued
polynomial}\label{a-positive-kernel-agreeing-with-an-integer-valued-polynomial}

For \(y,y'\in u^{\perp}\), let \(Q=q(y)\), \(Q'=q(y')\), and
\(t=b(y,y')\). The trace-free part of the symmetric square is

\[
\operatorname{tf}(y\otimes y)=y\otimes y-\frac{Q}{d}I.
\]

Here \(I\) denotes the identity tensor for the Euclidean space
\(u^{\perp}\). With its induced tensor inner product,

\[
\left\langle\operatorname{tf}(y\otimes y),
\operatorname{tf}(y'\otimes y')\right\rangle
=t^2-\frac{QQ'}d. \tag{3}
\]

This construction is rational in any rational basis: orthogonal square
roots are unnecessary. Use the feature vector

\[
\Phi(y)=\bigl(1,y,\operatorname{tf}(y\otimes y)\bigr).
\]

Its ordinary dimension is \(P=d(d+3)/2\). Set \(\epsilon=\delta-1\), so
\(-1<\epsilon\leq1/d\). Define a block diagonal form on these features
by the kernel

\[
\widehat K(y,y')=\frac12\left[
t^2-\frac{QQ'}d+(1-2\epsilon)t
+\frac{\delta^2}{d}-\epsilon(1-\epsilon)\right]. \tag{4}
\]

Each block is strictly positive. For \(\epsilon<0\), this is immediate.
For \(0\leq\epsilon\leq1/d\), the linear coefficient is positive since
\(d\geq4\), and the constant satisfies

\[
\frac{(1+\epsilon)^2}{d}-\epsilon+\epsilon^2>0.
\]

For example, \(1/d-\epsilon\geq0\), and either it is positive or one of
the remaining positive terms is. Thus (4) is a positive definite
rational metric on the entire feature space, not merely on the set of
pure tensors.

Consider the integer-valued polynomial

\[
P_c(T)=\frac{(T-c+2)(T-c+1)}2.
\]

Since \(b(x,x')=a+t\), direct expansion gives

\[
\widehat K(y,y')-P_c(b(x,x'))
=\frac{\delta^2-QQ'}{2d}. \tag{5}
\]

On the grade-\(c\) section, \(Q=Q'=\delta\); hence the difference
vanishes and every such feature has squared norm \(P_c(c)=1\).

There is also useful rigidity. Two distinct original points \(x,x'\) in
this section have integral inner product, strictly less than \(c\), and

\[
b(x,x')\geq a-\delta=c-2\delta>c-3.
\]

Their inner product is therefore either \(c-2\) or \(c-1\). Both are
zeros of \(P_c\). Their feature vectors are orthogonal unit vectors. In
particular the section contains at most \(P\) points. This
finite-dimensional conclusion follows from actual integral distances in
the cap.

\section{3. Integrality on an acquired
source}\label{integrality-on-an-acquired-source}

The metric need not be integral on all quadratic features of the affine
hyperplane. Instead take the explicit congruence source

\[
\mathcal S=\{x\in L:b(u,x)=k,\ q(x)\equiv c\pmod D\},
\qquad D=2dA. \tag{6}
\]

Every desired grade-\(c\) point belongs to this source. If \(q(x)=c+Dm\)
and \(q(x')=c+Dm'\), then

\[
QQ'-\delta^2=D\delta(m+m')+D^2mm'.
\]

Both \(D\delta/(2d)=Ac-k^2\) and \(D^2/(2d)\) are integers. Equation
(5), together with the integer-valued property of \(P_c\), proves that
(4) is integral on the actual value lattice

\[
\Gamma=\operatorname{span}_{\mathbb Z}
\{\Phi(x-(k/A)u):x\in\mathcal S\}. \tag{7}
\]

It is essential to compute this integer span, rather than replace it
with its saturation. Saturation could introduce vectors on which the
form is not integral.

Here is an explicit way to acquire (7). In coordinates (2), let
\(F(n)=q(kv+Bn)\), an integral quadratic polynomial. Keep the vector
\(V(n)\) of all monomials of degree at most two, including the constant.
Translation is represented by integral matrices \(T_w\), with
\(V(n+w)=T_wV(n)\).

Factor the numerical modulus \(D\), charging the cost of trial division.
Over each prime power, elimination splits the quadratic part of \(F\)
into blocks of at most two variables. At odd primes a least-valuation
off-diagonal coefficient yields a suitable diagonal after adding
coordinates. At two, an off-diagonal least valuation is handled as an
invertible two-variable block. Linear terms remain attached to their
blocks. The Chinese remainder idempotents combine these local
coordinates; mixed terms between distinct local blocks vanish modulo
\(D\).

Process the blocks using a dynamic program with \(D\) states, indexed by
\(F\bmod D\). A block has at most \(D^2\) residue choices. For each
transition, translate the currently acquired module of monomial values
by its integral matrix \(T_w\). At a merge, add the incoming integer
modules using Hermite normal form. This computes the span of the actual
values, because translation is linear on \(V\); it does not assume that
an arbitrary module vector is itself a source point. The terminal state
\(c\bmod D\) gives representatives for all allowed residue classes
without enumerating \(D^d\) tuples.

Finally close under translations by \(D\mathbb Z^d\). On polynomials of
degree at most two,

\[
T_{Dm}=\sum_{|\alpha|\leq2}
\left(\prod_i\binom{m_i}{\alpha_i}\right)
\prod_i(T_{De_i}-I)^{\alpha_i}. \tag{8}
\]

The coefficients are integers for every \(m\in\mathbb Z^d\). Conversely
every difference operator on the right is an integer combination of
translations. Applying these finitely many operators therefore gives
exactly the whole-source value module. Project it by the rational
feature map \(\Phi\), and compute its integer basis. A nonempty source
contains a full translate of \(D B\); independence of the feature
polynomials then shows that \(\Gamma\) has rank \(P\). Empty states are
rejected exactly.

The dynamic program, translation closure and integer basis operations
cost a polynomial in the numerical quantities \(N,D,c\) and the written
input size, with a fixed exponent on the latter. There is no hidden
enumeration of the finite grade-\(c\) shell.

\section{4. Exact recovery and the quantum
cost}\label{exact-recovery-and-the-quantum-cost}

Apply the ordinary integral unit algorithm, developed in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{quantum
decoder and bootstrap chapters}, to the acquired positive integral
lattice \(\Gamma\). With the allocated completeness probability it
returns every unit. For each returned vector, require constant
coordinate one, read \(y\) from its linear coordinates, and set
\(x=(k/A)u+y\). Check original membership, the reading, grade \(c\), and
every quadratic coordinate. These classical checks reject all units that
do not encode original points.

Every original grade-\(c\) point in the section has a unit feature, so
none is lost on a complete run. The quantum call has cost
\(P^{O(\log P)}\operatorname{poly}(\beta)\), including short advice and
amplification; here \(\beta\) includes the acquired Gram and rational
feature data. Since \(P=O(N^2)\), this is quasipolynomial in \(N\), with
a fixed polynomial exponent in original bit height.

An input-derived finite portfolio is immediate. The preceding
short-vector construction supplies \(N\) independent original vectors of
norm at most \(12N\); saturate their lines to obtain primitive normals
with \(A\leq144N^2\). For each normal try \(2\leq c\leq N\) and all
nonzero integers \(|k|\leq\sqrt{Ac}\), retaining only (1). This has
polynomially many trials and polynomial numerical moduli. The ordinary
unit algorithm already handles grade one. The unimodular Minkowski bound
guarantees that a first grade is at most \(N\), but does not guarantee
that a tried section satisfies (1) on a first vector.

\section{5. Several readings and the remaining selection
step}\label{several-readings-and-the-remaining-selection-step}

For independent dual normals with Gram matrix \(K\) and attained reading
vector \(b_0\), the squared norm of the nearest real point is

\[
a=b_0^tK^{-1}b_0.
\]

The same proof applies in the perpendicular dimension \(d\). Replace
\(A\) in (6) by a denominator \(m\) of \(a\), and use modulus \(2dm\).
Solve the integer preimage first, so that an unattained reading is
rejected rather than treated as an affine source.

Appending a reading has a precise effect. Let \(w\) be its dual normal
projected perpendicular to the previous normals, and let \(\rho\) be its
value minus the value predicted by the previous readings. Then

\[
a_{\rm new}=a+\frac{\rho^2}{q(w)}. \tag{9}
\]

The perpendicular rank drops by one and the residual \(c-a\) never
increases. When (1) holds, the entire grade slice is recovered by the
proved algorithm. At perpendicular rank at most two, ordinary
fixed-dimensional closest-point algorithms handle the attained fiber
directly. For polylogarithmically many polynomial-norm readings, all
numerical denominators and labels have quasipolynomial upper bounds and
are charged.

Equation (9) is a measured progress rule. It supplies neither a lower
bound on each increment at an unknown minimum nor a guarantee of
reaching (1) after polylogarithmically many readings. The clean Gaussian
construction in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COHERENT_GAUSSIANS_ON_ATTAINED_PROJECTIONS.md}{attained-projection
chapter} can process the same projections coherently at its stated
costs; it does not by itself provide this selection guarantee. No
uncertainty principle is invoked between equation formation and root
recovery: on every passing section, both are performed within the budget
above.

The accompanying
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ARBITRARY_GRADE_AFFINE_HARMONIC_CAPS_AND_LOW_DEGREE_VALUE_LATTICES.md}{research
proof} also gives an optional degree-\(h\) harmonic construction.
Writing \(H=\sum_{j=1}^{h-1}1/j\), its certified additional cap width is
\(\min\{1/(4H),H/(2d)\}\), of order \(\log(h)/d\) when \(d\geq2H^2\),
with \(N^{O(h)}\) features and every numerical denominator charged. It
does not replace the section-selection obligation. The earlier
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/AFFINE_GRADE_TWO_HARMONIC_KERNELS_AND_ACTUAL_CONGRUENCE_VALUE_LATTICES.md}{grade-two
construction} is a predecessor; the shifted quadratic used here removes
both its grade-two restriction and its square-normal requirement.

\chapter{14. Acquiring integral Gram completions and recovering original
words}\label{acquiring-integral-gram-completions-and-recovering-original-words}

\textbf{WORKING MANUSCRIPT CHAPTER.} We search a complete affine lattice
of integral tensor metrics near a rational reference, then recover every
protected original word. The closed-ball quantum algorithm is proved in
the preceding chapter. The search radius is determined by the actual
correction-lattice content; a nearby protecting completion remains an
explicit premise.

The construction has three steps: acquire the integer Gram-identity
lattice, list its points in the correctly scaled neighborhood, and apply
the original-word reader to the units of every admitted positive metric.
The full proof and two concrete passing calibrations follow.

\section{1. Actual values and an exact linear identity
map}\label{actual-values-and-an-exact-linear-identity-map}

Let \(S\) be a specified original source, let \(\Phi :S\to Q^{P}\) be a
written tag, and suppose its ACTUAL value lattice
\(\Gamma =\operatorname{span}_{Z} \Phi (S)\) of full rational rank \(P\)
has been acquired. Its acquisition cost and basis height are part of the
input price. In a written basis of \(\Gamma\) put
\(f(x)=U^{-1} \Phi (x)\), so \(f(S)\) is integral and spans
\(\mathbb Z^{P}\). A Gram matrix \(H\) is integral on the actual values
precisely when \(H\) belongs to \(\operatorname{Sym}_{P}(Z)\). No free
coefficient overmodule or saturation replaces \(\Gamma\).

Supply a written desired pure function \(p:S\to Q\) and an acquired
exact rational linear system

\begin{align*}
 & T(H)=b  \iff   f(x)^{t} H f(x)=p(x) \text{ for } \text{ every } x \in  S. \tag{1}
\end{align*}

The off-diagonal entry \(H_{ij}\) has coefficient \(2f_{i} f_{j}\) in
this system. Its complete construction cost is charged. Two concrete
interfaces suffice. For explicitly written polynomial tags on an affine
integer source, compare all coefficients after the required identity
quotient. Alternatively acquire the actual rational span of the joint
same-variable values \(((f_{i} f_{j})_{i\le j},p)\). Evaluating the
linear functional \((H_{ii},2H_{ij},-1)\) on a spanning basis gives (1).
This second interface requires the actual joint span, not products of
independently acquired value spans. A whole congruence-source value
algorithm may supply it; an unknown finite-shell moment is not an input
for free.

For example, the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/LARGE_ODD_ROW_TAGS_EXACT_PARITY_VALUES_AND_INTEGRAL_PRODUCT_METRICS.md}{large
odd row bank} is \(\Psi _{h}(z)_{i,j}=z_{i}^{h-1}z_{j}\) for odd
\(h\ge 3\). It has \(P=N^{2}\) original monomials, so at most \(P^{2}\)
different products occur before collecting equal exponents. The high
numerical degree does not require a full Veronese expansion for (1);
exponent vectors and coefficients are written and charged. A compact
circuit bank with an unproved identity algorithm does not meet this
interface. For an implicit dictionary, a separately proved
identity-computation procedure must supply this complete system, with
every auxiliary variable, degree, coordinate and coefficient height
included in its cost.

Clear denominators in (1) and use integer Smith/Hermite methods. Either
there is no integral solution, in which case no integral Gram in the
prescribed family exists, or acquire

\begin{align*}
 & H_{*} + K,    K=\ker _{Z} T \subset  \operatorname{Sym}_{P}(Z), \\
 & K=Z K_{1}+\ldots +Z K_{m},    m\le P(P+1)/2. \tag{2}
\end{align*}

These are integer matrices with polynomial written height in the
complete system. The integer kernel spans the rational kernel, so (2) is
the full affine family, not a chosen one-direction subfamily. If
\(m=0\), test the unique \(H_{*}\) directly for positive definiteness
and stop.

\section{2. The searched metric and the perpendicular
offset}\label{the-searched-metric-and-the-perpendicular-offset}

Supply a positive rational bilinear form \(Q\) on the real vector space
\(\operatorname{Sym}_{P}(R)\) and a rational positive-definite reference
\(H_{0}\). Neither positivity of \(H_{0}\) nor the identities
\(T(H_{0})=b\) is inferred. A useful choice is ordinary Frobenius
\(Q(A,B)=\operatorname{tr}(AB)\); a coordinate-invariant choice relative
to \(H_{0}\) is

\begin{align*}
 & Q_{0}(A,B)=\operatorname{tr}(H_{0}^{-1} A H_{0}^{-1} B). \tag{3}
\end{align*}

Both are positive on symmetric matrices. Formula (3) is computed
rationally; a matrix square root is needed only in its proof. Put
\(B_{ij}=Q(K_{i},K_{j})\). Let \(D\) be a positive common denominator of
\(B\), and let \(g>0\) be the \(\operatorname{gcd}\) of all entries of
the positive integral matrix \(D B\). Then

\begin{align*}
 & B_{\mathrm{int}}=(D/g) B,        \tau =g/D \tag{4}
\end{align*}

is a positive primitive integral Gram on the ACTUAL correction lattice.
The numerical searched radius squared in \(Q\) is \(\tau\). Clearing
denominators without restoring this factor would change the theorem. All
of \(D,g,\tau\) and their written heights are acquired exactly.

Write \(E=H_{0}-H_{*}\). Compute \(a_{i}=Q(K_{i},E), t=B^{-1} a\), and

\begin{align*}
 & E_{\parallel}=\sum _{i} t_{i} K_{i}, \\
 & E_{\perp}=E-E_{\parallel},  \delta ^{2}=Q(E_{\perp},E_{\perp}). \tag{5}
\end{align*}

These are rational and have polynomial bit height. Orthogonality gives,
for every \(v \in  \mathbb Z^{m}\),

\begin{align*}
 & Q(H_{*}+\sum _{i} v_{i} K_{i}-H_{0}) \\
 & =(v-t)^{t} B(v-t)+\delta ^{2}. \tag{6}
\end{align*}

Thus the reference need not lie in the affine family. If \(T(H_{0})=b\),
its difference from \(H_{*}\) belongs to \(\ker _{Q} T\), which is
spanned by the \(K_{i}\), and \(\delta =0\). Otherwise the perpendicular
constant must be retained; projecting and silently keeping the old
radius would be incorrect.

There is an automatic even-content refinement for Frobenius that uses
the actual value span. For every integer identity correction \(C\) in
\(K\), reduction of \(f(x)^{t} C f(x)=0\) modulo2 gives
\(\sum _{i} C_{ii} f_{i}(x)=0\), since each integral square equals its
base modulo2. The values \(f(S)\) span \(\mathbb Z^{P}\), so every
\(C_{ii}\) is even. For any \(C,E\) in
\(K, \operatorname{tr}(CE)=\sum _{i} C_{ii} E_{ii}+2\sum _{i<j} C_{ij} E_{ij}\)
is consequently even. Thus a nonzero Frobenius correction lattice has
positive content \(g\) divisible by2. Its automatically available
squared search radius is at least2; this is not a guarantee that a
positive completion lies in that ball.

For Frobenius, \(D=1\) may be used and \(\tau\) is the integral content
of the correction Gram. For a requested total radius squared \(r^{2}\)
with \(0\le r^{2}\le \tau\), the theorem below lists every positive
integral completion at \(Q\)-distance squared at most \(r^{2}\) from
\(H_{0}\). Taking \(r^{2}=\tau\) is the largest complete ball supplied
by this normalization. Larger balls require a separate priced operation.

\section{3. The exact ordinary quantum call and its output
size}\label{the-exact-ordinary-quantum-call-and-its-output-size}

Primary Theorem \(26.1(a)\) has the following absolute contract. Given
an integral rank-\(m\) lattice Gram, a rational target \(t\), a
full-rank dual set with norms at most \(12m\) and a failure parameter
\(\epsilon\), it returns a sound subset of the closed radius-one ball
around \(t\), and with probability at least \(1-\epsilon\) returns the
entire ball. Its time and qubits have the stated quasipolynomial
dimension and fixed polynomial input-height bounds. Theorem \(1.4(a)\)
acquires the required dual advice by a Las Vegas quantum algorithm with
the same expected-time scale. Its norm bound is for length, not squared
length. These are primary algorithmic results. Their quantum
constructions are proved in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLOSED_RADIUS_ONE_LIST_DECODING.md}{closed
radius-one chapter} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{Fourier/bootstrap
chapter}; no generic CVP oracle replaces them.

Apply that algorithm to \(B_{\mathrm{int}}\) and the rational \(t\) from
(5). If \(\delta ^{2}>r^{2}\), the requested ball is empty and no call
is needed. Otherwise list all \(v\) with
\((v-t)^{t} B_{\mathrm{int}}(v-t)\le 1\), and keep only those satisfying

\begin{align*}
 & (v-t)^{t} B(v-t)+\delta ^{2}\le r^{2}, \\
 & H_{*}+\sum _{i} v_{i} K_{i} \text{ positive } \text{ definite }. \tag{7}
\end{align*}

Both tests are exact rational tests, with positive definiteness checked
by rational elimination or principal minors. The retained matrices are
ALWAYS integral, positive and satisfy (1). Every matrix satisfying (7)
occurs on the completeness event: (6) and \(r^{2}\le \tau\) imply its
correction lies in the primary radius-one ball. Recompute the lattice
and radius checks on every reported output, so no unsupported output can
become an admitted metric.

The list is polynomially bounded, independently of its center. In any
integral rank-\(m\) lattice, distinct points \(v,w\) in one closed unit
ball satisfy \(q(v-w)\) in \{1,2,3,4\}. In the \(m+1\) formal variables
\(Y_{0},Y_{1},\ldots ,Y_{m}\) define

\begin{align*}
 & F_{v}(Y_{0},Y)=\prod _{j=1}^{4} [Y_{0}-2b(v,Y)+q(v)-j]. \tag{8}
\end{align*}

At the lifted point \((q(w),w)\), this polynomial is 24 when \(w=v\) and
zero at every other listed point. Therefore these polynomials are
linearly independent. They have total degree at most four in \(m+1\)
variables, so

\begin{align*}
 & \text{ number } \text{ of } \text{ outputs } \le  \binom{m+5}{4}. \tag{9}
\end{align*}

This is an output bound, not a classical enumeration algorithm. It also
covers boundary points at distance exactly one. Coordinate bounds from
the inverse of \(B_{\mathrm{int}}\) show that every returned correction
has polynomial written bit height:
\(|v_{i}-t_{i}|^{2}\le (B_{\mathrm{int}}^{-1})_{ii}\).

Advice can be charged in expected time as stated in the primary. For a
bounded-time version, cap each Las Vegas attempt at twice its proved
expected bound, verify the resulting advice exactly, and repeat
\(O(\log (1/\epsilon ))\) times. Markov's inequality gives at least
one-half success per attempt; allocate half the failure budget to advice
and half to list completeness. This uses fresh bounded attempts, not
unverified advice or an unbounded loop inside a circuit.

\section{4. Positivity, original readout and the large-bank
budget}\label{positivity-original-readout-and-the-large-bank-budget}

For the intrinsic form (3), write
\(A=H_{0}^{-1}/2 (H-H_{0}) H_{0}^{-1}/2\). Then
\(Q_{0}(H-H_{0})=\operatorname{tr}(A^{2})\), so \(Q_{0}(H-H_{0})<1\)
implies every eigenvalue of A exceeds -1 and \(H>0\). Thus any requested
\(r^{2}<1\) gives an automatically positive neighborhood, provided the
full radius including \(\delta ^{2}\) is used. At equality, or for a
larger \(\tau\), the exact positive-definite test in (7) remains
necessary. For ordinary Frobenius, a supplied rational lower bound
\(\sigma \le \lambda _{\mathrm{min}}(H_{0})\) gives the sufficient
condition \(Q(H-H_{0})<\sigma ^{2}\). One may acquire
\(\sigma =1/\operatorname{tr}(H_{0}^{-1})>0\); no numerical spectral
oracle is required.

All completions have the same written pure values \(p\) on \(S\). If a
source first word \(x\) belongs to \(S\) and \(p(x)=1\), its actual tag
is a unit for EVERY admitted completion. Ordinary unit listing in
dimension \(P\), followed by a supplied complete projective or affine
original-word reader and exact original tests, then recovers it on the
joint completeness event, whenever at least one admitted completion
exists. Arbitrary value-lattice units are not presumed to be source
tags. There are at most \(2P\) units per positive integral metric, and
(9) prices all returned metrics and false readers. Divide the failure
budget over the complete portfolio, not only over a successful branch.

Consequently simultaneous metric acquisition and original-word recovery
have the same quasipolynomial cost class: all admitted completions share
\(p, (9)\) bounds the metric list, and each metric has at most \(2P\)
units. Run every supplied complete reader and retain the least verified
original energy. This introduces no additional useful-branch amplitude
premise. The hypotheses are that a first lies in \(S\) with \(p=1\) and
that the searched ball contains an admitted completion. No normalized
coherent list state or generic cold-state preparation is asserted.

Let \(C_{\mathrm{acq}}\) include actual \(\Gamma\) acquisition, the
complete identity system (1), reference construction and original
reader. The remaining classical matrix/integer work is polynomial in
their explicit dimensions and heights. The first quantum rank is
\(m\le P(P+1)/2\); subsequent ranks are \(P\). Hence
\(P=\exp (\operatorname{polylog} N)\), a QP-sized written identity
system and QP numerical tag degree still give an overall quasipolynomial
dimension cost and a fixed polynomial exponent on the original input
height. This does not assume that an implicit large polynomial system is
free to expand, or that a ball of arbitrary physical radius can be
rescaled to one without changing integrality.

\section{5. Two explicit nonproduct
calibrations}\label{two-explicit-nonproduct-calibrations}

The published \(A_2\) control uses \(f=(x^{2},xy,y^{2})\), actual
\(\Gamma =\mathbb Z^{3}\) and

\begin{align*}
 & H(t)=\begin{bmatrix}1&-1&t\\-1&3-2t&-1\\t&-1&1\end{bmatrix}, \\
 & p=(x^{2}-xy+y^{2})^{2},   -1/2<t<1 \text{ exactly } \text{ for } H(t)>0.
\end{align*}

The full integer affine family is \(H(0)+Z C\) with
\(C=\left[\begin{smallmatrix}0&0&1\\0&-2&0\\1&0&0\end{smallmatrix}\right]\).
Its Frobenius Gram is {[}6{]}, so \(\tau =6\) and
\(B_{\mathrm{int}}=[1]\). With reference \(H_{0}=H(1/4), t=1/4\) and
\(\delta =0\), the primary unit ball contains exactly the integers 0 and
1. They give \(H(0)\), which is integral positive, and \(H(1)\), which
is singular and is rejected. The squared Frobenius distance to \(H(0)\)
is \(6/16\). Its six units are the signs of \(f(1,0), f(0,1), f(1,1)\),
so the complete original reader recovers the grade-two \(A_2\) shell.
The same calculation handles the written scaling
\(a\left[\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right]\) at
binary-large \(a\). This is a recognizable calibration already solved by
the one-direction processor, not a new hard-input family.

A second calibration uses an ordinary positive even integral rank-eight
lattice and the source \(S=\{x:q(x)=2 \bmod 12\}\). Use all raw
homogeneous cubics, of dimension \(P=\binom{10}{3}=120\). The actual
value lattice is acquired by the published quadratic-congruence block DP
and total-degree-three Newton closure at numerical modulus12. Empty
sources are handled explicitly; a nonempty source contains an
affine12-grid, so its cubic values have full rational rank. The written
rational kernel

\begin{align*}
 & K(x,y)=b(x,y)^{3}/6-q(x)q(y)b(x,y)/24 \tag{10}
\end{align*}

is integral on every pair of source values: \(q(x)/2\) and \(q(y)/2\)
are 1 modulo6, while \(b^{3}-b\) is divisible by6 for every integer
\(b\). In harmonic coordinates its cubic coefficient is \(1/6\) and its
\(q\)-times-linear coefficient is

\begin{align*}
 & 1/[2(N+2)]-1/24=1/120 \text{ at } N=8,
\end{align*}

both strictly positive. Thus (10) is positive definite on the full cubic
feature space, and its pure value is \(q(x)^{3}/8\). Transport its
rational raw Gram through the ACTUAL value basis; pairwise integrality
makes the transported Gram \(H\) an acquired positive integral matrix.
Every actual grade-two tag is an \(H\)-unit. A full cubic projective
consistency check recovers its original primitive line, and the original
test \(q=2\) rejects false unit lines. No saturation or exact
finite-shell acquisition is used.

For a concrete occupied source, take
\(E_8=D_8 \cup (D_8+(1/2,\ldots ,1/2))\), with \(D_8\) the integer
vectors of even coordinate sum. It is even integral of covolume one, and
its first grade is two: nonzero integer words have squared norm at least
two and half-integer words at least \(8/4\). The explicit word
(1,1,0,\ldots,0) shows occupancy. An actual lattice basis transports the
construction to original integer coordinates. This fixed-rank control is
not a growing-rank coverage assertion.

There are nonzero rational cubic Gram identities:
\(\operatorname{Sym}_{120}\) has dimension7260, whereas homogeneous
sextics in eight variables have dimension \(\binom{13}{6}=1716\).
Acquire a nonzero integer identity \(C\) by the same exact map (1). With
\(\sigma =1/\operatorname{tr}(H^{-1}), B=\sum _{ij} |C_{ij}|\) and
\(\eta =\min (1,\sigma )/(4(B+1))\), the source-derived reference
\(H_{0}=H+\eta  C\) is positive and has Frobenius distance less than
\(1/4\) from the known integral \(H\). Its identities are unchanged.
Since the Frobenius correction content \(g\) is a positive integer,
\(H\) lies in the searched radius \(\tau =g\). This supplies a strict,
explicitly acquired passing reference for the full correction-space
algorithm; it does not assert such proximity for arbitrary banks.

\section{6. Prior work, exact advance and remaining
condition}\label{prior-work-exact-advance-and-remaining-condition}

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ALL_METRICS_AND_ONE_WITNESS_CONTINUATION.md}{ALL\_\allowbreak{}METRICS\_\allowbreak{}AND\_\allowbreak{}ONE\_\allowbreak{}WITNESS\_\allowbreak{}CONTINUATION.md}
(SHA256
35b26a86\allowbreak{}9262eea5\allowbreak{}2bb3c19c\allowbreak{}f4a25e76\allowbreak{}9f808b34\allowbreak{}f1ba7919\allowbreak{}0cb02fc4\allowbreak{}91377c01) and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/METRIC_SELECTION_COST_AUDIT.md}{METRIC\_\allowbreak{}SELECTION\_\allowbreak{}COST\_\allowbreak{}AUDIT.md}
(SHA256
ebdb904e\allowbreak{}d2f66ca1\allowbreak{}1b05a0ee\allowbreak{}2a4d67dc\allowbreak{}0b0d4dfa\allowbreak{}af0b487b\allowbreak{}6b0e401a\allowbreak{}61228a89)
distinguish global metric reductions, numerical index prices,
entering-word contact and physical versus scalar \(\theta\) information.
They do not supply the particular affine lattice of Gram completions
searched here. None of their original-word obligations is bypassed by
(1)--(7).

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ONE_VERONESE_IDEAL_DIRECTION_AND_EXACT_INTEGRAL_POSITIVE_METRIC_ACQUISITION.md}{One
Veronese ideal direction and exact integral positive metric acquisition}
(SHA256
0c678f03\allowbreak{}81790dbf\allowbreak{}1a28cd09\allowbreak{}48d93ef6\allowbreak{}13d0a07c\allowbreak{}f8ea29e4\allowbreak{}91c9e2be\allowbreak{}36f74e8c),
decides every member of one acquired correction line without a proximity
restriction. The present construction instead searches all simultaneous
identity directions in an explicitly normalized ball, possibly of QP
ordinary rank. It does not dominate that complete one-dimensional
interval algorithm. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/NONANNIHILATING_VERONESE_CORRECTION_AND_AN_EXACT_A2_UNIT_METRIC.md}{A2
note} supplies its complete calibration. The actual congruence-module
acquisition uses the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/AFFINE_GRADE_TWO_HARMONIC_KERNELS_AND_ACTUAL_CONGRUENCE_VALUE_LATTICES.md}{AFFINE\_\allowbreak{}GRADE\_\allowbreak{}TWO\_\allowbreak{}HARMONIC\_\allowbreak{}KERNELS\_\allowbreak{}AND\_\allowbreak{}ACTUAL\_\allowbreak{}CONGRUENCE\_\allowbreak{}VALUE\_\allowbreak{}LATTICES.md};
no Gaussian normalizer supplies that lattice.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FINITE_INDEX_COEFFICIENT_DECODING_AND_POSITIVE_COMPLETION_COSTS.md}{FINITE\_\allowbreak{}INDEX\_\allowbreak{}COEFFICIENT\_\allowbreak{}DECODING\_\allowbreak{}AND\_\allowbreak{}POSITIVE\_\allowbreak{}COMPLETION\_\allowbreak{}COSTS.md}
(SHA256
740de51d\allowbreak{}5601fe51\allowbreak{}71c6840c\allowbreak{}7a64387d\allowbreak{}ae07ff62\allowbreak{}fb6a2bdd\allowbreak{}3ff23317\allowbreak{}e34f59f8)
already records exact original-scale uses of the integral radius-one
decoder. That imported quantum decoder is not new here. The new
composition is its use on the ACTUAL integer Gram-identity lattice,
together with the perpendicular offset, content-restored radius, finite
output bound, positivity filter and original-tag reader.

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLOSED_RADIUS_ONE_LIST_DECODING.md}{closed
radius-one chapter} proves the absolute-radius contract, including
boundary points, advice acquisition and affine offsets; the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_DECODER.md}{integral
decoder} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{bootstrap}
establish its earlier quantum ingredients. These are an exposition of
the primary algorithm. The new composition in this chapter is the
correction-lattice search and its complete original-tag readout. Its
nearby protecting-completion condition is not replaced by a finite-shell
or covariance oracle.

\chapter{15. Classical integral Gram-correction
lists}\label{classical-integral-gram-correction-lists}

**Working manuscript --- Chapter \(15.*^{*}\) This chapter gives the
complete classical list construction for the full quadratic Veronese and
actual odd-row banks. The exact support blocks, elementary closed-ball
enumeration and polynomial merge are proved below. The sharper
general-rank bound separately cites exact CVP. A protecting reference
and existence of a nearby positive completion remain distinct from this
search; see the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_GRAM_COMPLETION_AND_ORIGINAL_READOUT.md}{general
correction chapter}.

\section{1. The acquired problem and the classical
conclusion}\label{the-acquired-problem-and-the-classical-conclusion}

Let \(f:S\to \mathbb Z^{P}\) be a written tag in a specified basis of
its ACTUAL value lattice, with
\(\operatorname{span}_{\mathbb Z} f(S)=\mathbb Z^{P}\). Supply a
rational polynomial \(p\) and its fully acquired coefficient system

\begin{align*}
 & T(H)=p  \iff   f(x)^{t} H f(x)=p(x) \text{ on } S, \\
 & H \in  \operatorname{Sym}_P(\mathbb Z). \tag{1}
\end{align*}

In the concrete cases below \(S=\mathbb Z^{N}\), so comparison of
polynomial coefficients is exact. A compact description of an unexpanded
identity system is not an input for free. The off-diagonal variable
\(H_{ij}\) has coefficient \(2f_{i} f_{j}\). Supply any rational
positive-definite reference \(H_{0}\); it need not satisfy (1).

Partition the unordered matrix coordinates \((i,j), i\le j\), into
blocks such that each coefficient equation of (1) involves one block
only. Distinct blocks are orthogonal for the Frobenius form

\begin{align*}
 & \langle A,B\rangle _{F}=\operatorname{tr}(AB)=\sum _{i} A_{ii} B_{ii}+2\sum _{i<j} A_{ij} B_{ij}. \tag{2}
\end{align*}

Integer normal forms either prove (1) has no integral solution or
acquire its FULL solution set

\begin{align*}
 & H_{*}+K,    K=\bigoplus _{s} K_{s},    K_{s}=\ker _{Z} T_{s}. \tag{3}
\end{align*}

All coordinates and all equation right sides are retained. A desired
coefficient outside the product span is an immediate inconsistency. Put
\(m_{s}=\operatorname{rank} K_{s}, m=\sum _{s} m_{s}\) and
\(b=\max _{s} m_{s}\). For \(m>0\) let \(g\) be the positive
\(\operatorname{gcd}\) of all Frobenius pairings between an acquired
integral basis of \(K\). For any rational squared radius \(R_{F}\) with
\(0\le R_{F}\le g\), there is a deterministic classical algorithm
listing EXACTLY all matrices

\begin{align*}
 & H \in  H_{*}+K,    \Vert H-H_{0}\Vert _{F}^{2}\le R_{F},    H>0. \tag{4}
\end{align*}

Its time is \(2^{O(b)}\) times a fixed polynomial in the explicit system
size, \(P\) and its total written bit height. It includes all boundary
ties. If \(m=0\), the unique \(H_{*}\) is tested directly, with no
content convention needed.

For the full raw quadratic Veronese bank, \(b\le 2\). For the
whole-source odd row bank in the canonical parity basis below,
\(b\le 8\) at \(h=3\) and \(b\le 6\) at every odd \(h\ge 5\). Thus (4)
is classically polynomial in the explicit data for both banks. This
replaces the correction-list stage of the general processor. It does not
acquire a protecting reference, prove that a positive completion lies in
the searched ball, or replace a subsequent integral-unit algorithm.

\section{2. A complete classical closed-unit list in small
rank}\label{a-complete-classical-closed-unit-list-in-small-rank}

Let \(K\) have a positive integral rank-\(b\) Gram and let \(t\) be
rational in its real span. Enumerate the \(2^{b}\) classes of \(K/2K\).
For each class \(a+2K\), solve exact CVP to \(t\), equivalently
\(\mathrm{CVP} \in  2K\) at target \(t-a\), and let \(v\) be one nearest
point in that class. Discard the class if \(\Vert v-t\Vert ^{2}>1\).
Otherwise retain \(v\) and test the single additional candidate

\begin{align*}
 & w=2t-v. \tag{5}
\end{align*}

Retain \(w\) only if it belongs to \(a+2K\) and has squared distance at
most one; deduplicate.

This gives the entire closed unit ball. Indeed distinct \(v,w\) in the
same parity class differ by a nonzero vector of \(2K\), so
\(\Vert v-w\Vert \ge 2\). If both lie in the closed unit ball about
\(t\), the triangle inequality gives \(\Vert v-w\Vert \le 2\). Equality
forces \(\Vert v-t\Vert =\Vert w-t\Vert =1\) and \(w=2t-v\). Hence each
class has at most two such points, and if it has two, every nearest
point supplied by CVP is one of this antipodal pair. A nearer third
point is impossible by the same inequality. No tie-enumeration oracle is
hidden in the CVP call.

The deterministic exact CVP contract is \(2^{O(b)}\) times a fixed
polynomial in the rational Gram/target height. Micciancio--Voulgaris,
Theorem 3.1 and Corollary 3.3, give the single-exponential dimension
bound; their input-bit convention and the target-bit discussion
explicitly keep polynomial height dependence. The rational-Gram
interface uses exact rational inner products in that algorithm, as in
the previously reviewed classical original-metric readout. Scaling to
\(2K\) and translating \(t\)-a preserve polynomial heights. Thus the
\(2^{b}\) calls, exact membership tests and (5) have the asserted cost.
Rank zero has its sole point.

There is also a direct fallback sufficient for both constant-block bank
theorems, without an exact-CVP call. Compute \(a 3/4-LLL\) basis
\(v_{1},\ldots ,v_{b}\) of the normalized integral block, with
size-reduced Gram--Schmidt coefficients. Its first vector has squared
norm at least one. The Lovasz inequality and \(|\mu _{i+1,i}|\le 1/2\)
give \(\Vert v_{i+1}^{*}\Vert ^{2}\ge \Vert v_{i}^{*}\Vert ^{2}/2\),
hence every Gram--Schmidt length is at least \(2^{-(b-1)/2}\). Starting
at coordinate \(b\) and working downward, enumerate integers in the
interval allowed by the remaining squared-radius budget one. At each
node its interval has length at most
\(2/\Vert v_{i}^{*}\Vert \le 2^{(b+1)/2}\), independently of the
numerical size of the rational target; its center is computed exactly
from the already chosen coordinates. There are at most
\((b+1)(1+2^{(b+1)/2})^{b}=2^{O(b^{2})}\) nodes. Exact rational squared
comparisons include the endpoints, and the final test lists precisely
the closed ball. LLL, the rational Gram--Schmidt data, integer interval
bounds and every visited coordinate have polynomial written height;
integer bounds are obtained by exact squared comparisons, without a
numerical square-root oracle. Thus standard polynomial-time LLL plus
this explicit triangular enumeration already gives a classical
polynomial algorithm when \(b\le 8\). The sharper general \(2^{O(b)}\)
bound uses the preceding sourced CVP route.

For later use, a separate dimension-polynomial bound holds for ANY
integral rank-\(r\) lattice and ANY translated closed unit ball:

\begin{align*}
 & \text{ number } \text{ of } \text{ lattice } \text{ points } \le  \binom{r+5}{4}. \tag{6}
\end{align*}

For distinct listed points \(v,w, q(v-w)\) is an integer in \{1,2,3,4\}.
In the \(r+1\) variables \((Y_{0},Y)\), the polynomials

\begin{align*}
 & F_{v}(Y_{0},Y)=\prod _{j=1}^{4} [Y_{0}-2b(v,Y)+q(v)-j]
\end{align*}

evaluate to 24 at \((q(v),v)\) and to zero at every other listed lift.
They are linearly independent and have degree at most four, proving (6).
This proof includes boundary points and arbitrary rational centers. The
small-rank parity algorithm supplies enumeration; (6) will control
merging, not serve as an enumeration oracle.

\section{3. Projection, actual content and polynomial
merging}\label{projection-actual-content-and-polynomial-merging}

Choose the blockwise integer kernel bases in (3), and let \(B_{s}\) be
their Frobenius Grams. Cross-block entries vanish. The measured global
content \(g\) divides EVERY entry of EVERY \(B_{s}\), so

\begin{align*}
 & Q_{s}=B_{s}/g
\end{align*}

is a positive integral Gram whenever \(m_{s}>0\). Using a larger
separate block content without restoring a common physical scale would
describe a different ball; we use only this one measured \(g\).

Write \(E=H_{0}-H_{*}\). Project \(E\) rationally onto the real span of
\(K\), block by block. If \(t_{s}\) are its basis coordinates and
\(E_{\perp}\) the remaining perpendicular part, put
\(\delta ^{2}=\Vert E_{\perp}\Vert _{F}^{2}\). For all integer
coefficient vectors \(z_{s}\),

\begin{align*}
 & \Vert H_{*}+\sum _{s} K_{s} z_{s}-H_{0}\Vert _{F}^{2} \\
 & =\delta ^{2}+\sum _{s} (z_{s}-t_{s})^{t} B_{s}(z_{s}-t_{s}). \tag{7}
\end{align*}

This retains offsets from inconsistent reference coefficients and from
zero-dimensional blocks. If \(\delta ^{2}>R_{F}\), the answer is empty.
Otherwise the remaining normalized budget is

\begin{align*}
 & R=(R_{F}-\delta ^{2})/g,    0\le R\le 1. \tag{8}
\end{align*}

For each nonzero block use Section 2 to list all \(z_{s}\) with
\((z_{s}-t_{s})^{t} Q_{s}(z_{s}-t_{s})\le 1\). Merge these lists
successively, retaining precisely the prefixes whose accumulated cost is
at most \(R\). Costs are nonnegative, so every feasible complete tuple
survives every prefix. Conversely every retained complete tuple obeys
(7); after reconstructing \(H\), test \(H>0\) by exact rational
elimination.

There is no exponentially large intermediate product. After any number
of blocks, the retained prefixes lie in a translated closed unit ball in
their integral orthogonal direct-sum lattice. If its rank is
\(r\le m, (6)\) bounds that prefix list by
\(\binom{r+5}{4}\le \binom{m+5}{4}\). Each next local list also has
polynomial length by (6), so generating and filtering pairs costs a
fixed polynomial in \(m\) and the number of blocks. All rational
accumulated costs, projection coordinates and answers have polynomial
written height: for example each listed coordinate satisfies
\(|z_{i}-t_{i}|^{2}\le (Q_{s}^{-1})_{ii}\). Integer normal forms and
rational inverses have polynomial output heights in the explicit input
size. Together with the block CVP calls this proves Section 1, with no
quantum call and no numerical-radius enumeration.

The original even-content observation still applies. For an integer
identity \(C\), reduction of \(f(x)^{t} C f(x)=0\) modulo two gives
\(\operatorname{diag}(C)\) dot \(f(x)=0\); actual \(f(S)\) spans
\(\mathbb Z^{P}\), hence every \(C_{ii}\) is even. Thus
\(\operatorname{tr}(CD)\) is even for all integer identities \(C,D\),
and a nonzero correction lattice has \(g\) divisible by two. The
algorithm measures \(g\) exactly; it does not silently replace a larger
content by two or assume that this radius contains a completion.

\section{4. Raw monomial banks and the full quadratic
Veronese}\label{raw-monomial-banks-and-the-full-quadratic-veronese}

Suppose \(f_{i}=x^{E_{i}}\) are distinct written monomials and their
actual whole-source value lattice is \(\mathbb Z^{P}\) in this RAW
basis. Group the unordered matrix entries by the exponent sum
\(E_{i}+E_{j}\). Within such a group the one coefficient equation has
weights one on a diagonal entry and two on an off-diagonal entry.
Different groups use disjoint matrix coordinates. Thus (3) holds, and a
group of \(M\) entries has kernel rank \(M-1\). The input cost includes
acquiring or proving the raw actual-lattice premise; it is false for
general high-degree monomial banks without that check.

Consequently, if each exponent sum has at most \(M\) factor pairs, (4)
has cost \(2^{O(M)}\) times polynomial explicit size and height.
Exponents are stored in binary; collecting pair sums does not require a
dense expansion to the numerical degree. A desired \(p\) is compared
with those collected coefficients, and any extra nonzero coefficient is
rejected.

For \(\Phi _{2}(x)=(x_{i} x_{j})_{i\le j}\), the raw value lattice
really is \(\mathbb Z^{P}, P=N(N+1)/2\): \(\Phi _{2}(e_{i})\) supplies
each square coordinate, and
\(\Phi _{2}(e_{i}+e_{j})-\Phi _{2}(e_{i})-\Phi _{2}(e_{j})\) supplies
each mixed coordinate. Every degree-four monomial has at most three
unordered factorizations into degree-two monomials. Indeed its four
variable occurrences can be partitioned into two pairs in three ways;
repetitions only identify choices. Hence all correction blocks have rank
at most two, regardless of \(N\), the source Gram, reference or
coefficient heights. The full Frobenius ball (4), including an
off-family reference and all ties, is therefore deterministically
polynomial-time enumerable for this entire bank.

\section{5. The actual odd row bank and constant support
blocks}\label{the-actual-odd-row-bank-and-constant-support-blocks}

Fix odd \(h\ge 3\) and \(\Psi _{h}(x)_{ij}=x_{i}^{h-1}x_{j}\), with
\(P=N^{2}\). Its actual value lattice on \(\mathbb Z^{N}\) is

\begin{align*}
 & \Gamma =\{X \in  \operatorname{Mat}_{N}(Z): X_{ij}=X_{ji} \bmod 2 \text{ for } i<j\}. \tag{9}
\end{align*}

All values satisfy this parity. Conversely values at \(e_{i}\) and
\(e_{i}\pm e_{j}\) supply \(E_{ii}\) and \(E_{ij}\pm E_{ji}\) by integer
subtraction, so these are an acquired basis of the exact lattice. Use
the canonical basis \(E_{ii}, E_{ij}+E_{ji}, E_{ij}-E_{ji}\). The
feature COORDINATES in that basis are

\begin{align*}
 & f_{ii}=x_{i}^{h}, \\
 & f_{ij}^{+}=(x_{i}^{h-1}x_{j}+x_{j}^{h-1}x_{i})/2, \\
 & f_{ij}^{-}=(x_{i}^{h-1}x_{j}-x_{j}^{h-1}x_{i})/2. \tag{10}
\end{align*}

They take integer values and span \(\mathbb Z^{P}\). Although their
written polynomial coefficients are rational, (1) is an integer-Gram
problem in exactly this actual basis.

Every monomial of a feature in (10) has its exact variable support
\(\{i\}\) or \(\{i,j\}\). Every nonzero monomial in a product
\(f_{a} f_{b}\) therefore has exact support
\(S=\operatorname{supp}(f_{a}) \cup \operatorname{supp}(f_{b})\), of
size at most four. Coefficient cancellation cannot produce a smaller
support. Partition matrix entries by this union \(S\). All polynomial
equations split by \(S\), and Frobenius is orthogonal across these
disjoint matrix-coordinate blocks. There are \(O(N^{4})\) blocks. A
support \(S\) contains at most \(|S|^{2}\le 16\) feature coordinates,
giving the immediate uniform bound of 136 matrix entries per block.

The sharper ranks are also elementary. Within each pair support, passing
from the two raw oriented features to \(f^{+},f^{-}\) is invertible over
\(Q\). This transformation preserves the union-support spaces of
quadratic matrix coordinates, so their dimensions and polynomial-image
ranks can be counted in raw coordinates. The counts are:

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1304}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
exact support size
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
matrix entries
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
image rank, \(h=3\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
kernel rank, \(h=3\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
image rank, odd \(h\ge 5\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
kernel rank, odd \(h\ge 5\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & 1 & 1 & 0 & 1 & 0 \\
2 & 8 & 5 & 3 & 7 & 1 \\
3 & 18 & 10 & 8 & 12 & 6 \\
4 & 12 & 6 & 6 & 6 & 6 \\
\end{longtable}
}

For support two, the four raw feature exponents in one coordinate are
\(0,1,h-1,h\). Excluding the two support-one squares, their distinct
pair sums are \(\{1,2,h-1,h,h+1,2h-2,2h-1\}\); these collapse to five
when \(h=3\) and are seven otherwise. There are eight matrix entries.
For support three, six entries pair a singleton with a disjoint oriented
edge; twelve pair two intersecting oriented edges. Their exponent
patterns are permutations of \((h,h-1,1), (2h-2,1,1)\) and
\((2,h-1,h-1)\). These give respectively six, three and three different
monomials for \(h\ge 5\); at \(h=3\) the last three coincide as (2,2,2).
For support four, the three disjoint edge matchings give twelve oriented
products; their monomials are specified by the six choices of the two
variables with exponent \(h-1\), the other two having exponent one.
Monomials are independent, proving every image rank in the table.

Thus \(b\le 8\) for \(h=3\) and \(b\le 6\) for every odd \(h\ge 5\).
Each product in (10) has at most four monomials and denominator at most
four. Exact exponent comparison automatically handles all coincidences.
Constructing (1), its support blocks and their integer kernels costs
polynomial work in \(N\), log \(h\) and the written coefficient heights;
there is no \(N^{h}\) expansion. Section 3 now lists the COMPLETE
Frobenius correction ball classically in that price. Evaluation of tags
on large words and the later original-word reader retain their
separately charged numerical-\(h\) height cost; this sparse
identity-list theorem does not remove it.

\section{6. Basis, metric and coverage
boundaries}\label{basis-metric-and-coverage-boundaries}

The row conclusion uses Frobenius in the canonical ACTUAL parity basis
(10). The basis is acquired explicitly, not inferred from a saturation.
Transporting a metric/reference into it is rational and exact. An
arbitrary further integer rebasing generally changes Frobenius and may
destroy its block orthogonality. Likewise the intrinsic form
\(\operatorname{tr}(H_{0}^{-1} A H_{0}^{-1} B)\) generally couples
support blocks. The same classical argument applies to another form only
after its integral block-orthogonality and normalization have been
verified. The general intrinsic correction processor retains its
previous quantum guarantee.

Restrictions to congruence sources or other actual value sublattices can
also change the feature basis and couple these blocks. They require
their own acquired decomposition; the whole-source statements above do
not silently pass to them. Polynomial identities modulo a source ideal
must likewise be checked for support coupling rather than treated as
unrestricted coefficient identities.

Every returned matrix is an actual positive integral metric with the
prescribed pure function \(p\). If the separate source/readout
hypotheses ensure that \(p\) takes value one at a retained original
minimum, any admitted completion protects that tag and the existing
unit-list/readout procedure applies. This note supplies an exact
classical search of the measured neighborhood, including an honest empty
answer. It asserts neither a universal nearby integral completion nor an
all-input minimum-retention theorem.

The general correction lattice, exact perpendicular offset, even-content
observation and degree-four list bound are developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/INTEGRAL_GRAM_CORRECTION_LATTICES_AND_QUANTUM_METRIC_ACQUISITION.md}{INTEGRAL\_\allowbreak{}GRAM\_\allowbreak{}CORRECTION\_\allowbreak{}LATTICES\_\allowbreak{}AND\_\allowbreak{}QUANTUM\_\allowbreak{}METRIC\_\allowbreak{}ACQUISITION.md}
and the corresponding manuscript chapter. The exact odd-row arithmetic
and projective reader are in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/LARGE_ODD_ROW_TAGS_EXACT_PARITY_VALUES_AND_INTEGRAL_PRODUCT_METRICS.md}{LARGE\_\allowbreak{}ODD\_\allowbreak{}ROW\_\allowbreak{}TAGS\_\allowbreak{}EXACT\_\allowbreak{}PARITY\_\allowbreak{}VALUES\_\allowbreak{}AND\_\allowbreak{}INTEGRAL\_\allowbreak{}PRODUCT\_\allowbreak{}METRICS.md}.
This continuation replaces their Frobenius LIST operation on the two
specified banks by the block construction above; it leaves their other
scopes unchanged.

External algorithmic input: \(D\). Micciancio and \(P\). Voulgaris,
\href{https://cseweb.ucsd.edu/~pvoulgar/files/voronoi.pdf}{A
deterministic single exponential time algorithm for most lattice
problems based on Voronoi cell computations}, Theorem 3.1, Corollary 3.3
and the explicit basis/target bit-height clauses. The imported contract
is exact deterministic CVP, not a reproduction of its internal proof;
the constant-block conclusions also follow from the elementary
enumeration proof above. The previously reviewed
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/CLASSICAL_HOMOGENEOUS_BINARY_UNIT_TAG_READOUT.md}{CLASSICAL\_\allowbreak{}HOMOGENEOUS\_\allowbreak{}BINARY\_\allowbreak{}UNIT\_\allowbreak{}TAG\_\allowbreak{}READOUT.md}
uses the same rational-Gram interface. All support counts, parity-list
completeness, offset bookkeeping and polynomial merging above are proved
directly.

\chapter{16. Input-derived tensor metrics at growing normalized
minimum}\label{input-derived-tensor-metrics-at-growing-normalized-minimum}

**Working manuscript --- Chapter \(16.*^{*}\) This chapter constructs a
positive integral tag metric from a written Gram on a recognizable
growing-minimum family, and on tested rational and dense integral
perturbations. It assumes neither a shortest vector nor a supplied
tensor chart or successful metric. Every proof is given below. These
families are classically solvable; no quantum speedup or general
tensor-recognition theorem is asserted. The optional ordinary unit-list
composition uses the preceding
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_DECODER.md}{integral
decoder} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{bootstrap}.

\section{1. Input and conclusion}\label{input-and-conclusion}

Write \(q_{G}(x)=x^{T} Gx\) and \(b_{G}(x,y)=x^{T} Gy\). Let
\(N=8^{t}, t\ge 1\), and let \(G\) be a written positive integral
unimodular Gram matrix. Section 2 gives a deterministic polynomial-bit
test which accepts precisely the inputs admitting the following verified
chart in the written coordinate ordering:

\begin{align*}
 & G=C_{1} \otimes  \ldots  \otimes  C_{t}, \tag{1}
\end{align*}

where every \(C_{j}\) is a positive integral rank-eight Gram integrally
isometric to \(E_8\). In particular, arbitrary integral rechartings of
the individual factors are allowed. No assertion is made that the test
finds a factorization hidden by an arbitrary global
\(\mathrm{GL}_N(\mathbb Z)\) change of coordinates. Denote the original
input bit length by \(\beta\).

For every accepted input, set \(P=120^{t}\) and \(D=24^{t}\). We acquire
a sparse integer polynomial map
\(\Psi :\mathbb Z^{N} \to  \mathbb Z^{P}\) of total degree three, a full
ambient congruence source \(S\) which contains every original shortest
vector, its ACTUAL value lattice
\(\Gamma =\operatorname{span}_{Z} \Psi (S)\), and a positive rational
raw Gram \(H_{\mathrm{raw}}\) whose transport to \(\Gamma\) is integral.
All shortest tags are units. Their original words are recovered by
unique coordinatewise rational cube roots and exact checks. The
construction proves

\begin{align*}
 & \det  G=1,    \mu (G)=2^{t}=N^{1/3},    P=N^{\log _{8} 120}. \tag{2}
\end{align*}

The normalized squared minimum therefore grows with \(N\). The source is
a union of full original \(D \mathbb Z^{N}\) cosets, not only the
decomposable tensor variety and not an unknown finite shell. A direct
Newton construction acquires
\(\Gamma  \in  \exp (O(\log ^{2}(2N))) \operatorname{poly}(\beta )\)
time. A more precise explicit orthogonal-unit argument actually supplies
its basis in polynomial time on this family. Ordinary integral unit
listing, if used, has dimension \(P\) and cost
\(\exp (O(\log ^{2}(2N))) \operatorname{poly}(\beta ,\log (1/\epsilon ))\),
with completeness probability at least \(1-\epsilon\). There is also an
entirely classical original-word construction on the accepted family.

\section{2. Recognizing the written factors without a supplied
first}\label{recognizing-the-written-factors-without-a-supplied-first}

At a stage of dimension \(8m\), partition the current Gram into
eight-by-eight blocks of size \(m\). Let \(g\) be the positive
\(\operatorname{gcd}\) of the entries of the first diagonal block, and
put \(B=G_{11}/g\). Test that every block is an INTEGER scalar
\(a_{ij}\) times \(B\), and put \(A=(a_{ij})\). The scalars are obtained
by an integer Bezout relation among the entries of the primitive matrix
\(B\), followed by exact equality checks. Test that A is positive
integral even unimodular of rank eight and that \(B\) is positive
integral unimodular. Recurse on \(B\), stopping at rank eight. At each
rank-eight factor perform the \(E_8\) chart test below. Accept only
after verifying all tensor equalities and all factor charts.

Every genuine factorization (1) passes the scalar-block test: an
integral unimodular Gram has content one, so the \(\operatorname{gcd}\)
of \(C_{1},11\) times the residual tensor Gram is exactly \(C_{1},11\).
The residual tensor remains integral unimodular. Conversely the exact
block equalities and accepted factor charts prove (1). All tests use
\(\operatorname{gcd}\), integer linear algebra and exact
positive-definiteness tests on polynomial-bit matrices.

Here is a fully finite fixed-rank chart test. In standard Euclidean
coordinates let
\(D_8=\{z \in  \mathbb Z^{8}:\sum  z_{i}\text{ even}\}, h=(1/2,\ldots ,1/2)\),
and \(E_8=D_8+Z h\). It is integral and even: \(b(h,z)=\sum  z_{i}/2\)
is integral on \(D_8\) and \(q(h)=2\). Its covolume is one, since
\(D_8\) has covolume two and \([E_8:D_8]=2\). A fixed norm-two basis is
\(h\) together with \(\alpha _{2},\ldots ,\alpha _{8}\), where
\(\alpha _{i}=e_{i}-e_{i+1}\) for \(1\le i\le 7\) and
\(\alpha _{8}=e_{7}+e_{8}\). In the \(D_8\) basis
\(\alpha _{1},\ldots ,\alpha _{8}\), the \(\alpha _{1}\) coefficient of
\(h\) is \(1/2\); replacing \(\alpha _{1}\) by \(h\) therefore gives
covolume one. Its fixed integral Gram is denoted \(C_{E}\).

Run exact \(3/4-LLL\) on a candidate rank-eight factor, with size
reduction \(|\mu _{ij}|\le 1/2\). If this factor is an \(E_8\) copy, its
eight independent norm-\(\sqrt{2}\) basis roots imply that the last
Gram-Schmidt squared length is at most two: at least one root has a
nonzero integer last coefficient. The Lovasz inequalities then give
every Gram-Schmidt squared length at most 256. Reject if this upper
bound fails. Since their product is the determinant one, every squared
length is at least \(256^{-7}=2^{-56}\). A norm-\(\sqrt{2}\) vector has
each orthogonal coordinate of magnitude below \(2^{29}\); reverse
substitution through the size-reduced triangular basis bounds every
integer coordinate by \(2^{36}\). Enumerate this fixed box, retain the
norm-two vectors, and test all ordered eight-tuples against \(C_{E}\). A
matching tuple has determinant \(\pm 1\) because its Gram and the
ambient Gram both have determinant one. It is therefore a verified
integral \(E_8\) chart. A true \(E_8\) factor passes; a false input is
accepted only if the verified chart actually exists. This enormous but
absolute fixed-rank enumeration has polynomial cost in the original
height, with no dependence of its exponent on \(t\) or \(\beta\). LLL
and the final chart coordinates have polynomial binary height.

\section{3. Elementary tensor minimum and all equality
cases}\label{elementary-tensor-minimum-and-all-equality-cases}

The minimum statement is a special \(E\)-type consequence, not a new
tensor minimum theorem. We give the elementary \(E_8\) proof to make the
family explicit. Let \(M\) be any positive lattice with squared minimum
\(\mu\). Under \(E_8 \otimes  M\) inside \(M_{R}^{8}\) its vectors are

\begin{align*}
 & (x_{1}+y/2,\ldots ,x_{8}+y/2), \\
 & x_{i},y \in  M,    \sum _{i} x_{i} \in  2M. \tag{3}
\end{align*}

Indeed \(D_8 \otimes  M\) consists of the integral \(M\)-tuples whose
sum is in \(2M\); adjoining \(h \otimes  M\) gives (3). If \(y\) belongs
to \(2M\), all eight coordinates lie in \(M\) and their sum is in
\(2M\). A vector with only one nonzero coordinate has that coordinate in
\(2M\) and squared norm at least \(4\mu\). A vector with at least two
nonzero coordinates has norm at least \(2\mu\). Equality \(2\mu\)
requires exactly two minimum coordinates which are congruent modulo
\(2M\).

If \(y\) does not belong to \(2M\), all doubled coordinates
\(c_{i}=2x_{i}+y\) are nonzero in the same class modulo \(2M\). Hence
the squared norm is at least \(8\mu /4=2\mu\). Equality requires all
\(c_{i}\) to be minimum vectors. Two congruent minimum vectors \(v,w\)
must satisfy \(w=\pm v\): otherwise both \((v+w)/2\) and \((v-w)/2\) are
nonzero in \(M\), while their squared norms sum to \(\mu\),
contradicting the lower bound \(2\mu\). Thus in the equality case all
\(c_{i}=\pm v\) for one minimum \(v\). Moreover sum \(c_{i}\) belongs to
\(4M\). A minimum vector is primitive, so the number of \(\setminus\)
signs is even. The corresponding half-integral sign vector is an \(E_8\)
root. In the integral case the same congruent-minimum argument gives a
two-coordinate \(E_8\) root tensored with a minimum of \(M\).

Consequently \(\mu (E_8 \otimes  M)=2\mu (M)\), and EVERY minimum is a
pure tensor with both factors minimum. Iterating proves (2) and says
that every first of (1) is a product of \(E_8\) roots. Standard \(E_8\)
has exactly 240 roots: 112 vectors \(\pm e_{i}\pm e_{j}, i<j\), and 128
half-integral sign vectors with an even number of \(\setminus\) signs.
Its 120 unoriented root lines and their coordinates are explicitly
obtained in every acquired factor chart. This enumeration is fixed
dimensional, not an oracle for an unknown original shell.

\section{4. The factor cubic metric, including strict
positivity}\label{the-factor-cubic-metric-including-strict-positivity}

For a rank-eight factor \(C\), write
\(\phi (z)=(z^{\alpha})_{|\alpha |=3}\), using all 120 raw homogeneous
cubic monomials. Define its rational raw Gram \(H_{C}\) by

\begin{align*}
 & \phi (z)^{T} H_{C} \phi (w) \\
 & = b_{C}(z,w)^{3}/6-q_{C}(z)q_{C}(w)b_{C}(z,w)/24. \tag{4}
\end{align*}

Expanding the displayed bilinear kernel in the two monomial dictionaries
acquires \(H_{C}\) exactly; \(24 H_{C}\) is integral in the original
factor coordinates. To prove strict positivity, identify cubics with
symmetric third tensors on the Euclidean space carrying \(C\). The
canonical tensor pairing gives \(b(z,w)^{3}\). The trace map \(T\) has
\(T(z^{\otimes 3})=q(z)z\); its adjoint is
\(\operatorname{sym}(g\otimes  v)\), and \(TT^{*}=(8+2)I/3\). Thus
\(\Vert T\Vert ^{2}=10/3\). The quadratic form in (4) is
\((1/6)\Vert v\Vert ^{2}-(1/24)\Vert Tv\Vert ^{2}\), bounded below by
\(\Vert v\Vert ^{2}/36\). The identification with raw monomial
coordinates is invertible, so \(H_{C}\) is positive definite.

For \(q_{C}(z)=q_{C}(w)=2\) modulo 12, put \(a=q_{C}(z)/2\) and
\(a'=q_{C}(w)/2\). Then \(a,a'=1\) modulo 6, and (4) equals
\((b^{3}-aa'b)/6\), an integer. On the diagonal it is
\(q_{C}(z)^{3}/8\). For roots this is one. Distinct unoriented root
lines have \(b\) in \{-1,0,1\}, and their cubic tags are orthogonal
because \((b^{3}-b)/6=0\). Choosing one sign on each line therefore
supplies 120 orthogonal units, a real basis of the full cubic feature
space.

This is the rank-eight cubic harmonic metric already recorded in the
published Gram-correction calibration. Here it is acquired from each
input factor and then used on growing original dimension.

\section{5. A sparse degree-three tag of the whole original
word}\label{a-sparse-degree-three-tag-of-the-whole-original-word}

Index an original coordinate by \(A=(a_{1},\ldots ,a_{t})\) in
\(\{1,\ldots ,8\}^{t}\). A feature index consists of a sorted triple
\(a_{j}\le b_{j}\le c_{j}\) at every site \(j\). With global
multiindices \(A=(a_{j}), B=(b_{j}), C=(c_{j})\), define

\begin{align*}
 & \Psi _{A,B,C}(X)=X_{A} X_{B} X_{C}, \\
 & A\le B\le C \text{ coordinatewise }. \tag{5}
\end{align*}

There are \(P=120^{t}\) features. They are DISTINCT monomials: their
unordered global triple determines A as the coordinatewise minimum,
\(C\) as the maximum and \(B\) as the remaining element. Ties only
permute identical global indices. In particular, no coefficient
averaging or omitted denominator is present. Every coordinate cube
\(X_{A}^{3}\) occurs.

On a pure word \(X=z_{1}\) tensor \ldots{} tensor \(z_{t}, (5)\) is
exactly \(\phi (z_{1})\) tensor \ldots{} tensor \(\phi (z_{t})\). Set

\begin{align*}
 & H_{\mathrm{raw}}=H_{C_{1}} \otimes  \ldots  \otimes  H_{C_{t}}, \\
 & p(X)=\Psi (X)^{T} H_{\mathrm{raw}} \Psi (X),    D=24^{t}. \tag{6}
\end{align*}

This is an acquired rational SPD matrix with \(D H_{\mathrm{raw}}\)
integral. For a pure \(X\) its value is
\(\prod _{j}(q_{C_{j}}(z_{j})^{3}/8)\). Every original first therefore
has \(p=1\). The metric factors across the recognized eight-dimensional
tensor sites; it is not claimed to be nonfactorizable in every
representation. It is distinct from a row-product metric A tensor \(G\)
and, for \(t\ge 2\), its original pure function is genuinely NONRADIAL.
To see this, choose incomparable multiindices \(A,B\). On
\(X=s e_{A}+r e_{B}\) only the coordinate cubes \(s^{3},r^{3}\) survive
in (5), so \(p\) has only \(s^{6},s^{3}r^{3},r^{6}\). Writing
\(q_{G}(X)=\alpha  s^{2}+2\gamma  sr+\beta  r^{2}, \alpha ,\beta >0\),
the coefficient of \(s^{4}r^{2} \in  q_{G}(X)^{3}\) is
\(3\alpha ^{2} \beta +12\alpha  \gamma ^{2}>0\). Thus \(p\) cannot be a
scalar multiple of \(q_{G}^{3}\).

\section{6. Full ambient congruence source and its ACTUAL
lattice}\label{full-ambient-congruence-source-and-its-actual-lattice}

For each factor take all \(z_{j}\) in \((Z/DZ)^{8}\) satisfying
\(q_{C_{j}}(z_{j})=2\) modulo 12, using coordinate representatives
\(0,\ldots ,D-1\). Form \(a=z_{1}\) tensor \ldots{} tensor
\(z_{t} \in  \mathbb Z^{N}\), and define

\begin{align*}
 & S = \cup _{a} (a+D \mathbb Z^{N}),    \Gamma =\operatorname{span}_{Z} \Psi (S). \tag{7}
\end{align*}

Duplicate cosets may be removed by exact residue comparison. This is a
union of full original affine grids, not a promise that its words remain
decomposable. Every original minimum is a pure product of factor roots
by Section 3. Reducing those roots modulo \(D\) gives one of the
displayed \(a\), so every minimum lies in \(S\).

For two representatives \(a,a', (4)--(6)\) give an integer pairing of
their tags. Since (5) has integer coefficients, \(\Psi (a+Dz)-\Psi (a)\)
belongs to \(D \mathbb Z^{P}\) for every original \(z\). As
\(D H_{\mathrm{raw}}\) is integral, expanding the pairing of any two
such tags proves that \(H_{\mathrm{raw}}\) is integral on \(\Gamma\).
This is bilinear integrality on the ACTUAL source span; it is not
inferred from diagonal values alone.

There are at most \(D^{8t}=24^{8t^{2}}\) seed tuples, an
\(\exp (O(\log ^{2}(2N)))\) bound. For a direct exact acquisition, use
the full ordinary degree-at-most-three monomial dictionary in \(N\)
variables. For each seed \(a\), include the finite differences

\begin{align*}
 & \prod _{i} (T_{D e_{i}}-I)^{\alpha _{i}} [\mathrm{monomial} \text{ values } \text{ at } a], \\
 & \alpha _{i}\ge 0,    \sum  \alpha _{i}\le 3. \tag{8}
\end{align*}

Project to the selected coordinates (5) and take an integer image/HNF
basis. Higher total differences vanish. The multivariate Newton formula
with generalized integer binomial coefficients expresses every integer
translate as an INTEGER combination of (8); each difference is itself an
integer combination of actual translated values. Thus the result is
exactly \(\Gamma\), without saturation. The dictionary and number of
differences per seed are \(\binom{N+3}{3}\). At least one seed exists,
and a polynomial vanishing on its full affine \(D\)-grid vanishes
identically. The distinct monomials (5) are independent, so \(\Gamma\)
has full rational rank \(P\). Seed, difference and HNF heights are
polynomial in \(N\) and \(\beta\), with a fixed exponent on \(\beta\);
the seed-count factor is the displayed QP bound.

There is a sharper exact basis on this accepted family. Choose the 120
root-line representatives in each factor and tensor their cubic tags. By
Section 4 these give \(P\) mutually orthogonal units for
\(H_{\mathrm{raw}}\). Each is the tag of an actual first in \(S\). Let
\(\Gamma _{0}\) be their integer span, with basis matrix \(U\). Then
\(\Gamma _{0}\) is unimodular in \(H_{\mathrm{raw}}\), and

\begin{align*}
 & \Gamma _{0} \subset  \Gamma  \subset  \Gamma _{0}\#=\Gamma _{0}, \\
 & \text{ hence } \Gamma =\Gamma _{0} \text{ and } U^{T} H_{\mathrm{raw}} U=I_{P}. \tag{9}
\end{align*}

The second inclusion follows from the already proved pairwise
integrality on \(\Gamma\), because \(\Gamma\) contains \(\Gamma _{0}\).
This is an exact actual-lattice argument, not substitution of a formal
tensor overmodule. The fixed factor root lists and their \(P\) tensor
products supply \(U\) in polynomial time and height. The Newton
construction independently gives the same lattice without assuming an
exact finite-shell value oracle. In particular the source definition (7)
remains a full ambient congruence source.

\section{7. Primitive tags, complete original readout and an acquired
reference}\label{primitive-tags-complete-original-readout-and-an-acquired-reference}

If an original \(X\) is primitive, its coordinate cubes have
\(\operatorname{gcd}\) one. They occur among the coordinates of
\(\Psi (X)\), so \(\Psi (X)\) is primitive in \(\mathbb Z^{P}\) and
consequently in \(\Gamma\). In particular all first tags are primitive;
they are also units of the integral Gram (9).

For any unit returned in actual basis coordinates, multiply by \(U\) to
obtain its raw tag \(v\). For each A test whether \(v_{A,A,A}\) has a
rational cube root and take the unique signed real root \(X_{A}\);
rational numerator and denominator must both be perfect cubes. Test
\(X \in  \mathbb Z^{N}\), all \(P\) identities \(v=\Psi (X)\), and
\(q_{G}(X)=2^{t}\). These exact tests reject false outputs and retain
every genuine first tag. Their bit cost is polynomial in \(N,P\) and the
written heights. The reader retains the whole original word, not only a
projective factorization or a coordinate projection. In (9) there are
exactly \(2P\) units, namely +/- the displayed basis tags, so they are
in fact all genuine first tags. Listing them classically already solves
the accepted inputs; the ordinary quantum unit algorithm is an
alternative composition, not a required speedup.

One may take the acquired reference to be \(H=I_{P}\) in actual
coordinates: its distance to an integral positive completion is ZERO.
Thus the metric-supply premise is proved for the family, not assumed. To
exercise the full nearby-correction processor with a distinct reference,
there is also an explicit nonzero integer identity. Fix all sites except
the first and use the three selected features
\(r=X_{A}^{3}, s=X_{A} X_{B}^{2}, t'=X_{A}^{2} X_{B}\), where \(A,B\)
differ only at that site. The raw symmetric matrix with entries
\(C_{r,s}=C_{s,r}=1, C_{t',t'}=-2\) has \(\Psi (X)^{T} C \Psi (X)=0\)
for every original \(X\). Transport \(C\) to \(C_{\Gamma}=U^{T} C U\);
it stays integral and nonzero. With
\(B_{C}=\sum _{ij} |(C_{\Gamma})_{ij}|\) and

\begin{align*}
 & \eta =1/[4P(B_{C}+1)],    H_{\mathrm{ref}}=I_{P}+\eta  C_{\Gamma}, \tag{10}
\end{align*}

the reference is rational SPD and has Frobenius distance less than
\(1/(4P)\) from \(I_{P}\). It has exactly the same pure function \(p\).
The full integer identity lattice is acquired from the explicit
degree-six product-support equations, including the symmetric
off-diagonal factor two. Its nonzero Frobenius content is an even
positive integer, by the actual-value even-diagonal lemma in the
published correction theorem. Therefore the reference in (10) provably
admits \(I_{P}\) inside that theorem's normalized search radius. All of
(10) is computed from the input and the acquired source; it is not
obtained by supplying a shortest original vector or an unexplained
successful Gram. No SDP precision or rounding assumption is used on this
family.

\section{8. Costs, prior scope and the remaining general
question}\label{costs-prior-scope-and-the-remaining-general-question}

The elementary recognition uses \(t\) fixed-rank chart tests and
polynomial-bit block arithmetic. The sparse degree-three dictionary has
\(P=120^{t}\) polynomial features. Every raw Gram and value-basis entry
has polynomial binary height in \(N\) and \(\beta\). Explicit root-basis
acquisition in (9), matrix transport, the reference (10), and the full
product-support identity system all have polynomial cost in \(N\) and
\(\beta\); at most \(P(P+1)/2\) distinct polynomial products need be
recorded. If instead (8) is used, its cost is
\(\exp (O(\log ^{2}(2N))) \operatorname{poly}(\beta )\). Ordinary
quantum unit listing has dimension \(P\). The full correction search has
dimension at most \(P(P+1)/2\). Both therefore lie in
\(\exp (O(\log ^{2}(2N)))\) times a fixed polynomial in original height
and logarithmic failure precision. All returned metrics/units and
original consistency tests are counted. There is no useful-branch
amplitude, Gaussian normalizer, or unknown occupied-shell span in this
composition.

Tensor minimum purity is prior \(E\)-type mathematics. The repository's
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ORDINARY_HS_TENSOR_READOUT.md}{ORDINARY\_\allowbreak{}HS\_\allowbreak{}TENSOR\_\allowbreak{}READOUT.md}
Section 5 already invokes Kitaoka, and the external local note
HIDDEN\_\allowbreak{}RATIONAL\_\allowbreak{}TENSOR\_\allowbreak{}FACTORS.md uses the
\(\operatorname{rank}\le 43 E\)-type theorem after acquiring a hidden
marked rational tensor chart. The operative statement is also recorded
in \href{https://arxiv.org/pdf/1808.02262\#page=7}{Kala--Yatsyna,
Theorem 4.2}. The elementary proof in Section 3 specializes this known
phenomenon. It is not claimed as a new minimum theorem. The external
hidden-chart acquisition has a marked input and fixed ordinary factor;
this note does not import that algorithm or claim arbitrary hidden-chart
recognition.

The rank-eight cubic kernel is credited to
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/INTEGRAL_GRAM_CORRECTION_LATTICES_AND_QUANTUM_METRIC_ACQUISITION.md}{INTEGRAL\_\allowbreak{}GRAM\_\allowbreak{}CORRECTION\_\allowbreak{}LATTICES\_\allowbreak{}AND\_\allowbreak{}QUANTUM\_\allowbreak{}METRIC\_\allowbreak{}ACQUISITION.md}
Section 5, published at commit 4be36704\allowbreak{}8820e218\allowbreak{}fc733d18\allowbreak{}15fb3a9c\allowbreak{}507feb24
(SHA256
c4726f8e\allowbreak{}697405f0\allowbreak{}ad7e26b3\allowbreak{}89096591\allowbreak{}29dcfe52\allowbreak{}d20fe235\allowbreak{}48e4b81b\allowbreak{}2b9ac5b2). The
corresponding manuscript gives the full actual-lattice correction and
original-reader argument. The present positive extension combines that
kernel with a sparse polynomial of the WHOLE original word, the full
ambient thickening (7), exact value-lattice equality (9), and input-only
recognition. It proves source/metric supply at unbounded normalized
minimum on the recognized family. It neither supplies such a reference
for arbitrary integral unimodular Grams nor settles the large-bank
all-input question. The family is already classically tractable; that
fact is part of the conclusion.

\section{9. Input-only rounding and dense integral
perturbations}\label{input-only-rounding-and-dense-integral-perturbations}

The same metric supplier works for a further TESTED family with an
original rational Gram \(G\) which need not be unimodular. Round every
entry of \(G\) to the nearest integer, using a fixed tie rule, and call
the symmetric result \(G_{0}\). Verify \(G_{0}\) by Section 2; otherwise
reject this branch. Put \(\mu _{0}=2^{t}\). Acquire rational bounds
\(0<a\le b\) and verify by exact rational positive-semidefiniteness
tests that

\begin{align*}
 & a G_{0} \le  G \le  b G_{0},    b \mu _{0} < a(\mu _{0}+2). \tag{11}
\end{align*}

These are computed certificates rather than a supplied reference or
winner. For example, for \(E=G-G_{0}\) positive semidefinite, use
\(a=1\) and \(b=1+\operatorname{tr}(G_{0}^{-1} E)\). More generally
compute \(R=\operatorname{tr}((G_{0}^{-1} E)^{2})\); if
\(R<1/(\mu _{0}+1)^{2}\), choose a rational \(\delta\) with
\(\sqrt{R}\le \delta <1/(\mu _{0}+1)\), and use
\(a=1-\delta ,b=1+\delta\). Such a \(\delta\) is acquired by rational
bisection using squared comparisons, at polynomial bit cost: the strict
rational gap has polynomial binary height. The selfadjoint similarity
\(G_{0}^{-1}/2 E G_{0}^{-1}/2\) has squared Frobenius norm \(R\), so
these bounds hold. Each proposed bound and (11) is independently
checked; failure rejects this branch, not the lattice problem.

Because \(G_{0}\) is even, every nonzero word outside its first shell
has \(q_{G_{0}}\ge \mu _{0}+2\). Such a word has original norm at least
\(a(\mu _{0}+2)\), whereas every reference first has original norm at
most \(b \mu _{0}\). Therefore EVERY \(G\)-first lies among the \(2P\)
reference firsts. Construct \(S, \Psi , \Gamma\) and the integral metric
from \(G_{0}\) exactly as above. All original firsts are still retained
as units. In this branch replace the final test \(q_{G}=2^{t}\) by
comparison of the ORIGINAL \(q_{G}\) over all recovered reference
firsts; no reference-grade equality is asserted for \(G\). The common
source and metric remain completely acquired. Furthermore

\begin{align*}
 & \mu (G)/(\det  G)^{1/N} \ge  (a/b) \mu _{0}, \tag{12}
\end{align*}

since \(\mu (G)\ge a \mu _{0}\) and \(\det (G)^{1/N}\le b\). Clearing a
common denominator of \(G\) preserves this normalized minimum and the
readout construction at the known scale; it does not by itself give an
algorithm to recognize an unknown scale from a bare integral Gram.

There is an explicit bare-INTEGRAL dense family for which the scale is
also acquired. Given an integral \(G\), let
\(v=(1,\ldots ,1)^{T}, J=vv^{T}, m=\operatorname{content}(G-J)\), and
\(G_{0}=(G-J)/m\). Accept this branch only if \(m>2, G_{0}\) passes
Section 2, and

\begin{align*}
 & \delta =(v^{T} G_{0}^{-1} v)/m,    \delta  \mu _{0}<2. \tag{13}
\end{align*}

All data in (13) are rational functions or integer gcds of the original
input. The verified equality \(G=m G_{0}+J\) and Cauchy--Schwarz give
\(G_{0}\le G/m\le (1+\delta )G_{0}\). Thus (11) holds for \(G/m\) with
\(a=1,b=1+\delta\), all \(G\)-firsts occur in the same acquired
reference shell, and the normalized minimum is at least
\(\mu _{0}/(1+\delta )\). For each recognized \(G_{0}\) there are
arbitrarily large integers \(m\) satisfying (13), with their binary
length fully charged. No first vector or scalar is supplied. The branch
is generally nonunimodular. For \(t\ge 2\) its displayed Gram is not a
written Kronecker product across the first eight-coordinate factor: its
blocks are \(m(C_{1})_{ij} B+J_{N/8}\), where the residual positive
full-rank \(B\) and the rank-one all-ones matrix \(J_{N/8}\) are
linearly independent. A single tensor factorization would require all
coefficient pairs \((m(C_{1})_{ij},1)\) to be proportional, forcing all
entries of \(C_{1}\) equal, contrary to positive definiteness. This is a
verified dense original-metric enlargement of the family, not arbitrary
global tensor-chart or hidden-scale acquisition. All root comparisons
and certificate tests are classical and polynomial in \(N\) and the
original bits.

\chapter{17. Integral tensor metrics and acquired mixed minimum
vectors}\label{integral-tensor-metrics-and-acquired-mixed-minimum-vectors}

**Working manuscript --- Chapter \(17.*^{*}\) This chapter gives three
complete constructions on a recognized family of original integral
lattices. Part \(I\) acquires a positive integral cubic metric and its
actual source lattice before obtaining any shortest vector. An
elementary tensor-rank argument proves all minimum retention for even
rank-eight factors of determinant at most eight. Part II constructs a
simpler integral envelope and a polynomial classical reader, and
identifies the precise pure unit-tag locus. Part III changes the tag
polynomial by an input-acquired integer shear, retaining every original
minimum and producing genuinely mixed tensor words on the same actual
source lattice.

A \textbf{first vector} means a nonzero vector achieving the squared
minimum. \(A **\text{ pure }\) tensor** is a single product of vectors
in the displayed tensor factors. The written coordinate chart and each
recognition test are part of the statements. These are positive
metric-supply results with growing normalized minimum, and the accepted
families are classically solvable. They do not assert unrestricted
metric supply, arbitrary hidden-chart recognition, or a quantum speedup.

The three parts retain their own equation numbers. The optional ordinary
quantum unit-list call in Part \(I\) uses the previously proved
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_DECODER.md}{integral
decoder} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{bootstrap}.
Part II removes that call on the present family by a complete
fixed-dimensional classical computation. The earlier \(E_8\)-specific
construction appears in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RECOGNIZED_TENSOR_METRIC_SUPPLY.md}{Chapter
16}.

\section{Part I. Acquiring rank-eight tensor metrics before
roots}\label{part-i.-acquiring-rank-eight-tensor-metrics-before-roots}

\subsection{I.1. Input, acceptance and
conclusion}\label{i.1.-input-acceptance-and-conclusion}

Let \(G\) be a positive integral Gram matrix in its original integer
coordinates, of dimension \(N=8^{t}, t\ge 1\), and total written binary
height \(\beta\). We give an input-only recognition test for

\begin{align*}
 & G=C_{1} \otimes  \ldots  \otimes  C_{t}, \\
 & C_{i} \text{ integral }, \text{ positive } \text{ definite }, \text{ even }, \operatorname{rank} 8, \\
 & 1\le \det  C_{i}\le 8. \tag{1}
\end{align*}

Even means that every diagonal entry is even. The test refers to the
written coordinate order; it does not recover arbitrary hidden
\(\mathrm{GL}_N(\mathbb Z)\) tensor charts. No factor or original
shortest vector is supplied. On acceptance the construction acquires an
integer-coefficient degree-three map
\(\Psi :\mathbb Z^{N}\to \mathbb Z^{P}, P=120^{t}\), a union \(S\) of
full original congruence classes, its ACTUAL lattice
\(\Gamma =\operatorname{span}_{Z} \Psi (S)\), and a positive integral
Gram on \(\Gamma\). Every original first belongs to \(S\) and has tag
norm one. An ordinary unit-list call followed by coordinate-cube tests
recovers every original first, and therefore an original shortest
vector.

The squared minimum and normalized squared minimum obey

\begin{align*}
 & \mu (G)=2^{t}=N^{1/3}, \\
 & \mu (G)/(\det  G)^{1/N} \ge  N^{5/24}. \tag{2}
\end{align*}

The exact acquisition has \(\exp (O(\log ^{2}(2N)))\) times a fixed
polynomial in \(\beta\) cost. The optional ordinary quantum unit-list
composition has the same QP dimension dependence and a fixed
original-height exponent. Numerical residue enumeration and all returned
candidates are included. These inputs need not be unimodular.

Every factor in (1) has content one: if its entries have common divisor
\(g\), then \(g^{8}\) divides its positive determinant, so \(g=1\). To
recognize (1), partition a nonterminal Gram into 8 by 8 blocks of size
\(m=N/8\). Let \(g\) be the positive content of its top-left block and
\(B=G_{11}/g\). Use Bezout coefficients of \(B\)'s entries to acquire
the candidate integer scalars \(a_{ij}\), and verify every block equals
\(a_{ij} B\) exactly. Test \(A=(a_{ij})\) for positivity, even
integrality and determinant between one and eight. Recurse on \(B\). At
dimension eight perform just these tests. Reject any failure. On true
inputs (1), the remaining tensor \(B\) has content one, and this
procedure recovers the factors exactly. The products of entry-content
ideals show that tensor products of primitive integer matrices are
primitive. This proves completeness on the stated written-order family
and soundness by the reconstructed equality. All tests are rational or
integer linear algebra of polynomial bit cost. No root enumeration
occurs.

\subsection{I.2. Elementary purity when one factor has rank at most
eight}\label{i.2.-elementary-purity-when-one-factor-has-rank-at-most-eight}

Write \(V_{r}\) for the volume of the Euclidean unit ball in \(R^{r}\).
If an \(r\)-dimensional lattice has squared minimum \(m\) and Gram
determinant \(\Delta\), the open ball of radius \(\sqrt{m}/2\) injects
into its real torus: two congruent points would differ by a nonzero
lattice vector of length strictly less than \(\sqrt{m}\). Comparing
volumes gives

\begin{align*}
 & \Delta ^{1/r} \ge  m/h_{r}, \\
 & h_{r}=4/V_{r}^{2/r}. \tag{3}
\end{align*}

This is the elementary packing form of the usual Minkowski bound; it
follows directly by integrating over a fundamental domain, with no
enumeration assumption.

For \(2\le r\le 8\) one has \(h_{r}^{2}<r\). Here is a complete
numerical reduction using exact ball volumes; the right column is the
equivalent inequality.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
\(r\) & \(V_{r}\) & \(h_{r}^{2}<r\) is equivalent to \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 & \(\pi\) & \(\pi ^{2}>8\) \\
3 & \(4\pi /3\) & \(\pi ^{4}>48\) \\
4 & \(\pi ^{2}/2\) & \(\pi ^{2}>8\) \\
5 & \(8\pi ^{2}/15\) & \(\pi ^{8}>20736/5\) \\
6 & \(\pi ^{3}/6\) & \(\pi ^{6}>2048/3\) \\
7 & \(16\pi ^{3}/105\) & \(\pi ^{12}>207360000/343\) \\
8 & \(\pi ^{4}/24\) & \(\pi ^{4}>96\) \\
\end{longtable}
}

All follow from \(\pi ^{4}>96\), itself implied by \(\pi >157/50\). For
example \(\pi ^{6}>96*8=768>2048/3; \pi ^{8}>96^{2}>20736/5\); and
\(\pi ^{12}>96^{3}>207360000/343\). Thus no approximate computation is
part of the proof.

Let \(A,B\) be positive lattices with rank \(A\le 8\), and let \(z\) be
a tensor of rational matrix rank \(r\ge 2\). In integer bases, choose an
HNF basis of the column lattice of its integer coefficient matrix.
Expressing its columns in that basis gives an integer rank
factorization. Consequently

\begin{align*}
 & z=\sum _{i=1}^{r} a_{i} \otimes  b_{i}
\end{align*}

with \(a_{i}\) integral and independent in A and \(b_{i}\) integral and
independent in \(B\). Let \(G_{A},G_{B}\) be their \(r\) by \(r\)
positive Gram matrices. The squared tensor norm is
\(\operatorname{tr}(G_{A} G_{B})\). Applying AM--GM to the positive
eigenvalues of \(G_{A}^{1/2} G_{B} G_{A}^{1/2}\), then (3) to the two
integral sublattices, gives

\begin{align*}
 & q(z)\ge r(\det  G_{A} \det  G_{B})^{1/r} \\
 & \ge [r/h_{r}^{2}] \mu (A)\mu (B)>\mu (A)\mu (B). \tag{4}
\end{align*}

A rank-one tensor also has an integral rank-one factorization, and its
norm is at least \(\mu (A)\mu (B)\), with equality attained by first
vectors in both factors. Thus

\begin{align*}
 & \mu (A \otimes  B)=\mu (A)\mu (B), \\
 & \text{ every } \text{ first } \text{ is } a \text{ pure } \prod  \text{ of } \text{ first } \text{ vectors }. \tag{5}
\end{align*}

This proves the full purity assertion needed here for any
rank-at-most-eight first factor; the second factor is unrestricted. It
is stronger than an existence-only pure-minimum assertion.

For an even positive rank-eight \(C\) with \(\det  C\le 8, (3)\) and
\(V_{8}=\pi ^{4}/24>\sqrt{8}\) imply \(\mu (C)<4\). Even integrality and
positivity give \(\mu (C)\ge 2\), hence \(\mu (C)=2\). Iterating (5)
proves that every first of (1) is \(z_{1}\) tensor \ldots{} tensor
\(z_{t}\) with \(q_{C_{i}}(z_{i})=2\). The tensor determinant identity
gives

\begin{align*}
 & (\det  G)^{1/N}=\prod _{i}(\det  C_{i})^{1/8}\le 8^{t/8},
\end{align*}

which proves (2). This argument establishes existence and purity without
finding any factor root.

\subsection{I.3. The input-derived positive cubic
metric}\label{i.3.-the-input-derived-positive-cubic-metric}

For any rank-eight \(C\) let \(\phi (z)\) be all 120 raw homogeneous
degree-three monomials in eight variables. Define the rational symmetric
raw Gram \(H_{C}\) by the bilinear polynomial identity

\begin{align*}
 & \phi (z)^{T} H_{C} \phi (w) \\
 & = b_{C}(z,w)^{3}/6-q_{C}(z)q_{C}(w)b_{C}(z,w)/24. \tag{6}
\end{align*}

Expanding both monomial dictionaries acquires \(H_{C}\) exactly, and
\(24 H_{C}\) has integer entries. To prove positive definiteness,
identify the feature space with symmetric third tensors on the Euclidean
space with metric \(C\). The tensor norm pairs pure cubes by
\(b_{C}(z,w)^{3}\). Contraction \(T\) has
\(T(z^{\otimes 3})=q_{C}(z)z\); its adjoint is the symmetrization of the
metric tensor with a vector. The three contractions give
\(TT^{*}=(8+2)I/3\), so \(\Vert T\Vert ^{2}=10/3\). Therefore (6) is at
least

\begin{align*}
 & (1/6)\Vert v\Vert ^{2}-(1/24)(10/3)\Vert v\Vert ^{2}=\Vert v\Vert ^{2}/36.
\end{align*}

The passage to raw monomials is invertible, and \(H_{C}\) is strictly
positive.

If \(q_{C}(z)=q_{C}(w)=2\) modulo 12, write
\(q_{C}(z)=2a,q_{C}(w)=2a'\), with \(a,a'=1\) modulo 6. Formula (6)
becomes \((b^{3}-aa'b)/6\), which is an integer because \(b^{3}-b\) is
divisible by six. Its pure diagonal is \(q_{C}(z)^{3}/8\); every factor
first therefore has tag norm one. No root count, root basis,
unimodularity or saturation inference is used.

Index an original coordinate by A in \(\{1,\ldots ,8\}^{t}\). For each
site choose \(a_{i}\le b_{i}\le c_{i}\); form global multiindices
\(A=(a_{i}), B=(b_{i}), C=(c_{i})\), and put

\begin{align*}
 & \Psi _{A,B,C}(X)=X_{A} X_{B} X_{C}, \\
 & P=120^{t}, \\
 & H_{\mathrm{raw}}=H_{C_{1}} \otimes  \ldots  \otimes  H_{C_{t}}, D=24^{t}. \tag{7}
\end{align*}

These are distinct integer monomials: each unordered global triple in
this dictionary has its unique coordinatewise minimum, middle and
maximum. All original coordinate cubes occur. On a pure
\(X= \otimes _{i} z_{i}\), the vector \(\Psi (X)\) is
\(\otimes _{i} \phi (z_{i})\). Thus \(H_{\mathrm{raw}}\) is acquired,
rational \(\mathrm{SPD}, D H_{\mathrm{raw}}\) is integral, and every
original first has pure value one.

For \(t\ge 2\) the pure function is nonradial on the original whole
vector space. Choose incomparable original multiindices \(A,B\) and
restrict \(X\) to \(s e_{A}+r e_{B}\). Only their two cubes survive in
(7), so its squared tag norm has monomials \(s^{6},s^{3}r^{3},r^{6}\)
only. If
\(q_{G}(X)=\alpha  s^{2}+2\gamma  sr+\beta  r^{2}, \alpha ,\beta >0\),
the coefficient of \(s^{4}r^{2} \in  q_{G}(X)^{3}\) is
\(3\alpha ^{2} \beta +12\alpha  \gamma ^{2}>0\). Therefore the tag norm
is not a scalar multiple of \(q_{G}^{3}\). The Gram still factors over
the acquired rank-eight sites; no claim of representation-independent
nonfactorizability is intended.

\subsection{I.4. Full ambient congruence source and exact value
acquisition}\label{i.4.-full-ambient-congruence-source-and-exact-value-acquisition}

For every factor enumerate \(z_{i}\) in \((Z/DZ)^{8}\) with
\(q_{C_{i}}(z_{i})=2\) modulo 12, using representatives
\(0,\ldots ,D-1\). Form each original seed \(a=\otimes _{i} z_{i}\), and
define

\begin{align*}
 & S=\cup _{a}(a+D \mathbb Z^{N}), \\
 & \Gamma =\operatorname{span}_{Z} \Psi (S). \tag{8}
\end{align*}

One may deduplicate a modulo \(D\). Each factor list is nonempty because
its minimum is two, although no such minimum is found or used in
constructing the list. Every original first belongs to \(S\) by (5). The
source contains full original affine grids; its general points need not
be pure tensors.

Pairings of seed tags are products of the integers from (6). For any
original integer \(x\), the difference \(\Psi (a+Dx)-\Psi (a)\) belongs
to \(D \mathbb Z^{P}\). Because \(D H_{\mathrm{raw}}\) is integral,
expanding the pairing of two arbitrary translated tags proves
\(H_{\mathrm{raw}}\) is bilinearly integral on \(\Gamma\). This proves
actual-source integrality before making any assertion about its lattice
basis.

There are at most \(D^{8t}=24^{8t^{2}}\) seed tuples. For each seed and
each multiindex \(\alpha\) of total degree at most three, acquire

\begin{align*}
 & \Delta _{D e_{1}}^{\alpha _{1}}\ldots \Delta _{D e_{N}}^{\alpha _{N}} \Psi (a), \\
 & \Delta _{v} f(x)=f(x+v)-f(x). \tag{9}
\end{align*}

All higher total differences vanish. The multivariate Newton formula
expresses every \(\Psi (a+Dx)\), for \(x \in  \mathbb Z^{N}\) including
negative coordinates, as an integer combination of (9), since all
generalized binomial coefficients are integers. Conversely every
difference is an integer combination of translated actual values.
Integer image/HNF of these columns therefore acquires \(\Gamma\)
EXACTLY, without saturation or a finite-shell span oracle. At most
\(\binom{N+3}{3}\) differences are needed per seed; evaluating the full
degree-at-most-three monomial dictionary and projecting is an equivalent
implementation.

A nonempty full affine grid is Zariski dense, and the monomials (7) are
distinct. Thus \(\Gamma\) has rational rank \(P\). Let \(U\) be its
acquired integer basis matrix. The actual Gram

\begin{align*}
 & H=U^{T} H_{\mathrm{raw}} U \tag{10}
\end{align*}

is positive definite and integral. This construction does not substitute
the formal tensor product of separate factor value modules for
\(\Gamma\). Nor does it assert \(\Gamma\) is generated by first tags or
that \(H\) is unimodular. In particular the orthogonal-root-basis
shortcut available for \(E_8\) is not used here.

\subsection{I.5. Original readout and complete
costs}\label{i.5.-original-readout-and-complete-costs}

Apply ordinary integral unit listing to \((\Gamma ,H)\) in its acquired
basis. For each returned unit \(v\), put \(w=Uv\) in the raw feature
coordinates. For every original coordinate \(A\), its cube is
\(w_{A,A,A}\); test its unique signed rational cube root \(X_{A}\)
exactly, require \(X_{A}\) integer, and then test all identities
\(w=\Psi (X)\) and \(q_{G}(X)=2^{t}\). False units are discarded. Every
original first tag survives every test. Cube tests and all evaluations
have polynomial bit cost in \(N,P\) and the acquired heights. No
factorization of an unknown original word, simultaneous choice among
cubic roots, or projective-shell inversion is left unpaid.

All original firsts are primitive; the included coordinate cubes show
that their tags have ambient content one and hence are primitive also in
\(\Gamma\). Independently, unit norm in an integral lattice gives
primitivity. A positive integral lattice of rank \(P\) has at most
\(2P\) unit vectors: two distinct unit vectors other than opposites have
integer inner product of absolute value less than one and so are
orthogonal. Thus the total returned-unit and consistency work is
polynomial after the unit-list call. This count is a consequence, not an
acquired first-basis premise.

Input recognition is polynomial in \(N,\beta\).
\(P=120^{t}=N^{\log _{8} 120}\) is polynomial in \(N\); all raw Gram
matrices, degree-three differences and selected-cube maps have explicit
polynomial-sized descriptions. Seed coordinates have bit length
\(O(t \log  D)\), and finite differences use degree three and step
\(D\). HNF and matrix transport have cost polynomial in their full
written size, with a fixed exponent on \(\beta\). The only combinatorial
source factor is \(D^{8t}=\exp (O(\log ^{2}(2N)))\). Ordinary unit
listing has cost \(P^{O}(\log  P)\) times a fixed polynomial in its
written height and logarithmic failure precision. These costs establish
the stated QP original-size bound. Every residue, no-match recognition
branch and false returned tag is charged; there is no occupied-address
measurement or unknown shell-normalization input.

This is a positive metric supplier with growing normalized minimum, not
only a processor conditioned on a successful metric. It covers the exact
accepted written family (1). Fixed-dimensional factor SVP also makes the
family classically solvable, so no speedup is claimed. The extension
beyond the \(E_8\)-specific proof is structural: no acquired
shortest-root basis, \(E_8\) recognition or root classification is
required to define the full source, the positive metric or its actual
lattice. Arbitrary input metric supply, arbitrary hidden tensor charts
and general minimum-retaining cap acquisition remain separate open
tasks.

\subsection{I.6. Sources and algorithmic
contract}\label{i.6.-sources-and-algorithmic-contract}

The sparse cubic dictionary, factor kernel, full ambient congruence
thickening and Newton acquisition extend
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RECOGNIZED_TENSOR_METRIC_SUPPLY.md}{Chapter
16}. Every ingredient used from that construction is proved again above.
The low-rank packing and trace argument supplies elementary complete
tensor purity; no \(E\)-type theorem or root classification is an
operative dependency.

The optional ordinary integral unit-list contract is primary Theorem
\(1.4(a,d)\), with its complete working-manuscript construction in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_DECODER.md}{integral
decoder} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{bootstrap}.
It is used with its integral positive-Gram and bounded-error
completeness scope; no new quantum circuit claim is made here. Exact
HNF, positive rational linear algebra and integer perfect-cube tests are
ordinary polynomial-bit operations.

\section{Part II. Integral envelopes, classical readout and complete
unit
purity}\label{part-ii.-integral-envelopes-classical-readout-and-complete-unit-purity}

\subsection{II.1. Acquired factor
envelopes}\label{ii.1.-acquired-factor-envelopes}

Let \(C_{1},\ldots ,C_{t}\) be positive even integral rank-eight Grams,
\(G=\otimes _{i} C_{i}, N=8^{t}\), and \(P=120^{t}\). Let \(\phi _{i}\)
contain all raw cubic monomials in eight coordinates, and let \(H_{i}\)
be the positive rational Gram defined by

\begin{align*}
 & \langle \phi _{i}(z),\phi _{i}(w)\rangle _{H_{i}} \\
 & =b_{i}(z,w)^{3}/6-q_{i}(z)q_{i}(w)b_{i}(z,w)/24. \tag{1}
\end{align*}

As proved in Part \(I, 24 H_{i}\) is integral and \(H_{i}\) is SPD: the
contraction operator on symmetric third tensors has squared norm
\(10/3\), so (1) is bounded below by the canonical tensor norm divided
by 36. If \(q_{i}(z),q_{i}(w)=2\) modulo 12, (1) is an integer.

Acquire the following FULL-RANK integral lattice in raw cubic space:

\begin{align*}
 & \Lambda _{i} = \operatorname{span}_{Z}\{\phi _{i}(z):q_{i}(z)=2 \bmod 12\} \\
 & +24 \mathbb Z^{120}. \tag{2}
\end{align*}

Only the \(24^{8}\) residue representatives are needed in the first
summand: \(\phi _{i}(z+24v)-\phi _{i}(z)\) belongs to
\(24 \mathbb Z^{120}\). Their tags and the columns \(24e_{j}\) give an
exact integer image/HNF basis \(U_{i}\). This is fixed-dimensional,
input-only acquisition. It uses no roots, minima or proposed successful
metric.

The Gram \(U_{i}^{T} H_{i} U_{i}\) is integral and positive definite.
Source-source pairings are integral by (1). Source/\(24e_j\) pairings
are integral because \(24H_{i}\) is integral, and \(24e_{j}/24e_{k}\)
pairings are integral for the same reason. These checks apply to every
generator pair, not just to diagonal values. The added
\(24\mathbb Z^{120}\) guarantees full rank even if the first residue
list is empty.

For the selected monomials of Part \(I\), write

\begin{align*}
 & \Psi _{A,B,C}(X)=X_{A} X_{B} X_{C}, \\
 & A\le B\le C \text{ coordinatewise }, \\
 & H_{\mathrm{prod}}=\otimes _{i} H_{i},   D=24^{t}. \tag{3}
\end{align*}

Let \(S\) be the union of \(a+D \mathbb Z^{N}\) over all pure seeds
\(a=\otimes _{i} z_{i}\) with \(q_{i}(z_{i})=2\) modulo 12, and let
\(\Gamma =\operatorname{span}_{Z} \Psi (S)\) be its ACTUAL value
lattice. In particular \(S\) is not restricted to pure words. The
integral tensor product

\begin{align*}
 & \Lambda _{\mathrm{prod}}=\otimes _{i} \Lambda _{i} \tag{4}
\end{align*}

contains every seed tag \(\otimes _{i} \phi _{i}(z_{i})\). It also
contains \(D \mathbb Z^{P}\) because each factor contains
\(24\mathbb Z^{120}\). Since \(\Psi\) has integer coefficients,
\(\Psi (a+Dx)-\Psi (a)\) lies in \(D \mathbb Z^{P}\). Therefore

\begin{align*}
 & \Gamma  \subset  \Lambda _{\mathrm{prod}}. \tag{5}
\end{align*}

This is a proved integral overmodule inclusion, not an identification
with the actual source image. The tensor-product Gram is integral SPD on
(4), and the tensor of the acquired bases \(U_{i}\) gives its exact
basis. There is no global residue enumeration in this envelope
acquisition.

\subsection{II.2. Units in an integral tensor product are
pure}\label{ii.2.-units-in-an-integral-tensor-product-are-pure}

Let \(A,B\) be positive integral lattices. For any nonzero tensor \(v\)
of rational tensor rank \(r\), an integer rank factorization of its
coefficient matrix supplies independent integral \(a_{1},\ldots ,a_{r}\)
and \(b_{1},\ldots ,b_{r}\) with \(v=\sum _{i} a_{i} \otimes  b_{i}\).
To obtain such a factorization, take an HNF basis of the integer column
lattice and express all columns in that basis. The two resulting Gram
matrices \(G_{A},G_{B}\) are positive integral matrices; their positive
determinants are integers and hence at least one. Thus

\begin{align*}
 & q(v)=\operatorname{tr}(G_{A} G_{B}) \\
 & \ge r(\det  G_{A} \det  G_{B})^{1/r}\ge r. \tag{6}
\end{align*}

If \(v\) is a unit, \(r=1\). Its two integral factors have positive
integer squared norms whose product is one, so both are units. Iteration
proves that EVERY unit of \(\Lambda _{\mathrm{prod}}\) is a product of
units of its factors. This uses integrality, not a small-rank
tensor-purity theorem or semistability.

Now suppose \(X\) is an original integer word in \(S\) with
\(p(X)=\Psi (X)^{T} H_{\mathrm{prod}} \Psi (X)=1\). By
\((5)--(6), \Psi (X)=\otimes _{i} u_{i}\) for nonzero factor units
\(u_{i} \in  \Lambda _{i}\). Every coordinate cube \(X_{A}^{3}\) is
present in \(\Psi\). Let \(d_{i,a}\) be the diagonal-cube coordinate of
\(u_{i}\), and take its unique signed real cube root \(y_{i,a}\). Then

\begin{align*}
 & X_{a_{1},\ldots ,a_{t}}^{3}=\prod _{i} d_{i,a_{i}} \\
 & \implies  X_{a_{1},\ldots ,a_{t}}=\prod _{i} y_{i,a_{i}}. \tag{7}
\end{align*}

No factor diagonal vector is identically zero, since \(X\) is nonzero.
Hence \(X\) has real tensor rank one. The polynomial flattening minors
are rational, so its rational tensor rank is also one; applying the
integer rank-factorization argument successively gives an integral
factorization \(X=\otimes _{i} z_{i}\) with all \(z_{i}\) nonzero. Using
the pure diagonal in (1),

\begin{align*}
 & 1=p(X)=\prod _{i} q_{i}(z_{i})^{3}/8. \tag{8}
\end{align*}

Each \(q_{i}(z_{i})\) is a positive even integer. Therefore every
\(q_{i}(z_{i})=2\). Conversely every such product belongs to \(S\) and
has \(p=1\). We have proved the exact locus identity

\begin{align*}
 & \{X \in  S:p(X)=1\} \\
 & =\{\otimes _{i} z_{i}:q_{i}(z_{i})=2 \text{ for } \text{ every } i\}. \tag{9}
\end{align*}

This result holds for arbitrary positive even rank-eight factors,
including factors with no roots (then both sides are empty). No
determinant bound, \(E_8\) overlattice, root-basis completeness or
primitivity assumption is needed for (9).

\subsection{II.3. Polynomial classical acquisition and original
readout}\label{ii.3.-polynomial-classical-acquisition-and-original-readout}

A positive integral lattice of fixed rank 120 has a polynomial-bit
algorithm listing all its norm-one vectors. For completeness, LLL its
actual integral Gram with parameter \(3/4\). Its first basis vector has
squared norm at least one. The Lovasz inequalities imply every
Gram-Schmidt squared length is at least \(2^{-119}\). Reverse-coordinate
enumeration in the centered closed unit ball therefore has at most
\((1+2^{61})^{120}\) branches, an absolute constant. At each step use
exact rational squared-distance comparisons, including the boundary.
Standard LLL and enumeration bit bounds are polynomial in the written
Gram height; there is no dependence on the numerical size of that Gram
in the branch count. At most 240 units are returned, because distinct
unit lines are orthogonal in an integral lattice.

Perform this computation on every acquired \(\Lambda _{i}\). For each
raw factor unit \(u_{i}\), take the unique signed rational cube roots of
its eight cube coordinates, require them to be integers, verify all 120
cubic identities \(u_{i}=\phi _{i}(z_{i})\), and test
\(q_{i}(z_{i})=2\). This recovers every factor root and rejects all
false factor units. It acquires the metric (2) first, and obtains roots
only by decoding its units; no shortest-root basis or supplied factor
minimum is a premise.

Choose one sign on each retained factor root line and form all tensor
products with an overall sign. There are at most \(2*120^{t}=2P\)
outputs. They are original integer words, and are exactly the genuine
unit-tag words in (9). One can additionally apply the complete original
cube reader directly to a tensor of factor units; (7)--(9) prove the
same soundness. Thus the envelope does not introduce any unpaid unit
ghosts or source-address search.

All factor residue lists have at most \(24^{8}\) entries, an absolute
constant; their coordinates and bases are bounded-height integers
independent of the height of \(C_{i}\), while \(H_{i}\) has polynomial
written height in \(C_{i}\). The \(t\) factor unit lists, their
\(\mathrm{HNF}/LLL\) operations, tensor bases, and at most \(2P\)
original outputs have polynomial cost in \(N\) and the total original
bit length, with an absolute fixed exponent. This is a theoretical
fixed-dimension bound; the constants from dimension 120 and \(24^{8}\)
are not claimed to be small.

For the accepted written family of Part \(I\), namely even rank-eight
factors with \(\det  C_{i}\le 8\), its elementary packing proof gives
\(\mu (C_{i})=2\) and EVERY original first pure. Consequently (9) is
exactly the original first shell, and this polynomial classical
procedure solves that accepted family. The normalized minimum lower
bound remains \(N^{5/24}\). Acquisition of the ACTUAL \(\Gamma\) by
Newton/HNF is still available at its separately proved QP cost, but is
unnecessary for this sound envelope reader. The polynomial algorithm
does not assert \(\Gamma =\Lambda _{\mathrm{prod}}\) or that either
lattice is unimodular.

\subsection{II.4. Exact scope of same-polynomial Gram
corrections}\label{ii.4.-exact-scope-of-same-polynomial-gram-corrections}

Suppose \(H'\) is any positive integral Gram on the actual \(\Gamma\)
with the same pure function on \(S\), meaning
\(\Psi (X)^{T} H' \Psi (X)=p(X)\) for every \(X\) in \(S\). Then a
genuine unit-tag word for \(H'\) satisfies \(p(X)=1\) and is therefore
one of the pure words in (9). This conclusion does not depend on how
\(H'\) is acquired, on its distance from \(H_{\mathrm{prod}}\), or on
the dimension of the allowed correction space. In particular any Gram
correction whose quadratic value vanishes on every source tag cannot
turn a mixed word of the PRESENT \(S\) into a unit tag. The assertion is
about genuine original tags; \(H'\) may have other unit vectors failing
the original cube identities.

This settles a design question for this specific polynomial and
congruence source. It does not constrain different pure polynomials, new
source models without inclusion (5), nonintegral-reference transitions
or other tag maps. A construction aimed at genuinely mixed minima must
change one of those ingredients, and must prove its own original-word
retention. There is no general quantum lower-bound claim.

\subsection{II.5. Relation to Part I}\label{ii.5.-relation-to-part-i}

Part \(I\) supplies the cubic kernel, selected dictionary and the proved
factor-minimum and first-purity statements for the \(\det \le 8\)
application. Their relevant formulas are restated here. The envelope,
unit-purity and classical readout arguments in this part are complete
and do not use a quantum subroutine, an \(E\)-type theorem or an
acquired shortest-root basis. The actual Newton value-lattice
construction of Part \(I\) remains valid; the envelope is a separately
proved alternative for sound readout.

\section{Part III. Input-acquired shears and mixed minimum
tags}\label{part-iii.-input-acquired-shears-and-mixed-minimum-tags}

\subsection{III.1. The recognized original-input
family}\label{iii.1.-the-recognized-original-input-family}

Let \(N=8^{t}\) with \(t\ge 2\). Index coordinates by
\(\{1,\ldots ,8\}^{t}\) in the usual lexicographic product order, and
let

\begin{align*}
 & a=(1,\ldots ,1),  b=(8,\ldots ,8),  D=24^{t}, \\
 & T_{\tau}=I+\tau  e_{a} e_{b}^{T},   \tau  \in  D Z, \\
 & G=T_{\tau}^{-T} G_{0} T_{\tau}^{-1}, \\
 & G_{0}=C_{1} \otimes  \ldots  \otimes  C_{t}. \tag{1}
\end{align*}

Each \(C_{i}\) is a positive even integral rank-eight Gram with
determinant between one and eight. All data on the right are to be
acquired from the bare original positive integral Gram \(G\); neither
\(\tau\), the factors nor a minimum is supplied. Since
\((e_{a} e_{b}^{T})^{2}=0, T_{\tau}\) has integer inverse \(T_{-\tau}\)
and determinant one. Consequently \(G\) is integral and has the same
determinant and minimum as \(G_{0}\).

The theorem of Part \(I\) gives \(\mu (G_{0})=2^{t}\), every
\(G_{0}\)-first is a pure product of factor roots of norm two, and

\begin{align*}
 & \mu (G)/(\det  G)^{1/N}\ge N^{5/24}. \tag{2}
\end{align*}

Here and below `pure' refers to the written product-coordinate tensor
structure. Nonzero \(\tau\) produces genuine mixed firsts whenever all
\((C_{i})_{8,8}=2\), as proved in Section III.5. The algorithm accepts
the general family (1); that extra diagonal condition is an optional
explicit mixed-word certificate.

\subsection{III.2. Recognition without a supplied shear or
winner}\label{iii.2.-recognition-without-a-supplied-shear-or-winner}

Put \(m=N/8\ge 8\) and partition \(G\) into 8 by 8 blocks of size \(m\).
In (1), only the global row and column \(b\) differ from \(G_{0}\),
since

\begin{align*}
 & G=G_{0}-\tau (E_{ba} G_{0}+G_{0} E_{ab}) \\
 & +\tau ^{2} (G_{0})_{aa} E_{bb}. \tag{3}
\end{align*}

In particular the top-left \(m\) by \(m\) block is unchanged. Take its
positive content \(g\) and set \(B=G_{11}/g\). For every block
\((i,j)\), its internal (1,1) entry also avoids the global index \(b\),
including block(8,8), because \(m\ge 8\). Thus form the candidate

\begin{align*}
 & c_{ij}=G_{[(i-1)m+1,(j-1)m+1]}/B_{11}. \tag{4}
\end{align*}

Require all \(c_{ij}\) integers and \(C_{1}=(c_{ij})\) positive even
integral of determinant at most eight. Apply the exact written-order
factor test from Part \(I\) to \(B\), and reject on failure. It uses
primitive block content and exact scalar-block equalities recursively,
with only positive/even/determinant tests at rank eight. This recovers
candidates \(C_{2},\ldots ,C_{t}\) and \(G_{0}=C_{1} \otimes B\).
Finally set

\begin{align*}
 & \tau =((G_{0})_{ab}-G_{ab})/(G_{0})_{aa} \tag{5}
\end{align*}

and require \(\tau\) integer, \(\tau\) divisible by \(D\), and the
complete equality (3). Reject any failure. On a true input (1), every
factor and every remaining tensor block has content one, so the first
block content is exactly \((C_{1})_{11}\); hence \(B\) and (4) recover
the intended factors. Formula (5) recovers \(\tau\). Conversely
successful final verification proves exactly (1).

This is an input-only recognition algorithm with no numerical \(\tau\)
scan. Its arithmetic is polynomial in \(N\) and the original written bit
length \(\beta\). The recovered blocks and rational quotients have
polynomial binary height; arbitrary binary size of \(\tau\) is charged
through that height. The restriction \(t\ge 2\) is necessary for this
particular untouched-entry argument; no claim about the \(t=1\)
extraction formula is made. If \(\tau\) is nonzero, \(G\) itself cannot
satisfy the same written-order tensor form: its untouched first block
and block first entries would reconstruct \(G_{0}\), whereas (5) gives
\(G_{ab}\ne (G_{0})_{ab}\). No general hidden-chart recognition is
inferred.

\subsection{III.3. A dictionary automorphism that preserves the actual
source}\label{iii.3.-a-dictionary-automorphism-that-preserves-the-actual-source}

Use the selected cubic feature map from Part \(I\),

\begin{align*}
 & \Psi _{A,B,C}(X)=X_{A} X_{B} X_{C}, \\
 & A\le B\le C \text{ coordinatewise },     P=120^{t}. \tag{6}
\end{align*}

The dictionary consists of all multichains of length three in the
coordinate product order. The coordinate a is below every coordinate,
and \(b\) is above every coordinate. Substituting \(X_{a}+\tau  X_{b}\)
for \(X_{a}\) in any dictionary monomial replaces some copies of a by
\(b\); after reordering, the resulting triple is still a multichain.
Therefore exact polynomial expansion gives

\begin{align*}
 & \Psi (T_{\tau} X)=U_{\tau} \Psi (X), \\
 & U_{\tau} \text{ integral }, U_{\tau}^{-1}=U_{-\tau}. \tag{7}
\end{align*}

The inverse identity follows by composing the substitutions. Each cubic
contributes at most four terms, with coefficients
\(\binom{3}{j}\tau^{j}\) or the corresponding lower exponent, so
\(U_{\tau}\) is acquired with polynomial work in \(P\) and
\(\log (2+|\tau |)\). It is a unipotent integer automorphism; no full
ambient cubic dictionary expansion is required.

Let \(S\) be the full ambient congruence source acquired from \(G_{0}\):
it is the union of \(a_{0}+D \mathbb Z^{N}\) over all pure seeds
\(a_{0}=\otimes _{i} z_{i}\) with \(q_{C_{i}}(z_{i})=2\) modulo 12. Let
\(\Gamma =\operatorname{span}_{Z} \Psi (S)\), with the actual
unsaturated image basis obtained by the prior exact degree-three
Newton/HNF construction. Because \(\tau\) is divisible by
\(D, T_{\tau}\) is the identity modulo \(D\), and so

\begin{align*}
 & T_{\tau} S=S, \\
 & U_{\tau} \Gamma =\Gamma . \tag{8}
\end{align*}

Both inclusions use the inverse with \(-\tau\). The equality concerns
the ACTUAL value lattice, not the tensor overmodule. In particular no
new source residues or guessed minimum directions are needed.

\subsection{III.4. Acquired oblique integral metric and complete
retention}\label{iii.4.-acquired-oblique-integral-metric-and-complete-retention}

For each factor acquire the cubic kernel \(H_{i}\) from Part \(I\), with
pairing \(b_{i}(z,w)^{3}/6-q_{i}(z)q_{i}(w)b_{i}(z,w)/24\), and put
\(H_{0}=\otimes _{i} H_{i}\) in the raw selected coordinates. The prior
proof gives SPD and bilinear integrality on \(\Gamma\). Define

\begin{align*}
 & H_{\tau}=U_{\tau}^{-T} H_{0} U_{\tau}^{-1}, \\
 & p_{\tau}(X)=\Psi (X)^{T} H_{\tau} \Psi (X)=p_{0}(T_{\tau}^{-1}X). \tag{9}
\end{align*}

This is an acquired rational SPD form integral on \(\Gamma\) by (8).
Explicitly, for an acquired actual basis \(V\) of
\(\Gamma , W_{\tau}=V^{-1}U_{\tau} V\) belongs to
\(\mathrm{GL}_P(\mathbb Z)\). The actual matrix of (9) is
\(W_{\tau}^{-T}(V^{T} H_{0} V)W_{\tau}^{-1}\), an integer positive Gram.
The difference from \(V^{T} H_{0} V\) is therefore an acquired integer
symmetric correction on the actual value lattice.

Every original \(G\)-first \(X\) has \(Y=T_{\tau}^{-1}X a G_{0}\)-first.
The purity theorem of Part \(I\) puts \(Y \in  S\) and gives
\(p_{0}(Y)=1\). Equation (8) puts \(X\) in the SAME \(S\), and (9) gives
\(p_{\tau}(X)=1\). This retains ALL original firsts without choosing a
winner, a factor root or a minimum-bearing residue class. Conversely the
exact genuine-unit locus theorem of Part II for \(p_{0}\) gives

\begin{align*}
 & \{X \in  S:p_{\tau}(X)=1\} \\
 & =T_{\tau}\{\otimes _{i} z_{i}:q_{C_{i}}(z_{i})=2 \text{ for } \text{ all } i\}, \tag{10}
\end{align*}

which is exactly the original first shell. This use of the earlier
envelope theorem is a proved polynomial-locus statement; it does not
replace \(\Gamma\) by its formal tensor envelope.

One complete readout is ordinary integral unit listing in
\((\Gamma ,H_{\tau})\), followed by the original signed cube tests, all
selected-feature identities and \(q_{G}(X)=2^{t}\). These filters reject
false units and retain every first. There is also a polynomial classical
route: acquire the factor envelopes
\(\Lambda _{i}=\operatorname{span} \phi _{i}(q_{i}=2 \bmod 12)+24\mathbb Z^{120}\),
list their fixed-rank units, keep only genuine root tags by the cube
reader, form their products \(Y\), and output \(T_{\tau} Y\). This is
exactly the factor algorithm of Part II followed by the acquired integer
shear. It gives all firsts with at most \(2P\) outputs. The lattice
\(U_{\tau}(\otimes _{i} \Lambda _{i})\) is an integral overmodule of
\(\Gamma\) for \(H_{\tau}\) and supplies the same sound alternative;
equality with \(\Gamma\) is not asserted.

\subsection{III.5. Explicit mixed units and the changed pure
polynomial}\label{iii.5.-explicit-mixed-units-and-the-changed-pure-polynomial}

Assume \(\tau \ne 0\) and all \((C_{i})_{8,8}=2\). Then \(e_{b}\) is
\(a G_{0}\)-first and

\begin{align*}
 & X_{*}=T_{\tau} e_{b}=e_{b}+\tau  e_{a} \tag{11}
\end{align*}

is an original \(G\)-first and belongs to \(S\). It is NOT a pure
tensor: the flattening separating the first site from the other \(t-1\)
sites has \(a 2\) by 2 minor equal to \(\tau\), up to sign, supported on
the all-one and all-eight indices. Its rank is two. Thus (9) is a
genuine integral positive metric on the unchanged actual \(\Gamma\) with
a mixed original unit tag.

This mixed vector is a consequence and a simple certificate, not an
input to acquisition; the algorithm protects every first, including
those it has not yet read. The optional diagonal tests and (11) merely
demonstrate that the accepted class goes beyond pure words in the
original tensor coordinates.

The envelope theorem of Part II says \(p_{0}\) has only pure genuine
units on \(S\). Since \(X_{*}\) is mixed and nonzero, \(p_{0}(X_{*})\)
is an integer at least two, while \(p_{\tau}(X_{*})=1\). Hence
\(H_{\tau}-H_{0}\) has nonzero quadratic value on \(\Psi (X_{*})\), so
it does not annihilate that tag and does not lie in the same-\(p\)
Veronese identity kernel. This is intentionally a CHANGE of the pure
polynomial, not a purported escape from the same-polynomial purity
theorem. It is exactly the source-preserving, nonannihilating oblique
correction sought here.

\subsection{III.6. Heights and scope}\label{iii.6.-heights-and-scope}

The value source, actual Newton/HNF acquisition and \(P\)-dimensional
matrices have the already proved
\(\exp (O(\log ^{2}(2N))) \operatorname{poly}(\beta )\) cost, with a
fixed original-height exponent. Expanding \(U_{\tau}\) and \(U_{-\tau}\)
uses powers only up to three, so all additional coefficient heights are
polynomial in \(\beta\) and log \(N\), even when \(|\tau |\) is
numerically enormous. Exact basis transport, positive-Gram verification
and all original coordinate-cube tests have the same fixed bit-cost
scope. The optional ordinary quantum unit call has \(P^{O}(\log  P)\)
dependence and logarithmic failure amplification; its outputs are
checked exactly. The factor-envelope classical route is polynomial in
\(N,\beta\), with its stated fixed-dimension constants. No
useful-address amplitude, unknown shell span, numerical \(\tau\)
enumeration or uncharged condition number enters.

The original form remains a known-to-the-algorithm, input-recognized
isometric image of the structured reference. This supplies a concrete
mixed-minimum family and an actual-lattice metric correction, including
arbitrary binary shears and growing normalized minimum. It does not
solve unrestricted SVP or arbitrary hidden tensor recognition. No larger
shear group, extra low-rank family or perturbation promise is used.

Parts \(I\) and II contain the complete factor-purity, kernel,
full-source, actual-image and unit-reader proofs used here. This part
gives the full endpoint-chain substitution, untouched-entry recognition
and original-word composition. Its changed polynomial and actual-lattice
transport are distinct from Part II's same-polynomial restriction.

\chapter{18. Reference-free integral Gram completion from actual
evaluations}\label{reference-free-integral-gram-completion-from-actual-evaluations}

**Working manuscript --- Chapter \(18.*^{*}\) A polynomial feature map
converts an original lattice word into an integer vector in its actual
value lattice. We ask for every positive integral Gram matrix whose
squared feature values equal a specified polynomial. The prescribed
values on a basis consisting of actual evaluations give a finite search
budget: the sum of their excess above one. The following proof lists all
feasible matrices without a reference metric or a nearby-completion
promise. At logarithmic excess the complete acquisition and unit readout
have quasipolynomial cost, entirely classically.

The completion problem and shortest-vector coverage are separate. A
prescribed polynomial must still give value one to an original minimum
in the retained source. For the quadratic and odd-row feature maps, the
last section explains exactly how any such small-excess unit is already
captured by a small span of known source words. This comparison does not
weaken the full matrix-list output, and prevents treating the completion
criterion as an unrestricted shortest-vector algorithm.

\section{1. Actual evaluation data and
statement}\label{actual-evaluation-data-and-statement}

Let \(\Gamma\) be an acquired rank-\(P\) actual value lattice of a
written tag \(\Phi :S\to Q^{P}\). Work in a specified basis of
\(\Gamma\), so its coordinates \(f:S\to \mathbb Z^{P}\) span
\(\mathbb Z^{P}\). Supply a specified pure function \(p\) and its
complete exact rational linear system

\begin{align*}
 & T(H)=b  \iff   f(x)^{T} H f(x)=p(x) \text{ for } \text{ every } x \in  S. \tag{1}
\end{align*}

The construction of this identity system, source lattice and tag reader
is fully charged. No bounded-shell identity or independent product of
value spans replaces (1).

Acquire actual source words \(z_{1},\ldots ,z_{P}\) such that

\begin{align*}
 & V=[f(z_{1}) \ldots  f(z_{P})] \text{ belongs } \text{ to } \operatorname{GL}_{P}(Z). \tag{2}
\end{align*}

Their acquisition is part of the interface. In the two explicit
whole-source banks it is immediate: the raw quadratic Veronese uses
\(e_{i}\) and \(e_{i}+e_{j}\); the odd row bank, with odd integer degree
\(h\ge 3\), uses \(e_{i}\) and \(e_{i}\pm e_{j}\). Diagonal subtraction
proves these are actual value bases. Thus neither bank needs a
shortest-word input for (2).

Put \(d_{i}=p(z_{i})\). If some \(d_{i}\) is not a positive integer, no
positive integral completion exists. Otherwise reorder this actual basis
so that \(d_{1}=\ldots =d_{r}=1\) and \(d_{r+1},\ldots ,d_{P}\ge 2\).
Write \(k=P-r\) and define the numerical evaluation excess

\begin{align*}
 & T_{\mathrm{ex}}=\sum _{j=1}^{k} (d_{r+j}-1). \tag{3}
\end{align*}

There is an exact deterministic classical algorithm listing ALL positive
integral solutions of (1), with cost

\begin{align*}
 & (2r+1)^{T_{\mathrm{ex}}} (2T_{\mathrm{ex}}+3)^{k(k-1)/2} \\
 & \times\text{a fixed polynomial in the explicit input size}. \tag{4}
\end{align*}

Every listed matrix has polynomial bit height in the data and
\(\log (2+T_{\mathrm{ex}})\), and all false candidates and all outputs
are included in (4). In particular \(k\le T_{\mathrm{ex}}\). If
\(T_{\mathrm{ex}}=\operatorname{polylog} P\) and the written
source/identity system is of quasipolynomial size in the original
dimension, this is a quasipolynomial acquisition with a fixed polynomial
exponent on original written height. Numerical \(T_{\mathrm{ex}}\) is
explicitly charged; a binary-large excess does not meet that corollary.

\section{2. Forced unit block and complete integer
bounds}\label{forced-unit-block-and-complete-integer-bounds}

Transport a candidate Gram to the actual evaluation basis:

\begin{align*}
 & F=V^{T} H V,    g(x)=V^{-1} f(x).
\end{align*}

Unimodularity of \(V\) makes \(H\) integral exactly when \(F\) is
integral, and preserves positivity. The identities are acquired by
substituting \(H=V^{-T} F V^{-1}\) into (1). Since \(g(z_{i})=e_{i}\),
they force \(F_{ii}=d_{i}\).

In any positive integral lattice, distinct independent unit vectors are
orthogonal: their integer inner product has absolute value strictly less
than one by strict Cauchy--Schwarz. Hence EVERY positive integral
completion has the block form

\begin{align*}
 & F=\begin{bmatrix}I_{r}&B\\B^{T}&C\end{bmatrix},    B \text{ integral }, \\
 & S=C-B^{T} B \text{ positive } \text{ definite } \text{ and } \text{ integral }. \tag{5}
\end{align*}

The equivalence between \(F>0\) and \(S>0\) follows by the exact
factorization

\begin{align*}
 & (u,v)^{T} F(u,v)=\Vert u+Bv\Vert _{2}^{2}+v^{T} S v.
\end{align*}

No claim that the off-diagonal block \(B\) vanishes is made. Let
\(B_{j}\) be its \(j\)-th column and \(s_{j}=S_{jj}\). The known
diagonal identities give

\begin{align*}
 & s_{j}=d_{r+j}-\Vert B_{j}\Vert _{2}^{2}, \\
 & s_{j} \text{ is } \text{ an } \text{ integer } \text{ at } \text{ least } \text{ one }, \\
 & \Vert B_{j}\Vert _{2}^{2}\le d_{r+j}-1. \tag{6}
\end{align*}

For every two different residual indices \(i,j\), positive definiteness
of the two-by-two principal minor gives

\begin{align*}
 & |S_{ij}|^{2}<s_{i} s_{j}. \tag{7}
\end{align*}

In particular \(1\le s_{j}\le d_{r+j}\le T_{\mathrm{ex}}+1\) and
\(|S_{ij}|\le T_{\mathrm{ex}}+1\). These bounds concern the actual
integral Schur complement, so they do not assume a reference or a
numerical eigenvalue gap.

\section{3. Explicit enumeration and
completeness}\label{explicit-enumeration-and-completeness}

For each residual column \(j\) enumerate all integer \(B_{j}\) with
squared norm at most \(d_{r+j}-1\). One fully elementary implementation
lists every sequence of \(d_{r+j}-1\) symbols from
\(\{0,+e_{1},-e_{1},\ldots ,+e_{r},-e_{r}\}\), sums the symbols and
filters by the squared norm. Every admissible integer vector occurs,
because its \(\ell_1\) norm is at most its squared \(\ell_2\) norm,
hence at most this sequence length. Zero padding handles shorter
sequences. Traverse the fixed-depth symbol tree while maintaining the
current vector and squared norm, so each edge has polynomial bit cost;
for \(r\ge 1\) its total node count is a constant times its leaf count.
Deduplicate using the integer vectors as keys, whose lengths and entry
heights are polynomial in \(P\) and \(\log (2+T_{\mathrm{ex}})\). This
gives \(O((2r+1)^{d_{r+j}-1})\) trials with polynomial bit work per
trial. For \(r=0\) there is exactly one empty column, and no
length-\(d\) walk is performed.

Take every combination of the columns and form the \(s_{j}\) by (6).
Discard any \(s_{j}<1\). For this choice enumerate the integer
off-diagonal entries of the symmetric residual matrix \(S\) in
\([-T_{\mathrm{ex}}-1,T_{\mathrm{ex}}+1]\). Its diagonal is already
fixed. There are at most \((2T_{\mathrm{ex}}+3)^{k(k-1)/2}\) choices.
Test (7) if useful for early rejection, then test \(S>0\) by exact
rational elimination. Set \(C=S+B^{T} B\), form \(F\) in (5), and test
the ENTIRE transported system (1). Return \(H=V^{-T} F V^{-1}\) only if
every test passes. Deduplicate matrices.

Every returned \(H\) is integral, positive and has exactly the
prescribed pure values. Conversely any positive integral completion has
the forced block (5), satisfies (6), and hence has its \(B\) among the
enumerated columns. Its residual \(S\) satisfies (7), so all its
off-diagonal entries occur in the search. Its positivity and identity
tests succeed. Thus the list is complete, including the assertion that
the list is empty when no completion exists. This is stronger than
searching a ball about one chosen real completion, but its parameter is
(3).

If \(k=0\), there is one possible matrix, \(F=I_{P}\), and the exact
identity test either accepts it or proves nonexistence. If \(r=0\), the
algorithm simply enumerates all residual integral positive matrices with
the known diagonal. Both cases are already counted in (4); no fractional
power or empty-basis exception is needed. In general entries of \(B\)
have magnitude at most \(\sqrt{T_{\mathrm{ex}}}\), entries of \(S\) at
most \(T_{\mathrm{ex}}+1\), and entries of \(B^{T} B\) are bounded by
\(T_{\mathrm{ex}}\). Integer matrix transport through the acquired \(V\)
and \(V^{-1}\) therefore preserves polynomial bit height.

\section{4. What this preserves for an original-word
reader}\label{what-this-preserves-for-an-original-word-reader}

Suppose a nonzero original minimum \(x_{*}\) belongs to \(S\) and
\(p(x_{*})=1\). If at least one positive integral completion exists, the
complete search returns one; its actual tag \(f(x_{*})\) is an integral
unit. In this measured regime ALL unit enumeration is classical as well.
The integral unimodular change \((u,v)\to (u+Bv,v)\) identifies \(F\)
with \(I_{r}\) direct-sum \(S\). Its complete unit list is therefore
\((u,v)=(\pm e_{i},0)\), together with \((-Bv,v)\) for every \(S\)-unit
\(v\). There are at most \(2r+2k=2P\) such vectors: in any positive
integral lattice, distinct unit directions are orthogonal.

For completeness, enumerate the \(S\)-units without a quantum
subroutine. In \(a 3/4-LLL\) basis of the rank-\(k\) integral Gram
\(S\), the first vector has squared norm at least one and consecutive
Gram--Schmidt squared lengths decrease by at most a factor two. Hence
every Gram--Schmidt length is at least \(2^{-(k-1)/2}\). Reverse
triangular enumeration in the closed radius-one ball has at most
\((k+1)(1+2^{(k+1)/2})^{k}=2^{O(k^{2})}\) nodes. Exact rational squared
comparisons include all boundaries, and filtering norm exactly one
discards zero. Standard polynomial-bit LLL and integer interval bounds
retain polynomial original height. For \(k=0\) this list is empty.
Transform by \(V\) to the original actual feature basis and invoke the
supplied complete original-word reader, verifying each result in the
original source and metric. The total cost is (4) times \(2^{O(k^{2})}\)
and the written reader cost; for
\(T_{\mathrm{ex}}=\operatorname{polylog} P\) it remains QP with a fixed
original-height exponent. The search and unit enumeration are
deterministic and have no useful-branch probability or advice failure.

For the two stated banks the readers are themselves classical. A full
quadratic tag determines an original vector up to global sign: reject if
all square coordinates vanish or a chosen nonzero one is negative;
otherwise test its integer square root, recover every other coordinate
from the mixed products, and check all entries and original membership.
For a nonzero odd-row tag, a nonzero row determines the primitive
integer original direction; test its entire tag against the submitted
unit, then compare the two signs in the original metric. Primitive unit
norm excludes nontrivial integer scaling. Numerical row degree and
power-output heights remain charged as in the earlier reader. Thus this
entire completion-and-readout composition is classical for these banks.

The known unit evaluations \(z_{1},\ldots ,z_{r}\) need NOT include an
original minimum. In (5), a unit with residual coordinate \(v\ne 0\)
satisfies \(v^{T} S v=1\) and \(u=-Bv\). Such a word may be unknown when
the metric is acquired, and the original reader handles it after unit
listing. Thus the proof does not discard unknown unit directions by
imposing a residual eigenvalue greater than one. Alternatively a unit
may have \(v=0\) and \(u\) a signed coordinate vector. The construction
retains both possibilities.

The condition \(p(x_{*})=1\) and retention of \(x_{*}\) in \(S\) remain
separate source claims. This note does not derive those claims for
arbitrary original Grams. Its guarantee is unconditional for the
specified completion problem once the actual data (1)--(3) have been
acquired: every feasible positive integral completion is found at the
explicit price (4).

\section{5. Comparison with rounding and a complete small
example}\label{comparison-with-rounding-and-a-complete-small-example}

Global spectral slack is unsuitable for the unit problem in an actual
integral basis. If \(p(x)=1\) and \(f(x)\ne 0\), every real completion
\(H\) satisfies \(1=f(x)^{T} Hf(x)\), so it cannot obey \(H>I\). In a
nonzero integer correction lattice, the ceiling of any positive
coordinate-rounding bound is at least one. Therefore a sufficient
condition requiring \(H>RI\) with \(R\ge 1\) cannot cover a
unit-protecting \(p\). Anisotropic rounding might still be useful, but
its relative error must be proved rather than inferred from a small
geometric cap.

Even an already positive reference does not make nearest integer
correction safe. For \(f=(x^{2},xy,y^{2})\),

\begin{align*}
 & H(t)=\begin{bmatrix}1&-1&t\\-1&3-2t&-1\\t&-1&1\end{bmatrix}, \\
 & p=(x^{2}-xy+y^{2})^{2},
\end{align*}

the full integer family has \(t \in  Z\) and is positive exactly for
\(-1/2<t<1\). Its kernel Frobenius Gram is {[}6{]}. Thus \(H(9/10)\) is
positive but its unique nearest integer correction \(H(1)\) is singular,
while \(H(0)\) is integral positive. In contrast, the actual evaluation
basis at \(e_{1},e_{2},e_{1}+e_{2}\) has all three pure values equal to
one. Our excess is \(T_{\mathrm{ex}}=0\), so \(F=I_{3}\) is forced and
transport gives \(H(0)\) immediately, without a reference or a search
radius. This is a calibration of the new complete acquisition criterion,
not a claim of a previously hard shortest-vector instance.

For the full quadratic or odd-row bank the words in (2) are explicit, so
(3) is an input-computed test on any written \(p\). Their products and
identities remain sparse at the previously charged size. The unit-block
transformation may destroy the earlier support orthogonality, but the
present proof does not use that orthogonality or silently substitute its
Frobenius scale: it uses exact positive-integral block algebra and
complete enumeration.

The general actual correction and readout interface is developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_GRAM_COMPLETION_AND_ORIGINAL_READOUT.md}{Chapter
14}. The exact odd-row parity basis is proved in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/LARGE_ODD_ROW_TAGS_EXACT_PARITY_VALUES_AND_INTEGRAL_PRODUCT_METRICS.md}{odd-row
value-lattice source}.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLASSICAL_GRAM_CORRECTION_LISTS.md}{Chapter
15} gives the complementary classical support-block method for
correction balls about a prescribed reference. The reference-free
small-excess bounds (5)--(7), exhaustive acquisition (4) and classical
residual-unit enumeration are proved above. Standard polynomial-bit
integer linear algebra and LLL are the only lattice algorithmic
foundations needed here; no quantum stage, general exact CVP oracle or
integer semidefinite oracle is imported.

\section{6. Sharper Schur enumeration and the logarithmic-excess
bound}\label{sharper-schur-enumeration-and-the-logarithmic-excess-bound}

The uniform off-diagonal interval in Section3 can be replaced by its
exact necessary interval from (7). For a fixed cross block \(B\) and
resulting positive integers \(s_{i}\), enumerate each \(S_{ij}\) over
the integers \(n\) satisfying \(n^{2}<s_{i} s_{j}\). Its endpoints are
computed by an exact integer square root of \(s_{i} s_{j}-1\). No
floating-point boundary decision is used. This only removes candidates
that cannot be positive; the completeness proof is unchanged.

Write \(T=T_{\mathrm{ex}}\). The number of choices for a pair \(i<j\) is
at most \(2 \sqrt{s_{i} s_{j}}+1\le 3 \sqrt{s_{i} s_{j}}\). Moreover

\begin{align*}
 & \sum _{i} s_{i}=k+T-\sum _{j} \Vert B_{j}\Vert ^{2}\le k+T.
\end{align*}

For \(k\ge 1\), the arithmetic--geometric mean inequality therefore
gives the following bound on all residual off-diagonal choices:

\begin{align*}
 & \prod _{i<j} 3 \sqrt{s_{i} s_{j}} \\
 & =3^{k(k-1)/2} (\prod _{i} s_{i})^{(k-1)/2} \\
 & \le 3^{k(k-1)/2} (1+T/k)^{k(k-1)/2} \\
 & \le \exp (O(k^{2}+kT))\le \exp (O(T^{2})). \tag{8}
\end{align*}

The middle inequality uses \(\log (1+T/k)\le T/k\). It includes \(k=1\),
when every product is empty and there are no off-diagonal choices. For
\(k=0\) the direct forced identity matrix is already handled. Each
integer interval contains zero, so the number of nodes in the sequential
off-diagonal enumeration is at most a polynomial factor times its number
of leaves. Thus no larger hidden prefix search occurs.

Combining the unchanged cross-column search with (8) strengthens the
complete matrix-list bound to

\begin{align*}
 & (2r+1)^{T} \exp (O(T^{2})) \\
 & \times\text{a fixed polynomial in the explicit input size}. \tag{9}
\end{align*}

The residual classical unit enumeration costs \(2^{O(k^{2})}\) and is
absorbed into (9). In particular, for \(T=O(\log (2P))\), the entire
completion-and-unit-list stage costs \(\exp (O(\log ^{2}(2P)))\) times a
fixed polynomial in the explicit input size and written reader cost.
This sharper conclusion removes the extra log \(T\) in the earlier
coarse bound; all source-acquisition and original-reader costs remain
explicitly charged. If these data themselves have a larger size as
functions of the original dimension, that size is still paid and is not
replaced by \(P\) alone.

The sharper count uses the same actual evaluation data and identity
system. It changes neither the hypotheses nor the original-word
retention scope.

\section{7. A small original-section reader for the two explicit
banks}\label{a-small-original-section-reader-for-the-two-explicit-banks}

There is a useful independent interpretation of the original-word
coverage in Section4. Keep the actual evaluation basis (2), and suppose
some positive integral completion makes an original tag a unit. If its
coordinates in that basis are \((u,v)\), the orthogonal splitting (5)
gives exactly two possibilities. Either \(v=0\) and \(u\) is a signed
coordinate vector, or \(v\) is an \(S\)-unit and \(u=-Bv\). In the
latter case \(v\) has at most \(k\) nonzero coordinates. The union of
the nonzero row supports of \(B\) has size at most the number of its
nonzero integer entries, which is at most
\(\sum _{j} \Vert B_{j}\Vert ^{2}\le T\). Hence \((u,v)\) has support at
most \(k+T\le 2T\). Every unit tag is therefore a linear combination of
at most \(\max (1,2T)\) of the ACTUAL evaluation columns \(f(z_{i})\).
This bound uses no assumed sparsity of the unknown original word.

For the full quadratic bank, transform that feature equality back to its
raw symmetric-matrix interpretation. It says

\begin{align*}
 & x x^{T}=\sum _{i \in  I} \alpha _{i} z_{i} z_{i}^{T}, \\
 & |I|\le \max (1,2T).
\end{align*}

The column space of the right side lies in
\(\operatorname{span}_{Q}\{z_{i}:i \in  I\}\); since \(x\) is nonzero,
the column space of \(x x^{T}\) is Qx. Thus \(x\) belongs to that
known-word span. For the odd-row bank, the analogous raw equality is

\begin{align*}
 & a_{h}(x) x^{T}=\sum _{i \in  I} \alpha _{i} a_{h}(z_{i}) z_{i}^{T}, \\
 & a_{h}(z)=(z_{j}^{h-1})_{j}.
\end{align*}

Here \(a_{h}(x)\) is nonzero, so the row space of the left side is Qx
and is contained in the same known-word span. These arguments remain
valid after any acquired actual feature-basis change, because that
change is inverted before taking matrix row or column spaces. They do
not claim this property for an arbitrary tag dictionary.

Consequently one can enumerate all subsets \(I\) of the \(P\) supplied
source words of size at most \(s=\min (P,\max (1,2T))\), acquire the
ORIGINAL lattice section

\begin{align*}
 & L_{I}=L \cap  \operatorname{span}_{Q}\{z_{i}:i \in  I\},
\end{align*}

and solve exact SVP in each nonzero section using the original positive
metric. Rational elimination followed by integer normal forms computes
the actual section, not the sublattice merely generated by the listed
words. Its rank is at most \(s\), and its basis and restricted Gram have
polynomial bit height in the written original data and the actual
evaluation words. Every returned vector belongs to \(L\). If any
original first has a unit tag under any feasible completion, one
enumerated section contains that first, so the shortest original vector
returned across ALL sections is a true original first. No metric
completion or successful subset need be supplied in order to run this
section bank.

There are at most \((P+1)^{s}\) subsets. The standard deterministic
rank-\(s\) exact SVP algorithm has cost \(2^{O(s)}\) times a fixed
polynomial in the written basis/Gram height. Thus this alternative
original-word search costs \((P+1)^{O(T+1)} 2^{O(T)}\) times a fixed
polynomial in the original and evaluation-word bit size. The exact SVP
interface is the imported Micciancio--Voulgaris Theorem 3.1/Corollary
3.2; its explicit extension to arbitrary input bit size is stated
immediately before Section3
(\href{https://cseweb.ucsd.edu/~pvoulgar/files/voronoi.pdf}{primary
paper}). Its internal Voronoi algorithm is not reproved here. There is
also a complete elementary alternative sufficient for the
logarithmic-excess conclusion. Apply \(3/4-LLL\) to a rank-\(s\) section
basis and let \(R=\Vert b_{1}\Vert\) in its original positive metric.
The Gram--Schmidt inequalities give
\(\Vert b_{i}^{*}\Vert ^{2}\ge R^{2} 2^{-(i-1)}\). Some shortest nonzero
vector has norm at most \(R\). Enumerate the ball of radius \(R\) by
reverse triangular coordinates; at each level the allowed integer
interval has length at most \(2R/\Vert b_{i}^{*}\Vert \le 2^{(s+1)/2}\).
Thus there are at most \((s+1)(1+2^{(s+1)/2})^{s}=2^{O(s^{2})}\) nodes.
All interval and norm comparisons are exact rational squared
comparisons. Discard zero and return the least original squared norm
among the enumerated vectors; the list contains \(b_{1}\) and an actual
shortest vector. Polynomial-bit LLL bounds and the triangular coordinate
bounds keep all work heights polynomial in the written input and \(s\).
This gives an internal \(2^{O(s^2)}\) SVP proof, and still yields
\(\exp (O(\log ^{2}(2P)))\) when \(T=O(\log (2P))\); it needs no
imported Voronoi algorithm.

The section bank also gives a safe candidate when its retention
hypotheses fail, but that candidate is not thereby certified globally
shortest. This corollary shows that, for these two banks, the
small-excess unit-protection regime is already covered by a paid small
known-word-span search. It does not give a universal sparse-span theorem
or remove the need to retain an original first. The complete listing of
ALL positive integral completions in Sections1--6 is a separate stronger
output, and does not follow merely from solving those original sections.
The actual-value support, row and column spaces, and original-section
arguments above give the complete coverage comparison.

\chapter{19. Canonical filtration, vanishing equations, and the quantum
sampling
interface}\label{canonical-filtration-vanishing-equations-and-the-quantum-sampling-interface}

Sections 1--6 give the determinant geometry, ordinary quantum sampling
interface and bounded-degree terminal used by the grade-nine unary
construction. Section 5 shows how to supply samples to the verified
canonical-filtration algorithm of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31}.

\section{1. Determinants belong to actual
lattices}\label{determinants-belong-to-actual-lattices}

A Euclidean lattice \(X\) is a discrete free abelian group in a
finite-dimensional real inner-product space. Its determinant \(\det  X\)
is its covolume in its real span; \(\det  0=1\). Its normalized
determinant is
\(\operatorname{nd}(X)=(\det  X)^{1/\operatorname{rank} X}\) for \(X\)
nonzero. A sublattice A is saturated if
\(A=X \cap  \operatorname{span}_{R}(A)\). For saturated A the quotient
\(X/A\) is the orthogonal projection of \(X\) onto
\(\operatorname{span}_{R}(A)^{\perp}\), with the projected group and
metric. A basis extended from A to \(X\), followed by orthogonal
projection of its remaining vectors, proves

\begin{align*}
 & \det  X = \det  A \cdot  \det (X/A). \tag{1}
\end{align*}

Saturation decreases covolume by its actual finite index. It is not a
harmless change of an input module: whenever an algorithm returns a
saturated section, that section is computed as the intersection with the
original lattice.

There are only finitely many saturated rank-\(r\) sublattices of \(X\)
with determinant at most any given number \(B\). To see this, map a
basis of such a sublattice to its exterior product in the lattice
\(\wedge ^{r} X\). Its norm is the determinant. A bounded ball in this
exterior lattice is finite, and the exterior vector determines the real
span; saturation then determines the sublattice. Thus

\begin{align*}
 & \delta (X)=\min _{0 \ne  A \subset  X} \operatorname{nd}(A)
\end{align*}

exists, is positive, and may be minimized over saturated sublattices.
This existence argument is not an efficient enumeration algorithm; the
exterior ball can be large.

For two saturated sublattices \(A,B\) of \(X\) put \(I=A \cap  B\) and
\(S=A+B\). The image of \(A/I\) in \(S/B\) is induced by orthogonal
projection onto \(\operatorname{span}_{R}(B)^{\perp}\), hence does not
increase volume. Applying (1) to these two groups gives

\begin{align*}
 & \det  I \cdot  \det  S \le  \det  A \cdot  \det  B. \tag{2}
\end{align*}

Here \(I\) is saturated in A and \(B\), and \(B\) is saturated in \(S\).
The rank identity rank
\(I+\operatorname{rank} S=\operatorname{rank} A+\operatorname{rank} B\)
includes the case \(I=0\). Replacing \(S\) by its saturation in \(X\)
only strengthens (2).

\section{2. The first canonical term and the rest of the
filtration}\label{the-first-canonical-term-and-the-rest-of-the-filtration}

Suppose \(\operatorname{nd}(A)=\operatorname{nd}(B)=\delta (X)\). Every
nonzero sublattice \(C\) satisfies
\(\det  C\ge \delta (X)^{\operatorname{rank} C}\), and the same
inequality is true for \(C=0\) by convention. Both sides of (2) are
consequently forced to equal
\(\delta (X)^{\operatorname{rank} A+\operatorname{rank} B}\). In
particular \(A+B\) also has normalized determinant \(\delta (X)\). By
the finiteness just proved, the sum of all minimizing sublattices is a
single saturated sublattice \(D(X)\), and contains every minimizer. It
is the unique largest minimizer.

Call a nonzero lattice \(Y\) semistable if every nonzero sublattice A of
\(Y\) satisfies \(\operatorname{nd}(A)\ge \operatorname{nd}(Y)\). The
lattice \(D(X)\) is semistable: its normalized determinant is
\(\delta (X)\), and every one of its sublattices is a sublattice of
\(X\). It equals \(X\) precisely when \(X\) is semistable.

If \(D(X)\) is proper, every nonzero sublattice \(C\) of \(X/D(X)\) has
\(\operatorname{nd}(C)>\delta (X)\). Indeed its inverse image \(Y\) has
determinant \(\det  D(X) \det  C\). A smaller normalized determinant for
\(C\) would make \(\operatorname{nd}(Y)<\delta (X)\). Equality would
make \(Y\) another minimizer strictly larger than \(D(X)\). Starting
with \(X_{1}=D(X)\), and repeating this construction in successive
quotients, therefore gives a saturated chain

\begin{align*}
 & 0=X_{0} < X_{1} < \ldots  < X_{s}=X
\end{align*}

whose successive quotients are semistable and whose normalized
determinants strictly increase. This recursive chain is the canonical
filtration used here. Its construction by largest minimizers is unique,
and every isometry of \(X\) preserves each term: it preserves
determinants and minimizers, then induces an isometry on the next
quotient.

For a marked lattice \((X,J)\), where \(J\) is an integral isometry with
\(J^{n}=-1\) and \(n\) a power of two, \(J\) therefore preserves every
\(X_{i}\). Since \(T^{n}+1\) is irreducible over \(Q\), the rational
span of each term is a vector space over \(K=Q(\zeta _{2n})\). If \(X\)
has ordinary rank nk, each term's ordinary rank is a multiple of \(n\)
and there are at most \(k\) nonzero terms. No free \(R\)-basis,
saturation of a supplied value module, or change of metric is used in
this conclusion.

For example, an orthogonal basis of lengths \(1/4,1,1,2\) gives three
nonzero terms: the first basis line, the first three basis lines, and
the whole lattice. The middle quotient is a copy of \(\mathbb Z^{2}\)
with its standard metric. Every sublattice of that copy has positive
integral squared determinant, so its normalized determinant is at least
one.

\section{3. Why a first term supplies an
equation}\label{why-a-first-term-supplies-an-equation}

Let \(Y\) be semistable of rank \(r\) and normalized determinant
\(\delta\). If \(Z\) is a saturated proper sublattice of rank \(z, (1)\)
and semistability give

\begin{align*}
 & \det (Y/Z)=\det  Y/\det  Z \le  \delta ^{r-z}.
\end{align*}

Thus every nonzero quotient has normalized determinant at most
\(\delta\). This direction of the inequality matters: the semistability
condition on sublattices gives an upper bound on quotient determinants.

Let \(f:Y \to  V\) be an additive map induced by a real-linear
contraction. Its kernel \(Z\) is saturated, and its induced isomorphism
\(Y/Z \to  f(Y)\) has operator norm at most one, provided \(f(Y)\) is
discrete. The determinant of this isomorphism in orthonormal coordinates
has absolute value at most one. Consequently

\begin{align*}
 & \operatorname{nd}(f(Y)) \le  \operatorname{nd}(Y/Z) \le  \operatorname{nd}(Y) \tag{3}
\end{align*}

if \(f\) is nonzero.

Now let \(M\) be an acquired marked coefficient lattice of native rank
\(P\). Suppose that for every protected unknown point a there is
\(a K\)-linear evaluation map \(ev_{a}:M_{Q} \to  K\) which is a
contraction in the written metrics, and every nonzero evaluation image
has squared normalized determinant at least \(E>0\). If

\begin{align*}
 & \operatorname{nd}(M)^{2} < E, \tag{4}
\end{align*}

then \(ev_{a}\) vanishes on the entire first canonical term \(D(M)\),
simultaneously for every protected \(a\). Otherwise the image of this
term is a full ordinary-rank-\(n\) lattice in \(K; (3)\) gives its
squared normalized determinant at most
\(\operatorname{nd}(D(M))^{2}\le \operatorname{nd}(M)^{2}<E\), a
contradiction. The actual evaluation ideal supplies the lower bound
\(E\). A denominator ideal used in the proof may depend on \(a\); it
need not be acquired to construct \(M\), if the same numerical lower
bound holds for every admissible \(a\).

A nonzero vector in \(D(M)\) is therefore a nonzero polynomial equation
when \(M\) is faithfully represented in a polynomial coefficient space.
This is an equation in the original common variables. It does not follow
that a projected formal coefficient space, an unknown occupied-shell
span, or a family of independently supplied values has the same
property.

For the grade-nine quotient box, the already written coefficient module
has squared determinant \(\Delta\) and all nonzero images have squared
determinant at least \(E=M_{0}^{-2sk}\). The strict inequality
\(\Delta /E<1\) is exactly (4). Computing \(D(M)\) is the additional
algorithmic task; its existence alone is not its acquisition.

\section{4. The ordinary decoder already supplies the required
anisotropic
samples}\label{the-ordinary-decoder-already-supplies-the-required-anisotropic-samples}

Here we use the completed chapter \(*The\) finite Fourier step and
acquisition of short dual advice*, Sections 4 and 6. Its proved
interface is as follows. Given an ordinary positive-definite integral
Gram \(b\) on a lattice \(L\) of rank \(D\), it acquires valid
independent short \(b\)-dual advice by a Las Vegas algorithm. For every
such valid advice, every rational positive \(b\)-self-adjoint covariance
\(\Sigma\) and rational center \(c'\), its finite circuit samples the
Gaussian on \(L^{\#}\) proportional to

\begin{align*}
 & \exp (-\pi  b(y-c', \Sigma ^{-1}(y-c')))
\end{align*}

within statistical error \(\epsilon\) whenever

\begin{align*}
 & \sqrt{\operatorname{Tr} \Sigma ^{-1}} \\
 & + \sqrt{4 \ln (8/\epsilon ) \Vert \Sigma ^{-1}\Vert } \le  \sqrt{2\pi }. \tag{5}
\end{align*}

The expected advice cost, and the cost and qubits of each subsequent
sample, are \(2^{O(\log ^{2}(2D))} \operatorname{poly}(\beta )\), with a
fixed exponent on the full original rational input length \(\beta\).
Every returned advice is checked; conditional sampling accuracy holds
uniformly for every valid advice. This is the existing proved circuit
and bootstrap, not an assumed Gaussian oracle.

A canonical-filtration sampling instance is an integral \(b\), a
rational positive-definite form \(S\), a rational linear functional
\(c\), and \(\epsilon\) in \(\{1/4,1/8\}\), with

\begin{align*}
 & \operatorname{Tr}(S^{-1}b) \le  1/(4 \ln (2/\epsilon )). \tag{6}
\end{align*}

Write \(S(x,y)=b(\Sigma  x,y)\) and \(c=b(c', .)\). Matrix inversion
gives both \(\Sigma\) and \(c'\) exactly with polynomial binary height.
The operator \(\Sigma\) is \(b\)-self-adjoint and positive, and
\(\Sigma ^{-1}=S^{-1}b\) in coordinates. Put
\(l=\ln (2/\epsilon )\ge \ln 8>1\). Its operator norm is at most its
trace, and \(\ln (8/\epsilon )=l+\ln 4\le 5l/3\). Hence the left side of
(5) is at most

\begin{align*}
 & 1/(2\sqrt{l}) + \sqrt{\ln (8/\epsilon )/l} \\
 & \le  1/2 + \sqrt{5/3} < 2 < \sqrt{2\pi }.
\end{align*}

Thus (6) is sufficient for the already proved circuit. Under
\(y \to  b(y, .)\), the group \(L^{\#}\) is exactly
\(L^{\vee}=\operatorname{Hom}(L,Z)\), and the quadratic form in its
probability is \(S^{-1}(b(y,.)-c,b(y,.)-c)\). The output integers
\(b(y,e_{i})\) are precisely its coordinates in the dual basis. There is
no uncharged lattice change or scalar normalization.

Cache the verified advice by the exact integral Gram \(b\). Every newly
encountered \(b\) gets one Las Vegas acquisition; repeated requests
reuse that advice. Each request uses fresh qubits and randomness.
Conditioning on the entire preceding classical history fixes a valid
advice string, so its conditional statistical error remains at most
\(\epsilon\). Advice and outputs have polynomial bit height in the
particular sampling instance. This conditional statement, rather than
only the marginal law of an isolated sample, is what permits adaptive
randomized rounding later.

\section{5. Composing the sampler with a certified classical
construction}\label{composing-the-sampler-with-a-certified-classical-construction}

This section gives the sampling cost for a classical Find procedure with
the following guarantees. Suppose a classical algorithm Find always
returns only a deterministically verified canonical filtration, even for
arbitrary sampling answers. Suppose that with the conditional Gaussian
samples above it has expected at most A oracle calls and A other bit
operations, and each call has ordinary rank at most \(R\) and input
height at most \(B\). For now count a cache access as one operation, and
exclude its implementation from the counted cost.

If \(C=2^{O(\log ^{2}(2R))} \operatorname{poly}(B)\) bounds the
conditional expected counted cost of a call, including any fresh advice
acquisition, then the expected total counted cost is at most
\(O(A(C+1))\). Indeed, let \(X_{i}\) be zero when the \(i\)-th call is
not made and otherwise its cost. The history determines whether that
call occurs, and \(E(X_{i} | \mathrm{history})\le C\) on that event.
Summing expectations gives
\(E(\sum_i X_i)\le C\sum_i \Pr(\text{call }i\text{ occurs})=C E(\text{number of calls})\).
No independence of calls is assumed.

Run the combined algorithm until twice a known upper bound \(T\) on this
expected counted cost and report failure if that clock expires. Markov's
inequality gives failure probability at most one half. Any completed
output is correct by deterministic verification, including on a run with
atypical samples. Classical caching can be implemented by a table of
written Gram keys: there are at most \(2T\) accesses, keys and advice
have polynomial \(B\)-bit lengths, and even linear lookup adds at most
\(\operatorname{poly}(T,B)\) actual work under the hard cutoff. This
argument does not infer a bound on the untruncated expected lookup time
from a first-moment bound. A rigorous implementation must also bound
deterministic work between coarsely clocked events and interrupt an
unfinished advice computation.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31} proves this bound for every initial segment of Find (primary Lemma
\(D.5\)). Polynomial overhead preserves the quasipolynomial form of the
final bound below.

Only classical data need survive between completed sampling calls.
Qubits can be reset and reused, so the simultaneous quantum-space
requirement is the largest single-call requirement plus polynomial
classical-control registers, not the sum over all calls.

For the primary construction, the promised rank bound is

\begin{align*}
 & R=\lceil (2n)^{C k^{2}} 2^{C k^{4}}\rceil , \tag{7}
\end{align*}

with \(B=(R \beta )^{C}\) and
\(A\le 2^{C \log ^{2}(2n)}(R \beta )^{C}\). Therefore composition costs
\(2^{O(\log ^{2}(2R))} \beta ^{C}\). For each fixed native rank \(k\)
this is \(2^{O_{k}(\log ^{2}(2n))} \beta ^{C}\). In the grade-nine
proof, \(P=(k_{\mathrm{box}}+1)^{s}\) is a potentially very large but
fixed native rank; its constant must not be silently treated as small or
allowed to grow with \(n\) at this bound. Repeating each certified call
\(O(\log (Q/\epsilon _{\mathrm{total}}))\) times suffices for \(Q\)
requested filtration answers and total failure at most
\(\epsilon _{\mathrm{total}}\), by the union bound. This is a
failed-call budget, not postselection on a useful equation.

\section{6. Two elementary replacements in the grade-nine
wrapper}\label{two-elementary-replacements-in-the-grade-nine-wrapper}

The following replacements concern the classical wrapper around the
filtration call. They remove two further imports without changing the
fixed grade-nine cutoff.

\textbf{Acquiring all bounded positive values.} Let
\(z=\sum _{j<n} z_{j} \zeta ^{j}\) be integral in \(R\), and suppose its
mean embedding absolute value is at most a fixed \(B\). Extend its
coefficients to an integer function \(f\) on \(\mathbb Z/(2n)\) by
\(f(j+n)=-f(j)\). With normalized Fourier transform, its even-frequency
coefficients vanish and its odd-frequency coefficients are the embedding
values of \(z\) divided by \(n\), up to reversing the frequency. Thus
its Fourier algebra norm \(\sum _{s} |\widehat f(s)|\) is exactly the
embedding absolute mean, at most \(B\).

Put \(M=\max (1,\lceil \sqrt{2}B\rceil )\). Splitting the real and
imaginary parts of the Fourier coefficients expresses \(f\) as the
expectation of one of \(8n+1\) known real functions: zero, or \(M\)
times the real part of a character multiplied by one of \(1,-1,i,-i\).
The probabilities are needed only to prove existence of a good sample;
the algorithm does not know them. Their total nonzero mass is at most
\(\sqrt{2}B/M\le 1\).

For \(K=64M^{2} \lceil \log 2(4n+1)\rceil\) independent samples,
Hoeffding's elementary bounded-variable estimate gives probability at
most \(2 \exp (-K/(32M^{2}))\) that their mean differs from \(f\) at one
coordinate by at least \(1/4\). The union bound over \(2n\) coordinates
is less than one. Enumerate all \((8n+1)^{K}\) ordered samples. Evaluate
each unscaled character to absolute error at most \(1/(16M)\), average,
and round each coordinate to the nearest integer. For at least one
sample corresponding to each eligible \(f\), the total error is below
\(1/4+1/16<1/2\), so rounding recovers \(f\) exactly. Reject
non-antisymmetric outputs. Every output has coefficients bounded by
\(M+1\), including false trials. All root-of-unity approximations and
rational arithmetic have polynomial bit cost per sample; for example the
cosine values are isolated roots of the explicit Chebyshev recurrence.
The complete list therefore costs
\(\exp (O((1+B^{2})\log ^{2}(2n))) \operatorname{poly}(\beta )\). At
\(B=9\) this is strict quasipolynomial time without an idempotent
theorem. Total positivity, the actual trace cap, and subsequent original
membership are exact filters. One may retain false value candidates
until those filters reject them.

\textbf{Completing the fixed-degree terminal.} Let the current dyadic
field have fixed degree \(d\) and let \(I,h\) be the actual fractional
ideal and totally positive prescribed square. Suppose
\(D=(h)/(I \overline{I})\) is integral with
\(\operatorname{Norm}(D)\le c^{d}\), where \(c\) and \(d\) are fixed.
Enumerate every integral ideal \(T\) with \(T \overline{T}=D\) by its
local exponent allocations. Only primes of bounded numerical norm occur,
and every exponent is bounded; this is a fixed finite portfolio. Compute
\(J=IT\), so \(J \overline{J}=(h)\).

On the actual group \(J\) use
\(b_{h}(x,y)=\operatorname{av}(x \overline{y}/h)\). It is an integral
Gram: its arguments lie in \(R\) and normalized trace takes \(R\) to
\(Z\). Its covolume is one because
\((\operatorname{Norm} J)^{2}=\operatorname{Norm}(h)\). Both statements
use the standard normalized-trace self-dual power basis, not an assumed
principal generator. For a nonzero \(x\) in \(J, r=x \overline{x}/h\)
belongs to \(R\) and is totally positive, and

\begin{align*}
 & \operatorname{Norm}(r)=\operatorname{Norm}((x)/J)^{2}\ge 1.
\end{align*}

If \(b_{h}(x,x)=1\), then \(\operatorname{av}(r)=1\). \(AM–GM\) forces
\(\operatorname{Norm}(r)=1\) and equality in every embedding, hence
\(r=1\). Conversely every \(x \in  J\) with \(x \overline{x}=h\) is such
a unit. Therefore the complete ordinary unit list in \((J,b_{h})\) is
exactly the prescribed-square generator list for this allocation; all
phases are included automatically.

Here that list has a fully elementary fixed-degree algorithm. Apply
exact \(\delta =3/4 LLL\) to the integral Gram, using size reduction
\(|\mu _{ji}|\le 1/2\). If \(b_{1},\ldots ,b_{d}\) is its reduced basis,
integrality gives \(\Vert b_{1}\Vert ^{2}\ge 1\), and the Lovasz
inequalities give \(\Vert b_{i}^{*}\Vert ^{2}\ge 2^{-(i-1)}\). For a
unit \(x=\sum _{i} z_{i} b_{i}\), its orthogonal coordinates satisfy

\begin{align*}
 & |z_{i}+\sum _{j>i} \mu _{ji} z_{j}| \le  2^{(d-1)/2}.
\end{align*}

Backward substitution therefore bounds every \(|z_{i}|\) by
\(2^{(d-1)/2}(3/2)^{d-1}<2^{2d}\). Enumerating this integer box,
checking \(b_{h}(x,x)=1\) exactly, and transporting all results back to
the original field costs \(2^{O(d^{2})} \operatorname{poly}(\beta )\).
Since terminal \(d\) is fixed by the grade cutoff, this is polynomial in
original height. The verified LLL basis has polynomial input height.
Thus no general ideal-principalization or prescribed-generator theorem
is needed for this terminal; neither a root nor a short unit was
supplied.

\section{7. From the sampling interface to the canonical
filtration}\label{from-the-sampling-interface-to-the-canonical-filtration}

The hypotheses of Section 5 are established in stages. Chapters 20--27
construct the flag tensors and integral forms, then prove randomized
rounding and form improvement.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/SHAPE_ERROR_POTENTIALS_AND_TWO_STAGE_CONTRACTION.md}{Chapter
28} bounds the shape errors.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/TWO_STAGE_APPROXIMATION_AND_CANONICAL_POLYGON.md}{Chapter
29} constructs Approx, and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RANK_TWO_ORACLES_AND_FIELD_TOWER_INDUCTION.md}{Chapter
30} supplies its recursive rank-two oracle over the real-field tower.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31} uses elementary modifications at the prime above two to recover and
verify the exact filtration, with bounds on heights and on the work in
every initial segment. These proofs develop primary Sections 15--24 and
Appendices \(C–D\).

The
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
source} is pinned at anthropics/formal-math commit
487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336. The geometry here is a new
exposition of its Section 10 and Definition 9.3; the sampling adapter
follows Definitions 9.5--9.7 and Lemma 9.6, using the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{ordinary
bootstrap chapter}, SHA256
46fa7ba3\allowbreak{}482be671\allowbreak{}128827f3\allowbreak{}2d7525e0\allowbreak{}44eba3ea\allowbreak{}63241625\allowbreak{}02c52e86\allowbreak{}6badb63a. The
conditional complexity calculation is the content of Corollaries
9.9--9.11.

Section \(6's\) explicit Fourier enumeration is the earlier elementary
supplier in
\href{https://github.com/sashakolpakov/hooiwagen/blob/6f5ec1174dfa1036eb2f48b7e005a1239c132f6a/research-audits/dyadic-single-row/TWO_GALOIS_DETERMINANTS_RECOVER_A_SHORTEST_GRAPH_WORD.md}{Two
Galois determinants recover a shortest graph word}, before its separate
Sanders-based improvement, with its coefficient-enumeration proof in
\href{https://github.com/sashakolpakov/hooiwagen/blob/6f5ec1174dfa1036eb2f48b7e005a1239c132f6a/research-audits/dyadic-single-row/ABOVE_MODULUS_EXTERIOR_FOURIER_SEARCH.md}{Above-modulus
exterior Fourier search}. The fixed-degree terminal reduction is proved
above. Effective Linnik'\(s\) theorem remains an explicitly named
standard number-theoretic input to the reading-prime bound; it is not a
quantum-filtration theorem.

\chapter{20. Actual flag lattices and integral certificates for the
canonical
polygon}\label{actual-flag-lattices-and-integral-certificates-for-the-canonical-polygon}

This chapter constructs the flag-tensor lattices, their compact bases
and metrics, and a finite verifier for integral-form certificates. It
proves the geometric bounds certified by those forms. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CANONICAL_FILTRATION_FOUNDATIONS_AND_SAMPLING.md}{preceding
chapter} supplies the determinant geometry and quantum sampling
interface.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/TWO_STAGE_APPROXIMATION_AND_CANONICAL_POLYGON.md}{Chapter
29} uses the verifier after constructing the forms.

\section{1. The real coefficient ring and its written
arithmetic}\label{the-real-coefficient-ring-and-its-written-arithmetic}

Let \(N\) be a power of two, \(z\) a primitive \(4N\)-th root of unity,
\(E=\mathbb Q(z+z^{-1})\), and \(O=\mathbb Z[z+z^{-1}]\), the ring of
integers of this totally real degree-\(N\) field. Write
\(\operatorname{tr}=\operatorname{Tr}_{E/\mathbb Q}/N\). Set
\(\theta _{0}=1\) and \(\theta _{j}=z^{j}+z^{-j}\) for \(1\le j<N\). For
\(N=1\) the ring is \(\mathbb Z\). The standard cyclotomic integer-ring
description is a named algebraic-number-theory foundation; the
normalization and computational consequences used below are proved here.

The \(\theta _{j}\) are an integral basis, orthogonal for
\(\operatorname{tr}(xy)\), with squared lengths \(1,2,\ldots,2\).
Extending \(\theta _{j}=z^{j}+z^{-j}\) to positive indices, we have
\(\theta _{N}=0\) and \(\theta _{N+j}=-\theta _{N-j}\) for \(0<j<N\).
For \(1\le j,l<N\) with
\(j\ne l, \theta _{j} \theta _{l}=\theta _{j+l}+\theta _{\lvert j-l\rvert}\),
and \(\theta _{j}^{2}=\theta _{2j}+2\). These identities, together with
\(\theta _{0}=1\), show that their integer span is \(O\). Nonconstant
relevant powers of \(z\) have zero trace, proving orthogonality.
Moreover \(|\theta _{j,v}|\le 2\) at every real embedding \(v\). It
follows that the normalized-trace dual is

\begin{align*}
 & O^{\#}=\mathbb Z \theta _{0} + \sum _{1\le j<N} \mathbb Z(\theta _{j}/2), \\
 & O \subset  O^{\#} \subset  (1/2)O,   4(O^{\#})^{2} \subset  O. \tag{1}
\end{align*}

An element of \(E\) is encoded by rational \(\theta\)-coordinates. A
fractional ideal is encoded by a denominator and an integer HNF basis. A
lattice \(U\) of native rank \(\delta\) is written as

\begin{align*}
 & U=\bigoplus _{a=1}^{\delta} a_{a} e_{a}
\end{align*}

with fractional ideals \(a_{a}\) and a positive-definite symmetric Gram
\(H=(h(e_{a},e_{b}))\) over \(E\). At each real embedding \(v, H_{v}\)
is a positive real Gram. Its Euclidean norm is the mean of these forms
over the \(N\) embeddings. Thus the ordinary rank is \(N \delta\). A
pseudo-basis is this list of ideals and vectors; it does not assert that
\(U\) is free over \(O\).

All exact field arithmetic reduces to rational arithmetic in \(N\)
coordinates. Ideal multiplication uses the products of written basis
elements and HNF. The inverse ideal is the solution set of the rational
linear integrality conditions \(x a\subset O\); it is obtained by
integer linear algebra, without factoring the ideal. Exact HNF/Smith
algorithms and their polynomial bit complexity are standard arithmetic
foundations used throughout. A bound \(\beta\) on the whole input
includes \(N, \delta\), all ideal bases and every Gram entry.

A saturated section \(U \cap  W_{E}\), for a written \(E\)-subspace
\(W_{E}\), is computed as an integer kernel in the given
\(\mathbb Z\)-basis of \(U\). Its pseudo-basis can also be acquired
explicitly. Intersect \(U\) with an increasing field flag, producing
\(W_{i}\) with one-dimensional successive field spans. If \(\pi _{i}\)
is the new coordinate functional, the ideal \(b_{i}=\pi _{i}(W_{i})\) is
generated by the images of a \(\mathbb Z\)-basis \(w_{l}\). Compute
\(c_{l}\) in \(b_{i}^{-1}\) with \(\sum _{l} c_{l} \pi _{i}(w_{l})=1\);
such coefficients exist because \(b_{i} b_{i}^{-1}=O\), and an integer
linear system finds them. Then \(f_{i}=\sum _{l} c_{l} w_{l}\) satisfies
\(b_{i} f_{i} \subset  W_{i}\) and

\begin{align*}
 & W_{i}=W_{i-1} \bigoplus  b_{i} f_{i}.
\end{align*}

This constructs an adapted pseudo-basis and a complement to every
saturated section. For quotients, replace each complement vector by its
orthogonal projection, computed by a rational Schur complement in \(H\).
Every lattice or quotient below uses this actual arithmetic group and
metric.

\section{2. Degrees, determinants and the real-field
reduction}\label{degrees-determinants-and-the-real-field-reduction}

For a lattice \(M=\bigoplus _{i} b_{i} f_{i}\) of native rank \(r\),
define

\begin{align*}
 & \operatorname{deg} M=-(1/N)\log  \operatorname{Norm}(\prod _{i} b_{i}) \\
 & -(1/(2N))\sum _{v} \log  \det (h_{v}(f_{i},f_{j})), \\
 & \mu (M)=\operatorname{deg} M/r. \tag{2}
\end{align*}

The product formula proves independence of the pseudo-basis. The wedge
of a pseudo-basis transforms its coefficient ideal by the inverse
determinant of the basis change, exactly canceling the Gram change. The
integral \(\theta\)-basis has covolume \(2^{(N-1)/2}\), so the ordinary
Euclidean covolume is

\begin{align*}
 & \det _{\mathbb Z}(M)=2^{r(N-1)/2} \exp (-N \operatorname{deg} M). \tag{3}
\end{align*}

Degrees add in a saturated exact sequence with quotient metric: this
follows by taking an adapted pseudo-basis and factoring its Gram
determinant. A finite-index inclusion \(M' \subset  M\) satisfies
\(\operatorname{deg} M'=\operatorname{deg} M-(1/N)\log [M:M']\). Tensor
products add slopes; the degree of \(\wedge ^{g} M\) is
\(\binom{r-1}{g-1} \operatorname{deg} M\). Both identities follow by
diagonalizing the real Gram at each place and counting the products of
its eigenvalues, together with the same counts for the coefficient
ideals.

Only finitely many saturated native-rank-\(g\) sections have degree
above a prescribed lower bound. By (3) they are ordinary saturated
sublattices of rank \(Ng\) with bounded covolume, so the
exterior-lattice finiteness argument of the preceding chapter applies.
Define \(d_{U}(g)\) as the largest degree of such a section, with
\(d_{U}(0)=0\) and \(d_{U}(\delta )=\operatorname{deg} U\). The
canonical polygon \(p_{U}\) is the least concave majorant of these
\(\delta +1\) numbers. For a finite collection \(W\) of actual saturated
sections containing \(0,U\), define \(p_{W}\) as the upper convex-hull
boundary of their points
\((\operatorname{rank} W,\operatorname{deg} W)\). Then
\(p_{W}\le p_{U}\). This definition suffices for the certificate theorem
below; the later exact-filtration chapter will prove how to acquire
every vertex.

For a dyadic marked lattice \((\Lambda ,J)\) of ring degree \(n\) and
native rank \(k\), put \(N=\lceil n/2\rceil\). If \(n\ge 2\), let
\(\theta _{1}\) act as \(J+J^{-1}\), and on each real eigenspace use the
form \(N\) times the original Euclidean form. If \(n=1\), use the
original ordinary \(\mathbb Z\)-lattice directly. The eigenspaces in the
former case are orthogonal because \(J\) is an isometry, so their mean
is exactly the original form. The resulting \(O\)-lattice has native
rank \(\delta =kn/N\le 2k\). Its \(E\)-valued form is determined by

\begin{align*}
 & \operatorname{tr}(a h(x,y))=\langle a x,y\rangle \text{ for } a \in  E.
\end{align*}

Normalized-trace nondegeneracy gives its rational coefficients.
Explicitly
\(h(x,y)=\sum _{j} \langle \theta _{j}x,y\rangle \theta _{j}/\operatorname{tr}(\theta _{j}^{2})\).
The pseudo-basis algorithm above computes its encoding. The
largest-minimizer construction of the preceding chapter also applies
when one minimizes only over \(O\)-submodules: that collection is closed
under sums, intersections and saturation, so the same determinant
inequality proves uniqueness. The ordinary first term is \(O\)-stable by
isometry invariance, hence is already among these restricted minimizers
and contains all of them. The first terms agree, and the same argument
in each marked quotient proves agreement of the whole filtrations.
Formula (3) changes normalized determinants by a rank-independent
factor, so it also identifies this \(O\)-filtration with the degree
convention (2). This reduction preserves the actual norm and filtration,
rather than merely approximating them.

\section{3. Flag tensors and the two representation facts
used}\label{flag-tensors-and-the-two-representation-facts-used}

A shape \(\nu =(\nu _{1}\ge \ldots \ge \nu _{\delta}\ge 0)\) is a
partition. Put \(a_{g}=\nu _{g}-\nu _{g+1}\), where
\(\nu _{\delta +1}=0\); it has \(a_{g}\) columns of height \(g\). Let
\(l=\nu _{1}\) be its number of columns and list their heights
increasingly as \(c_{1}\le \ldots \le c_{l}\), that is, from right to
left in the usual Young diagram. Form

\begin{align*}
 & T_{\nu}(U)=\bigotimes _{i=1}^{l} \wedge ^{c_{i}} U.
\end{align*}

The metric is the induced tensor metric, with
\(\Vert x_{1} \wedge \ldots \wedge  x_{g}\Vert ^{2}=\det (h(x_{a},x_{b}))\).
For an \(E\)-basis \(x_{1},\ldots ,x_{\delta}\), a flag vector is a
scalar multiple of
\(\bigotimes _{i} (x_{1} \wedge \ldots \wedge  x_{c_{i}})\). Let
\(V_{\nu}\) be their \(E\)-linear span. The actual Weyl lattice is

\begin{align*}
 & L_{\nu}(U)=T_{\nu}(U) \cap  V_{\nu}. \tag{4}
\end{align*}

The intersection in (4) is part of the definition. Neither an arbitrary
lattice generated by a few flag evaluations nor an ambient free tensor
module may replace it. For \(\nu =m \omega _{1}\), this is the lattice
of symmetric tensors in \(U^{\otimes  m}\), also called a divided-power
lattice. It is generally different from the symmetric-power quotient.
For instance, in rank two and \(m=2\) it contains
\(e_{1}\otimes e_{2}+e_{2}\otimes e_{1}\) with its actual squared length
two in the standard metric; declaring that coordinate to have length one
would change the metric.

We use the following two standard characteristic-zero representation
facts, with their exact role stated. They are mathematical foundations,
not algorithmic or quantum oracles.

\begin{itemize}
\tightlist
\item
  The flag span \(V_{\nu}\) is the polynomial representation of
  \(\operatorname{GL}_{\delta}\) of highest weight \(\nu\), irreducible
  over \(\mathbb C\). Its character is the sum of the monomials indexed
  by semistandard tableaux of shape \(\nu\); thus each weight-space
  dimension is the number of such tableaux with that weight.
\item
  Its dimension is the Weyl product
\end{itemize}

\begin{align*}
 & d_{\nu}=\prod _{a<b} (\nu _{a}-\nu _{b}+b-a)/(b-a). \tag{5}
\end{align*}

The character statement is the semistandard-tableau form of the Schur
character theorem. Formula (5) is its dimension specialization. The
actual lattice basis, saturation, finite construction, arithmetic and
verifier are proved below rather than inferred from these facts. The
unitary irreducibility consequence will be used only for a stated
trace-to-flag bound in Section 9.

We may work in the field basis \(e_{a}\). A column-increasing tableau
\(A=(A_{1},\ldots ,A_{l})\) chooses a \(c_{i}\)-element subset of
\(\{1,\ldots ,\delta \}\) for each column. It denotes the ambient tensor
\(e_{A}=\bigotimes _{i} \wedge _{a \in  A_{i}} e_{a}\), with entries in
increasing order, and has weight \(\sigma (A)\), the vector counting
each entry. Its coefficient ideal in \(T_{\nu}(U)\) is

\begin{align*}
 & a^{\sigma(A)}=\prod _{a} a_{a}^{\sigma (A)_{a}}. \tag{6}
\end{align*}

A tableau is semistandard when rows weakly increase from left to right
and columns strictly increase downwards. Equivalently, for consecutive
right-to-left columns \(A_{i},A_{i+1}\), the \(r\)-th entry of
\(A_{i+1}\) is at most the \(r\)-th entry of \(A_{i}\) wherever both
exist.

\section{4. A proof of the actual integral
basis}\label{a-proof-of-the-actual-integral-basis}

For a semistandard tableau \(Q\) let \(b_{Q}\) be the sum of \(e_{T}\)
over all distinct rearrangements of entries within each row of \(Q\),
with the exterior signs used to interpret each \(e_{T}\). Terms with a
repeated entry in a column vanish. These are conceptual tensors; the
efficient algorithm below does not enumerate the row rearrangements or
the ambient tensor basis.

First, \(b_{Q}\) lies in \(V_{\nu}\). If \(\gamma =(z_{ab})\) is a
matrix of indeterminates and
\(p_{\nu}=\bigotimes _{i}(e_{1} \wedge \ldots \wedge  e_{c_{i}})\),
expand \(\gamma  p_{\nu}\). The monomial attached to a tableau records,
for each row and each entry, its number of occurrences. Two tableaux
give the same monomial exactly when they differ by row rearrangements.
Hence \(b_{Q}\) is a coefficient of this polynomial. Every such
coefficient is in the span of its values at rational matrices, by
elementary interpolation. Invertible rational matrices suffice, since
they form a Zariski-dense open set, so \(b_{Q}\) belongs to the flag
span.

Second, the expansion is triangular. Order column-increasing tableaux of
a fixed weight by comparing the weights of their first \(i\) rightmost
columns in dominance order, and refine this to a fixed total order. The
rightmost boxes of a semistandard row already contain its largest
entries. Any row permutation can only increase the partial column weight
in this order. Equality for every prefix forces the same placement in
every row. Thus \(b_{Q}\) contains \(e_{Q}\) with coefficient one, and
all other nonzero \(e_{A}\) in its expansion are strictly later than
\(Q\).

The \(b_{Q}\) are consequently linearly independent. Their number is
\(d_{\nu}\) by the stated character theorem, so they form a field basis
of \(V_{\nu}\). Moreover every \(b_{Q}\) is an integral ambient tensor
and is homogeneous of weight \(\sigma (Q)\). Write \(x_{Q}\) for the
ambient \(e_{Q}\) coordinate of \(x\) in \(V_{\nu}\). The triangular
matrix between the \(b_{Q}\) coefficients and the \(x_{Q}\) coordinates
has integer entries and diagonal ones, separately at each weight.
Therefore

\begin{align*}
 & x \in L_{\nu}(U) \\
 & \iff  x_{Q} \in a^{\sigma(Q)} \text{ for every semistandard } Q. \tag{7}
\end{align*}

Necessity follows from the ambient coefficient ideals. For sufficiency,
triangular inversion gives \(b_{Q}\) coefficients in the same ideal
\(a^{\sigma(Q)}\), because all terms mixed in that inversion have the
same weight. Then \(x\) is an actual element of \(T_{\nu}(U)\), proving
(7). This is a saturation proof for the exact module, not an assertion
that rational spanning implies integral spanning.

Let \(y_{Q}\) be the field basis dual to the coordinate functionals
\(x_{Q}\). The same triangular argument shows that \(y_{Q}\) has
integral ambient coefficients, and

\begin{align*}
 & L_{\nu}(U)=\bigoplus _{Q} a^{\sigma(Q)} y_{Q}. \tag{8}
\end{align*}

In the rank-two shape (2), the semistandard coordinates correspond to
entries 11,12,22. The basis \(y_{Q}\) is
\(e_{1}\otimes e_{1}, e_{1}\otimes e_{2}+e_{2}\otimes e_{1}, e_{2}\otimes e_{2}\),
with coefficient ideals \(a_{1}^{2},a_{1} a_{2},a_{2}^{2}\). This small
example illustrates both the nontrivial ideal factors and the induced
middle-coordinate metric.

\section{5. Computing this basis and its metric without ambient
expansion}\label{computing-this-basis-and-its-metric-without-ambient-expansion}

Put \(B_{l}=(1+l)^{\delta ^{2}}\), for \(l\ge 1\). There is an absolute
\(C\) such that all constructions in this section cost at most
\((B_{l} \beta )^{C}\) bit operations and return objects of at most that
many bits. The numerical \(l\), not merely \(\log l\), is charged. This
bound is polynomial for fixed \(\delta\) and polynomial \(l\), and is
the appropriate input to the later quantitative rank analysis.

Enumerate semistandard tableaux column by column. Each valid prefix
extends to a full tableau: fill every later, taller column with
\(\{1,\ldots ,c_{i}\}\). Consequently the number of prefixes at every
depth is at most \(d_{\nu}\), with at most \(2^{\delta}\) choices for
the next column. Formula (5) gives
\(d_{\nu}\le (1+l)^{\delta (\delta -1)/2}\), so this enumeration is
within the stated bound.

Now let \(\gamma\) range over all lower unitriangular
\(\delta\)-by-\(\delta\) matrices with entries in \(\{0,\ldots ,l\}\).
There are \((l+1)^{\delta (\delta -1)/2}\) such matrices. The coordinate
of \(\gamma  p_{\nu}\) at any column-increasing tableau \(A\) is the
product of the minors of \(\gamma\) on rows \(A_{i}\) and columns
\(\{1,\ldots ,c_{i}\}\). It has polynomial bit length in \(\delta ,l\).
For every functional on \(V_{\nu}\), its value on \(\gamma  p_{\nu}\) is
a polynomial of degree at most \(l\) in each lower entry. If it vanishes
on this grid, repeated univariate interpolation makes it vanish for all
lower unitriangular \(\gamma\). The lower-unitriangular orbit spans
\(V_{\nu}\): on the open lower-times-upper decomposition of an
invertible matrix, its upper factor sends \(p_{\nu}\) to a scalar
multiple of itself, and polynomial vanishing extends from that open set
to every invertible matrix. This last argument uses the definition of
\(V_{\nu}\), not a supplied orbit basis.

The grid therefore contains a basis \(w_{1},\ldots ,w_{d_{\nu}}\).
Acquire the lexicographically first one by rational elimination on its
semistandard coordinates, which are the coordinates in the \(y_{Q}\)
basis. Let \(Y\) be the matrix of these columns. A flag Gram entry is
computed by

\begin{align*}
 & T(w_{i},w_{j})=\prod _{b} \det (h(\gamma _{i} e_{a},\gamma _{j} e_{c}))_{a,c\le c_{b}}. \tag{9}
\end{align*}

This is a product of \(l\) determinants of order at most \(\delta\),
with entries in \(E\). Compute the same entries for the standard Gram
\(H=I\) as well. The required Gram in the \(y_{Q}\) basis is
\(Y^{-t}(T(w_{i},w_{j}))Y^{-1}\). Thus its actual normalization is
recovered without ever storing a tensor with \(\delta ^{l}\)
coordinates. Ideal products (6) are computed by HNF multiplication;
intermediate exponent sums are at most \(\delta  l\), so their
denominators and HNF norms have polynomial \(\delta ,l,\beta\) bit
lengths.

For any ambient coordinate \(x_{A}\), compute its values on \(w_{i}\) by
the same minor products. The row \((x_{A}(w_{i}))Y^{-1}\) is its exact
functional in compact coordinates. Hence a later algorithm can request
particular non-semistandard ambient coordinates without expanding the
ambient tensor space.

There is a stronger bound for rectangular shapes \(\nu =m \omega _{g}\),
with \(0<g<\delta\) and \(m\ge \delta ^{2}\). Column operations on the
first \(g\) columns reduce each lower-unipotent flag to one of the form
\(\gamma =I+\sum _{a\le g<b} u_{ba} E_{ba}\). A grid \(u_{ba}\) in
\(\{0,\ldots ,m\}\) suffices, with \((m+1)^{g(\delta -g)}\) points. By
(5),

\begin{align*}
 & d_{m,g}=\prod _{a\le g<b}(1+m/(b-a)) \\
 & \ge (1+m/(\delta -1))^{g(\delta -g)}. \tag{10}
\end{align*}

Since \((1+m/(\delta -1))^{2}\ge m+1\), the grid size is at most
\(d_{m,g}^{2}\). Also \(d_{m,g}\ge 2^{\delta}\) and both \(\delta\) and
\(m\) are at most \(d_{m,g}\). Thus the complete encoding in this
rectangular case costs \((d_{m,g} \beta )^{C}\) with an absolute
exponent \(C\). This output-sensitive statement is what the certificate
verifier needs.

\section{6. Explicit compact maps, projections and recovery of a flag
section}\label{explicit-compact-maps-projections-and-recovery-of-a-flag-section}

For a written \(\gamma\) in \(\operatorname{GL}_{\delta}(\mathbb Q)\),
compute its action on \(V_{\nu}\) by evaluating
\((\gamma  \gamma _{i})p_{\nu}\) on semistandard coordinates and
multiplying by \(Y^{-1}\). Its arithmetic cost is polynomial in the
compact dimension and \(\gamma\)'s bit length. Products of forms are
equally concrete: on \(w_{i},w_{j}\) evaluate each factor form at
\(\gamma _{i} p_{\mu}\) and \(\gamma _{j} p_{\mu}\), multiply those
values, then change basis by \(Y\). In particular one computes the
restriction of \(\bigotimes _{i} \wedge ^{c_{i}} H\) to \(L_{\nu}\), and
restrictions of products of forms on \(L_{\mu}\) to \(L_{\sum  \mu}\),
by this procedure. Their integrality follows from the actual lattice
inclusion proved below, not from field coordinates alone.

Spaces of equivariant maps also reduce to explicit rational linear
systems. For a domain \(V_{\nu}\), or \(V_{\nu}\otimes V_{\nu'}\), and
target \(V_{\lambda}\) of the same total polynomial degree, write an
unknown compact matrix \(A\) and impose
\(A\rho _{D}(I+E_{ab})=\rho _{T}(I+E_{ab})A\) for every \(a\ne b\).
Commutation with each integer transvection implies commutation with all
its integer powers; polynomial dependence then gives commutation with
every rational parameter. These transvections generate
\(\operatorname{SL}_{\delta}\), and the equal total degree gives the
same action of scalars; over \(\mathbb C\) these together generate
\(\operatorname{GL}_{\delta}\). Hence these equations give exactly the
equivariant maps. Unequal total degrees require the zero map. Their
dimensions and matrix sizes are bounded by a power of \(B_{l}\) when all
shapes have at most a fixed multiple of \(l\) columns. Additional
rational normalization or orthogonality constraints are solved in this
same space when their existence and uniqueness have been proved. This
computes maps, but does not by itself prove the specific
tensor-filtration identities or norm estimates required in the next
chapter.

The standard adjoint is computable from the acquired Gram matrices. It
is equivariant: the transpose of the tensor action of \(\gamma\) is the
tensor action of \(\gamma ^{t}\), and invariance under all such matrices
preserves both a subrepresentation and its orthogonal complement.
Changing the basis of \(U\) to be \(h_{v}\)-orthonormal transports every
induced metric and every equivariant map together. Consequently an
equivariant map's norm is the same at every place and equals its norm in
the standard metric. Any rational upper bound needed for that norm is
verified by a rational positive-semidefinite comparison of its acquired
matrices.

A rational weight-preserving filtration has actual integral splitting
projections. In the standard tensor-product lattice, split the compact
integer basis by weights \(\sigma\). Intersect each rational filtered
subspace with that free abelian weight lattice by HNF. Nested saturated
subgroups admit a common adapted integer basis, obtained by Smith/HNF
operations. Projection onto an initial segment in that basis is
integral, though generally not orthogonal. On \(U\) the same weight
block is multiplied by the single ideal \(a^{\sigma}\). Therefore these
same integer matrices extend to \(O\)-linear projections preserving the
actual weighted lattice. The rational, weight-preserving hypothesis is
necessary for this argument; arbitrary orthogonal projections need not
preserve the actual coefficient ideals.

There is also a root-free reader for a promised pure flag power. Suppose
a written nonzero \(y\) in \(L_{m,g}(U)_{E}\) is promised to be
\(z \xi ^{\otimes  m}\), where \(z\) in \(E\) is nonzero and \(\xi\) is
a nonzero decomposable \(g\)-vector. Search the at most \(2^{\delta}\)
subsets \(S_{0}\) of size \(g\) for a nonzero coordinate of \(y\) at
\((S_{0},\ldots ,S_{0})\). For every \(g\)-subset \(S\), query the
coordinate at \((S_{0},\ldots ,S_{0},S)\). Their ratio to the diagonal
coordinate is \(\xi _{S}/\xi _{S_{0}}\). Thus one recovers \(\xi\) up to
a scalar without extracting an \(m\)-th root. Solve the \(E\)-linear
equations \(x \wedge  \xi =0\) and intersect their solution space with
the actual \(U\). Its dimension is \(g\) for a genuine flag power. False
inputs are rejected by checking that dimension, constructing a wedge of
a basis, and comparing every compact coordinate of its \(m\)-th power
with \(y\) up to the recovered scalar. The number of queried
coordinates, all arithmetic and the final HNF are within
\((B_{l} \beta )^{C}\). This recovers an original saturated section only
after the preceding algorithm actually supplies a flag power; existence
of such a power is not assumed as an acquisition routine.

\section{7. Why an integral form certifies a slope
bound}\label{why-an-integral-form-certifies-a-slope-bound}

An integral form \(\phi\) on an \(O\)-lattice \(M\) is a symmetric
\(E\)-bilinear form with \(\phi (M,M) \subset  O\) which is positive
definite at every real place. Integrality means the literal matrix
conditions \(\phi (e_{i},e_{j})\) in \((a_{i} a_{j})^{-1}\). These are
decidable by the acquired ideal bases.

For every nonzero sublattice \(Y\) and the metric
\(\phi , \operatorname{deg}_{\phi} Y\le 0\). In a pseudo-basis
\(Y=\bigoplus _{i} b_{i} f_{i}\), the determinant belongs to
\((\prod _{i} b_{i})^{-2}\). Therefore
\((\prod _{i} b_{i})^{2} \det (\phi (f_{i},f_{j}))\) is a nonzero
integral ideal. Its norm is at least one; formula (2) gives the claimed
sign. If \(\phi _{v}\le \exp (\Omega _{v}) h_{v}\) on \(Y_{v}\),
comparison of the determinants gives

\begin{align*}
 & 2 \mu _{h}(Y) \le  \operatorname{mean}_{v} \Omega _{v}. \tag{11}
\end{align*}

Tensor products, exterior powers and restrictions of integral forms
remain integral and positive: their values on the generating pure
tensors are products or determinants of values in \(O\), and their real
eigenvalues are products of positive eigenvalues. This is an actual
integrality assertion on the groups in question, not just on their
rational spans.

For any chain of saturated sections \(W_{g}\) of \(U\), one for each
\(g\) with \(a_{g}>0\), the tensor line
\(\bigotimes _{g} (\wedge ^{g} W_{g})^{\otimes  a_{g}}\) is a saturated
rank-one submodule of \(L_{\nu}(U)\). An adapted pseudo-basis of \(U\)
makes it a direct summand of the ambient \(T_{\nu}(U)\); it is spanned
by a flag vector, so it lies in \(L_{\nu}\). Its degree is
\(\sum _{g} a_{g} \operatorname{deg} W_{g}\) by (2). If \(\phi\) on
\(L_{\nu}\) has \(\phi _{v}(p,\overline{p})\le \exp (\Omega _{v})\) for
every unit flag vector \(p\), (11) on this line yields

\begin{align*}
 & 2 \sum _{g} a_{g} \operatorname{deg} W_{g} \le  \operatorname{mean}_{v} \Omega _{v}. \tag{12}
\end{align*}

Only real unit flag vectors are needed for this inference; a bound on
complex unit flags is a stronger convenient condition. In particular,
for \(\nu =m \omega _{g}\), a global operator bound
\(\phi \le c T \implies  \operatorname{deg} W\le \log (c)/(2m)\) for
every saturated rank-\(g\) \(W\).

The lattice inclusion
\(L_{\nu +\nu '}(U) \subset  L_{\nu}(U)\otimes L_{\nu'}(U)\) used
earlier is saturated. Both latter lattices are saturated direct summands
of their ambient tensor modules. A flag of the sum shape is the product
of the two flags from the same basis, so its span lies in the product of
their spans. Intersecting with the ambient tensor module proves the
stated inclusion and saturation. Its metric is exactly the restricted
product metric. This also proves the claimed integrality of restricted
product forms in Section 6.

\section{8. A fully explicit certificate and its finite
verifier}\label{a-fully-explicit-certificate-and-its-finite-verifier}

Assume \(\delta \ge 2\); native rank one has only the endpoint polygon
and needs no certificate forms. Let \(W\) be a finite list of saturated
sections of \(U\) containing 0 and \(U\), and let rational
\(0<\eta \le 1\) be written. An exponent \(m\) and positive integral
forms \(\phi _{g}\) on \(L_{m,g}(U), 0<g<\delta\), constitute a
certificate with tolerance \(\eta\) if

\begin{align*}
 & \phi _{g} \le  \exp (2m(p_{W}(g)+\eta )) T_{m,g} \tag{13}
\end{align*}

at every real place. By \((12), d_{U}(g)\le p_{W}(g)+\eta\) at every
intermediate integer \(g\). The right side is concave; its endpoints
also bound \(d_{U}\). Thus

\begin{align*}
 & p_{W} \le  p_{U} \le  p_{W}+\eta . \tag{14}
\end{align*}

Here is a finite deterministic verifier, including its deliberate slack.
It accepts only certificates satisfying (13), and accepts every
certificate satisfying the stronger bound with \(3\eta /4\) in place of
\(\eta\), provided \(m\ge \delta ^{2}\).

First reject \(m<\delta ^{2}\), malformed field matrices, dependent
field bases, missing endpoints, or matrices of the wrong dimensions.
Saturated sections are interpreted or checked as their exact
intersections with \(U\). Compute the integer \(d_{m,g}\) from (5)
before attempting to construct \(L_{m,g}\). If a claimed matrix lacks
\(d_{m,g}\) rows and columns, reject immediately. For an input that
passes this check, \(d_{m,g}\) and \(m\) are bounded by the written
input length; by (10), the actual lattice and metric are computed in
time polynomial in that length. Thus a binary-written enormous \(m\)
with a short malformed matrix does not trigger an enormous construction.

For each \(W\) compute the positive rational

\begin{align*}
 & r_{W}=\exp (-2N \operatorname{deg} W) \\
 & =\operatorname{Norm}(\prod _{i} b_{i})^{2} \operatorname{Norm}(\det (h(f_{i},f_{j}))). \tag{15}
\end{align*}

Comparisons of slopes of hull segments use only products of powers of
these rationals, with integer exponents bounded by a polynomial in
\(\delta\); this determines \(p_{W}\) exactly as a piecewise-linear
expression in the numbers \(\log r_W\). No floating decision about a
close pair of slopes is made.

Between consecutive hull vertices \(W_{1},W_{2}\) the value \(p_{W}(g)\)
is \(q_{1} \operatorname{deg} W_{1}+q_{2} \operatorname{deg} W_{2}\)
with nonnegative rational \(q_{i}\) summing to one and denominators at
most \(\delta\). Approximate \(2m(p_{W}(g)+7\eta /8)\) by a rational
\(y\) within \(m \eta /16\), and choose positive rational \(c_{g}\) with
\(\lvert\log c_{g}-y\rvert\le m \eta /16\). Rational logarithm and
exponential approximations with these errors take polynomial bit time in
the complete input: only \(O(\log  m+\log (1/\eta ))\) additional
precision bits are needed, while the magnitude of the logarithms is
bounded by the written rational heights. Their combined error is at most
\(m \eta /8\), so

\begin{align*}
 & 2m(p_{W}(g)+3\eta /4) \le  \log  c_{g} \\
 & \le 2m(p_{W}(g)+\eta ). \tag{16}
\end{align*}

Finally check exactly that every \(\phi _{g}\) is symmetric,
\(O\)-valued and positive definite, and that \(c_{g} T_{m,g}-\phi _{g}\)
is positive semidefinite at every place. A field matrix \(F\) is
positive semidefinite or definite at every place exactly when the
rational matrix \(\operatorname{tr}(F)\) in the \(\theta\)-coordinate
basis has that property: under the real embedding isomorphism it is the
direct sum of \(F_{v}/N\). Rational symmetric elimination therefore
decides these tests, without approximate eigenvalue comparisons.
Integrality is checked by the inverse ideals described above. Equations
(12) and (16) prove soundness, and the left inequality of (16) proves
the stated completeness with slack. No search for a certificate is
hidden in this verifier.

\section{9. Majorized forms: the exact interface to randomized
rounding}\label{majorized-forms-the-exact-interface-to-randomized-rounding}

For later use, let \(P_{v}\) be the complex unit flag vectors in
\(L_{\nu}(U)_{v}\). They span its complexification. A majorized form is
an actual integral form \(\phi\) together with a positive metric \(G\)
over \(E\) and a rational \(s>0\) such that

\begin{align*}
 & \operatorname{Tr}(G_{v}^{-1} \phi _{v})\le 1, \\
 & G_{v}(p,\overline{p})\le s \text{ for all } p \in  P_{v}. \tag{17}
\end{align*}

The trace bound implies \(\phi \le G\), by the largest-eigenvalue bound.
Thus (12) applies with \(\log s\) even though \(G\) may be large on
nonflag vectors. It is invalid to replace the trace condition by
\(\phi \le G\), or to infer the full operator inequality \(G\le sT\)
merely from the flag bound.

The correct operator conversion includes the dimension \(d_{\nu}\).
After an \(h_{v}\)-orthonormal change of basis, the complex unit flags
form the orbit of \(p_{\nu}\) under \(U(1)\times U(\delta)\). Average
the rank-one operators \(p p^{*}\) over that compact group with its
invariant probability measure. The average commutes with its irreducible
representation, so is scalar by Schur's lemma; its trace is one, hence
it is \(I/d_{\nu}\). This proves

\begin{align*}
 & \operatorname{Tr}(T_{v}^{-1} G_{v})=d_{\nu} \operatorname{mean}_{p} G_{v}(p,\overline{p}) \\
 & \le d_{\nu} s,   \text{ and consequently } G_{v}\le d_{\nu} s T_{v}. \tag{18}
\end{align*}

The elementary complex Schur lemma follows by taking any eigenvalue of a
commuting operator: its nonzero eigenspace is invariant, hence is the
whole irreducible space. The unitary irreducibility here is the precise
use of the representation foundation in Section 3. The average is a
proof device; no Haar-state preparation or numerical group integration
is used by any algorithm.

Majorized forms multiply on an actual saturated product submodule. For
two factors,
\(\operatorname{Tr}((G \otimes  G')^{-1}(\phi  \otimes  \phi '))\) is
the product of the traces, at most one. Restriction to a subspace keeps
only a subset of nonnegative diagonal contributions in a
\(G\otimes G'\)-orthonormal basis. A unit flag of the sum shape is a
product of unit flags, so its \(G\)-value is at most \(ss'\). Therefore
the restricted product is majorized with bound \(ss'\). Conversely, from
an integral form \(\phi \le xT\), any rational \(s\ge x d_{\nu}\) makes
\((\phi ,sT,s)\) majorized. All associated compact matrices are
constructed by Section 6.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/GAUSSIAN_ROUNDING_AND_INTEGRAL_FORMS.md}{Chapter
23} uses these identities to round component majorants to an integral
form.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/IMPROVEMENT_TRIALS_AND_CANONICAL_FORM_ITERATION.md}{Chapter
27} proves the improvement step.

\section{10. Original-height bounds}\label{original-height-bounds}

The arithmetic above has absolute polynomial bit overhead in its actual
matrix dimensions and numerical \(l\). Here are useful uniform height
facts. In \(\theta\)-coordinates, \(|x_{j}|\le 2 \max _{v} |x_{v}|\) and
\(\max _{v} |x_{v}|\le 2N \max _{j} |x_{j}|\). For a rational positive
Gram \(Q\), its least eigenvalue is at least
\(\det  Q/(\operatorname{Tr} Q)^{\operatorname{rank} Q-1}\ge 2^{-\operatorname{poly}(\beta )}\).
An integer rank-\(r\) lattice of coefficient covolume \(d\) has all
maximal minors bounded by \(d\) by Cauchy--Binet; its HNF entries are
bounded by \(r d^{2}\) by Cramer's rule using a nonzero pivot minor.
Combining this with (3) shows that any saturated section of degree at
least \(-A\) has HNF bit length \(\operatorname{poly}(\beta ,A)\). This
bounds actual section outputs, rather than recursively treating an old
output length as a new uncontrolled parameter.

For integral forms of operator norm at most \(Y\ge 1\), their entries at
every embedding are bounded by \(Y\) times the corresponding geometric
means of the input Gram diagonal entries. Their allowed coefficient
ideals have fixed rational denominators computed from \(U\). Thus their
written bit lengths are \(\operatorname{poly}(\beta ,\log  Y)\), with
the compact dimension included. Degrees of all sublattices are bounded
above by \(\operatorname{poly}(\beta )\) using the same least-eigenvalue
argument. Since \(p_{W}\) lies above the chord from 0 to
\(\operatorname{deg} U\) and below that upper bound, its values have
magnitude \(\operatorname{poly}(\beta )\). A certificate (13) therefore
has total size at most \((((1+m)^{\delta ^{2}}) \beta )^{C}\) for an
absolute \(C\). These facts also justify the logarithm/exponential
precision and the finite verification bounds in Section 8.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_PIERI_MAPS_AND_FLAG_POWER_EQUATIONS.md}{Chapter
21} constructs the weak Weyl filtrations and proves their map norms.
Chapters 22--28 use those maps for the tensor-square estimates, sampled
rounding, form improvement and shape iteration. Chapters 29--30 combine
those operations with the rank-two recursion to produce the small forms
in (13).

\section{Sources}\label{sources}

The
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
source} is pinned at anthropics/formal-math commit
487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336. This chapter develops Section
15, Sections 20.1--20.3, Appendix C.1--C.4, Proposition 24.1 and the
operative compact-map constructions in D.1. Section 9 develops the
stated elementary parts of 17.1. The two representation foundations in
Section 3 remain explicitly named.

\chapter{21. Integral Pieri maps, weak Weyl filtrations and equations
for flag
powers}\label{integral-pieri-maps-weak-weyl-filtrations-and-equations-for-flag-powers}

\textbf{WORKING CHAPTER 21 --- 10 December 2026.} This chapter supplies
the next algebraic part of the canonical-filtration construction. It
constructs integral comparison maps, proves their exact norm bounds,
acquires their rational matrices in compact coordinates, and proves the
quadratic equations that recognize powers of exterior products.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/QUANTITATIVE_FLAG_TENSOR_NORMS.md}{Chapter
22} uses these maps to bound tensor-square errors.

The two preceding chapters prove determinant geometry and the sampling
interface, and then construct actual flag lattices and
integral-certificate verification. Here ``actual'' continues to mean the
written arithmetic module with its induced metric. A rational
representation decomposition will not be substituted for an integral
lattice decomposition. The quantum sampling subroutine is not called in
this chapter: the constructions proved here are deterministic exact
arithmetic that later sampling and rounding algorithms will use.

\section{1. Conventions and the representation
foundations}\label{conventions-and-the-representation-foundations}

Let \(E\) be the totally real coefficient field, \(O\) its ring of
integers, and \(U=\bigoplus _{a} a_{a} e_{a}\) an actual \(O\)-lattice
of native rank \(\delta\), with positive definite \(E\)-valued form
\(h\). Fractional ideals, field elements and maps use the encodings of
the preceding chapter. All universal representation maps below are first
defined over \(\mathbb Q\) in the displayed basis
\(e_{1},\ldots ,e_{\delta}\), and then extended to \(E\). At a real
place they carry the exterior and tensor metrics induced by \(h\).

A shape \(\mu =(\mu _{1}\ge \ldots \ge \mu _{\delta}\ge 0)\) has
\(l=\mu _{1}\) columns. Their heights are listed from right to left,
increasingly. Write \(\omega _{g}=(1,\ldots ,1,0,\ldots ,0)\), with
\(g\) ones, and \(\epsilon _{S}=\sum _{a \in  S} \epsilon _{a}\). The
space \(T_{\mu}\) is the tensor product of the exterior powers
corresponding to the columns. Its highest flag tensor is
\(p_{\mu}=\otimes _{i} e_{[c_{i}]}\), of norm one in the standard
metric. Let \(V_{\mu}\) be the span of its
\(\operatorname{GL}_{\delta}\) orbit, and let
\(\operatorname{pr}_{\mu}\) be the orthogonal projection of \(T_{\mu}\)
onto \(V_{\mu}\). The actual lattice is
\(L_{\mu}(U)=T_{\mu}(U) \cap  V_{\mu}(E)\).

For weights of the same total size, \(\sigma \le \mu\) means
\(\sum _{a\le j} \sigma _{a}\le \sum _{a\le j} \mu _{a}\) for every
\(j\). Every weight of \(T_{\mu}\) is at most \(\mu\), and its
weight-\(\mu\) space is the single line \(\mathbb Q p_{\mu}\): in each
exterior factor the first \(c_{i}\) indices maximize every initial
partial sum. In particular \(V_{\mu}\) is the unique constituent of
\(T_{\mu}\) with highest weight \(\mu\).

We use the following precise classical representation foundations. The
irreducible flag representation, its semistandard character and its Weyl
dimension formula were stated in the preceding chapter. We also use
complete reducibility of polynomial \(\operatorname{GL}\)
representations in characteristic zero, the existence of a
highest-weight vector in every nonzero constituent, and Schur's lemma.
Complete reducibility can here be obtained by taking invariant
orthogonal complements for the unitary group and using its Zariski
density. Finally, we use the Littlewood--Richardson multiplicity rule in
the following form: the multiplicity of \(V_{\lambda}\) in
\(V_{\nu}\otimes V_{\nu'}\) is the number of semistandard tableaux \(P\)
of shape \(\nu '\) and weight \(\lambda -\nu\) for which every
right-to-left column prefix \(\nu +\sum _{j\le i} \epsilon _{P_{j}}\) is
a shape. The one-column case is Pieri's rule: \(V_{\mu +\epsilon _{S}}\)
occurs once in \(V_{\mu}\otimes \wedge ^{c}\) when \(|S|=c\) and
\(\mu +\epsilon _{S}\) is a shape. These are representation-theoretic
foundations, not algorithms returning integral bases or small forms. All
integral comparisons, normalizations, operator bounds and matrix
algorithms used below are proved here.

For reference, put

\begin{align*}
 & d_{ab}(\mu )=\mu _{a}-\mu _{b}+b-a, \\
 & n_{\mu}=\dim  V_{\mu}=\prod _{a<b} d_{ab}(\mu )/(b-a), \\
 & D(\mu )=\prod _{a<b} d_{ab}(\mu )=n_{\mu} \prod _{j=1}^{\delta -1} j!. \tag{1}
\end{align*}

There is no assumption that the rational projection
\(\operatorname{pr}_{\mu}\) preserves \(L_{\mu}\) or the ambient
lattice. Its adjoint is nevertheless equivariant. Indeed tensor
representations satisfy \(\rho (g)^{*}=\rho (g^{t})\); taking adjoints
in an intertwining identity and replacing \(g\) by \(g^{t}\) proves that
the adjoint intertwines too. Thus \(AA'^{*}\) is a scalar whenever
\(A,A'\) have the same irreducible target and the same source.
Orthogonality and operator norms of universal equivariant maps are
independent of the real place and of \(h\). An invertible change from an
orthonormal basis to the written basis carries the standard induced
metrics to those of \(h\) and commutes with every equivariant map. This
observation is a proof of metric transport, not a replacement of the
written Gram matrix by a different one.

\section{2. What a weak Weyl filtration asserts
integrally}\label{what-a-weak-weyl-filtration-asserts-integrally}

Exterior multiplication, exterior comultiplication and permutations of
tensor factors are defined over \(\mathbb Z\). Comultiplication sends
\(e_{S}\) to the signed sum over disjoint partitions of \(S\) of the
specified sizes. Tensor products and compositions of these operations,
with an overall sign, will be called elementary natural maps. They carry
the corresponding actual \(O\)-modules into one another, including their
fractional coefficient ideals.

Let \(X=V_{\nu}\otimes V_{\nu'}\) inside \(T=T_{\nu}\otimes T_{\nu'}\).
Suppose a finite ordered set \(A\) indexes shapes \(\lambda _{\alpha}\),
nonzero equivariant maps \(R_{\alpha}:X\to V_{\lambda _{\alpha}}\), and
elementary natural maps \(\pi _{\alpha}:T\to T_{\lambda _{\alpha}}\). A
weak Weyl filtration means that \(x\mapsto (R_{\alpha} x)_{\alpha}\) is
a rational isomorphism and that

\begin{align*}
 & \pi _{\alpha}=R_{\alpha} \text{ on } X_{\le \alpha}, \\
 & X_{\le \alpha}=\bigcap_{\beta >\alpha} \ker  R_{\beta}. \tag{2}
\end{align*}

Let \(B=T(U) \cap  X(E), B_{\le \alpha}=B \cap  X_{\le \alpha}(E)\), and
\(B_{<\alpha}=B_{\le \alpha} \cap  \ker  R_{\alpha}\). These are actual
saturated submodules, and (2) gives an injection

\begin{align*}
 & B_{\le \alpha}/B_{<\alpha} \to  L_{\lambda _{\alpha}}(U). \tag{3}
\end{align*}

Its image has full rank and finite index. It need not be the entire
target lattice. All index information remains in the acquired image of
the actual map. The tensor product of the two actual Weyl lattices
equals \(B\): each Weyl lattice is a saturated direct summand of its
ambient \(O\)-module, so adapted splittings in the two factors prove the
assertion by distributing their tensor product.

Here is a useful criterion, with its integral conclusion included.
Assume that \(R_{\alpha} R_{\beta}^{*}=0\) for \(\alpha \ne \beta\) and
that the common kernel of the \(R_{\alpha}\) is zero. Assume also that
\(\lambda _{\beta}<\lambda _{\alpha}\) in strict dominance implies
\(\alpha <\beta\). Finally assume that
\(\operatorname{pr}_{\lambda _{\alpha}} \pi _{\alpha}-R_{\alpha}\) is a
linear combination of \(R_{\gamma}\) with \(\gamma >\alpha\) and
\(\lambda _{\gamma}=\lambda _{\alpha}\). Then (2) holds.

To prove this, Schur's lemma gives
\(R_{\alpha} R_{\alpha}^{*}=\Pi _{\alpha} I\) with \(\Pi _{\alpha}>0\).
The spaces \(I_{\alpha}=\operatorname{im} R_{\alpha}^{*}\) are mutually
orthogonal, span \(X\) by the common-kernel hypothesis, and
\(R_{\alpha}\) maps \(I_{\alpha}\) onto its target, multiplying norms by
\(\sqrt{\Pi _{\alpha}}\). It vanishes on all the other \(I_{\beta}\).
Consequently \(X_{\le \alpha}=\bigoplus _{\beta \le \alpha} I_{\beta}\)
and the decomposition in (2) is an isomorphism.

For integrality fix \(\beta \le \alpha\). The last hypothesis gives
\(\operatorname{pr}_{\lambda _{\alpha}} \pi _{\alpha}=R_{\alpha}\) on
\(I_{\beta}\). If \(\pi _{\alpha}(I_{\beta})\) is nonzero, it is an
irreducible representation with highest weight \(\lambda _{\beta}\)
inside \(T_{\lambda _{\alpha}}\), so
\(\lambda _{\beta}\le \lambda _{\alpha}\). A strict inequality would
force \(\alpha <\beta\), contrary to the choice of \(\beta\). Equality
therefore holds. There is only one copy of \(V_{\lambda _{\alpha}}\) in
\(T_{\lambda _{\alpha}}\), by the highest-weight-line observation in
Section 1. Thus \(\pi _{\alpha}(I_{\beta})\) is already in that copy and
\(\pi _{\alpha}=R_{\alpha}\) on \(I_{\beta}\). Summing proves (2) and
then (3). The same orthogonal decomposition and the same numbers
\(\Pi _{\alpha}\) work at every place.

This is weaker than an integral direct-sum decomposition into Weyl
modules, and precisely strong enough for later successive rounding. It
has not rounded any form or acquired any certificate.

\section{3. An explicit integral Pieri
map}\label{an-explicit-integral-pieri-map}

Fix a shape \(\mu\) and a \(c\)-element subset \(S\) of
\(\{1,\ldots ,\delta \}\) such that \(\mu '=\mu +\epsilon _{S}\) is a
shape. For \(1\le i\le \mu _{1}+1\) put
\(h_{i}=\#\{a:\mu _{a}\ge i\}, s_{i}=\#\{a \in  S:\mu _{a}=i-1\}\), and
\(h_{0}=\delta\). The indices in \(S\) with \(\mu _{a}=i-1\) must be the
first \(s_{i}\) indices in the interval \(h_{i}+1,\ldots ,h_{i-1}\),
because \(\mu '\) is decreasing. The column heights of \(\mu '\) are
therefore \(h_{i}+s_{i}\), with zero exterior factors interpreted as the
coefficient field.

Comultiply \(\wedge ^{c}\) into \(\otimes _{i} \wedge ^{s_{i}}\), and
wedge its \(i\)-th output into the \(\wedge ^{h_{i}}\) factor of
\(T_{\mu}\). Permute factors to the right-to-left column convention.
This constructs an elementary natural map
\(\pi _{\mu ,S}:T_{\mu}\otimes \wedge ^{c} \to  T_{\mu'}\). Choose its
overall sign so that

\begin{align*}
 & \pi _{\mu ,S}(p_{\mu} \otimes  e_{S})=p_{\mu'}, \\
 & W_{\mu ,S}=\operatorname{pr}_{\mu'} \pi _{\mu ,S}|_{V_{\mu} \otimes  \wedge ^{c}}. \tag{4}
\end{align*}

The normalization is possible with coefficient exactly one. In the
comultiplication of \(e_{S}\), a nonzero resulting tensor has weight
\(\mu '\). The only ambient tensor of that weight is \(p_{\mu'}\), up to
sign, and it occurs only for \(S_{i}=\{h_{i}+1,\ldots ,h_{i}+s_{i}\}\).
Thus exactly one term contributes. The integral map \(\pi\), rather than
an arbitrary rescaled intertwiner, fixes the normalization in (4).

We now prove the exact operator norm:

\begin{align*}
 & W_{\mu ,S} W_{\mu ,S}^{*}=\Pi _{S}(\mu ) I, \\
 & \Pi _{S}(\mu )=\prod _{a<b, a \notin  S, b \in  S} d_{ab}(\mu )/(d_{ab}(\mu )-1). \tag{5}
\end{align*}

Every denominator in (5) is positive. If \(a<b\), \(a\notin S\) and
\(b\) in \(S\), the shape condition implies \(\mu _{a}>\mu _{b}\), hence
\(d_{ab}(\mu )\ge b-a+1\).

By the multiplicity-one part of Pieri's rule, choose an isometric
equivariant embedding \(\Phi :V_{\mu'}\to V_{\mu}\otimes \wedge ^{c}\)
and write \(W=x \Phi ^{*}\). If \(w=\Phi (p_{\mu'})\), normalization (4)
gives \(1=x\langle p_{\mu}\otimes e_{S},w\rangle\). Set
\(\kappa (\mu ,S)=\lvert\langle p_{\mu}\otimes e_{S},w\rangle\rvert^{2}\).
We must prove \(\kappa =1/\Pi _{S}\). The proof is induction on
\(\max  S\), simultaneously in \(\mu\) and \(\delta\); the empty set
gives both quantities one.

First reduce to \(\delta =\max  S=i_{0}\). Let \(V^{-}\) be the span of
\(p_{\mu}\) under \(\operatorname{GL}_{i_{0}}\) acting on the first
\(i_{0}\) coordinates. Wedging the fixed remaining indices into exterior
factors of height greater than \(i_{0}\) identifies it isometrically
with the flag representation of shape
\((\mu _{1},\ldots ,\mu _{i_{0}})\). A highest-weight vector for this
smaller Pieri summand is also highest weight for
\(\operatorname{GL}_{\delta}\). Indeed the raising matrix \(E_{ab}\)
with \(b>i_{0}\) annihilates \(\wedge ^{c}\) of the first \(i_{0}\)
coordinates. For a weight \(\sigma\) of \(V^{-}\) and \(j\ge i_{0}\),
the first \(j\) coordinates of \(\sigma\) and \(\mu\) have the same sum.
With \(j=\max (a,i_{0})<b\), the weight
\(\sigma +\epsilon _{a}-\epsilon _{b}\) would violate dominance by
\(\mu\), so \(E_{ab}\) annihilates \(V^{-}\) as well. The smaller and
larger normalized highest vectors agree up to sign. Both \(\kappa\) and
the product \(\Pi\) have consequently reduced to the smaller dimension.

We may now assume \(\delta\) in \(S\). Let \(S^{c}\) be its complement
and write \(\Phi (y)=\sum _{A} \Phi _{A}(y)\otimes e_{A}\). Compose
\(\Phi\otimes 1\) with exterior multiplication to obtain

\begin{align*}
 & \Psi :V_{\mu'} \otimes  \wedge ^{\delta -c} \to  V_{\mu} \otimes  \wedge ^{\delta}.
\end{align*}

Its target is irreducible of shape \(\mu +\omega _{\delta}\). Its scalar
\(\Psi  \Psi ^{*}\) has trace
\(\sum _{A} \operatorname{Tr}(\Phi _{A} \Phi _{A}^{*})=\operatorname{Tr}(\Phi ^{*}\Phi )=n_{\mu'}\).
Therefore \(\Psi  \Psi ^{*}=(n_{\mu'}/n_{\mu})I\). The vector
\(\Psi ^{*}(p_{\mu} \otimes  e_{[\delta ]})\) is highest weight of shape
\(\mu +\omega _{\delta}=\mu '+\epsilon _{S^{c}}\), has norm squared
\(n_{\mu'}/n_{\mu}\), and its coefficient at
\(p_{\mu'}\otimes e_{S^{c}}\) equals, up to sign, the coefficient
defining \(\kappa (\mu ,S)\). Hence

\begin{align*}
 & \kappa (\mu ,S)=\kappa (\mu ',S^{c}) n_{\mu'}/n_{\mu}. \tag{6}
\end{align*}

The complement has maximum less than \(\delta\), so induction applies.
If \(a\in S,b\notin S\) then \(d_{ab}(\mu ')=d_{ab}(\mu )+1\); in the
opposite membership case it is \(d_{ab}(\mu )-1\). Formula (1) gives

\begin{align*}
 & n_{\mu'}/n_{\mu}=\prod _{a<b,a \in  S,b \notin  S}(d_{ab}+1)/d_{ab} \\
 & \mathbin{\cdot}\prod _{a<b,a \notin  S,b \in  S}(d_{ab}-1)/d_{ab}.
\end{align*}

The first product cancels the induction formula for
\(\kappa (\mu ',S^{c})\). Equation (6) leaves the reciprocal of (5),
completing the proof. No isometric embedding \(\Phi\) has to be
computed: it was used only in the proof of the rational scalar (5).

\section{4. Why compositions do not accumulate an uncontrolled
norm}\label{why-compositions-do-not-accumulate-an-uncontrolled-norm}

A semistandard tableau \(P\) of shape \(\nu '\) has right-to-left
columns \(P_{1},\ldots ,P_{l}\) of heights
\(c_{1}\le \ldots \le c_{l}\). It is \(\nu\)-dominant if
\(\nu ^{i}=\nu +\sum _{j\le i} \epsilon _{P_{j}}\) is a shape for every
\(i\). Put \(\Pi (P)=\prod _{i} \Pi _{P_{i}}(\nu ^{i-1})\). Then

\begin{align*}
 & \Pi (P)\le D(\nu ), \\
 & \log  \Pi (P)\le (1+\log  \delta ) \sum _{i} \min (c_{i},\delta -c_{i}). \tag{7}
\end{align*}

Here is the telescoping argument, including the comparison that makes it
work. Put \(d_{a}(\mu )=\prod _{b>a} d_{ab}(\mu )\) and
\(\Psi _{S}(\mu )=\prod _{a \notin  S} d_{a}(\mu )\). The numbers
\(d_{a}\) decrease with a and are at least one. Direct cancellation
shows \(\Pi _{S}(\mu )=\Psi _{S}(\mu )/\Psi _{S}(\mu +\epsilon _{S})\).
If \(S'\) is a column to the left of \(S\) in a semistandard tableau,
its entries are componentwise no larger, and its length is no smaller.
Thus the complement of \(S'\) has fewer elements and its \(j\)-th
element is at least the \(j\)-th element of the complement of \(S\). It
follows that \(\Psi _{S'}(\mu )\le \Psi _{S}(\mu )\).

Insert these inequalities between consecutive terms of the product
defining \(\Pi (P)\). Everything telescopes to at most
\(\Psi _{P_{1}}(\nu )\), which is at most \(D(\nu )\). For the second
bound use \(\log (d/(d-1))\le 1/(d-1)\le 1/(b-a)\) in (5). Summing for a
fixed a or for a fixed \(b\) is at most \(1+\log  \delta\). Summing by
the smaller of the two membership classes gives the stated
\(\min (c_{i},\delta -c_{i})\) bound. Formula (7) is uniform over all
real metrics on \(U\) and does not involve the condition number of its
written Gram.

\section{5. A complete weak Weyl filtration of a tensor
product}\label{a-complete-weak-weyl-filtration-of-a-tensor-product}

Let \(A(\nu ,\nu ')\) be the \(\nu\)-dominant semistandard tableaux of
shape \(\nu '\), and \(\lambda(P)=\nu+\operatorname{weight}(P)\). Order
these labels by decreasing lexicographic \(\lambda\); for equal
\(\lambda\), use decreasing right-to-left column lexicographic order on
tableaux. Within tableaux of a fixed weight write \(Q<P\) if, at the
first differing column, \(\epsilon _{Q_{i}}\) is lexicographically
smaller than \(\epsilon _{P_{i}}\). This latter order refines the
prefix-dominance order.

For \(P\) compose the elementary maps \(\pi _{\nu ^{i-1},P_{i}}\),
leaving the remaining columns untouched, to get
\(\pi _{P}:T_{\nu}\otimes T_{\nu'}\to T_{\lambda}\). Put
\(\widetilde{R}_{P}=\operatorname{pr}_{\lambda} \pi _{P}\) on
\(X=V_{\nu}\otimes V_{\nu'}\). Let
\(M_{\lambda}=\operatorname{Hom}_{\operatorname{GL}}(X,V_{\lambda})\).
Its positive inner product is defined by
\(AA'^{*}=\langle A,A'\rangle I\), equivalently
\(\langle A,A'\rangle= \operatorname{Tr}(AA'^{*})/\dim  V_{\lambda}\).
Define \(\tau _{A}(x)=\langle A(p_{\nu}\otimes x),p_{\lambda}\rangle\).

The preceding chapter constructed actual semistandard vectors \(b_{Q}\)
with leading ambient term \(e_{Q}\) and only higher prefix-dominance
terms thereafter. For fixed \(P\) let \(M_{<P}\) consist of the
\(A\in M_{\lambda}\) such that \(\tau _{A}(b_{Q})=0\) for all
semistandard \(Q\ge P\) of weight \(\lambda -\nu\). Define \(R_{P}\) to
be the component of \(\widetilde{R}_{P}\) orthogonal to \(M_{<P}\). This
is rational orthogonal projection in a written finite-dimensional
\(\operatorname{Hom}\) space, not an assumption that an integral
orthogonal projection exists.

We prove the triangular assertions that identify this map and its norm.
Let \(W\) be the restriction to \(X\) of the composition of the
normalized Pieri maps \(W_{\nu ^{i-1},P_{i}}\), acting first on
\(V_{\nu}\otimes T_{\nu'}\). For \(A\) equal either to \(W\) or to
\(\widetilde{R}_{P}\),

\begin{align*}
 & \tau _{A}(b_{P})=1, \text{ and } \tau _{A}(b_{Q})=0 \text{ unless } Q\le P. \tag{8}
\end{align*}

To see this first use an ambient column tensor \(e_{Q}\). After \(i\)
steps its processed part has weight
\(\nu +\sum _{j\le i} \epsilon _{Q_{j}}\), inside \(T_{\nu ^{i}}\). It
is zero unless that weight is at most \(\nu ^{i}\). At \(Q=P\) every
processed leading flag maps to the next leading flag with coefficient
one by (4). The triangular expansion of \(b_{Q}\), and the fact that
column lexicographic order refines prefix dominance, then prove (8).

For the \(\nu\)-dominant tableaux of weight \(\lambda -\nu\), the matrix
\(\tau _{\widetilde{R}_{P}}(b_{Q})\) is unitriangular. These maps are
independent. The stated Littlewood--Richardson multiplicity formula says
that their number is \(\dim  M_{\lambda}\), so they form its entire
basis. Moreover those with \(P'<P\) span \(M_{<P}\): for the reverse
inclusion, in a nonzero sum of \(\widetilde{R}_{P'}\) take the largest
label with nonzero coefficient and evaluate at its \(b_{P'}\); equation
(8) detects exactly that coefficient. It follows that \(R_{P}\) is the
unique map satisfying

\begin{align*}
 & R_{P} \perp M_{<P}, \\
 & \tau _{R_{P}}(b_{P})=1, \text{ and } \tau _{R_{P}}(b_{Q})=0 \text{ for } Q>P. \tag{9}
\end{align*}

Both \(W\) and \(\widetilde{R}_{P}\) have the evaluations in (8), so
their difference belongs to \(M_{<P}\). Thus \(R_{P}\) is also the
orthogonal component of \(W\). Before restricting its domain, the
composition of the Pieri maps has operator scalar \(\Pi (P)\): multiply
(5) backwards through the composition. Restricting to
\(V_{\nu}\otimes V_{\nu'}\) inserts an orthogonal projection in the
domain and cannot increase that scalar. Therefore

\begin{align*}
 & R_{P} R_{P}^{*}=\Pi _{P} I,     0<\Pi _{P}\le \Pi (P)\le D(\nu ). \tag{10}
\end{align*}

Gram--Schmidt in the \(\operatorname{Hom}\) basis makes the \(R_{P}\)
nonzero and mutually orthogonal for equal \(\lambda\); distinct
irreducible targets are automatically orthogonal. Their common kernel is
zero, since a nonzero constituent of that kernel would admit a map to
its irreducible target, whereas the constructed maps form every
\(\operatorname{Hom}\) space. The required dominance ordering in Section
2 follows from decreasing lexicographic \(\lambda\). Finally
\(\widetilde{R}_{P}-R_{P}\) is a combination of the earlier tableaux
\(P'<P\) for the same \(\lambda\), which are later in the ordered label
set \(A\). The criterion of Section 2 now proves the weak Weyl
filtration, including its actual integral quotient maps (3).

There are at most \(\dim  V_{\nu'}\) labels, because they are
semistandard tableaux of that shape. Each \(\lambda \le \nu +\nu '\), so
\(\lambda _{1}\le \nu _{1}+\nu '_{1}\). Equations (7) and (10) are the
promised uniform bounds. They do not assert that \(\dim  V_{\nu}\) alone
bounds every \(\Pi _{P}\): the factor \(\prod _{j<\delta} j!\) in
\(D(\nu )\) has been retained.

\section{6. Rectangular tensor squares: explicit labels and
maps}\label{rectangular-tensor-squares-explicit-labels-and-maps}

Fix \(0<g<\delta\) and \(m\ge 1\). Put \(V_{m}=V_{m \omega _{g}}\), and
\(r_{0}=\min (g,\delta -g)\). The labels are partitions \(\alpha\) with
at most \(r_{0}\) parts and \(\alpha _{1}\le m\). If
\(c_{1}\ge c_{2}\ge\cdots\) are their column lengths, pad this sequence
with zeros to length \(m\). Set

\begin{align*}
 & \nu (\alpha )=\sum _{i=1}^{m} (\omega _{g-c_{i}}+\omega _{g+c_{i}}). \tag{11}
\end{align*}

In coordinates this is
\((2m-\alpha _{g},\ldots ,2m-\alpha _{1},\alpha _{1},\ldots ,\alpha _{\delta -g})\),
with missing parts zero. These shapes are distinct. Order the labels by
increasing \(|\alpha |=\sum _{j} \alpha _{j}\), and within equal size by
decreasing lexicographic \(\nu (\alpha )\).

For \(0\le c\le r_{0}\) define an elementary natural map

\begin{align*}
 & \pi _{c}:\wedge ^{g} \otimes  \wedge ^{g} \to  \wedge ^{g-c} \otimes  \wedge ^{g+c}, \\
 & \pi _{c}(\xi  \otimes  \xi ')=(-1)^{c(g-c)} \sum  \xi _{1} \otimes  (\xi _{2} \wedge  \xi '),
\end{align*}

where \(\xi \mapsto \sum  \xi _{1}\otimes \xi _{2}\) is comultiplication
into degrees \(g-c\) and \(c\). Apply \(\pi _{c_{i}}\) to the \(i\)-th
factors of the two copies of \(T_{m \omega _{g}}\), regroup the output
factors, and call the result \(\pi _{\alpha}\). Put
\(R_{\alpha}=\operatorname{pr}_{\nu (\alpha )} \pi _{\alpha}\) on
\(V_{m}\otimes V_{m}\). This definition is not multiplied by an unknown
representation-theoretic scalar.

We will prove that these maps have orthogonal images of their adjoints,
zero common kernel, the integral weak-filtration property, and

\begin{align*}
 & R_{\alpha}(y \otimes  x)=(-1)^{\lvert\alpha\rvert} R_{\alpha}(x \otimes  y).
\end{align*}

The empty partition is the Cartan component: its image is
\(V_{2m \omega _{g}}\), embedded in \(V_{m}\otimes V_{m}\), and
\(R_{\mathrm{empty}}\) is orthogonal projection onto it. These
assertions will follow from an explicit polynomial calculation rather
than an imported rectangular tensor-square decomposition.

\section{7. A chart calculation with its exact
coefficient}\label{a-chart-calculation-with-its-exact-coefficient}

For a matrix \(u\) with rows \(g+1,\ldots ,\delta\) and columns
\(1,\ldots ,g\), put \(\gamma _{u}=I+\sum  u_{ba} E_{ba}\) and
\(\xi (u)=\gamma _{u} e_{[g]}\). Then
\(\gamma _{u} \gamma _{w}=\gamma _{u+w}\). The \(\xi (u)^{m}\) span
\(V_{m}\): their span contains a Zariski-open part of the flag orbit,
hence the whole orbit span. Write \(D_{c}(u)\) for the minor in rows
\(g+1,\ldots ,g+c\) and columns \(g-c+1,\ldots ,g\), with \(D_{0}=1\),
and

\begin{align*}
 & D_{\alpha}(u)=\prod _{i} D_{c_{i}}(u) \\
 & =\prod _{c=1}^{r_{0}} D_{c}(u)^{\alpha _{c}-\alpha _{c+1}}.
\end{align*}

With \(\sigma _{\alpha}=R_{\alpha}^{*} p_{\nu (\alpha )}\), the exact
identity is

\begin{align*}
 & \langle \xi(u)^m\otimes \xi(u')^m,\sigma_{\alpha}\rangle=D_{\alpha}(u'-u). \tag{12}
\end{align*}

Work first over the reals; polynomial identities then extend to any
characteristic-zero field. The left side factors into the pairings of
\(\pi _{c}(\xi (u) \otimes  \xi (u'))\) with
\(e_{[g-c]}\otimes e_{[g+c]}\). Equivariance and \(\gamma _{u}^{t} p=p\)
remove the common \(\gamma _{u}\) and reduce to
\(\pi _{c}(e_{[g]} \otimes  \xi (w)), w=u'-u\). In comultiplying
\(e_{[g]}\), only the term \(e_{[g-c]}\otimes e_{g-c+1,\ldots ,g}\)
contributes to this coordinate. The wedge with \(\xi (w)\) contributes
\((-1)^{c(g-c)} D_{c}(w)\), canceling the sign in \(\pi _{c}\). Each
factor is exactly \(D_{c}(w)\); their product proves (12), including all
repeated column lengths. In particular \(\sigma _{\alpha}\) is nonzero.

We next prove that every highest-weight vector of \(V_{m}\otimes V_{m}\)
is a scalar multiple of one of these \(\sigma _{\alpha}\). Complexify
the standard real bilinear pairing for the following polynomial
argument. A highest-weight vector \(\sigma\) determines

\begin{align*}
 & Q(u,u')=\langle \xi(u)^m\otimes \xi(u')^m,\sigma\rangle,
\end{align*}

a polynomial of degree at most \(m\) in each individual matrix entry. It
is nonzero because the chart tensors span. The transpose of a lower
unitriangular matrix fixes \(\sigma\). The matrices \(\gamma _{w}\)
therefore give \(Q(u+w,u'+w)=Q(u,u')\), so \(Q=Q_{0}(u'-u)\).

For a block diagonal matrix
\(\gamma =\operatorname{diag}(\gamma _{1},\gamma _{2})\), of block sizes
\(g\) and \(\delta -g\), one has
\(\gamma  \xi (u)=\det (\gamma _{1}) \xi (\gamma _{2} u \gamma _{1}^{-1})\).
Lower unitriangular blocks show that \(Q_{0}\) is unchanged by adding a
multiple of a row to a later row or a multiple of a column to an earlier
column. Diagonal blocks multiply \(Q_{0}\) by a character. The minors
\(D_{c}\) are unchanged by those row and column operations.

On the open set where every \(D_{c}(w)\) is nonzero, elimination with
successive pivots in positions \((g+i,g+1-i)\) reduces \(w\) to a matrix
with nonzero entries \(d_{i}\) in precisely those positions and zeros
elsewhere. To justify the restriction on operations, the first pivot is
in the first row and last column; later-row additions kill entries below
it, and earlier-column additions kill entries to its left. Remove that
row and column and repeat. The nonvanishing of \(D_{i}\) ensures every
pivot is available; rectangular remaining rows or columns are eliminated
by the same allowed operations. On the resulting matrices
\(D_{c}=\operatorname{sign}_{c} \prod _{i\le c} d_{i}\). They form one
diagonal-torus orbit, so the character property gives
\(Q_{0}=x \prod _{i} d_{i}^{a_{i}}\), with integer exponents. Here \(x\)
is not presumed to be one.

Consequently, on a dense open set,

\begin{align*}
 & Q_{0}=\operatorname{sign}\cdot x \prod _{c} D_{c}^{a_{c}-a_{c+1}},    a_{r_{0}+1}=0.
\end{align*}

Each \(D_{c}\) is irreducible, and distinct \(D_{c}\) are nonassociate.
For completeness, a generic \(c\) by \(c\) determinant is irreducible by
induction: view it as a linear polynomial in its last row over the
fraction field of the other rows. Its coefficient minors have greatest
common divisor one, since by induction they are irreducible and no two
are associates; the case \(c=2\) has distinct single-variable
coefficients. Gauss's lemma then makes this nonzero primitive linear
polynomial irreducible over the polynomial ring. Adding unused variables
preserves irreducibility. Thus no exponent above can be negative, since
\(Q_{0}\) is a polynomial. We obtain a partition
\(\alpha =(a_{1},\ldots ,a_{r_{0}})\). Each \(D_{c}\) has degree one in
\(w_{g+1,g}\); the product has degree \(\alpha _{1}\) in this entry
because its product of leading coefficients is nonzero. Hence
\(\alpha _{1}\le m\). By \((12), Q\) and \(\sigma\) are scalar multiples
of \(D_{\alpha}\) and \(\sigma _{\alpha}\). This classification uses the
exact normalization (12) separately from the character argument that
identifies a line.

\section{8. The tensor-square decomposition and actual lattice
filtration}\label{the-tensor-square-decomposition-and-actual-lattice-filtration}

The shapes (11) are distinct, so Schur's lemma gives
\(R_{\alpha} R_{\beta}^{*}=0\) for \(\alpha \ne \beta\). Formula (12)
gives \(R_{\alpha}\ne 0\). The common kernel is a representation. If it
were nonzero, it would contain a highest-weight vector, hence some
\(\sigma _{\alpha}\) by Section 7. But
\(\langle R_{\alpha}\sigma_{\alpha},p_{\nu(\alpha)}\rangle=\Vert \sigma _{\alpha}\Vert ^{2}>0\).
The common kernel is therefore zero.

If \(\nu (\beta )<\nu (\alpha )\) in dominance, its first \(g\)
coordinates have sum
\(2gm-\lvert\beta\rvert\le 2gm-\lvert\alpha\rvert\). Thus
\(|\beta |\ge |\alpha |\), and if equality holds the lexicographic
ordering also puts \(\alpha\) before \(\beta\). The final condition of
the weak-filtration criterion is immediate from
\(R_{\alpha}=\operatorname{pr}_{\nu (\alpha )} \pi _{\alpha}\). Section
2 proves the claimed weak Weyl filtration on the actual lattice
\(L_{m \omega _{g}}(U)\otimes L_{m \omega _{g}}(U)\).

Write \(\Pi _{\alpha}=R_{\alpha} R_{\alpha}^{*}\), a positive rational
scalar. Every bilinear form \(F\) on \(V_{m}\) has the unique
decomposition

\begin{align*}
 & F=\sum _{\alpha} [F]_{\alpha} R_{\alpha}, \\
 & [F]_{\alpha}=F R_{\alpha}^{*}/\Pi _{\alpha}. \tag{13}
\end{align*}

Indeed \(R_{\alpha}^{*}R_{\alpha}/\Pi _{\alpha}\) is the orthogonal
projection onto \(I_{\alpha}\), and these projections sum to the
identity. Swapping the two factors is equivariant. The multiplicity-one
decomposition just proved says it multiplies \(R_{\alpha}\) by a scalar.
Formula (12) evaluates that scalar as \((-1)^{\lvert\alpha\rvert}\)
because \(D_{\alpha}(-w)=(-1)^{\lvert\alpha\rvert} D_{\alpha}(w)\).
Hence \(F\) is symmetric exactly when its odd-\(|\alpha |\) components
vanish.

For the empty partition, \(\pi _{\mathrm{empty}}\) merely permutes
tensor factors. It is orthogonal and fixes every pure flag power
\(\xi ^{2m}\); these span \(V_{2m \omega _{g}}\), which consists of
symmetric tensors. Its composition with projection onto that space is
therefore ordinary projection. This proves the Cartan assertion without
changing its normalization.

These statements supply the exact component maps and integral comparison
maps.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/QUANTITATIVE_FLAG_TENSOR_NORMS.md}{Chapter
22} proves the trace-norm and weighted-error estimates needed for
rounding along the filtration.

\section{9. Quadratic equations for a flag power, with a proof of the
converse}\label{quadratic-equations-for-a-flag-power-with-a-proof-of-the-converse}

Let \(0\ne y\) in \(V_{m}(E)\). Then

\begin{align*}
 & y \otimes  y \in  V_{2m \omega _{g}}(E) \\
 & \iff y=z \xi ^{m} \text{ for } z \in  E^{*}, \\
 & \text{where }\xi\text{ is a nonzero decomposable }g\text{-vector over } E. \tag{14}
\end{align*}

The reverse implication is the definition of the Cartan flag span. For
the forward implication write \(y=\sum _{i} \eta _{i}\otimes z_{i}\),
where \(\eta _{i}\) in \(\wedge ^{g} U_{E}\) are nonzero and the
\(z_{i}\) in \((\wedge ^{g} U_{E})^{\otimes (m-1)}\) are independent.
For \(m=1\) there is one \(z_{i}=1\). Apply \(\pi _{1}\) to the first
exterior factor of each copy of \(y\). This map vanishes on
\(\xi\otimes \xi\) when \(\xi\) is decomposable, hence on every
\(\xi ^{2m}\) and on their span \(V_{2m \omega _{g}}\). Independence of
the \(z_{i}\otimes z_{j}\) gives
\(\pi _{1}(\eta _{i} \otimes  \eta _{j})=0\) for every pair \(i,j\).

Let \(W_{E}\) be the smallest subspace that supports all the
\(\eta _{i}\). It is the span of their contractions into degree one: if
\(\eta \mapsto \sum  \eta _{1}\otimes \eta _{2}\) is comultiplication
into degrees \(g-1\) and 1, take all vectors sum
\(f(\eta _{1}) \eta _{2}\) as \(f\) varies. To prove this, let \(W_{0}\)
be that span. Every linear functional \(\ell\) annihilating \(W_{0}\)
has contraction \(i_{\ell} \eta _{i}=0\), since all its pairings with
degree-\((g-1)\) functionals vanish. Expand in a basis adapted to
\(W_{0}\): contraction by each dual coordinate outside \(W_{0}\) then
says that every coefficient involving that outside coordinate is zero.
Thus \(\eta _{i}\) belongs to \(\wedge ^{g} W_{0}\). Conversely every
supporting subspace contains all the displayed degree-one contractions,
proving minimality. Contracting the first factor of
\(\pi _{1}(\eta _{i} \otimes  \eta _{j})=0\) now gives
\(x \wedge  \eta _{j}=0\) for every \(x\) in \(W_{E}\).

Choose a basis of \(W_{E}\) and extend it to \(U_{E}\). The equation
\(x \wedge  \eta _{j}=0\) for each basis vector \(x\) says that every
nonzero coordinate wedge of \(\eta _{j}\) contains that vector. Thus
\(\eta _{j}\) is divisible by the exterior product of a basis of
\(W_{E}\), so \(\dim  W_{E}\le g\). Since \(\eta _{j}\ne 0\) lies in
\(\wedge ^{g} W_{E}\), the opposite inequality also holds. All
\(\eta _{j}\) therefore lie in the same one-dimensional line
\(\wedge ^{g} W_{E}\). The tensor \(y\) is symmetric in its \(m\)
exterior factors, as every element of \(V_{m}\) is. It lies in this line
in the first factor, hence in every factor; therefore \(y\) belongs to
\((\wedge ^{g} W_{E})^{\otimes  m}\), proving (14).

The arithmetic statement is exact. For \(W=U \cap  W_{E}\), saturation
and an adapted pseudo-basis give

\begin{align*}
 & L_{m \omega _{g}}(U) \cap  E y=(\wedge ^{g} W)^{\otimes  m}. \tag{15}
\end{align*}

This follows by distributing an \(O\)-module complement of \(W\) through
exterior and tensor powers: the pure \(W\) line is a direct summand, so
intersection with its field span returns its actual coefficient ideal.
No saturation of a larger convenient lattice is being substituted.

Together with Section 8, (14) says that all the equations
\(R_{\alpha}(y \otimes  y)=0\) for nonempty \(\alpha\) recognize the
nonzero flag-power cone. Odd components vanish automatically on a
square. A quadratic form vanishes on every flag power precisely when its
Cartan component is zero: the squares of flag powers span
\(V_{2m \omega _{g}}\), so this is both necessary and sufficient. Thus
(13) also identifies the entire degree-two ideal of this cone. It makes
no assertion that a prescribed system has a nonzero solution.

A promised solution can be read without extracting an \(m\)-th root in
\(E\). Choose a nonzero Pluecker coordinate \(\xi _{S_{0}}\). The
ambient coordinates of \(y\) at \((S_{0},\ldots ,S_{0})\) and at
\((S_{0},\ldots ,S_{0},S)\) have ratio \(\xi _{S}/\xi _{S_{0}}\). They
determine \(\xi\) projectively. Then \(W_{E}=\{x:x \wedge  \xi =0\}\),
and \(W=U \cap  W_{E}\) is acquired by exact linear algebra and
saturation. The compact-coordinate method of the preceding chapter
evaluates these ambient coordinates without expanding the full tensor.
One can verify the resulting flag power and all quadratic equations
exactly. This is a reader and a verifier for an already obtained \(y\),
not an algorithm producing \(y\).

\section{10. Compact acquisition of the maps, metrics and lattice
sections}\label{compact-acquisition-of-the-maps-metrics-and-lattice-sections}

We now justify an original-bit bound for the constructions above. Let
\(\beta\) encode the entire field, ideals, basis and Gram of \(U\). Let
\(l\ge 1\) bound the total number of columns of the input shapes; for a
rectangular square one may take \(l=2m\). Set
\(B=(1+l)^{C_{0} \delta ^{2}}\) for a fixed absolute \(C_{0}\). All
relevant dimensions, their fixed powers and \(2^{\delta}\) are bounded
by \(B\) after increasing \(C_{0}\). The algorithms below have time and
output bit size \((B \beta )^{C}\) for an absolute \(C\). This is
polynomial in the original input height, with an exponent independent of
\(\delta\) and \(l\). The dependence on the numerical shape size is
displayed in \(B\); it has not been replaced by a polynomial in
\(\log l\).

The preceding chapter constructs a rational flag-grid basis
\(w_{k}=\gamma _{k} p_{\mu}\), its semistandard coordinate matrix \(Y\)
and its exact Gram. Every coordinate of \(\gamma  p_{\mu}\) is a product
of minors of \(\gamma\). Hence the action of a rational matrix
\(\gamma\) on \(V_{\mu}\) is computed by evaluating
\((\gamma  \gamma _{k})p_{\mu}\) and changing coordinates by \(Y\). The
number of minors, their sizes and their coefficient heights are bounded
polynomially in \(B\) and the written input. Exterior metrics are
likewise products of determinants, and compact Grams are obtained by
conjugating with \(Y^{-1}\). This method never writes all
\(\delta^{\sum\text{column heights}}\) ambient tensor entries.

The tableau labels are enumerated column by column. Every
\(\nu\)-dominant prefix extends to a full tableau by adjoining the
initial columns \([c_{i+1}],\ldots\): these are semistandard and
preserve the shape condition. Thus the number of prefixes at each length
is at most the number of full semistandard tableaux, bounded by
\(\dim  V_{\nu'}\). Each prefix has at most \(2^{\delta}\) next columns
to test. This gives a polynomial-in-\(B\) enumeration, including all
multiplicities rather than guessing a single constituent.

To acquire the \(\operatorname{Hom}\) space \(M_{\lambda}\), compute the
compact representation matrices of \(I+E_{ab}\) for all \(a\ne b\).
Solve the rational linear equations
\(A\rho _{X}(I+E_{ab})=\rho _{\lambda}(I+E_{ab}) A\). These integer
transvections generate a Zariski-dense subgroup of
\(\operatorname{SL}_{\delta}\): their integer powers are dense in each
algebraic one-parameter root subgroup, and those subgroups generate
\(\operatorname{SL}_{\delta}\). Scalars act with the same total degree
on source and target. Thus the solution space is exactly the
\(\operatorname{GL}\)-equivariant \(\operatorname{Hom}\) space. The
\(\operatorname{Hom}\) inner product is the rational formula
\(\operatorname{Tr}(AA'^{*})/\dim  V_{\lambda}\) using the acquired
Grams.

There is no need to expand the elementary maps \(\pi _{P}\) into
exponentially many signed terms. In the actual coordinate basis
\(y_{Q}\) of the preceding chapter, \(b_{Q}-y_{Q}\) is a combination of
\(y_{Q'}\) with \(Q'>Q\). Consequently vanishing of \(\tau _{A}\) on all
\(b_{Q}\) for \(Q\ge P\) is equivalent to vanishing on the corresponding
\(y_{Q}\); after the higher vanishings, the normalization at \(P\) also
agrees. The uniquely defining equations (9), including orthogonality to
the acquired \(M_{<P}\), are therefore a rational linear system in
compact matrices. They acquire the precise normalized \(R_{P}\), with
every denominator retained. Formula (13), or inversion of the stacked
decomposition map, acquires the form-component maps.

For a rectangular square the \(\operatorname{Hom}\) space to
\(V_{\nu (\alpha )}\) is one-dimensional by Sections 7--8. Take \(u\) to
have ones in the positions \((g+i,g+1-i), i\le r_{0}\), and zeros
elsewhere. Its \(D_{\alpha}(u)\) is a known sign. The coefficient at
\(p_{\nu (\alpha )}\) of \(A(p_{m \omega _{g}} \otimes  \xi (u)^{m})\)
must equal that sign, by (12). This single normalization determines
\(R_{\alpha}\) from its \(\operatorname{Hom}\) line. It handles repeated
parts and does not leave an undetermined scalar. There are at most
\((m+1)^{r_0}\) labels.

The saturated lattice sections and their projections are equally
explicit. In the universal \(\mathbb Z\)-lattice
\(L_{\nu}(\mathbb Z^{\delta})\otimes L_{\nu'}(\mathbb Z^{\delta})\), use
the \(y_{Q}\otimes y_{Q'}\) basis and split by total weight \(\sigma\).
The maps above preserve weights. Exact rational kernels and HNF give the
nested saturated sublattices in each weight space; an adapted integer
basis gives projections onto each section along its complement. For the
actual pseudo-basis of \(U\), the entire weight space is multiplied by
the single ideal \(a^{\sigma}=\prod _{a} a_{a}^{\sigma _{a}}\). The same
weight-preserving integer projections therefore extend to \(O\)-linear
projections of the actual \(B\) onto its \(B_{\le \alpha}\). This is why
an arbitrary rational orthogonal projection would not suffice. Images in
(3), their HNF bases and their actual indices can then be computed from
the written map and ideal bases.

Finally, the systems just described have dimensions polynomial in \(B\)
and coefficients of polynomial bit length in \(B\) and \(\beta\).
Clearing denominators and applying determinant bounds to minors proves
polynomial bit bounds for their rational solutions and Gram inverses;
exact rational elimination and HNF have polynomial bit complexity. Ideal
products use exponents at most \(\delta  l\) and written generators, so
their bit lengths have the same bound. These observations charge
\(\operatorname{Hom}\) Gram--Schmidt denominators, original metric
coefficients and actual lattice changes. No bound on the number of bits
of a later sampled or improved form has been assumed here; such a bound
must be proved by the later algorithm that produces it.

\section{11. A small example and the use of the comparison
maps}\label{a-small-example-and-the-use-of-the-comparison-maps}

Take \(\delta =2, g=1\) and \(m=1\). The square \(U_{E}\otimes U_{E}\)
has two labels. The empty label is the symmetric square; \(\alpha =(1)\)
has \(\nu (\alpha )=(1,1)\), and \(\pi _{1}(x \otimes  y)=x \wedge  y\).
The latter has squared operator norm two in the standard metric, since
its adjoint sends \(e_{1} \wedge  e_{2}\) to
\(e_{1}\otimes e_{2}-e_{2}\otimes e_{1}\). On the intersection with the
antisymmetric constituent its image is \(2 \wedge ^{2} U\), whereas on
the full tensor lattice its image is \(\wedge ^{2} U\). The rational
orthogonal decomposition therefore does not decompose the actual tensor
lattice into the two constituent intersections. This illustrates why (3)
uses filtered intersections, rather than inferring lattice images from
orthogonal constituents. For \(g=1,m=2\), condition (14) instead says
that a nonzero symmetric quadratic tensor whose square lies in the
fourth symmetric power is a scalar times a square of a vector; the ratio
reader recovers the line without taking a square root in the coefficient
field.

Chapters 22--24 use the integral comparison maps and their Pieri norms
for the tensor-square estimates of primary Sections 21.2--21.6,
randomized rounding and the square-root step. Chapters 25--28 prove form
improvement and control its sampling and shape errors. Chapters 29--31
combine these bounds with the real-field tower and exactification to
construct Find.

\section{12. Provenance and exact
scope}\label{provenance-and-exact-scope}

This is an original exposition of the operative arguments in Sections
20.4--20.5 and 21.1 of the primary \emph{Quasi-polynomial quantum
algorithms for lattices}, together with the compact-map portion of
Appendix D.1. Section 2 reproves the integral weak-filtration criterion
of Section 20.2. The predecessor constructions of actual Weyl lattices,
compact flag-grid coordinates and saturation are those already proved in
Chapter 20 of this working manuscript. The classical highest-weight and
Littlewood--Richardson facts in Section 1 are expressly named
foundations; no canonical-filtration or quantum algorithm is imported as
a foundation.

The primary is pinned at
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{the
audited source PDF}. The full local readable source used for the proof
audit has SHA-256
\texttt{bf9ab4e6\allowbreak{}27ab14ac\allowbreak{}bbdc19a1\allowbreak{}b67fed12\allowbreak{}251549a4\allowbreak{}df33df71\allowbreak{}af1dbc09\allowbreak{}a6f23729}.
The published predecessor is
\href{https://github.com/sashakolpakov/hooiwagen/blob/05ec3a79475ecc9af5f45c294a538b2261968019/manuscript/advent-2026-working/ACTUAL_FLAG_LATTICES_AND_INTEGRAL_CERTIFICATES.md}{Actual
flag lattices and integral certificates}.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31} gives the completed Find construction.

\chapter{22. Quantitative flag-tensor norms and finite orbit
bounds}\label{quantitative-flag-tensor-norms-and-finite-orbit-bounds}

**WORKING CHAPTER 22 --- 10 December \(2026.*^{*}\) The preceding
chapter constructed the integral comparison maps and the rational
decomposition of a tensor square of flag representations. This chapter
proves the estimates that make that decomposition useful for controlling
bilinear forms: the ranks and singular-value norms of its highest-weight
tensors, finite sets of orbit points that control an entire component,
and uniform bounds for the small-degree components and for a weighted
family of all components.

The constructions remain attached to the actual lattices and metrics.
The finite sets of orbit points below are existence statements used in
estimates; no algorithm enumerating those sets is asserted or needed
here. We acquire the rational component maps and explicit numerical
bounds using the preceding chapter.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/GAUSSIAN_ROUNDING_AND_INTEGRAL_FORMS.md}{Chapter
23} uses these estimates in rounding, and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RANK_ONE_BOOTSTRAP_AND_SHAPE_SQUARE_ROOTS.md}{Chapter
24} proves the square-root step.

\section{1. The objects and the estimates to be
proved}\label{the-objects-and-the-estimates-to-be-proved}

Let \(E\) be the totally real field, \(O\) its ring of integers, and
\(U\) an actual \(O\)-lattice of native rank \(\delta\) with its
positive \(E\)-valued metric, as in the preceding chapters. Fix
\(0<g<\delta\) and \(m\ge 1\). Put

\begin{align*}
 & \delta _{0}=\lfloor \delta /2\rfloor ,  r_{0}=\min (g,\delta -g),  t=g(\delta -g), \\
 & V_{m}=V_{m \omega _{g}},  \Sigma _{m}=L_{m \omega _{g}}(U), \\
 & b_{e}=\binom{t+e}{t} \text{ for } e\ge 0. \tag{1}
\end{align*}

The native dimension of \(V_{m}\) will be denoted \(d_{m}\). At a real
place we first choose an orthonormal basis of \(U\), then complexify.
All tensor inner products are Hermitian and linear in the first
argument. Equivariance transports the ensuing estimates to the original
written metric at every place.

Here are the precise algebraic results already proved. The labels
\(\alpha\) are partitions with at most \(r_{0}\) parts and
\(\alpha _{1}\le m\). If \(c_{1}\ge c_{2}\ge\cdots\) are their column
lengths, padded by zeros to length \(m\), then

\begin{align*}
 & \nu (\alpha )=\sum _{i=1}^{m} (\omega _{g-c_{i}}+\omega _{g+c_{i}}).
\end{align*}

There are elementary integral comparison maps \(\pi _{\alpha}\) and
rational equivariant maps
\(R_{\alpha}:V_{m} \otimes  V_{m} \to  V_{\nu (\alpha )}\). The maps
\(R_{\alpha}\) form a weak Weyl filtration, have zero common kernel, and
satisfy

\begin{align*}
 & R_{\alpha} R_{\beta}^{*}=0  (\alpha \ne \beta ), \\
 & R_{\alpha} R_{\alpha}^{*}=\Pi _{\alpha} I,  \Pi _{\alpha}>0.
\end{align*}

For the standard unit highest flag vector \(p_{\nu (\alpha )}\), write
\(\sigma _{\alpha}=R_{\alpha}^{*}p_{\nu (\alpha )}\). Thus
\(\Pi _{\alpha}=\Vert \sigma _{\alpha}\Vert _{F}^{2}\). A bilinear form
\(F\) has the unique components

\begin{align*}
 & F=\sum _{\alpha} [F]_{\alpha} R_{\alpha}, \\
 & [F]_{\alpha}=F R_{\alpha}^{*}/\Pi _{\alpha}.
\end{align*}

The component indexed by \(\alpha\) changes by \((-1)^{|\alpha |}\) when
the two arguments are exchanged. The empty component is the orthogonal
projection onto \(V_{2m \omega _{g}}\).

We shall use one explicit identity from that construction. For
\(a (\delta -g)\)-by-\(g\) matrix \(u\), let \(\xi (u)\) be the exterior
product of the columns of the \(\delta\)-by-\(g\) block matrix with
\(I_{g}\) above \(u\). Let \(D_{c}(u)\) be the minor of \(u\) on its
first \(c\) rows and last \(c\) columns, \(D_{0}=1\), and
\(D_{\alpha}=\prod _{i} D_{c_{i}}\). Then

\begin{align*}
 & \langle \xi (u)^{m} \otimes  \xi (u')^{m},\sigma _{\alpha}\rangle =D_{\alpha}(u'-u). \tag{2}
\end{align*}

The tensors \(\xi (u)^{m}\) span \(V_{m}\). Superscripts here mean
tensor powers. The matrices \(u\) are proof coordinates, not lattice
vectors being supplied to an algorithm.

For a tensor \(\sigma  \in  X \otimes X\), choose a singular value
decomposition \(\sigma =\sum _{i} s_{i} a_{i} \otimes  b_{i}\), with
\(s_{i}>0\) and orthonormal families \((a_{i}),(b_{i})\). Its rank is
the number of terms. The nuclear, operator and Frobenius norms are
respectively \(\sum _{i} s_{i}, \max _{i} s_{i}\) and
\((\sum _{i} s_{i}^{2})^{1/2}\). In particular,

\begin{align*}
 & \Vert \sigma \Vert _{1}^{2}\le \operatorname{rk}(\sigma )\Vert \sigma \Vert _{F}^{2}, \\
 & \Vert \sigma \Vert _{F}^{2}\le \operatorname{rk}(\sigma )\Vert \sigma \Vert _{\infty}^{2}. \tag{3}
\end{align*}

Our main tensor estimate is

\begin{align*}
 & \operatorname{rk}(\sigma _{\alpha})\le b_{e}, \\
 & \Vert \sigma _{\alpha}\Vert _{F}^{2}\le b_{e} \min (1,(\delta _{0} e/m)^{e}), \\
 & \Vert \sigma _{\alpha}\Vert _{1}\le b_{e} \min (1,(\delta _{0} e/m)^{e/2}),  e=|\alpha |. \tag{4}
\end{align*}

For \(e=0\) we use \(0^{0}=1\). The polynomial dependence on \(e\) in
\(b_{e}\), together with the decay in \(m\), is what permits a useful
bound on a whole family of components.

\section{2. A kernel identity, including its hook-content
coefficient}\label{a-kernel-identity-including-its-hook-content-coefficient}

We make explicit the classical character input used in this section. In
addition to the highest-weight, semistandard-character and
Weyl-dimension facts already stated, we use the alternant expression for
the same Schur character:

\begin{align*}
 & s_{\lambda}(x_{1},\ldots ,x_{d}) \\
 & =\det (x_{i}^{\lambda _{j}+d-j}) / \det (x_{i}^{d-j}). \tag{5}
\end{align*}

This is a character identity over characteristic zero. It does not
return integral bases, small forms or algorithmic certificates. We now
derive the dual Cauchy identity and its coefficient from (5) and the
Weyl dimension formula, rather than treating a decomposition with
unspecified normalizations as an algorithmic input.

Let \(\lambda\) have at most \(d\) parts. If \(\lambda '\) is its
conjugate partition, put

\begin{align*}
 & N_{\lambda}(m)=\dim  V_{\lambda '}(C^{m}).
\end{align*}

This is positive exactly when \(\lambda _{1}\le m\). We claim that, for
a square matrix A of order \(d\),

\begin{align*}
 & \det (I+A)^{m}=\sum _{\lambda} N_{\lambda}(m) \operatorname{Tr} V_{\lambda}(A), \\
 & N_{\lambda}(m)=\prod _{(i,j) \in  \lambda} \\
 & (m+i-j)/hook_{\lambda}(i,j). \tag{6}
\end{align*}

The sum has \(\lambda _{1}\le m\) and at most \(d\) parts. Polynomial
representations extend to singular matrices, so both sides are
polynomial functions of \(A\).

Here is a determinant proof with the coefficient retained. Multiply
\(\prod _{i}(1+x_{i})^{m}\) by \(\det (x_{i}^{d-j})\), expand each
column in powers of \(x_{i}\), and use Cauchy--Binet. The coefficient of
the alternant \(\det (x_{i}^{\lambda _{j}+d-j})\) is

\begin{align*}
 & \det _{1\le i,j\le d} \binom{m}{\lambda _{i}-i+j}. \tag{7}
\end{align*}

The binomial coefficient is zero outside \(0,\ldots ,m\). Write
\(k_{i}=\lambda _{i}+d-i\). For \(\lambda _{1}\le m\) these are distinct
decreasing integers between 0 and \(m+d-1\). Factoring
\(m!/[k_{i}!(m+d-1-k_{i})!]\) from row \(i\) of (7) leaves the
degree-\((d-1)\) polynomials

\begin{align*}
 & (k_{i})_{\mathrm{falling} d-j} (m+d-1-k_{i})_{\mathrm{falling} j-1}.
\end{align*}

Their determinant is a constant times \(\prod _{i<j}(k_{i}-k_{j})\).
Indeed, expand those polynomials in \(1,k,\ldots ,k^{d-1}\); only
distinct powers survive in a determinant, so its degree is at most
\(d(d-1)/2\), and it is alternating. At \(k_{i}=d-i\) the original
binomial determinant is upper triangular with diagonal one. This
determines the constant and gives

\begin{align*}
 & (7)= \prod _{i<j}(k_{i}-k_{j}) \\
 & \prod _{i=1}^{d} (m+i-1)! \\
 & / \prod _{i=1}^{d} [k_{i}!(m+d-1-k_{i})!]. \tag{8}
\end{align*}

The hook product used to rewrite (8) is

\begin{align*}
 & \prod _{(i,j) \in  \lambda} hook_{\lambda}(i,j) \\
 & =\prod _{i} (\lambda _{i}+d-i)! \\
 & / \prod _{i<j}(\lambda _{i}-\lambda _{j}+j-i).
\end{align*}

To see it row by row, the hook lengths in row \(i\) are the integers
from 1 to \(\lambda _{i}+d-i\) with the numbers
\(\lambda _{i}-\lambda _{j}+j-i, j>i\), omitted. Moving left along the
row increases the hook length by one and by the number of lower rows
ending at that column; these are precisely the omitted integers. Also
\(\prod _{j=1}^{\lambda_{i}}(m+i-j)=(m+i-1)!/(m+i-1-\lambda _{i})\)!.
Thus (8) is the hook-content product in (6). Applying this same
hook-product identity to the Weyl dimension formula for \(\lambda '\) in
dimension \(m\) identifies that product with \(N_{\lambda}(m)\). If
\(\lambda _{1}>m\), the first row of (7) is zero. Dividing the alternant
expansion by its denominator proves (6) on diagonal matrices with
distinct eigenvalues, hence on all matrices by polynomial identity.

For a partition \(\lambda\) with at most \(r_{0}\) parts let

\begin{align*}
 & X_{\lambda}=\operatorname{Hom}(V_{\lambda}(C^{g}),V_{\lambda}(C^{\delta -g})), \\
 & \langle Z,Z'\rangle =\operatorname{Tr}(Z'^{*}Z).
\end{align*}

A rectangular matrix \(u:C^{g} \to  C^{\delta -g}\) induces an element
\(V_{\lambda}(u) \in  X_{\lambda}\). Use the inherited exterior-tensor
model: its natural tensor map takes each pure flag to a pure flag or
zero, so it restricts to the flag spans. Composition and adjoints
respect these restrictions, giving
\(\operatorname{Tr} V_{\lambda}(w^{*}u)=\operatorname{Tr}(V_{\lambda}(w)^{*}V_{\lambda}(u))\).
Since \(\langle \xi (u),\xi (w)\rangle =\det (I+w^{*}u)\), equation (6)
gives the exact kernel identity

\begin{align*}
 & \langle \xi (u)^{m},\xi (w)^{m}\rangle \\
 & =\sum _{\lambda _{1}\le m} N_{\lambda}(m) \\
 & \langle V_{\lambda}(u),V_{\lambda}(w)\rangle . \tag{9}
\end{align*}

Terms with more than \(r_{0}\) parts vanish because the map factors
through a space of dimension \(r_{0}\).

Consequently there is a linear isometric embedding

\begin{align*}
 & \Psi :V_{m} \to  \bigoplus _{\lambda _{1}\le m} X_{\lambda}, \\
 & \Psi (\xi (w)^{m})=(N_{\lambda}(m)^{1/2}V_{\lambda}(w))_{\lambda}. \tag{10}
\end{align*}

Indeed (9) preserves every Gram matrix of spanning chart vectors, so it
preserves every linear relation and defines the claimed isometry. In
particular

\begin{align*}
 & \langle \xi (u)^{m},y\rangle \\
 & =\sum _{\lambda} N_{\lambda}(m)^{1/2}\langle V_{\lambda}(u),\Psi _{\lambda} y\rangle .
\end{align*}

We also need uniqueness of the polynomial expansion. For every finite
family of \(Z_{\lambda}\),

\begin{align*}
 & \sum _{\lambda} \langle V_{\lambda}(u),Z_{\lambda}\rangle =0 \text{ for } \text{ every } u \\
 & \implies  Z_{\lambda}=0 \text{ for } \text{ every } \lambda . \tag{11}
\end{align*}

The spaces \(X_{\lambda}\) are pairwise nonisomorphic irreducible
representations of \(U(g)\) times \(U(\delta -g)\): they are the tensor
products of the dual of \(V_{\lambda}(C^{g})\) with
\(V_{\lambda}(C^{\delta -g})\). Their maps to polynomials are
conjugate-linear, equivariant and nonzero. Nonzero follows, for example,
by evaluating on a rank-\(r_{0}\) coordinate inclusion/projection and
its highest flag. Kernels and intersections of the images are invariant;
irreducibility and Schur's lemma therefore prove (11). Applying the
argument to conjugate representations removes the harmless
conjugate-linearity. This is an algebraic injectivity statement, not a
proposed computation over a unitary group.

The same observation gives a dimension estimate. If \(e=|\alpha |\), the
image of \(X_{\alpha}\) is a space of homogeneous degree-\(e\)
polynomials in \(t\) variables, so

\begin{align*}
 & \dim  X_{\alpha}\le \binom{t+e-1}{e}\le b_{e}, \\
 & \dim  V_{\nu (\alpha )}\le 2^{t} \dim  X_{\alpha} d_{m}. \tag{12}
\end{align*}

For the second inequality apply the Weyl dimension product to the
explicit coordinates of \(\nu (\alpha )\). Pairs within the first \(g\)
or the last \(\delta -g\) indices contribute
\(\dim  V_{\alpha}(C^{g}) \dim  V_{\alpha}(C^{\delta -g})=\dim  X_{\alpha}\).
Each remaining pair, written \((g+1-i,g+i')\), contributes

\begin{align*}
 & (2m-\alpha _{i}-\alpha _{i}'+i+i'-1)/(i+i'-1) \\
 & \le 2(m+i+i'-1)/(i+i'-1).
\end{align*}

There are \(t\) such pairs, and the product of the factors on the right
after removing their twos is \(d_{m}\). This proves (12).

\section{3. Rank and operator norm of the highest-weight
tensor}\label{rank-and-operator-norm-of-the-highest-weight-tensor}

Let \(Y^{i}\) consist of the vectors \(y \in  V_{m}\) for which
\(\langle \xi (u)^{m},y\rangle\) is homogeneous of degree \(i\). These
are the eigenspaces for the unitary matrices
\(\operatorname{diag}(I_{g},z I_{\delta -g}), |z|=1\), and they form an
orthogonal direct sum. The chart spans \(V_{m}\), so its polynomial map
is injective. Hence

\begin{align*}
 & \dim  Y^{i}\le \binom{t+i-1}{i}.
\end{align*}

Equation (2) is homogeneous of total degree \(e\) in \(u,u'\). It
follows that \(\sigma _{\alpha}\) belongs to \(Y \otimes  Y\) for
\(Y=\bigoplus _{i\le e}Y^{i}\). Since
\(\dim  Y\le \sum _{i\le e}\binom{t+i-1}{i}=b_{e}\), its tensor rank is
at most \(b_{e}\).

There is also a uniform operator-norm bound. Expand a determinant of a
difference by complementary minors. It gives

\begin{align*}
 & D_{c}(u'-u)=\sum  \pm D(u)D'(u'),
\end{align*}

where \(D\) ranges over the minors on subsets of the \(c\) selected rows
and columns and \(D'\) is the complementary minor. Distinct minors of
\(u\) are, up to their exterior signs, distinct coordinates of
\(\xi (u)\). The complementary assignment is one-to-one. Thus this
polynomial is \(\langle \xi (u) \otimes  \xi (u'),\tau _{c}\rangle\),
where \(\tau _{c}\) is a signed sum of tensors \(e_{S} \otimes  e_{S}'\)
with two orthonormal families. Consequently
\(\Vert \tau _{c}\Vert _{\infty}=1\), including \(c=0\).

After regrouping factors, \(\prod _{i} \tau _{c_{i}}\) has operator norm
one. By (2) its orthogonal projection onto \(V_{m} \otimes  V_{m}\) is
\(\sigma _{\alpha}\). A tensor product of two orthogonal projections
cannot increase the operator norm of the associated matrix, and tensor
products multiply operator norms. Therefore

\begin{align*}
 & \Vert \sigma _{\alpha}\Vert _{\infty}\le 1, \\
 & \Vert \sigma _{\alpha}\Vert _{F}^{2}\le b_{e}. \tag{13}
\end{align*}

The exterior signs affect the entries of these partial permutation
matrices, but not their operator norms. This is why no sum over all
determinant terms is needed in (13).

\section{4. How increasing the number of columns decreases the
norm}\label{how-increasing-the-number-of-columns-decreases-the-norm}

Assume \(e\ge 1\) and put \(a=\alpha _{1}\). Let \(\sigma '\) be the
tensor for the same \(\alpha\) with a columns instead of \(m\). Its
chart polynomial is again \(D_{\alpha}(u'-u)\). Apply (10) and (11) in
both variables. There is a unique polynomial expansion

\begin{align*}
 & D_{\alpha}(u'-u) \\
 & =\sum _{\lambda ,\mu} \\
 & \langle V_{\lambda}(u) \otimes  V_{\mu}(u'),Z_{\lambda ,\mu}\rangle .
\end{align*}

Only \(|\lambda |+|\mu |=e\) and \(\lambda _{1},\mu _{1}\le a\) occur.
The isometries in (10) and uniqueness in (11) give

\begin{align*}
 & \Vert \sigma _{\alpha}\Vert _{F}^{2} \\
 & =\sum  \Vert Z_{\lambda ,\mu}\Vert _{F}^{2}/[N_{\lambda}(m)N_{\mu}(m)], \\
 & \Vert \sigma '\Vert _{F}^{2} \\
 & =\sum  \Vert Z_{\lambda ,\mu}\Vert _{F}^{2}/[N_{\lambda}(a)N_{\mu}(a)]. \tag{14}
\end{align*}

No surjectivity of a convenient lattice map is involved: these
equalities are ordinary Hilbert-space equalities for the isometric
embeddings.

Put \(q=(a+r_{0}-1)/(m+r_{0}-1)\). For \(\lambda _{1}\le a\) the hook
factors cancel to give

\begin{align*}
 & N_{\lambda}(m)/N_{\lambda}(a) \\
 & =\prod _{(i,j) \in  \lambda} (m+i-j)/(a+i-j) \\
 & \ge q^{-|\lambda |}. \tag{15}
\end{align*}

Indeed \(1-a\le i-j\le r_{0}-1\) and the function \((m+x)/(a+x)\) is
decreasing on this range, where its denominators are positive. Moreover
\(q\le r_{0} a/m\le \delta _{0} e/m\). Equations (14), (15) and the
bound (13) for \(\sigma '\) yield

\begin{align*}
 & \Vert \sigma _{\alpha}\Vert _{F}^{2}\le q^{e}\Vert \sigma '\Vert _{F}^{2} \\
 & \le (\delta _{0} e/m)^{e} b_{e}.
\end{align*}

Together with (13) this proves the Frobenius bound in (4). The nuclear
bound follows from (3) and the rank bound. For the empty partition the
tensor is \(p_{m \omega _{g}} \otimes  p_{m \omega _{g}}\), of rank and
all three norms equal to one, giving the \(e=0\) case directly.

\section{5. One finite orbit set controls all functionals and
arguments}\label{one-finite-orbit-set-controls-all-functionals-and-arguments}

The following lemma is the step from a highest-weight tensor to bounds
for arbitrary forms. Its finite set is common to all functionals and all
pairs of arguments.

\textbf{Finite orbit lemma.} Let a compact group \(G\) act irreducibly
and unitarily on complex spaces \(X,X'\) of dimensions \(d,d'\). Let
\(A:X \otimes  X \to  X'\) be equivariant, let \(p\) in \(X'\) be a unit
vector and put \(\sigma =A^{*}p\). There is a set \(N \in  G\) with

\begin{align*}
 & |N|\le d'^{2}+2d^{2}+1
\end{align*}

such that every functional \(u\) on \(X'\) and every \(y,y'\) in \(X\)
satisfy

\begin{align*}
 & |u(A(y \otimes  y'))| \\
 & \le (d'/d)\Vert \sigma \Vert _{1} \max _{\gamma  \in  N}|u(\gamma  p)| \\
 & \Vert y\Vert  \Vert y'\Vert . \tag{16}
\end{align*}

To prove it, take \(\sigma =\sum _{i} s_{i} a_{i} \otimes  b_{i}\) as in
(3). Haar averages of the following three Hermitian operators are
scalars by Schur's lemma:

\begin{align*}
 & \langle .,\gamma  p\rangle \gamma  p, \\
 & \sum _{i} s_{i} \langle .,\gamma  a_{i}\rangle \gamma  a_{i}, \\
 & \sum _{i} s_{i} \langle .,\gamma  b_{i}\rangle \gamma  b_{i}.
\end{align*}

Their traces determine the averages as
\(I_{X'}/d', \Vert \sigma \Vert _{1} I_{X}/d\) and
\(\Vert \sigma \Vert _{1} I_{X}/d\). These triples lie in a real vector
space of dimension \(d'^{2}+2d^{2}\). Their compact orbit has its
average in its convex hull. Caratheodory's theorem gives nonnegative
numbers \(x_{\gamma}\), summing to one, on a set \(N\) of the stated
size, for which all three averages are exactly those finite convex
combinations. Recall why the cardinality depends only on dimension: an
affine dependence among more than \(D+1\) points permits a change of
coefficients that preserves their convex combination and makes at least
one coefficient zero; repetition reduces to \(D+1\) points. Compactness
ensures that the convex hull contains the average.

The first identity gives

\begin{align*}
 & u(A(y \otimes  y'))= \\
 & d' \sum _{\gamma} x_{\gamma} u(\gamma  p) \\
 & \langle A(y \otimes  y'),\gamma  p\rangle .
\end{align*}

Equivariance and the singular value decomposition express the last
pairing as
\(\sum _{i} s_{i}\langle y,\gamma  a_{i}\rangle \langle y',\gamma  b_{i}\rangle\).
Weighted Cauchy--Schwarz and the other two averaging identities bound
its averaged absolute value by
\(\Vert \sigma \Vert _{1}\Vert y\Vert \Vert y'\Vert /d\). This proves
(16).

The elements of \(N\) and their weights may be real or complex
quantities of no asserted effective height. The lemma is not a finite
search prescription. Later algorithms use exact inequalities of written
forms; the existence and size of \(N\) permit a simultaneous
probabilistic estimate without computing \(N\).

\section{6. The integral filtered space of
forms}\label{the-integral-filtered-space-of-forms}

We record exactly how (16) interacts with the actual lattice. Let
\(\nu \ne 0\) be any shape for which the preceding chapter gives a weak
Weyl filtration of \(V_{\nu} \otimes  V_{\nu}\). Put
\(\Sigma =L_{\nu}(U), B=\Sigma \otimes \Sigma\), and let
\(B_{\le \alpha}\) be the actual saturated filtered section. Write
\(\varpi _{\alpha}\) for a weight-preserving \(O\)-linear projection of
\(B\) onto that section; these are acquired by the predecessor's
integral HNF construction. They are not assumed orthogonal.

Let \(\Sigma _{\alpha}=L_{\lambda (\alpha )}(U)\), with its induced
metric and its complex unit flag vectors \(P_{\alpha ,v}\). Define

\begin{align*}
 & \iota _{\alpha}(u)=u R_{\alpha}, \\
 & \epsilon _{\alpha}\ge \Vert \sigma _{\alpha}\Vert _{1} \dim  V_{\lambda (\alpha )}/\dim  V_{\nu}.
\end{align*}

For all bilinear forms set
\(\theta _{\alpha}(u)=2u R_{\alpha} \varpi _{\alpha}\). If each
\(R_{\alpha}\) has a definite sign under exchanging factors, restrict to
the positive signs to obtain symmetric forms and instead set

\begin{align*}
 & \theta _{\alpha}(u)(x,y) \\
 & =(u R_{\alpha} \varpi _{\alpha})(x \otimes  y+y \otimes  x). \tag{17}
\end{align*}

These data have the following three properties, which are the definition
of a filtered space of forms needed later.

\begin{enumerate}
\tightlist
\item
  Every form in the chosen space has a unique sum
  \(\sum _{\alpha} \iota _{\alpha}([F]_{\alpha})\).
\item
  If \(\chi\) is \(O\)-valued on \(\Sigma _{\alpha}\), then
  \(\theta _{\alpha}(\chi )\) is \(O\)-valued on \(\Sigma\). Its
  \(\alpha\)-component is \(2\chi\), and every earlier component is
  zero. More generally \(\theta _{\alpha}(u)-2\iota _{\alpha}(u)\) has
  only components later than \(\alpha\).
\item
  At every place \(v\) there is a finite
  \(Z_{\alpha ,v} \in  P_{\alpha ,v}\), of at most
  \(4 \max (\dim  V_{\nu},\dim  V_{\lambda (\alpha )})^{2}\) points,
  such that
\end{enumerate}

\begin{align*}
 & \Vert \iota _{\alpha}(u)\Vert _{v} \\
 & \le \epsilon _{\alpha} \max _{z \in  Z_{\alpha ,v}}|u(z)|. \tag{18}
\end{align*}

Here the norm of a real bilinear form is its operator norm in the
induced metric, equivalently its largest singular value. For a symmetric
form it is the least \(c\) with \(-cT_{v}\le F\le cT_{v}\).

The first property is the already proved rational decomposition. For the
second, the elementary integral comparison map agrees with
\(R_{\alpha}\) on \(B_{\le \alpha}\). Thus
\(\chi  R_{\alpha} \varpi _{\alpha}\) is \(O\)-valued on \(B\). Since
\(\varpi _{\alpha}\) is the identity on its filtered section, the
claimed difference vanishes on that section and hence has only later
components. In the symmetric case exchanging factors preserves every
constituent; symmetrization gives exactly the same conclusion and the
factor two in (17). In particular \(\theta _{\alpha}\) is injective.
This is an assertion about actual integral forms; it does not assert
that \(\iota _{\alpha}\) itself preserves integrality.

For the third property apply (16) to
\(U(\delta ), V_{\nu}, V_{\lambda (\alpha )}, R_{\alpha}\) and its unit
highest flag. The orbit points are unit flags. The cardinality bound
follows from \(d'^{2}+2d^{2}+1\le 4 \max (d,d')^{2}\). Equivariant
metric transport proves the same assertion for the written metric at
every place.

\section{7. Explicit weights for rectangular
squares}\label{explicit-weights-for-rectangular-squares}

Return to \(\Sigma _{m}\) and its labels. Put \(e_{*}=4t+8\). For each
\(\alpha\) of size \(e\) choose a power of two \(\epsilon _{\alpha}\) in

\begin{align*}
 & [B_{\alpha},4B_{\alpha}], \\
 & B_{\alpha}=2^{t} b_{e}^{2} \min (1,(\delta _{0} e/m)^{e/2}). \tag{19}
\end{align*}

For \(e=0\) the final factor is one. Equations (4) and (12) show that
(19) satisfies the lower bound for \(\epsilon _{\alpha}\) in Section 6.
Thus its even-size labels give the symmetric filtered space with literal
integral correction maps (17).

When \(m=2j\), define

\begin{align*}
 & w_{\alpha}=\epsilon _{\alpha}                 \text{ if } |\alpha |<e_{*}, \\
 & w_{\alpha}=(3j)^{t} \epsilon _{\alpha}          \text{ if } |\alpha |\ge e_{*}.
\end{align*}

Let \(P_{j}\) consist of the nonempty even-size labels with
\(\alpha _{1}\le 2j\). The following estimates hold with the exponential
threshold

\begin{align*}
 & m=2j\ge 2^{\delta ^{2}}:
\end{align*}

\begin{align*}
 & \sum _{\alpha  \in  P_{j}, |\alpha |=e} w_{\alpha} \\
 & \le \exp (\delta ^{2} e)m^{-e/8}       \text{ for } 2\le e\le m^{1/4}, \\
 & \sum _{\alpha  \in  P_{j}, |\alpha |=e} w_{\alpha} \\
 & \le m^{2\delta ^{2}}                 \text{ for } e\ge 2. \tag{20}
\end{align*}

The exponent \(\delta ^{2}\) in the lower bound on \(m\) is essential to
the stated proof. A hypothesis \(m\ge 2 \delta ^{2}\) would not supply
the estimates used here.

Here is a proof with elementary bounds. Since \(r_{0}\le t\), a
partition of \(e\) with at most \(r_{0}\) parts is determined by its
last \(t-1\) parts, so there are at most \((1+e)^{t-1}\) possibilities.
Also \(b_{e}\le  (1+e)^{t}\). Therefore

\begin{align*}
 & \sum _{|\alpha |=e} \epsilon _{\alpha} \\
 & \le x_{e} \min (1,(\delta _{0} e/m)^{e/2}), \\
 & x_{e}=2^{t+2}(1+e)^{3t-1}. \tag{21}
\end{align*}

For \(e\ge 2\), log \(2\le e/2\) and \(\log (1+e)\le 2e/3\). The latter
follows because \(\log (1+x)/x\) decreases for \(x>0\) and log
\(3<4/3\). Consequently

\begin{align*}
 & \log  x_{e}+(e/2)\log  \delta _{0} \\
 & \le e[(5/2)t+1/3+(1/2)\log  \delta _{0}] \\
 & \le \delta ^{2} e. \tag{22}
\end{align*}

For the final inequality use
\(t\le \delta ^{2}/4, \delta _{0}\le \delta /2\) and log
\(\delta _{0}\le \delta _{0}-1\); the resulting difference is positive
already for \(\delta \ge 2\). If \(e\le m^{1/4}\), the small factor in
(21) is at most \(\delta _{0}^{e/2}m^{-3e/8}\). Equations (21) and (22)
bound the \(\epsilon\) sum by \(\exp (\delta ^{2} e)m^{-3e/8}\).

Now \(m\ge 2^{\delta ^{2}}\ge 2^{4t}\), so \((3/2)^{t}\le m\). For
\(e\ge e_{*}\), one has

\begin{align*}
 & (3j)^{t}=(3/2)^{t} m^{t}\le m^{t+1}\le m^{e/4}.
\end{align*}

For \(e<e_{*}\) no extra factor occurs. In either case this proves the
first inequality of (20).

For the coarse bound, every label has \(e\le \delta _{0} m\) and
\(1+\delta _{0} m\le m^{2}\). Thus (21), without its minimum factor,
gives

\begin{align*}
 & \sum _{|\alpha |=e} w_{\alpha} \\
 & \le (3j)^{t} x_{e} \\
 & \le 4\cdot 3^{t} m^{7t-2} \\
 & \le m^{7t-1} \\
 & \le m^{2\delta ^{2}}.
\end{align*}

Here \(4\cdot 3^{t}\le 2^{4t}\le m\) for \(t\ge 1\). This proves the
second inequality. All these bounds also hold when the relevant set is
empty, including odd \(e\).

\section{8. A finite bound for the low-component
projection}\label{a-finite-bound-for-the-low-component-projection}

Let \(S\) be the real space of symmetric forms on \(\Sigma _{m}\) at a
place \(v\). Its rational form is the corresponding \(E\)-space. Define

\begin{align*}
 & S_{e}=\{F:[F]_{\alpha}=0 \text{ for } \text{ every } |\alpha |<e\}, \\
 & \operatorname{pr}_{*} X=\sum _{|\alpha |<e_{*}} [X]_{\alpha} R_{\alpha}. \tag{23}
\end{align*}

Only even-size labels occur. The empty label is the only one with size
below two. Thus \(S_{2}\) consists precisely of forms vanishing on every
flag power, and the kernel of \(\operatorname{pr}_{*}\) is
\(S_{e_{*}}\). Indeed the empty constituent is \(V_{2m \omega _{g}}\),
spanned by the squares of flag powers, over \(E\) and over the
complexification at every place. Vanishing on it is exactly the
vanishing of the empty component.

The corresponding vector statement also remains exact: if
\(0\ne y \in  V_{m}(E)\) satisfies \(R_{\alpha}(y \otimes  y)=0\) for
every nonempty even-size label, the odd components vanish automatically
by antisymmetry. Thus \(y \otimes  y\) lies in the Cartan constituent.
The predecessor's contraction proof then gives \(y=z \xi ^{m}\) over
\(E\) with \(\xi\) decomposable, and identifies its actual saturated
line with
\((\wedge ^{g}(U \cap \operatorname{supp}(\xi )))^{\otimes  m}\). This
is a recognition theorem for an already supplied \(y\).

There is a finite set \(Z_{v}^{2}\) of pairs of complex unit vectors in
\(\Sigma _{m,v}\) with

\begin{align*}
 & \Vert \operatorname{pr}_{*} X\Vert _{v} \\
 & \le 2^{3t+3e_{*}} \max _{(z,z') \in  Z_{v}^{2}} |X(z,z')|. \tag{24}
\end{align*}

In particular its constant is \(2^{O}(\delta ^{2})\), independent of
\(m\). The set works for every \(X\), not just for squares or positive
forms.

For each \(\alpha\) with \(|\alpha |<e_{*}\), take the common finite set
\(N_{\alpha}\) from Section 5 and a singular value decomposition
\(\sigma _{\alpha}=\sum _{i} s_{i} a_{i} \otimes  b_{i}\). Include all
pairs \((\gamma  a_{i},\gamma  b_{i})\) for
\(\gamma  \in  N_{\alpha} \in  Z_{v}^{2}\). Write \(B_{0}\) for the
maximum on the right of (24). Orthogonality of the constituent maps
implies

\begin{align*}
 & R_{\beta}((\gamma  \otimes  \gamma )\sigma _{\alpha}) \\
 & =0                              \text{ if } \beta \ne \alpha , \\
 & =\Pi _{\alpha} \gamma  p_{\nu (\alpha )}   \text{ if } \beta =\alpha .
\end{align*}

Hence

\begin{align*}
 & \Pi _{\alpha} |[X]_{\alpha}(\gamma  p_{\nu (\alpha )})| \\
 & =|X((\gamma  \otimes  \gamma )\sigma _{\alpha})| \\
 & \le \Vert \sigma _{\alpha}\Vert _{1} B_{0}.
\end{align*}

Apply (16), then (12), and finally (3) and the rank bound in (4). For
\(e=|\alpha |\) the result is

\begin{align*}
 & \Vert [X]_{\alpha} R_{\alpha}\Vert _{v} \\
 & \le 2^{t} b_{e} \Vert \sigma _{\alpha}\Vert _{1}^{2} \Pi _{\alpha}^{-1} B_{0} \\
 & \le 2^{t} b_{e}^{2} B_{0}. \tag{25}
\end{align*}

There are at most \(2^{e_{*}}\) partitions with size below \(e_{*}\),
and \(b_{e}\le 2^{t+e_{*}}\) in this range. Summing (25) proves (24).
Thus the norm of the projection is controlled without paying the
possibly small \(\Pi _{\alpha}\) separately: its inverse cancels against
the squared nuclear norm.

A useful consequence concerns genuine squares. Let
\(X=\sum _{l} a_{l} u_{l}^{2}\) with \(a_{l}\ge 0\) and real linear
functionals \(u_{l}\). Let \(Z_{v}^{1}\) be the union of the two entries
of the pairs in \(Z_{v}^{2}\). Cauchy--Schwarz gives

\begin{align*}
 & |X(z,z')| \\
 & \le [\sum _{l} a_{l}|u_{l}(z)|^{2}]^{1/2} \\
 & [\sum _{l} a_{l}|u_{l}(z')|^{2}]^{1/2}.
\end{align*}

Consequently

\begin{align*}
 & \Vert \operatorname{pr}_{*}(\sum _{l} a_{l} u_{l}^{2})\Vert _{v} \\
 & \le 2^{3t+3e_{*}} \max _{z \in  Z_{v}^{1}} \\
 & \sum _{l} a_{l} |u_{l}(z)|^{2}. \tag{26}
\end{align*}

These unit test vectors need not be flags. Equation (26) is a norm
estimate for a supplied sum of squares. It does not produce square
roots, find small functionals, or establish a randomized improvement
step.

\section{9. Even columns and the norm of the Cartan
square}\label{even-columns-and-the-norm-of-the-cartan-square}

Assume \(m=2j\). Write \(\Sigma '=\Sigma _{j}\), with metric \(T'\) and
complex unit flag set \(P'_{v}\); let \(P_{v}\) be that for
\(\Sigma _{m}\). The predecessor's actual saturation result gives

\begin{align*}
 & \Sigma _{m} \subset  \Sigma ' \otimes  \Sigma '
\end{align*}

as a saturated submodule consisting of symmetric tensors. In particular
an integral form on the tensor product restricts to the actual
\(\Sigma _{m}\).

Let \(R'_{\mathrm{empty}}\) be the orthogonal projection
\(V_{j} \otimes  V_{j} \to  V_{m}\), with its literal Cartan
normalization. For a functional \(u\) on \(V_{m}\) put
\(\iota _{0}(u)=u R'_{\mathrm{empty}}\). Then \(\iota _{0}\) is
injective, and

\begin{align*}
 & P_{v}=\{p' \otimes  p':p' \in  P'_{v}\}, \\
 & \iota _{0}(u)(p',p')=u(p' \otimes  p'). \tag{27}
\end{align*}

The equality of the flag sets includes phases: every complex number of
modulus one has a square root. It is a statement about norming sets, not
an extraction of a field square root in \(E\).

There is a finite \(Z_{v} \in  P_{v}\), common to all real functionals
\(u\) at \(v\), for which

\begin{align*}
 & \Vert u\Vert _{P_{v}}\le \Vert \iota _{0}(u)\Vert '_{v} \\
 & \le 2^{t} \max _{z \in  Z_{v}}|u(z)|, \tag{28}
\end{align*}

where \(\Vert u\Vert _{P_{v}}=\sup _{p \in  P_{v}}|u(p)|\). For the
first inequality, a real symmetric form \(F\) satisfies
\(|F(z,z)|\le \Vert F\Vert '_{v} T'_{v}(z,\overline{z})\) on complex
vectors, by diagonalizing its real symmetric matrix. Apply this to (27).
For the second, apply Section 5 to the map \(R'_{\mathrm{empty}}\). Its
highest tensor is \(p_{j \omega _{g}} \otimes  p_{j \omega _{g}}\), of
nuclear norm one. Equation (12), with \(j\) in place of \(m\) and empty
\(\alpha\), gives \(d_{2j}/d_{j}\le 2^{t}\). This proves (28).

Equations (24), (26) and (28) provide the low-part and square-related
estimates needed later. They keep the distinction between the norm on
all vectors and the smaller set of flag evaluations.

\section{10. One cardinality budget and the exact arithmetic
cost}\label{one-cardinality-budget-and-the-exact-arithmetic-cost}

For the rectangular-square application, all finite sets above may be
given a common cardinality bound \(n_{Z}\) with

\begin{align*}
 & \log  n_{Z}=O(\delta ^{2} \log (2\delta  m)).
\end{align*}

For example put \(D_{\mathrm{max}}=(1+2m)^{\delta (\delta -1)/2}\),
which bounds every representation dimension used in the
rectangular-square discussion. The orbit sets in Section 6 and Section 9
have at most \(4D_{\mathrm{max}}^{2}\) points. For (24), there are at
most \(2^{e_{*}}\) labels, at most \(D_{\mathrm{max}}\) singular vectors
per label, and at most \(4D_{\mathrm{max}}^{2}\) group elements per
label. Including both entries for (26), one may take

\begin{align*}
 & n_{Z}=2^{e_{*}+3} D_{\mathrm{max}}^{3}. \tag{29}
\end{align*}

The stated logarithmic estimate follows from
\(e_{*}=4t+8=O(\delta ^{2})\). This \(n_{Z}\) is an explicit integer
bound; the underlying points are not claimed to have rational or
bounded-height coordinates.

Let \(\beta\) be the complete original encoding length of \(U\) and its
metric. With \(l=2m\) and \(B=(1+l)^{C_{0} \delta ^{2}}\), the
predecessor acquires the actual compact lattices, Grams, maps
\(R_{\alpha}\), component maps, and weight-preserving integral
projections in time and output size \((B \beta )^{C}\) for absolute
constants. Equations (17), (23) and the Cartan map in Section 9 use only
compositions, sums and restrictions of those acquired matrices. Their
denominators are retained. Integral forms are tested on the actual
coefficient ideals.

The numerical constants in (19)--(29) are equally effective within this
budget. Enumerate the at most \((m+1)^{r}_{0}\) labels, compute
\(b_{e}\) by integer arithmetic, and form the rational square
\(B_{\alpha}^{2}\). Comparing it with squared powers of two selects
\(\epsilon _{\alpha}\) exactly, with a factor at most two if desired and
therefore within the permitted factor four. This avoids decisions based
on numerical logarithms or square-root approximations. The logarithms of
the sizes and denominators of these rational expressions are polynomial
in \(\delta ,m\) and their encoding lengths, hence in \(B\). The same is
true of \(w_{\alpha}\) and \(n_{Z}\).

The hook-content spaces, singular value decompositions, Haar averages
and Caratheodory points were used to prove inequalities. None is an
unpriced algorithmic output. In particular there is no claim that
numerical quadrature, sampling a unitary orbit, or expanding an ambient
tensor of exponential size is part of the construction. No bit bound for
a future sampled or improved form is inferred from these bounds; that
must be supplied by the algorithm producing it.

\section{11. Tensor estimates used in
rounding}\label{tensor-estimates-used-in-rounding}

The exact chart kernel now has its hook-content coefficients. It yields
the tensor rank and nuclear estimates (4), which yield finite common
norming sets for each component. The elementary integral comparison maps
turn those estimates into a filtered space of forms with genuine
\(O\)-valued correction maps. The explicit weights satisfy (20) under
\(m\ge 2^{\delta ^{2}}\), and the low-component and even-column maps
satisfy (24), (26) and (28).

The uniform cardinality and norm bounds on the finite sets enter the
rounding procedure in Chapter 23. That chapter accounts for its success
probability and the heights of all sampled forms.

\section{12. Provenance}\label{provenance}

This chapter develops the complete operative arguments of Sections
21.2--21.5 of the primary Quasi-polynomial quantum algorithms for
lattices. It also states the exact filtered-space interface from
Definition 19.4, the weighted-sum target (16.5), and the power-of-two
convention used in (19). The kernel calculation adds an explicit
derivation of the source's dual Cauchy and hook-content identity; the
predecessor supplies the actual flag lattices, normalized maps,
tensor-square decomposition and flag-power converse.

The
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
paper} is pinned at formal-math commit
487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336. The readable extraction used
for this development has \(SHA-256\)
bf9ab4e6\allowbreak{}27ab14ac\allowbreak{}bbdc19a1\allowbreak{}b67fed12\allowbreak{}251549a4\allowbreak{}df33df71\allowbreak{}af1dbc09\allowbreak{}a6f23729. The
immediate predecessor is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/INTEGRAL_PIERI_MAPS_AND_FLAG_POWER_EQUATIONS.md}{Integral
Pieri maps and equations for flag powers}; its independently reviewed
source has \(SHA-256\)
85510dbe\allowbreak{}15779308\allowbreak{}9cc26603\allowbreak{}7f3b7f04\allowbreak{}ebd79dcb\allowbreak{}9df602de\allowbreak{}f4ab4925\allowbreak{}1d1344c4.

\chapter{23. Gaussian rounding and the construction of integral
forms}\label{gaussian-rounding-and-the-construction-of-integral-forms}

**WORKING CHAPTER 23 --- 10 December \(2026.*^{*}\) This chapter proves
an algorithm that turns majorized forms on the components of a tensor
filtration into a positive integral form on the original module. The
quantum operation is the previously constructed ordinary dual-Gaussian
sampler. Every accepted output is checked by exact arithmetic. The
chapter proves both the expected number of sampling calls and a
simultaneous bit bound for the entire adaptive rounding history.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RANK_ONE_BOOTSTRAP_AND_SHAPE_SQUARE_ROOTS.md}{Chapter
24} constructs the rank-one initial forms and proves the shape
square-root step.

The preceding algebraic unit constructs the integral comparison maps and
the actual lattices on which we round. The quantitative tensor unit
supplies their norm estimates. Here those maps and bounds are written
inputs. This separation will let us identify exactly where the later
construction uses quantum computation.

\section{1. Conventions and the available sampling
algorithm}\label{conventions-and-the-available-sampling-algorithm}

Let \(E\) be the totally real dyadic cyclotomic field of degree \(N\),
let \(O\) be its ring of integers, and put
\(\operatorname{tr}=\operatorname{Tr}_{E/Q}/N\). We use the integral
basis \(\theta _{0}=1, \theta _{j}=z^{j}+z^{-j}, 1\le j<N\), from
Chapter 20. It is orthogonal for \(\operatorname{tr}(ab)\), with squared
lengths \(d_{0}=1\) and \(d_{j}=2\) for \(j>0\). Its normalized-trace
dual satisfies

\begin{align*}
 & O^{\#} = Z \theta _{0} + \sum _{j>0} Z(\theta _{j}/2), \\
 & O \subset  O^{\#} \subset  (1/2)O,   4(O^{\#})^{2} \subset  O. \tag{1}
\end{align*}

A lattice \(\Sigma\) over \(O\) is an actual projective \(O\)-module of
finite rank, written by a pseudo-basis and fractional coefficient
ideals. \(\Sigma ^{\vee}=\operatorname{Hom}_{O}(\Sigma ,O)\). All
metrics in this chapter are positive at every real embedding. For a
metric \(S=(S_{v})\), its ordinary real form is
\(\operatorname{mean}_{v} S_{v}\). If \(S\) is defined over \(E\), this
is \(\operatorname{tr}\) composed with \(S\). The same convention
applies to linear functionals \(c\).

For a free abelian lattice \(L\), a positive form \(S\) on \(L_{R}\),
and a real functional \(c\), define the dual Gaussian by

\begin{align*}
 & \Pr [y] = \exp (-\pi  S^{-1}(y-c,y-c)) / \rho _{S^{-1}}(L^{\vee}-c), \\
 & y \in  L^{\vee}=\operatorname{Hom}(L,Z). \tag{2}
\end{align*}

Here \(\rho _{Q}(A)=\sum _{a \in  A} \exp (-\pi  Q(a,a))\); the
subscript is a form, not a width. The inverse form in (2) is on the dual
vector space.

The preceding quantum chapters prove the following interface. Given an
ordinary integral positive Gram \(b\), a rational positive form \(S\), a
rational functional \(c\) and \(\epsilon\) in \(\{1/4,1/8\}\), the
condition

\begin{align*}
 & \operatorname{Tr}(S^{-1}b) \le  1/(4 \ln (2/\epsilon )) \tag{3}
\end{align*}

permits sampling (2) to statistical distance at most \(\epsilon\). Its
expected preprocessing and each subsequent sample cost
\(2^{O(\log ^{2}(2D))} \operatorname{poly}(\beta )\), where
\(D=\operatorname{rank}_{Z} L\) and \(\beta\) includes the written
rational input. Every advice string used by the circuit is verified. The
accuracy holds conditionally on every preceding history and every valid
advice string, not merely for the marginal distribution of an isolated
call. Advice may be cached for a repeated \(b\). This is the actual
circuit and advice-acquisition theorem of the earlier chapters, rather
than a new sampling assumption.

We first prove the probability estimates that make this sampler useful
for rounding.

\section{2. Gaussian estimates with their
normalizers}\label{gaussian-estimates-with-their-normalizers}

**Lemma \(1.*^{*}\) Suppose \(b\) is positive on \(L_{R}\) and
\(b(w,w)\ge 1\) for every nonzero \(w\) in \(L\).

\((a)\) If \(\operatorname{Tr}(S^{-1}b)\le 1/8\), then
\(\rho _{S}(L \setminus  \{0\})\le 1/100\).

\((b)\) If \(\rho _{S}(L \setminus  \{0\})\le 1/100\), a sample \(y\)
from (2) satisfies, for \(z \in  L_{R}\) and \(x\ge 1\),

\begin{align*}
 & \Pr [ |(y-c)(z)|^{2} > x S(z,z) ] \le  1.03 \exp (-x). \tag{4}
\end{align*}

\((c)\) If \(\operatorname{Tr}(S^{-1}b)\le 1/16\) and \(c=0\), then for
every nonzero \(e \in  L_{R}\),

\begin{align*}
 & \Pr [y(e)=0] \le  3/4. \tag{5}
\end{align*}

\textbf{Proof.} We recall the quadratic Gaussian-tail inequality proved
in the Gaussian class-state chapter. In a Euclidean space, for a lattice
Gaussian of width one and center \(c\), a positive semidefinite operator
A has upper-tail threshold

\begin{align*}
 & (\sqrt{\operatorname{Tr} A}+\sqrt{2x \Vert A\Vert })^{2}/(2\pi ),
\end{align*}

with probability at most \(\exp (-x)\) times the ratio of the centered
Gaussian normalizer to the normalizer at \(c\). That proof is by a
Gaussian moment bound, Poisson summation and Markov's inequality, and
applies to every positive rational metric.

For \((a)\), use the space \((L_{R},S)\), the centered Gaussian on
\(L\), and the operator \(A=S^{-1}b\). Since
\(\Vert A\Vert \le \operatorname{Tr} A\le 1/8\), at \(x=6\) the
threshold is at most

\begin{align*}
 & (\sqrt{1/8}+\sqrt{12/8})^{2}/(2\pi ) < 1.
\end{align*}

All nonzero lattice vectors have \(b\)-value at least one. Thus, writing
\(R=\rho _{S}(L \setminus  \{0\})\), we obtain \(R/(1+R)\le \exp (-6)\),
whence \(R\le \exp (-6)/(1-\exp (-6))\le 2\exp (-6)<1/100\).

For \((b)\), the assertion is immediate if \(z=0\). Otherwise apply the
same tail inequality on \((L_{R}^{*},S^{-1})\) to the orthogonal
projection onto \(S(z, .)\). Its trace and norm are both one, and its
quadratic value on \(w\) is \(w(z)^{2}/S(z,z)\). For \(x\ge 1\),

\begin{align*}
 & (1+\sqrt{2x})^{2}/(2\pi ) \le  x.
\end{align*}

Poisson summation gives

\begin{align*}
 & \rho _{S^{-1}}(L^{\vee}-c) \\
 & = (\det _{L} S)^{1/2} \sum _{a \in  L} \exp (-\pi  S(a,a)) \exp (2\pi  i c(a)). \tag{6}
\end{align*}

The centered numerator is at most \(1.01(\det _{L} S)^{1/2}\), while the
denominator is at least .\(99(\det _{L} S)^{1/2}\). Their ratio is at
most \(101/99<1.03\), proving (4).

For \((c)\), rescale \(e\) so that \(S(e,e)=1\), which does not change
the event. The indicator of \(y(e)=0\) is at most
\(\exp (-\pi  y(e)^{2})\). Its expectation is the quotient of centered
Gaussian masses for the dual forms

\begin{align*}
 & A=S^{-1}+ e e^{t},    S'=A^{-1}=S-(1/2)S(e, .)^{2}.
\end{align*}

The rank-one inverse identity shows \(S'\ge S/2\) and
\(\det _{L} S'=(\det _{L} S)/2\). Consequently
\(\operatorname{Tr}(S'^{-1}b)\le 1/8\). Part \((a)\), followed by (6),
bounds the numerator by \(1.01(\det _{L} S)^{1/2}/\sqrt{2}\); the
denominator is at least \((\det _{L} S)^{1/2}\). Their ratio is less
than \(3/4\). No assumption that \(e\) is an integral vector was used. □

The argument for \((a)\) is independent of dimension once the trace is
small. In particular it does not replace the lattice minimum by a
determinant estimate.

\section{3. From an ordinary dual sample to an O-valued
functional}\label{from-an-ordinary-dual-sample-to-an-o-valued-functional}

An integral form \(\phi\) on \(\Sigma\) means a symmetric \(O\)-valued
bilinear form that is positive at all real embeddings. Let \(S\) and
\(c\) be defined over \(E\) and suppose

\begin{align*}
 & \sum _{v} \operatorname{Tr}(S_{v}^{-1} \phi _{v}) \le  1/64. \tag{7}
\end{align*}

**Lemma \(2.*^{*}\) The map \(\chi  \to  \operatorname{tr}\) composed
with \(\chi\) identifies \(\Sigma ^{\vee}\) with
\(\operatorname{Hom}(O^{\#} \Sigma ,Z)\). On a written \(Z\)-basis of
\(L=O^{\#} \Sigma\),

\begin{align*}
 & b=4 \operatorname{tr} \text{ composed } \text{ with } \phi ,  S_{\operatorname{ord}}=\operatorname{tr} \text{ composed } \text{ with } S, \\
 & c_{\operatorname{ord}}=\operatorname{tr} \text{ composed } \text{ with } c \tag{8}
\end{align*}

is a valid sampling instance for either error \(\epsilon =1/4\) or
\(\epsilon =1/8\). For the ideal Gaussian law on \(\Sigma ^{\vee}\),
every \(v, z \in  \Sigma _{v} \otimes  C\) and \(x\ge 1\) satisfies

\begin{align*}
 & \Pr [ |(\chi _{v}-c_{v})(z)|^{2} > x N S_{v}(z,\overline{z}) ] \le  5 \exp (-x). \tag{9}
\end{align*}

\textbf{Proof.} Every homomorphism \(L\to Z\) extends uniquely to a
rational functional on \(\Sigma _{Q}\). Nondegeneracy of the trace
pairing expresses it uniquely as \(\operatorname{tr}\) composed with an
\(E\)-linear \(\chi\). For \(y\) in \(\Sigma\), integrality on
\(O^{\#} y\) says \(\operatorname{tr}(O^{\#} \chi (y)) \subset Z\). The
trace dual of \(O^{\#}\) is \(O\), so \(\chi (y)\) belongs to \(O\).
This proves both directions of the identification.

It is also explicit. Extend a given integer functional \(y\) on \(L\)
rationally. Then

\begin{align*}
 & \chi (x)=\sum _{j=0}^{N-1} y(\theta _{j} x) \theta _{j}/d_{j}. \tag{10}
\end{align*}

Orthogonality of the \(\theta _{j}\) verifies the formula by pairing
with each \(\theta _{j}\). Hence no generator or ideal factorization is
required to read the \(O\)-valued sample.

Equation (1) implies that \(b\) in (8) takes integer values on \(L\).
Indeed products of two factors from \(O^{\#}\) become integral after
multiplication by four, and \(\operatorname{tr}(O) \subset Z\). Its
positive values on nonzero lattice vectors are therefore at least one.
In a basis adapted to the \(N\) real summands,

\begin{align*}
 & \operatorname{Tr}(S_{\operatorname{ord}}^{-1}b)=4 \sum _{v} \operatorname{Tr}(S_{v}^{-1}\phi _{v})\le 1/16.
\end{align*}

This is less than \(1/(4 \ln  16)\), and so implies (3) for both allowed
\(\epsilon\).

For real \(z\) in the \(v\)-th summand, the ordinary functional value is
\((\chi _{v}-c_{v})(z)/N\) and the ordinary \(S\)-value is
\(S_{v}(z,z)/N\). Substituting these into (4) gives (9) with 1.03
instead of 5. For complex \(z\), apply that assertion to its real and
imaginary parts with the same \(x\) and add the squared inequalities.
The failure probability is at most \(2.06 \exp (-x)\), which is smaller
than the stated bound. □

The factors \(N\) and four are necessary: one comes from normalized
trace, and the other from the actual trace-dual module. Dropping either
would change the sampling contract.

\section{4. One rounding with an exact acceptance
test}\label{one-rounding-with-an-exact-acceptance-test}

A norming set \(P_{v}\) below is a specified collection of complex
vectors, such as the unit flag tensors. We do not assume that its
members are enumerable. A \textbf{majorized form} on \((\Sigma ,T,P)\)
is a triple \((\phi ,G,s)\), where \(\phi\) is integral positive, \(G\)
is a metric over \(E, s>0\), and at every place

\begin{align*}
 & \operatorname{Tr}(G_{v}^{-1} \phi _{v})\le 1, \\
 & G_{v}(z,\overline{z})\le s \text{ for } z \in  P_{v}. \tag{11}
\end{align*}

Let \(\iota\) be a written injective \(E\)-linear map from
\(\Sigma _{E}^{*}\) to symmetric forms on a finite-dimensional
\(E\)-space \(X\). Let A be a written form on \(X\) positive at every
place, and let \(m_{Z}\ge 1\). Suppose that, for each \(v\), a finite
set \(Z_{v} \subset  P_{v}\) of cardinality at most \(m_{Z}\) exists and
satisfies

\begin{align*}
 & \pm  \iota _{v}(u) \le  \epsilon _{\iota} \max _{z \in  Z_{v}}|u(z)| A_{v} \\
 & \text{ for } \text{ every } \text{ real } \text{ functional } u. \tag{12}
\end{align*}

The inequalities are inequalities of quadratic forms. The sets \(Z_{v}\)
need not be computed: the algorithm tests the resulting form inequality
directly.

Put

\begin{align*}
 & \Theta _{0}(N,m_{Z})=17 N \sqrt{\ln (2\operatorname{Nm}_{Z})}. \tag{13}
\end{align*}

Its square is at least \(64 N^{2} \ln (20\operatorname{Nm}_{Z})\). To
check this, at \(\operatorname{Nm}_{Z}=1\) the comparison follows from
\(289 \ln  2>200\) and \(64 \ln  20<192\); increasing
\(\ln (\operatorname{Nm}_{Z})\) increases the difference with positive
coefficient 225. Rational upper bounds for (13) to a fixed factor are
computed using ordinary interval approximations for logarithms and
square roots.

\textbf{Theorem 3 (rounding one functional).} Given the data above, a
center \(c \in  \Sigma _{E}^{*}\), and rational
\(\rho \ge \Theta _{0}(N,m_{Z}) \epsilon _{\iota} \sqrt{s}\), one
computes \(\chi  \in  \Sigma ^{\vee}\) such that

\begin{align*}
 & \pm  \iota (\chi -c) \le  \rho  A \tag{14}
\end{align*}

at every place. The expected number of calls to the previously
constructed Gaussian sampler is at most two. Every returned \(\chi\)
satisfies (14), even on an atypical sampling history.

\textbf{Algorithm and proof.} Use Lemma 2 with \(S=64 N G\) and error
\(\epsilon =1/4\). Equation (11) implies (7). Draw a sample, convert it
by (10), and accept it precisely when (14) holds.

For the ideal law, take \(x=\ln (20\operatorname{Nm}_{Z})\). There are
at most \(\operatorname{Nm}_{Z}\) test vectors in all the sets
\(Z_{v}\). By (9), with probability at least \(3/4\) they all satisfy

\begin{align*}
 & |(\chi _{v}-c_{v})(z)|^{2} \le  x N (64 N G_{v}(z,\overline{z})) \\
 & \le \Theta _{0}(N,m_{Z})^{2} s.
\end{align*}

Equation (12) then implies (14). Conditional statistical error at most
\(1/4\) lowers the actual success probability to at least \(1/2\) on
every attempt, with the entire preceding history fixed. The geometric
tail bounds the expected number of attempts by two.

The test itself is exact. Positive semidefiniteness of a symmetric
matrix over \(E\) at all real embeddings can be decided by rational
symmetric elimination with exact signs of real algebraic numbers. A
negative diagonal pivot rejects; a zero diagonal with a nonzero entry in
its row rejects; a positive pivot reduces to its Schur complement.
Algebraic sign isolation and these operations have polynomial bit
complexity in the written matrices and field degree. Thus acceptance
uses no finite sampling of the sphere and no undecided numerical sign. □

The accepted output need not have a Gaussian distribution. Only the
sampler's proposal distribution was Gaussian. Exact acceptance, rather
than its output law, is the invariant used in subsequent steps.

\section{5. Rounding successively along an actual
filtration}\label{rounding-successively-along-an-actual-filtration}

Fix a lattice \((\Sigma ,T)\) with \(T\) defined over \(E\). Let \(S\)
be either all \(E\)-bilinear forms on \(\Sigma _{E}\) or all symmetric
ones. A \textbf{filtered space of forms} consists of a finite totally
ordered set \(\mathcal A\) and, for each \(\alpha\) in \(\mathcal A\):

\begin{itemize}
\tightlist
\item
  a nonzero actual \(O\)-lattice \(\Sigma _{\alpha}\) with metric and
  norming sets \((T_{\alpha},P_{\alpha})\);
\item
  injective \(E\)-linear maps \(\iota _{\alpha}\) and
  \(\vartheta _{\alpha}\) from \(\Sigma _{\alpha},E^{*}\) into \(S\);
\item
  a positive constant \(\epsilon _{\alpha}\).
\end{itemize}

The required properties are

\begin{align*}
 & S = \bigoplus _{\alpha} \iota _{\alpha}(\Sigma _{\alpha},E^{*}); \\
 & \vartheta _{\alpha}(\Sigma _{\alpha}^{\vee}) \text{ consists } \text{ of } O-\text{ valued } \text{ forms }; \\
 & \vartheta _{\alpha}(u)-2 \iota _{\alpha}(u) \in S_{>\alpha}; \tag{15}
\end{align*}

where \([F]_{\alpha}\) denotes the component in this direct sum, and
\(S_{>\alpha}\) means vanishing components at all indices
\(\le \alpha\). Finally there are sets
\(Z_{\alpha ,v} \subset  P_{\alpha ,v}\), each of at most \(m_{Z}\)
vectors, such that

\begin{align*}
 & \Vert \iota _{\alpha},v(u)\Vert _{T_{v}} \\
 & \le \epsilon _{\alpha} \max _{z \in  Z_{\alpha ,v}}|u(z)|. \tag{16}
\end{align*}

For a bilinear form the norm is \(\sup  |F(x,y)|\) over two \(T\)-unit
vectors. The coefficient two in (15) is retained, including when it
originates in symmetrization. In the tensor application the \(\iota\)
maps describe orthogonal representation components; generic data
satisfying (15) need not be orthogonal. Their values need not be
integral. The \(\vartheta\) maps describe integral comparison maps; they
need not be orthogonal. The construction must keep both.

Let \(\mathcal B=\{\alpha :\alpha _{-}\le \alpha \le \alpha _{+}\}\) be
an interval. Assume a majorized form with bound \(s_{\alpha}\) and a
rational

\begin{align*}
 & \rho _{\alpha}\ge \Theta _{0}(N,m_{Z}) \epsilon _{\alpha} \sqrt{s_{\alpha}} \tag{17}
\end{align*}

are supplied for every \(\alpha\) in \(\mathcal B\).

\textbf{Theorem 4 (filtered rounding).} For any written \(F_{*}\) in
\(S_{\ge \alpha _{-}}\), one computes an \(O\)-valued \(F\) in that same
space and an error \(F_{e}\) such that

\begin{align*}
 & F-F_{*}-F_{e} \text{ belongs } \text{ to } S_{>\alpha _{+}}, \\
 & \Vert F_{e}\Vert _{v}\le 2 \sum _{\alpha  \in  \mathcal B} \rho _{\alpha}. \tag{18}
\end{align*}

It uses \(|\mathcal B|\) accepted roundings and at most
\(2|\mathcal B|\) Gaussian calls in expectation.

\textbf{Proof.} For a possibly nonsymmetric \(F\) define a symmetric
form on \(\Sigma _{E} \bigoplus  \Sigma _{E}\) by

\begin{align*}
 & \widehat F((x,y),(x',y'))=F(x,y')+F(x',y).
\end{align*}

Its matrix has off-diagonal blocks \(F\) and \(F^{t}\). Consequently
\(\Vert F\Vert _{T}\le r\) is equivalent to
\(\pm \widehat F\le r(T \bigoplus  T)\). This reduces (16) to the
symmetric setting of Theorem 3.

Process \(\alpha\) in increasing order. After the earlier
\(\chi _{\beta}\) have been accepted, compute

\begin{align*}
 & c_{\alpha}=[F_{*}-\sum _{\beta <\alpha , \beta  \in  \mathcal B} \vartheta _{\beta}(\chi _{\beta})]_{\alpha}.
\end{align*}

Apply Theorem 3 at center \(c_{\alpha}/2\) to obtain

\begin{align*}
 & \Vert \iota _{\alpha}(\chi _{\alpha}-c_{\alpha}/2)\Vert _{v}\le \rho _{\alpha}.
\end{align*}

At the end set

\begin{align*}
 & F=\sum _{\alpha} \vartheta _{\alpha}(\chi _{\alpha}), \\
 & F_{e}=\sum _{\alpha} \iota _{\alpha}(2\chi _{\alpha}-c_{\alpha}). \tag{19}
\end{align*}

The first is integral by (15), and the norm bound follows by the
triangle inequality. By triangularity, its \(\alpha\) component is

\begin{align*}
 & 2\chi _{\alpha} + [\sum _{\beta <\alpha} \vartheta _{\beta}(\chi _{\beta})]_{\alpha} \\
 & =2\chi _{\alpha}-c_{\alpha}+[F_{*}]_{\alpha}.
\end{align*}

This is the component of \(F_{*}+F_{e}\). All components before
\(\alpha \_\)- vanish. Thus (18) follows. Conditional success at each
call was proved for every center, so adaptivity changes neither
correctness nor the expectation. □

The construction does not round each coefficient independently. The
later centers compensate for the higher components of earlier integral
maps. That compensation is why the actual filtration, rather than a
rational direct-sum replacement of its lattice, is needed.

\section{6. The integral square-root
step}\label{the-integral-square-root-step}

**Theorem \(5.*^{*}\) Suppose the hypotheses of Theorem 4 hold for every
component of \(S\). Let \(X>0\) be rational and satisfy
\(X\ge 16 \sum _{\alpha} \rho _{\alpha}\). Then an algorithm constructs
an integral positive form \(F\) on \(\Sigma\) with

\begin{align*}
 & (3/4)XT \le  F \le  (5/4)XT. \tag{20}
\end{align*}

\textbf{Proof.} Set \(F_{*}=(X/2)T\) and round over the whole index set.
There are no components after its last element, so Theorem 4 gives an
\(O\)-valued bilinear form

\begin{align*}
 & B_{0}=(X/2)T+F_{e},    \Vert F_{e}\Vert _{v}\le X/8.
\end{align*}

Put \(F(x,y)=B_{0}(x,y)+B_{0}(y,x)\). It is symmetric and \(O\)-valued.
Its value at \(x\) is \(XT(x,x)+2F_{e}(x,x)\), which proves (20),
including positive definiteness. □

This is a construction of an integral form from supplied component
majorants. Let \(r=\operatorname{rank}_{O} \Sigma\) and assume \(P\)
consists of \(T\)-unit vectors. Taking \(s=(5/4)Xr\) makes \((F,sT,s)\)
a new majorized form: \(\operatorname{Tr}((sT)^{-1}F)\le r(5X/4)/s=1\),
and \((sT)(z,\overline{z})=s\) on \(P\). Moreover that trace is at least
\(3/5\). If the input bounds have the form
\(s_{\alpha}=\exp (\Omega _{\alpha})\), choosing the \(\rho _{\alpha}\)
and \(X\) within fixed factors of their lower bounds gives

\begin{align*}
 & \ln  s \le  (1/2)\max _{\alpha} \Omega _{\alpha} \\
 & +\ln  \Theta _{0}(N,m_{Z}) \\
 & +\ln (r |\mathcal A| \max _{\alpha} \epsilon _{\alpha})+O(1). \tag{21}
\end{align*}

The square root in (17) is the source of the name and of the halving of
the logarithmic error in (21). This theorem alone does not control the
component constants or supply initial majorants. Those are the tasks of
the tensor estimates and the subsequent improvement algorithm.

\section{7. Why adaptive rounding has a fixed bit
exponent}\label{why-adaptive-rounding-has-a-fixed-bit-exponent}

A separate height argument is essential. Merely bounding each new center
polynomially in all previous centers could multiply the polynomial
exponent once per component. We instead bound all accepted outputs
simultaneously.

First recall an elementary fact. If a written \(E\)-linear map
\(L:E^{r}\to E^{s}\) is injective and \(\Lambda\) is a written finitely
generated additive subgroup of \(E^{r}\), then vectors
\(u \in  \Lambda\) with \(|L(u)|\le Y\) have polynomially bounded bit
length in the data and \(\log (2+Y)\). Here \textbar.\textbar{} is the
maximum absolute coordinate at every embedding. Indeed compute a
rational left inverse of \(L\); its coefficients have polynomial bit
length by minors or exact elimination. Thus
\(|u|\le 2^{\operatorname{poly}(\beta )}Y\). A common denominator of the
generators of \(\Lambda\) has at most \(\beta\) bits. After clearing it,
every \(\theta\)-coordinate of \(u\) is an integer bounded by twice its
archimedean bound, by orthogonality of the \(\theta\) basis. This gives
the asserted bit bound. The statement works for nonfree coefficient
ideals because it is about their actual additive generators.

Let \(x\) be the total written size of \(F_{*}, T\), all component maps,
all \(\Sigma _{\alpha}\) and all \(\rho _{\alpha}\) in one call to
Theorem 4. Fix any initial segment \(\mathcal C\) of accepted
components. On families \((u_{\alpha})_{\alpha  \in  \mathcal C}\),
define

\begin{align*}
 & L_{C}((u_{\alpha})) = \\
 & ( \widehat\iota _{\gamma}( [\sum _{\alpha  \in  \mathcal C} \vartheta _{\alpha}(u_{\alpha})]_{\gamma} ) \\
 & )_{\gamma  \in  \mathcal C}. \tag{22}
\end{align*}

The \(\operatorname{hat}\) is the symmetric doubling used above. By
(15), this map is block triangular with injective diagonal maps
\(2 \widehat\iota _{\gamma}\). It is therefore injective. Its matrices
and the additive group
\(\bigoplus _{\alpha  \in  \mathcal C} \Sigma _{\alpha}^{\vee}\) are
computed from the original data with polynomial bit length in \(x\).

For the actual accepted family, the component formula in the proof of
Theorem 4 gives

\begin{align*}
 & L_{C}((\chi _{\alpha}))_{\gamma} \\
 & = \widehat\iota _{\gamma}([F_{*}]_{\gamma}) \\
 & +\widehat\iota _{\gamma}(2\chi _{\gamma}-c_{\gamma}). \tag{23}
\end{align*}

The last term is bounded between
\(\pm 2\rho _{\gamma}(T \bigoplus  T)\). Its matrix entries at each
embedding are bounded by \(2\rho _{\gamma}\) times the geometric means
of the corresponding diagonal entries of \(T \bigoplus  T\). Hence every
entry on the right of (23) is at most \(2^{\operatorname{poly}(x)}\).
Applying the preceding injective-map bound to the whole family proves
that all accepted \(\chi _{\alpha}\) in this initial segment have total
bit length \(x^{C}\) for an absolute \(C\). The bound is uniform over
the initial segment and over the sampling history.

All centers \(c_{\alpha}\), partial sums \(F\) and \(F_{e}\) are then
obtained by polynomially many additions and applications of the
originally written linear maps; they too have total bit length \(x^{C}\)
after enlarging the same absolute exponent. This proof never iterates a
polynomial height bound along the component chain.

For actual sampling costs, include in the input length also the
component majorants \(\phi _{\alpha},G_{\alpha},s_{\alpha}\) and their
rational upper bounds. Equations \((8), S=64NG_{\alpha}\), and the
uniformly bounded centers show that every sampling instance has
polynomial height in this total input. Rejected samples have the
output-size bound of the earlier finite sampler at that instance. Exact
acceptance, component extraction and arithmetic between attempts all
have polynomial bit cost. If
\(D_{\mathrm{max}}=\max _{\alpha} N \operatorname{rank}_{O} \Sigma _{\alpha}\),
the expected cost of this single filtered rounding is therefore

\begin{align*}
 & |\mathcal B| 2^{O(\log ^{2}(2D_{\mathrm{max}}))} \operatorname{poly}(\text{ total } \mathrm{written} \text{ input }). \tag{24}
\end{align*}

The exponent on the original input height is fixed. Caching can only
reduce repeated advice acquisition; alternatively pay for fresh valid
advice on each attempt. For a bounded-error rather than expected-time
statement, interrupt after twice a proved expectation bound and report
failure on timeout. Every completed answer still passes all exact tests.
A later proof of the full algorithm must additionally bound how many
filtered roundings it invokes and the data supplied to them; (24) does
not assert those global bounds.

\section{8. What has now been
acquired}\label{what-has-now-been-acquired}

Given the written component majorants and the actual integral comparison
maps, the positive form (20) is now produced by an algorithm with a
proved success and height budget. The norming points are used only to
prove the acceptance probability; no enumeration of a sphere, flags, or
tensor coordinates is hidden in the algorithm. No postselection with an
unknown normalizer is used. The sampler handles the normalized law in
(2) at the admitted width, and acceptance has probability at least one
half.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/QUANTITATIVE_FLAG_TENSOR_NORMS.md}{Chapter
22} supplies the tensor norm bounds for (17). Chapters 24--29 construct
the majorants and iterate their improvement.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31} recovers the exact canonical polygon and its sections. Repeated
ordinary Gaussian sampling is the quantum step in the rounding algorithm
proved here.

\section{Sources and exact scope}\label{sources-and-exact-scope-4}

This chapter develops Sections 19.1--19.3 and Appendix \(D\), Lemma
\(D.3\) on rounding heights of the
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
paper}, pinned at formal-math commit
487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336. The source's constants
\(2^{6}\) and \(2^{-6}\) are written here as 64 and \(1/64\) to avoid
ambiguous extracted superscripts. Lemma 1 is proved from the Gaussian
tail and Poisson identities already developed in this manuscript; Lemma
2 uses the explicit trace-dual arithmetic of Chapter 20. Exact normal
forms, real-algebraic sign determination and rational linear algebra are
the standard arithmetic foundations stated there. The ordinary quantum
sampling circuit is developed in the earlier decoder chapters and
connected to (3) in
\href{https://github.com/sashakolpakov/hooiwagen/blob/05ec3a79475ecc9af5f45c294a538b2261968019/manuscript/advent-2026-working/CANONICAL_FILTRATION_FOUNDATIONS_AND_SAMPLING.md}{Chapter
19}.

\chapter{24. Powering, rounded square roots, and initial integral
forms}\label{powering-rounded-square-roots-and-initial-integral-forms}

**WORKING CHAPTER 24 --- 10 December \(2026.*^{*}\) This chapter
composes the preceding integral rounding algorithm with the acquired
tensor maps. It gives an unconditional construction of a small integral
form on every rank-one real cyclotomic lattice, and the general
square-root operation on actual flag lattices.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/IMPROVEMENT_TRIALS_AND_CANONICAL_FORM_ITERATION.md}{Chapter
27} uses these operations in the improvement iteration.

Throughout, \(E\) is the totally real dyadic field of degree \(N, O\)
its ring of integers, and metrics use the normalized trace
\(\operatorname{tr}=\operatorname{Tr}_{E/Q}/N\). All lattices and
fractional ideals are written. A shape \(\nu\) has at most \(\delta\)
rows, \(l\) columns and flag lattice \(L_{\nu}(U)\), with natural tensor
metric \(T_{\nu}\). The actual lattices, their compact bases, and the
normalized maps \(R_{\alpha}\) and integral comparison maps were
constructed in the preceding algebraic chapter.

\section{1. A rank-one integral form at its determinant
scale}\label{a-rank-one-integral-form-at-its-determinant-scale}

For a rank-one \(O\)-lattice \((L,h)\), recall that

\begin{align*}
 & \operatorname{deg} L=-(1/N)\ln  \operatorname{Norm}(a)-(1/(2N))\sum _{v} \ln  h_{v}(e,e)
\end{align*}

when \(L=a e\). Its ordinary Euclidean covolume is
\(2^{(N-1)/2} \exp (-N \operatorname{deg} L)\). The \(O\)-dual with its
dual metric has degree \(-\operatorname{deg} L\) and therefore covolume
\(2^{(N-1)/2} \exp (N \operatorname{deg} L)\). The discriminant factor
appears with the same sign in both ordinary covolumes; the \(O\)-dual is
not the ordinary \(Z\)-dual.

Put \(\Theta _{0}(N)=17N \sqrt{\ln (2N^{2})}\), and
\(c_{\phi}=2\ln  \Theta _{0}(N)+12\).

**Theorem \(1.*^{*}\) Given any positive rank-one lattice \((L,h)\)
whose metric is defined over \(E\), an algorithm constructs a positive
\(O\)-valued symmetric form \(\phi\) and a positive rational \(s\)
satisfying

\begin{align*}
 & \phi \le s h,          \ln  s\le 2\operatorname{deg} L+c_{\phi}. \tag{1}
\end{align*}

It uses at most \(2\log _{2} N\) Gaussian sampling calls in expectation,
plus expected polynomial classical work in \(N\) and the original
written input. Including the previously proved sampling circuit gives
expected cost \(2^{O(\log ^{2}(2N))}\operatorname{poly}(\beta )\), with
an absolute exponent on the original height. In native rank one,
\((\phi ,s h,s)\) is majorized on every set of \(h\)-unit vectors.

\textbf{Proof.} Write \(N=2^{J}\). Form

\begin{align*}
 & L^{i}=L \otimes ^{2^{J-i}},    h_{i}=h \otimes ^{2^{J-i}}, \\
 & 0\le i\le J. \tag{2}
\end{align*}

These are unary lattices, of ordinary rank \(N\), and
\(\operatorname{deg} L^{i}=2^{J-i}\operatorname{deg} L\). In particular
\(L^{J}=L\), while \(L^{i+1} \otimes  L^{i+1}=L^{i}\) as actual modules
with metric. The largest tensor exponent is the numerical field degree
\(N\), not an uncharged binary parameter.

First apply the ordinary LLL basis algorithm to the written \(O\)-dual
of \(L^{0}\), viewed as an ordinary rank-\(N\) Euclidean lattice. The
standard first-vector LLL bound, obtained by multiplying the successive
Gram--Schmidt inequalities, gives a nonzero \(\psi\) with

\begin{align*}
 & \Vert \psi \Vert ^{2}\le 2^{N+1} \exp (2\operatorname{deg} L^{0}). \tag{3}
\end{align*}

The loose constant in (3) includes the factor \(2^{(N-1)/2}\) in the
covolume above. This use of LLL is its usual deterministic
polynomial-bit reduction algorithm, not an exact shortest-vector call.

The map \(\psi :L^{0}\to O\) is \(E\)-linear and nonzero, so its value
is nonzero at every embedding on a field basis vector. Thus
\(\phi _{0}=\psi\) squared is integral and positive at every place.
Since the largest local squared norm is at most \(N\) times its mean,
one can compute a rational upper bound \(s_{0}\) with

\begin{align*}
 & \phi _{0}\le s_{0} h_{0}, \\
 & s_{0}\le N 2^{N+3} \exp (2\operatorname{deg} L^{0}). \tag{4}
\end{align*}

For example, compute certified intervals for the local ratios
\(\phi _{0},v/h_{0},v\) and choose a dyadic upper bound within factor
four of their maximum. These are positive algebraic numbers with
polynomial bit height; no exact transcendental exponentiation in (4) is
needed by the algorithm.

Suppose \(\phi _{i}\le s_{i} h_{i}\) has been acquired. The space of
forms on \(L^{i+1}\) has a single component \(\Sigma _{\alpha}=L^{i}\).
Multiplication identifies its dual with forms on \(L^{i+1}\); take
\(\iota\) to be this map and \(\vartheta =2\iota\). There is only one
norming vector per real place, \(\epsilon _{\alpha}=1\), and
\((\phi _{i},s_{i} h_{i},s_{i})\) is majorized because the relative
trace is one-dimensional.

Apply the integral square-root step with a dyadic rational upper
approximant \(\rho _{i}\) between \(\Theta _{0}(N)\sqrt{s_{i}}\) and
\(4\Theta _{0}(N)\sqrt{s_{i}}\), and \(X_{i}=16\rho _{i}\). A power of
two in this interval can be found by interval arithmetic, so the chosen
rational encoding has polynomial bit length in the logarithmic
magnitude, rather than an arbitrary denominator. The use of
\(\Theta _{0}(N)\) is valid because it is at least \(\Theta _{0}(N,1)\).
It returns \(\phi _{i+1}\) with

\begin{align*}
 & \phi _{i+1}\le s_{i+1} h_{i+1}, \\
 & s_{i+1}=20\rho _{i}\le 80\Theta _{0}(N)\sqrt{s_{i}}. \tag{5}
\end{align*}

There is one accepted rounding at each of the \(J\) stages. Its expected
number of proposals is at most two, conditionally on all previous
stages.

Iterating the logarithmic inequality in (5) gives

\begin{align*}
 & \ln  s_{J}\le 2^{-J}\ln  s_{0}+2\ln (80\Theta _{0}(N)). \tag{6}
\end{align*}

Since \(2^{J}=N\) and
\(\operatorname{deg} L^{0}=N \operatorname{deg} L, (4)\) implies

\begin{align*}
 & 2^{-J}\ln  s_{0}\le 2\operatorname{deg} L+\ln (N2^{N+3})/N \\
 & \le 2\operatorname{deg} L+2.8.
\end{align*}

The elementary bound \(2\ln  80<8.8\) makes the total additive constant
in (6) less than \(12+2\ln  \Theta _{0}(N)\), proving (1). This includes
\(N=1\): then \(J=0\) and (4) already suffices.

For completeness, all data in (2) have polynomial bit length in \(N\)
and \(\beta\). Ideal powering uses exact multiplication and HNF; the
numerical exponents are at most \(N\). Integrality gives the lower bound
\(\ln  s_{i}\ge 2\operatorname{deg} L^{i}\): if \(L^{i}=a e\), then
\(a^{2} \phi _{i}(e,e)\) is a nonzero integral ideal and has norm at
least one, and multiplying \(\phi _{i}\le s_{i} h_{i}\) over all places
proves the claim. Together with (4)--(6), this bounds \(|\ln  s_{i}|\)
by a polynomial in \(N\) and \(\beta\). Every accepted integral
\(\phi _{i}\) has bounded local norm relative to the original written
\(h_{i}\). Integrality puts its coefficient in a fixed fractional ideal,
so the common-denominator and archimedean-coordinate argument from the
rounding chapter bounds its bit length polynomially in the same original
parameters. This direct bound, applied to each \(\phi _{i}\), prevents
any iteration of polynomial height exponents. Each sampling instance has
ordinary rank \(N\) and polynomial original height. The sampling theorem
and \(J\) stages give the stated cost. □

The construction takes no algebraic square root of \(\psi\) or
\(\phi _{i}\). It rounds an approximate half-sized form in the
tensor-square component. This is why an arbitrary ideal class causes no
root-extraction or principalization condition in Theorem 1.

\section{2. The component data for a general
shape}\label{the-component-data-for-a-general-shape}

Let \(U\) have native rank \(\delta\), and let \(\nu\) have \(l\ge 1\)
columns. The acquired weak Weyl filtration of
\(L_{\nu} \otimes  L_{\nu}\) has labels \(\alpha  \in  A(\nu ,\nu )\)
and shapes \(\lambda (\alpha )\). Its properties proved in the algebraic
chapter are

\begin{align*}
 & \lambda (\alpha )\le 2\nu ,    \lambda (\alpha )_{1}\le 2l; \\
 & R_{\alpha} R_{\alpha}^{*}=\Pi _{\alpha} \operatorname{Id}, \\
 & \Pi _{\alpha}\le \Pi (\alpha ); \tag{7}
\end{align*}

the integral comparison maps, with their actual finite-index images,
define a filtered space of forms as in the rounding chapter.
Multiplicities are included in the label set.

Write \(d_{\nu}=\dim _{E} V_{\nu}\) and
\(d_{\alpha}=\dim _{E} V_{\lambda}(\alpha )\). For a unit highest vector
\(p_{\lambda}\), put \(\sigma _{\alpha}=R_{\alpha}^{*}p_{\lambda}\),
viewed as a matrix on \(V_{\nu} \otimes  V_{\nu}\). Its squared
Frobenius norm is \(\Pi _{\alpha}\). Rank is at most \(d_{\nu}\), so its
nuclear norm, the sum of its singular values, satisfies

\begin{align*}
 & \Vert \sigma _{\alpha}\Vert _{1}\le \sqrt{d_{\nu} \Pi (\alpha )}. \tag{8}
\end{align*}

The common finite-orbit lemma of the quantitative tensor chapter turns
(8) into the norming bound needed for the filtered space, with

\begin{align*}
 & \epsilon _{\alpha}=d_{\alpha} d_{\nu}^{-1/2} \Pi (\alpha )^{1/2}. \tag{9}
\end{align*}

There are norming sets of size at most 4 times the largest squared
representation dimension. The dimension formula therefore permits the
common choice

\begin{align*}
 & m_{Z}=4(1+2l)^{\delta ^{2}}. \tag{10}
\end{align*}

These finite sets prove the bound; they are not part of the algorithm's
output or enumeration. The integral maps and compact matrices are
computed by the earlier basis and filtration constructions. In
particular (9) does not assert that an orthogonal rational projection
preserves an integral lattice.

\section{3. A uniform bound for the Pieri
products}\label{a-uniform-bound-for-the-pieri-products}

We record the estimate that prevents the constants in (9) from growing
exponentially in the number of ambient tensor coordinates:

\begin{align*}
 & \ln  \Pi (\alpha )\le \delta ^{2} \ln (1+l). \tag{11}
\end{align*}

If \(l>\delta\), the first Pieri product bound gives
\(\Pi (\alpha )\le D(\nu )\), where \(D(\nu )=\dim  V_{\nu}\) times
\(\prod _{j=1}^{\delta -1} j\)!, equivalently
\(\prod _{a<b}(\nu _{a}-\nu _{b}+b-a)\). The dimension estimate from the
algebraic chapter yields
\(D(\nu )\le (2l)^{\delta ^{2}/2}\le (1+l)^{\delta ^{2}}\).

If \(l\le \delta\), the logarithmic Pieri bound and
\(\min (c_{i},\delta -c_{i})\le \delta /2\) give

\begin{align*}
 & \ln  \Pi (\alpha )\le (1/2)(1+\ln  \delta )\delta  l.
\end{align*}

The function \(l/\ln (1+l)\) increases for \(l>0\), while
\(1+\ln  \delta \le 2\ln (1+\delta )\). Combining them proves (11) also
in this case. Columns of full height contribute zero to the displayed
minimum and cause no exception. When \(\delta =1\) all the products in
question are empty, so (11) holds directly.

Every tensor constituent has positive dimension. Thus

\begin{align*}
 & |A(\nu ,\nu )|\le d_{\nu}^{2}\le (1+l)^{\delta ^{2}}, \\
 & d_{\nu}\le (1+l)^{\delta ^{2}/2}. \tag{12}
\end{align*}

This deliberately loose first bound follows just by summing the
constituent dimensions of \(V_{\nu} \otimes  V_{\nu}\); it needs no
sharper multiplicity estimate. Equations (9), (11), and the dimension
bound for at most \(2l\) columns also give

\begin{align*}
 & \epsilon _{\alpha}\le (1+l)^{2\delta ^{2}}. \tag{13}
\end{align*}

All exponents here concern numerical \(l\). They are not
polynomial-in-\(\log (l)\) bounds.

\section{4. A square-root operation on an actual flag
lattice}\label{a-square-root-operation-on-an-actual-flag-lattice}

**Theorem \(2.*^{*}\) Suppose one majorized form on each
\(L_{\lambda}(\alpha )(U)\) is supplied, each with bound
\(s_{\alpha}\le \exp (\Omega )\). Then an algorithm constructs a
majorized form \((F,sT_{\nu},s)\) on \(L_{\nu}(U)\) such that

\begin{align*}
 & (3/5)sT_{\nu}\le d_{\nu} F\le sT_{\nu}, \\
 & \ln  s\le (1/2)\Omega +\ln  \Theta _{0}(N)+C_{z} \delta ^{2} \ln (1+l) \tag{14}
\end{align*}

for an absolute constant \(C_{z}\). All component shapes are acquired,
satisfy (7), and have at most \(2l\) columns. The classical work and
written sampling data have polynomial complexity in the actual compact
dimensions and the input height. Only the rounding sampler is quantum.

\textbf{Proof.} Choose dyadic rational upper approximants
\(\rho _{\alpha}\) within a fixed factor, say four, of

\begin{align*}
 & \Theta _{0}(N,m_{Z}) \epsilon _{\alpha} \sqrt{s_{\alpha}},
\end{align*}

and a dyadic rational \(X\) within a fixed factor of
\(16\sum _{\alpha} \rho _{\alpha}\). Powers of two obtained by certified
interval arithmetic give such choices with bit length controlled by
their logarithmic magnitudes and the written input. The rounding theorem
constructs an integral \(F\) satisfying
\((3/4)XT_{\nu}\le F\le (5/4)XT_{\nu}\). Set \(s=(5/4)X d_{\nu}\). This
is majorized and gives the first line of (14).

A fixed-factor upper bound gives

\begin{align*}
 & s\le C |A(\nu ,\nu )| d_{\nu} \Theta _{0}(N,m_{Z}) \\
 & \max _{\alpha} \epsilon _{\alpha} \exp (\Omega /2). \tag{15}
\end{align*}

The logarithms of the first three algebraic factors in (15) are
\(O(\delta ^{2} \ln (1+l))\) by (12)--(13). Finally,

\begin{align*}
 & \Theta _{0}(N,m_{Z})^{2}/\Theta _{0}(N)^{2} \\
 & =\ln (2\operatorname{Nm}_{Z})/\ln (2N^{2})\le 1+2\ln  m_{Z}.
\end{align*}

Equation (10) shows that the logarithm of this ratio is also absorbed by
\(C_{z} \delta ^{2} \ln (1+l)\). This proves (14).

For the cost, the maps and the actual component modules are the compact
constructions of the algebraic chapter, with dimensions
\((1+2l)^{O(\delta ^{2})}\). Rounding uses one accepted sample per
component and at most twice that many proposals in expectation. Its
simultaneous height theorem applies to the entire component family, so
the exponent on the original input bit length is absolute. A
recognized-failure hard cutoff may be imposed as in that chapter. The
theorem does not require expanding the full tensor powers into
\(\delta ^{2|\nu |}\) coordinates. □

The stronger lower constant \(3/5\) in (14) is valid for the exact
construction here; replacing it by \(3/10\) leaves room for later
rational slack conventions. Neither constant affects the logarithmic
bound.

\section{5. How these two constructions enter the next
stage}\label{how-these-two-constructions-enter-the-next-stage}

The rank-one theorem handles powers of the determinant line: applying it
to \((\wedge ^{\delta} U) \otimes ^{k}\) gives a majorized form with
logarithmic bound at most \(2k \operatorname{deg} U+c_{\phi}\). The
general square-root theorem transports available majorants from shapes
at most \(2\nu\) back to \(\nu\) while approximately halving their
logarithmic size. Both operations have an actual algorithm and an
original-height bound.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/IMPROVEMENT_TRIALS_AND_CANONICAL_FORM_ITERATION.md}{Chapter
27} coordinates these operations with the rectangular tensor equations:
each successful improvement lowers a majorant or returns a saturated
section of proved degree. Chapters 28--30 choose the shapes and bound
the number and cost of calls.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31} recovers the exact canonical polygon.

\section{Sources and scope}\label{sources-and-scope-1}

This unit develops Proposition 19.7 and Proposition 21.14 of the
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
paper}. The earlier manuscript units prove the actual flag lattices,
normalized Pieri maps, finite-orbit norming lemma and integral rounding
theorem used here. The ordinary LLL algorithm and its standard
first-vector bound are an explicitly named classical algorithmic
foundation; they are used only for the coarse initial form on a unary
module, not for an exact shortest vector. The primary source's sharper
label-count estimate is unnecessary for (14); the elementary
tensor-dimension bound (12) already gives the same asymptotic result.

\chapter{25. An integral form vanishing on flags, with a positive
low-rank
completion}\label{an-integral-form-vanishing-on-flags-with-a-positive-low-rank-completion}

\textbf{WORKING CHAPTER 25 --- 10 December 2026.} We seek an integral
symmetric form \(q\) that vanishes on every flag power. Such a form
cannot itself give a positive length on those vectors. We construct an
integral functional \(\chi\) at the same time, so that adding the scaled
square \(\chi^2/k^2\) makes \(q\) positive definite. The new metric has
two further properties. Its majorant on flags avoids a factor equal to
the dimension of the flag representation, apart from the logarithmic
dependence specified below. And every rank-one submodule of positive
degree is a flag line.

The input consists of majorants on the component lattices. The
construction uses the dual-Gaussian sampler from the rounding chapter,
classical random signs, and exact arithmetic. The rank-two oracle and
the probabilistic theorem about rank-one submodules in Section 22.7 of
the primary paper enter only in the subsequent improvement step.

\section{1. Actual modules, forms and previously proved
interfaces}\label{actual-modules-forms-and-previously-proved-interfaces}

Let \(E\) be the totally real dyadic cyclotomic field of degree \(N\),
let \(O\) be its ring of integers, and let \(U\) be an \(O\)-lattice of
native rank \(\delta\ge2\) with positive \(E\)-valued metric. Fix

\[
0<g<\delta,\qquad 4\le m=2j\le D,\qquad t=g(\delta-g),\qquad e_*=4t+8.
\]

Write \(\Sigma=L_{m\omega_g}(U)\) and \(\Sigma'=L_{j\omega_g}(U)\), with
metrics \(T,T'\), and set \(R=\operatorname{rank}_O\Sigma\). The nonzero
exterior product \(u_1\wedge\cdots\wedge u_g\) records a
\(g\)-dimensional subspace. A \emph{flag power} is a scalar multiple of
\((u_1\wedge\cdots\wedge u_g)^{\otimes m}\). The sets \(P_v,P'_v\)
consist of complex unit flag powers in the respective representations.
We extend forms complex bilinearly and use \(T_v(z,\bar z)\) for the
squared norm. The operator norm \(\|F\|_v\) of a real symmetric form is
the least \(a\) such that \(-aT_v\le F_v\le aT_v\).

The preceding algebraic and quantitative chapters construct the
following objects on the given lattices. The space \(S\) of symmetric
forms on \(\Sigma_E\) has components indexed by the even-size partitions
\(\alpha\) in \(A_m^+\), ordered by increasing size. The component
lattices \(\Sigma_\alpha\), equivariant maps \(R_\alpha\), and component
maps \(F\mapsto[F]_\alpha\) give the decomposition

\[
F=\sum_\alpha\iota_\alpha([F]_\alpha),\qquad \iota_\alpha(u)=u R_\alpha.
\]

The \(O\)-valued correction maps \(\vartheta_\alpha\) satisfy

\[
\vartheta_\alpha(u)-2\iota_\alpha(u)\in S_{>\alpha},\quad \vartheta_\alpha(\Sigma_\alpha^\vee)\ \text{takes values in }O\text{ on }\Sigma.\tag{1}
\]

Here \(\Sigma_\alpha^\vee=\operatorname{Hom}_O(\Sigma_\alpha,O)\).
Define

\[
S_e=\{F:[F]_\alpha=0\ \text{whenever }|\alpha|<e\},\qquad \operatorname{pr}_* F=\sum_{|\alpha|<e_*}\iota_\alpha([F]_\alpha).\tag{2}
\]

Thus \(\ker\operatorname{pr}_*=S_{e_*}\). The empty partition is the
only label below size two. The flag-power theorem identifies \(S_2\)
with the space of forms vanishing on every flag power, over \(E\) and at
all complexified places. It also says that a nonzero \(y\) is a flag
vector if \(R_\alpha(y\otimes y)=0\) for every nonempty even \(\alpha\).
The odd components of \(y\otimes y\) vanish automatically.

The quantitative chapter bounds the cardinality of every norming set
used below by the same \(n_Z\), with
\(\log n_Z=O(\delta^2\log(2\delta m))\). We may take

\[
D_{\max}=(1+2m)^{\delta(\delta-1)/2},\qquad n_Z=2^{e_*+3}D_{\max}^3.
\]

The algorithm uses only this cardinality bound. For every place \(v\)
there are at most \(n_Z\) pairs of complex \(T\)-unit vectors such that,
for every \(F\),

\[
\|\operatorname{pr}_* F\|_v\le c_*\max_{(z,z')}|F_v(z,z')|,\qquad c_*=2^{3t+3e_*}.\tag{3}
\]

In particular \(\|\operatorname{pr}_* F\|_v\le c_*\|F\|_v\). There is
also a set \(Z_v\subseteq P_v\) of at most \(n_Z\) flags with

\[
\|u\|_{P_v}\le\|\iota_0(u)\|'_v\le 2^t\max_{z\in Z_v}|u(z)|.\tag{4}
\]

where \(\iota_0(u)=uR'_{\varnothing}\) and
\(R'_{\varnothing}:\Sigma'_E\otimes\Sigma'_E\to\Sigma_E\) is the
normalized Cartan projection. The module \(\Sigma\) is the saturated
symmetric submodule of \(\Sigma'\otimes\Sigma'\), and

\[
P_v=\{p'\otimes p':p'\in P'_v\},\qquad \iota_0(u)(p',p')=u(p'\otimes p').\tag{5}
\]

A \emph{majorized form} on a module with metric \(T\) and flags \(P\)
consists of a symmetric positive definite \(O\)-valued form \(\phi\), a
positive \(E\)-valued metric \(G\), and a positive rational bound \(s\).
At every place these data satisfy

\[
\operatorname{Tr}(G_v^{-1}\phi_v)\le 1,\qquad \sup_{p\in P_v}G_v(p,\bar p)\le s.\tag{6}
\]

We also call \((G,s)\) a majorant for a positive metric \(K\) when (6)
holds with \(K\) in place of \(\phi\). This allows a nonintegral \(K\).
The underlying ordinary metric uses the normalized trace
\(\operatorname{Tr}_{E/\mathbb Q}/N\).

We will use two already proved rounding algorithms. Set

\[
\Theta_0(N,n_Z)=17N\sqrt{\ln(2Nn_Z)}.
\]

First, suppose a majorized form has bound \(s\) and an injective linear
map \(\iota\) satisfies a finite norming inequality with coefficient
\(\epsilon\). One can round any given center \(c\) to a functional
\(\chi\) in the dual module with

\[
\pm\iota(\chi-c)\le \rho A,\qquad \rho\ge\Theta_0\epsilon\sqrt{s}.\tag{7}
\]

This takes at most two Gaussian calls in expectation, conditionally on
every preceding history. Second, consider an interval \(B\) in the
lattice filtration. Component majorants with bounds \(s_\alpha\) and
rational radii \(\rho_\alpha\ge\Theta_0\epsilon_\alpha\sqrt{s_\alpha}\)
permit rounding \(F_*\) to an \(O\)-valued form \(F\) with

\[
F-F_*-X\ \text{lies in the components after } B,\qquad \|X\|_v\le 2\sum_{\alpha\in B}\rho_\alpha.\tag{8}
\]

Both \(F\) and \(X\) start in the first component of \(B\). This uses
\(|B|\) accepted roundings and at most \(2|B|\) Gaussian calls in
expectation. The simultaneous height theorem bounds every accepted
functional, center and partial sum polynomially in the entire original
input to this call, with an absolute exponent.

\section{2. Parameters and the statement to be
constructed}\label{parameters-and-the-statement-to-be-constructed}

For every nonempty even label put

\[
w_\alpha=\begin{cases}\epsilon_\alpha,&|\alpha|<e_*,\\
(3j)^t\epsilon_\alpha,&|\alpha|\ge e_*.\end{cases}
\]

Here the \(\epsilon_\alpha\) are the powers of two constructed in the
quantitative chapter. Let \(P_j\) denote the set of nonempty even
labels. The input gives a majorized form \((\phi,G_\Sigma,s)\) on
\(\Sigma\) and a majorized form \((\phi_\alpha,G_\alpha,s_\alpha)\) on
each \(\Sigma_\alpha\) for \(\alpha\in P_j\). The bound \(s\) is a power
of two. Choose a power of two \(\Theta\) and set

\[
E_\Omega=\Theta^{-22}s.
\]

The input hypothesis is the actual weighted bound

\[
\sum_{\alpha\in P_j}w_\alpha\sqrt{s_\alpha}\le E_\Omega.\tag{9}
\]

The notation \(E_\Omega=e^\Omega\) stands for this rational number. The
algorithm uses (9) as its input hypothesis for every even \(m\ge4\). The
separate asymptotic weight theorem assumes \(m\ge2^{\delta^2}\). Thus
(9) itself suffices in this chapter.

The parameter \(\Theta\) depends only on \(N,\delta,D\). It can be
chosen as a sufficiently large power of

\[
\Delta=2^{\delta^2}N\lceil\log_2 D\rceil,\tag{10}
\]

rounded upward to a power of two. This differs from the primary paper's
\(2^{\delta^2}N\log D\) by fixed factors only. The following bounds
suffice here. Put \(\epsilon=2^{-7}/c_*\), take \(n_s\) to be the least
power of two at least \(\Theta^{1/4}\), and choose the least integer
\(i_0\ge1\) with

\[
2^{-i_0}(2c_*+3/32)\le\frac1{16R}.\tag{11}
\]

We require

\[
\begin{aligned} \sqrt{\Theta}&\ge\max(128,\Theta_0), & \Theta^{3/2}&\ge 4\cdot 2^t\Theta_0,\\
6i_0 n_s^2+1&\le\Theta, & \frac{n_s}{2^{2t+6}}&\ge\ln(8Nn_Z n_s),\\
\frac{\epsilon^2 n_s}{32}&\ge\ln(16Nn_Z). \end{aligned}\tag{12}
\]

Each logarithm on the right can be replaced by a larger integer
binary-length bound, and square roots can be compared by squaring. These
tests therefore use integer and rational arithmetic. The least \(i_0\)
satisfying (11) is \(O(\delta^2+\log R)\). Also \(R\le(m+1)^t\le(3j)^t\)
and \(\log n_Z=O(\delta^2\log(2\delta m))\). Consequently
\(\Theta=\Delta^C\), rounded upward to a power of two, satisfies all the
bounds for sufficiently large absolute \(C\), uniformly for every \(g\)
and \(m\le D\). Indeed \(n_s\) has order \(\Theta^{1/4}\), while the
other factors in the last two tests of (12) are fixed powers of
\(\Delta\) or logarithms of \(\Theta\). In the majorant bound, \(n_s^2\)
has order \(\Theta^{1/2}\).

Choose a dyadic rational \(L\) and set the remaining parameters by

\[
\sqrt{\Theta E_\Omega}\le L\le4\sqrt{\Theta E_\Omega},\qquad \lambda=L^2,\quad r=\Theta^{11},\quad k=r\Theta,\quad I=kL.\tag{13}
\]

These numbers are rational, and
\(\Theta E_\Omega\le\lambda\le16\Theta E_\Omega\). Here \(r\) and \(k\)
are scalars.

\textbf{Theorem 1 (integral flag-vanishing form).} From the stated input
one constructs an \(O\)-valued symmetric form \(q\) on \(\Sigma\), a
functional \(\chi\in\Sigma^\vee\), and a positive \(E\)-valued metric
\(G\), such that

\[
\begin{aligned}
K=q+\frac{\chi^2}{k^2}&>0, & K&\ge\frac{\lambda}{16R}T,\\
\operatorname{Tr}(G_v^{-1}K_v)&\le1, & \|G_v\|_{P_v}&\le\Theta\lambda .
\end{aligned}\tag{14}
\]

Moreover \(q\) vanishes at every flag power over \(E\),

\[
\|\chi_v\|_{P_v}\le 5I/4,\qquad |\chi_v(p)|\ge 3I/4\quad\text{for every real }p\in P_v,\tag{15}
\]

and every saturated rank-one submodule \(\mathfrak c y_0\) of positive
degree for \(K\) satisfies

\[
R_\alpha(y_0\otimes y_0)=0\qquad(\alpha\in P_j).\tag{16}
\]

Thus every such positive-degree line is a flag line. The algorithm
certifies every output by exact tests. With the proved sampler it uses
at most \(2(1+|P_j|)\) Gaussian calls in expectation, together with at
most \(2i_0\) classical sign trials in expectation. Section 8 gives the
arithmetic and height bounds. The construction uses no rank-two oracle.

We construct the functional in Sections 3 and 6. Sections 4 and 5
construct the positive completion and prove its majorant bound (14).

\section{3. A square which agrees with a metric on flag
powers}\label{a-square-which-agrees-with-a-metric-on-flag-powers}

Let \(\psi_0\) be the restriction to \(\Sigma_E\) of the functional
\(x\otimes y\mapsto T'(x,y)\). For a functional \(\psi\) satisfying the
first inequality below, define \(T'_\psi\) and \(Q_\psi\) by

\[
\begin{gathered}
\pm\iota_0(\psi-\psi_0)\le T'/4,\\
T'_\psi=T'+\iota_0(\psi-\psi_0),\qquad Q_\psi=(T'_\psi\otimes T'_\psi)|_{\Sigma}.
\end{gathered}\tag{17}
\]

\textbf{Lemma 2.} These forms satisfy

\[
\begin{aligned} \tfrac9{16}T&\le Q_\psi\le\tfrac{25}{16}T, & Q_\psi-\psi^2&\in S_2,\\
|\psi(p)|&\le\tfrac54\quad(p\in P_v), & |\psi(p)|&\ge\tfrac34\quad(p\in P_v\text{ real}). \end{aligned}\tag{18}
\]

\textbf{Proof.} The hypothesis gives
\(\tfrac34T'\le T'_\psi\le\tfrac54T'\). Diagonalize the positive
operator relative to \(T'\). Its tensor square lies between \(9/16\) and
\(25/16\) times \(T'\otimes T'\). Restriction gives the first bound. For
\(p=p'\otimes p'\in P_v\), (5) gives

\[
T'_\psi(p',p')=T'(p',p')+(\psi-\psi_0)(p)=\psi(p).
\]

Therefore \(Q_\psi(p,p)=\psi(p)^2\), proving membership in \(S_2\). For
a real symmetric positive form \(A\), \(|A(z,z)|\le A(z,\bar z)\), so
\(|\psi(p)|\le5/4\). If \(p\) is real, compare \(p'\otimes p'\) with its
conjugate. The equality gives \(\bar p'=\pm p'\), so \(p'\) is real or
\(i\) times a real vector. Thus
\(|T'_\psi(p',p')|=T'_\psi(p',\bar p')\ge3/4\), giving the lower bound
on real flags. □

We will round \(\lambda(Q_\psi-\psi^2)\) to obtain \(q\), while keeping
the square term \(\chi^2/k^2\) exact. A full-rank approximation to
\(\lambda T\) would give a majorant of size at least \(\lambda R\). The
next lemma removes that dimension factor modulo the high components.

\section{4. Classical low-rank approximation modulo the high
components}\label{classical-low-rank-approximation-modulo-the-high-components}

\textbf{Lemma 3.} Let \(b>0\) be rational and let \(B\) be a given
symmetric \(E\)-form with \(0\le B\le bT\) at every place. One can
compute functionals \(f_1,\ldots,f_{n_s}\) on \(\Sigma_E\) such that

\[
A=\frac1{n_s}\sum_i f_i^2,\qquad \|A_v\|_{P_v}\le n_s b,\qquad \|\operatorname{pr}_*(B-A)\|_v\le b/32.\tag{19}
\]

Each independent classical sign trial succeeds with probability at least
one half. The output bit lengths are polynomial in the encoding length
of \((\Sigma,T)\), in the given \(b\), and in the fixed parameters,
independently of the bit length of \(B\). Work per trial is also
polynomial in the input length of \(B\). The algorithm uses neither a
Gaussian nor a rank-two oracle.

\textbf{Proof (algorithm and rounding).} Diagonalize \(B\) over \(E\) as

\[
B=\sum_{l\le R} h_l u_l^2,
\]

with totally positive \(h_l\) and with zero summands permitted. Exact
semidefinite elimination gives this decomposition. A nonzero pivot is
positive at every embedding, and a zero diagonal of a positive
semidefinite form has zero row. For independent uniform signs
\(s_{il}\in\{-1,1\}\), form at each place

\[
\widehat f_{i,v}=\sum_l s_{il}\sqrt{h_{l,v}}\,u_{l,v}.
\]

Use the positive real square roots for this approximation. For a complex
\(T\)-unit vector \(z\), Cauchy--Schwarz gives
\(|\widehat f_{i,v}(z)|^2\le R B_v(z,\bar z)\le Rb\).

Let \(e_a\) be the given \(E\)-basis, and let \(\tau_0>0\) be a rational
lower bound for the least eigenvalue of every \(T_v\) in this basis. The
encoding lemmas compute such a bound with polynomial bit length. In the
fixed integral basis \(\theta_j\) of \(E\), round the family of values
\(\widehat f_{i,v}(e_a)\) to one element \(f_i(e_a)\in2^{-\ell}O\), with

\[
|f_{i,v}(e_a)-\widehat f_{i,v}(e_a)|\le 2^{1-\ell}N,\qquad 2^{1-\ell}N\le \frac{\epsilon}{3R}\sqrt{b\tau_0}.\tag{20}
\]

Choose the least \(\ell\ge0\) satisfying the second inequality. For the
first, express the family of real embeddings in the \(\theta\) basis and
round its real coefficients with certified precision. Each
\(|\theta_{j,v}|\le2\), and the rounded coefficients specify the same
element of \(E\) at all places.

For a \(T\)-unit vector \(z\), the sum of the absolute basis coordinates
is at most \(\sqrt{R/\tau_0}\). Hence

\[
\begin{aligned}|(f_i-\widehat f_i)(z)|&\le\frac{\epsilon}{3}\sqrt{\frac bR},\\
|f_i(z)f_i(z')-\widehat f_i(z)\widehat f_i(z')|&\le\epsilon b. \end{aligned}\tag{21}
\]

for unit \(z,z'\). Expanding the product bounds its error by
\((2\epsilon/3)b+(\epsilon^2/(9R))b\le\epsilon b\). The values
\(\widehat f_i(e_a)\) have absolute value at most
\(\sqrt{RbT(e_a,e_a)}\), so (20) gives the output-height bound
independently of the denominators or diagonalization of \(B\).

Let \(\rho_0\) be a power of two with \(n_s b/4<\rho_0^2\le n_s b\).
Compute \(A\) and accept exactly when

\[
\begin{aligned}
\|\operatorname{pr}_*(B-A)\|_v&\le b/32 &&\text{at every }v,\\
\pm\iota_0(f_i)&\le\rho_0 T' &&\text{for every }i.
\end{aligned}\tag{22}
\]

These are inequalities between given \(E\)-forms, so the arithmetic of
the preceding chapters decides them exactly. The norming points in (3)
and (4) are needed only for the proof. The second test and (4) give
\(\|A_v\|_{P_v}\le\rho_0^2\le n_s b\).

\textbf{Moment bounds.} Write \(Y=\sum_l s_l c_l\) with real
coefficients and variance \(d^2\). In the expansion of an even moment, a
repeated even power of a Rademacher sign has expectation one, while the
corresponding Gaussian even moment is at least one. The odd powers have
expectation zero in both expansions. Hence

\[
\mathbb E|Y|^{2a}\le(2a-1)!!\,d^{2a}\le a!(2d^2)^a.
\]

For complex \(Y=\widehat f_i(z)\), the variances of its real and
imaginary parts add to \(B_v(z,\bar z)\le b\). Apply the triangle
inequality in \(L^a\) to their squares. With \(Y'=\widehat f_i(z')\),
Cauchy--Schwarz gives

\[
\mathbb E|Y|^{2a}\le a!(2b)^a,\qquad \mathbb E|YY'|^a\le a!(2b)^a,\qquad \mathbb E\exp\!\left(\frac{|Y|^2}{4b}\right)\le 2.\tag{23}
\]

Let \(X\) be the real or imaginary part of either \(YY'\) or \(-YY'\).
For \(0\le\mu\le1/(4b)\), the power series and (23) give

\[
\mathbb E\exp(\mu X)\le\exp(\mu\,\mathbb E X+8b^2\mu^2).\tag{24}
\]

Indeed, the absolute contribution of terms of order at least two is at
most \(\sum_{a\ge2}(2b\mu)^a\le8b^2\mu^2\). Here \(Y\) and \(Y'\) can be
dependent. The next estimate uses independence across rows \(i\).

\textbf{Probability of acceptance.} The mean of
\(\widehat f_i(z)\widehat f_i(z')\) is \(B_v(z,z')\). Apply Markov's
inequality to (23) and to the product over \(i\) of (24), with
\(\mu=\epsilon/(16b)\). For all the norming points, the probability of a
failure is at most

\[
2Nn_Z n_s\exp\!\left(-\frac{n_s}{2^{2t+6}}\right)+4Nn_Z\exp\!\left(-\frac{\epsilon^2 n_s}{32}\right).\tag{25}
\]

On the complementary event, both bounds below hold simultaneously.

\[
\begin{aligned} |\widehat f_i(z)|^2&\le 2^{-2t-4}n_s b &&(z\in Z_v),\\
\left|\frac{1}{n_s}\sum_i \widehat f_i(z)\widehat f_i(z')-B_v(z,z')\right| &\le \sqrt{2}\,\epsilon b &&((z,z')\in Z_v^{(2)}). \end{aligned}
\]

Bound each real and imaginary deviation in the second event by
\(\epsilon b\) and count both signs. This gives the factor four in (25).
The bounds (12) make each summand there at most one quarter. Since
\(\epsilon\le2^{-t-2}\), (21) implies

\[
|f_i(z)|\le 2^{-t-1}\sqrt{n_s b}\qquad(z\in Z_v).
\]

Equation (4) then gives
\(\pm\iota_0(f_i)\le\sqrt{n_s b}\,T'/2<\rho_0T'\). For the paired tests,
(21) gives \(|(A-B)(z,z')|\le3\epsilon b\), and (3) gives
\(\|\operatorname{pr}_*(A-B)\|\le3c_*\epsilon b\le b/32\). Both tests
pass on this event. Each fresh trial therefore succeeds with probability
at least one half, conditionally on any earlier choices that determined
\(B\). Failed trials discard their data. □

\section{5. Completing prescribed low components by an integral high
part}\label{completing-prescribed-low-components-by-an-integral-high-part}

We first treat an arbitrary form \(\Psi\). Section 6 will take \(\Psi\)
to be a square.

\textbf{Proposition 4.} Let \(\lambda>0\) be rational. Suppose \(F\) is
\(O\)-valued and symmetric, and \(\Psi,K_0\) are given symmetric
\(E\)-forms with

\[
F+\Psi-K_0\in S_{e_*},\qquad \frac{\lambda}{2}T\le K_0\le 2\lambda T.
\]

Put \(\lambda_0=\lambda/(16R)\). For every \(\alpha\) with
\(|\alpha|\ge e_*\), suppose we have a component majorant and a rational
radius \(\rho_\alpha\ge\sqrt{\Theta}\,\epsilon_\alpha\sqrt{s_\alpha}\),
with

\[
2\sum_{|\alpha|\ge e_*}\rho_\alpha\le \lambda_0.\tag{26}
\]

One can construct an \(O\)-valued form \(F'\in F+S_{e_*}\) and a metric
\(G\) such that

\[
\begin{aligned}
K=F'+\Psi&\ge\lambda_0T, & K-K_0&\in S_{e_*},\\
\operatorname{Tr}(G_v^{-1}K_v)&\le1, & \|G_v\|_{P_v}&\le\Theta\lambda .
\end{aligned}\tag{27}
\]

\textbf{Proof (low-rank approximation).} Reserve \(3\lambda_0T\) from
\(K_0\) for the correction at the end. Set \(K_1=K_0-3\lambda_0T\) and
\(b=3\lambda\). The hypotheses give
\((\lambda/4)T\le K_1\le2\lambda T\). Starting with \(W_0=0\), apply
Lemma 3 at each step \(0\le i<i_0\) to the form \(B_i\), and retain its
projected error \(W_{i+1}\) as follows.

\[
B_i=K_1+2W_i,\qquad A_i=\frac1{n_s}\sum_l f_{il}^2,\qquad W_{i+1}=\operatorname{pr}_*(B_i-A_i).\tag{28}
\]

By induction, \(\|W_i\|_v\le3\lambda/32\). Indeed the bound at step
\(i\) places \(B_i\) between \(\lambda T/16\) and \((35/16)\lambda T\),
hence between \(0\) and \(bT\). Lemma 3 then bounds \(W_{i+1}\) by
\(b/32=3\lambda/32\). Each \(W_i\) lies in the image of
\(\operatorname{pr}_*\). Expanding the recurrence gives

\[
W_i=(2^i-1)\operatorname{pr}_*K_1-\sum_{i'<i}2^{i-1-i'}\operatorname{pr}_*A_{i'}.\tag{29}
\]

Let

\[
K_*=\sum_{i<i_0}2^{-i-1}A_i,\qquad W_*=\operatorname{pr}_*(K_1-K_*).
\]

Equation (29) gives \(W_*=2^{-i_0}(\operatorname{pr}_*K_1+W_{i_0})\). By
(3), \(\|\operatorname{pr}_*K_1\|\le2c_*\lambda\), so (11) gives
\(\|W_*\|\le\lambda_0\). The definition of \(W_*\) also gives

\[
K_*+W_*-K_1\in S_{e_*}.\tag{30}
\]

\textbf{Integral high-component correction.} Define

\[
F_*=K_*+W_*+3\lambda_0 T-\Psi-F.
\]

By (30) and the hypothesis, \(F_*\in S_{e_*}\). Apply (8) to the final
interval of high-size labels, using \(\sqrt{\Theta}\ge\Theta_0\). As
this interval ends the filtration, (8) and (26) produce an \(O\)-valued
\(F''\in S_{e_*}\) with

\[
\|F''-F_*\|_v\le\lambda_0.
\]

If the interval is empty, \(S_{e_*}=0\) and \(F_*=F''=0\). In either
case set \(F'=F+F''\) and write

\[
K=F'+\Psi=K_*+K_2,\qquad K_2=W_*+3\lambda_0 T+(F''-F_*).
\]

Both errors in \(K_2\) have norm at most \(\lambda_0\). The reserved
term therefore gives \(\lambda_0T\le K_2\le5\lambda_0T\). Since \(K_*\)
is a sum of squares, \(K\ge\lambda_0T>0\). The original congruence
\(F+\Psi-K_0\in S_{e_*}\) is preserved by adding \(F''\), so
\(K-K_0\in S_{e_*}\).

\textbf{A majorant with a small flag bound.} Put

\[
G=2i_0 n_s K_*+2R K_2.\tag{31}
\]

The rank of \(K_*\) is at most \(i_0 n_s\). If \(A\ge0\) has rank \(d\)
and \(H\ge cA\) is positive definite with \(c>0\), the nonzero
eigenvalues of \(H^{-1/2}AH^{-1/2}\) are at most \(1/c\). Thus
\(\operatorname{Tr}(H^{-1}A)\le d/c\). Apply this bound to the two terms
\(K_*,K_2\) separately, with \(H=G\) in (31). Each contributes at most
one half to the trace of \(G^{-1}K\). Also \(\|K_*\|_P\le n_s b\), since
the positive weights \(2^{-i-1}\) sum to less than one. Hence

\[
\|G\|_P\le 2i_0 n_s^2 b+10R\lambda_0\le(6i_0 n_s^2+1)\lambda\le\Theta\lambda.\tag{32}
\]

Formula (31) constructs \(G\) from explicit matrices over \(E\). □

\section{\texorpdfstring{6. Construction of \(\chi\) and
\(q\)}{6. Construction of \textbackslash chi and q}}\label{construction-of-chi-and-q}

To prove the first assertions of Theorem 1, use
\(s=\Theta^{22}E_\Omega\) and \(I=k\sqrt\lambda\). Equations (12) and
(13) give

\[
\frac{I}{4\sqrt{s}}\ge\frac{\Theta^{3/2}}4\ge 2^t\Theta_0.
\]

Apply (7) on \(\Sigma\) with center \(I\psi_0\), map \(\iota_0\),
comparison metric \(T'\), and radius \(I/4\). Here (4) supplies the
finite norming inequality. The output \(\chi\in\Sigma^\vee\) satisfies

\[
\pm\iota_0(\chi-I\psi_0)\le IT'/4.
\]

Set \(\psi=\chi/I\). Lemma 2 now gives (15).

For each \(\alpha\in P_j\), choose a power of two \(\rho_\alpha\)
between \(\sqrt{\Theta}\,\epsilon_\alpha\sqrt{s_\alpha}\) and four times
that number, using comparisons of rational squares. By (9), the
definition of \(w_\alpha\), and \(\lambda\ge\Theta E_\Omega\),

\[
\begin{aligned} 2\sum_{|\alpha|<e_*}\rho_\alpha&\le 8\sqrt{\Theta}\,E_\Omega\le\lambda/16,\\
2\sum_{|\alpha|\ge e_*}\rho_\alpha&\le 8\sqrt{\Theta}\,(3j)^{-t}E_\Omega\\
&\le \frac{\lambda}{16(3j)^t}\le\frac{\lambda}{16R}=\lambda_0. \end{aligned}\tag{33}
\]

The two estimates use \(\sqrt{\Theta}\ge128\). Each low-label radius is
at most \(\lambda/32\), and each high-label radius is at most
\(\lambda_0\). Also
\(\rho_\alpha\ge\Theta_0\epsilon_\alpha\sqrt{s_\alpha}\), as required by
(8).

The form \(\lambda(Q_\psi-\psi^2)\) belongs to \(S_2\). The nonempty
labels of size below \(e_*\) form an interval beginning with the first
nonempty even label, the partition \((2)\). Applying (8) to this
interval returns an \(O\)-valued \(F\in S_2\) and a symmetric error
\(X\) with

\[
\|X\|_v\le\lambda/16,\qquad F-\lambda(Q_\psi-\psi^2)-X\in S_{e_*}.\tag{34}
\]

Set

\[
\Psi=\lambda\psi^2=\chi^2/k^2,\qquad K_0=\lambda Q_\psi+X.
\]

Then \(F+\Psi-K_0\in S_{e_*}\), while (18) and (34) give

\[
\frac{\lambda}{2}T\le K_0\le\frac{13\lambda}{8}T\le 2\lambda T.
\]

The high-label data satisfy Proposition 4 by (33). Apply the proposition
and take \(q=F'\). Since \(q\in F+S_{e_*}\subseteq S_2\), it is
\(O\)-valued, symmetric, and vanishes on every flag power. Equation (27)
gives (14) with \(K=q+\chi^2/k^2\).

The vanishing of \(q\) on flags makes its square correction essential
for positive definiteness. The metric \(K\) retains the rational
denominator \(k^2\). The integral form \(q+\chi^2=K+(1-k^{-2})\chi^2\)
is positive definite as well, since \(k\ge1\).

\section{7. Why every positive-degree line is a flag
line}\label{why-every-positive-degree-line-is-a-flag-line}

Let \(\mathfrak c y_0\) be a saturated rank-one submodule of \(\Sigma\)
of positive degree for \(K\), where \(\mathfrak c\) is its coefficient
ideal. In the normalized-trace convention its degree is

\[
\deg_K(\mathfrak c y_0)=-\frac1N\ln\operatorname{Nm}(\mathfrak c)-\frac1{2N}\sum_v\ln K_v(y_0,y_0).
\]

Thus positive degree is equivalent to

\[
\operatorname{Nm}(\mathfrak c)^2\prod_v K_v(y_0,y_0)<1.\tag{35}
\]

Suppose a nonempty component of \(y_0\otimes y_0\) is nonzero. Take the
last such label \(\alpha\) in the ordered tensor filtration. Odd
components vanish by symmetry, so \(\alpha\in P_j\). Put
\(z=R_\alpha(y_0\otimes y_0)\). Keeping the coefficient ideals in the
lattice filtration gives

\[
\mathfrak c^2 z\subseteq\Sigma_\alpha.\tag{36}
\]

Indeed, \(\mathfrak c^2(y_0\otimes y_0)\) belongs to the tensor-square
lattice and has no components after \(\alpha\). Applying its associated
quotient map gives (36).

Integrality and positivity of \(\phi_\alpha\) imply that
\(a=\phi_\alpha(z,z)\) is a nonzero totally positive element of
\(\mathfrak c^{-4}\). We will show \(a_v\le K_v(y_0,y_0)^2\) at every
place and then use the norm of the ideal \((a)\mathfrak c^4\).

Fix \(v\) and set \(u=\phi_{\alpha,v}(\,\cdot\,,z)\). Suppressing \(v\)
in the local forms, apply the component estimate, Cauchy--Schwarz for
\(\phi_\alpha\), and \(\phi_\alpha\le G_\alpha\) to get

\[
\begin{aligned} \phi_\alpha(z,z)&=\iota_\alpha(u)(y_0,y_0)\\
&\le\epsilon_\alpha\|u\|_{P_\alpha}T(y_0,y_0)\\
&\le\epsilon_\alpha\sqrt{s_\alpha}\sqrt{\phi_\alpha(z,z)}\,T(y_0,y_0). \end{aligned}
\]

Divide by the positive square root of \(a_v\) and use
\(\rho_\alpha\ge\epsilon_\alpha\sqrt{s_\alpha}\) to get

\[
\sqrt{a_v}\le\rho_\alpha T_v(y_0,y_0).\tag{37}
\]

For \(|\alpha|\ge e_*\), (33) and \(K\ge\lambda_0T\) bound the right
side by \(K_v(y_0,y_0)\). For \(|\alpha|<e_*\), maximality of \(\alpha\)
means that all components of size at least \(e_*\) vanish on
\(y_0\otimes y_0\). Every form in \(S_{e_*}\), in particular \(K-K_0\),
therefore vanishes at \((y_0,y_0)\). Hence

\[
K_v(y_0,y_0)=K_{0,v}(y_0,y_0)\ge\frac{\lambda}{2}T_v(y_0,y_0)\ge\rho_\alpha T_v(y_0,y_0).
\]

This proves \(a_v\le K_v(y_0,y_0)^2\) in both cases. The integral ideal
\((a)\mathfrak c^4\) has norm at least one, so
\(|\operatorname{Nm}_{E/\mathbb Q}(a)|\ge\operatorname{Nm}(\mathfrak c)^{-4}\).
But (35) gives

\[
|\operatorname{Nm}(a)|\le\prod_v K_v(y_0,y_0)^2<\operatorname{Nm}(\mathfrak c)^{-4},
\]

a contradiction. Thus (16) holds, and the flag-power recognition theorem
identifies the given line as a flag line. This implication assumes a
positive-degree line. Its existence and acquisition are separate
questions. □

\section{8. Success probabilities, actual heights and
cost}\label{success-probabilities-actual-heights-and-cost}

Rounding \(\chi\) uses one accepted Gaussian rounding. The low and high
intervals partition \(P_j\), so together they use \(|P_j|\) more
accepted roundings. At the admitted width the preceding sampler is
within the stated total-variation error, giving conditional success
probability at least one half on every call. The expected number of
Gaussian calls is therefore at most \(2(1+|P_j|)\). Exact membership and
form-inequality tests certify every returned functional and correction.
The sampler supplies the termination and expected-cost bounds.

Each of the \(i_0\) calls to Lemma 3 uses fresh classical signs,
polynomial-precision approximations, and exact tests. The conditional
expected number of trials per call is at most two, including when the
calls are chosen adaptively as in (28).

The height argument uses (29) for the whole loop. Lemma 3 places every
\(f_{il}(e_a)\) on the grid \(2^{-\ell}O\), where \(\ell\) depends on
\(T,b,\epsilon\). It bounds the absolute values at every embedding
independently of \(B_i\). Hence the bit length of each \(A_i\) is
polynomial in the fixed input data. Equation (29) expresses each \(W_i\)
using \(\operatorname{pr}_*K_1\) and the bounded \(A_{i'}\), with
integer coefficients of at most \(i_0\) bits. The map
\(\operatorname{pr}_*\) is fixed throughout. This bounds the bit lengths
of all \(W_i,B_i,K_*,W_*,F_*\) simultaneously by a polynomial in the
data at the start of the loop.

The preceding rounding chapter bounds the height of \(\chi\) and gives
simultaneous height bounds for each of the two intervals of labels.
Combining these with the bound for the loop gives one absolute
polynomial exponent for the total output height in the complete input
and numerical representation-size parameters. Rejected Gaussian outputs
obey the finite sampler's output-size bound. Failed sign trials use the
same bounded grid and discard it. The cost of diagonalizing \(B_i\) is
polynomial in its bounded input height.

Let \(\beta\) be the original encoding length, including the supplied
majorants and scalar bounds. Take
\(L_{\mathrm{size}}=(1+2D)^{C_0\delta^2}\) large enough to bound the
constructed compact representation spaces, maps and component
dimensions, and put

\[
D_G=\max\bigl(NR,\max_\alpha N\operatorname{rank}_O\Sigma_\alpha\bigr).
\]

The tensor chapters construct the spaces and maps in time and output
size \((L_{\mathrm{size}}\beta)^C\), with absolute exponents. Exact
diagonalization, field arithmetic, simultaneous embedding approximation,
membership, and positive semidefiniteness tests take polynomial time in
their input sizes. With the proved ordinary quantum sampler, the
expected cost is at most

\[
(i_0 n_s+1+|P_j|)(L_{\mathrm{size}}\beta)^C+(1+|P_j|)\,2^{O(\log^2(2D_G))}(L_{\mathrm{size}}\beta)^C.\tag{38}
\]

Enlarging \(C\) absorbs the polynomially many matrix operations per sign
trial. The exponent of \(\beta\) is absolute, independent of
\(\delta,D\) and the number of components. The count includes the
numerical parameters \(n_s,i_0\), which determine the number of trials
and summands. For fixed native rank \(\delta\) and \(D\) at most
quasipolynomial in \(N\), the cost is quasipolynomial in \(N\) with
fixed polynomial dependence on \(\beta\). Formula (38) gives the
dependence for growing \(\delta\).

A deterministic time cutoff at a fixed multiple of the proved
expectation gives recognized failure with the corresponding Markov
bound. Every completed output retains its exact certificate.

\section{9. Relation to the subsequent improvement
step}\label{relation-to-the-subsequent-improvement-step}

The construction produces \(q,\chi,G\), proves positivity and the flag
bound, and identifies every positive-degree rank-one submodule as a flag
line. These conclusions give primary Proposition 22.6 through Lemmas
22.17--22.18 and Proposition 22.19.

No call to a rank-two oracle occurs. Primary Lemma 22.9, which bounds
the probability that a sampled rank-two lattice has a large-degree line,
is not a premise of any proof here. Nor have we used the later trial
that either pulls back a rank-two integral form or intersects the
kernels of equations supplied by rank-two lines. Those operations are
needed to turn this construction into an improvement algorithm; this
chapter does not claim their outcomes or their progress probability.

The later sampling step sets \(\Phi'=2^7 N G\). The local trace bound
(14) gives \(\sum_v\operatorname{Tr}((\Phi'_v)^{-1}K_v)\le2^{-7}\), and
the distinguished squared scalar width is \(2^8N\). Thus the factors in
that step are \(128N\) and \(256N\). The separate rounding sampler used
for (7) has scale \(2^6NG=64NG\) and uses the normalized-trace factor
\(N\).

The identity \(q=0\) on flag powers alone cannot identify an original
shortest word. Applying the flag-line conclusion requires the later
algorithm to acquire a positive-degree line. The component majorants and
their bound (9) are inputs here. The improvement iteration and the
recovery of an original word come later.

\section{10. Sources and author audit}\label{sources-and-author-audit}

The primary source is Sections 22.2--22.3 and 22.6 of
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{Quasi-polynomial
quantum algorithms for lattices}, pinned at formal-math commit
487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336. The full operative passage is
the local extracted text at lines 8209--8454; the parameter and input
definitions are at 7813--7910. This chapter also uses the already proved
primary Proposition 21.13 interfaces and the whole-family height
argument of Appendix D, Lemma D.3 and its loop application.

The immediate manuscript predecessors are
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/QUANTITATIVE_FLAG_TENSOR_NORMS.md}{Quantitative
flag-tensor norms and finite orbit bounds} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/GAUSSIAN_ROUNDING_AND_INTEGRAL_FORMS.md}{Gaussian
rounding and the construction of integral forms}. The published
\href{https://github.com/sashakolpakov/hooiwagen/blob/05ec3a79475ecc9af5f45c294a538b2261968019/manuscript/advent-2026-working/CANONICAL_FILTRATION_FOUNDATIONS_AND_SAMPLING.md}{canonical-filtration
foundations and sampling chapter} states the ordinary quantum sampling
interface used by the latter.

\chapter{26. Pulling back rank-two answers and controlling exceptional
Gaussian
samples}\label{pulling-back-rank-two-answers-and-controlling-exceptional-gaussian-samples}

**WORKING CHAPTER 26 --- 10 December \(2026.*^{*}\) The preceding
chapter constructs an integral form that vanishes on flag powers and a
positive completion of that form. This chapter proves the next two
steps: how an answer on a two-dimensional module acts on the original
module, and why a Gaussian trial rarely produces a line of excessively
large degree when the original module has no corresponding
positive-degree line.

The second assertion is a probability estimate for a precisely
normalized discrete Gaussian. It does not require sampling a shortest
vector. We give its proof, including the change of Gaussian width, the
normalizing constant, and the first-moment estimate. The construction of
the rank-two oracle itself belongs to the subsequent induction along the
field tower.

\section{1. Conventions and the written
data}\label{conventions-and-the-written-data}

Let \(E\) be the totally real dyadic cyclotomic field of degree \(N\),
with ring of integers \(O\). Write \(V\) for its \(N\) real embeddings
and

\begin{align*}
 & \operatorname{tr}(a)=(1/N)\operatorname{Tr}_{E/Q}(a),       \operatorname{mean}_{v} a_{v}=(1/N)\sum _{v} a_{v}.
\end{align*}

A metric \(H\) on an \(E\)-vector space is a positive definite form
\(H_{v}\) at each real embedding. Its ordinary squared norm is
\(\operatorname{mean}_{v} H_{v}\). All comparisons between metrics below
hold separately at every embedding. The module \(\Sigma\) is an actual
finitely generated torsion-free \(O\)-module; its rank need not be two.

For a rank-one lattice \(\ell =c y\), where \(c\) is a fractional ideal
and \(y\) is an \(E\)-vector, the degree is

\begin{align*}
 & \operatorname{deg}_{H}(\ell )=-(1/N)\log  \operatorname{Nm}(c)-(1/(2N))\sum _{v} \log  H_{v}(y,y). \tag{1}
\end{align*}

This is independent of the presentation \(c y\). Multiplying a squared
metric by \(a>0\) decreases the degree by \((1/2)\log a\). In the
ordinary normalized-trace metric, \(O\) has covolume \(2^{(N-1)/2}\).
Consequently

\begin{align*}
 & \operatorname{covol}_{H}(\ell )=2^{(N-1)/2}\exp (-N \operatorname{deg}_{H} \ell ) \\
 & \le 2^{N/2}\exp (-N \operatorname{deg}_{H} \ell ). \tag{2}
\end{align*}

Here covolume is the volume of a fundamental parallelepiped, the square
root of the Gram determinant. Keeping this square root explicit prevents
a factor-two ambiguity in the probability estimate.

The trace dual \(O^{\sharp}\) is taken for the normalized trace. The
distinguished integral basis of \(O\) has trace Gram matrix with
diagonal entries 1,2,\ldots,2. Thus \(O^{\sharp}\) is generated by 1 and
the remaining basis vectors divided by two, and

\begin{align*}
 & 2 O^{\sharp} \subset  O.
\end{align*}

The ordinary dual of \(L=O^{\sharp} \Sigma\) identifies with

\begin{align*}
 & \Sigma ^{\vee}=\operatorname{Hom}_{O}(\Sigma ,O)
\end{align*}

by the pairing \((\xi ,y) \to  \operatorname{tr}(\xi (y))\). This is the
dual used by the Gaussian sampler.

Suppose the following data have been written:

\begin{itemize}
\tightlist
\item
  an \(O\)-valued symmetric form \(q\) and a nonzero
  \(\chi  \in  \Sigma ^{\vee}\);
\item
  a rational \(k\ge 1\) for which \(K=q+\chi ^{2}/k^{2}\) is positive
  definite;
\item
  a power of two \(r\ge 2\);
\item
  a positive \(E\)-valued metric \(\Phi '\) such that
\end{itemize}

\begin{align*}
 & \sum _{v} \operatorname{Tr}((\Phi '_{v})^{-1}K_{v})\le 2^{-7}. \tag{3}
\end{align*}

Let \(\Gamma =\ker  \chi\). There is a unique vector
\(u \in  \Sigma _{E}\) with \(\chi (u)=1\) that is \(\Phi '\)-orthogonal
to \(\Gamma\). It is acquired by linear algebra over \(E\). Assume also

\begin{align*}
 & \Phi '_{v}(u,u)\le 2^{7} N \text{ for } \text{ every } v.
\end{align*}

Define

\begin{align*}
 & \Phi =\Phi '+(2^{8} N-\Phi '(u,u))\chi ^{2},       s_{1}=16 \sqrt{N}. \tag{4}
\end{align*}

The coefficient in parentheses is a totally positive element of \(E\).
The new metric agrees with \(\Phi '\) on \(\Gamma\), keeps \(u\)
orthogonal to \(\Gamma\), and satisfies \(\Phi _{v}(u,u)=s_{1}^{2}\).

Our ideal sampling law on \(\Sigma ^{\vee}\) is

\begin{align*}
 & \Pr _{D}[\xi ]=\exp (-\pi  \Vert \xi \Vert _{\Phi ^{-1}}^{2})/Z, \\
 & Z=\sum _{\eta  \in  \Sigma ^{\vee}}\exp (-\pi  \Vert \eta \Vert _{\Phi ^{-1}}^{2}). \tag{5}
\end{align*}

The inverse metrics here act on the dual vector spaces; their ordinary
norms use the same normalized trace. This convention agrees with the
dual-Gaussian law established in the earlier sampling chapter.

\section{2. The two-dimensional metric and its
invariance}\label{the-two-dimensional-metric-and-its-invariance}

For a functional \(\xi\) put

\begin{align*}
 & t=\xi (u),       \xi ^{\circ}=\xi -t \chi , \\
 & f=(\xi ,\chi ):\Sigma  \to  O^{2}, \\
 & g_{r,t}(z_{1},z_{2})=r(z_{1}-t z_{2})^{2}+z_{2}^{2}/r. \tag{6}
\end{align*}

At every place, \(g_{r,t}\) is positive definite with determinant one.
In particular \((O^{2},g_{r,t})\) has degree zero. Direct substitution
gives the identity

\begin{align*}
 & g_{r,t}(f(x),f(x))=r \xi ^{\circ}(x)^{2}+\chi (x)^{2}/r. \tag{7}
\end{align*}

For a in \(O\), replacing \(\xi\) by \(\xi +a \chi\) replaces \(t\) by
\(t+a\) and leaves \(\xi ^{\circ}\) unchanged. The shear
\((z_{1},z_{2}) \to  (z_{1}+a z_{2},z_{2})\) is an integral isometry
between the resulting rank-two instances, and intertwines their maps
\(f\). Their line degrees and the pullback (7) therefore agree exactly.
Reducing the coordinates of \(t\) to a fundamental parallelepiped uses
an isometry, rather than an assumption that the reduced \(\xi\) still
has law \(D\).

This distinction matters in the algorithm: the probability estimate is
proved for (5), and its event is invariant under this exact reduction. A
subsequent rational approximation to \(t\) must instead be charged by
the stated comparison of metrics.

\section{3. Pullback of a positive integral
form}\label{pullback-of-a-positive-integral-form}

Let \(T\) be an \(E\)-valued metric on \(\Sigma\). At each place let
\(P_{v}\) be a set of complex \(T\)-unit vectors which defines the norm
used for forms and functionals. For a positive form A write
\(\Vert A_{v}\Vert _{P}=\sup _{p \in  P_{v}} A_{v}(p,\overline{p})\).
Suppose rational \(U',U,U''>0\) satisfy

\begin{align*}
 & \Vert \xi ^{\circ}_{v}\Vert _{P}\le U',       \Vert \chi _{v}\Vert _{P}\le U, \\
 & U''\ge r(U')^{2}+U^{2}/r. \tag{8}
\end{align*}

A majorant \((G_{K},s_{K})\) for \(K\) means

\begin{align*}
 & \operatorname{Tr}((G_{K},v)^{-1}K_{v})\le 1,       \Vert G_{K},v\Vert _{P}\le s_{K} \tag{9}
\end{align*}

at every place. Let \(a\ge 1\) be rational, and let \(F\) be an
\(O\)-valued symmetric form on \(\Sigma\) with

\begin{align*}
 & \chi ^{2}/k^{2}\le F\le a g_{r,t} \circ  f. \tag{10}
\end{align*}

**Proposition \(1.*^{*}\) The form \(q+F\) is positive and \(O\)-valued.
A majorant and its bound are

\begin{align*}
 & G_{\mathrm{new}}=3G_{K}+3ar(\xi ^{\circ})^{2}+(3a/r)\chi ^{2}, \\
 & s_{\mathrm{new}}=3s_{K}+3aU''. \tag{11}
\end{align*}

\textbf{Proof.} The lower bound in (10) gives \(K\le q+F\). Since
\(q\le K\), the upper bound and (7) give

\begin{align*}
 & q+F\le K+A_{2}+A_{3}, \\
 & A_{2}=ar(\xi ^{\circ})^{2},       A_{3}=(a/r)\chi ^{2}.
\end{align*}

Put \(A_{1}=G_{K}\) and \(G_{\mathrm{new}}=3(A_{1}+A_{2}+A_{3})\).
Inversion reverses the order of positive metrics, so

\begin{align*}
 & \operatorname{Tr}((A_{1}+A_{2}+A_{3})^{-1}K)\le \operatorname{Tr}(A_{1}^{-1}K)\le 1.
\end{align*}

Each \(A_{i}\) for \(i=2,3\) is positive semidefinite of rank at most
one and is at most \(A_{1}+A_{2}+A_{3}\). Conjugating by the inverse
square root of the latter shows that its contribution to the trace is at
most one. Summing these three bounds and dividing by three proves
\(\operatorname{Tr}(G_{\mathrm{new}}^{-1}(q+F))\le 1\). Equation (8)
gives the flag bound in (11). The integrality follows from that of \(q\)
and \(F\). Every assertion is placewise and therefore applies also to
nonfree \(\Sigma\). □

When a rank-two oracle returns an \(O\)-valued form \(h\), one applies
this proposition to \(F=h \circ  f\) after checking (10). The
proposition does not assert that an arbitrary oracle output
automatically satisfies this inequality.

\section{4. Pullback of a rank-one
answer}\label{pullback-of-a-rank-one-answer}

**Proposition \(2.*^{*}\) Let \(Y\) be a saturated rank-one submodule of
\(\Sigma\). Suppose that at every place \(Y_{v}\) is spanned by a real
vector of \(P_{v}\). If a saturated rank-one submodule \(\ell\) of
\((O^{2},g_{r,t})\) does not contain \(f(Y)\), then

\begin{align*}
 & \operatorname{deg}_{T} Y+\operatorname{deg}_{g} \ell  \le  (1/2)\log  U''. \tag{12}
\end{align*}

\textbf{Proof.} The hypothesis implies \(f(Y)\) is nonzero, since zero
is contained in every line. Let \(\ell _{Y}\) be its saturation. These
are distinct \(E\)-lines. For a real \(p \in  P_{v}\) spanning
\(Y_{v}, (7)-(8)\) give

\begin{align*}
 & g(f(p),f(p))\le U''=U''T(p,p).
\end{align*}

The map from \((Y,U''T)\) to \(\ell _{Y}\) is integral and contracts
norms at every place. Taking its determinant in rank one, allowing for
the finite index of its image, gives

\begin{align*}
 & \operatorname{deg}_{T} Y-(1/2)\log  U''\le \operatorname{deg}_{g} \ell _{Y}. \tag{13}
\end{align*}

For completeness, the degree inequality for the two distinct target
lines follows from their exterior product. The sum \(\ell _{Y}+\ell\) is
an integral submodule of \(O^{2}\) of finite index. At each place the
area of a parallelogram is at most the product of its side lengths.
Combining this with the integral index yields

\begin{align*}
 & \operatorname{deg}_{g} \ell _{Y}+\operatorname{deg}_{g} \ell \le \operatorname{deg}_{g}(O^{2})=0.
\end{align*}

Together with (13) this proves (12). □

Thus an oracle line whose degree is greater than
\((1/2)\log U''-\operatorname{deg}_{T} Y\) must contain \(f(Y)\). If its
second coordinate is not identically zero, write its \(E\)-span as
\(E(z,1)\). The assertion \(f(Y) \subset  E(z,1)\) becomes the actual
linear equation

\begin{align*}
 & (\xi -z \chi )|Y=0. \tag{14}
\end{align*}

The horizontal line has degree \(-(1/2)\log r<0\). Consequently every
nonnegative-degree oracle line has the required nonzero second
coordinate. Its equation and the intersection of any previously acquired
equations are computed by exact linear algebra and saturation. Further
hypotheses will be needed to prove progress under repeated trials; (12)
alone is a retention assertion.

\section{5. The exceptional-line
probability}\label{the-exceptional-line-probability}

Assume now that \(0<k'\le k\) and that no saturated rank-one submodule
of \(\Sigma\) has positive degree in

\begin{align*}
 & H'=q+2\chi ^{2}/(k')^{2}.
\end{align*}

This is a positive metric because \(K\le H'\). Put

\begin{align*}
 & s_{0}^{2}=\max _{v} \Phi '_{v}(u,u)+2^{8}N/(k')^{2}, \\
 & B=\max \{1,\sqrt{N} r s_{0}\}. \tag{15}
\end{align*}

The square root in the second expression applies to \(N\) alone. In
particular \(B^{2}\ge N r^{2} s_{0}^{2}\).

**Theorem \(3.*^{*}\) For \(\kappa \ge 0\) and \(\xi\) distributed by
(5),

\begin{align*}
 & \Pr [(O^{2},g_{r,t(\xi )}) \text{ has } a \mathrm{saturated} \text{ line } \text{ of } \mathrm{degree}\ge \kappa ] \\
 & \le (3/2)(2^{11/2} B \exp (-2\kappa ))^{N}. \tag{16}
\end{align*}

As usual the probability is also at most one. Replacing the explicit
constants by one absolute constant \(C\) gives the equivalent bound
\((C B \exp (-2\kappa ))^{N}\). We prove the explicit form.

\subsection{5.1 A width-change estimate including the
normalizer}\label{a-width-change-estimate-including-the-normalizer}

For any positive family \(s=(s_{v})\) define

\begin{align*}
 & \rho _{s}(x)=\exp (-\pi  \operatorname{mean}_{v} x_{v}^{2}/s_{v}^{2}), \\
 & \operatorname{Nm}(s)=\prod _{v} s_{v}, \\
 & \Phi _{s}=\Phi '+(s^{2}-\Phi '(u,u))\chi ^{2}. \tag{17}
\end{align*}

These metrics need not be defined over \(E\); they are auxiliary real
metrics in the proof. They agree with \(\Phi '\) on \(\Gamma\) and have
\(\Phi _{s}(u,u)=s^{2}\). A positive real number also denotes a constant
family. Thus \(\Phi =\Phi _{s_{1}}\).

For a constant \(s\ge 1\) and any real translate of \(O\),

\begin{align*}
 & \sum _{z \in  O}\rho _{s}(z+w)\le (2s)^{N}. \tag{18}
\end{align*}

To see this, expand in the distinguished trace-orthogonal basis. The sum
is a product of \(N\) one-dimensional shifted sums with squared
coefficient 1 or 2. A shifted Gaussian sum of width \(s\) is at most
\(1+s\); hence each factor is at most \(2s\). One can derive the bound
by comparing a unimodal Gaussian with its integral after removing its
largest summand. No choice of a representative \(w\) changes the
estimate.

We claim that for \(0\ne c \in  O\) and \(s_{v}\ge s_{0}\),

\begin{align*}
 & E_{D} \sum _{z_{1} \in  O}\rho _{s}(t(\xi )-z_{1}/c) \\
 & \le (3/2)2^{N} |\operatorname{Nm}(c)| \operatorname{Nm}(s). \tag{19}
\end{align*}

Decompose a real functional \(x\) as \(x=x^{\circ}+x(u)\chi\).
Orthogonality gives

\begin{align*}
 & \Vert x\Vert _{\Phi _{s}^{-1}}^{2} \\
 & =\operatorname{mean}_{v}[x_{v}(u)^{2}/s_{v}^{2}+(\Phi '_{v})^{-1}(x_{v}^{\circ},x_{v}^{\circ})].
\end{align*}

For \(w \in  c^{-1}O\) and \(x=\xi -w \chi\) this proves the exact
identity

\begin{align*}
 & \exp (-\pi \Vert \xi \Vert _{\Phi ^{-1}}^{2})\rho _{s}(t(\xi )-w) \\
 & =\exp (-\pi \Vert x\Vert _{\Phi _{s}^{-1}}^{2})\rho _{s_{1}}(x(u)+w). \tag{20}
\end{align*}

The group \(c^{-1}O\) is a disjoint union of \(|\operatorname{Nm}(c)|\)
cosets of \(O\). For a fixed coset \(w_{0}+O\), the change
\((\xi ,w) \to  (\xi -w \chi ,w)\) is a bijection from
\(\Sigma ^{\vee}\) times that coset to \((\Sigma ^{\vee}-w_{0} \chi )\)
times that coset. Here \(\chi\) is integral; without this fact the
assertion about the fixed translated dual lattice would fail. Summing
the last factor of (20) over \(w\) and using (18) gives

\begin{align*}
 & E_{D} \sum _{z_{1} \in  O}\rho _{s}(t(\xi )-z_{1}/c) \\
 & \le (2s_{1})^{N}/Z \sum _{w_{0}}\rho _{\Phi _{s}^{-1}}(\Sigma ^{\vee}-w_{0} \chi ).
\end{align*}

Poisson summation on \(L=O^{\sharp} \Sigma\) and its ordinary dual
yields

\begin{align*}
 & \rho _{\Phi _{s}^{-1}}(L^{*}+a)\le \operatorname{covol}_{\Phi _{s}}(L) \rho _{\Phi _{s}}(L), \\
 & Z\ge \operatorname{covol}_{\Phi}(L).
\end{align*}

The first inequality takes absolute values of the Fourier phases; the
second retains only the zero term in the centered dual formula.
Stretching just the \(u\)-direction gives the exact covolume ratio

\begin{align*}
 & \operatorname{covol}_{\Phi _{s}}(L)/\operatorname{covol}_{\Phi}(L)=\operatorname{Nm}(s)/s_{1}^{N}.
\end{align*}

We have therefore bounded the left side of (19) by

\begin{align*}
 & 2^{N} |\operatorname{Nm}(c)| \operatorname{Nm}(s) \rho _{\Phi _{s}}(L). \tag{21}
\end{align*}

It remains to bound the final primal mass, rather than treating \(Z\) as
a free resource.

Since \(s_{v}^{2}\ge \Phi '_{v}(u,u)\) and
\(s_{v}^{2}\ge 2^{8}N/(k')^{2}\), we have \(\Phi _{s}\ge \Phi '\) and

\begin{align*}
 & \sum _{v} \operatorname{Tr}((\Phi _{s},v)^{-1}H'_{v}) \\
 & \le 2^{-7}+\sum _{v} 2/((k')^{2} s_{v}^{2})\le 2^{-6}. \tag{22}
\end{align*}

For \(0\ne y\) in \(L\), the vector \(2y\) belongs to \(\Sigma\). Its
saturated \(H'\)-line has degree at most zero. The rank-one product
formula and the arithmetic-geometric mean inequality therefore give

\begin{align*}
 & 4 \operatorname{mean}_{v} H'_{v}(y,y)\ge \exp (-2\operatorname{deg}_{H'}(\Sigma  \cap  E y))\ge 1. \tag{23}
\end{align*}

Apply the already proved Gaussian mass lemma with comparison quadratic
form \(b=4\) mean \(H'\), lattice \(L\), and metric \(\Phi _{s}\). Its
trace hypothesis is at most \(4*2^{-6}=1/16\) by (22), and its
nonzero-vector hypothesis is (23). That lemma gives
\(\rho _{\Phi _{s}}(L)\le 3/2\); in fact the earlier numerical bound is
smaller. Substitution in (21) proves (19).

All the sums used here have nonnegative summands before Poisson
summation and are absolutely convergent. Thus their rearrangements and
the exchange with expectation are justified. The index
\(|\operatorname{Nm}(c)|\) is used only in a proof; no algorithm
enumerates those cosets.

\subsection{5.2 A large-degree line supplies Gaussian
mass}\label{a-large-degree-line-supplies-gaussian-mass}

The horizontal line in \(O^{2}\) has degree \(-(1/2)\log r\). Every
other line maps nontrivially under \((z_{1},z_{2}) \to  z_{2}\) to
\((O,z_{2}^{2}/r)\), and this map does not increase norms. That target
has degree \((1/2)\log r\). Saturation and the image index show that
every such line has degree at most \((1/2)\log r\). Consequently the
event in (16) is empty if \(\exp (2\kappa )>r\). In the remaining case
put

\begin{align*}
 & \theta ^{2}=8\exp (-2\kappa ),       \exp (2\kappa )\le r. \tag{24}
\end{align*}

If \(\ell\) has degree at least \(\kappa , (2)\) implies

\begin{align*}
 & \theta ^{N}/\operatorname{covol}_{g}(\ell )\ge 2^{N}.
\end{align*}

The centered Poisson formula on the ordinary rank-\(N\) lattice \(\ell\)
gives

\begin{align*}
 & \sum _{0\ne z \in  \ell}\exp (-\pi \Vert z\Vert _{g}^{2}/\theta ^{2}) \\
 & \ge \theta ^{N}/\operatorname{covol}_{g}(\ell )-1\ge 1. \tag{25}
\end{align*}

Every such nonzero \(z\) has second coordinate \(c\ne 0\), because
\(\ell\) is not horizontal. Thus the indicator of the event in (16) is
bounded by the sum of Gaussian weights over all \((z_{1},c) \in  O^{2}\)
with \(c\ne 0\). No counting or enumeration of \(E\)-lines is required.

\subsection{5.3 The first moment and the final
constant}\label{the-first-moment-and-the-final-constant}

For a fixed \(c\ne 0\), its summand is

\begin{align*}
 & \exp (-\pi  \operatorname{tr}(c^{2})/(r \theta ^{2})) \rho _{s}(t(\xi )-z_{1}/c), \\
 & s_{v}=\theta /(\sqrt{r}|c_{v}|).
\end{align*}

Enlarging each width to \(\max \{B \theta /(\sqrt{r}|c_{v}|),s_{0}\}\)
increases this summand. Apply (19) at the enlarged widths. The factors
\(|\operatorname{Nm}(c)|\) cancel their reciprocals in the width
product, giving the upper bound

\begin{align*}
 & (3/2)(2B \theta /\sqrt{r})^{N} \\
 & *\sum _{c\ne 0}\exp (-\pi  \operatorname{tr}(c^{2})/(r \theta ^{2})) \\
 & \prod _{v} \max \{1,\sqrt{r}|c_{v}|s_{0}/(B \theta )\}. \tag{26}
\end{align*}

For \(x\ge 0, \max \{1,x\}\le \exp (x^{2}/2)\). By (15),

\begin{align*}
 & r s_{0}^{2}/B^{2}\le 1/(N r).
\end{align*}

The product in (26) is consequently at most
\(\exp (\operatorname{tr}(c^{2})/(2r \theta ^{2}))\). Absorbing it
leaves a Gaussian at least as narrow as the constant width
\(\sqrt{2r}\theta\):

\begin{align*}
 & \exp (-\pi  \operatorname{tr}(c^{2})/(r \theta ^{2})) \prod _{v} \max \{\ldots \} \\
 & \le \exp (-\pi  \operatorname{tr}(c^{2})/(2r \theta ^{2})). \tag{27}
\end{align*}

The width \(\sqrt{2r}\theta\) is at least one by (24). Include \(c=0\)
and apply (18). Expression (26) is at most

\begin{align*}
 & (3/2)[(2B \theta /\sqrt{r})*2\sqrt{2r}\theta ]^{N} \\
 & =(3/2)(2^{11/2}B \exp (-2\kappa ))^{N}.
\end{align*}

This is (16). □

\section{6. Algorithmic use, accuracy and
scope}\label{algorithmic-use-accuracy-and-scope}

First we check that (5) is an admitted sampling instance from the
written hypotheses alone. The form \(Q=q+\chi ^{2}\) is \(O\)-valued and
positive because \(k\ge 1\) and \(Q\ge K\). Also
\(Q\le K+\chi ^{2}, \Phi \ge \Phi '\), and
\(\Phi _{v}^{-1}(\chi ,\chi )=1/(256N)\). Consequently

\begin{align*}
 & \sum _{v} \operatorname{Tr}(\Phi _{v}^{-1}Q_{v})\le 1/128+1/256=3/256<1/64. \tag{28}
\end{align*}

On \(L=O^{\sharp} \Sigma\) the ordinary form \(b=4\operatorname{tr}(Q)\)
is integral: \(4(O^{\sharp})^{2} \subset O\), and
\(\operatorname{tr}(O) \subset  Z\) in the distinguished basis. Its
trace against \(\Phi\) is at most \(3/64<1/16\). These are precisely the
already proved integral dual-Gaussian sampler's arithmetic and width
conditions. This admission uses no assumption about positive-degree
\(H'\)-lines.

There are two distinct uses of Gaussian theory in this chapter. On this
admitted instance, the quantum algorithm in the earlier chapter prepares
samples with total variation distance at most \(\epsilon =1/8\) from
(5), and likewise at \(\epsilon =1/4\), at its proved quasi-polynomial
cost in the ordinary dimension \(N \operatorname{rank}_{O} \Sigma\) and
polynomial dependence on the written input. Equation (28) does not by
itself admit arbitrarily small \(\epsilon\) at this fixed \(\Phi\); the
sampler's precision-dependent width condition must be checked for such a
request. The auxiliary width changes in (17)-(21) are analytic
identities used to bound probabilities; they are not additional sampling
subroutines. All normalizing factors needed for the bound have been
accounted for by Poisson summation.

For any actual sampling law at total variation distance at most
\(\epsilon\) from \(D\), the probability in (16) increases by at most
\(\epsilon\). The same assertion holds after the exact integral shear of
Section 2, because its event is invariant. Conditioning on a later
acceptance test is a separate operation: one must bound the probability
of acceptance before dividing by it. The full improvement step will
provide this bound; it is not implicit in Theorem 3.

Similarly, if a rounded metric satisfies
\(a_{-g}\le \widetilde{g}\le a_{+g}\), then the degree of every rank-one
module differs from its \(g\)-degree by a number in
\([-(1/2)\log  a_{+},-(1/2)\log  a_{-}]\). This explicit shift is what
permits a finite-precision rank-two call. Exact equality of the rounded
and original metrics is unnecessary.

All pullbacks, majorants, line equations, and intersections above are
linear algebra on the written modules. Their costs are polynomial in
their written dimensions and bit lengths. The proof sums over
potentially very large sets of \(c, w\) and lines, but the algorithm
performs none of these enumerations. The bit length of an accepted
\(\xi\) and of a rounded \(t\) must still be bounded in the improvement
step. The current theorem alone is not a height-reset argument.

Finally, the hypothesis excluding positive-degree \(H'\)-lines is a
hypothesis in a probabilistic lemma, not a promised input condition for
the final algorithm. The improvement procedure uses its contrapositive
together with independently verified outputs: it either obtains a
positive integral form, or accumulates linear equations retaining the
relevant high-degree flag line.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/IMPROVEMENT_TRIALS_AND_CANONICAL_FORM_ITERATION.md}{Chapter
27} bounds the probability of progress, and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RANK_TWO_ORACLES_AND_FIELD_TOWER_INDUCTION.md}{Chapter
30} constructs the rank-two oracle. None of the arguments above asserts
that an arbitrary original shortest vector receives appreciable
probability under \(D\).

\section{7. Source correspondence}\label{source-correspondence}

This is an expanded development of Definition 22.7, Proposition 22.8 and
Lemma 22.9, including the complete proof in Section 22.7, of the pinned
primary paper
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{Quasi-polynomial
quantum algorithms}, printed pages 139-140 and 147-148. The proof of the
Gaussian mass estimate and the integral dual conventions are developed
in the earlier Gaussian rounding chapter, rather than assumed as an
unexplained oracle.

The exact pullback, probability and cost assertions retain the primary
paper's scope. They concern the canonical integral-form construction.
The separate tensor-patch work uses canonical submodules as an equation
supplier once its geometric and arithmetic gates pass; this chapter does
not supply a minimum-bearing patch for every input.

\chapter{27. Improvement trials and the iteration of canonical integral
forms}\label{improvement-trials-and-the-iteration-of-canonical-integral-forms}

**WORKING CHAPTER 27 --- 10 December \(2026.*^{*}\) This chapter
assembles the preceding construction of a flag-vanishing form and the
rank-two pullback theorem into an improvement procedure. It proves the
conditional progress probabilities, the bound on the number of
iterations, and a simultaneous bound on all written heights. The
rank-two oracle is an explicit dependency: its construction by induction
along the field tower, in primary Section 23, is not proved here.

The procedure returns either an improved positive integral form or a
saturated submodule of a certified degree. Every completed output is
checked. Termination and expected cost require the stated Gaussian
sampling and correct rank-two oracle contracts. No probability of
sampling an original shortest vector is assumed.

\section{1. Actual modules, degrees and the
input}\label{actual-modules-degrees-and-the-input}

Let \(E\) be the totally real dyadic cyclotomic field of degree \(N\),
with ring of integers \(O\) and normalized trace
\(\operatorname{tr}=\operatorname{Tr}_{E/Q}/N\). Its distinguished
integral basis \(\theta _{1},\ldots ,\theta _{N}\) has trace Gram matrix
\(\operatorname{diag}(1,2,\ldots ,2)\), and \(|\theta _{a,v}|\le 2\) at
every real embedding \(v\). The normalized trace dual \(O^{\sharp}\)
satisfies \(2O^{\sharp} \subset O\). The ordinary dual of
\(O^{\sharp} \Sigma\) identifies with
\(\Sigma ^{\vee}=\operatorname{Hom}_{O}(\Sigma ,O)\), by
\(\xi  \to  \operatorname{tr}\) composed with \(\xi\).

Let \(U\) be an actual torsion-free \(O\)-module of native rank
\(\delta \ge 2\) with a written positive \(E\)-valued metric. Fix
integers

\begin{align*}
 & 0<g<\delta ,       4\le m=2j\le D,       t_{g}=g(\delta -g), \\
 & \Sigma =L_{m \omega _{g}}(U),       \Sigma '=L_{j \omega _{g}}(U).
\end{align*}

Write \(T,T'\) for their tensor metrics and
\(R=\operatorname{rank}_{O} \Sigma\). These are the actual Weyl lattices
acquired in the earlier chapters, including their coefficient ideals and
saturated associated quotients. At each embedding \(P_{v}\) denotes the
complex unit flag powers in \(\Sigma _{v} \otimes C\). In particular
\(P_{v}\) contains real flag powers. The representation is irreducible,
and the compact unitary group acts transitively on \(P_{v}\).

A majorized integral form is a triple \((\phi ,G,s)\), where \(\phi\) is
a symmetric \(O\)-valued form, positive at every embedding, \(G\) is a
positive \(E\)-valued metric, \(s>0\) is rational, and

\begin{align*}
 & \operatorname{Tr}(G_{v}^{-1}\phi _{v})\le 1,       \sup _{p \in  P_{v}} G_{v}(p,\overline{p})\le s. \tag{1}
\end{align*}

The trace in the first inequality is the matrix trace at one embedding,
not the normalized field trace. Positivity implies \(\phi \le G\).
Averaging \(p \otimes  \overline{p}\) over the unitary orbit gives
\(T_{v}^{-1}/R\); hence the second inequality implies
\(\operatorname{Tr}(T_{v}^{-1}G_{v})\le Rs\) and therefore

\begin{align*}
 & G_{v}\le Rs T_{v}. \tag{2}
\end{align*}

For a saturated rank-one module \(Y=c y\), its degree is

\begin{align*}
 & \operatorname{deg}_{H} Y=-(1/N)\log  \operatorname{Nm}(c)-(1/(2N))\sum _{v} \log  H_{v}(y,y). \tag{3}
\end{align*}

Scaling a squared metric by a positive scalar a changes degree by
\(-(1/2)\log a\). Comparisons of degrees below will be implemented by
rational norm products, not floating-point logarithms.

The input includes a majorized form on \(\Sigma\) and majorized forms
\((\phi _{\alpha},G_{\alpha},s_{\alpha})\) on the component modules
\(\Sigma _{\alpha}\) indexed by the nonempty even labels
\(\alpha  \in  P_{j}\). The previously acquired positive weights
\(w_{\alpha}\) obey the supplied bound

\begin{align*}
 & \sum _{\alpha  \in  P_{j}} w_{\alpha} \sqrt{s_{\alpha}}\le B_{\mathrm{sum}}, \tag{4}
\end{align*}

where \(B_{\mathrm{sum}}=\exp (\Omega _{\mathrm{sum}})\) is a written
positive power of two. The construction needs (4), rather than an
asymptotic estimate for these weights. The separate weight estimate used
later in the canonical algorithm has the additional hypothesis
\(m\ge 2^{\delta ^{2}}\).

\section{2. The two oracle contracts and fixed
parameters}\label{the-two-oracle-contracts-and-fixed-parameters}

An admitted Gaussian sampling instance on an ordinary integral lattice
\((L,b)\) has a positive rational metric \(S\), a rational center, and
\(\epsilon\) in \(\{1/4,1/8\}\), with

\begin{align*}
 & \operatorname{Tr}(S^{-1}b)\le 1/(4 \log (2/\epsilon )). \tag{5}
\end{align*}

For an instance of \(\beta '\) bits the sampling oracle returns an
element of \(L^{\vee}\) of at most \((\beta ')^{c_{s}}\) bits. A
Gaussian oracle has, conditionally on every preceding history, total
variation distance at most \(\epsilon\) from the specified lattice
Gaussian. The proved sampler supplies this contract in expected
quasi-polynomial time in the ordinary rank and fixed polynomial
dependence on \(\beta '\). The finite output bound is part of the
contract; an ideal Gaussian itself has unbounded support.

For a power of two \(r\) and \(t \in  E\) put

\begin{align*}
 & g_{r,t}(z_{1},z_{2})=r(z_{1}-tz_{2})^{2}+z_{2}^{2}/r. \tag{6}
\end{align*}

This metric on \(O^{2}\) has determinant one at each place. A correct
rank-two oracle, at a nonnegative \(\kappa\) specified by the rational
number \(\exp (2\kappa )\), returns one of:

\begin{itemize}
\tightlist
\item
  an \(O\)-valued symmetric form \(h\) with
  \((1/3)g_{r,t}\le h\le a_{0} \exp (2\kappa )g_{r,t}\);
\item
  a saturated rank-one submodule \(\ell\) of \(O^{2}\) with
  \(\operatorname{deg}_{g_{r,t}} \ell >\kappa\).
\end{itemize}

All comparisons hold at every embedding. The oracle may be randomized
and depend on the complete history. Correctness means that every
returned answer satisfies its alternative. Its construction and running
time remain dependencies. As in primary Definition \(17.7, a_{0}\) is a
fixed dyadic upper approximation to \(C_{a} \Theta _{0}(N)^{4}\), with
\(\Theta _{0}(N)=17N \sqrt{\log (2N^{2})}\) and a fixed \(C_{a}\ge 6\)
supplied by the later tower theorem. In particular \(a_{0}\) is
polynomial in \(N\). The oracle is not required to return a shortest
vector.

Choose a sufficiently large power of two \(\Theta\) from

\begin{align*}
 & \Delta =2^{\delta ^{2}} N \lceil \log _{2} D\rceil ,       \Theta  \in  [\Delta ^{C},4\Delta ^{C}], \\
 & r=\Theta ^{11},       \exp (2\kappa )=\Theta ^{4},       c_{Q}=22 \log  \Theta . \tag{7}
\end{align*}

The absolute constant \(C\) is chosen after the fixed constants of the
two preceding chapters and the rank-two contract. It enforces all their
parameter guards, as well as

\begin{align*}
 & \Theta \ge (2048/9)N^{2}, \\
 & \Theta \ge 128*2^{2t_{g}}*N^{2}*\log (80N n_{Z}), \\
 & \Theta ^{2}\ge 1728a_{0},       \Theta ^{18}\ge 384, \\
 & \sqrt{\Theta }\ge 100000N. \tag{8}
\end{align*}

Here \(n_{Z}\) is the finite norming-set bound from the quantitative
tensor chapter; log \(n_{Z}=O(\delta ^{2} \log (\delta  m))\). No set of
\(n_{Z}\) points is enumerated. Fixed rational upper bounds for the
logarithms suffice in selecting \(\Theta\). These are polynomial guards
in \(\Delta\), so one absolute \(C\) suffices, and

\begin{align*}
 & c_{Q}=O(\log (2N)+\delta ^{2}+\log  \log  D). \tag{9}
\end{align*}

The quantities \(\Theta ,r,\exp (2\kappa )\) and \(\exp (c_{Q})\) are
powers of two. The logarithms \(\kappa\) and \(c_{Q}\) are notation for
their rational exponentials.

\section{3. A height reset for majorized
forms}\label{a-height-reset-for-majorized-forms}

We first prove the height-reset operation used at the start and after
every successful improvement. It is the operative construction of
primary Lemma 17.4.

**Lemma \(1.*^{*}\) Let \((\Sigma ,T)\) have \(\beta _{\Sigma}\) bits,
let \((\phi ,G,s)\) satisfy (1), and let \(s'\) be a power of two with
\(s'\ge 4s\). One can compute a positive \(E\)-valued metric \(G'\) such
that \((\phi ,G',s')\) satisfies (1), and the entire triple has at most

\begin{align*}
 & (\beta _{\Sigma}+|\log  s|+|\log  s'|+1)^{C} \tag{10}
\end{align*}

bits. The computation is polynomial in its written input. The output
bound does not depend on the old denominators of \(G\).

\textbf{Proof.} Set \(G_{1}=G+sT\). Equation (2) gives
\(sT\le G_{1}\le s(R+1)T\), while the flag bound is at most \(2s\).
Rational definiteness algorithms give a power-of-two lower bound
\(\tau _{0}=2^{-\operatorname{poly}(\beta _{\Sigma})}\) for all
eigenvalues of the matrices \(T_{v}\) in the written \(E\)-basis. Choose
a power of two \(\epsilon\) with

\begin{align*}
 & s \tau _{0}/8<RN \epsilon \le s \tau _{0}/4.
\end{align*}

Round the \(\theta\)-coordinates of the symmetric entries of \(G_{1}\)
to nearest multiples of \(\epsilon\), using the same rounded entry on
the two sides of the diagonal. Call the result \(G_{2}\). Each entry
changes by at most \(N \epsilon\) at every embedding. Thus

\begin{align*}
 & -(s/4)T\le G_{2}-G_{1}\le (s/4)T, \\
 & (3/4)G_{1}\le G_{2}\le (5/4)G_{1}.
\end{align*}

Put \(G'=(4/3)G_{2}\). Then \(G\le G_{1}\le G'\le (5/3)G_{1}\), so its
trace bound is at most one and its flag bound is at most
\((10/3)s\le s'\). Its coordinates lie in the fixed grid
\((4\epsilon /3)Z\). Their magnitudes are at most \(C sR|T|\), and

\begin{align*}
 & sR|T|/\epsilon \le 8R^{2}N|T|/\tau _{0}.
\end{align*}

This proves the height bound for \(G'\). Finally \(\phi\) is
\(O\)-valued on the actual module and satisfies
\(\phi \le G'\le (5/3)s(R+1)T\). The group of \(O\)-valued symmetric
forms is a written rational lattice, computed from the coefficient
ideals of \(\Sigma\). A bound on all embeddings in this fixed lattice
gives the same polynomial height bound for \(\phi\). Integrality is
essential to this last inference: magnitude alone would not bound
denominators of an arbitrary rational form. This proves (10). □

The least power of two \(s'\ge 4s\) satisfies \(s'<8s\). Thus an initial
reset increases the logarithm of the bound by less than log \(8<3\). In
every later use we reset to a prescribed dyadic \(s'\), rather than
repeatedly multiplying uncontrolled rational denominators.

\section{4. The fixed preparation of one improvement
step}\label{the-fixed-preparation-of-one-improvement-step}

Suppose the current bound \(s\) is a power of two and define

\begin{align*}
 & B=\exp (\Omega )=\Theta ^{-22}s.
\end{align*}

Assume (4) with \(B\) in place of \(B_{\mathrm{sum}}\). Choose a power
of two \(L\) with \(\sqrt{\Theta  B}\le L\le 4\sqrt{\Theta  B}\), and
put

\begin{align*}
 & \lambda =L^{2},       k=r\Theta ,       I=kL.
\end{align*}

The preceding flag-completion chapter constructs \(q, \chi\) and \(G\),
with no rank-two call, such that

\begin{align*}
 & q \text{ is } \text{ symmetric } \text{ and } O-\text{ valued },       \chi  \in  \Sigma ^{\vee}, \\
 & K=q+\chi ^{2}/k^{2}>0,       K\ge (\lambda /(16R))T, \\
 & \operatorname{Tr}(G_{v}^{-1}K_{v})\le 1,       \Vert G_{v}\Vert _{P}\le \Theta  \lambda , \tag{11} \\
 & q(p,p)=0 \text{ for } \text{ every } flag \mathrm{power} \text{ over } E, \\
 & \Vert \chi _{v}\Vert _{P}\le 5I/4,       |\chi _{v}(p)|\ge 3I/4 \text{ for } \text{ real } p \in  P_{v}.
\end{align*}

Every saturated rank-one module of positive \(K\)-degree is a flag line:
all its nonempty component equations \(R_{\alpha}(y \otimes  y)=0\)
hold. The notation \(R_{\alpha}\) here denotes the component map, not
the rank \(R\).

That chapter supplies an actual construction with exact acceptance
tests, expected at most \(2(1+|P_{j}|)\) Gaussian calls, and expected at
most two random-sign trials in each of its prescribed low-rank rounds.
Its simultaneous height bounds apply to the complete preparation, not
merely to one correction. We use this proved construction once per
improvement step; \(q,\chi ,G\) remain fixed throughout the trials of
that step.

Let \(\Gamma =\ker  \chi\) and \(\Phi '=128N G\). Linear algebra over
\(E\) gives the unique \(u\) with \(\chi (u)=1\) that is
\(\Phi '\)-orthogonal to \(\Gamma\). The lower bound on \(\chi\) at real
flags and the minimizing property of \(u\) give

\begin{align*}
 & \Phi '_{v}(u,u)\le  (16/9)*128N\Theta  \lambda /I^{2} \\
 & =(2048/9)N/(\Theta  r^{2})\le 1/(N r^{2}). \tag{12}
\end{align*}

Set

\begin{align*}
 & \Phi =\Phi '+(256N-\Phi '(u,u))\chi ^{2}, \\
 & D[\xi ] \mathrm{proportional} \text{ to } \exp (-\pi  \Vert \xi \Vert _{\Phi ^{-1}}^{2}), \\
 & \xi  \in  \Sigma ^{\vee}. \tag{13}
\end{align*}

Thus \(\Phi =\Phi '\) on \(\Gamma , u\) remains orthogonal to
\(\Gamma\), and \(\Phi _{v}(u,u)=256N\). The distinguished squared
scalar width is \(256N\); its width is \(16\sqrt{N}\).

The form \(Q=q+\chi ^{2}\) is \(O\)-valued and positive, since
\(k\ge 1\) and \(Q\ge K\). Moreover
\(Q\le K+\chi ^{2}, \Phi \ge \Phi '\), and
\(\Phi _{v}^{-1}(\chi ,\chi )=1/(256N)\), so

\begin{align*}
 & \sum _{v} \operatorname{Tr}(\Phi _{v}^{-1}Q_{v})\le 1/128+1/256=3/256<1/64. \tag{14}
\end{align*}

On the ordinary lattice \(O^{\sharp} \Sigma , b=4\operatorname{tr}(Q)\)
is integral and positive: \(4(O^{\sharp})^{2} \subset  O\) and
\(\operatorname{tr}(O) \subset Z\). Its trace against
\(\operatorname{tr}(\Phi )\) is at most \(3/64<1/16\), which satisfies
(5) at \(\epsilon =1/8\). Every trial therefore uses a valid, fixed
sampling instance of ordinary rank \(NR\). No arbitrarily small error is
requested at this fixed width.

For analysis, define the additional fixed quantities

\begin{align*}
 & \kappa '=\kappa -(1/2)\log (3/2), \\
 & (k')^{2}=(2/9)r\Theta ^{4}, \\
 & U''=3r\Theta ^{2} \lambda , \\
 & H'=q+2\chi ^{2}/(k')^{2}. \tag{15}
\end{align*}

Only \((k')^{2}\) occurs in the algorithmic forms; a rational square
root is unnecessary. We have \(\kappa '\ge 0, 0<k'\le k, H'\ge K\), and

\begin{align*}
 & (k')^{2}=I^{2} \exp (2\kappa ')/U''.
\end{align*}

Whether \(H'\) has a positive-degree line is used only to prove
progress. The algorithm does not decide this alternative in advance.

\section{5. Shear-invariant events and the tail
test}\label{shear-invariant-events-and-the-tail-test}

For \(\xi\) put \(t=\xi (u), \xi ^{\circ}=\xi-t\chi\), and
\(f=(\xi ,\chi ):\Sigma  \to  O^{2}\). Then

\begin{align*}
 & g_{r,t} \text{ composed } \text{ with } f = r(\xi ^{\circ})^{2}+\chi ^{2}/r. \tag{16}
\end{align*}

Adding a \(\chi\) with a in \(O\) to \(\xi\) leaves \(\xi ^{\circ}\) and
\(\xi\) restricted to \(\Gamma\) unchanged. It replaces \(t\) by
\(t+a\); the integral shear \((z_{1},z_{2})\to (z_{1}+az_{2},z_{2})\) is
an isometry of the two resulting rank-two lattices. Consequently every
event determined by \(\xi ^{\circ}\), the degrees of their saturated
lines, and \(\xi\) restricted to \(\Gamma\) is invariant under this
replacement.

After sampling, we reduce every \(\theta\)-coordinate of \(t\) to
(\(-1/2,1/2\){]} by this integral shear. The reduced \(\xi\) need not
have law \(D\). Nevertheless, for each invariant event its conditional
probability differs from its probability under the ideal law \(D\) by at
most \(1/8\). This follows directly from the conditional total-variation
contract before the shear. We will use a single such error bound for
each union of invariant bad events; no independence between tests is
claimed.

The exact tail test is

\begin{align*}
 & -\Theta  L T'\le \iota _{0}(\xi ^{\circ})\le \Theta  L T'. \tag{17}
\end{align*}

The quantitative tensor norm theorem implies
\(\Vert \xi ^{\circ}_{v}\Vert _{P}\le \Theta  L\) whenever (17) holds.
It also supplies finite sets \(Z_{v}\), of total size at most
\(Nn_{Z}\), such that the operator norm squared of \(\iota _{0}\) is
bounded by \(2^{2t_{g}}\) times the largest squared evaluation on
\(Z_{v}\).

For \(z \in  Z_{v}\) set \(z^{\circ}=z-\chi (z)u\). This is its
\(\Phi '\)-orthogonal projection to \(\Gamma _{v} \otimes C\). Hence

\begin{align*}
 & \Phi _{v}(z^{\circ},\overline{z}^{\circ})\le \Phi '_{v}(z,\overline{z})\le 128N\Theta  \lambda , \\
 & \xi _{v}^{\circ}(z)=\xi _{v}(z^{\circ}).
\end{align*}

The Gaussian functional tail proved in the rounding chapter bounds the
probability that \(|\xi _{v}(z^{\circ})|^{2}\) exceeds
\(xN \Phi _{v}(z^{\circ},\overline{z}^{\circ})\) by \(5\exp (-x)\). At
\(x=\log (80Nn_{Z})\), a union bound and (8) give

\begin{align*}
 & \Pr _{D}[(17) \text{ fails }]\le 1/16. \tag{18}
\end{align*}

The finite sets are an analytic norm certificate. The algorithm tests
the two positive-semidefinite matrix inequalities in (17), and does not
enumerate them.

\section{6. Dyadic rounding and verification of a rank-two
answer}\label{dyadic-rounding-and-verification-of-a-rank-two-answer}

Round the reduced \(\theta\)-coordinates of \(t\) to nearest multiples
of \(1/(16N r)\), obtaining \(\widetilde{t}\). At every embedding,
\(|r(t_{v}-\widetilde{t}_{v})|\le 1/16\). In the real coordinates
\(y_{1}=\sqrt{r}(z_{1}-t_{v} z_{2}), y_{2}=z_{2}/\sqrt{r}\), write
\(x=r(t_{v}-\widetilde{t}_{v})\). Then

\begin{align*}
 & g=y_{1}^{2}+y_{2}^{2},       \widetilde{g}=(y_{1}+xy_{2})^{2}+y_{2}^{2}, \\
 & |\widetilde{g}-g|\le (|x|+x^{2})g\le (17/256)g<(1/8)g.
\end{align*}

In particular the convenient weaker bounds are

\begin{align*}
 & (2/3)g\le \widetilde{g}\le (3/2)g. \tag{19}
\end{align*}

Call the rank-two oracle on \((O^{2},\widetilde{g})\) and \(\kappa\).
Check its answer before using it. For a form, test symmetry,
\(O\)-integrality, and both inequalities of the form alternative. For a
line, test rank one, inclusion in \(O^{2}\), saturation, and its strict
degree inequality. Rational trace-form definiteness, ideal/HNF
arithmetic and norm products make all these tests exact. For example
\(\exp (-2N \operatorname{deg} \ell )\) is a rational product of an
ideal norm squared and the field norm of its rank-one Gram entry;
comparison with \(\exp (2\kappa )=\Theta ^{4}\) is therefore rational.

If an answer fails a test, discard the trial. This guarantees sound
outputs even for incorrect oracle answers. No termination or bounded
processing time for arbitrarily long malformed answers is inferred. For
the resource theorem we use the stipulated correct oracle with its
standard written encoding, and charge its call cost separately.

The rounded coordinates lie in {[}-1,1{]}, their denominator divides
\(16N r\), and

\begin{align*}
 & \widetilde{g} \text{ has } \text{ matrix } \begin{bmatrix}r&-r\widetilde{t}\\-r\widetilde{t}&r\widetilde{t}^{2}+1/r\end{bmatrix}.
\end{align*}

Its entries belong to \((16N r)^{-2}O\) and have bounded embedding size
\(O(rN^{2})\). Their entire encoding has \(O(N \log (2N r))\) bits; the
two ideals \(O\) require \(O(N^{2})\) bits. Since log \(r=c_{Q}/2\),
each oracle query has

\begin{align*}
 & O(N(N+c_{Q})) \text{ bits }, \tag{20}
\end{align*}

independent of the original metric height and of the trial number. The
additional parameter \(\exp (2\kappa )=\Theta ^{4}\) has \(O(c_{Q})\)
bits.

\section{7. The complete trial and soundness of its
outputs}\label{the-complete-trial-and-soundness-of-its-outputs}

At the beginning of the improvement step set \(J=\Sigma _{E}\). Store
\(J\) by the HNF basis of the attained lattice \(\Sigma  \cap  J\).
Repeat the following trial.

\begin{enumerate}
\tightlist
\item
  Sample on (13) with \(\epsilon =1/8\) and perform the exact integral
  shear reduction of \(t\).
\item
  If (17) fails, end this trial without changing \(J\).
\item
  Round \(t\) as in Section 6, call the rank-two oracle, and check its
  answer. If it fails, end the trial without changing \(J\).
\item
  On a form answer \(h\), construct the pullback form and majorant
  below, reset its height by Lemma 1 to the bound \(\Theta ^{-2}s\), and
  return it.
\item
  On a line answer \(\ell\), write \(\ell _{E}=E(z_{\ell},1)\), replace
  \(J\) by \(J \cap  \ker (\xi -z_{\ell} \chi )\), and continue if
  \(\dim _{E} J\ge 2\). If its dimension is at most one, test
  \(Y=\Sigma  \cap  J\). Return its underlying saturated rank-\(g\)
  module \(W\) only if \(Y\) has rank one,
  \(2\operatorname{deg}_{T} Y\ge \Omega\), and every
  \(R_{\alpha}(y \otimes  y)=0\). If these tests fail, reset
  \(J=\Sigma _{E}\) and begin another trial.
\end{enumerate}

The number \(z_{\ell}\) exists: the saturated horizontal line \(O(1,0)\)
has degree \(-(1/2)\log r<0\) even for \(\widetilde{g}\), whereas an
accepted line has degree greater than \(\kappa \ge 0\).

For the form branch put \(a=(3/2)a_{0}\Theta ^{4}\). Equations (19) and
the checked inequalities give \((2/9)g\le h\le ag\). Since
\(k^{2}=r^{2}\Theta ^{2}\) and \(2r\Theta ^{2}\ge 9\),

\begin{align*}
 & \chi ^{2}/k^{2}\le (2/9)\chi ^{2}/r\le (2/9)g \text{ composed } \text{ with } f\le h \text{ composed } \text{ with } f.
\end{align*}

The upper bound in (16) on unit flags is

\begin{align*}
 & r(\Theta  L)^{2}+(5I/4)^{2}/r=(41/16)r\Theta ^{2}\lambda \le U''.
\end{align*}

The preceding pullback theorem consequently makes

\begin{align*}
 & \phi _{\mathrm{new}}=q+h \text{ composed } \text{ with } f, \\
 & G_{\mathrm{new}}=3G+3ar(\xi ^{\circ})^{2}+(3a/r)\chi ^{2}, \\
 & s_{\mathrm{new}}=3\Theta  \lambda +3aU'' \tag{21}
\end{align*}

a positive integral majorized form. In particular all \(O\)-integrality
is preserved on the actual \(\Sigma\). Using \(\lambda \le 16\Theta  B\)
and \(r=\Theta ^{11}\),

\begin{align*}
 & s_{\mathrm{new}}=3\Theta  \lambda +(27/2)a_{0}\Theta ^{17}\lambda \\
 & \le 48\Theta ^{2}B+216a_{0}\Theta ^{18}B \\
 & \le (1/4)\Theta ^{20}B=(1/4)\Theta ^{-2}s. \tag{22}
\end{align*}

The last step is precisely the two middle guards of (8). Lemma 1 is
therefore applicable with \(s'=\Theta ^{-2}s\).

For the line branch the acquired flag equations recognize \(y\) as a
flag power over \(E\). The actual lattice recognition theorem supplies a
saturated \(W \subset  U\) of rank \(g\) with

\begin{align*}
 & Y=(\bigwedge^{g} W)^{\otimes  m},       \operatorname{deg}_{T} Y=m \operatorname{deg} W. \tag{23}
\end{align*}

This is equality of actual modules, not merely their \(E\)-spans.
Therefore every returned section satisfies
\(2m \operatorname{deg} W\ge \Omega\). These soundness assertions
require no probabilistic assumption on either oracle; every use of an
answer follows the indicated exact tests.

\section{8. Progress when H' has no positive-degree
line}\label{progress-when-h-has-no-positive-degree-line}

Suppose that no saturated rank-one module of \(\Sigma\) has positive
\(H'\)-degree. The exceptional-line theorem of the preceding chapter
applies with \(k'\) from (15). Define

\begin{align*}
 & s_{0}^{2}=\max _{v} \Phi '_{v}(u,u)+256N/(k')^{2}, \\
 & B_{0}=\max \{1,\sqrt{N}*r*s_{0}\}.
\end{align*}

The square root here encloses \(N\) alone: the factor is \(\sqrt{N}\)
times \(r\) times \(s_{0}\). For the ideal law \(D\) that theorem gives

\begin{align*}
 & \Pr [\text{ there } \text{ is } a g_{r,t}-\text{ line } \text{ of } \mathrm{degree} \text{ at } \text{ least } \kappa '] \\
 & \le (3/2)[2^{11/2}B_{0} \exp (-2\kappa ')]^{N}. \tag{24}
\end{align*}

By \((12), \sqrt{N}r \sqrt{\max _{v} \Phi '_{v}(u,u)}\le 1\). Also

\begin{align*}
 & \sqrt{N}r*(16\sqrt{N}/k')=24\sqrt{2}N\Theta ^{7/2}.
\end{align*}

Thus \(B_{0}\le 1+24\sqrt{2}N\Theta ^{7/2}\), and

\begin{align*}
 & \exp (-2\kappa ')B_{0} \\
 & \le (3/2)\Theta ^{-4}+36\sqrt{2}N\Theta ^{-1/2} \\
 & \le (3/2)\Theta ^{-4}+51N\Theta ^{-1/2}.
\end{align*}

The last guard of (8) makes \(2^{11/2}\) times this quantity less than
\(1/12\). Hence (24) is at most \((3/2)(1/12)^{N}\le 1/8\). This proof
sums over lines only analytically; no line list is computed.

If the exceptional event does not occur, an accepted line for
\(\widetilde{g}\) is impossible. Indeed (19) implies

\begin{align*}
 & \operatorname{deg}_{\widetilde{g}} \ell \le \operatorname{deg}_{g} \ell +(1/2)\log (3/2),
\end{align*}

so degree greater than \(\kappa\) would imply
\(\operatorname{deg}_{g} \ell >\kappa '\). A correct rank-two answer
must then be a form. The union of the exceptional event and the failure
of (17) is shear-invariant. By (18) and one conditional total-variation
allowance, every trial returns a form with conditional probability at
least

\begin{align*}
 & 1-1/8-1/16-1/8=11/16\ge 1/2. \tag{25}
\end{align*}

This holds after any history, including previous rank-two answers. It
bounds the expected number of trials in this case by two.

\section{9. Progress when a positive-degree H'-line
exists}\label{progress-when-a-positive-degree-h-line-exists}

Fix a saturated line \(Y_{0}=c y_{0}\) of positive \(H'\)-degree. It is
used only in the proof and is not supplied to the algorithm. Since
\(H'\ge K\), its \(K\)-degree is positive too. The completion theorem
implies the flag equations for \(y_{0}\), hence \(q\) vanishes on this
line. Every real localization is spanned by a real unit flag. There
\(2\chi ^{2}\ge (9/8)I^{2}T\ge I^{2}T\), so

\begin{align*}
 & H' \mathrm{restricted} \text{ to } Y_{0} \ge  (I/k')^{2} T \\
 & = U''\exp (-2\kappa ')T.
\end{align*}

Degree scaling yields

\begin{align*}
 & 2\operatorname{deg}_{T} Y_{0}>\log (U''\exp (-2\kappa '))\ge \Omega , \tag{26}
\end{align*}

because \(U''\exp (-2\kappa ')=(9/2)r\Theta ^{-2}\lambda \ge B\).

Every accepted line \(\ell\) has
\(\operatorname{deg}_{g} \ell >\kappa '\). If \(f(Y_{0})\) were not
contained in \(\ell\), the pullback line inequality from the preceding
chapter would give

\begin{align*}
 & \operatorname{deg}_{T} Y_{0}+\operatorname{deg}_{g} \ell \le (1/2)\log  U'',
\end{align*}

contradicting (26). Thus every accepted equation \(\xi -z_{\ell} \chi\)
annihilates \(Y_{0}\). The space \(J\) always contains \(Y_{0}\). If
\(\dim  J\le 1\), its attained lattice is exactly \(Y_{0}\) and all
return tests pass. In this case the reset of \(J\) can never occur.

We include the anti-concentration argument needed for an actual
dimension decrease. For an ordinary integral \((L,b)\) and positive
\(S\) with \(\operatorname{Tr}(S^{-1}b)\le 1/16\), the centered dual
Gaussian satisfies

\begin{align*}
 & \Pr [\xi (e)=0]\le 3/4 \tag{27}
\end{align*}

for every nonzero real \(e\). Rescale \(e\) so \(S(e,e)=1\). The zero
indicator is at most \(\exp (-\pi  \xi (e)^{2})\). Its expectation is
the quotient of the centered dual masses for \(S^{-1}+e e^{t}\) and
\(S^{-1}\). The inverse of the first form is

\begin{align*}
 & S'=S-(1/2)S(e,.)^{2}\ge S/2,       \det  S'=(\det  S)/2.
\end{align*}

Thus \(\operatorname{Tr}((S')^{-1}b)\le 1/8\). The previously proved
Gaussian mass lemma gives \(\rho _{S'}(L)\le 1.01\). Poisson summation
bounds the expectation by \(1.01/\sqrt{2}<3/4\), proving (27). No
integrality of \(e\) and no conditioning on the tail test have been
used.

Before every unfinished trial \(\dim  J\ge 2\), whereas \(\ker  \chi\)
has codimension one. Choose a nonzero \(e \in  J \cap  \Gamma _{E}\) as
a deterministic function of the history. Apply (27) to
\(L=O^{\sharp} \Sigma , b=4\operatorname{tr}(Q), S=\operatorname{tr}(\Phi )\),
using (14). The field equality \(\xi (e)=0\) implies the ordinary
equality \(\operatorname{tr}(\xi (e))=0\). Its probability under \(D\)
is at most \(3/4\).

If \(\xi (e)\) is nonzero and the tail test passes, a correct oracle
either returns a form, completing the step, or a line whose equation is
nonzero on \(e\) and therefore strictly decreases \(\dim  J\). Both bad
events are shear-invariant. Their union, followed by the conditional TV
bound, gives a probability at least

\begin{align*}
 & 1-3/4-1/16-1/8=1/16 \tag{28}
\end{align*}

of returning an output or decreasing dimension. Independence of
\(\xi (e)\), the tail test, and the chosen oracle answer is neither
needed nor asserted.

\textbf{Theorem 2 (one improvement step).} Every output is a reset
majorized form of bound \(\Theta ^{-2}s\), or a saturated \(W\) of rank
\(g\) with \(2m \operatorname{deg} W\ge \Omega\). Under the Gaussian and
correct rank-two contracts, conditionally on the history at entry to the
step, the expected number of trials is at most \(16R\), and the step
terminates with probability one.

\textbf{Proof.} Soundness was proved in Section 7. In the first case
(25) gives the bound two. In the second case \(J\) never loses \(Y_{0}\)
and never resets. There are at most \(R-1\) strict decreases before a
section is returned; a form can terminate sooner. The conditional
probability of an output or a decrease is at least \(1/16\) at every
unfinished trial. The expected waiting time for each such progress event
is at most 16, by the product bound on conditional failure
probabilities. At most \(R\) such events suffice, giving \(16R\). The
same geometric tail argument gives almost-sure termination. This proof
allows all calls to adapt to the preceding history. □

\section{10. Iterating the improvement}\label{iterating-the-improvement}

Keep the component majorants and \(B_{\mathrm{sum}}\) in (4) fixed.
Reset the initial majorized form on \(\Sigma\) by Lemma 1, choosing the
least power of two \(s\ge 4s_{\mathrm{in}}\). While

\begin{align*}
 & s>\Theta ^{22} B_{\mathrm{sum}}, \tag{29}
\end{align*}

execute an improvement step. Return any section it produces; otherwise
replace the current majorant by the returned reset one. When (29) fails,
return the current majorized form.

Every called step has \(B=\Theta ^{-22}s>B_{\mathrm{sum}}\), so the
weighted input condition is valid. A returned section satisfies
\(2m \operatorname{deg} W\ge \Omega >\Omega _{\mathrm{sum}}\). A final
form satisfies

\begin{align*}
 & s\le \Theta ^{22} B_{\mathrm{sum}},       \log  s\le \Omega _{\mathrm{sum}}+c_{Q}. \tag{30}
\end{align*}

Let \(\Omega _{\mathrm{in}}=\log  s_{\mathrm{in}}\). Initially log
\(s<\Omega _{\mathrm{in}}+3\). Every completed form step subtracts 2log
\(\Theta \ge 1\) from this number. Before the \(k\)-th step, log
\(s>\Omega _{\mathrm{sum}}+c_{Q}\ge \Omega _{\mathrm{sum}}+3\).
Consequently \(k-1<\Omega _{\mathrm{in}}-\Omega _{\mathrm{sum}}\)
whenever this step is reached. The following convenient bound covers all
cases:

\begin{align*}
 & \text{ number } \text{ of } \mathrm{improvement} \text{ steps } \le 2+\max \{0,\Omega _{\mathrm{in}}-\Omega _{\mathrm{sum}}\}. \tag{31}
\end{align*}

This is a deterministic bound on the number of steps reached in any
execution, even if an oracle prevents one of them from terminating. The
implementation compares powers of two and subtracts their binary
exponents. It does not scan the numerical value of \(s\) or
\(B_{\mathrm{sum}}\).

\textbf{Theorem 3 (conditional improvement procedure).} Given the actual
modules and majorants of Section 1, the procedure returns a majorized
form obeying (30), computed by Lemma 1, or a saturated rank-\(g\)
section with \(2m \operatorname{deg} W\ge \Omega _{\mathrm{sum}}\).
Every returned output is sound. With Gaussian sampling and a correct
rank-two oracle it terminates almost surely, uses at most (31)
improvement steps, and has conditional expected trial count at most
\(16R\) per step. Its rank-two calls obey (20), with \(r\) and
\(\kappa\) depending only on \(N,\delta ,D\) and the fixed oracle
constant.

This proves the improvement interface of primary Proposition 17.9. It
does not construct the rank-two oracle, the subsequent
canonical-filtration routine, or the final Find/Approx algorithms.

\section{11. Heights, rejected trials and the total
cost}\label{heights-rejected-trials-and-the-total-cost}

Let \(\beta\) include the original module and metric, every supplied
majorant, the component data, and the written scalar bounds. Put

\begin{align*}
 & L_{\mathrm{size}}=(1+2D)^{C_{0} \delta ^{2}}, \\
 & X=N L_{\mathrm{size}} (\beta +1), \\
 & D_{G}=\max (NR, \max _{\alpha} N \operatorname{rank}_{O} \Sigma _{\alpha}).
\end{align*}

The constant \(C_{0}\) is large enough for the actual representation
lattices, all component maps, and the finite norm certificates acquired
in the preceding chapters. Their acquisition has polynomial cost in
\(L_{\mathrm{size}} \beta\). All polynomial exponents below are
absolute, apart from the fixed sampler output exponent \(c_{s}\).

First, the current powers of two have uniformly bounded logarithms. They
start below \(8s_{\mathrm{in}}\), decrease by \(\Theta ^{2}\), and, if a
form step crosses the stopping threshold, the new value is still greater
than \(\Theta ^{20} B_{\mathrm{sum}}\). An input already below threshold
needs only its initial reset. Thus \textbar log \(s|\) throughout is
bounded by the original logarithmic data and \(O(\log  \Theta )\). The
same holds for \(B,\lambda ,k,I\) and all scalar scales. Their numerical
iteration counts in the preparation are those already charged in the
flag-completion chapter; binary length is not substituted for an actual
number of summands or rounds.

Second, Lemma 1 bounds every majorized form passed between improvement
steps using the fixed \((\Sigma ,T)\) and these logarithmic bounds. The
component majorants remain the originally supplied ones. Hence the
preparation theorem is always invoked on \(X^{C}\) bits, with one fixed
exponent. Its random-sign loop and filtered rounding families already
have simultaneous height bounds. Applying a fresh polynomial bound
recursively to the previous output height is unnecessary and would not
suffice.

Third, within a trial loop \(Q\) and \(\Phi\) remain fixed. By the
sampler contract every accepted or rejected sampling answer has
\(X^{C}\) bits. Computing \(t\), its integral shear and \(\xi ^{\circ}\)
uses only polynomial-time field arithmetic on these fixed inputs. A
correct form answer \(h\) has bounded embedding norm because
\(h\le a_{0}\Theta ^{4}g_{\operatorname{tilde}}\), and belongs to the
actual lattice of \(O\)-valued forms; hence its coefficients have
polynomial height. A correct line answer has degree greater than
\(\kappa \ge 0\), so its canonical HNF basis has polynomial height in
the bounded query metric. This is the operative bounded-degree submodule
estimate of primary Lemma \(C.6(c)\). Computing \(z_{\ell}\) preserves a
polynomial height bound.

Only \(\Sigma  \cap  J\) passes between trials. Before a reset, retain a
maximal independent set of its defining field equations. There are at
most \(R\) of them, each already bounded in height. Compute the attained
kernel from these rows in the original fixed basis. Integer kernel and
HNF minor bounds give an \(X^{C}\)-bit basis, as in primary Lemma
\(C.6(e)\). This simultaneously bounds every intermediate \(J\); it does
not iterate an uncontrolled height exponent. The returned \(W\) is
computed from this attained flag line by the already priced exact
recognition procedure.

All degree and definiteness comparisons are exact. In a pseudo-basis
\(W=\sum  b_{i} f_{i}\),

\begin{align*}
 & \exp (-2N \operatorname{deg}_{H} W)=\operatorname{Nm}(\prod _{i} b_{i})^{2} \operatorname{Nm}(\det (H(f_{i},f_{l}))). \tag{32}
\end{align*}

For the comparisons here the other exponential is a written rational
power of two, so integer/rational product comparison decides the
inequalities. Positive-semidefinite inequalities over \(E\) are
equivalent to those of the rational normalized-trace matrix. Neither the
progress proof nor the implementation relies on a numerical tolerance
around zero.

For a quantitative expected-cost statement, let \(T_{\mathrm{prep}}(X)\)
be the proved cost of the Chapter 25 preparation on this uniform size
bound. Its explicit estimate is

\begin{align*}
 & T_{\mathrm{prep}}(X)\le (i_{0} n_{s}+1+|P_{j}|)X^{C} \\
 & +(1+|P_{j}|)2^{O(\log ^{2}(2D_{G}))}X^{C},
\end{align*}

where \(n_{s}\) is its computed number of random-sign functionals in
each low-rank approximation and \(i_{0}\) its computed number of such
rounds. These numerical quantities are bounded by \(X^{C}\) and charged
as displayed; they are not replaced by their bit lengths. Let

\begin{align*}
 & T_{\mathrm{samp}}(X)=2^{O(\log ^{2}(2D_{G}))}X^{C}
\end{align*}

include ordinary sampling and its preprocessing, and let \(T_{2}\) be a
conditional expected bound for the rank-two oracle on the inputs (20),
if such a bound is supplied. With
\(B_{\mathrm{steps}}=2+\max (0,\Omega _{\mathrm{in}}-\Omega _{\mathrm{sum}})\),
the full expected cost is at most

\begin{align*}
 & B_{\mathrm{steps}} [ T_{\mathrm{prep}}(X)+16R(T_{\mathrm{samp}}(X)+X^{C}+T_{2}) ]+X^{C}. \tag{33}
\end{align*}

The \(X^{C}\) term per trial includes all rejected answers, matrix
tests, field arithmetic and attained intersections. Without a supplied
\(T_{2}\), the valid statement is the expected number of rank-two calls
and the bound on work outside them, not an unconditional end-to-end
running time. Conditional cost bounds for each oracle call suffice:
summing over histories and using the conditional trial bounds proves
(33), with no independence hypothesis. The final \(X^{C}\) includes
input resets and the case of zero improvement steps.

For fixed \(\delta\) and quasi-polynomial \(D\), the preparation and
outside-oracle factors are quasi-polynomial in \(N\) with a fixed
polynomial dependence on the original \(\beta\). For growing rank the
displayed factors must be retained.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RANK_TWO_ORACLES_AND_FIELD_TOWER_INDUCTION.md}{Chapter
30} supplies the tower induction and the actual cost \(T_{2}\).

A deterministic clock at a fixed multiple of the bound in (33), when
that bound is available, returns a recognized failure on timeout with
the corresponding Markov bound. It never accepts an unchecked output.
One may similarly cap the number of trials using its proved expectation;
this does not bound the duration of an unpriced oracle call. Repetition
with fresh internal randomness is justified by the same conditional
contracts. There is no uncharged successful-branch probability or
Gaussian normalizer in this argument.

\section{12. Source correspondence and use in
Approx}\label{source-correspondence-and-use-in-approx}

The primary source is
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{Quasi-polynomial
quantum algorithms for lattices}, fixed at commit
487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336. This chapter expands Sections
22.1--22.5, especially Construction 22.10, Lemmas 22.12--22.15,
Proposition 22.11 and Construction 22.16. The height reset is the full
proof of Lemma 17.4; the exact arithmetic and simultaneous trial-height
bounds use Lemmas \(C.4–C.6\) and the operative loop argument of
Appendix \(D.3\).

The immediate proved manuscript dependencies are
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FLAG_VANISHING_FORMS_AND_LOW_RANK_COMPLETION.md}{Flag-vanishing
forms and low-rank completion} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RANK_TWO_PULLBACK_AND_GAUSSIAN_PROBABILITY.md}{Rank-two
pullbacks and exceptional Gaussian probabilities}. Their exact contracts
are restated where used. The ordinary Gaussian sampling and
anti-concentration facts come from the earlier
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/GAUSSIAN_ROUNDING_AND_INTEGRAL_FORMS.md}{Gaussian
rounding chapter}.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RANK_TWO_ORACLES_AND_FIELD_TOWER_INDUCTION.md}{Chapter
30} constructs the rank-two oracle over \(E\) by induction through the
lower field and proves its conditional cost and height bounds (primary
Section 23).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/TWO_STAGE_APPROXIMATION_AND_CANONICAL_POLYGON.md}{Chapter
29} uses the improvement procedure in Approx, and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31} uses Approx in Find. Selecting a shortest word from a separate
coefficient bank requires its own coverage argument.

This manuscript was prepared by full static source reads and analytical
proof checking. No mathematical program, numerical experiment, test,
build or repository edit was used. A separate full author receipt
records the source hashes, complete readback, constants, probability
cases, exact tests, height resets and explicit dependencies. Independent
full-read review has been completed; the frozen draft and review
identities are recorded in the publication checkpoint.

\chapter{28. Shape error potentials and the two-stage
contraction}\label{shape-error-potentials-and-the-two-stage-contraction}

A bound for a family of integral forms can lose accuracy as the shape of
the form grows. We measure the loss by \(A f(\nu)\), where \(A\) is
common to the family and \(f\) depends on the column lengths of the
partition \(\nu\). This chapter proves that one round of improvement
replaces \(A\) by \((1-1/(4\tau))A\). The first stage treats long
rectangles. The second uses their improved bounds to treat all shapes,
in decreasing order of width.

The argument concerns real inequalities and finite lists of partitions.
The next chapter applies it to logarithms of bounds for computed
integral forms. The target polygon used by that algorithm comes from a
chain it has already constructed. All logarithms below are natural.

\section{1. Shapes, the potential, and
dominance}\label{shapes-the-potential-and-dominance}

Fix a native rank \(\delta\ge2\). Write \[
 t_g=g(\delta-g)\quad(0\le g\le\delta),\qquad
 \tau=\max_g t_g=\lfloor\delta^2/4\rfloor,\qquad
 \delta_0=\lfloor\delta/2\rfloor .
\] A shape is a partition \(\nu=(\nu_1,\ldots,\nu_\delta)\), padded with
zeros. Write \(\omega_g\) for the column with \(g\) ones followed by
\(\delta-g\) zeros, including \(\omega_0=0\). With \(\nu_{\delta+1}=0\),
\[
 \nu=\sum_{g=1}^{\delta}a_g\omega_g,\qquad
 a_g=\nu_g-\nu_{g+1}\ge0,\qquad
 \ell=\sum_g a_g=\nu_1 .
\] There are \(a_g\) columns of length \(g\) and \(\ell\) columns
altogether. Removing the columns of full length gives the
\emph{determinant-free shape} \(\nu^{\circ}=\nu-a_\delta\omega_\delta\),
of width \(\nu_1-\nu_\delta\).

Given a function \(u\) on \(\{0,\ldots,\delta\}\) with \(u(0)=0\),
extend it linearly by \(u(x)=\sum_{g=1}^\delta(x_g-x_{g+1})u(g)\), where
\(x_{\delta+1}=0\). The extension of \(t_g\) is our potential \[
 f(\nu)=\sum_g a_g t_g . \tag{1}
\] Since \(t_\delta=0\), we have \(f(\nu)=f(\nu^{\circ})\). On a
determinant-free shape of width \(\ell\), \[
                    (\delta-1)\ell\le f(\nu)\le\tau\ell. \tag{2}
\]

Write \(x\preceq x'\) when every initial coordinate sum of \(x\) is at
most the corresponding sum of \(x'\), with equality for the full sum.

\textbf{Lemma 1 (potential loss).} If \(u\) is concave on the integer
interval and \(x\preceq x'\), then \(u(x)\le u(x')\). In particular, for
determinant-free \(\nu\) of width \(\ell\) and \(\lambda\preceq2\nu\),
\[
                         f(\lambda)\le2f(\nu). \tag{3}
\] If \(\lambda^{\circ}\) has at most \(\ell\) columns, then \[
                   f(\lambda)\le2\left(1-\frac1{2\tau}\right)f(\nu). \tag{4}
\]

\textbf{Proof.} The partial sums \(d_g=\sum_{a\le g}(x'_a-x_a)\) are
nonnegative and \(d_\delta=0\). Summing by parts twice gives \[
 u(x')-u(x)=\sum_{g<\delta}
       \bigl(2u(g)-u(g-1)-u(g+1)\bigr)d_g\ge0.
\] For \(u(g)=t_g\) each coefficient is \(2\), so
\(2f(\nu)-f(\lambda)=2\sum_{g<\delta}d_g\), proving (3). Here
\(d_1=2\ell-\lambda_1\) and \(d_{\delta-1}=\lambda_\delta\), because
\(\nu_\delta=0\) and the full sums agree. Thus the width of
\(\lambda^{\circ}\) is \(2\ell-d_1-d_{\delta-1}\). If it is at most
\(\ell\), then \(2\sum d_g\ge d_1+d_{\delta-1}\ge\ell\). This holds also
for \(\delta=2\), when the two endpoint terms coincide. Now use
\(\ell\ge f(\nu)/\tau\) from (2). \(\square\)

\section{2. The rectangular replacement
shapes}\label{the-rectangular-replacement-shapes}

Fix \(0<g<\delta\) and \(m\ge1\). A label is a partition \(\alpha\) with
at most \(\min(g,\delta-g)\) parts and width \(a=\alpha_1\le m\). Denote
its column lengths by \(c_1\ge\cdots\ge c_a\ge1\), using empty sums for
the empty label. Set \[
 \begin{aligned}
 \lambda_-(\alpha)&=\sum_{k=1}^a\omega_{g-c_k},&
 \lambda_+(\alpha)&=\sum_{k=1}^a\omega_{g+c_k},\\
 \nu(\alpha)&=2(m-a)\omega_g+\lambda_-(\alpha)+\lambda_+(\alpha).
 \end{aligned}\tag{5}
\] In row coordinates, padding \(\alpha\) with zeros, this is
\((2m-\alpha_g,\ldots,2m-\alpha_1,\alpha_1,\ldots,\alpha_{\delta-g})\).
For each \(k\), two columns of length \(g\) have been replaced by
columns of lengths \(g-c_k\) and \(g+c_k\). Comparing partial sums and
using the quadratic formula for \(t_g\) gives \[
              \nu(\alpha)\preceq2m\omega_g,\qquad
              f(\nu(\alpha))=2m t_g-2\sum_k c_k^2. \tag{6}
\] For any concave \(p\) with \(p(0)=0\), midpoint concavity gives \[
                     p(\lambda_-+\lambda_+)\le2a p(g). \tag{7}
\] Each of \(\lambda_-,\lambda_+\) has at most \(a\) columns. Only
\(\lambda_+\) can have a determinant column, and \(\lambda_-\) can be
zero.

For even \(m=2j\ge4\), let \(P_j\) be the nonempty labels in this box
whose size \(e=|\alpha|=\sum_k c_k\) is even. Then \[
                             a\le e\le\delta_0 a. \tag{8}
\] The width bound defining \(P_j\) is \(2j\). Although \(\nu(\alpha)\)
can have \(2m\) columns, (5) uses two shapes of width at most \(m\) and
an earlier rectangle of width \(m-a\).

\section{3. Error budgets and a finite choice of
constants}\label{error-budgets-and-a-finite-choice-of-constants}

Let \(N\) be dyadic and \(0<\eta\le1\) rational. Put \[
 \begin{aligned}
 \Theta_0(N)&=17N\sqrt{\log(2N^2)},& \theta_0&=\log\Theta_0(N),\\
 c_\phi&=2\theta_0+12,& z(\ell)&=C_z\delta^2\log(1+\ell),\\
 c(\ell)&=4\theta_0+C_c\delta^2(1+\log\ell)&&(\ell\ge1).
 \end{aligned}\tag{9}
\] Use the constant \(C_z\) from the square-root step. The constants
chosen below may depend on \(C_z\) and the fixed constants in the
improvement procedure. They are uniform in \(N,\delta,\eta\) and the bit
length of the original metric.

Choose an integer \(C_c\ge8(C_z+2)\). For \(\ell\ge1\), \[
 \begin{aligned}
 \tfrac12c(2\ell)+\tfrac12c_\phi+\theta_0+z(\ell)&\le c(\ell),\\
 \log4+\tfrac12\delta^2\log(1+\ell)&\le c(\ell).
 \end{aligned}\tag{10}
\] For the first bound put \(u=1+\log\ell\ge1\) and cancel
\(4\theta_0\). The required inequality becomes \[
       \tfrac12 C_c\delta^2(u-\log2)\ge6+C_z\delta^2\log(1+\ell).
\] Use \(u-\log2\ge u/4\), \(\log(1+\ell)\le u\), and \(\delta^2\ge4\).
The second bound follows from \(\log4<2\le\delta^2/2\).

Set \(L_c=\log(2\delta N/\eta)\). Choose a fixed integer \(C_m\) such
that \[
                       C_m\ge8[8+C_c(4+\log(4C_m))]. \tag{11}
\] Take \(m_c\) to be a power of two in
\([C_m\delta^2L_c/\eta,\,4C_m\delta^2L_c/\eta]\). Doubling \(C_m\)
eventually ensures (11), which can be checked using a certified rational
upper bound for the logarithm. From \(\theta_0\le8\log(2N)\),
\(\log m_c\le\log(4C_m)+3L_c\), and \(L_c>1\), we obtain \[
 c(m_c)\le\delta^2L_c[8+C_c(4+\log(4C_m))]\le\eta m_c/8,
 \qquad m_c\ge\delta^2. \tag{12}
\] The exponent \(m_c\), used later to certify the polygon, grows only
logarithmically with \(N\) at fixed \(\delta,\eta\).

Choose the remaining parameters by \[
 \begin{aligned}
 L&=\log(2N)+\delta^2+\log(1/\eta),&
 e^{C_M L}&\le M\le4e^{C_M L},\\
 D&=16\tau M,& A_*&=\eta/(4\tau),
 \end{aligned}\tag{13}
\] where \(M\) is a power of two. The preceding improvement theorem
bounds its loss by \[
                     0\le c_Q\le Q_0[L+\log\log D] \tag{14}
\] for a fixed \(Q_0\). We choose \(C_M\) after \(C_m,Q_0\).

\textbf{Lemma 2 (choice of \(M\)).} Given any fixed multiplier \(C_*\),
a single integer \(C_M\) ensures \[
 \begin{aligned}
 \log M&\ge C_*[L+c_Q],& M&\ge m_c,\\
 \log D&\le2\log M,& M&\ge2^{\delta^2},\\
 c(D)+c_\phi+c_Q&\le(\log M)^2,& \eta M^{1/4}&\ge\delta^3(\log M)^4 .
 \end{aligned}\tag{15}
\] We may also require \[
 \log M\ge16(75+2C_c)L,\qquad
 \log M\ge16(c_Q+4),\qquad \log M\ge1024. \tag{16}
\]

\textbf{Proof.} Write \(u=\log M\). Since \(L\ge4\), for \(C_M\ge2\) we
have \[
 C_M L\le u\le(C_M+\tfrac12)L,\qquad
 \log(16\tau)\le\log(4L)\le L,\qquad
 \log D\le(C_M+2)L\le2u.
\] Thus \(c_Q\le Q(C_M)L\), where \(Q(C)=Q_0[2+\tfrac14\log(C+2)]\).
Using \(\theta_0\le8L\) and \(\delta^2\le L\) gives \[
 c(D)+c_\phi+c_Q\le
   [13+C_c(C_M+\tfrac94)+\tfrac14 Q(C_M)]L^2 . \tag{17}
\] Also \(\log m_c\le[3+\tfrac14\log(4C_m)]L\) since \(L_c\le L\).
Double \(C_M\) until \[
 \begin{aligned}
 C_M&\ge256,& C_M&\ge3+\tfrac14\log(4C_m),\\
 C_M&\ge C_*[1+Q(C_M)],& C_M&\ge16(75+2C_c),\\
 C_M&\ge16[1+Q(C_M)],&
 C_M^2&\ge13+C_c(C_M+\tfrac94)+\tfrac14 Q(C_M).
 \end{aligned}\tag{18}
\] This terminates because \(Q(C)=O(\log C)\). For the last bound in
(15), use \(\log(\delta^3/\eta)\le2L\le u/8\) and \(u^4\le e^{u/8}\) for
\(u\ge1024\). The latter holds at \(1024\) and \(u/8-4\log u\) increases
for \(u>32\). Multiplying proves
\(\delta^3u^4/\eta\le e^{u/4}=M^{1/4}\). Finally
\(u\ge L\ge\delta^2>\delta^2\log2\) gives \(M\ge2^{\delta^2}\).
\(\square\)

In particular, \[
               \log D=O\bigl(\log(2N)+\delta^2+\log(1/\eta)\bigr).
               \tag{19}
\]

\section{4. Actual weight bounds and the master
sum}\label{actual-weight-bounds-and-the-master-sum}

Fix \(0<g<\delta\) and even \(M<m=2j\le D\). The quantitative
flag-tensor construction gives positive weights \(w_\alpha\) for
\(\alpha\in P_j\). Its estimates, valid for \(m\ge2^{\delta^2}\), are \[
 \begin{aligned}
 \sum_{|\alpha|=e} w_\alpha&\le\exp(\delta^2 e)m^{-e/8}
       &&(2\le e\le m^{1/4}),\\
 \sum_{|\alpha|=e} w_\alpha&\le m^{2\delta^2}&&(e\ge2).
 \end{aligned}\tag{20}
\] The construction supplies both the finite label set and the rational
arithmetic for its weights.

\textbf{Lemma 3 (master weighted sum).} If \(A\ge A_*\) and
\(M<m=2j\le D\), then \[
 \sum_{\alpha\in P_j}w_\alpha
 \exp\bigl(2c(\alpha_1)+\tfrac12c_\phi-\tfrac{A}{4}\alpha_1\bigr)
                 \le\exp(-c_Q-2), \tag{21}
\] and \[
                         \tfrac A2 m>c(D)+c_Q+2. \tag{22}
\]

\textbf{Proof.} Set \(u=\log M\), \(e=|\alpha|\), and \(a=\alpha_1\).
When \(2\le e\le m^{1/4}\), (8), (9), \(\theta_0\le8L\), and
\(1+\log e\le e\) give \(2c(a)+\tfrac12c_\phi\le(74+2C_c)Le\). Dropping
\(-Aa/4\), sum first over the labels of size \(e\). By (20) and (16)
their contribution is at most \[
              \exp((75+2C_c)Le)m^{-e/8}\le m^{-e/16}. \tag{23}
\] Only even \(e\) occur. The geometric series beginning at \(e=2\) is
at most \(2m^{-1/8}\le\tfrac12\exp(-c_Q-2)\), again by (16).

For \(e>m^{1/4}\), use (8), \(A\ge\eta/(4\tau)\), and
\(8\tau\delta_0\le\delta^3\) to obtain \[
             \frac{Aa}{4}\ge\frac{\eta m^{1/4}}{16\tau\delta_0}
                         \ge\tfrac12u^4. \tag{24}
\] There are at most \(\delta_0m\le m^2\) possible sizes. By (20),
\(c(m)\le c(D)\), and (15), the entire remaining sum is at most \[
 \begin{aligned}
 &\exp\bigl((2+2\delta^2)\log m+2c(m)+\tfrac12c_\phi-\tfrac12u^4\bigr)\\
 &\hspace{2em}\le\exp(7u^2-\tfrac12u^4)
                \le\tfrac12\exp(-c_Q-2).
 \end{aligned}\tag{25}
\] Here \(\log m\le2u\), \(\delta^2\le u\), \(c_Q\le u^2\), and
\(u\ge1024\). Adding the two contributions proves (21). Finally
\(Am/2\ge\eta M/(8\tau)\ge u^4\), by (15) and \(\delta^3/(8\tau)\ge1\).
Since \(c(D)+c_Q\le u^2\), (22) follows. \(\square\)

\section{5. Shape bounds and determinant
columns}\label{shape-bounds-and-determinant-columns}

Let \(p\) be concave on \(\{0,\ldots,\delta\}\), with \(p(0)=0\), and
extend it to shapes as in Section 1. A real function \(H\) on shapes,
with \(H(0)=0\), satisfies the \emph{shape bound at \(A\)} if \[
                   H(\nu)\le2p(\nu)+A f(\nu)+c(\nu_1) \tag{26}
\] for every nonzero determinant-free \(\nu\) of width at most \(D\). We
shall compare two functions \(H,H'\), each obeying the
determinant-column rule \[
 H(\lambda)\le H(\lambda^{\circ})+2k\,p(\delta)+c_\phi,\qquad
 \lambda=\lambda^{\circ}+k\omega_\delta,\quad k\ge1,\quad \lambda_1\le D.
 \tag{27}
\] For a family of forms, multiplying by the determinant-power form from
the rank-one construction gives this rule. Applying it to (26) gives \[
           H(\lambda)\le2p(\lambda)+A f(\lambda)+c(\lambda_1)+c_\phi
           \tag{28}
\] on every nonzero shape of width at most \(D\), including those with
\(\lambda^{\circ}=0\), since \(H(0)=0\).

For \(A\ge A_*\), introduce the rectangular bounds \[
 A'=\left(1-\frac1{2\tau}\right)A,\qquad
 B_g(i)=2i\,p(g)+A't_g i+\tfrac A2 M+c(M),\quad i\ge0. \tag{29}
\] Since \(t_g(A-A')\le A/2\) and \(c(i)\le c(M)\) when \(1\le i\le M\),
\[
 \begin{aligned}
 2i\,p(g)+A t_g i+c(i)&\le B_g(i) &&(1\le i\le M),\\
 2p(g)+A t_g&\le B_g(i+1)-B_g(i)+A/2.
 \end{aligned}\tag{30}
\] These inequalities hold for either sign of \(p(g)\). Our aim in the
first stage is to construct values \(\gamma_g(i)\), with
\(\gamma_g(0)=0\), satisfying \[
 \begin{aligned}
 \gamma_g(i)&\le B_g(i) &&(i\le M\text{ or }i\text{ even}),\\
 \gamma_g(i)&\le B_g(i)+A/2+c(1) &&(1\le i\le D).
 \end{aligned}\tag{31}
\] For odd widths above \(M\), adjoining a column to the preceding even
rectangle uses the allowance in the second line.

\section{6. The constructive first-stage
inequality}\label{the-constructive-first-stage-inequality}

\textbf{Lemma 4 (rectangular step).} Suppose \(H\) satisfies (26)--(27),
\(A\ge A_*\), and \(M<m=2j\le D\). Suppose \(\gamma_g(0)=0\) and the
second bound in (31) holds for \(1\le i<m\). Then \[
 \begin{aligned}
 &\sum_{\alpha\in P_j} w_\alpha
    \exp\bigl(\gamma_g(m-\alpha_1)+\tfrac12H(\lambda_-(\alpha))
                          +\tfrac12H(\lambda_+(\alpha))\bigr)\\
 &\hspace{2em}\le\exp(B_g(m)-c_Q-2).
 \end{aligned}\tag{32}
\] The logarithm of the threshold on the right satisfies \[
              B_g(m)-c_Q-2>2m\,p(g)+A(t_g-1)m+c(m). \tag{33}
\]

\textbf{Proof.} Put \(t=t_g\) and \(a=\alpha_1\). By (6), (7), (26), and
(28), \[
 \tfrac12H(\lambda_-)+\tfrac12H(\lambda_+)
 \le 2a\,p(g)+Aat-A\sum_k c_k^2+c(a)+\tfrac12c_\phi . \tag{34}
\] Only \(\lambda_+\) can have determinant columns, explaining the
single factor \(\tfrac12c_\phi\). If \(\lambda_-=0\), its zero value
still satisfies this bound. The induction estimate for \(\gamma_g(m-a)\)
holds also at \(m-a=0\) since \(B_g(0)+A/2+c(1)>0\). Substituting it
into (34), the terms in \(p(g)\) combine to \(2m\,p(g)\). Use
\(t(A-A')\le A/2\) and \(c(1)\le c(a)\) to get \[
 \begin{aligned}
 &\gamma_g(m-a)+\tfrac12H(\lambda_-)+\tfrac12H(\lambda_+)\\
 &\hspace{1em}\le B_g(m)+A\left(\tfrac{a+1}{2}-\sum_k c_k^2\right)
                        +2c(a)+\tfrac12c_\phi .
 \end{aligned}\tag{35}
\] When \(a\ge2\), the sum of squares is at least \(a\), and
\((a+1)/2-a\le-a/4\). When \(a=1\), the single column has even length
\(e\ge2\), so its square is at least \(4\). The coefficient of \(A\) is
therefore at most \(-a/4\) in both cases. Equation (21) proves (32).

We also have \(tA'm\ge A(t-1/2)m\). The left side of (33) minus its
right side is consequently at least \(Am/2-c(m)-c_Q-2>0\) by (22), even
after omitting the positive reserve \(AM/2+c(M)\). \(\square\)

Here is the order in which the algorithm constructs the rectangles. Copy
the old values through width \(M\). For each even
\(m=M+2,M+4,\ldots,D\), first form the odd rectangle at \(m-1\) by
adding \(H(\omega_g)\) to the value at \(m-2\). Form the sum in (32) and
invoke the improvement procedure at logarithmic threshold \[
                         y=B_g(m)-c_Q-2. \tag{36}
\] Round \(\exp(y)\) upward to a power of two within a factor of four.
Its logarithm lies between \(y\) and \(y+\log4\). A returned form has
bound at most \(\exp(y+\log4+c_Q)\), so \(\log4<2\) gives the even
estimate in (31). The odd estimate follows from (30) and
\(H(\omega_g)\le2p(g)+At_g+c(1)\). If the procedure returns a saturated
submodule, (33) gives the strict inequality used in the next chapter to
certify a new canonical term.

One possible initial form is the product of the rectangle at \(m-2\)
with the old rectangle of width two. Its logarithmic bound is \[
 \Omega_{\rm in}\le B_g(m-2)+4p(g)+2At_g+c(2)
                   \le B_g(m)+A+c(2).
\] Writing \(\Omega_{\rm sum}\) for the logarithm of the rounded
threshold gives \[
                  \Omega_{\rm in}-\Omega_{\rm sum}\le A+c(2)+c_Q+2.
                  \tag{37}
\] The improvement theorem uses this excess to bound the number of
iterations.

\section{7. Transferring the gain to every
shape}\label{transferring-the-gain-to-every-shape}

Set \[
                       \bar A=\left(1-\frac1{4\tau}\right)A. \tag{38}
\]

\textbf{Lemma 5 (second-stage contraction).} Suppose \(H\) obeys
(26)--(27), the values \(\gamma_g(i)\) obey (31), and \(H'\) obeys (27).
Make the following assumptions for each nonzero determinant-free shape
\(\nu\) with \(\ell\le D\) columns.

\begin{itemize}
\tightlist
\item
  If \(\ell>D/2\), then \(H'(\nu)\le3+\sum_{a_g>0}\gamma_g(a_g)\).
\item
  If \(\ell\le D/2\), then for some \(\lambda\preceq2\nu\) we have
  \(H'(\nu)\le\tfrac12H_\ell(\lambda)+\theta_0+z(\ell)\), where
  \(H_\ell(\lambda)=H'(\lambda)\) when \(\lambda^{\circ}\) has more than
  \(\ell\) columns and \(H_\ell(\lambda)=H(\lambda)\) otherwise.
\end{itemize}

Then \(H'\) satisfies (26) with coefficient \(\bar A\).

\textbf{Proof for long shapes.} For \(\ell>D/2\) the first assumption
and (31) give \[
 \begin{aligned}
 H'(\nu)-2p(\nu)
 &\le A'f(\nu)+\delta[AM/2+A/2+2c(M)+3]\\
 &\le A'f(\nu)+\delta AM.
 \end{aligned}\tag{39}
\] Indeed \(M\ge4\) gives \(A/2\le AM/4\). For \(u=\log M\), (15) also
gives \(AM/4\ge\eta M/(16\tau)\ge u^4/2\ge2c(M)+3\). Each column
contributes at least \(\delta-1\ge\delta/2\) to \(f\), hence
\(f(\nu)\ge\delta D/4=4\tau\delta M\). Thus
\(\delta AM\le A f(\nu)/(4\tau)\), which puts (39) below
\(\bar A f(\nu)\) even before adding \(c(\ell)\).

\textbf{Proof for short shapes.} Proceed in decreasing order of
\(\ell\), from \(D/2\) to \(1\). A shape \(\lambda\preceq2\nu\) has at
most \(2\ell\le D\) columns and \(p(\lambda)\le2p(\nu)\) by concavity.
If \(\lambda^{\circ}\) has more than \(\ell\) columns, its improved bound
is available. Rule (27) and (3) give \[
 \begin{aligned}
 H'(\lambda)-2p(\lambda)&\le\bar A f(\lambda)+c(2\ell)+c_\phi\\
                        &\le2\bar A f(\nu)+c(2\ell)+c_\phi .
 \end{aligned}\tag{40}
\] If \(\lambda^{\circ}\) has at most \(\ell\) columns, use (4) in the old
bound to obtain \[
 \begin{aligned}
 H(\lambda)-2p(\lambda)&\le A f(\lambda)+c(2\ell)+c_\phi\\
                       &\le2A'f(\nu)+c(2\ell)+c_\phi\\
                       &\le2\bar A f(\nu)+c(2\ell)+c_\phi .
 \end{aligned}\tag{41}
\] In either case the square-root assumption and (10) give
\(H'(\nu)-2p(\nu)\le\bar A f(\nu)+c(\ell)\). This closes the induction.
At every step an occurrence of \(H'\) on the right uses a
determinant-free shape of strictly greater width, whose new form has
already been computed. \(\square\)

\section{8. The abstract bootstrap and its algorithmic
meaning}\label{the-abstract-bootstrap-and-its-algorithmic-meaning}

Let \(H\) be finite on shapes, with \(H(0)=0\). Assume \[
                 H(\nu+\nu')\le H(\nu)+H(\nu'), \tag{42}
\] \[
                 H(k\omega_\delta)\le2k\,p(\delta)+c_\phi
                    \qquad(k\ge1), \tag{43}
\] \[
 H(\nu)\le\tfrac12\max_{\lambda\preceq2\nu}H(\lambda)+\theta_0+z(\ell)
                          \qquad(1\le\ell=\nu_1\le D/2), \tag{44}
\] and, for \(0<g<\delta\) and even \(M<m=2j\le D\), \[
 H(m\omega_g)\le
 \max\left\{2m\,p(g),\ \log\sum_{\alpha\in P_j}w_\alpha
                         \exp\bigl(H(\nu(\alpha))/2\bigr)\right\}+c_Q+2 .
 \tag{45}
\]

\textbf{Theorem 6 (bootstrap on shapes).} Conditions (42)--(45) imply
(26) at \(A=A_*\).

\textbf{Proof.} There are finitely many nonzero determinant-free shapes
of width at most \(D\), and each has positive potential by (2). There is
therefore a least \(A\ge A_*\) satisfying (26). Equations (42)--(43)
give (27).

Put \(\gamma_g(i)=H(i\omega_g)\). For \(i\le M\) use (30). For
increasing even \(m>M\), (42) and (5) imply \[
 \tfrac12H(\nu(\alpha))\le\gamma_g(m-a)
                           +\tfrac12H(\lambda_-)+\tfrac12H(\lambda_+).
\] Lemma 4 bounds the sum in (45). The other term \(2m\,p(g)\) is less
than \(B_g(m)-c_Q-2\) by (33) and \(t_g\ge1\). Thus
\(\gamma_g(m)\le B_g(m)\). The intervening odd values follow from (42)
and (30), proving (31).

Apply Lemma 5 with \(H'=H\). Subadditivity (42) gives its long-shape
hypothesis and (44) gives the short-shape hypothesis. We obtain (26)
with \(\bar A\). If \(A>A_*\), then \(\max(A_*,\bar A)<A\) would satisfy
the same bound, contrary to the choice of \(A\). \(\square\)

The algorithm maintains actual forms and a known value of \(A\). It
follows Sections 6--7 and replaces \(A\) by \(\max(A_*,\bar A)\), using
the polygon \(p_W\) of its computed chain. From any known \(A_0\ge1\) it
needs at most \[
                              1+4\tau\log(A_0/A_*) \tag{46}
\] successful contractions, since \(-\log(1-1/(4\tau))\ge1/(4\tau)\).
For \(A_0\le\beta^C\) the count is \(O(\delta^2\log(2\beta/\eta))\).
Interruptions that insert a new canonical term have a separate cost.
There are at most \(\delta-1\) distinct proper terms in a chain. If
insertion increases \(p\) pointwise, (26) persists because every \(a_g\)
is nonnegative.

\section{9. Finite lists, degree, and original-bit
costs}\label{finite-lists-degree-and-original-bit-costs}

A determinant-free shape of width at most \(D\) is specified by
\(\delta-1\) nonnegative integers with sum at most \(D\). The number of
choices is \[
                 \binom{D+\delta-1}{\delta-1}\le(D+1)^{\delta-1}. \tag{47}
\] At width \(m\), each label \(\alpha\) has at most \(\delta_0\) parts
of size at most \(m\). Enumerate at most \((m+1)^{\delta_0}\) tuples and
keep the nonempty partitions of even size. There are at most \(D\) even
first-stage widths. All shapes in (5) can be formed by integer additions
and comparisons on descriptions of \(O(\delta\log(2D))\) bits.

An intermediate component may have \(2D\) columns. The Weyl dimension
formula gives \[
          \operatorname{rank} L_\lambda\le(1+2D)^{\delta(\delta-1)/2},
          \tag{48}
\] since each factor \((\lambda_a-\lambda_b+b-a)/(b-a)\) is at most
\(1+2D\). The preceding compact construction computes the required
lattices, metrics, and comparison maps within \[
                           [N(1+2D)^{C\delta^2}\beta]^C \tag{49}
\] operations, with absolute exponents. Enumerating all pairs of shapes,
testing dominance, and computing the effective weights in (20) fit this
budget.

At fixed \(\delta,\eta\), (19) and (47)--(49) give polynomial numerical
degree and polynomial cost in \(N\) and the original input bit length
\(\beta\). For varying \(\delta,\eta\), the cost is at most \[
             \exp\bigl(O(\delta^2[\log(2N)+\delta^2+\log(1/\eta)])\bigr)
                 \operatorname{poly}(\beta).
\] These bounds charge work in the numerical degree \(D\). In
particular, \(\delta=4,\eta=1\), as used in the field tower, gives
\(D\le(2N)^C\) and polynomial work on shapes outside the oracle.

In the application, each \(p(g)\) is the logarithm of a rational
ideal-and-Gram norm product, and the form bounds are given as rational
scales. The algorithm uses certified approximations to logarithms and
exponentials in (9)--(18), with fixed slack. The parameters have bit
lengths polynomial in \(\log N,\delta^2,\log(1/\eta)\) and the fixed
constants. The actual lists are charged separately in (47)--(49).
Sampling a functional, resetting the bit lengths of forms, verifying
acceptance, and accounting for history-dependent expected running time
are parts of the improvement and assembly procedures.

\section{10. Dependencies and sources}\label{dependencies-and-sources}

The next chapter uses (15)--(16) to choose parameters, (20) and (32) to
bound the component sum, (33) to certify a new term when improvement
stops, and (37) to bound the number of improvement steps. Lemma 5 gives
the second-stage contraction. Equations (19) and (47)--(49) bound the
degree and list costs.

The estimates develop Section 16, pp.~101--106, of Anthropic's
\emph{Galactic quasi-polynomial quantum algorithms for integral and
module lattices}. They give Lemmas 16.4 and 16.7--16.9 and Proposition
16.6, using the parameters of Section 14.1 and the shape convention of
Definition 15.10. Constructions 17.12--17.13 and Proposition 17.14 on
pp.~111--112 apply the two stages to integral forms.
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{Primary
source, pinned revision 487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336}

For the lattice inputs to this argument, the flag-lattice and Pieri
chapters construct the Weyl lattices and maps. The tensor and rounding
chapters give \(C_z\) and the effective weights. The following assembly
chapter initializes the forms, applies the geometric criterion behind
(33), and verifies the final certificate.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/QUANTITATIVE_FLAG_TENSOR_NORMS.md}{Quantitative
flag-tensor norms} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/IMPROVEMENT_TRIALS_AND_CANONICAL_FORM_ITERATION.md}{Improvement
trials and canonical-form iteration} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RANK_TWO_ORACLES_AND_FIELD_TOWER_INDUCTION.md}{Rank-two
oracles and field-tower induction}

\chapter{29. Two-stage approximation of the canonical
polygon}\label{two-stage-approximation-of-the-canonical-polygon}

\textbf{WORKING MANUSCRIPT CHAPTER --- 10 December 2026.} This chapter
constructs the algorithm \texttt{Approx} from the preceding rank-one,
square-root and improvement constructions. The combinatorial shape
estimates are developed separately in the companion on primary Section
16. Here they are applied to actual computed forms, with the order of
every operation specified. The result is initially relative to a correct
rank-two oracle. The final section explains why the field-tower
construction supplies that oracle without calling \texttt{Find} or
assuming the current-field approximation theorem.

All statements about completed outputs hold for arbitrary oracle answers
that pass the exact acceptance tests. Almost-sure termination and
conditional expected costs require the stated Gaussian sampling and
correct rank-two contracts. No success probability for sampling a
shortest vector is used.

\section{1. Source, degree and the theorem to be
proved}\label{source-degree-and-the-theorem-to-be-proved}

Let \(E=E_{N}\) be the maximal real subfield of the \(4N\)-th cyclotomic
field, with \(N\) dyadic, and \(O\) its ring of integers. The input is a
written \(O\)-lattice \(U\) of native rank \(\delta \ge 2\), with a
positive symmetric metric \(h\) defined over \(E\), and a rational
\(0<\eta \le 1\). Let \(\beta\) be their total binary length. Nonfree
modules and arbitrary rational metric heights are allowed. The
underlying ordinary metric is \(\operatorname{tr} h\), where
\(\operatorname{tr}=\operatorname{Tr}_{E/\mathbb Q}/N\).

The normalized Arakelov degree is denoted \(\deg\). In particular, for
\(U=\bigoplus_i a_i e_i\),

\[
\exp(-2N\deg U)=\operatorname{Norm}\bigl(\prod_i a_i\bigr)^2 \operatorname{Norm}\bigl(\det(h(e_i,e_j))\bigr).
\tag{1}
\]

The right side is a positive rational number computed exactly. Write
\(\mu_{\mathrm{av}}(U)=\deg U/\delta\). This is a slope, not the
shortest squared length. The canonical polygon \(p_{U}\) is the least
concave majorant of the largest degree attained by a saturated submodule
of each rank. Its slopes are
\(\mu_{1}(U)\ge \dots \ge \mu_{\delta}(U)\). For a chain \(W\) of
canonical terms containing \(0,U\), let \(p_{W}\) interpolate its
rank-degree points. Then \(p_{W}\le p_{U}\) and
\(p_{W}(\delta)=\deg U\).

Put \(t_{g}=g(\delta -g)\), \(\tau =\lfloor \delta^{2}/4\rfloor\), and
\(\delta_{0}=\lfloor \delta /2\rfloor\). A shape
\(\nu =\sum_{g} a_{g} \omega_{g}\) has \(a_{g}\) columns of height
\(g\), total number of columns \(\nu_{1}=\sum_{g} a_{g}\), and

\[
\begin{aligned}
p(\nu)&=\sum_{g} a_{g} p(g),\qquad f(\nu)=\sum_{g} a_{g} t_{g},\\
\nu^{\circ}&=\nu -a_{\delta} \omega_{\delta}.
\end{aligned}
\tag{2}
\]

The actual flag lattice \(L_{\nu}(U)\) and its natural tensor metric
\(T_{\nu}\) are the integral compact constructions of the earlier
flag-lattice and Pieri chapters. They are not replaced by the full
tensor ambient lattice or by its rational span.

The sampling oracle is the preceding Gaussian-rounding interface: on
each valid written dual-lattice Gaussian instance, conditionally on the
entire history, its law is within the requested total variation error
\(\epsilon\in\{1/4,1/8\}\) of that Gaussian. Its response has at most
\(B^{c_{s}}\) bits for an instance of \(B\) bits. This finite
response-length contract is used in the height proof; an ideal Gaussian
has unbounded support.

A correct rank-two oracle takes \(O^{2}\) with
\(g_{r,t}=r(z_{1}-tz_{2})^{2}+z_{2}^{2}/r\), where \(r\) is dyadic and
\(t \in E\), and \(\kappa \ge 0\) specified by a dyadic
\(\exp (2\kappa)\). It returns either an \(O\)-valued symmetric form
\(h_{2}\) with \((1/3)g_{r,t}\le h_{2}\le a_{0} \exp (2\kappa)g_{r,t}\),
or a saturated line \(\ell\) with \(\deg_{g_{r,t}} \ell >\kappa\). Here
\(a_{0}\) is a fixed dyadic upper approximation to
\(C_{a} \Theta_{0}(N)^{4}\). Its answer may depend on every preceding
history. The integrality, definiteness, bounds, inclusion and strict
degree tests are exact. No shortest-vector answer is required of this
oracle.

\textbf{Theorem 1 (oracle-parameterized approximation).} With a correct
rank-two oracle over \(O\), the algorithm below terminates almost surely
for a Gaussian sampling oracle. It returns a chain \(W\) of canonical
terms, a positive integer \(m\), integral positive forms \(\phi_{g}\) on
\(L_{m\omega_g}(U)\), \(0<g<\delta\), and an integral positive form
\(F\) on \(U\) with a positive rational \(a\). They satisfy

\[
\begin{aligned}
\delta^{2}&\le m\le C \delta^{2} \log (2\delta N/\eta)/\eta,\\
\phi_{g}&\le \exp (2m(p_{W}(g)+3\eta /16)) T_{m \omega_{g}},\\
p_{W}&\le p_{U}\le p_{W}+3\eta /16,
\end{aligned}
\tag{3}
\]

\[
\begin{aligned}
(3/10)a h&\le \delta F\le a h,\\
\log a&\le 2p_{W}(1)+1+4\log \Theta_{0}(N)+C_{c} \delta^{2},\\
p_{W}(1)&\le \mu_{1}(U),\qquad \Theta_{0}(N)=17N \sqrt{\log (2N^{2})}.
\end{aligned}
\tag{4}
\]

The chain contains every canonical term whose adjacent slope gap is
greater than \(3\eta /8\). For the numerical \(D\) chosen below, put

\[
X=N(2D+1)^{\delta^{2}} \beta.
\tag{5}
\]

Outside rank-two oracle calls, all computed objects have \(X^{C}\) bits,
and the conditional expected number of classical steps and
sampling-oracle calls is at most \(X^{C}\). The sampling instances have
ordinary rank at most

\[
N(2D+1)^{\delta (\delta -1)/2}
\tag{6}
\]

and \(X^{C}\) bits. Each rank-two query has \(O(N(N+c_{Q}))\) bits,
independently of \(\beta\). Constants have one absolute exponent on
\(\beta\); \(C\) may depend on the fixed sampler output exponent. The
expected costs of an actual rank-two implementation and of an actual
sampler are charged by substitution, not hidden in (5).

\section{2. Majorized forms and their exact
operations}\label{majorized-forms-and-their-exact-operations}

At each real place \(v\), the norming set \(P_{v}\) of \(L_{\nu}\)
consists of its complex unit flag vectors. It is compact, spans the
complexified representation, and is a unitary-group orbit. A majorized
form is a triple \((\phi,G,s)\), with \(\phi\) an \(O\)-valued symmetric
form positive at every place, \(G\) a positive \(E\)-valued metric,
\(s>0\) rational, and

\[
\operatorname{Tr}(G_{v}^{-1}\phi_{v})\le 1,\qquad \sup_{p \in P_{v}} G_{v}(p,\bar p)\le s.
\tag{7}
\]

The trace in (7) is the ordinary matrix trace at that place. It is not
the normalized field trace. Positivity gives \(\phi_{v}\le G_{v}\).
Averaging \(p\otimes\bar p\) over the unitary orbit gives
\(T_{v}^{-1}/R\), \(R=\operatorname{rk} L_{\nu}\); hence

\[
G_{v}\le s R T_{v}.
\tag{8}
\]

The compact norming set is used in the proof of a bound, not enumerated
as part of an algorithm.

There are five operations used below.

\textbf{Weak duality.} If \(W\) is a saturated rank-\(g\) submodule of
\(U\), the actual saturated line
\((\bigwedge^g W)^{\otimes m}\in L_{m\omega_g}\) has degree \(m \deg W\)
and is spanned by a real flag vector at every place. Restrict
\(\phi \le G\) to this line. In a pseudo-basis \(a e\), the coefficient
ideal \(a^{2} \phi (e,e)\) is a nonzero integral ideal. Its norm is at
least one. Multiplying \(\phi_{v}(e,e)\le s T_{v}(e,e)\) over the
embeddings and using the degree formula yields

\[
2m \deg W\le \log s.
\tag{9}
\]

This argument applies to every saturated \(W\) and does not require
knowing one of maximal degree.

\textbf{Products.} If two majorized forms are given on \(L_{\nu}\) and
\(L_{\nu'}\), restrict \(\phi\otimes\phi'\) and \(G\otimes G'\) to the
actual saturated \(L_{\nu +\nu '}\). Integral values are preserved. In a
\(G\otimes G'\)-orthonormal basis, the trace on the subspace is a
partial sum of nonnegative diagonal terms, so it is at most

\[
\operatorname{Tr}(G^{-1}\phi) \operatorname{Tr}(G'^{-1}\phi ')\le 1.
\]

A unit flag tensor in the subspace is a product of the corresponding
unit flag tensors. Its new majorant is at most \(ss'\). Thus logarithmic
bounds add exactly. This operation does not presume that an orthogonal
projection is integral.

\textbf{Determinant lines.} For each \(k\ge 1\) the proved unary
powering and rounded-square-root construction gives a majorized form on
\((\bigwedge^\delta U)^{\otimes k}\) with logarithmic bound

\[
2k \deg U+c_{\phi},\qquad c_{\phi}=2\log \Theta_{0}(N)+12.
\tag{10}
\]

The numerical powering exponents in that construction are at most \(N\).
Its simultaneous height proof, and its conditional expected at most
\(2\log_{2} N\) sampling calls, were established in the rank-one
bootstrap chapter.

\textbf{General square roots.} For a shape \(\nu\) with \(l\ge 1\)
columns, acquire all component labels of the tensor-square filtration.
Their shapes \(\lambda\) satisfy \(\lambda \le 2\nu\) in dominance order
and have at most \(2l\) columns, including multiplicities. From a
majorized form on each \(L_{\lambda}\) of bound at most
\(\exp (\Omega)\), the proved filtered rounding construction returns
\((F,sT_{\nu},s)\) with

\[
\begin{aligned}
(3/10)sT_{\nu}&\le R F\le sT_{\nu},\\
\log s&\le \Omega /2+\theta_{0}+z(l),\\
\theta_{0}&=\log \Theta_{0}(N),\qquad z(l)=C_{z} \delta^{2} \log (1+l).
\end{aligned}
\tag{11}
\]

The earlier chapter proves the stronger constant \(3/5\) for its direct
implementation; (11) is the weaker common interface. The algorithm uses
each actual component majorant, not a requested solution of a norm
inequality. Only its analysis takes the maximum \(\Omega\). Its exact
integral comparison maps, acceptance tests and simultaneous
filtered-rounding height bound have already been constructed.

\textbf{Rectangular improvement.} Let \(m=2j\ge 4\), \(0<g<\delta\),
\(\Sigma=L_{m\omega_g}\), and let \(\alpha\) range over nonempty
partitions with at most \(\min (g,\delta -g)\) parts,
\(\alpha_{1}\le m\), and even \(|\alpha |\). This is \(P_{j}\). If
\(a=\alpha_{1}\) and \(c_{1},\dots,c_{a}\) are its column lengths, put

\[
\begin{aligned}
\lambda^{-}&=\sum_{i} \omega_{g-c_{i}},\qquad \lambda^{+}=\sum_{i} \omega_{g+c_{i}},\\
\nu (\alpha)&=2(m-a)\omega_{g}+\lambda^{-}+\lambda^{+}.
\end{aligned}
\tag{12}
\]

Here \(\omega_{0}=0\). The acquired positive weights \(w_{\alpha}\) are
those of the quantitative tensor construction. Explicitly, with
\(t=t_{g}\), \(e=|\alpha |\), \(b_{e}=\binom{t+e}{t}\), choose the
prescribed dyadic upper approximation

\[
\begin{aligned}
\epsilon_{\alpha} &\mathrel{\text{approximately}} 2^{t} b_{e}^{2} \min (1,(\delta_{0} e/m)^{e/2});\\
w_{\alpha}&=\epsilon_{\alpha}\qquad \text{ if } e<4t+8,\\
w_{\alpha}&=(3j)^{t} \epsilon_{\alpha}\qquad \text{ otherwise }.
\end{aligned}
\tag{13}
\]

Every approximation in this chapter lies between its displayed target
and four times that target, by the fixed dyadic convention. These are
computable weights with numerical \(m\) charged; they are not arbitrary
unspecified constants. Given a majorized form on \(\Sigma\), component
forms of bounds \(\exp (\Omega_{\alpha})\), and a written positive power
of two \(B_{\mathrm{sum}}\) satisfying

\[
\sum_{\alpha} w_{\alpha} \exp (\Omega_{\alpha}/2)\le B_{\mathrm{sum}},
\tag{14}
\]

the proved improvement iteration returns either a height-reset majorized
form of bound at most \(\exp (c_{Q})B_{\mathrm{sum}}\) or a saturated
rank-\(g\) \(W\) with \(2m \deg W\ge \log B_{\mathrm{sum}}\). Its
expected trial bound, exact oracle tests and all-height proof were
established in the improvement chapter. In particular it uses at most

\[
2+\max (0,\Omega_{\mathrm{in}}-\log B_{\mathrm{sum}})
\tag{15}
\]

improvement steps, and at most \(16\operatorname{rk}\Sigma\) trials per
step in conditional expectation. It does not call an approximation or
filtration algorithm on \(U\). The only non-sampling oracle used by this
operation is the explicit rank-two oracle.

\section{3. A reset that prevents height
accumulation}\label{a-reset-that-prevents-height-accumulation}

We record the reset because a separate polynomial height bound for each
iteration would be insufficient. Suppose \((\Sigma,T)\) has
\(\beta_{\Sigma}\) bits and \((\phi,G,s)\) is majorized on an
irreducible unitary norming orbit. Let \(s'\ge 4s\) be a power of two.
There is a polynomial-time construction of \((\phi,G',s')\) whose entire
encoding has

\[
(\beta_{\Sigma}+|\log s|+|\log s'|)^{C} \text{ bits }.
\tag{16}
\]

The bound does not depend on the old denominator of \(G\).

Indeed, set \(G_1=G+sT\). By (8), \(sT\le G_{1}\le s(R+1)T\) and its
norming bound is at most \(2s\). In the fixed field-coordinate basis,
compute a dyadic \(\tau_{0}>0\) that bounds every local least eigenvalue
of \(T\) below. Such a bound has polynomial binary length: the ordinary
rational trace Gram has a determinant/trace eigenvalue bound, and the
fixed cyclotomic basis converts it to a local bound. Choose a dyadic
\(\epsilon\) with

\[
s \tau_{0}/8 < RN \epsilon \le s \tau_{0}/4.
\]

Round the field coordinates of \(G_{1}\) to nearest multiples of
\(\epsilon\), symmetrically, obtaining \(G_{2}\). The cyclotomic
coordinate bound makes every local entry error at most \(N \epsilon\).
Therefore

\[
-(s/4)T\le G_{2}-G_{1}\le (s/4)T.
\]

With \(G'=(4/3)G_{2}\) one has \(G\le G_{1}\le G'\le (5/3)G_{1}\). Thus
the relative trace only decreases and the new norming bound is at most
\((10/3)s\le s'\). The coefficients of \(G'\) lie on the explicitly
chosen rational grid. Their magnitude and denominator satisfy (16).

The same bound holds for \(\phi\): it is \(O\)-valued on the fixed
actual module and \(\phi \le G'\le (5/3)s(R+1)T\). The group of integral
symmetric forms is a written rational lattice, obtained from the
coefficient ideals of \(\Sigma\). A bound at all embeddings in that
fixed lattice bounds both numerator and denominator. Archimedean size
alone would not bound denominators of an arbitrary rational matrix.

When no \(s'\) is specified, choose the least power of two at least
\(4s\). Then \(s'<8s\) and the logarithmic loss is less than
\(\log 8<3\). This loss is charged explicitly in the second-stage shape
estimate.

\section{4. Finite parameters and the shape estimates used by the
algorithm}\label{finite-parameters-and-the-shape-estimates-used-by-the-algorithm}

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/SHAPE_ERROR_POTENTIALS_AND_TWO_STAGE_CONTRACTION.md}{shape-error
companion}, published at SHA-256
6cd9b2f6\allowbreak{}9433f450\allowbreak{}4a03da6c\allowbreak{}a3482d0d\allowbreak{}568a5e7a\allowbreak{}363e7349\allowbreak{}d32d10f1\allowbreak{}1591e891, proves
the estimates in this section, with a finite choice of absolute
constants. We state the complete interface so that the computation below
has no unknown numerical thresholds.

Set

\[
\begin{aligned}
c(l)&=4\theta_{0}+C_{c} \delta^{2}(1+\log l),\qquad l\ge 1,\\
A_{*}&=\eta /(4\tau),\\
m_{c} &\mathrel{\text{approximately}} C_{m} \delta^{2} \log (2\delta N/\eta)/\eta,\\
L&=\log (2N)+\delta^{2}+\log (1/\eta),\\
M &\mathrel{\text{approximately}} \exp (C_{M} L),\qquad D=16\tau M.
\end{aligned}
\tag{17}
\]

The \(m_{c}\) and \(M\) are powers of two. For the fixed improvement
constant choose

\[
\begin{aligned}
\Delta &=2^{\delta^{2}} N \lceil \log_{2} D\rceil,\\
\Theta &\mathrel{\text{approximately}} \Delta^{C},\qquad c_{Q}=22\log \Theta.
\end{aligned}
\tag{18}
\]

The exponent \(C\) in (18) is fixed by the prior completion, tail and
rank-two-oracle guards; it is chosen before \(C_{M}\). In particular
\(c_{Q}=O(\log (2N)+\delta^{2}+\log\log D)\). The oracle normalization
\(a_{0}\) is bounded by a fixed multiple of \(\Theta_{0}(N)^{4}\) and is
included in these fixed guards. The constant order is \(C_{z},C_{c}\)
first, then \(C_{a}\ge \max (6,2\exp (1+16C_{c}))\) for the field-tower
oracle, then the improvement constants and the exponent defining
\(\Theta\), then \(C_{m},C_{M}\). In particular \(c(l)\) and the final
form bound below do not depend on \(c_{Q}\). This is the noncircular
constant order needed by the rank-four application.

Choose \(C_{c},C_{m},C_{M}\) in the order established in the shape
companion so that

\[
\begin{aligned}
c(2l)/2+c_{\phi}/2+\theta_{0}+z(l)&\le c(l),\\
\log 4+(\delta^{2}/2)\log (1+l)&\le c(l),\\
c(m_{c})&\le \eta m_{c}/8,\qquad m_{c}\ge \delta^{2},\\
M&\ge \max (m_{c},N,2^{\delta^{2}}),\qquad \log D\le 2\log M,\\
c(D)+c_{\phi}+c_{Q}&\le (\log M)^{2},\\
\eta M^{1/4}&\ge \delta^{3}(\log M)^{4}.
\end{aligned}
\tag{19}
\]

The required larger constant in \(\log M\ge C'(L+c_{Q})\) is also
imposed. The apparent \(\log\log D\) in \(c_Q\) is harmless: with
\(\log M=C_{M} L+O(1)\), it is at most \(O(L+\log C_M)\), while the left
side grows linearly in \(C_{M} L\). The companion gives the finite
constant-selection argument for all these inequalities. Consequently

\[
\log D=O(\log (2N)+\delta^{2}+\log (1/\eta)).
\tag{20}
\]

All parameters are obtained from logarithm approximations of fixed
absolute accuracy followed by dyadic rounding. The algorithm never loops
up to \(\exp (A)\) or up to an input denominator. The numerical \(D\),
shape counts and all representation dimensions are charged below.

For a function \(H\) on shapes, \(H(0)=0\), the shape bound for \(A\)
and a concave \(p\) with \(p(0)=0,p(\delta)=\deg U\) is

\[
\begin{aligned}
H(\nu)&\le 2p(\nu)+A f(\nu)+c(\nu_{1})\\
\text{ if } \nu \ne 0, a_{\delta}&=0, \nu_{1}\le D.
\end{aligned}
\tag{21}
\]

For full columns use an actual determinant-line form (10): if
\(\lambda =\lambda^{\circ}+k \omega_{\delta}\), \(k\ge 1\), define its
form by product, so

\[
H(\lambda)\le H(\lambda^{\circ})+2k p(\delta)+c_{\phi}.
\tag{22}
\]

This extension is essential in both stages. It is not an assumption that
full determinant columns vanish.

For \(A\ge A_{*}\) put

\[
\begin{aligned}
A'&=(1-1/(2\tau))A,\\
B_{g}(i)&=2i p(g)+A't_{g} i+(A/2)M+c(M).
\end{aligned}
\tag{23}
\]

The rectangular estimates from the companion are as follows. If \(H\)
satisfies (21), and \(\gamma_{g}(0)=0\) with

\[
\begin{aligned}
\gamma_{g}(i)&\le B_{g}(i)\qquad \text{ for } i\le M \text{ or } i \text{ even },\\
\gamma_{g}(i)&\le B_{g}(i)+A/2+c(1)\qquad \text{for every } i,
\end{aligned}
\tag{24}
\]

then, when computing the next even \(m>M\) from earlier indices, the
weaker second inequality for \(i<m\) already implies

\[
\begin{aligned}
&\sum_{\alpha} w_{\alpha} \exp (\gamma_{g}(m-\alpha_{1})\\
&+H(\lambda^{-})/2+H(\lambda^{+})/2)\\
&\le \exp (B_{g}(m)-c_{Q}-2),
\end{aligned}
\tag{25}
\]

\[
B_{g}(m)-c_{Q}-2>2mp(g)+A(t_{g}-1)m+c(m).
\tag{26}
\]

The weight estimates use \(m\ge 2^{\delta^{2}}\), not merely
\(m\ge 2\delta^{2}\). Finally, if \(H'\) is constructed by products of
the \(\gamma_{g}\) above \(D/2\) columns with logarithmic reset loss at
most 3, and by (11) downwards for \(l\le D/2\), using \(H'\) on
components with more than \(l\) non-full columns and \(H\) on the
remaining components, then

\[
H'(\nu)\le 2p(\nu)+(1-1/(4\tau))A f(\nu)+c(\nu_{1}).
\tag{27}
\]

The dominance argument behind this last assertion distinguishes
\(\lambda^{\circ}\), not just \(\lambda\): if \(\lambda \le 2\nu\) has
at most \(l\) non-full columns, its \(f\)-value is at most
\(2(1-1/(2\tau))f(\nu)\). Otherwise the already improved value at the
larger non-full column count is available. The inequalities (19) absorb
the square-root and determinant-line losses. This is why the downward
schedule is necessary.

\section{5. First stage: rectangular improvement or an actual canonical
term}\label{first-stage-rectangular-improvement-or-an-actual-canonical-term}

A family \(C\) stores a majorized form for each nonzero \(\nu\) with
\(a_{\delta}=0\) and at most \(D\) columns. Its extensions to full
columns are the products (22), using the precomputed determinant-line
forms. Let \(H\) be the logarithm of these actual stored bounds. The
input of this stage is a chain \(W\) of canonical terms, the known
polygon \(p=p_{W}\), a rational \(A\ge A_{*}\), and a family satisfying
(21).

For each \(g=1,\dots,\delta -1\), initialize \(G_g(i)=C(i\omega_g)\),
\(1\le i\le M\). Then for even \(m=M+2,M+4,\dots,D\) perform the
following operations in that order.

\begin{enumerate}
\tightlist
\item
  Define \(G_{g}(m-1)\) as the product of \(G_{g}(m-2)\) and
  \(C(\omega_{g})\).
\item
  On \(L_{m\omega_g}\), form the product
  \(G_{g}(m-2) \otimes C(2\omega_{g})\). This is the input form to
  rectangular improvement.
\item
  For every \(\alpha \in P_{m/2}\), \(a=\alpha_{1}\), form on the actual
  \(L_{\nu}(\alpha)\) the product
\end{enumerate}

\[
G_{g}(m-a) \otimes G_{g}(m-a) \otimes C(\lambda^{-}) \otimes C(\lambda^{+}).
\tag{28}
\]

Factors of shape zero are omitted. All \(m-a\) are smaller than \(m\),
including \(m-a=0\), so the required rectangular forms have already been
computed. 4. Set \(y=B_{g}(m)-c_{Q}-2\) and choose the prescribed dyadic
\(B_{\mathrm{sum}}\) between \(\exp (y)\) and \(4\exp (y)\). Run the
proved improvement procedure with (28), the input in step 2, and
\(B_{\mathrm{sum}}\). If it returns \(W_{\mathrm{new}}\), stop the stage
with that submodule. Otherwise store its output as \(G_{g}(m)\).

The total shape \(\nu (\alpha)\) can have \(2m\) columns. The
construction does not request \(C(\nu (\alpha))\) from a family stored
only through \(D\). It builds (28) from the available smaller pieces and
uses the compact lattice and maps through \(2D\). Both the extra
dimensions and their numerical degree are paid.

\textbf{Lemma 2 (first-stage output).} Every completed first stage
returns either a nonzero proper canonical term \(W_{\mathrm{new}}\) with
\(\deg W_{\mathrm{new}}>p(\operatorname{rk} W_{\mathrm{new}})\), or
rectangular forms whose actual logarithmic bounds satisfy (24). Every
improvement call in the stage has

\[
\Omega_{\mathrm{in}}-\log B_{\mathrm{sum}}\le A+c(2)+c_{Q}+2.
\tag{29}
\]

\textbf{Proof.} The initial bounds follow from (21) and the first
rectangular inequality in the shape companion. The odd index \(m-1\) is
a product with \(C(\omega_{g})\); it therefore has the permitted
\(A/2+c(1)\) slack. Inductively the half logarithmic bound of (28) is
precisely the exponent inside (25). Thus the written
\(B_{\mathrm{sum}}\) satisfies (14). An improved form has logarithmic
bound at most

\[
\log B_{\mathrm{sum}}+c_{Q}\le y+\log 4+c_{Q}\le B_{g}(m),
\]

proving (24) at the even index. No equality involving a transcendental
logarithm is used as a test; the factor-four dyadic upper approximation
suffices.

Suppose instead that the procedure returns a rank-\(g\) saturated
\(W_{\mathrm{new}}\). Define \(u(0)=0\), \(u(\delta)=p(\delta)\), and
for \(0<g'<\delta\) set

\[
u(g')=p(g')+(A/2)t_{g'}+c(m)/(2m).
\tag{30}
\]

It is concave. By (21) for the existing \(C(m\omega_{g'})\) and weak
duality (9), it majorizes the degree of every saturated submodule. The
returned degree and (26) give

\[
\begin{aligned}
2m \deg W_{\mathrm{new}}&\ge \log B_{\mathrm{sum}}\ge y\\
&>m(u(g-1)+u(g+1)).
\end{aligned}
\tag{31}
\]

At an endpoint the right side only decreases; in the interior use
\(t_{g-1}+t_{g+1}=2t_{g}-2\) and concavity of \(p\).

For clarity, the canonical-term criterion used here is elementary. If a
concave \(u\) majorizes all submodule degrees and
\(2\deg W>u(g-1)+u(g+1)\), then \(g\) is a strict vertex of \(p_{U}\).
Let \(Y\) be its canonical term. If \(W\) differs from \(Y\), their
intersection has rank \(g-c\) and their sum has rank \(g+c\) for some
\(c\ge 1\). The degree inequality for intersection and sum, followed by
concavity, yields

\[
\begin{aligned}
2\deg W&\le \deg W+\deg Y\le p_{U}(g-c)+p_{U}(g+c)\\
&\le p_{U}(g-1)+p_{U}(g+1),
\end{aligned}
\]

contradicting the strict inequality. Thus \(W=Y\). Applying this to (31)
proves the first alternative. Equation (26) also implies
\(\deg W_{\mathrm{new}}>p(g)\), since \(t_{g}\ge 1\) and \(c(m)\ge 0\).

Finally step 2 has bound

\[
\begin{aligned}
\Omega_{\mathrm{in}}&\le B_{g}(m-2)+4p(g)+2At_{g}+c(2)\\
&=B_{g}(m)+2t_{g}(A-A')+c(2).
\end{aligned}
\]

Since \(2t_{g}(A-A')\le A\) and
\(\log B_{\mathrm{sum}}\ge B_{g}(m)-c_{Q}-2\), (29) follows. This bounds
the number of improvement steps on every attempted rectangular position,
including positions at which a section is returned. \(\square\)

\section{6. Second stage: all shapes, in a well-founded
order}\label{second-stage-all-shapes-in-a-well-founded-order}

Assume the first stage returned the rectangular forms rather than a
section. Keep the old family \(C\) and form a new family \(C'\).

For each \(\nu =\sum_{g<\delta} a_{g} \omega_{g}\) with
\(D/2<\nu_{1}\le D\), take the product of \(G_{g}(a_{g})\) for
\(a_{g}>0\), then apply the reset of Section 3 with the least dyadic
\(s'\ge 4s\). This is \(C'(\nu)\). Its logarithmic bound is at most
\(3+\sum_{g} \gamma_{g}(a_{g})\).

Next descend through \(l=D/2,D/2-1,\dots,1\). For every \(\nu\) with no
full columns and exactly \(l\) columns, acquire its tensor-square
component labels. For a component \(\lambda\), use \(C'(\lambda)\) if
\(\lambda^{\circ}\) has more than \(l\) columns, and \(C(\lambda)\)
otherwise. Extend either family by its precomputed determinant-line form
when \(\lambda\) has full columns. Apply the actual square-root
algorithm (11) to these component forms; its output is \(C'(\nu)\).

This is a finite dependency order. Every component has at most
\(2l\le D\) columns. Its new part has more than \(l\) columns and was
computed earlier, or its old part was present before the stage. No fixed
point or simultaneous nonlinear solve is required. The second-stage
estimate (27) applies to these actual forms, including the product reset
loss and full-column extensions. Therefore \(C'\) satisfies (21) for

\[
\bar A=(1-1/(4\tau))A.
\tag{32}
\]

The operations at \(l\le D/2\) return scalar majorants \(sT_{\nu}\),
with the two-sided inequality (11). This fact is retained for the final
output, rather than discarded after obtaining only an upper norm bound.

\section{7. Initialization and the outer
iteration}\label{initialization-and-the-outer-iteration}

Start with \(W=\{0,U\}\), so \(p_{W}(g)=g \mu_{\mathrm{av}}(U)\).
Compute the least positive integer \(b\) such that \(\phi_{0}=b h\) is
\(O\)-valued on \(U\). To do so evaluate \(h\) on all pairs of an
ordinary \(\mathbb Z\)-basis of \(U\) and take the least common multiple
of the denominators of their coordinates in a fixed integral basis of
\(O\). This computes \(b\) with polynomial binary length; it does not
enumerate \(b\) integers.

Choose a power of two \(A_{0}\) between \(B\) and \(4B\), where

\[
B=\max (1,\log b-2\mu_{\mathrm{av}}(U)).
\tag{33}
\]

Compute the determinant-line forms (10) for \(1\le k\le D\). For every
nonzero shape \(\nu\) with no full columns and at most \(D\) columns, of
column lengths \(c_{i}\), form the restriction to the actual \(L_{\nu}\)
of

\[
\phi_{\nu}=\bigotimes_i\bigwedge^{c_{i}}(b h).
\tag{34}
\]

It is integral and positive. For \(0<g<\delta\), \(g\le t_{g}\) and
\(\log b\le 2\mu_{\mathrm{av}}(U)+A_{0}\). Consequently

\[
\phi_{\nu}\le \exp (2p_{W}(\nu)+A_{0} f(\nu))T_{\nu}.
\]

Choose a dyadic \(s\) between \(R\) times the right scalar and four
times it, \(R=\operatorname{rk} L_{\nu}\), and set
\(C(\nu)=(\phi_{\nu},sT_{\nu},s)\). Its relative trace is at most one.
The dimension formula and (19) give \(\log (4R)\le c(\nu_{1})\), so this
initial family satisfies (21).

Now set \(A=A_{0}\). While \(A>A_{*}\), run the following outer
iteration.

\begin{itemize}
\tightlist
\item
  Run the first stage with the current \(W,A,C\). Whenever it returns
  \(W_{\mathrm{new}}\), adjoin that term to \(W\) and rerun the first
  stage, still with the old \(C\) and the same \(A\).
\item
  When the first stage returns all rectangular forms, execute the second
  stage, replace \(C\) by \(C'\), and replace \(A\) by
  \(\max (A_{*},(1-1/(4\tau))A)\).
\end{itemize}

If a new term is adjoined, it is a canonical term and has degree
strictly above the old polygon at its rank. Thus no term of that rank
was already in \(W\). Canonical terms form a chain, so adjoining it
preserves the invariant. The new polygon is pointwise at least the old
one. Hence the old family still satisfies (21), without recomputation,
for the enlarged chain. There are at most \(\delta-1\) such restarts in
the entire execution, not \(\delta-1\) per outer iteration.

After a successful second stage, (32) proves the shape invariant for the
new \(A\). If \(A\) is clamped upward to \(A_{*}\), the same bound still
holds because \(f(\nu)\ge 0\). Since \(A_{0}\ge 1>A_{*}\), there is at
least one outer iteration. The number is at most

\[
1+4\tau \log (A_{0}/A_{*})=O(\delta^{2} \log (2\beta /\eta)).
\tag{35}
\]

The last estimate uses the original bit bound \(|\deg U|\le \beta^{C}\)
and \(\log b\le \beta^{C}\). Every intermediate A is \(A_{*}\) or
\(A_{0}\) times a bounded power of the rational number \(1-1/(4\tau)\),
so its written height is polynomial in the original parameters. The
algorithm counts iterations of this rational contraction; it does not
scan the real value of the degree.

\section{8. Certificate and form at
termination}\label{certificate-and-form-at-termination}

At termination \(C\) satisfies (21) for \(A_{*}=\eta /(4\tau)\). Set
\(m=m_{c}\) and take

\[
\begin{aligned}
(\phi_{g},s_{g} T,s_{g})&=C(m_{c} \omega_{g}),\\
(F,a h,a)&=C(\omega_{1}).
\end{aligned}
\tag{36}
\]

These forms were produced in the square-root part of the last second
stage, since \(m_{c}\le M\le D/2\). Their scalar majorants and two-sided
inequalities are therefore known. With \(t_{g}\le \tau\) and (19),

\[
\begin{aligned}
\log s_{g}&\le 2m p_{W}(g)+A_{*}\tau m+c(m)\\
&\le 2m p_{W}(g)+(\eta /4)m+(\eta /8)m\\
&=2m(p_{W}(g)+3\eta /16).
\end{aligned}
\tag{37}
\]

For every saturated rank-\(g\) submodule, (9) and (37) give
\(\deg W\le p_{W}(g)+3\eta /16\). Taking the least concave majorant
proves (3). This is a certificate on actual lattices consisting of
explicit integral matrices, not just an assertion that the polygon is
close.

To obtain the slope-gap conclusion, let a canonical term have rank \(g\)
and gap greater than \(3\eta /8\). Then \(p_{U}(g)-(3\eta /16)\) lies
strictly above the midpoint of \(p_{U}(g-1),p_{U}(g+1)\). Since
\(p_{W}\ge p_{U}-3\eta /16\) and \(p_{W}\le p_{U}\), the polygon
\(p_{W}\) has a strict vertex at \(g\). Such a vertex is one of the
given chain points. The uniqueness of a canonical term of that rank
identifies it with the desired term.

For \(\nu =\omega_{1}\), (11) gives the two-sided form bound in (4). The
shape bound gives

\[
\begin{aligned}
\log a&\le 2p_{W}(1)+A_{*}(\delta -1)+c(1)\\
&\le 2p_{W}(1)+1+4\theta_{0}+C_{c} \delta^{2}.
\end{aligned}
\tag{38}
\]

Here \(p_{W}(1)\le p_{U}(1)=\mu_{1}(U)\). The bound in (38) does not
depend on \(c_{Q}\) or on the constant \(a_{0}\) of the rank-two oracle.
Those constants affect the auxiliary degree \(D\) and the computation,
not the final approximation factor in (38).

Every accepted primitive operation has integral, positive output with
the asserted invariant. Thus (3)--(4) and (35) hold in every terminating
execution, even if an arbitrary sampling oracle obstructs termination.
The expected termination claim is proved separately below.

\section{9. Actual finite-dimensional arithmetic and exact
acceptance}\label{actual-finite-dimensional-arithmetic-and-exact-acceptance}

The representation dimensions are bounded by the Weyl formula

\[
\begin{aligned}
\operatorname{rk} L_{\nu}&=\prod_{a<b} (1+(\nu_{a}-\nu_{b})/(b-a))\\
&\le (1+l)^{\delta (\delta -1)/2}
\end{aligned}
\tag{39}
\]

for at most \(l\) columns. There are at most \((1+D)^{\delta}\) stored
shapes, and at most \((1+m)^{\delta_0}\) rectangular labels. The compact
constructions require at most \((1+2D)^{O(\delta^{2})}\) arithmetic
operations on polynomial-height data. They enumerate semistandard
tableaux or the specified compact flag-vector grids, not all coordinates
of a \(\delta^{|\nu |}\) tensor space.

For completeness, the map acquisition is concrete. A lower unitriangular
matrix \(\gamma\) with entries in \(\{0,\dots,l\}\) gives a flag vector
\(\gamma p_{\nu}\). Its coordinates are products of minors. These
vectors span because a polynomial of individual degree at most \(l\)
vanishing on this grid vanishes identically; irreducibility then forces
the functional to be zero. Linear algebra selects a basis and computes
its Gram matrix. Ideal factors \(a^{\sigma}\) are acquired by exact
products and HNF. Products of forms and tensor restrictions are
recovered from their values on this basis.

Equivariant maps are obtained from the linear equations
\(A\gamma=\gamma A\) for the elementary unipotents, with the already
proved normalization and orthogonality conditions. Weight-preserving
integral projections in the filtered form construction use HNF adapted
to the saturated intersections of the actual weight lattices. Thus
integral comparison maps are computed separately from rational
orthogonal projections. All component labels, matrices, multiplicities
and weights are part of this bounded computation. The exact coordinate
reader for a recognized flag line recovers exterior-coordinate ratios
and then intersects its annihilator with \(U\) by HNF.

Field comparisons and oracle acceptance are also explicit. An
\(E\)-valued symmetric form is positive or semidefinite at every place
exactly when its ordinary rational normalized-trace form has the
corresponding property; rational matrix decomposition decides this.
\(O\)-valuedness is checked in the actual inverse coefficient ideals.
Saturation and inclusion are HNF computations. Degree comparisons
against a rational exponential reduce via (1) to rational products of
ideal norms and field norms. The rank-two queries use dyadic
exponentials; their strict line-degree inequalities are therefore exact
rational comparisons after raising to a known integer power. No
numerical test of an unknown Gaussian probability is required.

Bounds involving logs or exponentials, such as \(y\) and (33), are used
only to choose fixed-factor dyadic upper approximations. Certified
logarithm approximations at fixed absolute accuracy, and rational upper
approximations to their exponentials, suffice. Their cost is polynomial
in the bit lengths and in the absolute logarithmic magnitude, which is
bounded in Section 10. The finite norming sets used in Gaussian tail
arguments are never searched.

\section{10. Simultaneous original-height
bounds}\label{simultaneous-original-height-bounds}

This section proves the \(X^{C}\) bound, rather than iterating a
statement that one polynomial-time call produces polynomially many bits.
Such iteration could otherwise raise the exponent once per shape or once
per improvement.

First, all fixed lattices and component maps through \(2D\) have
\(X^{C}\)-bit encodings by Section 9. The determinant-line
initialization also uses powers through \(DN\): its unary bootstrap
raises \((\bigwedge^\delta U)^{\otimes k}\) to exponents at most \(N\).
Since \(N\le M\le D\), these descriptions remain bounded by a fixed
power of \((2D+1)^{\delta^{2}} \beta\). In particular their numerical
degrees, ideal products and metric powers are charged.

All logarithmic scales are uniformly bounded. For any majorized form on
a rank-\(R\) \(\Sigma\), (8) and integrality imply

\[
\log s\ge 2\deg(\Sigma)/R-\log R.
\tag{40}
\]

Indeed \(\phi \le sRT\) and the determinant inequality for an integral
form gives \(2\deg(\Sigma)/R\le \log(sR)\). The degrees of every fixed
\(\Sigma\) have polynomial magnitude in its encoding. Upper bounds
follow from the initial family, (24), (27), the determinant-line bound
and the fact that improvement decreases its current bound. The polygon
\(p_{W}\) has original polynomial magnitude: its terms have degree at
most \(\beta^{C}\), while a canonical term has degree at least
\(\min (0,\deg U)\ge -\beta^{C}\) by concavity. Thus every \(\log s\),
\(\log B_{\mathrm{sum}}\), \(A\), \(c_{Q}\), \(\log \Theta\) and scalar
logarithm occurring in the constructions has magnitude \(X^{C}\). Dyadic
numbers with these logarithms have \(X^{C}\) bits even when their
numerical values are exponentially large.

Next consider data passed between iterations.

\begin{itemize}
\tightlist
\item
  The outputs of rectangular improvement and the large-column product
  step are reset by Section 3. Their heights depend on their fixed
  lattice and current bounded logarithmic scale, not on old
  denominators. Outputs of square-root steps have scalar majorants
  \(sT\) and integral forms bounded by \(sT\), so the same
  integral-coordinate bound applies directly. Rectangular odd steps and
  improvement inputs are products of at most four already controlled
  forms. There is no uncontrolled chain of products passed around an
  iteration.
\item
  In a determinant-line bootstrap each accepted integral form is bounded
  relative to its originally computed powered metric. Its height is
  bounded directly from that metric and the logarithmic recurrence,
  independently of earlier output denominators.
\item
  In a filtered rounding, the accepted functionals are controlled
  simultaneously. If \(\chi_{\alpha}\) are the successively accepted
  values, their correction map is block triangular with injective
  diagonal \(2\iota_{\alpha}\). The image of the whole vector
  \((\chi_{\alpha})\) consists of fixed target components plus errors
  bounded by the exact acceptance tests. A rational left inverse bounds
  all coordinates simultaneously. Since the \(\chi_{\alpha}\) lie in the
  fixed direct sum of actual integral dual lattices, clearing its one
  written denominator gives a polynomial height bound. Centers and
  partial sums follow from this bound. Applying a fresh polynomial
  estimate to each previous center is unnecessary.
\item
  In a low-rank completion round, the accepted random-sign functionals
  have a height bound independent of the form being approximated. Every
  residual is the original \(K_{1}\) minus the sum of the already
  bounded correction forms. This gives one bound for all residuals.
\item
  During one improvement step the sampling instance and its preparation
  forms are fixed. The sampler output-length contract bounds every
  response. The rank-two query is first sheared and dyadically rounded
  to its prescribed bounded chart. Correct form answers are integral and
  have bounded local norm; correct line answers have bounded-below
  degree and are given in canonical HNF. Both therefore have controlled
  height. The only state passed between trials is an attained
  intersection \(\Sigma\) intersect \(J\). It is represented by at most
  \(\operatorname{rk} \Sigma\) independent, already bounded equations in
  the original fixed basis, so HNF minor bounds control it directly.
\end{itemize}

Finally, the terms inserted into \(W\) have original polynomial height.
Their degrees have the lower bound just given. The underlying ordinary
lattice of a saturated native rank-\(g\) submodule has rank \(gN\). In
the fixed original \(\mathbb Z\)-basis, the metric's polynomial-bit
eigenvalue floor and the degree bound control its ordinary covolume. The
standard determinant bound on a canonical HNF basis then gives
\(\beta^{C}\) bits. This is a property of canonical terms and does not
use an algorithm that has already found the full filtration.

The nesting depth of the fixed collection of primitive algorithms is
absolute. An induction from its innermost loops, using the direct bounds
above at each loop boundary, gives \(X^{C}\) bits for every object
outside rank-two oracle calls. Rejected samples obey the same
output-length contract. Incorrect or arbitrarily long rank-two responses
are not covered by the resource theorem; output soundness still uses the
exact tests before acceptance. Under the stipulated correct, canonically
encoded oracle, all answers obey the bounds used here.

\section{11. Conditional running time and all failed
trials}\label{conditional-running-time-and-all-failed-trials}

There are at most (35) outer iterations and \(\delta-1\) total section
restarts. In a completed first stage there are fewer than \(\delta D\)
improvement positions; an interrupted stage has fewer. At each position,
(29) and (15) bound the number of improvement steps by
\(O(1+A+c(2)+c_{Q})\), uniformly by \(X^{C}\). Product and second-stage
square-root operations are indexed by at most \((1+D)^{\delta}\) shapes.
The \(D\) determinant-line initializations have their stated numerical
powering and rounding costs.

Inside these finite loops, a filtered rounding needs at most two sample
proposals in conditional expectation. A random-sign completion round
needs at most two sign proposals in conditional expectation. An
improvement step needs at most \(16\operatorname{rk}\Sigma\) trials in
conditional expectation. These statements hold after every complete
history, including all preceding rank-two answers. They are the proved
acceptance probabilities of the preceding construction chapters; no
independence between a tail test and a line event is substituted for
their joint bound.

Apply conditional expectation from the innermost loops outwards. If the
conditional expected cost of a reached iteration is at most \(C_{0}\)
and its conditional expected number of repetitions is at most \(C_{1}\),
the expected sum is at most \(C_{0} C_{1}\): sum over the events that
the \(i\)-th iteration is reached and condition on its history. All
deterministic loop counts, local dimensions, bit costs and these
conditional expectation factors are bounded by \(X^{C}\). The number of
nesting levels is absolute, so this proves the outside-oracle expected
bound in Theorem 1 with one exponent. It also proves almost-sure
termination: every reached retry loop terminates almost surely and only
finitely many outer positions can be reached.

All sampling calls are in unary rounding, component rounding or
rectangular trials. Their ordinary rank is \(N\) times the native rank
of a line, an \(L_{m\omega_g}\) with \(m\le D\), or a component with at
most \(2D\) columns. Equation (39) proves (6). The simultaneous height
bounds prove the \(X^{C}\)-bit claim for every such instance.

In rectangular trials the prescribed rank-two metric is

\[
\begin{aligned}
g_{r,t}&=r(z_{1}-t z_{2})^{2}+z_{2}^{2}/r,\\
r&=\Theta^{11},\qquad \exp (2\kappa)=\Theta^{4}.
\end{aligned}
\]

The preceding improvement chapter proves, by integral shearing and
dyadic metric rounding, that every oracle query has \(O(N(N+c_{Q}))\)
bits. This includes the actual \(O\)-module and the exponent parameter,
and is independent of the source height \(\beta\). The queries occur at
most \(X^{C}\) times in conditional expectation. If \(T_{2}(N,c_{Q})\)
is a uniform conditional expected cost for the correct oracle on these
inputs, and \(T_{\mathrm{samp}}(R,B)\) a bound for the sampling
implementation, a valid end-to-end bound is

\[
\begin{aligned}
&X^{C} [1+T_{2}(N,c_{Q})\\
&+T_{\mathrm{samp}}(N(2D+1)^{\delta (\delta -1)/2},X^{C})].
\end{aligned}
\tag{41}
\]

Every false trial and rejected sample is included. A recognized-failure
clock may be imposed only after these component costs have been
supplied. Markov's inequality then bounds timeout probability; a timeout
is not an accepted certificate. The structural invariant and exact
acceptance tests remain valid under any such cutoff.

\section{12. The rank-four interface and the field-tower
closure}\label{the-rank-four-interface-and-the-field-tower-closure}

Theorem 1 was proved for an abstract correct rank-two oracle. Its proof
never used \texttt{Find}, exact canonical filtration of \(U\), or
\texttt{Approx} itself. This separation is what makes the tower
induction legitimate.

At native rank \(\delta =4\) and \(\eta =1\), (20) gives
\(D=(2N)^{O(1)}\), \(c_{Q}=O(\log (2N))\), \(X=(2N)^{O(1)} \beta\).
Therefore Theorem 1 supplies an actual rank-four approximation algorithm
with polynomial outside-oracle cost in \(N,\beta\) and rank-two queries
of \((2N)^{O(1)}\) bits independent of \(\beta\). It supplies in
particular its correctly identified canonical terms, certificate, and
the two-sided integral form (4). If \(Y\) is the first nonzero returned
term, linear interpolation gives
\(p_{W}(1)=\deg Y/\operatorname{rk} Y\). Thus the bound in (4) is tied
to this actual returned \(Y\), not merely to the potentially larger
unknown \(\mu_{1}(U)\). These are exactly the objects used in the
lower-field restriction step of the separate Section 23 construction.
They are not an additional oracle in this chapter.

The dependency order is the following. The rank-two oracle for
\(E_1=\mathbb Q\) is the classical Gauss-reduction construction.
Assuming the oracle for \(E_{N/2}\), execute the present explicit
rank-four algorithm over \(E_{N/2}\) on the restriction of a rank-two
\(E_{N}\)-lattice. The proved rank-two tower chapter then constructs the
correct oracle for \(E_{N}\) by its trace/intersection and degree tests.
Only after this lower-field step is complete is the present algorithm
instantiated over \(E_{N}\) at arbitrary rank. Thus every recursive edge
strictly decreases the field degree. The construction is not
\texttt{Approx\_N} calling \texttt{RankTwo\_N} calling
\texttt{Approx\_N}.

For the cost, write \(t_{N}(b)\) for the conditional expected cost of
that rank-two algorithm on \(b\) bits, with ordinary sampling calls
counted as one. The rank-four conclusion above and the bounded-query
proof give an absolute \(c\) with

\[
\begin{aligned}
t_{1}(b)&\le b^{c},\\
t_{N}(b)&\le (2Nb)^{c} [1+t_{N/2}((2N)^{c})].
\end{aligned}
\tag{42}
\]

The source \(b\) occurs only in the leading polynomial. Descending the
dyadic tower, the product of the fixed polynomial factors has logarithm
\(O\bigl(\sum_{j\le\log_2 N}\log(2N/2^j)\bigr)=O(\log^2(2N))\).
Consequently

\[
t_{N}(b)\le 2^{O(\log^{2}(2N))} b^{C}.
\tag{43}
\]

This does not raise the exponent of \(b\) once per field level. The
reset of oracle-query height to a bound independent of \(b\) is
essential.

Choose

\[
m_{*}=\lceil (2N/\eta)^{C \delta^{2}} 2^{C \delta^{4}}\rceil
\]

large enough to dominate \(N(2D+1)^{\delta^{2}}\) and the query-height
polynomial. From (20), this is possible with one absolute \(C\).
Substituting (43) in the already proved assembly yields the primary
bound

\[
2^{O(\log^{2}(2N))}(m_{*} \beta)^{C}
\tag{44}
\]

with a Gaussian sampling oracle counted as one step per call; every
sampling instance has rank at most \(m_{*}\) and \((m_*\beta)^C\) bits.
Substituting the independently constructed Gaussian sampler gives its
charged quantum implementation. For fixed native rank and inverse
\(\eta\) of polynomial numerical size, these are strict quasipolynomial
dimension bounds with fixed polynomial dependence on the original
height.

The separate Section 23 proof remains the cited proof of the rank-two
restriction/intersection algorithm; this chapter discharges its formerly
isolated rank-four approximation premise by the explicit two-stage
construction above. The conversion from approximate polygons to the full
canonical filtration, with certificates checked by \texttt{Find/Verify},
requires the separate elementary-modification argument of Section 24. It
is not inferred solely from (3), since arbitrarily small slope gaps may
remain.

\section{Sources and review scope}\label{sources-and-review-scope-2}

The primary source is \emph{Quasi-polynomial quantum algorithms for
lattices}, pinned at commit 487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336:

\url{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}

The operative development is primary Sections 17.1--17.16, with the
shape estimates in Section 16. The exact arithmetic and simultaneous bit
proof use Appendix C.5--C.8 and Appendix D.1--D.4. The canonical-term
criterion and the gap conclusion are Lemmas 10.11 and 10.13; certificate
soundness is Definition 15.13 and Corollary 15.14. The term-height
argument is the proof of Proposition 24.1(b), independently of
\texttt{Find}.

The construction uses the reviewed manuscript chapters on actual flag
lattices, integral Pieri maps, quantitative tensor norms, Gaussian
rounding, rank-one bootstrap and shape square roots, flag-vanishing
completion, rank-two pullbacks, and the improvement iteration. The new
shape companion proves the numerical estimates (19), (25)--(27). The
tower manuscript is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RANK_TWO_ORACLES_AND_FIELD_TOWER_INDUCTION.md}{RANK\_\allowbreak{}TWO\_\allowbreak{}ORACLES\_\allowbreak{}AND\_\allowbreak{}FIELD\_\allowbreak{}TOWER\_\allowbreak{}INDUCTION.md};
its rank-four assembly premise is supplied by this chapter, with the
well-founded order stated in Section 12.

\chapter{30. Rank-two oracles and induction along the real cyclotomic
tower}\label{rank-two-oracles-and-induction-along-the-real-cyclotomic-tower}

A rank-two lattice over the real cyclotomic field of degree \(N\) can be
regarded as a rank-four lattice over the subfield of degree \(N/2\).
This observation gives a recursion. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/TWO_STAGE_APPROXIMATION_AND_CANONICAL_POLYGON.md}{approximation
algorithm} needs a subroutine for rank two over the field in which it
runs. We use it over the smaller field, where induction has already
supplied that subroutine. Its output gives either an integral form over
the larger field or a line of provably large degree. This is the
restriction-of-scalars construction in §23 of the primary paper. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/SHAPE_ERROR_POTENTIALS_AND_TWO_STAGE_CONTRACTION.md}{shape
contraction} gives the estimate needed at each step. Exact recovery of
the canonical filtration comes later.

\section{1. The tower and the rank-two
problem}\label{the-tower-and-the-rank-two-problem}

For a power of two \(N\), choose a primitive \(4N\)-th root of unity
\(z\) and put \[
 E_N=\mathbb Q(z+z^{-1}),\qquad
 O_N=\mathbb Z[z+z^{-1}],\qquad [E_N:\mathbb Q]=N .
\] Write
\(\operatorname{tr}_N=N^{-1}\operatorname{Tr}_{E_N/\mathbb Q}\). For the
trace pairing \((a,b)\mapsto\operatorname{tr}_N(ab)\), the elements
\(1\) and \(z^j+z^{-j}\), \(1\le j<N\), form an orthogonal basis with
squared lengths \(1,2,\ldots,2\). For instance, at \(N=2\) and
\(z=e^{\pi i/4}\) they are \(1,\sqrt2\); the normalized trace of
\(\sqrt2\) vanishes, while that of its square is two. The ordinary
squared norm on an \(O_N\)-module with positive field-valued metric
\(h\) is \(x\mapsto\operatorname{tr}_N h(x,x)\).

For a module \(M\) of rank \(r\) over \(O_N\), write
\(\operatorname{covol}(M)\) for the square root of its ordinary Gram
determinant and
\(\operatorname{nd}(M)=\operatorname{covol}(M)^{1/(rN)}\). The degree
and slope satisfy \[
 \operatorname{covol}(M)=2^{r(N-1)/2}\exp(-N\deg M),\qquad
 \operatorname{nd}(M)=2^{(1-1/N)/2}\exp(-\mu(M)),\qquad
 \mu(M)=\deg(M)/r. \tag{1}
\] Multiplying the squared metric by a positive scalar \(a\) decreases
each slope by \(\tfrac12\log a\).

The input to the rank-two algorithm is \[
 \Pi=(O_N^2,g_{r,t}),\qquad
 g_{r,t}(z_1,z_2)=r(z_1-tz_2)^2+z_2^2/r . \tag{2}
\] Here \(r>0\) is a power of two and \(t\in E_N\). The tolerance
\(\kappa\ge0\) is specified by the power of two \(\exp(2\kappa)\). At
every embedding the determinant of (2) is one, so \(\deg\Pi=0\). The
algorithm must return either a positive integral form \(h\) satisfying
\[
                   \tfrac13g\le h\le a_0(N)e^{2\kappa}g, \tag{3}
\] or a saturated \(O_N\)-line \(\ell\subseteq\Pi\) with
\(\deg_g\ell>\kappa\). Define \[
 \Theta_0(N)=17N\sqrt{\log(2N^2)},\qquad
 C_a\Theta_0(N)^4\le a_0(N)\le 4C_a\Theta_0(N)^4. \tag{4}
\] Choose \(a_0(N)\) to be a power of two using a certified upper
approximation. Section 7 chooses the absolute integer \(C_a\)
independently of both the degree and the lower-field algorithm.

The input records coefficient ideals or ordinary bases for every module
involved. Positivity over a totally real field can be checked using its
rational trace form. Comparing degrees amounts to comparing rational
norms, so equality in a branch test can be decided exactly.

\section{2. The rank-four approximation used in the
recursion}\label{the-rank-four-approximation-used-in-the-recursion}

Let \(d\) be a power of two. We use the version of \(\mathrm{Approx}_d\)
in Construction 17.15 of the primary paper, which takes a rank-two
oracle as an argument. The preceding chapter proves the following
properties at native rank four and tolerance \(\eta=1\).

\begin{enumerate}
\tightlist
\item
  On a given rank-four \(O_d\)-lattice \((V,h')\), every terminating
  execution, for every sampling oracle and every supplied rank-two
  oracle, returns a chain of saturated submodules from zero to \(V\), a
  positive integral form \(F'\), and a positive rational \(a\). If \(Y\)
  is the first nonzero term returned, then \[
      \frac{3a}{40}h'\le F'\le\frac a4h',\qquad
      \log a\le2\mu(Y)+1+4\log\Theta_0(d)+16C_c . \tag{5}
  \] The constant \(C_c\) is absolute. In particular it is independent
  of the rank-two oracle's approximation factor and running time. The
  full theorem gives canonical terms and \(p_W(1)=\mu(Y)\). The argument
  here uses that \(Y\) is nonzero and saturated and that (5) refers to
  this particular term.
\item
  The degree bound is \(D\le(2d)^C\). For correct rank-two answers, all
  objects constructed outside the calls have bit length polynomial in
  \(2d\) times the original input length \(\beta\). Sampling queries
  outside the calls have ordinary rank at most \((2d)^C\) and at most
  \((2d\beta)^C\) bits.
\item
  With the Gaussian sampling guarantee and correct rank-two answers, the
  expected outside work and the expected number of calls are each at
  most \((2d\beta)^C\), conditional on the preceding history. Here a
  call counts as one step.
\item
  Each rank-two query has at most \((2d)^C\) bits, independently of
  \(\beta\). Rounding the metric of the improvement query gives the more
  precise bound \(O(d(d+c_Q))\), where \(c_Q=O(\log(2d))\) at rank four
  and \(\eta=1\).
\end{enumerate}

These bounds use Theorem 17.16, its inequality (17.5), Lemma 16.4 and
Proposition D.4 of the primary paper. For example,
\(\log D=O(\log(2d)+4^2)\) gives polynomial numerical degree. Property 4
comes from rounding the parameters of the individual query. A bound
polynomial in the previous query's bit length would be too weak for the
recursion in Section 9.

The construction first clears the original metric denominator and
computes integral forms on determinant powers. Its first stage improves
the bounds for rectangular shapes or produces a new canonical term. The
second stage uses products and square roots to extend the improved
bounds to all shapes. The coefficient of the shape error decreases by
the factor \(1-1/(4\tau)\) each round, while a rank-four chain has at
most three distinct proper terms. These are the estimates of Lemmas
16.8--16.9 and Proposition 17.14 of the primary paper.

For the tower we use the bound on the term \(Y\) that was actually
returned. A bound in terms of the largest slope of \(V\) would leave the
branch test in Section 7 undecided. The polygon certificate and the
guarantee about missing slope gaps have separate uses in the full
approximation theorem.

\section{3. Restriction of scalars with its exact
metric}\label{restriction-of-scalars-with-its-exact-metric}

Suppose \(N\ge2\). Write \(E=E_N\), \(E'=E_{N/2}\), \(O=O_N\),
\(O'=O_{N/2}\), and \(\theta=z+z^{-1}\). Then \[
 \begin{gathered}
 O=O'\oplus O'\theta,\qquad \theta^2=2+z^2+z^{-2}\in O',\\
 |\operatorname{Nm}_{E/\mathbb Q}(\theta)|=2,\qquad 2/\theta\in O.
 \end{gathered}\tag{6}
\] Indeed \(O'=\mathbb Z[z^2+z^{-2}]=\mathbb Z[\theta^2-2]\), and
\(E/E'\) is quadratic. The monic minimal polynomial \(C_N\) of
\(\theta\) satisfies \(C_N(y+y^{-1})=y^N+y^{-N}\). At \(y=i\) it gives
\(C_N(0)=\pm2\). Reading the constant term gives the norm, and the
identity \(C_N(\theta)=0\) gives \(\theta\mid2\).

For an \(O\)-lattice \((M,h)\) of rank \(r\), the restriction
\(\operatorname{Res}M\) is the same additive group with its
\(O'\)-action and metric \[
                       h'=\tfrac12\operatorname{Tr}_{E/E'}h . \tag{7}
\] It has native rank \(2r\). Its ordinary norm is unchanged because
\(\operatorname{tr}_{N/2}h'=\operatorname{tr}_N h\). At a real embedding
\(v'\) of \(E'\) with extensions \(v_1,v_2\), the two summands are
orthogonal and \[
 (\operatorname{Res}M)_{v'}=M_{v_1}\oplus M_{v_2},\qquad
 h'_{v'}=\tfrac12h_{v_1}\oplus\tfrac12h_{v_2}. \tag{8}
\] Multiplication by \(\theta\) acts on the two summands by
\(\theta_{v_1}\) and \(-\theta_{v_1}\). Thus it is an isometry
multiplied by \(|\theta_{v_1}|\). Averaging \(\log|\theta_{v_1}|\) over
\(v'\) gives \(N^{-1}\log|\operatorname{Nm}_{E/\mathbb Q}\theta|\). For
every nonzero \(O'\)-sublattice \(Y\) this yields \[
                       \mu(\theta Y)=\mu(Y)-\frac{\log2}{N}. \tag{9}
\] Applying (1) over both fields to the same ordinary lattice gives \[
                     \mu(\operatorname{Res}M)=\mu(M)-\frac{\log2}{2N}. \tag{10}
\] In particular, if \(M\) has native rank two and degree zero, then \[
 \operatorname{rank}_{O'}\operatorname{Res}M=4,\qquad
 \deg(\operatorname{Res}M)=-\frac{2\log2}{N},\qquad
 \mu(\operatorname{Res}M)=-\frac{\log2}{2N}. \tag{11}
\] The correction in (10) comes from the different trace-basis
covolumes. Its sign enters both the line-degree estimate and the lower
bound on the returned form.

\textbf{Lemma 1.} Let \(\ell'=\mathfrak a'y\) be a saturated \(O'\)-line
in \(\operatorname{Res}M\), and put \(\ell=M\cap Ey\). Then
\(\deg\ell\ge\deg\ell'\).

\textbf{Proof.} The lattice \(\mathfrak a'Oy\) has finite index in
\(\ell\), and
\(\operatorname{Nm}_{E/\mathbb Q}(\mathfrak a'O)=\operatorname{Nm}_{E'/\mathbb Q}(\mathfrak a')^2\).
At each \(v'\), the arithmetic--geometric mean inequality gives \[
 h'_{v'}(y,y)=\frac{h_{v_1}(y,y)+h_{v_2}(y,y)}2
            \ge\sqrt{h_{v_1}(y,y)h_{v_2}(y,y)}.
\] Substitute in the rank-one degree formula. Passing to the
finite-index overmodule \(\ell\) can only increase its degree. This
argument also applies to nonprincipal coefficient ideals. \(\square\)

Restriction uses relative trace and a basis change over the smaller
field. For \(\Pi=O^2\), take a copy of \(\{1,\theta\}\) in each
coordinate. The restricted basis and metric have bit length polynomial
in \(2N\) and the original length \(\beta'\).

\section{4. Extracting an upper-field line from positive lower-field
slope}\label{extracting-an-upper-field-line-from-positive-lower-field-slope}

\textbf{Lemma 2.} Let \(M\) have \(O\)-rank two and degree zero. From
any nonzero proper saturated \(O'\)-submodule
\(Y\subset\operatorname{Res}M\) of slope \(\mu(Y)>0\), one can compute a
saturated \(O\)-line \(\ell\) satisfying \[
                                \deg\ell\ge\mu(Y). \tag{12}
\] If \(\operatorname{rank}_{O'}Y\le2\), take \(\ell=M\cap EY\). For
rank three write \(Y_{E'}\) for the \(E'\)-span and take
\(\ell=M\cap(Y_{E'}\cap\theta Y_{E'})\).

\textbf{Proof.} Lemma 1 handles rank one. At rank two or three let
\(Y'\) be the saturation of \(\theta Y\) in \(\operatorname{Res}M\). The
space \(Z=Y_{E'}\cap\theta Y_{E'}\) is stable under \(\theta\) since
\(\theta^2\in E'\). It is an \(E\)-space, of even dimension over \(E'\).
By (9), saturation gives
\(\deg Y'\ge\deg Y-(\operatorname{rank}_{O'}Y)(\log2)/N\). If \(Y+Y'\)
has full rank, the degree inequality for the intersection and sum,
together with (11), gives \[
 \begin{aligned}
 \deg(Y\cap Y')&\ge\deg Y+\deg Y'-\deg(\operatorname{Res}M)\\
               &\ge2\deg Y-(\operatorname{rank}_{O'}Y-2)\frac{\log2}{N}.
 \end{aligned}\tag{13}
\]

At rank two, \(Z=0\) would give a full-rank sum and \(0\ge2\deg Y\) by
(13), contrary to \(\mu(Y)>0\). Thus \(\dim_{E'}Z=2\), and \(Y_{E'}\) is
an \(E\)-line. Saturation gives \(Y=\operatorname{Res}\ell\), so (10)
yields \(\deg\ell=\mu(Y)+(\log2)/(2N)>\mu(Y)\).

At rank three, the even dimension of \(Z\) is between two and three, so
\(Z\) is an \(E\)-line. We have \(Y\cap Y'=\operatorname{Res}\ell\) and
\(Y+Y'\) has full rank. Equations (10) and (13) yield \[
          \deg\ell=\tfrac12\deg(\operatorname{Res}\ell)+\frac{\log2}{2N}
                    \ge\deg Y=3\mu(Y)\ge\mu(Y).
\] The constructions use exact linear algebra over the two fields and
Hermite normal form for the intersections with \(M\). \(\square\)

The hypothesis applies to a positive-slope first term of the returned
chain even when that chain omits some small slope gaps.

\section{5. Lifting an integral form to the upper
field}\label{lifting-an-integral-form-to-the-upper-field}

Given a symmetric \(O'\)-bilinear form \(F'\) on \(M\) with values in
\(O'\), define \[
 \begin{aligned}
 F(x,y)=\frac4{\theta^2}\bigl[&
       \theta^2 F'(x,y)+F'(\theta x,\theta y)\\
            &+\theta\bigl(F'(\theta x,y)+F'(x,\theta y)\bigr)\bigr].
 \end{aligned}\tag{14}
\] Both the bracket and \(4/\theta^2=(2/\theta)^2\) are integral by (6).
To see what this form does at \(v_1\), write \(x=x_1+x_2\),
\(y=y_1+y_2\) as in (8), and let \(\theta_v\) be the value of \(\theta\)
at \(v_1\). The bracket at \(v_1\) is \[
 \begin{aligned}
 \theta_v^2\big[&F'(x,y)+F'(x_1-x_2,y_1-y_2)\\
                &+F'(x_1-x_2,y)+F'(x,y_1-y_2)\big]
            =\theta_v^2 F'(2x_1,2y_1).
 \end{aligned}
\] At \(v_2\) the last two signs reverse, giving
\(\theta_v^2F'(2x_2,2y_2)\). Consequently \[
                         F_{v_i}=16\,F'_{v'}\big|_{M_{v_i}} . \tag{15}
\] This proves \(E\)-bilinearity and symmetry, and positivity whenever
\(F'\) is positive. Since \(h'|_{M_{v_i}}=h_{v_i}/2\), the inequalities
\(c_1 h'\le F'\le c_2 h'\) give \[
                              8c_1h\le F\le8c_2h. \tag{16}
\] Formula (14) uses only arithmetic in \(E\) and has polynomial bit
cost in the given form and \(\theta\).

\section{6. The base case over the
integers}\label{the-base-case-over-the-integers}

For \(N=1\), compute a Gauss-reduced basis \(b_1,b_2\) of the positive
rational metric \(g\), so \[
               2|g(b_1,b_2)|\le g(b_1,b_1)\le g(b_2,b_2).
\] Set \(x=g(b_1,b_1)\). If \(x<e^{-2\kappa}\), return the saturated
line \(\mathbb Z b_1\) of degree \(-\tfrac12\log x>\kappa\). Otherwise
round the symmetric Gram entries of \(4e^{2\kappa}g\) in this unimodular
basis to nearest integers, obtaining a form \(h\). For
\(z=z_1b_1+z_2b_2\), reduction gives \[
 g(z,z)\ge x(z_1^2-|z_1z_2|+z_2^2)
        \ge\tfrac{x}{2}(z_1^2+z_2^2)
        \ge\tfrac12 e^{-2\kappa}(z_1^2+z_2^2).
\] Rounding changes the quadratic value by at most
\(\tfrac12(|z_1|+|z_2|)^2\le z_1^2+z_2^2\le2e^{2\kappa}g(z,z)\).
Therefore \[
                           2e^{2\kappa}g\le h\le6e^{2\kappa}g, \tag{17}
\] which satisfies (3) for \(C_a\ge6\). Returning to the original
unimodular basis preserves integrality.

For the running time, repeatedly subtract a nearest integral multiple of
\(b_1\) from \(b_2\), and exchange the vectors if the first now has
larger norm. Suppose an exchange changes \(x\) to \(x'\) with
\(x/3<x'<x\). The old cross term has magnitude at most \(x/2<3x'/2\), so
the next nearest multiple is \(0\) or \(\pm1\). After this subtraction
the second squared norm is at least \(x'\), and the exchanges stop.
Every exchange except possibly the last therefore reduces the first
squared norm by a factor of at least three. The quadratic values have a
common denominator of at most exponential size in \(\beta'\), and the
largest basis norm never increases. This gives \(O(\beta')\) exchanges.
The smallest eigenvalue of the original Gram bounds the intermediate
coordinates by \(2^{\operatorname{poly}(\beta')}\). The entire
computation, including the rational comparisons with \(e^{-2\kappa}\),
has polynomial bit cost.

\section{7. The recursive algorithm and its output
proof}\label{the-recursive-algorithm-and-its-output-proof}

For \(N\ge2\), apply the approximation algorithm over \(E_{N/2}\) to
\((\operatorname{Res}\Pi,h')\) with \(\eta=1\). Induction supplies its
rank-two calls. Write \(Y\) for the first nonzero term of the returned
chain, and take \(F'\) and \(a\) from (5).

If \(Y\) is proper and \(\mu(Y)>\kappa\), Lemma 2 supplies the required
\(O_N\)-line: its degree is at least \(\mu(Y)>\kappa\ge0\). In every
other case return the form \(h=F\) from (14). To verify this choice,
first observe that \(\mu(Y)\le\kappa\). This holds by the test if \(Y\)
is proper and by (11) if \(Y=\operatorname{Res}\Pi\), since then
\(\mu(Y)<0\). Equation (5) gives \[
             a\le e^{2\kappa+1+16C_c}\Theta_0(N/2)^4. \tag{18}
\] Combining (5) and (16) gives the two inequalities \[
                 (3a/5)g\le h\le 2ag . \tag{19}
\] For the lower bound on \(a\), a positive integral form gives an
injection of a lattice into its integral dual. The finite index of its
image implies that the degree of the lattice is at most the degree of
the dual, its negative. Applied to \(F'\le Ch'\), this gives
\(2\mu(\operatorname{Res}\Pi)\le\log C\). Taking \(C=a/4\) and using
(11), we deduce \[
              \log(a/4)\ge-(\log 2)/N,\qquad a\ge4\cdot2^{-1/N}\ge2.
\] Consequently \(h\ge(6/5)g\). For the upper bound use
\(\Theta_0(N/2)\le\Theta_0(N)\) and choose once and for all an integer
\[
                  C_a\ge\max\{6,2\exp(1+16C_c)\}. \tag{20}
\] Equations (18) and (19) now give \(h\le a_0(N)e^{2\kappa}g\), as
required in (3).

This proves correctness whenever the lower-field calls return correct
answers. Section 8 accounts for their random running times. The branch
and the final line test use exact arithmetic. For a pseudobasis
\(W=\sum_i\mathfrak b_i f_i\) over a real field of degree \(d\), we have
\[
 e^{-2d\deg W}
    =\operatorname{Nm}\Bigl(\prod_i\mathfrak b_i\Bigr)^2\,
       \operatorname{Nm}\bigl(\det(h(f_i,f_j))_{ij}\bigr). \tag{21}
\] Thus a slope test compares a rational norm product with an integer
power of the given \(e^{2\kappa}\). Hermite normal form, relative
traces, intersection with the saturated line, and the construction of
(14) all have polynomial bit cost. Equation (18) bounds the returned
form without requiring a numerical logarithm at a decision boundary.

\section{8. Composition with history-dependent Las Vegas
calls}\label{composition-with-history-dependent-las-vegas-calls}

A recursive subproblem and its sampling queries can depend on earlier
random outputs. The following estimate accounts for this dependence.

\textbf{Lemma 3.} Suppose an outer algorithm is sound for every oracle
giving correct history-dependent answers. Conditional on the history at
entry, let \(T_0\) bound its expected work outside subcalls and \(I_i\)
bound its expected number of calls of type \(i\). Suppose every
subalgorithm is sound and its conditional expected cost on each reached
input is at most \(T_i\), uniformly over histories and allowed Gaussian
sampling oracles. Then the composition is sound, terminates almost
surely, and has conditional expected cost at most \[
                              T_0+\sum_i I_i T_i. \tag{22}
\]

\textbf{Proof.} Give each transition fresh random bits, allowing its law
to depend on the full past. Fixing the subcalls' random bits defines a
history-dependent oracle for the outer algorithm. To define this
comparison oracle everywhere, assign any correct answer on a subcall
history that would fail to terminate. The outer sampling transitions
still use independent fresh bits, and their conditional laws satisfy the
Gaussian sampling guarantee. Thus the outer cost and call-count bounds
apply after averaging over the subcalls' random bits.

Whether a given call occurs is known before it starts. Conditional on
its occurrence and that history, its expected cost is at most \(T_i\).
Sum over all possible calls of type \(i\). Monotone convergence applies
to these nonnegative costs and gives the bound \(I_iT_i\), hence (22).
Each reached subcall terminates almost surely by its finite conditional
expected cost, and the bound on outer work also excludes an infinite
computation except on a null event. The comparison thus gives the same
output law as the actual computation, whose answers are sound.
\(\square\)

The Gaussian sampling definition, the improvement trials, the
approximation procedure, and the induction in Section 9 give these
uniform conditional estimates. Successive returned forms and submodules
may be dependent.

\section{9. The height-independent
recurrence}\label{the-height-independent-recurrence}

Let \(t_N(\beta')\) be the least uniform bound on the conditional
expected number of steps of \(\mathrm{RankTwo}_N\) on inputs of at most
\(\beta'\) bits, counting a sampling call as one step. Allow the bound
to be infinite until proved finite. The constants may depend on the
fixed sampler output exponent \(c_s\).

For \(N\ge2\), restriction produces a rank-four approximation input of
at most \((2N\beta')^C\) bits with \(D\le(2N)^C\). Section 2 gives an
absolute \(c\ge1\) with the following properties.

\begin{itemize}
\tightlist
\item
  Expected outside work and expected number of child calls are each at
  most \((2N\beta')^c\).
\item
  Outside sampling queries have rank at most \((2N)^c\) and size at most
  \((2N\beta')^c\).
\item
  Each \(\mathrm{RankTwo}_{N/2}\) query has at most \((2N)^c\) bits.
\end{itemize}

In the last bound the input size \(\beta'\) has dropped out. At rank
four and \(\eta=1\), \(c_Q=O(\log(2N))\). The improvement query uses
fixed \(r,\kappa\) and rounds \(t\) on a fixed dyadic grid. Consequently
the original metric denominator and the denominators of earlier bounds
do not enter the child's input. Within the outer approximation
procedure, the height reset of Lemma 17.4 and the bounded-row lattice
intersections of the improvement chapter give the stated outside bound.

By Lemma 3 and the base case, \[
 t_N(\beta')\le(2N\beta')^c\bigl[1+t_{N/2}((2N)^c)\bigr],\qquad
 t_1(\beta')\le(\beta')^c . \tag{23}
\] In particular every \(t_N\) is finite. Set \(L=\log_2(2N)\) and take
\(A\ge2(c+c^2+1)\). If \(t_{N/2}(b)\le2^{A(\log_2 N)^2}b^c\),
substitution in (23) yields \[
 t_N(\beta')\le(\beta')^c\,2^{A(L-1)^2+(c+c^2)L+1}
                         \le(\beta')^c\,2^{AL^2}. \tag{24}
\] The initial bound in (23) starts the induction. Hence \[
                         t_N(\beta')\le2^{O(\log^2(2N))}(\beta')^c. \tag{25}
\] Rounding at the recursive call keeps the exponent of \(\beta'\) equal
to \(c\) at every level.

After enlarging absolute constants, sampling queries below the top level
have rank at most \((2N)^C\) and size at most \((2N)^{C+C^2}\). Queries
outside the first child recursion have at most \((2N\beta')^C\) bits.
Through all \(\log_2 N\) levels, each sampling instance thus has
polynomial original bit length and rank at most \((2N)^C\). The returned
forms and saturated lines can be represented in canonical encodings
bounded by these input sizes.

\textbf{Theorem 4 (tower construction).} Under the rank-four
approximation assumptions of Section 2, the recursion constructs
\(\mathrm{RankTwo}_N\) for every dyadic \(N\). For every sampling
oracle, each terminating output satisfies (3) or the strict line-degree
alternative. With a Gaussian oracle the computation terminates almost
surely, has conditional expected cost (25), and uses the sampling ranks
and bit sizes just established. Substituting the ordinary quantum
sampler gives expected running time
\(2^{O(\log^2(2N))}\operatorname{poly}(\beta')\), with a fixed exponent
on original input size.

Indeed both the preparation and sampling costs are quasipolynomial in
the sampling rank and polynomial in the written input size. Charging
preparation anew at every call and summing over the expected number of
calls bounded by (25) gives the claimed quantum time. Correct outputs
are checked exactly.

\section{10. General rank, choice of constants, and
failure}\label{general-rank-choice-of-constants-and-failure}

For native rank \(\delta\ge2\) and rational \(0<\eta\le1\), apply the
full approximation algorithm of the preceding chapter with the rank-two
subroutine now available. Its degree parameter satisfies \[
                     \log D\le C[\log(2N)+\delta^2+\log(1/\eta)] .
\] Choose \(C\) in \[
                   m_*=\left\lceil(2N/\eta)^{C\delta^2}
                                      2^{C\delta^4}\right\rceil
\] large enough that \(m_*\) bounds \(N(2D+1)^{\delta^2}\), all rounded
rank-two query sizes, and the polynomial sampling-rank bound in Theorem
4. For original input length \(\beta\), the outside sampling queries
have rank at most \(m_*\) and size at most \((m_*\beta)^C\). Both
expected outside work and expected number of \(\mathrm{RankTwo}_N\)
calls are at most \((m_*\beta)^C\). Each child input has at most \(m_*\)
bits independently of \(\beta\). Therefore Lemma 3 and Theorem 4 give \[
 \mathbb E[\text{steps, counting each sampling call as one}]
              \le2^{O(\log^2(2N))}(m_*\beta)^C . \tag{26}
\] Sampling calls inside \(\mathrm{RankTwo}_N\) also have rank at most
\(m_*\) and size polynomial in \(m_*\). With the quantum sampler their
cost gives an overall bound \(2^{O(\log^2(2m_*))}(m_*\beta)^C\).

This substitution proves the running-time assertion in Theorem 14.1 of
the primary paper. The approximation algorithm returns a chain of
canonical terms containing the slope gaps greater than \(3\eta/8\). It
also returns a certificate \(p_U\le p_W+3\eta/16\) with exponent at most
\(C\delta^2\log(2\delta N/\eta)/\eta\) and an integral form satisfying
\[
 \frac{3a}{10\delta}h\le F\le\frac a\delta h,\qquad
 \log a\le2p_W(1)+4\log\Theta_0(N)+C\delta^2.
\]

Choose constants in the following order. First fix the ordinary Gaussian
constant and the tensor square-root error constants \(C_z,C_c\). Choose
\(C_a\) by (20), then the improvement constants, including the exponent
defining \(\Theta\). Its loss is
\(c_Q=O(\log(2N)+\delta^2+\log\log D)\). Finally choose the constants
\(C_m,C_M\) for the shape degree and the arithmetic and time exponents.
When \(D\) is chosen on the scale
\(\exp(C_M[\log(2N)+\delta^2+\log(1/\eta)])\), the \(\log\log D\) term
permits the same expression in brackets to bound the loss after
enlarging \(C_M\), as proved in the shape chapter. Inequality (5) is
independent of \(c_Q\) and of the lower-field oracle's constant.

The construction begins with Gauss reduction for \(\mathrm{RankTwo}_1\).
At each larger degree, \(\mathrm{RankTwo}_{N/2}\) supplies the oracle
for \(\mathrm{Approx}_{N/2}\), and the result constructs
\(\mathrm{RankTwo}_N\). Inserting this last subroutine in
\(\mathrm{Approx}_N\) proves the approximation theorem at degree \(N\).
Exact recovery and verification of the canonical filtration then use the
separate finite recovery construction in Section 24 of the primary
paper.

All branch decisions and completed outputs use exact arithmetic. The
improvement and approximation bounds include the work of failed trials.
Cutting off a run at a prescribed multiple of its conditional expected
time gives a recognizable failure with the probability bound from
Markov's inequality. Repetition preserves soundness under the same
conditional hypotheses.

\section{11. Source correspondence and audit
scope}\label{source-correspondence-and-audit-scope}

The primary source is
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{Quasi-polynomial
quantum algorithms for lattices}, fixed at commit
487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336. Sections 3--5 develop Lemmas
23.1--23.2. Sections 6--7 develop Construction 23.4 and the complete
output proof of Proposition 23.5. Sections 8--9 develop Lemmas 23.3 and
23.6, including all-history composition and the
original-height-independent child input. Section 10 records the constant
order of Remark 23.7 and the dependency direction of Section 23.4.

The Approx dependency is exactly the relevant part of Theorem 17.16 and
(17.5), Lemma 16.4 and Proposition D.4. Its full assembly is proved in
the preceding chapter. The already developed
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/IMPROVEMENT_TRIALS_AND_CANONICAL_FORM_ITERATION.md}{improvement
trials and iteration} supplies its improvement-query height and
conditional trial interfaces. The actual module, integral-form and
normalized determinant conventions are those of primary Sections 15 and
17 and the earlier manuscript foundations.

\chapter{31. Exact canonical filtrations by elementary
modifications}\label{exact-canonical-filtrations-by-elementary-modifications}

\textbf{WORKING MANUSCRIPT --- Chapter 31.} This chapter completes the
exact \texttt{Find/Verify} construction of primary Section 24 from the
proved shape bootstrap, two-stage \texttt{Approx} assembly and
field-tower oracle construction. A fixed residue-field modification
amplifies an arbitrarily small slope gap. The construction produces
finite integral-form certificates, and the verifier uses only
deterministic exact arithmetic. The quantum sampler is substituted only
after the classical conditional-cost and original-height bounds have
been proved.

The immediate dependencies are
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/SHAPE_ERROR_POTENTIALS_AND_TWO_STAGE_CONTRACTION.md}{Chapter
28} for shape inequalities,
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/TWO_STAGE_APPROXIMATION_AND_CANONICAL_POLYGON.md}{Chapter
29} for the actual approximation assembly, and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RANK_TWO_ORACLES_AND_FIELD_TOWER_INDUCTION.md}{Chapter
30} for the rank-two field tower. No exact current-field filtration is
used to construct any of those dependencies. This unit does not claim
unrestricted exact shortest-vector search merely from computing a
canonical filtration.

\section{1. Input, normalized degrees and the completed approximation
interface}\label{input-normalized-degrees-and-the-completed-approximation-interface}

Let \(\Lambda\) be a written marked module lattice of ring degree \(n\),
a power of two, and native rank \(k\) over
\(R=\mathbb Z[\zeta]/(\zeta^n+1)\). Its ordinary rank is \(kn\), its
rational Gram is positive, and its mark is an isometry satisfying
\(\zeta^n=-1\). Let \(\beta\) be its total binary encoding length.

Put \(N=\lceil n/2\rceil\), \(E=E_N\), the real subfield of the
\(4N\)-th cyclotomic field, and \(\mathcal O\) its integers. The
underlying group of \(\Lambda\) becomes an \(\mathcal O\)-module \(U\)
of rank

\[
\delta=\frac{kn}{N}\le 2k.
\tag{1}
\]

For \(n\ge 2\), \(\theta=\zeta+\zeta^{-1}\) acts as the generator of
\(E\). Its eigenspaces are orthogonal. On the eigenspace for a real
place \(v\), put \(h_v=N\) times the original scalar product. Then

\[
\begin{aligned}
 q_\Lambda(x)&=\frac{1}{N}\operatorname{Tr}_{E/\mathbb Q}\bigl(h(x,x)\bigr),\\
 \operatorname{tr}\bigl(a\,h(x,y)\bigr)&=\langle ax,y\rangle
       \qquad(a\in E),
\end{aligned}
\tag{2}
\]

where \(\operatorname{tr}=\operatorname{Tr}_{E/\mathbb Q}/N\). The trace
pairing is nondegenerate, so rational linear algebra recovers the
\(E\)-valued \(h\) from the rational right side. Integer module
algorithms give a pseudo-basis \(U=\bigoplus_i\mathfrak a_i e_i\) in
polynomial time and original height. For \(n=1\) the same statement
means \(E=\mathbb Q\) and \(U=\Lambda\).

The canonical filtrations of this \(\mathcal O\)-lattice and the
original ordinary marked lattice are the same. Indeed, every term of the
ordinary canonical filtration is fixed by every isometry, hence by the
mark and \(\mathcal O\). Each ordinary semistable successive quotient is
semistable among its \(\mathcal O\)-submodules. The ordinary normalized
determinant of an \(\mathcal O\)-lattice \(M\) is

\[
\operatorname{nd}(M)=c_N\exp\!\left(-\frac{\deg M}{\operatorname{rk}_{\mathcal O}M}\right),
 \qquad c_N=2^{(1-1/N)/2},
\tag{3}
\]

so the successive native slopes have the required strict order.
Uniqueness of the canonical filtration gives the assertion. Its terms
are therefore \(R\)-stable when returned to the original marked lattice,
even though intermediate modifications below need not be \(R\)-stable.

Normalized degree is specified exactly by

\[
r_M=\exp(-2N\deg M)
 =\operatorname{N}\!\left(\prod_i\mathfrak a_i\right)^2
   \operatorname{N}\!\left(\det(h(e_i,e_j))\right)\in\mathbb Q_{>0}.
\tag{4}
\]

Degrees themselves may be logarithms; the positive rationals \(r_M\) are
computed exactly. Slopes and convex hulls will be compared through
products of these rationals.

We use the proved, now closed approximation algorithm. On an arbitrary
written rank-\(\delta\) \(\mathcal O\)-lattice \(V\) with \(E\)-valued
metric and rational \(0<\eta\le1\), \(\mathrm{Approx}(V,\eta)\) has the
following properties.

\begin{itemize}
\tightlist
\item
  Every completed output consists of a chain \(C\) of canonical terms
  containing \(0\) and \(V\), an integer \(m\) with
  \(\delta^2\le m\le C\delta^2\log(2\delta N/\eta)/\eta\), and integral
  positive forms \(\phi_g\) on the actual flag lattices
  \(L_{m\omega_g}(V)\), \(0<g<\delta\).
\item
  Those forms obey
  \(\phi_g\preceq \exp\!\bigl(2m(p_C(g)+3\eta/16)\bigr)T\). Consequently
  \(p_C\le p_V\le p_C+3\eta/16\).
\item
  With the history-conditioned Gaussian oracle, it terminates almost
  surely. For
  \(m_*=\left\lceil(2N/\eta)^{C\delta^2}2^{C\delta^4}\right\rceil\), its
  conditional expected outside-sampler work is at most
  \(2^{C\log^2(2N)}(m_*\beta_V)^C\), sampling calls count as one, and
  every sampling instance has rank at most \(m_*\) and at most
  \((m_*\beta_V)^C\) bits.
\end{itemize}

These are outputs of the explicit two-stage construction and the
well-founded lower-field tower, not assumptions about the existence of
small forms. In particular they hold for \(V\) not arising from a
cyclotomic marked lattice. This matters because the modified lattices
\(U_S\) below can fail to be stable under \(\zeta\).

\section{2. A deterministic verifier for a polygon
certificate}\label{a-deterministic-verifier-for-a-polygon-certificate}

Let \(V\) be a written rank-\(\delta\) \(\mathcal O\)-lattice,
\(\delta\ge2\). A proposed polygon certificate consists of a finite set
\(C\) of saturated submodules, including \(0\) and \(V\), an integer
\(m\), and symmetric matrices \(\phi_g\) on \(L_{m\omega_g}(V)\).
Matrices use dense entry encodings in the compact flag basis; sparse
shorthand is not a certificate encoding. A submodule is represented by a
field basis of its span; its actual lattice is the intersection of \(V\)
with that span, obtained by HNF. Let \(p_C\) be the least concave
function above the corresponding rank-degree points. The certificate has
tolerance \(\eta\) if every \(\phi_g\) takes values in \(\mathcal O\),
is positive at every real place, and satisfies

\[
\phi_g \preceq \exp\!\bigl(2m(p_C(g)+\eta)\bigr)\,T
 \qquad(0<g<\delta).
\tag{5}
\]

Weak duality on the saturated flag line of any rank-\(g\) submodule
\(W\) gives \(2m\deg W\le \log\|\phi_g\|_T\). Thus (5) implies

\[
p_C\le p_V\le p_C+\eta.
\tag{6}
\]

This soundness statement does not require \(C\) itself to consist of
canonical terms. The concave majorant of arbitrary saturated submodule
points is sufficient.

\textbf{Lemma 1 (slack verifier).} There is a deterministic algorithm,
polynomial in the entire written input, which accepts only certificates
satisfying (5), and accepts every certificate satisfying the stronger
bound with \(3\eta/4\) in place of \(\eta\) and \(m\ge\delta^2\).

\textbf{Proof.} Reject malformed field bases, dependent claimed basis
lists, missing endpoints, \(m<\delta^2\), and wrongly sized or
nonsymmetric matrices. Parsing and dimension checks precede the
potentially large flag-lattice computation. For the rectangular shape
\(m\omega_g\), the Weyl dimension product contains the factor \(1+m\)
from the adjacent pair \(g,g+1\); hence
\(\operatorname{rk}L_{m\omega_g}\ge m+1\). A purported matrix with that
dimension needs at least that many written entries. If \(m\) or the
dimension exceeds what the input can contain, reject without
constructing a huge matrix. Length headers larger than the remaining
input are likewise rejected immediately.

For the remaining cases, the numerical \(m\) is bounded by the total
input length. The proved rectangular compact-lattice construction
computes the actual flag lattice in time polynomial in its rank and
source height when \(m\ge\delta^2\). There is no expansion into the full
ambient tensor power.

Compute each \(r_W\) from (4). The upper hull of the rank-degree points
is obtained by exact comparisons of slopes. For example, a comparison
between two adjacent secant slopes is a sign test for an integer linear
combination of three degrees, with coefficients bounded by \(\delta\).
After multiplying by \(-2N\) and exponentiating, it becomes a comparison
of rational products \(r_W\) raised to those integer powers. No
approximate sign decision is needed, however close the slopes are.

If \(W_1,W_2\) are the consecutive hull vertices surrounding rank \(g\),
then

\[
\begin{aligned}
 2m\,p_C(g)&=-\frac{m}{N}\bigl(q_1\log r_{W_1}+q_2\log r_{W_2}\bigr),\\
 q_1,q_2&\ge 0,\qquad q_1+q_2=1,
\end{aligned}
\tag{7}
\]

with rational \(q_i\) of denominator at most \(\delta\). Compute a
rational \(y\) within \(m\eta/16\) of \(2m\,p_C(g)+(7/4)m\eta\). Then
compute a positive rational \(c_g\) with \(|\log c_g-y|\le\eta/32\),
using a certified exponential approximation, for example with relative
error at most \(\eta/64\). Since \(m\ge1\), the total logarithmic error
is at most \(3m\eta/32\), strictly inside the margin \(m\eta/4\).
Therefore

\[
2m\bigl(p_C(g)+3\eta/4\bigr)\le \log c_g\le 2m\bigl(p_C(g)+\eta\bigr).
\tag{8}
\]

All logarithms in (7) are of positive rationals. Their approximation
cost is polynomial in the original bit lengths and \(\log(1/\eta)\). The
absolute magnitude of \(\log c_g\) is polynomial in the verifier's input
length, because numerical \(m\) and the written submodule data are
bounded by that length. Thus \(c_g\) has a polynomial-size rational
encoding even if its value is very large or very small.

Test \(\mathcal O\)-valuedness in the actual inverse coefficient ideals.
Test positivity and \(\phi_g\preceq c_g T\) through the ordinary
rational trace form. An \(E\)-valued symmetric form is positive or
semidefinite at every real place exactly when its normalized-trace form
has that property; rational matrix algorithms decide it exactly. Accept
precisely when all these tests pass. Equations (8) give both
implications of the lemma. □

The slack is intentional. A verifier need not decide an equality
involving an exponential of an arbitrary rational tolerance. It checks
an exact rational matrix inequality strictly between the two prescribed
bounds.

\textbf{Height facts.} For a fixed source \(V\) of \(\beta_V\) bits and
numerical \(m\), a certificate's positive integral matrices have at most

\[
\bigl((1+m)^{\delta^2}\beta_V\bigr)^C\ \text{bits}.
\tag{9}
\]

Indeed \(p_C\le p_V\), and all saturated submodule degrees are at most
\(\beta_V^C\). Thus
\(\phi_g\preceq \exp\!\bigl(2m(\beta_V^C+1)\bigr)T\). The actual group
of \(\mathcal O\)-valued symmetric forms is a fixed rational lattice
with polynomial-height denominator, so this magnitude bound controls its
coefficients. The compact flag-lattice encoding has the size in (9). A
true canonical term \(Y\) has
\(\deg Y=p_V(\operatorname{rk}Y)\ge\min(0,\deg V)\ge-\beta_V^C\). The
bounded-degree HNF estimate gives an actual term encoding of
\(\beta_V^C\) bits. The argument is geometric and algebraic; it does not
assume an algorithm already knows the filtration.

\section{3. Elementary modifications at an arbitrary
prime}\label{elementary-modifications-at-an-arbitrary-prime}

The geometric argument in this section works over the integers
\(\mathcal O\) of any number field \(E\) of degree \(N\), for any prime
ideal \(\mathfrak p\) of residue size \(q\). Write

\[
F=\mathcal O/\mathfrak p,\qquad \varpi=\frac{\log q}{N}.
\]

Metrics need not be \(E\)-valued for this geometric statement. For an
\(F\)-subspace \(S\) of \(U/\mathfrak p U\) let \(U_S\) be its preimage
in \(U\), with the original metric. For a saturated
\(\mathcal O\)-submodule \(W\) of \(U\), write \(S_W\) for its image in
\(U/\mathfrak p U\).

Every saturated submodule of \(\mathfrak p U\) has the form
\(\mathfrak p Y\) for a saturated submodule \(Y\) of \(U\), and
conversely. The following identities hold also for nonfree modules.

\[
\begin{aligned}
 \deg(\mathfrak p Y)&=\deg Y-(\operatorname{rk}_{\mathcal O}Y)\varpi,\\
 \dim_F S_W&=\operatorname{rk}_{\mathcal O}W,\qquad U_{S_W}=W+\mathfrak p U,\\
 W'\cap U_{S_W}&=W+\mathfrak p W'\qquad(W\subseteq W'\text{ saturated in }U).
\end{aligned}
\tag{10}
\]

To prove them, use projectivity of a saturated quotient over the
Dedekind domain \(\mathcal O\). There are module complements with
\(W'=W\oplus W_1\) and \(U=W'\oplus W_2\). Thus
\(W+\mathfrak p U=W\oplus\mathfrak p W_1\oplus\mathfrak p W_2\), and
intersection with \(W'\) gives the last equality. Also
\(W\cap\mathfrak p U=\mathfrak p W\). Local freeness proves
\(\dim_F(W/\mathfrak p W)=\operatorname{rk}_{\mathcal O}W\). The same
decomposition, or localization, identifies
\(\mathfrak p U\cap EY=\mathfrak p Y\). Finally
\(\bigwedge^g(\mathfrak p Y)=\mathfrak p^g\bigwedge^g Y\), so the norm
of its coefficient ideal is multiplied by \(q^g\), proving the degree
shift. Twisting by \(\mathfrak p\) shifts every slope by \(-\varpi\) and
preserves semistability.

\textbf{Lemma 2 (gap amplification).} Let
\(0=M_0\subsetneq\cdots\subsetneq M_s=U\) be the canonical filtration,
with successive slopes \(\mu^{(1)}>\cdots>\mu^{(s)}\). If \(W=M_i\) is a
nonzero proper term and \(S=S_W\), the canonical filtration of
\(U_S=W+\mathfrak p U\) is

\[
0=M_0\subsetneq\cdots\subsetneq M_i=W
 \subsetneq W+\mathfrak p M_{i+1}\subsetneq\cdots\subsetneq W+\mathfrak p M_s=U_S.
\tag{11}
\]

Its successive slopes are

\[
\mu^{(1)}>\cdots>\mu^{(i)}>\mu^{(i+1)}-\varpi>\cdots>\mu^{(s)}-\varpi.
\tag{12}
\]

\textbf{Proof.} The terms of (11) are \(M_\ell\cap U_S\) and are
therefore saturated in \(U_S\). For \(\ell\le i\) the corresponding
quotient is unchanged. For \(\ell>i\), projection
\(M_\ell\to Q_\ell=M_\ell/M_{\ell-1}\) sends \(W+\mathfrak p M_\ell\)
onto \(\mathfrak p Q_\ell\) and has kernel \(U_S\cap M_{\ell-1}\). The
real spans of \(M_\ell\cap U_S\) and \(M_\ell\) are equal, so the
quotient metric is exactly the metric on \(\mathfrak p Q_\ell\). This
quotient is semistable and its slope is \(\mu^{(\ell)}-\varpi\) by (10).
The slopes in (12) are strictly decreasing. The characterization and
uniqueness of the canonical filtration prove the lemma. □

At rank \(g=\operatorname{rk}W\) the new slope gap is the old positive
gap plus \(\varpi\), and is therefore strictly greater than \(\varpi\).
No lower bound on the old gap is needed. The unknown \(W\) is not used
to choose a single modification: the algorithm will enumerate all \(S\)
in a finite vector space.

\section{4. Recovering every term from approximate
polygons}\label{recovering-every-term-from-approximate-polygons}

\textbf{Theorem 3 (finite recovery).} Suppose \(0\le\eta<\varpi/2\). For
every nonzero proper \(S\subset U/\mathfrak p U\), let \(C_S\) be any
finite set of saturated submodules of \(U_S\) containing \(0\) and
\(U_S\), with

\[
p_{U_S}\le p_{C_S}+\eta.
\tag{13}
\]

Form the candidates \(0,U\) and every \(U\cap EX\) for \(X\) in \(C_S\).
Then the upper convex hull of their rank-degree points is the canonical
polygon \(p_U\). The candidates at its strict vertices are exactly the
canonical terms.

\textbf{Proof.} Let \(W\) be a true nonzero proper term and \(S=S_W\).
Equation (10) makes this a nonzero proper residue subspace. In \(U_S\),
Lemma 2 gives \(W\) a gap greater than \(\varpi>2\eta\). A polygon
approximation with error \(\eta\) must contain every canonical term
whose gap exceeds \(2\eta\). For clarity, if rank \(g\) has such a gap,
then \(p_{C_S}(g)\) is strictly above the midpoint of its neighboring
values, because \(p_{U_S}-\eta\le p_{C_S}\le p_{U_S}\). Thus \(g\) is a
vertex forced by one of the listed submodules. Its degree satisfies the
strict canonical-term criterion, so that listed submodule is \(W\)
itself. Hence \(W\) belongs to \(C_S\) and \(U\cap EW=W\) is a
candidate.

Conversely every candidate is a saturated submodule of \(U\), so its
point lies on or below \(p_U\). Since every true vertex is among the
candidates, their upper hull equals \(p_U\). A saturated submodule
attaining a strict vertex of \(p_U\) is uniquely the canonical term of
that rank: intersection and sum with the canonical term would otherwise
contradict the strict neighboring-slope inequality. Duplicate candidates
are compared and removed by HNF. Points on straight portions of the
upper boundary are not inserted as extra terms. □

This proof permits arbitrary sets \(C_S\) in the certificate, not only
honest approximation outputs. That is what makes deterministic
verification independent of the randomized producer.

The number of subspaces of \(F^\delta\) is bounded by

\[
\sum_{g=1}^{\delta-1}4q^{g(\delta-g)}<4\delta\,q^{\delta^2/4}
\tag{14}
\]

after omitting endpoints. Indeed the Gaussian binomial product is at
most \(q^{g(\delta-g)}\prod_{j\ge1}(1-q^{-j})^{-1}<4q^{g(\delta-g)}\). A
concrete enumeration uses reduced row-echelon bases: enumerate pivot
positions and free entries in a fixed order. Each such basis is produced
once, and there is polynomial delay between outputs, including at the
endpoints of the enumeration. The number in (14) is charged numerically.

\section{\texorpdfstring{5. The norm-two prime and original-height
construction of
\(U_S\)}{5. The norm-two prime and original-height construction of U\_S}}\label{the-norm-two-prime-and-original-height-construction-of-u_s}

Return to \(\mathcal O=\mathcal O_N\). If \(\theta=z+z^{-1}\) for a
primitive \(4N\)-th root \(z\), let \(C_N\) be its monic minimal
polynomial, characterized by \(C_N(y+y^{-1})=y^N+y^{-N}\). Then
\(C_N(2)=2\), so

\[
\mathfrak p=(2-\theta)\mathcal O,\qquad
 \operatorname{N}\mathfrak p=2,\qquad \mathcal O/\mathfrak p=\mathbb F_2.
\tag{15}
\]

This includes \(N=1\), where \(\theta=0\) and
\(\mathfrak p=2\mathbb Z\). The prime is explicit and no integer or
ideal factorization is required. Its degree shift is
\(\varpi=\log(2)/N\).

In a written pseudo-basis \(U=\bigoplus_i\mathfrak a_i e_i\), choose an
element \(x_i\) from the given ordinary basis of \(\mathfrak a_i\) that
is not in \(\mathfrak p\mathfrak a_i\). Such an element exists because
\(\mathfrak a_i/(\mathfrak p\mathfrak a_i)\) is one-dimensional over
\(\mathbb F_2\). Membership is decided by HNF. The images of \(x_i e_i\)
form a basis of \(U/\mathfrak p U\).

For each nonzero proper binary subspace \(S\), generate \(U_S\) by
\(\mathfrak p U\) and the linear combinations of the \(x_i e_i\)
representing a reduced row-echelon basis of \(S\). Exact integer HNF and
the module-coordinate conversion give the actual lattice and restricted
original metric. In particular

\[
[U:U_S]=2^{\delta-\dim_F S}.
\tag{16}
\]

Each \(U_S\) is built afresh from \(U\), not by repeated transformations
of the preceding one. The generators, HNF, field chart and metric have
\(\beta^C\) bits, uniformly in \(S\). The index contributes only
\(O(\delta)\) bits. The metric remains \(E\)-valued, so the already
proved general-\(\mathcal O\) algorithm applies. It is not necessary,
and is generally false, that \(\zeta\) preserve each \(U_S\).

Use the following two tolerances.

\[
\eta_{\mathrm{Approx}}=\frac{1}{N},\qquad
 \eta_{\mathrm{Verify}}=\frac{1}{3N}.
\tag{17}
\]

The verifier tolerance satisfies \(2\eta_{\mathrm{Verify}}<\log(2)/N\),
since \(2/3<\log 2\). The approximation certificates have error
\(3/(16N)\), and

\[
\frac{3}{16N}\le\frac34\,\eta_{\mathrm{Verify}}=\frac{1}{4N}.
\tag{18}
\]

Thus every honest output lies strictly inside the verifier's acceptance
range, while every accepted output is strong enough for Theorem 3. The
separation in (18) avoids any equality test at a transcendental
threshold.

\section{6. The complete Find and Verify
algorithms}\label{the-complete-find-and-verify-algorithms}

If \(\delta=1\), the only canonical chain is \(0\subsetneq U\).
\texttt{Find} returns the corresponding original chain and the empty
certificate. \texttt{Verify} accepts exactly that chain with that empty
certificate. The remaining description assumes \(\delta\ge2\).

Fix the deterministic subspace order from Section 4, used by both
algorithms. All lists and matrices use self-delimiting encodings. Each
submodule is represented by the lexicographically first
field-independent subfamily of its canonical HNF basis; saturation is
always taken in the indicated ambient lattice.

\textbf{Find.}

\begin{enumerate}
\tightlist
\item
  For every nonzero proper \(S\subset U/\mathfrak p U\), compute \(U_S\)
  and execute \(\mathrm{Approx}(U_S,1/N)\), with the proved tower
  implementation of its rank-two calls. Retain its returned chain
  \(C_S\), exponent \(m_S\) and certificate matrices.
\item
  Concatenate these records, in the fixed subspace order, into a string
  \(\pi\). Form all candidates \(U\cap EX\) from the recorded submodules
  \(X\), together with \(0,U\). Compute their exact upper hull by
  rational norm-product slope comparisons. Return its strict-vertex
  chain to the original \(\Lambda\) coordinates.
\item
  Execute \texttt{Verify} on the original input, that chain and \(\pi\).
  Return them only if it accepts. If it rejects, repeat the entire
  procedure. Under the proved primitive contracts, every completed pass
  is accepted the first time; this final check enforces soundness as an
  implementation boundary.
\end{enumerate}

\textbf{Verify.}

\begin{enumerate}
\tightlist
\item
  Convert the original marked input to \(U\). Enumerate \(S\) in the
  fixed order. Before computing the next large record, require that some
  certificate input remains; parse the next chain \(C_S\), integer
  \(m_S\) and matrices with bounded length checks. Compute \(U_S\) and
  run Lemma 1 with tolerance \(1/(3N)\). Reject if parsing or any check
  fails. Reject an early end or extra bits after the last record.
\item
  Compute the original candidates and their upper hull exactly, as in
  \texttt{Find}. Accept if and only if the claimed original chain is the
  chain of strict-vertex candidates. Compare the actual lattices by HNF
  in the original basis, not by equality of field spans alone.
\end{enumerate}

This verifier is polynomial in its total input length, including
malformed inputs and growing \(k\). Although the total universe of \(S\)
may be exponential in \(\delta^2\), each reached \(S\) requires a
nonempty certificate record. The algorithm stops when that record is
missing. The subspace enumerator has polynomial delay, and there are at
most as many processed records as input bits. The matrix-size safeguards
of Lemma 1 prevent a short binary header from requesting a huge
computation. Every remaining arithmetic operation is polynomial in the
written source and processed record lengths.

If \texttt{Verify} accepts, (6) gives (13) at \(\eta=1/(3N)\) for every
\(S\), so Theorem 3 proves that the claimed chain is exactly the
canonical filtration of \(U\) and hence of \(\Lambda\). This correctness
proof does not refer to any sampler, any probability bound, or the
behavior of \texttt{Find}.

For every terminating \texttt{Find} execution, the proved
\texttt{Approx} output satisfies (18) with \(m_S\ge\delta^2\). Lemma 1
therefore accepts each record and the computed hull is the unique
correct chain. Thus verification accepts on its first completed
invocation. In particular no malformed-oracle successful branch can
return an incorrect chain. A bad sampling oracle may obstruct
termination, which is separate from soundness.

\section{7. Certificate size and expected classical
work}\label{certificate-size-and-expected-classical-work}

There are fewer than \(4\delta\,2^{\delta^2/4}\) approximation calls.
Their source encodings have \(\beta^C\) bits. The certificate exponent
on each is at most

\[
m_{\sharp}\le C\delta^2 N\log(2\delta N^2)\le (2kn)^C.
\tag{19}
\]

Each returned \(C_S\) consists of canonical terms of \(U_S\) and has
polynomial original-height encodings. Its matrices satisfy (9).
Therefore the entire certificate and the output chain have

\[
|\pi|+|\mathrm{chain}|\le (2kn)^{Ck^2}\beta^C\ \text{bits}.
\tag{20}
\]

The exponent on \(\beta\) is absolute, independent of \(n,k\) and the
number of modifications. The proof uses separate direct bounds on every
\(U_S\), term and integral form; it never repeatedly raises a previous
encoding bound to a new polynomial power.

Set

\[
M_*=\left\lceil (2n)^{Ck^2}\,2^{Ck^4}\right\rceil
\tag{21}
\]

with \(C\) sufficiently large. For \(\eta=1/N\) and \(\delta\le2k\),
this dominates the degree, instance rank, rank-two query-height and
subspace-count bounds of the closed approximation theorem. Thus every
sampling instance in \texttt{Find} has rank at most \(M_*\) and at most
\((M_*\beta)^C\) bits. Conditioned on the history before each
modification, \texttt{Approx} has the proved expected bound. Include
source construction, candidate saturation, hull arithmetic and the final
verifier. Counting each sampling call as one step, the conditional
bounds sum to

\[
\mathbb E\bigl[\text{steps of }\mathrm{Find}\bigr]
 \le 2^{C\log^2(2n)}(M_*\beta)^C.
\tag{22}
\]

No independence between different modification calls is assumed. The
history determines whether a call occurs, and the bound for its
conditional expected cost is uniform over that history. Every call
terminates almost surely, and the number of modifications is finite, so
the whole algorithm terminates almost surely for the Gaussian oracle.

Equation (22) pays for every subspace, including those that reveal no
new term. The existence of a good \(S_W\) is used only to prove
coverage, not to charge an unobserved successful branch at unit cost.

\section{8. A deterministic bound on every execution
prefix}\label{a-deterministic-bound-on-every-execution-prefix}

To implement a clock around a randomized algorithm, an expectation alone
is not a bound on the classical work between oracle or random-bit
events. We give the needed prefix bound, including adversarial sampling
answers of the allowed length.

For an algorithm \(A\) on a fixed written input let \(u(A)\) be the
supremum, over all initial execution segments, of \(s/(I+1)\), where
\(s\) is the number of classical bit steps and \(I\) the number of
sampling calls and random-bit-generation events in that segment. In an
oracle-parameterized algorithm, a rank-two call counts as one step and
its answer is assumed correct and canonically encoded. A random-sign
vector generation can be regarded as one event, with its polynomial bit
cost included in \(s\).

Three elementary rules suffice.

\begin{enumerate}
\tightlist
\item
  A sequence of at most \(j_0\) components, each with \(u\le T\), has
  \(u\le j_0T\).
\item
  A sequence of components with \(u\le T\), where every completed
  component followed by another contains at least one counted event, has
  \(u\le2T\). A segment ending in component \(j\) has \(j\le I+1\) and
  at most \((I+j)T\) steps.
\item
  If \(u(A)\le T\) and every rank-two call is replaced by an algorithm
  \(B\) with \(u(B)\le T'\), the composed bound is \(u\le T(1+T')\). To
  see this, if \(s_0,I_0\) count only outer work, there are at most
  \(s_0\) child calls. Their combined work is at most \((I-I_0+s_0)T'\),
  while \(s_0\le(I_0+1)T\). Adding gives at most \((I+1)T(1+T')\).
\end{enumerate}

For the explicit \texttt{Approx} assembly, deterministic loop counts and
direct bit bounds are polynomial in \(X=N(2D+1)^{\delta^2}\beta\). Its
remaining retry loops are rounding proposals, random-sign trials and
improvement trials. Each such iteration contains a counted event, and
its data have the uniform height bound already proved. The fixed
algorithm collection has absolute nesting depth. Applying the first two
rules inward to outward yields \(u(\mathrm{Approx})\le X^C\), with a
correct abstract rank-two oracle.

At rank four and \(\eta=1\) the tower query heights reset to \((2N)^C\)
independently of the old input length \(b\). The third rule therefore
gives the same recurrence for \(u\) as for the conditional expected
tower cost:

\[
u_1(b)\le b^c,\qquad
 u_N(b)\le (2Nb)^c\left[1+u_{N/2}\bigl((2N)^c\bigr)\right].
\tag{23}
\]

Descending the dyadic tower gives \(u_N(b)\le2^{C\log^2(2N)}b^C\). The
original \(b\) exponent is not multiplied at each level. Combining the
finitely many \texttt{Approx} calls, and using that every completed pass
is accepted without an outer repeat, proves for every execution prefix
of \texttt{Find}

\[
s\le (I+1)\,2^{C\log^2(2n)}(M_*\beta)^C.
\tag{24}
\]

This is a worst-prefix bound for all allowed sampling answers, not a
high-probability bound. It ensures that a clock can account for
inter-call work without an unpriced long deterministic interval. The
same original-height reset that made the tower's expected recurrence
valid makes (23) valid.

\section{9. Sampler substitution, preprocessing and zero-error
clocks}\label{sampler-substitution-preprocessing-and-zero-error-clocks}

The proved ordinary quantum sampler has a preprocessing algorithm
\(A_0\) for an integral Gram \(b\) and a sampling algorithm \(A_1\) for
each valid instance \((b,S,c,\epsilon)\). \(A_0\) has expected cost and
output length bounded by

\[
T(D,B)=2^{O(\log^2(2D))}B^C
\]

at ordinary rank \(D\) and input length \(B\). Both algorithms have this
qubit bound, and \(A_1\) has this step bound in every execution.
Conditioned on its stored preprocessing output and on all previous
calls, its distribution satisfies the required total variation contract.
Fresh random bits and fresh qubits at each call preserve the
complete-history condition used throughout the proof.

Implement a sampling call by finding or creating the cached output of
\(A_0\) for its exact integral Gram, then running \(A_1\) on the written
instance. Charging a full fresh preprocessing bound for every call only
increases the estimate; no reuse probability is assumed. From
(21)--(22), the conditional expected work of each reached call is at
most \(2^{C\log^2(2M_*)}\beta^C\). If \(I\) is the random number of
calls, then

\[
\mathbb E\!\left[\sum_i \mathrm{cost}_i\right]\le T_{\max}\,\mathbb E[I],
\tag{25}
\]

because the history before call \(i\) determines whether it occurs and
bounds its expected cost uniformly. Together with the classical work
bound, this gives total expected counted work at most

\[
T_*=2^{C\log^2(2M_*)}\beta^C.
\tag{26}
\]

The preprocessing dictionary stores classical data. For example,
deterministic lookup by comparing Gram encodings is polynomial in their
written lengths and the number of prior calls. Such bookkeeping need not
be assumed constant time. Under a clock, (24) and the stored-output
bounds give a fixed polynomial bound on all uncounted bookkeeping in the
source parameters and the number of counted steps; enlarging the
absolute constant in (26) absorbs it.

Choose an explicit upper bound of the form (26) for the expected counted
work, including actual preprocessing steps. Stop an execution as soon as
its counted work exceeds twice this bound, returning \texttt{failure}.
If preprocessing itself has not finished by that point, interrupt it as
well. Markov's inequality bounds the probability of timeout by \(1/2\).
The total work, including classical bookkeeping and clock updates, is
bounded in every execution by \(2^{C\log^2(2M_*)}\beta^C\) after
increasing \(C\). Equivalently one may count the events in (24), each
\(A_1\) execution and each completed \(A_0\) execution, charging a long
\(A_0\) run its elapsed steps up to the cutoff; the same prefix argument
supplies the deterministic overhead bound.

Every non-failure output has passed the deterministic verifier and is
therefore correct. This is zero error with recognized failure, not a
claim of deterministic successful termination. Repeating the bounded
procedure with fresh randomness gives failure probability at most
\(2^{-t}\) after \(t\) attempts, conditionally on every previous failed
attempt. The correctness guarantee needs no probability estimate.

Between calls only classical information is retained. Consequently the
live quantum workspace is bounded by the largest one-call workspace,
which is at most \(2^{C\log^2(2M_*)}\beta^C\). It is not multiplied by
the number of stored preprocessing records. Their classical storage and
access costs have already been charged.

For fixed \(k\), \(\log M_*=O(\log(2n))\), so the result is strict
\(2^{O_k(\log^2(2n))}\operatorname{poly}(\beta)\). More generally (21)
gives \(\log M_*=O(k^2\log(2n)+k^4)\); these rank dependencies must be
retained. At no point is a bound quasipolynomial in the total original
bit length substituted for a fixed polynomial dependence on \(\beta\).

\section{10. Existence and classical use of
certificates}\label{existence-and-classical-use-of-certificates}

The deterministic verifier and the size bound do not require the quantum
sampler to be assumed as an oracle for existence. One may construct a
bounded-output Gaussian oracle abstractly. On an ordinary rank-\(D\)
instance, let \(y\) have the ideal dual Gaussian law and put
\(x=\log(16D)\). The standard one-dimensional tail bound at each primal
basis vector \(e_i\) gives, simultaneously except with probability less
than \(1/8\),

\[
|(y-c)(e_i)|^2\le x\, S(e_i,e_i),\qquad 1\le i\le D.
\tag{27}
\]

Condition that law on these inequalities. The change in total variation
is less than \(1/8\), hence at most either requested error \(1/8\) or
\(1/4\). The coordinates \(y(e_i)\) are integers. The rational center,
diagonal values \(S(e_i,e_i)\), and (27) bound their total bit length by
\(B^{c_s}\) for one sufficiently large fixed \(c_s\). This is an
existence construction, not an algorithm that this chapter charges as
efficient sampling.

With that oracle, the classical \texttt{Find} theorem terminates almost
surely. Therefore at least one completed execution exists, and its
output provides a certificate \(\pi\) satisfying (20). The verifier is
independent of \(c_s\) and of the sampling distribution. This proves
finite certificate existence directly, in addition to the constructive
quantum route.

For any fixed bound on native rank \(k\), these certificates have
polynomial length in \(\beta\). They certify semistability and its
negation: after verification, the lattice is semistable exactly when the
chain has no nontrivial term. They also permit exact comparison of a
specified canonical normalized determinant with a rational squared
threshold. For the corresponding quotient \(P\), compare the rational
determinant \(\det(\operatorname{Gram}P)\) with the threshold raised to
\(\operatorname{rk}_{\mathbb Z}P\). No numerical approximation of a
slope is needed for this decision.

\section{11. Completed scope and
sources}\label{completed-scope-and-sources}

\textbf{Theorem 4 (exact construction and verification).} On every
written marked lattice of native rank \(k\) and ring degree \(n\), the
preceding algorithm returns its exact canonical filtration and a
certificate of size (20). Its deterministic verifier runs in polynomial
time in its full input and accepts no incorrect filtration. With a
Gaussian sampling oracle the algorithm terminates almost surely with the
bound (22) and the instance bounds following (21). With the proved
quantum sampler, a clocked implementation returns the certified
filtration or recognized failure, the latter with probability at most
\(1/2\), within \(2^{C\log^2(2M_*)}\beta^C\) steps and qubits. The
exponents on the original height are absolute. Every completed output is
sound for arbitrary oracle answers of the stipulated lengths.

The algorithm computes the exact canonical filtration despite
arbitrarily small original slope gaps. Its ingredients are actual
modified lattices, finite shape certificates, exact rational hull
arithmetic, the proved two-stage approximation algorithm and the
lower-field rank-two tower. Its uncertainty is confined to runtime;
verification rules out an incorrect successful output. The proof does
not enumerate original short words or assume an unpriced branch
containing one.

The same modifications, certificates and algorithm apply directly to any
\(E\)-valued \(\mathcal O_N\)-lattice of native rank \(\delta\), with
\(N,\delta\) in place of \(n,k\). In that generality the answer is its
canonical filtration by \(\mathcal O_N\)-submodules. It need not be the
canonical filtration of the underlying ordinary lattice. For example,
\(\mathbb Z[\sqrt2]\) with metric \(x^2\) has native rank one and hence
no proper native term, while its normalized-trace Gram
\(\operatorname{diag}(1,2)\) is not ordinarily semistable. Equality of
the two filtrations in the marked input theorem uses the specific
isometry-invariance argument of Section 1.

The primary source is
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{\emph{Quasi-polynomial
quantum algorithms for lattices}}, pinned at commit
\texttt{487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336}.

This unit develops primary Section 24 in full through its certificate
corollaries, together with Lemma D.5, Theorem A and Corollary 9.9. The
source adapter and prime are Lemmas 15.3 and 15.7. The verifier uses the
compact rectangular construction of Lemma C.8(b), the exact degree and
matrix tests of Appendix C, and the weak-duality certificate theorem of
Section 15. The prefix-composition proof is the operative argument of
Appendix D.4; the conditional sampler substitution is Section 9.3's
summation over reached calls.

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/SHAPE_ERROR_POTENTIALS_AND_TWO_STAGE_CONTRACTION.md}{shape-contraction
chapter},
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/TWO_STAGE_APPROXIMATION_AND_CANONICAL_POLYGON.md}{two-stage
approximation chapter}, and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RANK_TWO_ORACLES_AND_FIELD_TOWER_INDUCTION.md}{field-tower
chapter} supply the completed immediate dependencies. Earlier chapters
supply the compact actual flag lattices, Gaussian rounding, integral
forms, and sampling interface. No unpublished change to an earlier
chapter is required by this proof.

The source development and this exposition received full static readback
and independent analytical review. No mathematical program, numerical
experiment, test or build was used for this chapter. See the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/README.md}{manuscript
contents} for the distinction between the completed canonical-filtration
construction and the separate original-minimum coverage problem.

\chapter{32. Coherent equation acquisition and finite original-word
readout}\label{coherent-equation-acquisition-and-finite-original-word-readout}

Working Chapter 32, 10 December 2026. The preceding chapter supplies a
bounded quantum algorithm for a canonical lattice filtration, with a
deterministic certificate. We now explain how that algorithm can be used
coherently to acquire equations, and how a complete finite root or
section reader can remain coherent as well. The eventual outputs are
exact words in the original lattice.

The construction combines compatible vanishing prefixes obtained from
different metrics. It does not require a preselected successful metric
or a prepared shortest word. Two mathematical hypotheses remain
explicit: the total acquired equation span must pass a fully priced
finite-reader gate, and sufficiently many metric labels must enlarge
every unfinished span. Neither hypothesis is established here for every
original input. A classical random-label wrapper around the same quantum
filtration primitive is already quasipolynomial when the inverse
progress mass is quasipolynomial. Coherence improves its query
dependence by a square root; it does not by itself give a
complexity-class separation or an unconditional exact-SVP algorithm.

\section{1. Actual source data and a common protected
set}\label{actual-source-data-and-a-common-protected-set}

It is useful to distinguish three finite encodings. A \emph{metric
label} is a short string from which an auxiliary positive form can be
computed. An \emph{equation encoding} is an exact basis of a field
subspace in a written coefficient lattice. A \emph{word encoding} is an
exact coordinate vector in the original input basis. A quantum register
may hold a superposition of any of these classical encodings. Nothing in
the construction requires an unknown field element to be read from its
amplitudes.

Copying an encoding by XOR is a reversible operation on
computational-basis strings. On a superposition it creates entanglement
with the computed data; it does not clone an unknown amplitude state.
Coefficient and root registers can therefore remain entangled without
measuring either. Their precision requirements come from exact
number-field encodings, coefficient and root heights, and controlled
gate approximation. No uncertainty principle between coefficients and
roots is invoked.

Let \(K=Q(\zeta _{2n}), n\) dyadic, \(R=O_{K}\). Let \(M\) be a written
full actual \(R\)-coefficient lattice of native rank \(P\ge 1\), with a
faithful coefficient map into \(K^{P}\). The actual ideal denominators,
value-module relations and source membership are retained. Put \(D=nP\).
The intended original-word problem supplies a nonempty protected set
\(T\) of tags containing the tag of at least one original minimum. For
example, \(T\) may be all tags of original words through a proved
incumbent cap \(B\) on one acquired source branch.

A succinct family has \(q\)-bit labels \(j\) in \(\{0,1\}^{q}\). From
the original input and \(j\), a fixed algorithm computes a rational
positive invariant metric \(H_{j}\) on \(M\), a positive rational cutoff
\(b_{j}\), and the evaluation data needed for the complete-prefix
vanishing theorem. All encodings have at most \(\beta _{F}\) bits and
are acquired in time \(\tau _{F}\), uniformly in \(j\). Invalid or
padding labels are assigned the zero prefix. The numerical number
\(Q=2^{q}\) of labels need not be enumerated.

For each valid label, let \(Z_{j}\) be the entire canonical prefix whose
squared quotient scales are strictly below \(b_{j}\), and let

\begin{align*}
 & W_{j}=K Z_{j} \subset  K^{P}. \tag{1}
\end{align*}

The required safety premise is

\begin{align*}
 & f(t)=0 \text{ for } \text{ every } j, \text{ every } f \in  W_{j}, \text{ and } \text{ every } t \in  T. \tag{2}
\end{align*}

This premise is supplied by actual coefficient integrality and the
product evaluation contraction, not by looking at a winner after the
call. For instance, on the affine module \(M_{J}\) of the cited four-tag
reader, a source-computed evaluation bound \(\kappa _{j}\) permits any
rational \(b_{j}\) below \(g(J)/(4 \kappa _{j} B^{2})\). Every resulting
prefix then vanishes on the same branch cap, whether it is useful or
zero. The metric bank may be formed before any original word is found.

The word \emph{entire} in the definition of \(Z_{j}\) matters. A
complete-prefix vanishing theorem controls evaluation on successive
canonical semistable quotients. If evaluation were nonzero on the first
such quotient, quotient contraction would give an image scale no greater
than that quotient's scale, contradicting the lower bound supplied by
the actual integral target ideal. After one vanishing term is removed,
evaluation descends to the next quotient; its dual norm cannot increase
under orthogonal quotient. This argument captures the whole prefix. A
list of individually short coefficient vectors is not substituted for
that theorem.

It is essential that (2) concerns the same protected set. Equations that
separately retain possibly different minima cannot be unioned. On the
first shell \{1,-1\} of \(Z\), the equations \(X-1\) and \(X+1\) each
retain a minimum, while their common zero set is empty. The construction
below never uses this incompatible interpretation.

Define the total \(K\)-span

\begin{align*}
 & W_{\mathrm{sum}}=\sum _{j} W_{j},       h=\dim _{K} W_{\mathrm{sum}}\le P. \tag{3}
\end{align*}

By (2), every equation of \(W_{\mathrm{sum}}\) still vanishes on every
\(t\) in \(T\). Suppose an exact, fully priced reader accepts
\(W_{\mathrm{sum}}\) and lists enough original candidates to include an
original minimum. The four-tag reader accepts, for example, when star
closure contains two independent Hermitian equations. The box theorem
supplies finite tags at its measured codimension gate; applying it here
additionally requires the separately proved and fully charged
original-word reader in this hypothesis. The reader is also sound on any
acquired subspace of \(W_{\mathrm{sum}}\) on which its own finite gate
passes. Its cost is denoted \(T_{read}\). A successful reader returns
the least original cost among its complete candidates, not an
arbitrarily selected root.

These are promises about a composition, not about one successful branch
chosen retrospectively. In particular the original membership and metric
remain part of the reader. A zero of a tensor polynomial is not yet a
lattice word; a field line is not yet a solution of the original
optimization problem. The finite reader must perform those remaining
operations within its stated budget.

\section{2. A clean coherent canonical-prefix
oracle}\label{a-clean-coherent-canonical-prefix-oracle}

The completed canonical-filtration algorithm is a bounded quantum
computation: on every written input it returns a correct filtration with
a deterministic verifiable certificate, or recognized failure with
probability at most one half. For fixed \(P\), let

\begin{align*}
 & T_{\Gamma}=2^{O_{P}(\log ^{2}(2n))} \operatorname{poly}(\beta _{F}) \tag{4}
\end{align*}

bound its time, workspace and output size. The constant exponent on the
original height is fixed. The family-computation cost \(\tau _{F}\) is
additional.

If \(P\) is allowed to grow, retain the primary dependence
\(2^{O(P^{4} \log ^{2}(2n)+P^{8})} \operatorname{poly}(\beta _{F})\),
rather than reading \(O_{P}\) as uniform in \(P\). All
strict-quasipolynomial assertions below concern fixed \(P\), or a
separately verified rank budget.

Canonical filtration as a submodule chain is unique. Turn an accepted
chain into a unique encoding by canonical HNF in the fixed actual basis,
exact determinant comparisons against \(b_{j}\), and reduced row-echelon
form over \(K\) for (1). Thus the desired prefix string \(w(j)\) is a
function of \(j\) even though its producer and its proof certificate are
randomized. The zero prefix has one fixed encoding.

A certificate need not itself be canonical. Different successful
executions may have different proof strings and different histories,
provided they encode the same mathematical chain. We keep those
auxiliary records in scratch registers and erase them only after
extracting the unique prefix string. This is why mathematical uniqueness
and canonical normal forms are both used.

Here is the coherent implementation, rather than an assumption of
deterministic canonical computation.

\begin{enumerate}
\tightlist
\item
  Fix the worst-case circuit clock and pad inputs, outputs and work
  registers to the uniform family bounds. Purify intermediate
  measurements by retaining their outcome registers and use reversible
  classical control. In particular the finite certificate verifier is a
  reversible computation on its actual strings.
\item
  Run \(t\) fresh bounded attempts on each label. Select the first
  accepted result coherently, retaining all attempt records. If none
  succeeds, set a failure flag. For each fixed \(j\) this event has
  probability at most \(2^{-t}\); the history-conditioned contract is
  sufficient.
\item
  Compute the unique canonical prefix string from an accepted result.
  Copy that string by reversible XOR to a clean answer register, and
  reverse the whole computation, including the measurements' retained
  outcomes, candidate proofs and selection logic.
\end{enumerate}

In the ideal all-success case this is precisely

\begin{align*}
 & \lvert j\rangle \lvert y\rangle \lvert 0\rangle  \to  \lvert j\rangle \lvert y\mathbin{\mathrm{XOR}}w(j)\rangle \lvert 0\rangle. \tag{5}
\end{align*}

With failure probability at most \(e\) on every fixed label, the
implemented isometry on clean workspace differs from (5) by
\(O(\sqrt{e})\) in operator norm. Decompose the produced state into the
correct-output sector and its complement: copying agrees exactly on the
former, and the two possible actions on the latter differ in norm by at
most two. Reversing the producer cancels all label-dependent preparation
phases. Since the label blocks are orthogonal, the maximum bound over
\(j\) also holds on an arbitrary superposition entangled with an
external register.

Here is the estimate in operator notation. Let \(U_{j}\) be the purified
bounded producer, \(V\) the controlled XOR of its computed output, and
\(X_{w(j)}\) the ideal XOR on the answer register. Let
\(P_{\mathrm{good}}\) be the projector onto its verified successful
records. On the range of \(P_{\mathrm{good}}\),

\begin{align*}
 & V = X_{w(j)} \otimes  \mathrm{identity\ on\ scratch}.
\end{align*}

The bad part of \(U_{j}\lvert 0\rangle\) has norm at most \(\sqrt{e}\).
For any answer-register state \(\psi\), therefore,

\begin{align*}
 & \Vert (V-X_{w(j)}) U_{j}(\lvert 0\rangle  \otimes  \psi )\Vert \le 2 \sqrt{e}.
\end{align*}

Apply \(U_{j}^{-1}\) to obtain (5) with that error. This proof does not
measure or postselect the successful record. On success the answer is
independent of the record, so the record can be reversed. On failure its
small amplitude is charged to the approximation error. The same estimate
holds when \(\psi\) is entangled with another register.

Choose \(t=O(\log (1/\rho ))\) to obtain error at most \(\rho\).
Finite-gate synthesis and reversible simulation have polynomial overhead
in the bounded circuit size and \(\log (1/\rho )\). Accordingly a clean
call costs

\begin{align*}
 & T_{\mathrm{coh}}(\rho )\le \operatorname{poly}(T_{\Gamma}+\tau _{F}+q+\beta _{F}+\log (1/\rho )), \tag{6}
\end{align*}

with an absolute polynomial exponent. At fixed \(P\) this remains strict
quantum quasipolynomial when the family data have the corresponding
original-bit bound. A fresh full preprocessing may be performed inside
each coherent call; no table of \(Q\) cached preprocessing outputs is
assumed. Variable-time successful branches are not used as unit-cost
oracles.

This constructs coherent access with arbitrarily small error. It does
not claim an exactly successful finite deterministic circuit for
canonical filtration, nor does the verifier alone imply one.

Purifying a computation may increase its storage above the
live-workspace bound of the original implementation: discarded
measurement outcomes, random bits and classical updates must now be
retained. A clocked computation of \(T\) steps has only polynomially
many such bits and gates. Reversible simulation of memory access can be
implemented with polynomial overhead by scanning a bounded memory
register; no quantum random-access-memory primitive is assumed. Finite
gate synthesis is performed to an error budget divided among the bounded
number of gates. These costs are included in (6), so the fixed
polynomial exponent on original height remains fixed.

\section{3. The exact rank-gain
experiment}\label{the-exact-rank-gain-experiment}

Maintain a classical exact \(K\)-subspace \(S\) obtained as a span of
verified \(W_{j}\), initially \(S=0\). Prepare the explicit uniform
label state

\begin{align*}
 & \lvert u_Q\rangle= 2^{-q/2} \sum _{j} \lvert j\rangle. \tag{7}
\end{align*}

Using (5), compute the exact predicate

\begin{align*}
 & \mathrm{good}_S(j)=[W_j\text{ is not contained in }S]. \tag{8}
\end{align*}

Containment is ordinary field linear algebra on the canonical strings.
Their length is polynomial in \(T_{\Gamma}+\beta _{F}\); a span of at
most \(P\) such outputs also has a polynomial-length row-echelon
encoding, by rational determinant bounds over the written field. This
original-height cost is included below. Compute this bit, apply a phase
flip, and uncompute. Together with reflection about (7), this implements
amplitude amplification for the rank-gain event. Its exact ideal initial
probability is

\begin{align*}
 & \epsilon (S)=Q^{-1} \#\{j:W_{j} \text{ is not contained in }S\}. \tag{9}
\end{align*}

When a proposed good label is measured, compute its prefix afresh by
bounded certified filtration calls, check the certificate and the actual
cutoff, and recompute (8) exactly. If the measured label does not
enlarge \(S\), discard it and continue within the search budget. For a
total budget of \(K_{prop}\) measured proposals, repeat each fresh
computation at most \(\lceil \log _{2}(4K_{prop}/\delta )\rceil\) times;
the probability that any such computation remains unanswered is at most
\(\delta /4\). Only a verified enlarging \(W_{j}\) is adjoined to \(S\).
A bad approximate-oracle event therefore cannot insert an uncertified
equation. A verified success increases native rank by at least one;
there are at most \(P\) such successes.

Initially and after each update, apply the exact finite-reader gate to
\(S\), with star closure or other sound equation closure if that reader
calls for it. These closures still preserve (2). If the gate passes, run
the complete original-word reader. Otherwise continue the rank-gain
search. A search-budget exhaustion or a fresh certified-prefix
computation that remains unanswered after its repeated budget returns
recognized failure, not a claim that no original minimum exists.

Take supplied rational bounds \(0<\delta <1/2\) and \(\epsilon _{0}\) in
(0,1{]}, and include their written bit lengths in \(\beta _{F}\). The
first is the target failure probability; the second specifies the
quantitative promise

\begin{align*}
 & \epsilon (S)\ge \epsilon _{0} \\
 & \text{ whenever } S \text{ is } a \mathrm{proper} \operatorname{span} \text{ of } \text{ previously } \text{ acquired } W_{j} \\
 & \text{ and } S \text{ is properly contained in }W_{\mathrm{sum}}. \tag{10}
\end{align*}

The lower bound is used to allocate a finite search budget. It is not
produced merely by the determinant or integrality of \(M\).

For completeness, an unknown success probability does not require an
unpriced amplitude-estimation step. Let \(L\) be the least power of two
at least \(2/\sqrt{\epsilon _{0}}\), found by exact rational
comparisons. An attempt uses probability one half a direct label sample,
and otherwise a uniformly random number of Grover iterations from 0
through \(L-1\), using exactly \(\log _{2} L\) random bits. For \(p\) in
\([\epsilon _{0},3/4]\), the average success probability is

\begin{align*}
 & 1/2-\sin (4L \theta )/(4L \sin (2\theta )), \\
 & \sin ^{2} \theta =p,
\end{align*}

which is at least \(1/4\) because
\(\sin (2\theta )\ge \sqrt{p}\ge \sqrt{\epsilon _{0}}\). For
\(p\ge 3/4\) the direct-sample half already succeeds with probability at
least \(3/8\). Thus every unfinished rank-gain search has constant
success probability per attempt. \(O(\log (P/\delta ))\) attempts make
its failure probability at most \(\delta /P\). The zero-event case costs
the same bounded budget.

Take \(K_{prop}=O(P \log (P/\delta ))\) as the total measured-proposal
budget, with an enlarged absolute constant. Use coherent-oracle error
\(\rho\) smaller than \(\delta\) divided by a fixed multiple of the
total number of oracle calls. A telescoping operator-norm bound then
limits the total statistical perturbation. One may allocate fresh
workspace to each call; the ideal hybrid always has zero workspace at
that call, which is precisely the domain of the error bound proved
above. Only \(\log (1/\rho )=O(\log (P/(\delta  \epsilon _{0})))\) extra
bits and repetitions are required. Fresh exact verification of every
measured label supplies soundness independently of that perturbation.

Under (10) and the finite-reader promise on \(W_{\mathrm{sum}}\), the
procedure succeeds with probability at least \(1-\delta\), after
changing absolute constants to share the error budget. Its cost is
bounded by

\begin{align*}
 & (P/\sqrt{\epsilon _{0}}) \operatorname{polylog}(P/(\delta  \epsilon _{0})) \\
 & [T_{\mathrm{coh}}(\rho )+\operatorname{poly}(D,\beta _{F},q,T_{\Gamma})] \\
 & +(P+1) T_{read}. \tag{11}
\end{align*}

Every successful output is a true original minimum under the common
protected-set and complete-reader hypotheses. Indeed all inserted
equations are certified to vanish on \(T\), and the reader includes a
minimum before taking the least original cost. Coherent approximation
errors can cause failure or wasted labels, but cannot invalidate that
implication. No numerical scan over original grades occurs.

\section{4. What average-projector phase information would have to
prove}\label{what-average-projector-phase-information-would-have-to-prove}

There is a concrete spectral sufficient condition for (10). Use the
fixed normalized Fourier coefficient metric on \(K^{P}\), so that its
power-basis real space has dimension \(D=nP\). Let \(\Pi _{j}\) be the
ordinary orthogonal projector onto the real span of \(W_{j}\), and put

\begin{align*}
 & A=Q^{-1} \sum _{j} \Pi _{j}. \tag{12}
\end{align*}

The projectors are exact rational matrices computed from the field
basis; they commute with the scalar mark. Positivity gives

\begin{align*}
 & \mathrm{range}(A)=(W_{\mathrm{sum}})_{R}, \\
 & \ker (A)=\bigcap_j \ker (\Pi _{j}). \tag{13}
\end{align*}

Take a supplied positive rational lower bound \(\lambda _{0}\), with its
written bit length included in \(\beta _{F}\), and suppose

\begin{align*}
 & \lambda_{\min}^{+}(A)\ge \lambda _{0}>0. \tag{14}
\end{align*}

For a proper \(S \subset  W_{\mathrm{sum}}\), choose a unit real vector
\(u\) in \((W_{\mathrm{sum}})_{R}\) perpendicular to \(S\). Then

\begin{align*}
 & \lambda _{0}\le \langle u,A u\rangle \\
 & =Q^{-1} \sum _{j} \Vert \Pi _{j} u\Vert ^{2} \\
 & \le Q^{-1} \#\{j:W_{j} \text{ is not contained in }S\} \\
 & =\epsilon (S). \tag{15}
\end{align*}

Thus the supplied rational choice \(\epsilon _{0}=\lambda _{0}\) is
sufficient in (11). The inequality (14) is a promise, not an exact
eigenvalue comparison assumed available to the algorithm. No factor
\(n\) or \(P\) is lost in this exact containment version.

One can realize a genuine coefficient-overlap experiment as well.
Starting from (7) and a maximally entangled \(D\)-dimensional pair,
coherently project one coefficient register first by \(\Pi _{j}\) and
then by \(I-\Pi _{S}\). The acceptance probability is

\begin{align*}
 & p_{S}=\operatorname{Tr}((I-\Pi _{S})A)/D \\
 & \ge \lambda _{0}(h-\dim _{K} S)/P. \tag{16}
\end{align*}

Measuring the label on acceptance again gives a new prefix. Projector
reflections can be implemented to any prescribed accuracy from their
rational matrices with polynomial-bit orthogonalization and rotations.
This gives direct circuit access to the relevant overlap; no tomography
or rational reconstruction of an amplitude-encoded eigenvector is
required.

However, (8) is better for this task: it recognizes any nonzero new
direction exactly, including an extremely small angle. The overlap
experiment can be slower when two common prefixes are almost parallel.
Average-projector eigenphase estimation therefore does not automatically
improve the exact rank-gain search. Its useful quantity is the explicit
bound (14), or the weaker directly sufficient progress mass (10), not
merely the fact that A has small matrix rank.

A has a succinct circuit description through the prefix oracle, but
computing that circuit does not give a lower bound on its smallest
positive eigenvalue. The exact coefficient heights permit very small
positive angles. Also, for a finite bank containing one exceptional new
prefix, (9) can be as small as \(1/Q\). No uniform quasipolynomial lower
bound follows from uniqueness or verifiability of individual canonical
outputs. This is a limitation of the stated inference, not an
impossibility theorem for a source-dependent arithmetic analysis of the
family.

\section{5. A complete finite reader can also be
coherent}\label{a-complete-finite-reader-can-also-be-coherent}

We now make the readout interface precise. Fix the original input, the
coefficient dictionary and their encodings. On a canonical equation
space \(S\), a \emph{complete finite reader} performs the following
bounded computation.

\begin{enumerate}
\tightlist
\item
  It tests its finite gate, such as a dimension or codimension
  condition. If the gate fails, it returns the distinguished symbol
  \texttt{unresolved} within the same stated budget.
\item
  If the gate passes, it computes the complete finite set of relevant
  field roots, projective points or source sections. The word
  \emph{complete} refers to the reader's proved finite output contract,
  not to an arbitrary finite subset returned by a search.
\item
  It performs every required original-source intersection and solves the
  priced residual problem in its actual restricted metric. It verifies
  original lattice membership, nonzeroness and any requested original
  cap or equations.
\item
  It removes duplicate original coordinate vectors, sorts their exact
  encodings in a fixed order, and pads the resulting list to a declared
  maximum length. An empty list has a fixed encoding.
\end{enumerate}

Let \(R(S)\) denote this canonical list and let \(J_{\mathrm{max}}\) and
\(\ell _{\mathrm{max}}\) bound its length and the bit length of one
word. Both bounds are part of the paid interface. The total bound
\(T_{read}\) includes the size
\(J_{\mathrm{max}} \ell _{\mathrm{max}}\), false gates, empty fibers,
all root factors and all residual sections. When the reader is used on
the common protected set of Section 1, its accepted list contains at
least one original minimum. Its canonical least output is obtained by
comparing the exact rational original energies and breaking ties
lexicographically.

The reader's number-field degree, coefficient-height, root-height and
section-height estimates remain part of \(T_{read}\). Exact arithmetic
is not unit-cost arithmetic on arbitrarily long strings. For the cited
finite readers, these estimates are already expressed in the numerical
degree and the original written bit length. Reversible evaluation
preserves those estimates, with the polynomial overhead described above.

This definition allows different reader architectures. A
zero-dimensional algebra can supply all \(K\)-rational roots of its
eliminants. A finite family of \(K\)-lines can instead supply, for each
line, all shortest vectors of the actual source intersection through the
cap. The latter does not enumerate all vectors on that line through an
arbitrarily large radius. It enumerates a finite set sufficient for the
original-minimum contract. In either case the underlying function \(R\)
is fixed before it is made coherent.

\textbf{Lemma 1 (coherent complete readout).} Suppose the complete
finite reader is deterministic, or is bounded
correct-or-recognized-failure with failure probability at most one half
and a unique complete output \(R(S)\). Then its canonical list, or its
canonical least word, can be computed coherently to operator error
\(\rho\) on clean work registers at cost polynomial in \(T_{read}\) and
\(\log (1/\rho )\). The output-size cost is charged, but no additional
reciprocal probability for selecting one root appears.

\textbf{Proof.} In the deterministic case, replace each classical bit
operation by a reversible one and retain its intermediate data. Run the
reader, sort and pad the output, XOR the canonical list into an answer
register, then reverse the reader and its scratch. This implements

\begin{align*}
 & \lvert S\rangle \lvert y\rangle \lvert 0\rangle  \to  \lvert S\rangle \lvert y\mathbin{\mathrm{XOR}}R(S)\rangle \lvert 0\rangle. \tag{17}
\end{align*}

The minimum function is computed similarly, by exact comparisons on the
complete list before copying its selected word. The loop over
\(J_{\mathrm{max}}\) entries is a charged computation. It is not a
measurement of a uniform superposition over roots, so it has no
\(1/J_{\mathrm{max}}\) chance of hitting the desired root.

For a bounded recognized-failure reader, repeat it with fresh records,
select the first completed correct output, normalize it to \(R(S)\),
copy, and reverse. Section 2 gives the same \(2 \sqrt{e}\) error bound
after the repetitions. When a reader itself contains several such
substeps, give each one a share of the bounded failure budget. Exact
deterministic operations between them have uniform clocks on the
declared input range. The complete computation still has a unique
successful output and polynomial overhead. This proves (17). □

There is a real completeness requirement here. A routine that randomly
returns one valid root is not yet a canonical complete reader. Nor does
a list whose entries individually verify prove that every required root
is present. The lemma uses an actual complete-root algorithm, a verified
factorization or finite-algebra calculation, or another already proved
complete output contract. In the concrete readers below, field-root
factoring, normal forms and the residual lattice algorithms supply this
contract. Randomized discovery of a valid partial list alone would not
justify the uncomputation argument.

The four-tag reader gives a useful example. The equation space and its
star closure are exact field subspaces; their canonical bases can be
obtained by normal forms. Two independent Hermitian equations reduce, by
the proved real quadratic elimination, to at most two field ratios.
Every ratio is then checked for compatibility with the prescribed
automorphism and intersected with the original lattice. For
\(\sigma (\zeta )=\zeta ^{5}\) these sections have ordinary dimension
two, and their exact shortest words in the original metric are fully
priced. All finite ratios and section ties can be listed and sorted. The
code includes tangencies, empty quadratics, repeated roots and
incompatible sections. Once the finite gate passes, there is no separate
unpriced probability of selecting the ratio containing the protected
first word.

The same principle can be applied after the finite box theorem: its
complete coefficient space and codimension bound yield a finite quotient
and a complete list of \(K\)-rational tag tuples at the charged degree
and coefficient height. That theorem does not supply their original
lattice preimages. For use here, a separately proved complete
original-word or section reader must be supplied for every candidate
tag, with all false and empty fibers included in \(T_{read}\). A
positive-dimensional locus is not treated as a finite list. Its branch
returns \texttt{unresolved} unless another priced completion is
available.

\section{6. Coefficient acquisition and root readout in one
circuit}\label{coefficient-acquisition-and-root-readout-in-one-circuit}

The preceding constructions compose as ordinary reversible functions.
For example, one metric label can be processed as

\begin{align*}
 & \lvert j\rangle \lvert 0\rangle \lvert 0\rangle  \to  \lvert j\rangle \lvert w(j)\rangle \lvert 0\rangle  \\
 & \to  \lvert j\rangle \lvert w(j)\rangle \lvert R(W_{j})\rangle  . \tag{18}
\end{align*}

The reader may return \texttt{unresolved} on an individually
insufficient prefix. Its complete bounded computation is still well
defined on that branch. Copying the final canonical output and reversing
all intermediate computations can erase both the coefficient and reader
scratch. Thus coefficient acquisition and original-word readout do not
have to be separated by a measurement.

Aggregation has the same property. For a label history
\(a=(j_{1},\ldots ,j_{t}), t\le P\), compute each canonical prefix and
the exact canonical span

\begin{align*}
 & S(a)=W_{j_{1}}+\ldots +W_{j_{t}}.
\end{align*}

Field elimination gives its encoding in polynomial time in the
accumulated written size. Sound closure and the finite reader then act
on this span. For an arbitrary supplied superposition of histories, the
composed clean computation is

\begin{align*}
 & \sum _{a} \alpha _{a} \lvert a\rangle \lvert 0\rangle  \\
 & \to  \sum _{a} \alpha _{a} \lvert a\rangle \lvert R(S(a))\rangle , \tag{19}
\end{align*}

up to the allocated approximation error. All equations in \(S(a)\)
retain the common protected set, since every constituent prefix does.
Each history costs at most \(t\) prefix calls plus the charged exact
span and finite-reader work. There is no independent product of
probabilities for the different roots inside a completed branch.

Equation (19) does not change the amplitudes \(\alpha _{a}\) of the
history labels by itself. It supplies coherent access to their exact
finite answers. The concrete acquisition algorithm of Section 3 adds a
separate operation that does change how labels are found: its rank-gain
phase predicate and reflection amplify labels outside the currently
acquired span. The progress probability \(\epsilon (S)\) is precisely
the quantity used for that operation. A complete reader removes an extra
root-choice probability inside a good branch; it does not prove that a
useful branch has appreciable initial mass.

One may implement the complete algorithm with intermediate measurements.
After each amplified label search, measure the label, obtain its prefix
afresh with a certificate, and update a classical exact \(S\). Both the
prefix query used during that search and any branch-local root or
section processing may remain coherent. These choices have the same
quasipolynomial work bound. Full coherence is available for the bounded
functions; it is not a requirement that every part of the algorithm
avoid measurement.

Approximation errors are handled at the interface where they arise. A
bounded number of clean coherent calls, each within \(\rho\) in the
proved operator norm, differs from the ideal composition by at most
their number times \(\rho\) on the ideal clean inputs. Complete
original-word verification is a reversible exact computation on each
candidate. If an exact sound output is desired after measurement, rerun
the bounded finite reader under its correct-output or
certified-completeness contract on the already verified classical \(S\),
just as Section 3 reruns the prefix producer on a measured label.
Checking only the membership of a measured word would not certify that a
corrupted list retained the minimum; the full reader contract, or its
verified complete output, is what supplies that conclusion. Its retries
fit the same logarithmic failure allocation.

\textbf{Theorem 2 (conditional coherent equation acquisition and
readout).} Let the actual module, succinct metric family, common
protected set and canonical finite reader satisfy Section 1, with the
bounded deterministic or unique correct-output contract of Lemma 1.
Suppose the progress bound (10) is supplied and \(R(W_{\mathrm{sum}})\)
passes its finite gate and includes an original minimum. Then a bounded
algorithm returns an exact original minimum with probability at least
\(1-\delta\), within the cost (11), after replacing \(T_{read}\) by its
bounded coherent implementation or its bounded correct-output or
certified-completeness implementation, as appropriate. The coefficient
acquisition and complete finite readout admit the coherent
implementations (18)--(19), with a prescribed total approximation error.
At most \(P\) verified rank increases and \(P+1\) reader gates are
required. The total bound has a fixed polynomial exponent in original
input height when the declared family, coefficient rank and reader
budgets do and \(\epsilon _{0}^{-1/2}\) is also bounded by a permitted
quasipolynomial in \(n\) times a polynomial in original input height.

\textbf{Proof.} The rank-gain argument of Section 3 obtains the total
span after at most \(P\) successful updates, unless an earlier finite
gate passes. Every update is certified on the same protected set. If the
algorithm reaches \(W_{\mathrm{sum}}\), the reader hypothesis makes its
gate pass; if it passes earlier, the same protected-set and
complete-reader contract applies. In either case its complete list
contains an original minimum and no verified nonzero word of smaller
original cost can exist. Exact comparison therefore returns a minimum.
The amplified search, unanswered-prefix budgets and
coherent-approximation error have already been allocated in (11). Lemma
1 adds only polynomial circuit overhead and logarithmic error allocation
for the finite reader, not a new favorable-branch probability.
Recomputing the final canonical reader under its bounded correct-output
or certified-completeness contract supplies exact soundness on the
promised input. □

This theorem addresses simultaneous equation acquisition and root
recovery constructively. It does not replace the two supplied structural
hypotheses by a statement about all lattices. In particular a verifier
for one prefix cannot prove that the sum of all possible prefixes has a
finite original fiber, and a reversible finite reader cannot supply the
progress bound for the metric-label search.

\section{7. Classical comparison and the precise remaining supplier
problem}\label{classical-comparison-and-the-precise-remaining-supplier-problem}

Classically sample \(j\) uniformly, compute and verify its prefix, and
add it if (8) holds. Under (10), at most \(O(P/\epsilon _{0})\) expected
certified prefix calls acquire the full span. A bounded version uses
\(O((P/\epsilon _{0}) \log (P/\delta ))\) calls and the same complete
reader. Consequently, if \(\epsilon _{0}^{-1}\) is quasipolynomial, this
classical random-label wrapper around the quantum filtration calls is
also quasipolynomial. The coherent construction improves the dependence
on this progress parameter from inverse mass to inverse square root in
oracle queries. It does not establish a new all-input complexity regime
by itself.

The successful union may be more useful than any individual prefix:
different metrics can supply different equations valid on the same cap,
and their union may pass a finite-reader gate even if no individual
prefix does. This is the concrete positive composition. It does not
require that the measured metric label already have a finite original
section.

For an unrestricted original input the unresolved task is now exact and
specific: construct a succinct input-derived family of safe metrics on
one actual whole-source coefficient lattice for which
\((i) W_{\mathrm{sum}}\) passes a fully priced original-word reader and
\((ii)\) every unfinished acquired span has progress mass at least
\(2^{-O(\log ^{2} n)}\), or has a correspondingly usable bound (14).
Neither the coherent compiler nor phase estimation proves these two
conditions. They also do not identify compatible protected sets across
different affine branches.

For \(n\ge 8\), on the unconditioned root-closed \(\sigma 5\) four-tag
cap, the earlier scalar-rotation calculation already places every safe
prefix in the same diagonal \(K\)-line. Its total span cannot pass the
two-independent-circle gate. Coherent mixing does not change that
algebraic fact. An affine branch with proved first coverage, a different
bank, or an additional sound closure must be supplied before applying
the finite reader there.

This note does not appeal to broad Gaussian first-shell mass or a tiny
Gaussian normalizer. Its starting state is the explicitly normalized
uniform metric-label register, and its only success quantities are the
measured exact rank-gain probability (9) and the average-prefix spectrum
(14).

\section{8. Sources and status}\label{sources-and-status}

The bounded certified filtration and its original-height clock are
developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Exact
canonical filtrations by elementary modifications}, with the preceding
actual Approx and field-tower chapters. The
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
source} is pinned at formal-math commit
487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336: Definition 9.5 and Lemma 9.6
give the history-conditioned sampler; Theorem A gives uniqueness and
verification; Definition 9.8 and Corollary 9.9 give the bounded
recognized-failure circuit. The retained-outcome, canonical-copy and
uncomputation argument above is additional to that source.

The complete-prefix vanishing mechanism and a finite box reader are
proved in
\href{https://github.com/sashakolpakov/hooiwagen/blob/23779b6b3788f06086f0c3310414fcfb2aed0d8f/research-audits/global-unconditional-audit-2026-12-06/COMPLETE_CANONICAL_PREFIXES_AND_FINITE_POLYNOMIAL_READOUT.md}{Complete
canonical prefixes and finite polynomial readout}. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/ca5a5e02159633985e905000701d05793b19002e/research-audits/global-unconditional-audit-2026-12-06/ACTUAL_FOUR_TAG_SECTIONS_AND_FINITE_HERMITIAN_CIRCLE_READOUT.md}{actual
four-tag and finite Hermitian-circle reader} is pinned at commit
ca5a5e02\allowbreak{}15963398\allowbreak{}5e905000\allowbreak{}701d0579\allowbreak{}3b19002e. The prefix-and-box source
supplies the common-protected-set vanishing theorem and complete finite
tag tuples; its Sections 7--8 expressly leave their original-word reader
separately supplied. The four-tag source additionally provides its
original Gaussian section completion. The abstract
complete-original-output hypothesis in Section 1 is retained whenever
only the box result is used.

This is a conditional acquisition-and-readout processor with a fully
specified initial state and progress parameter. Exact coefficient
acquisition and complete finite root/section readout can both be
coherent within their charged bounds. No all-input lower bound for the
progress parameter, no universally passing metric family, and no new
unconditional minimum-selection theorem is claimed.

\chapter{33. Mixed Frobenius Readings and Complete Original-Word
Recovery}\label{mixed-frobenius-readings-and-complete-original-word-recovery}

Working Chapter 33, 10 December 2026.

The preceding chapter explained how acquired equations and a complete
finite reader can be composed without selecting a root by chance. Here
we give a different, explicit equation supplier under a local
representation hypothesis. Unknown local parameters are eliminated by
integer linear algebra. A norm argument turns the resulting
high-precision congruence into an exact equation. A second rational
prime then gives a finite list of residues, and coefficient rounding
recovers every original word covered by the hypothesis.

The local parameters are never supplied to the algorithm. The hypothesis
is nevertheless substantive: at least one original minimum must have the
specified local representation at the precision computed below. No
theorem in this chapter proves that every marked input has such a
minimum. A bounded integral reading can be acquired on every fixed-rank
input using the canonical-filtration and Gaussian construction developed
in Chapter 35; acquisition of that reading and existence of the local
representation are separate statements. We also prove a measured
classical preparation criterion, after which the entire procedure is
classical.

\section{1. An original word and its integral
reading}\label{an-original-word-and-its-integral-reading}

Let the original lattice \(L\) have ordinary rank \(D_{0}=rn\), where
\(n\) is dyadic and \(r\) is fixed. The input consists of an integer
basis, a positive rational Gram matrix \(G\), and an integral isometry
\(J\) whose rational representation is \(r\) copies of
\(Q(\zeta _{2n})\). Its squared norm is \(q_{L}(x)=x^{t}Gx\). Let \(U\)
be the squared norm of an actual nonzero lattice word; thus the unknown
minimum satisfies \(\mu (L)\le U\).

For the moment, suppose the following preparation has already been
performed. In a dyadic field

\begin{align*}
 & K=Q(\eta ),       [K:Q]=N,       R=\mathbb Z[\eta ],
\end{align*}

we have a written injective rational linear map

\begin{align*}
 & Y:L \to  R, \\
 & q_{0}(Y(x))\le B_{y} \text{ whenever } x \in  L \text{ and } q_{L}(x)\le U, \tag{1}
\end{align*}

where \(B_{y}\ge 1\) is a known integer and

\begin{align*}
 & q_{0}(y)=\operatorname{Tr}_{K/Q}(y \overline{y})/N=\Vert \operatorname{coeff}(y)\Vert _{2}^{2}.
\end{align*}

The last equality uses the power basis \(1,\eta ,\ldots ,\eta ^{N-1}\).
We retain the rational inverse on the image of \(Y\), and test original
integral membership after applying it. The map need not be onto \(R\),
or onto a full-rank sublattice of \(R\). Unused packed coordinates and
nonfree original modules are allowed.

The bound \(B_{y}\) is a \emph{numerical} bound. An integer with
\(\beta\) bits can be exponentially large in \(\beta\), so a running
time polynomial in \(B_{y}\) is not automatically polynomial in the
original input length. We will keep \(B_{y}\) visible throughout the
proof. Section 8 gives \(B_{y}=N^{O_{r}(1)}\) using quantum preparation.
Section 9 gives a classical route when an acquired basis passes an
exact, measured test.

We use \(N\ge 4\) in the main exposition. Bounded original dimensions
can be handled by ordinary exact lattice algorithms. Section 3 also
gives a direct coefficient enumeration for the parameter range where the
required Frobenius shifts would repeat too soon.

\section{2. The local model: what is assumed and what is
unknown}\label{the-local-model-what-is-assumed-and-what-is-unknown}

Put \(f=N/2\) and \(i=\eta ^{f}\). The two Gaussian primes \(2+i\) and
\(2-i\) remain prime in \(R\), each with residue field of size
\(5^{f}\). Choose \(P_{5}=(2+i)R\). The completion \(K_{P_{5}}\) is the
unramified degree-\(f\) extension \(U_{f}\) of \(Q_{5}\). Its ring of
integers has residue field \(F_{5^{f}}\), and the global automorphism

\begin{align*}
 & \sigma (\eta )=\eta ^{5}
\end{align*}

acts on this completion as arithmetic Frobenius. In particular it
preserves \(P_{5}\) and fixes \(Q_{5}\). For \(b\) dividing \(f, U_{b}\)
is the unique unramified degree-\(b\) subfield of \(U_{f}; \sigma ^{b}\)
fixes it pointwise.

For \(t \in  F_{5^{f}}\), its Teichmuller representative \([t]\) is the
unique lift satisfying

\begin{align*}
 & [t] \bmod  5=t,       [t]^{5^{f}}=[t].
\end{align*}

Zero is allowed. For \(t\) nonzero this is a root of unity, and
\(\sigma ([t])=[t]^{5}\). These representatives are local elements. They
need not belong to the global dyadic field \(K\), and the algorithm will
not construct them.

Fix integers \(k\ge 1\) and \(b|f\). At a precision \(T\) to be computed
from the written data, a covered original word \(x\) satisfies

\begin{align*}
 & y=Y(x) = \sum _{i=1}^{k} a_{i}[t_{i}] \bmod  5^{T}, \\
 & a_{i} \in  O_{U_{b}},       t_{i} \in  F_{5^{f}}. \tag{2}
\end{align*}

The amplitudes \(a_{i}\), their digits, the nodes \(t_{i}\), and the
word \(x\) are all unknown. The amplitudes may have arbitrary local
height. They are integral; denominator variants are not silently
included in this theorem. Nodes may coincide, amplitudes may vanish, and
cancellations are allowed.

Congruence (2) means that the difference belongs to \(P_{5}^{T}\) in the
completion. Because 5 is a uniformizer there, this is the usual
precision modulo \(5^{T}\). The hypothesis concerns the \(*same^{*}\)
word at all \(T\) digits. A first-digit representation, which every
residue has, is not enough.

Our output will contain every nonzero word through \(U\) satisfying (2).
Consequently it contains an original minimum if at least one minimum
satisfies (2). If every minimum satisfies the model, it contains all
shortest ties. A one-minimum hypothesis does not assert that the other
ties are recovered.

The preparation in (1) is part of this statement. A model known for one
reading is not automatically a model for another reading, even if both
are well-conditioned or equivariant. In particular the hypothesis must
apply to the actual frame returned by a preparation algorithm.

\section{3. Elimination without the
parameters}\label{elimination-without-the-parameters}

First dispose of the range \(2kb\ge f\). Then \(N\le 4kb\). Enumerate
every integral power-basis array whose coordinates lie between
\(-\lfloor \sqrt{B_{y}}\rfloor\) and \(\lfloor \sqrt{B_{y}}\rfloor\),
filter by \(q_{0}\le B_{y}\), and apply the original inverse and
membership checks. This contains every word in (1), without using (2).
It costs

\begin{align*}
 & \exp  O(kb \log (2+B_{y})) \operatorname{poly}(N,\beta _{Y}), \tag{3}
\end{align*}

where \(\beta _{Y}\) includes the original and prepared written data.
This is within the bound proved below. We may therefore assume
\(2kb<f\).

Introduce \(2k\) independent indeterminates
\(A_{1},\ldots ,A_{k},X_{1},\ldots ,X_{k}\). Define the \(2k+1\) formal
outputs

\begin{align*}
 & \Phi _{j}=\sum _{i=1}^{k} A_{i} X_{i}^{5^{bj}},       0\le j\le 2k. \tag{4}
\end{align*}

There is an algebraic dependence because there are more outputs than
parameters. We need more than that existence statement: a primitive
integer polynomial, its numerical degree, its coefficient height, and
the complete cost of finding it.

Write

\begin{align*}
 & m=2k,    t=2k+1,    R_{*}=5^{2kb},    d=R_{*}+1, \\
 & D=1+t(d+m)^{m},             S=\binom{D+t}{t}. \tag{5}
\end{align*}

Every \(\Phi _{j}\) has total parameter degree at most \(d\). For each
monomial \(Z^e\) in \(t\) output variables with \(|e|\le D\), expand
\(\Phi ^{e}\) as an integer polynomial in the \(2k\) parameter
variables. Form a matrix whose columns are these coefficient arrays.
There are \(S\) columns, and at most \(\binom{dD+m}{m}\) rows.

The elementary estimates

\begin{align*}
 & \binom{D+t}{t}\ge D^{t}/t!, \\
 & \binom{dD+m}{m}\le ((d+m)D)^{m}/m!
\end{align*}

show that the columns outnumber the rows: since \(t=m+1\), the ratio of
these two bounds is \(D/[t(d+m)^{m}]>1\). Exact rational or integer
linear algebra therefore produces

\begin{align*}
 & 0\ne F \in  \mathbb Z[Z_{0},\ldots ,Z_{2k}], \\
 & \operatorname{deg} F\le D,       F(\Phi _{0},\ldots ,\Phi _{2k})=0. \tag{6}
\end{align*}

Divide its coefficients by their positive gcd. The resulting \(F\) is
primitive. Fixing the pivot convention makes this entire construction
deterministic. It does not use a Groebner-basis oracle, numerical
sampling of the parameters, or an independence test at an unknown tuple.

Here is a complete coefficient bound. A column of total output degree at
most \(D\) has coefficient one-norm at most \(\max (1,k)^{D}\). Choose a
full-rank row and column minor and one additional dependent column. Its
cofactors give an integer null vector supported on at most \(S\)
columns. The elementary determinant bound yields

\begin{align*}
 & C_{F}=\Vert F\Vert _{1} \le  S (S \max (1,k)^{D})^{S}, \\
 & \log  C_{F}=O(S(\log  S+D \log (2k))). \tag{7}
\end{align*}

Primitive normalization can only decrease this bound. We use the actual
computed \(C_{F}\) in the later precision choice.

All the arrays in this construction are paid for. Dense expansion and
exact elimination have bit cost polynomial in \(S,D,d,k\) and the
displayed entry and output bit lengths, with an absolute exponent. In
particular

\begin{align*}
 & \log  D=O(bk^{2}+k \log (k+1)), \\
 & \log  S=O(bk^{3}+k^{2} \log (k+1)). \tag{8}
\end{align*}

The construction is independent of the original numerical Gram height,
of \(B_{y}\), and of the unknown amplitudes. Its formal identity is
valid over every commutative ring. No Vandermonde denominator appears,
so repeated nodes and zero amplitudes require no exceptional branches.

\section{4. The precision that forces global
vanishing}\label{the-precision-that-forces-global-vanishing}

Apply \(\sigma ^{bj}\) to (2). It fixes \(a_{i}\), sends \([t_{i}]\) to
\([t_{i}]^{5^{bj}}\), and preserves \(P_{5}^{T}\). Therefore, with
\(y_{j}=\sigma ^{bj}y\),

\begin{align*}
 & F(y_{0},\ldots ,y_{2k}) \in  P_{5}^{T}. \tag{9}
\end{align*}

The local parameters were substituted only into the integral identity
(6). They need not be global algebraic numbers. Since each \(y_{j}\) is
an algebraic integer, the left side of (9) is a global algebraic
integer.

For any covered \(y\), Parseval and Cauchy--Schwarz give

\begin{align*}
 & |\rho (y_{j})|\le \sqrt{NB_{y}}
\end{align*}

at every complex embedding \(\rho\) and every \(j\). Let \(H\) be the
least integer at least \(\max (1,\sqrt{NB_{y}})\), found by squared
integer comparisons. If \(\operatorname{bitlen}\) is the positive binary
length, use the explicit integer precision

\begin{align*}
 & T=2(\operatorname{bitlen}(C_{F})+D \operatorname{bitlen}(H))+1. \tag{10}
\end{align*}

Set \(z=F(y_{0},\ldots ,y_{2k})\). Its house is at most \(C_{F} H^{D}\).
If \(z\) were nonzero, divisibility at the one prime of residue degree
\(f\) would give

\begin{align*}
 & 5^{fT}\le |\operatorname{Norm}_{K/Q}(z)|\le (C_{F} H^{D})^{N}. \tag{11}
\end{align*}

Since \(f=N/2\), the precision (10) makes the left side strictly larger
than the right side. Hence

\begin{align*}
 & F(y,\sigma ^{b} y,\ldots ,\sigma ^{2kb}y)=0 \in  K. \tag{12}
\end{align*}

The large residue degree is useful: it cancels the factor \(N\) in this
comparison. It does not remove the numerical degree \(D\) or the
coefficient-height cost. For fixed
\(k,b, T=O_{k,b}(\log (2N)+\log (2B_{y}))\). For fixed \(k\) and
\(b=O(\log  N), T\) is polynomial numerical in \(N\) when \(B_{y}\) is
polynomial numerical. If \(k\) and \(b\) both grow polylogarithmically,
\(T\) can instead be quasipolynomial.

Nothing in (11) is a scalar trace test on the unknown word. The whole
field-valued equation is needed for the next step. Replacing its inputs
by a few scalar trace readings would not prove (12).

\section{5. A second prime makes a nonzero ordinary
polynomial}\label{a-second-prime-makes-a-nonzero-ordinary-polynomial}

An exact global equation can be reduced at another prime, chosen for two
purposes: its Frobenius must again be \(\sigma\), and its size must
separate both polynomial digits and short coefficient lifts.

Let \(D_{b}\) be the least positive integer with \(D_{b}^{b}>D\). Put

\begin{align*}
 & W=1+\lceil \max (5,D_{b},16B_{y})\rceil .
\end{align*}

Choose the least power of two \(Q>2(W+2N+5)\), and let a be the least
integer greater than \(W\) congruent to 5 modulo \(2N\). Then \(Q\) is a
multiple of \(2N, W<a<Q\), and \(\operatorname{gcd}(a,Q)=1\). Linnik's
theorem supplies absolute effective constants \(C\) and \(L\) for which
the least prime \(p=a\) modulo \(Q\) is at most \(C Q^{L}\). Testing the
progression in increasing order therefore finds a prime with

\begin{align*}
 & p=5 \bmod  2N,       p>16B_{y},       p^{b}>D, \tag{13}
\end{align*}

at numerical cost polynomial in \(N,B_{y},D_{b}\). No record value for
\(L\) is needed. This exact effective least-prime theorem is the
analytic-number-theory input; its proof is not replaced by a heuristic
prime-density assumption. See the introduction of
\href{https://www.impan.pl/shop/publication/transaction/download/product/83078}{Xylouris,
On the least prime in an arithmetic progression}.

Because \(p=1\) modulo four, find integers \(u,v\) with
\(u^{2}+v^{2}=p\), and put \(\pi =u+vi\). A direct search over the
possible integer squares already has cost polynomial in \(p\), so it
fits the charged numerical prime bound. Both \(u\) and \(v\) are
nonzero. Fix one such choice deterministically.

The ideal \(P=\pi  R\) is prime of residue degree \(f\). Indeed \(p\)
has multiplicative order \(f\) modulo \(2N\), and its two primes in
\(K\) lie over the two Gaussian primes. Concretely

\begin{align*}
 & R/P = F_{p}[Z]/(\mathbb Z^{f}+u/v), \tag{14}
\end{align*}

where \(v\) is inverted modulo \(p\). The polynomial in (14) is
irreducible by that same residue-degree calculation. The relation
\(\eta ^{f}=i\) explains its constant term. At \(P\), arithmetic
\(p\)-Frobenius agrees with \(\sigma\) because \(\eta ^{p}=\eta ^{5}\).

Reduction of (12) now yields an ordinary univariate equation for \(y\)
modulo \(P\):

\begin{align*}
 & G_{p}(Z)=F(Z,Z^{p^{b}},\ldots ,Z^{p^{2kb}}) \bmod  p, \\
 & G_{p}(y \bmod  P)=0. \tag{15}
\end{align*}

The polynomial \(G_{p}\) is nonzero. In a monomial of \(F\) every
individual exponent \(e_{j}\) is at most \(D<p^{b}\). The exponent after
substitution is \(\sum _{j} e_{j}(p^{b})^{j}\). These are distinct
base-\((p^{b})\) expansions. Primitivity of \(F\) ensures that at least
one coefficient survives modulo \(p\), and distinct monomials cannot
cancel after substitution. Thus

\begin{align*}
 & \operatorname{deg} G_{p}\le d_{G}:=D p^{2kb}. \tag{16}
\end{align*}

In the current branch, \(2kb<f\) and \(b|f\). Hence \(b(2k+1)\le f\) and

\begin{align*}
 & d_{G}<p^{b(2k+1)}\le p^{f}.
\end{align*}

This proves that the polynomial does not vanish on the entire residue
field. The direct branch (3) already handles the other parameter range.
Its cost was not discarded merely because some global Frobenius slots
coincide.

Compute the monic gcd \(H_p=\operatorname{gcd}(G_{p},Z^{p^{f}}-Z)\)
using modular powering modulo \(G_{p}\). The numerical-degree polynomial
\(Z^{p^{f}}-Z\) is never written; its exponent has only \(O(f \log  p)\)
bits. The gcd is squarefree and splits into linear factors over (14).
This handles inseparable \(G_{p}\) as well: separability is supplied by
\(Z^{p^{f}}-Z\), whose derivative is -1. A constant gcd gives the empty
list.

For completeness, its entire root list has a direct expected-polynomial
algorithm. For a current split squarefree factor \(H\) of degree
\(e\ge 2\), choose a uniformly random polynomial a of degree less than
\(e\) over \(F_{p^{f}}\). Evaluation at the \(e\) distinct roots is a
bijective linear map, by the Vandermonde determinant. The \(e\)
evaluations are therefore independent uniform field elements, although
the roots are not yet known. Partition them into zero, nonzero square
and nonsquare values using \(\operatorname{gcd}(a,H)\) and
\(\operatorname{gcd}(a^{(p^{f}-1)/2}-1,H)\), with powering performed
modulo \(H\). Two fixed roots land in different parts with probability

\begin{align*}
 & 1-[1/(p^{f})^{2}+2((p^{f}-1)/(2p^{f}))^{2}]\ge 1/2.
\end{align*}

Thus a proper split occurs after at most two trials in expectation.
Recursing requires at most \(\operatorname{deg}(H_{p})-1\) successful
splits. Each trial has polynomial cost in
\(\operatorname{deg}(H_{p}),N\),log \(p\). Once the factors are linear,
recover their roots, multiply all monic factors to verify the complete
gcd, and sort the roots by their fixed field-coordinate encodings.
Repeated failed attempts are recognized; a bounded clock may return
failure instead of a partial list.

There are at most \(d_{G}\) residue labels. This is a complete list, not
a sample of favorable roots. Only ordinary finite-field arithmetic and
randomized polynomial splitting are needed, with the preceding degree
and bit costs. A convenient account is
\href{https://math.mit.edu/classes/18.783/2021/LectureNotes3.pdf}{Sutherland,
finite-field algorithms, Sections 3.10--3.13}. No deterministic
polynomial-in-\(\log (p^{f})\) factorization oracle is assumed.

\section{6. Elementary full-ring rounding and the original
inverse}\label{elementary-full-ring-rounding-and-the-original-inverse}

For each residue label \(t\) in (14), choose an integral lift
\(v_{0} \in  R\) using coefficients in \([0,p-1]\) on the first \(f\)
power-basis elements. Compute

\begin{align*}
 & z=v_{0}-\pi  \operatorname{round}_{\operatorname{coeff}}(v_{0}/\pi ), \\
 & v_{0}/\pi =v_{0} \overline{\pi }/p. \tag{17}
\end{align*}

Rounding is coefficientwise in the full \(N\)-dimensional power basis,
with a fixed tie convention. All arithmetic in (17) is exact rational
arithmetic.

Suppose \(y \in  v_{0}+P\) satisfies \(q_{0}(y)\le B_{y}\). Then
\((v_{0}-y)/\pi\) belongs to \(R\), whereas

\begin{align*}
 & q_{0}(y/\pi )=q_{0}(y)/p<1/16. \tag{18}
\end{align*}

Every coefficient of \(y/\pi\) therefore has absolute value less than
\(1/2\). Coefficient rounding of \(v_{0}/\pi\) returns exactly
\((v_{0}-y)/\pi\), and (17) gives \(z=y\). This also proves that a
residue contains at most one point in the coefficient cap. False roots
and empty cosets are processed by the same calculation; reject the
result if \(q_{0}(z)>B_{y}\).

Next solve \(Y(x)=z\) over \(Q\). Reject if \(z\) is outside the
rational image, if any unused packed lane is nonzero, if \(x\) is not in
the original lattice, if \(x=0\), or if \(q_{L}(x)>U\). Compare retained
candidates using the exact \emph{original} Gram, not \(q_{0}\). Remove
duplicate original coordinate arrays if a complete set rather than a
list is wanted.

For every covered word, (12) puts its residue in the list (15), and (17)
recovers it exactly. Its original inverse passes all the tests.
Conversely every accepted output is an actual nonzero original word
through \(U\). If one original minimum is covered, the least accepted
original energy is therefore \(\mu (L)\).

No prime needs to avoid the index of the frame image. We decode first in
the full ring and only then apply the rational inverse and original
membership test. Inverting the frame modulo \(p\) would introduce a
different, unnecessary bad-prime requirement. This order of operations
also handles nonfree sources and a reading image of smaller rational
dimension than \(K\).

The computation (17) and the original tests have polynomial bit cost per
label. The recovered coefficient word has coefficients at most
\(\sqrt{B_{y}}\), and its original coordinates have the height obtained
by applying the fixed written rational inverse. A Gaussian-principal
ideal is what makes this completion elementary. No quantum affine
decoder is used at this stage.

\section{7. The complete prepared-reading theorem and its
cost}\label{the-complete-prepared-reading-theorem-and-its-cost}

We can now state the result independently of how the reading was
acquired.

\textbf{Theorem 1 (complete recovery from a mixed Frobenius reading).}
Supply (1), its original inverse, \(k\ge 1\) and \(b|N/2\). Compute
\(F\) and the precision \(T\) by (5)--(10), or take the direct branch
(3). There is a classical algorithm whose output contains every original
nonzero word through \(U\) whose reading satisfies (2), and consists
only of genuine original nonzero words through \(U\). It need not decide
which accepted words satisfy (2). Its expected time is bounded by

\begin{align*}
 & \exp  O(bk(\log (2N)+\log (2B_{y})) \\
 & +bk^{3}+k^{2} \log (k+1)) \operatorname{poly}(\beta _{Y}), \tag{19}
\end{align*}

with an absolute exponent on the written-data factor. A bounded clock
can instead return recognized failure. If one original minimum has (2),
comparison of the complete returned candidates gives an original
minimum. If every minimum has (2), all original shortest ties are
returned.

\textbf{Proof.} The distinct-shift branch constructs the primitive \(F\)
by complete coefficient linear algebra, proves (12), finds a suitable
second prime, lists all roots of its nonzero specialization, and
processes every root by (17) and the original tests. The other branch
enumerates the whole coefficient cap. These arguments prove completeness
for every covered word, sound original membership for every accepted
word, and the stated minimum consequence.

For the cost, (8) bounds the elimination array and its coefficient bit
lengths by exp \(O(bk^{3}+k^{2} \log (k+1))\). The progression used for
(13) satisfies

\begin{align*}
 & \log  p=O(\log (2N)+\log (2B_{y})+(\log  D)/b).
\end{align*}

Therefore

\begin{align*}
 & \log  d_{G}\le \log  D+2kb \log  p \\
 & =O(bk(\log (2N)+\log (2B_{y}))+bk^{3}+k^{2} \log (k+1)). \tag{20}
\end{align*}

The numerical prime search, dense polynomial operations, complete
finite-field roots and all \(d_{G}\) rounding attempts fit (19). The
small-degree enumeration (3) does also. Ordinary rational arithmetic,
field arithmetic, normal forms and original membership have fixed
polynomial exponents in their actual written inputs. The Las Vegas
factorization is the only randomized step after the reading is supplied.
Its complete output is checked, and bounded independent retries supply
the stated honest-failure convention. □

For fixed \(k,b, (19)\) is
\((NB_{y})^{O_{k,b}(1)} \operatorname{poly}(\beta _{Y})\). When
\(B_{y}\) is polynomial numerical in \(N\), strict quasipolynomial time
follows under

\begin{align*}
 & bk=O(\log (2N)),       bk^{3}=O(\log ^{2}(2N)), \tag{21}
\end{align*}

with fixed constants in these bounds. In particular fixed \(k\) and
\(b=O(\log  N)\) are permitted. Arbitrary polylogarithmic \(k,b\) give
general quasipolynomial bounds. The original-height exponent remains
fixed in these conclusions because the numerical structural budgets
depend on \(N\) and the declared parameters, not on numerical original
denominators.

For a larger \(B_{y}\), the extra term \(bk\) log \(B_{y}\) in (19) must
be retained. A small binary encoding of \(B_{y}\) does not make its
numerical contribution inexpensive. If \(B_{y}\) depends on original
height, that numerical factor must independently fit the claimed
quasipolynomial-in-degree, polynomial-in-original-height budget;
polynomial binary height alone does not establish this.

The model premise is not verified by accepting a candidate. Without
coverage the procedure can return no words, or genuine nonminimal words.
It is not a general certificate that a returned word is an unrestricted
minimum. Under the stated coverage promise, no additional probability of
guessing a useful node, amplitude, residue or root is paid: the relevant
parameters are eliminated and the finite fiber is listed completely.

\section{8. Acquiring the bounded reading: the precise quantum
role}\label{acquiring-the-bounded-reading-the-precise-quantum-role}

We now justify the prepared input on every fixed-rank marked lattice. We
first prove a deterministic frame construction from independent integral
dual rows; the quantum operation is used only to acquire those rows and
a sufficiently good incumbent.

Suppose \(v_{1},\ldots ,v_{D_{0}}\) are independent integral covectors,
all of dual norm at most \(\nu\), and \(U\) is an actual incumbent.
Their \(Z\)-span may have finite index in the full dual. This causes no
difficulty for rounding.

Find a rational dual orbit basis by adjoining all \(n\) rotations of a
coordinate row outside the current invariant span. Each addition raises
rational dimension by \(n\), by irreducibility of \(X^{n}+1\) on a
nonzero field line. After \(r\) choices its square matrix \(C_{0}\)
obeys

\begin{align*}
 & C_{0} J^{-1}=J_{0} C_{0}, \\
 & H_{0}=C_{0} G^{-1} C_{0}^{t},
\end{align*}

where \(J_{0}\) is a block signed permutation. \(H_{0}\) is positive and
commutes with \(J_{0}\). The ideal real frame \(H_{0}^{-1/2}C_{0}\)
would be orthonormal in the dual metric. We approximate it rationally
while preserving that covariance.

Let \(l=1/\Vert H_{0}^{-1}\Vert _{\infty}\) and
\(u=\Vert H_{0}\Vert _{\infty}\), using maximum absolute row sums. The
eigenvalues lie in \([l,u]\). Set \(e=1/64\). Choose \(t_{0}\) to be the
largest dyadic power at most \(e \sqrt{l}\), and \(t_{M}\) to be the
smallest dyadic power at least \(\sqrt{u}/e\); squared rational
comparisons suffice. Divide the intervening dyadic octaves into 64 equal
intervals. Consecutive endpoints have ratio at most \(1+e\). Define
exactly

\begin{align*}
 & T_{0}=\sum _{j} (t_{j+1}-t_{j})(H_{0}+t_{j}^{2} I)^{-1}, \\
 & V=(2/3)T_{0} C_{0}. \tag{22}
\end{align*}

For \(\lambda\) in \([l,u]\), the left-endpoint sum bounds the truncated
integral of \(1/(\lambda +t^{2})\) from below and is at most
\((1+e)^{2}\) times that integral. The omitted tails total at most
\(2e/\sqrt{\lambda }\). Since the full positive-axis integral is
\(\pi /(2\sqrt{\lambda })\),

\begin{align*}
 & \pi /2-2e \le \sqrt{\lambda } T_{0}(\lambda ) \\
 & \le (1+e)^{2} \pi /2.
\end{align*}

It follows, using only \(3<\pi <22/7\) in the proof, that the physical
singular values of \(V\) lie between 0.97 and 1.09. \(V\) remains
orbit-structured because every summand in (22) commutes with \(J_{0}\).
No eigenbasis, algebraic square-root field or numerical evaluation of
\(\pi\) is used by the algorithm.

Choose the least dyadic scale \(s\ge 4D_{0} \nu\), allowing negative
exponents. Round each of the \(r\) seed rows of sV by nearest plane in
the lattice generated by the \(v_{i}\), then rotate the rounded seeds.
Exact dual Gram--Schmidt gives a seed error of squared dual norm at most

\begin{align*}
 & (1/4)\sum _{i} \Vert v_{i}^{*}\Vert ^{2}\le D_{0} \nu ^{2}/4.
\end{align*}

There are \(D_{0}\) rotated rows and their errors have the same physical
norm as their seeds. The total Frobenius error is at most
\(D_{0} \nu /2\le s/8\). Thus the resulting integral matrix A is
invertible and has the exact rational certificates

\begin{align*}
 & (9/16)s^{2}G \le  A^t A \le (25/16)s^{2}G, \\
 & s<8D_{0} \nu . \tag{23}
\end{align*}

All inequalities here are Loewner inequalities. They can be verified
exactly by rational elimination. Matrix powers, resolvent quadrature,
Gram--Schmidt, rounding and inverses have polynomial bit cost in the
written input and the covector output. The number of quadrature
intervals is \(O(1+\log (u/l))\); a large condition number increases
precision, not a numerical condition-number loop.

For a universal acquisition, use the independent-vector algorithm proved
in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{Chapter
35, Theorem 3} on the primal and dual marked lattices. At fixed \(r\) it
supplies

\begin{align*}
 & \mu (L)\le U\le \Phi _{D_{0}}^{2} \mu (L), \\
 & \nu \le \Phi _{D_{0}} \lambda _{D_{0}}(L^{*}), \\
 & \Phi _{D_{0}}=2000D_{0}, \tag{24}
\end{align*}

in time \(2^{O_{r}(\log ^{2}(2n))} \operatorname{poly}(\beta )\), with
its bounded correct-output or recognized-failure contract. The
elementary Gaussian proof of weak transference in Chapter 35, Lemma 4
gives \(\sqrt{\mu (L)} \lambda _{D_{0}}(L^{*})\le C_{T} D_{0}\), where
\(C_{T}=1000\). Hence
\(\nu  \sqrt{U}\le C_{T} D_{0} \Phi _{D_{0}}^{2}\), and (23) gives

\begin{align*}
 & s \sqrt{U}<8C_{T} D_{0}^{2} \Phi _{D_{0}}^{2}. \tag{25}
\end{align*}

Take the least dyadic \(M\ge r\), choose \(\eta\) with
\(\eta ^{M}=\zeta _{2n}\), and pack the \(r\) length-\(n\) reading lanes
as \(\sum _{j<r} \eta ^{j} A_{j}(x)\). The resulting field has degree
\(N=nM<2D_{0}\). The coefficient positions \(j+Ma\) are distinct, so
packing preserves the sum of reading squares. Unused lanes are zero. A
valid integer cap is

\begin{align*}
 & B_{y}=\max (1,\lceil (25/16)s^{2} U\rceil ) \\
 & <100C_{T}^{2} D_{0}^{4} \Phi _{D_{0}}^{4}+1. \tag{26}
\end{align*}

The rational inverse unpacks the lanes and applies \(A^{-1}\), then
checks original integrality. Its height is polynomial in the original
data and the charged independent-vector outputs. The source may be
nonfree; only its original \(Z\)-basis and scalar mark were used.

The only quantum work in this construction is the preparation stage
(24), which can use several primal and dual calls. Chapter 35 proves its
fixed-rank guarantee from the finite Fourier circuit of Chapter 6 and
the certified canonical algorithm of Chapter 31, with the actual
norm/rank checks and bounded clocks. No independent module-SIVP or
module-Gaussian oracle is assumed. All subsequent frame operations and
the complete terminal of Theorem 1 are classical. Recognized preparation
failures can be retried with those bounded clocks; logarithmically many
attempts give any prescribed failure bound, and expected retries
preserve the same quasipolynomial cost.

Combining (19) with (26) yields

\begin{align*}
 & \exp  O_{r}(\log ^{2}(2n)+bk \log (2N)+bk^{3}+k^{2} \log (k+1)) \\
 & \operatorname{poly}(\beta ). \tag{27}
\end{align*}

An original-input promise made before randomized preparation must hold
for every accepted reading \(Y\), or the probability of obtaining a
useful reading must be separately charged in the success probability and
total cost. Existence of one favorable reading among possible outputs is
not sufficient.

This is a conditional original-minimum algorithm at the parameter ranges
already stated. The unconditional assertion is the acquisition of (1)
and its polynomial numerical cap. The local coverage premise (2) still
concerns the actual acquired \(Y\).

The deterministic frame argument is the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/TIGHT_ORBIT_READINGS.md}{square
dual orbit frame}, reproduced here at the precision needed for the
composition. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/PRIMITIVE_PAIRED_FRAMES.md}{paired-frame
companion} supplies additional image information, but no such
enhancement is needed for the full-ring decoding (17). The complete
Gaussian-preparation and independent-vector proofs, including weak
transference, are in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{Chapter
35}; their canonical-filtration input and original-height clocks are
proved in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31}.

\section{9. A measured classical preparation
criterion}\label{a-measured-classical-preparation-criterion}

Let \(B=(b_{1},\ldots ,b_{D_{0}})\) be any actual integral basis
obtained classically, with its integer change of basis and the
transported mark retained. Let \(G_{B}\) be its Gram. Compute exactly

\begin{align*}
 & U=\min _{i} (G_{B})_{ii}, \\
 & \nu ^{2}=\max _{i} (G_{B}^{-1})_{ii}, \\
 & S_{B}^{2}=\max _{i} (G_{B})_{ii}(G_{B}^{-1})_{ii}. \tag{28}
\end{align*}

The basis and dual-basis squared lengths are the two diagonal entries in
the last expression. For every \(i, U\le \Vert b_{i}\Vert ^{2}\), so

\begin{align*}
 & \nu ^{2} U\le S_{B}^{2}. \tag{29}
\end{align*}

The actual dual basis provides the independent integral covectors used
in (22)--(23). Therefore the same deterministic marked frame, without
(24), gives the safe cap

\begin{align*}
 & B_{y}=\lceil 100D_{0}^{2} S_{B}^{2}\rceil . \tag{30}
\end{align*}

Its entire construction has polynomial bit cost in the original and
acquired-basis data. An exact test of \(S_{B}^{2}\) against a supplied
rational threshold decides whether this particular preparation has the
desired numerical budget. A failing test is a failure of this route, not
a negative answer to SVP.

There is an even simpler reading. The integer coordinates of a word
through \(U\) satisfy

\begin{align*}
 & |c_{i}|=|\langle b_{i}^{*},x\rangle |\le S_{B}, \\
 & \sum _{i} c_{i}^{2}\le D_{0} S_{B}^{2}. \tag{31}
\end{align*}

Pack these coordinates into a dyadic ring of degree between \(D_{0}\)
and \(2D_{0}\). This reading has a smaller cap but need not be
equivariant with the original mark. Either reading is valid in Theorem
1. A local representation promise for (31) is not automatically one for
(30), or conversely.

If the basis was acquired within a declared budget
\(T_{\mathrm{basis}}\) and with written height \(\beta _{B}\), the fully
classical expected bound is

\begin{align*}
 & T_{\mathrm{prep}} + \exp  O(bk(\log (2N)+\log (2B_{y})) \\
 & +bk^{3}+k^{2} \log (k+1)) \\
 & (\beta +\beta _{B})^{C_{0}}, \tag{32}
\end{align*}

where \(T_{\mathrm{prep}}\) includes basis acquisition and the
deterministic frame, and \(C_{0}\) is fixed. Thus a classically acquired
\(S_{B}\le \exp (\operatorname{polylog} n)\) gives general
quasipolynomial preparation and, for fixed \(k,b\), a general
quasipolynomial conditional reader. A strict bound requires that the
complete exponent in (32), including \(bk\) log \(B_{y}\), be
\(O(\log ^{2} n)\), together with the stated original-bit budget for the
acquired basis. None of these criteria follows just from a short binary
description of \(S_{B}\).

For context, the classical Seysen reconstruction has a useful measured
form. Let

\begin{align*}
 & \eta (B)=\max _{i\le j} \Vert b_{i}^{*\mathrm{GS}}\Vert /\Vert b_{j}^{*\mathrm{GS}}\Vert ,
\end{align*}

where the stars here denote Gram--Schmidt vectors, not the dual basis.
Write the physical QR factor as \(D A\) with \(A\) upper unipotent. Its
entries are rational Gram--Schmidt coefficients even when no physical
square-root matrix is written. The unipotent reduction produces \(A U\)
whose entries and inverse entries are bounded by
\(\zeta (D_{0})\le D_{0}^{O(\log  D_{0})}\) in polynomial time. For a
column \(i\), the primal length is at most
\(\sqrt{D_{0}} \zeta (D_{0}) \max _{j\le i} D_{jj}\); its dual length is
at most \(\sqrt{D_{0}} \zeta (D_{0}) \max _{j\ge i} D_{jj}^{-1}\).
Consequently

\begin{align*}
 & S_{BU}\le D_{0} \eta (B) \zeta (D_{0})^{2}. \tag{33}
\end{align*}

This is a one-sided Gram--Schmidt decay bound. It does not require all
Gram--Schmidt lengths to be comparable. The rational triangular
coefficients and unimodular transformations keep polynomial original-bit
cost.

The general classical basis tradeoff is \(S\le s^{O(D_{0}/s+\log  s)}\)
in time \(2^{O(s)} \operatorname{poly}(\beta )\), for log
\(D_{0}\le s\le D_{0}\). Polylogarithmic \(s\) makes the time
quasipolynomial but does not make this numerical \(S\) guarantee
quasipolynomial. Taking \(s=D_{0}\) gives the desired size at
exponential time. These statements are the constructive bounds of
\href{https://drops.dagstuhl.de/storage/00lipics/lipics-vol057-esa2016/LIPIcs.ESA.2016.9/LIPIcs.ESA.2016.9.pdf}{Bennett,
Dadush and Stephens-Davidowitz, Theorems 8, 19 and 20}; they are not a
lower bound against other basis algorithms.

Thus (28)--(33) give an acquired classical class, not an unrestricted
classical preparation theorem. The missing all-input basis assertion
remains separate from the missing local-model assertion.

\section{10. Two concrete scope checks}\label{two-concrete-scope-checks}

First consider a written rank-two graph with coefficient metric,

\begin{align*}
 & L_{H,a}=\{(x,y) \in  R_{0}^{2}:y=Hx \bmod  aR_{0}\}, \\
 & q=q_{0}(x)+q_{0}(y),       a\ge 2.
\end{align*}

Center the coefficients of \(H\) in \([-a/2,a/2]\), and let
\(\mathcal H\) be its negacyclic multiplication matrix. An actual basis
and its physical dual are

\begin{align*}
 & B=\begin{bmatrix}I&0\\\mathcal H&aI\end{bmatrix}, \\
 & B^{-t}=\begin{bmatrix}I&-\mathcal H^{t}/a\\0&I/a\end{bmatrix}.
\end{align*}

The first \(n\) primal-dual squared products are 1 plus the squared
column norms of \(\mathcal H\), and the last \(n\) are 1 plus its
squared row norms. Therefore

\begin{align*}
 & S_{B}^{2}\le 1+na^{2}/4. \tag{34}
\end{align*}

The graph index \(a^{n}\) is not enumerated. On this natural
presentation, the classical preparation certificate is obtained directly
from the input for every seam \(H\). Alternatively the direct pair
reading has incumbent \(a^{2}\), supplied by a pure axis, and
coefficient cap \(a^{2}\). A hidden graph chart is not acquired
classically merely by this calculation. Most importantly, an arbitrary
seam is not asserted to satisfy (2) on a first in either reading.

For a simple covered example, take \(I=(1+\eta )R\) with original metric

\begin{align*}
 & q_{L}(x)=q_{0}(x/(1+\eta )),       Y(x)=x.
\end{align*}

Its firsts are \(\eta ^{j}(1+\eta )\), each a sum of two Teichmuller
representatives at \(P_{5}\), with amplitudes one. The cap is
\(B_{y}=2\) and the original grade is one. Thus \(k=2,b=1\) covers every
first at every precision, and the complete reader applies with a
supplied classical reading. The example has an elementary chart; it
illustrates the exact local model and all-ties statement rather than a
new hard family.

\section{11. Sources, attribution and the remaining
question}\label{sources-attribution-and-the-remaining-question}

The unknown-amplitude mixed-local model, the two-Frobenius-place
direction, the base-\((p^{b})\) separation and elementary Gaussian-prime
completion originate in the Socratic peer's
\href{https://github.com/sashakolpakov/hooiwagen/blob/9039bae4f30846b963c3b53c574e8389e795246a/research-audits/dyadic-single-row/MIXED_TEICHMULLER_READINGS_FROM_TWO_FROBENIUS_PLACES.md}{Mixed
Teichmuller Readings from Two Frobenius Places}, SHA256
1f845f67\allowbreak{}dbf8a880\allowbreak{}1e9d7637\allowbreak{}430ce4a0\allowbreak{}dfe75807\allowbreak{}d896df9f\allowbreak{}7f9d42e5\allowbreak{}072ba094. This
research checkpoint contains the exact frozen source used in the review.
The present additive proof supplies its explicit coefficient-matrix
construction, the full precision and degree accounting, and the complete
original-word composition. The peer's separate rational-circuit
extension is not part of Theorem 1.

The bounded-reading acquisition uses
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/TIGHT_ORBIT_READINGS.md}{Tight
orbit readings} and the independent-vector mechanism of the
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
paper}, pinned at formal-math 487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336.
That mechanism is proved with looser sufficient constants in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{Chapter
35}, rather than assumed through Theorem \(B(b)\). Sections 8--9 specify
precisely which operations are quantum and which are deterministic
classical arithmetic. Chapter 35 also proves the weak transference
estimate used here. The stated effective least-prime theorem remains an
explicit mathematical foundation; Section 5 proves the required
finite-field splitting bound.

The independent classical-preparation companion contributes the measured
Seysen gate and the large-cap cost in (32). Its proof is incorporated
here rather than treating a good basis as freely available. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/BALANCED_DYADIC_TOWER_BASES_WITH_SHORT_PRIMAL_AND_DUAL.md}{balanced
dyadic tower} is a different acquired-basis result and uses quantum
short-vector calls. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/COEFFICIENT_REDUCTION.md}{coefficient
reduction} has polynomial bit height but pays its actual denominator
numerically; it does not by itself replace (26) or prove the classical
gate on every source.

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COHERENT_EQUATION_ACQUISITION_AND_FINITE_ORIGINAL_WORD_READOUT.md}{coherent
composition of Chapter 32} remains compatible with this reader. Once the
original reading and parameters are fixed, the elimination is
deterministic and the complete root list has a canonical exact encoding.
Its verified complete computation can be used under the bounded
correct-output contract developed there. There is no additional
inverse-root-count success probability in this chapter: every root
within the charged degree bound is processed.

The unresolved supplier question is concrete. From an arbitrary marked
Gram, does the actual acquired bounded reading admit (2), with
affordable \(k,b\), on at least one first at the required precision
(10)? Or can the source produce a different bounded local expression
with an equally complete elimination and original inverse? Frame
acquisition, one-digit surjectivity, and the ability to compute the
coefficient polynomial do not prove this coverage. The result of this
chapter is the full conditional algorithm and its exact costs.

\chapter{34. Primitive Cubic Sections and a Single Cyclotomic
Equation}\label{primitive-cubic-sections-and-a-single-cyclotomic-equation}

Working chapter, 10 December 2026. The compact construction develops the
frozen source \emph{Every marked input as a section of a cubic
cyclotomic tensor}, SHA256
720f2739\allowbreak{}aff2dfd7\allowbreak{}930501b2\allowbreak{}4f42b134\allowbreak{}b94cd512\allowbreak{}5ec4928e\allowbreak{}8dd0af6f\allowbreak{}4de02996, linked
at its exact research checkpoint in the source record below. The
elementary exact construction develops \emph{Exact primitive cubic
padding directly from rational LDL}, SHA256
d4c7c284\allowbreak{}219e55b2\allowbreak{}9b6b6dd9\allowbreak{}68def535\allowbreak{}f59488e0\allowbreak{}aed8063e\allowbreak{}e5d8123a\allowbreak{}ad9692d6. That
elementary proof is reproduced in Section 7. The earlier exact
six-track-per-source-track theorem is credited separately below.

\section{1. The representation and its algorithmic
scope}\label{the-representation-and-its-algorithmic-scope}

Let \(n\ge2\) be a power of two, and put \[
 K=\mathbb Q(\zeta),\qquad \zeta^n=-1,\qquad
 R=\mathbb Z[\zeta],\qquad
 q_0(a)=\frac1n\operatorname{Tr}_{K/\mathbb Q}(a\bar a).
 \tag{34.1}
\] The power basis \(1,\zeta,\ldots,\zeta^{n-1}\) is orthonormal for
\(q_0\). Thus \(R^m\), with the sum metric, is an ordinary cubic lattice
in dimension \(nm\), or equivalently \[
                  \mathbb Z^m\otimes
                     (\mathbb Z^2)^{\otimes\log_2 n}.
\] Multiplication by \(\zeta\) is a signed cyclic shift on each of its
\(m\) tracks. A \emph{section} means the full intersection \[
                   V\cap R^m,\qquad V\subseteq K^m
                   \text{ a written }K\text{-linear space},
 \tag{34.2}
\] with the inherited metric. A finite-index submodule of this
intersection would be a different lattice.

The source is an ordinary lattice \(L\cong\mathbb Z^{nr}\), a positive
rational Gram \(G\), and an integral mark \(J\) satisfying \[
                          J^n=-I,\qquad J^tGJ=G.
 \tag{34.3}
\] The native rank \(r\) is fixed in the principal cost statement. Let
\(\beta\) be the total binary length of the source. The action
\(\zeta\mapsto J\) makes \(L\) a torsion-free \(R\)-module of rank
\(r\), possibly nonfree.

\textbf{Theorem 34.1.} A deterministic classical algorithm, polynomial
in the original written input at fixed \(r\), constructs a nonzero row
\(h=(h_0,\ldots,h_r)\in R^{r+1}\), an explicit \(R\)-module isomorphism
\[
 F:L\longrightarrow
       \{z\in R^{r+1}:h_0z_0+\cdots+h_rz_r=0\},
 \tag{34.4}
\] and its original-coordinate inverse. Every shortest nonzero word of
the section in (34.4) returns an original shortest word. All fields
retain degree \(n\), and all written coefficients and maps have
polynomial bit length in the original input.

The compact construction may split ties between original minima. Section
7 gives a deterministic exact scaled isometry, preserving all grades and
ties, with polynomially many tracks. The earlier exact \(6r\)-track
theorem has the stronger fixed-rank conclusion, using its separate
expected-polynomial field-square algorithm.

These representation theorems do not find a shortest word in an
arbitrary section. The final sections prove complete algorithms under
additional structural or measured conditions on the defining equations.
The compact construction itself does not promise those conditions.

\section{2. Actual ideals and pseudobases without
factoring}\label{actual-ideals-and-pseudobases-without-factoring}

We first develop the arithmetic needed to preserve the entire nonfree
module. All maps will be retained in the original ordinary coordinates.

\subsection{2.1 A field chart from the
mark}\label{a-field-chart-from-the-mark}

Since \(X^n+1\) is irreducible over \(\mathbb Q\), a nonzero vector in a
quotient \(K\)-space generates an \(n\)-dimensional rational orbit.
Greedily choose original basis vectors whose \(J\)-orbits increase the
preceding rational span. After \(r\) choices, \[
             u_j,Ju_j,\ldots,J^{n-1}u_j,\qquad 1\le j\le r,
 \tag{34.5}
\] is a rational basis. Inverting this matrix identifies
\(L\otimes\mathbb Q\) with \(K^r\), and the original integer lattice
becomes a written full fractional \(R\)-submodule
\(\Lambda\subset K^r\).

The field chart is not an ideal principalization or a metric
normalization. Its inverse is explicit. Powers of \(J\), rank tests, and
rational inversion have polynomial bit cost. For example the entry
height of \(J^a\) is \[
              O\bigl(a(\log(nr)+\log(1+\max |J_{ij}|))\bigr).
\]

\subsection{2.2 A deterministic two-generator
construction}\label{a-deterministic-two-generator-construction}

The ring \(R\) is the full ring of integers of \(K\), hence a Dedekind
domain. A fractional ideal is represented by its ordinary rational
basis. Its inverse is obtained from \[
                  \mathfrak a^{-1}
                  =\{x\in K:x\mathfrak a\subseteq R\}.
 \tag{34.6}
\] In the explicit multiplication representation, these are rational
linear conditions with integer-value constraints. Integer normal forms
compute the inverse. Ideal sums, products, intersections, equality,
norms, and CRT also reduce to written lattice operations.

Here is a factor-free local generator procedure. Given an integral ideal
\(C\subseteq R\) and an invertible fractional ideal \(\mathfrak a\),
find \(b\in\mathfrak a\) which generates \(\mathfrak a\) locally at
every prime dividing \(C\). If \(C=R\), there is no condition. Otherwise
let \[
                           \ell=\lceil\log_2 NC\rceil
\] and take an ordinary basis \(b_1,\ldots,b_n\) of \(\mathfrak a\).
Start with \(\mathfrak h=C\). For each \(i\) form \[
 D_i=(b_i)\mathfrak a^{-1},\qquad
 \mathfrak h_{\rm bad}=\mathfrak h+D_i^\ell,\qquad
 C_i=\mathfrak h\,\mathfrak h_{\rm bad}^{-1},
 \tag{34.7}
\] set aside a nontrivial \(C_i\), and continue with
\(\mathfrak h_{\rm bad}\).

To verify this separation, fix a prime in the current \(\mathfrak h\),
of exponent \(e\). Since its norm is at least two, \(e\le\ell\). If
\(b_i\) generates locally, then \(v_{\mathfrak p}(D_i)=0\), and that
prime disappears from \(\mathfrak h_{\rm bad}\). Otherwise \[
                  \min(e,\ell v_{\mathfrak p}(D_i))=e.
\] Thus its complete primary factor goes to exactly one of \(C_i\) and
\(\mathfrak h_{\rm bad}\). These two ideals are coprime. At each prime
some \(b_i\) generates, since the ordinary basis also spans
\(\mathfrak a\) as an \(R\)-ideal. The procedure ends with
\(\mathfrak h=R\).

The nontrivial \(C_i\) are pairwise coprime with product \(C\). Use
ideal CRT to obtain \(e_i\in R\) which is one modulo \(C_i\) and zero
modulo every other factor, and put \[
                              b=\sum_i e_i b_i.
 \tag{34.8}
\] At a prime assigned to \(C_i\), this has the same nonzero class in
\(\mathfrak a/\mathfrak p\mathfrak a\) as \(b_i\). It is the desired
generator on the specified support.

No prime factorization is used. There are at most \(n\) basis trials,
and the exponent in (34.7) is numerical \(O(\log NC)\). The powers and
all normal forms have polynomial bit size. Large numerical norms are not
enumeration bounds.

Now take a nonzero \(\alpha\in I\) for any invertible fractional ideal
\(I\), and set \(C=(\alpha)I^{-1}\). If \(C=R\), take \(\beta=0\).
Otherwise use the preceding procedure on \(\mathfrak a=I\). Outside
\(C\), \(\alpha\) generates; on its support, \(\beta\) does. Therefore
\[
                              I=\alpha R+\beta R.
 \tag{34.9}
\]

\subsection{2.3 Splitting the original coordinate
flag}\label{splitting-the-original-coordinate-flag}

Keep the field chart (34.5) fixed, and form directly from the original
lattice \[
           L_j=\Lambda\cap\{x_1=\cdots=x_j=0\},
           \qquad 0\le j\le r.
 \tag{34.10}
\] For \(j<r\), its image in coordinate \(j+1\) is a full fractional
ideal \(I_j\). Ordinary image and preimage normal forms give a basis of
\(I_j\) with lifts in \(L_j\). Apply (34.9) to obtain generators
\(\alpha,\beta\), and acquire their lifts \(u_\alpha,u_\beta\).

Because \(\alpha I_j^{-1}+\beta I_j^{-1}=R\), solve \[
                    p\alpha+s\beta=1,\qquad p,s\in I_j^{-1}.
 \tag{34.11}
\] Expanding \(p,s\) in the written inverse-ideal basis makes this an
ordinary integer linear solve. Define \[
                    \iota_j(x)=(px)u_\alpha+(sx)u_\beta
                    \qquad(x\in I_j).
 \tag{34.12}
\] Its coefficients lie in \(R\); hence it belongs to \(L_j\), and its
coordinate \(j+1\) is exactly \(x\). Subtraction gives \[
                L_j=\iota_j(I_j)\oplus L_{j+1},\qquad
                \Lambda=\bigoplus_{j=0}^{r-1}I_jv_j,
 \tag{34.13}
\] where \(v_j=p u_\alpha+s u_\beta\). This supplies the actual
pseudobasis and its inverse.

The use of the original flag in (34.10) is also the height reset. The
kernels, images, lifted generators, and inverse-ideal constraints are
computed from the original chart, so their normal-form minors have
polynomial original-bit bounds. Equations (34.7)--(34.12) use those
bounded inputs. There are \(r\) stages, with a fixed exponent on
\(\beta\), rather than an iteration whose height exponent grows with the
conductor.

\section{3. Recovering the Hermitian
metric}\label{recovering-the-hermitian-metric}

Let \(\langle\ ,\ \rangle\) be the rational symmetric pairing from
\(G\). Mark invariance implies \[
                 \langle au,v\rangle=\langle u,\bar a v\rangle
                 \qquad(a\in K).
 \tag{34.14}
\] It holds first for \(a=\zeta\), by moving the isometry to the other
side, and then by rational linearity.

The trace pairing on \(K\) is nondegenerate. Define \(h(u,v)\in K\) by
\[
        \langle u,av\rangle
        =\frac1n\operatorname{Tr}_{K/\mathbb Q}(a\,h(u,v))
        \quad\text{for every }a\in K.
 \tag{34.15}
\] Solving on the power basis computes it rationally. It is
conjugate-linear in \(u\), linear in \(v\), and satisfies
\(h(v,u)=\overline{h(u,v)}\), by (34.14) and symmetry. In the acquired
ideal coordinates, \[
                     q(x)=\frac1n\operatorname{Tr}(x^*Hx)
 \tag{34.16}
\] for a computed Hermitian \(H\in M_r(K)\).

Every matrix \(H_v\) at a complex embedding is positive definite. The
real scalar extension \(K\otimes\mathbb R\) is the product of its
conjugate-paired complex places; the real extension of (34.16) is their
orthogonal sum. A nonpositive direction in one factor would contradict
the original positive Gram.

The coefficient one-norm bounds the house of a field element. Applying
it to the entries of \(H\) and \(H^{-1}\) gives computable rational
bounds \[
       0<h_{\min}\le\lambda_{\min}(H_v),\qquad
       \|H_v\|_{\rm op}\le h_{\max}
       \quad\text{at every }v,
 \tag{34.17}
\] with polynomial logarithmic size. One may take \(h_{\max}\) to be
\(r\) times the largest coefficient one-norm of an entry of \(H\), and
\(h_{\min}^{-1}\) to be the corresponding bound for \(H^{-1}\). These
bounds price the simultaneous archimedean approximation below.

\section{4. Consolidating the nonfree
coordinates}\label{consolidating-the-nonfree-coordinates}

We give the explicit Steinitz isomorphism, rather than assuming a free
basis. For fractional ideals \(P,Q\), choose nonzero \(f\in P^{-1}\).
Use the local generator construction on the support of the integral
ideal \(fP\) to choose \(g\in Q^{-1}\) with \[
                              fP+gQ=R.
\] If \(fP=R\), choose \(g=0\). Solve \(fu+gv=1\), \(u\in P,v\in Q\).
The maps \[
 \begin{aligned}
  P\oplus Q&\longrightarrow R\oplus PQ,
        &(x,y)&\longmapsto(fx+gy,\;vx-uy),\\
  R\oplus PQ&\longrightarrow P\oplus Q,
        &(s,z)&\longmapsto(us+gz,\;vs-fz)
 \end{aligned}
 \tag{34.18}
\] are integral in their stated ideals and mutually inverse. For example
\(gPQ\subset P\), \(fPQ\subset Q\); both compositions simplify using
\(fu+gv=1\).

After \(r-1\) steps, the actual source has coordinates \[
                              R^{r-1}\oplus I
 \tag{34.19}
\] with transformed Hermitian Gram and inverse to the original basis.
Normal-form and field-inversion heights are bounded by dimension factors
times the preceding entry heights. At fixed \(r\), this finite sequence
has polynomial original-bit cost.

Choose \(a,b\) generating \(I^{-1}\), with \(a\ne0\), and solve \[
                         pa+sb=1,\qquad p,s\in I.
 \tag{34.20}
\] The initial embedding is \[
 F_0(x_1,\ldots,x_r)
              =(b x_r,\;x_1,\ldots,x_{r-1},\;a x_r)
              \in R^{r+1}.
 \tag{34.21}
\] It has an integral retraction: recover the middle coordinates and
take \(x_r=s z_1+p z_{r+1}\). Therefore every integral point in its
field image is an image of a source word.

For comparison, without consolidation one obtains a primitive embedding
into \(R^{2r}\) by mapping each ideal coordinate to \((a_jx_j,b_jx_j)\).
The same Bezout retraction proves primitivity. The compact construction
uses (34.21) to save tracks.

\section{5. Triangular shears and metric
approximation}\label{triangular-shears-and-metric-approximation}

At each place choose the upper-triangular Cholesky factor \[
                              H_v=S_v^*S_v,
 \tag{34.22}
\] with positive real diagonal. Conjugate embeddings have conjugate
factors. Only certified numerical approximations of these tuples will be
used; no compositum of square roots is constructed.

At an integer scale \(D\ge1\), number the \(r+1\) rows of (34.21) from
one. In increasing order \(i=1,\ldots,r\), perform \[
       \text{row }i\ \longleftarrow\
       \text{row }i+T_{ij}\text{ row }(j+1),
       \qquad i\le j\le r,\quad T_{ij}\in R.
 \tag{34.23}
\] There are at most \(r(r+1)/2\) elementary integral shears. At stage
\(i\), every source row \(j+1\) has a larger index and is still its
original row. It is \(x_j\) for \(j<r\), and \(a x_r\) for \(j=r\).

For \(j<r\), choose \(T_{ij}\) to approximate the conjugate-paired tuple
\(D(S_v)_{ij}\). For the last column approximate \[
                     \frac{D(S_v)_{ir}-\mathbf1_{i=1}b_v}{a_v}.
 \tag{34.24}
\] Each \(a_v\) is nonzero. Take the inverse power-basis Fourier
transform of this tuple, approximate its real coefficients within
\(1/4\), and round each to a nearest integer. Each embedding error is
less than \(n\), by the sum of the \(n\) coefficient errors.

The target row initially contributes \(b\) only to the first row's last
column, explaining the subtraction in (34.24). For \(i>1\), the original
\(x_{i-1}\) remains as one subdiagonal entry, of size one rather than
the target zero. If \(C_D\) denotes the first \(r\) final rows and
\(a_*=\max_v|a_v|\), then \[
           \|(C_D)_v-D S_v\|_{\rm op}
              \le E:=r\bigl(1+n\max(1,a_*)\bigr),
 \tag{34.25}
\] independently of \(D\). The final row remains \(a x_r\).

Expanding the Gram gives \[
 \left\|
 \frac{(C_D)_v^*(C_D)_v+|a_v|^2e_re_r^*}{D^2}-H_v
 \right\|_{\rm op}
 \le\frac{2\sqrt{h_{\max}}E}{D}+\frac{E^2+a_*^2}{D^2}.
 \tag{34.26}
\] For any specified \(0<\epsilon<1\), this is less than
\(\epsilon h_{\min}\) at a sufficiently large scale.

Start at \(D=1\), rebuild the shears after each doubling, and compute
their Gram \(G_D\) on the original ordinary basis. Accept when both
exact rational tests \[
           (1-\epsilon)D^2G\prec G_D
                         \prec(1+\epsilon)D^2G
 \tag{34.27}
\] pass. Strict positivity can be checked by rational elimination. It is
stronger than the non-strict inequalities subsequently needed. Equations
(34.17) and (34.26) prove termination with polynomial \(\log D\), hence
polynomially many trials.

All approximation precision is also polynomial. Fixed-rank Cholesky uses
arithmetic and separate scalar positive square roots, with pivots
bounded away from zero by (34.17). The written coefficients of
\(a^{-1},b,H,H^{-1}\) have polynomial bit length. Computing (34.24), its
inverse Fourier transform, and the required rounding therefore needs
polynomial precision in the original bits, \(\log D\), and
\(\log(1/\epsilon)\). Root-of-unity values can be enclosed by certified
rational intervals. Large condition numbers enter logarithmically. Every
failed doubling trial is charged.

The inverse shears transport the retraction (34.20)--(34.21). Thus the
final image remains the full intersection of its field space with the
cubic module throughout this approximation.

\section{6. The grade gap and the single defining
equation}\label{the-grade-gap-and-the-single-defining-equation}

First clear a common positive denominator in \(G\), so that all original
word grades are integers. This scaling changes no minima. Let \(B_0\) be
an integer feasible bound, for example the smallest diagonal entry of
the scaled Gram, and let \(\mu\le B_0\) be the unknown least nonzero
grade. Choose \[
                            \epsilon=\frac1{4(B_0+1)}.
 \tag{34.28}
\] This costs \(O(\log(B_0+1))\) precision bits, even at large numerical
grade.

Every original first maps to section cost at most
\((1+\epsilon)D^2\mu\). Every nonfirst has grade at least \(\mu+1\) and
section cost at least \((1-\epsilon)D^2(\mu+1)\). The strict separation
follows from \[
                (1-\epsilon)(\mu+1)-(1+\epsilon)\mu
                        =1-\epsilon(2\mu+1)>0.
 \tag{34.29}
\] Primitivity excludes foreign integral section words, and injectivity
excludes a nonzero image of zero. Every section minimizer therefore
decodes to an original first.

The final field image has dimension \(r\) in \(K^{r+1}\). Compute a
nonzero row in its left kernel and clear its coefficient denominators to
obtain \(h\in R^{r+1}\). Equality of dimensions identifies its field
kernel with the image; primitivity identifies its full integral kernel
with the source. This proves Theorem 34.1.

The ambient native rank \(r+1\) is independent of original height. It is
also the smallest uniform rank for nonfree inputs: a saturated full-rank
submodule of \(R^r\) is all of \(R^r\), hence free.

Conversely, from any nonzero row in \(r+1\) tracks, integer kernels
compute its section, inherited Gram, and induced mark in polynomial bit
time. Its native rank is \(r\). Thus optimizing the one homogeneous
cyclotomic equation is an exact target for the original problem, not a
solved replacement.

The compact image can split ties: every section first is an original
first, but some original firsts may map to a slightly larger section
grade. The exact construction next preserves the whole shell.

\section{7. Exact primitive padding from rational
LDL}\label{exact-primitive-padding-from-rational-ldl}

This construction begins with any positive rational Gram \(G\) of
ordinary dimension \(N\), with or without a mark. Choose a positive
integer \(s_0\) with \[
                         s_0^2>\operatorname{tr}(G^{-1}).
 \tag{34.30}
\] Since \(\lambda_{\min}(G)\ge1/\operatorname{tr}(G^{-1})\), the matrix
\(s_0^2G-I_N\) is positive. Its rational LDL decomposition is \[
 s_0^2G-I_N=L\operatorname{diag}(a_i/b_i)_{i=1}^N L^t,
 \qquad a_i,b_i\in\mathbb Z_{>0}.
 \tag{34.31}
\] Let \(\ell_i\) be column \(i\) of \(L\), transposed into a row.
Expand \[
               a_i b_i=\sum_j\varepsilon_{ij}4^j,
               \qquad \varepsilon_{ij}\in\{0,1,2,3\}.
\] For each digit use \(\varepsilon_{ij}\) copies of the rational row
\((2^j/b_i)\ell_i\). The resulting rational matrix \(P\) has \[
                            P^tP=s_0^2G-I_N.
 \tag{34.32}
\] There are polynomially many rows and bits. This exact construction
needs no square-root approximation, factorization, or four-square
oracle.

Let \(d\ge1\) clear the denominators of \(P\). Keep the literal identity
rows \(I_N\), append \(dP\), and append rows with squared Gram
\((d^2-1)I_N\), obtained by the same base-four expansion separately on
each coordinate. Omit the last block if \(d=1\). The integral matrix
\(B=[I_N;B_*]\) satisfies \[
 B^tB=I_N+d^2(s_0^2G-I_N)+(d^2-1)I_N=(ds_0)^2G.
 \tag{34.33}
\] The lcm has bit length at most the sum of its input denominator
lengths. Hence the numerical row count \(M\), all row bit lengths, and
the construction time are polynomial in the original input. The
numerical value of \(d\) need not be polynomial.

The identity block proves \[
 \operatorname{im}_{\mathbb Q}(B)\cap\mathbb Z^M
   =B\mathbb Z^N
   =\ker[-B_*\ I_{M-N}]\cap\mathbb Z^M.
 \tag{34.34}
\] Indeed the first \(N\) coordinates of an integral image point \(Bx\)
are \(x\). They give an integral inverse, and (34.33) preserves every
original grade and tie up to one integer-square scale.

For a marked source turn each row \(\ell\) of \(B\) into the track \[
                 W_\ell(x)=
                   \sum_{a=0}^{n-1}\ell(J^{-a}x)\zeta^a.
 \tag{34.35}
\] The relation \(J^n=-I\) gives \(W_\ell(Jx)=\zeta W_\ell(x)\),
including the wrap sign. Orthogonality of the coefficient basis gives \[
                \sum_\ell q_0(W_\ell(x))
                       =n(ds_0)^2q(x).
 \tag{34.36}
\] The constant coefficients in the \(N\) coordinate tracks \(W_{e_i}\)
recover the original integer vector \(x\).

The defining equations can also be written directly. Put
\(U=(W_{e_i})_i\in R^N\). Then \[
                           JU=\zeta U,\qquad
                           W_\ell=\ell U.
 \tag{34.37}
\] Writing \(U=\sum_a u_a\zeta^a\), the first equation is exactly
\(u_a=J^{-a}u_0\), including the final relation. Thus its integral
solutions are precisely the coordinate tracks of integral \(u_0\); the
second equations supply all remaining tracks. The image is therefore a
primitive same-conductor section in \(R^M\), preserving all ties.

Here \(M\) can depend polynomially on \(\beta\), and the ordinary
ambient dimension is \(nM\). A quasipolynomial algorithm in that new
dimension would not automatically have a fixed polynomial exponent in
the original \(\beta\). This limitation does not occur in the compact
\(r+1\)-track representation, whose metric is approximate.

\section{8. The exact fixed-rank
predecessor}\label{the-exact-fixed-rank-predecessor}

For \(n\ge2\), the existing
\href{https://github.com/sashakolpakov/hooiwagen/blob/c4d7531f9bcbd2c0a105e0daba95a0d7730a5494/SATURATED_COEFFICIENT_EMBEDDING.md}{exact
saturated coefficient-embedding theorem} already gives a classical Las
Vegas primitive embedding \[
                                  L\longrightarrow R^{6r}
\] with exact positive-integer metric scale, full integral-intersection
equations, and an original inverse, in expected polynomial original-bit
time at fixed \(r\). It uses a separate constructive four-square theorem
in the real dyadic tower, with height normalization. That deep
field-square argument is imported, not reproved here. Section 7 is an
elementary deterministic alternative with more tracks, not a novelty
claim over this predecessor.

The relationship between cubic geometry and lattice approximation has an
ordinary antecedent in \href{https://arxiv.org/abs/1004.3072v4}{Sloane,
Vaishampayan, and Costa, \emph{A Note on Projecting the Cubic Lattice}}.
The compact proof above keeps the conductor, nonfree membership, exact
inverse, and binary-height gap explicit.

The degree-one case \(n=1\), \(R=\mathbb Z\), is handled by the same
compact real triangular construction and elementary exact padding. The
cited predecessor states \(9r\), rather than \(6r\), in that case. At
fixed \(r\) its ordinary shortest-vector problem is also
fixed-dimensional.

\section{9. An acquired subfield gauge and an exact
solver}\label{an-acquired-subfield-gauge-and-an-exact-solver}

Consider a nonzero written row \(h\in K^{r+1}\). Choose a nonzero entry
\(h_0\). For a standard subfield \(E=\mathbb Q(\zeta^{n/e})\) of dyadic
degree \(e\mid n\), test independently for each nonzero coefficient
whether \[
                     h_j/h_0\in\zeta^{k_j}E
                     \quad\text{for some }0\le k_j<2n.
 \tag{34.38}
\] Each test uses at most \(2n\) exponent trials and an exact rational
subspace test. A zero coefficient needs no rotation. Any passing choices
work together; there is no Cartesian search over exponent tuples.

Write \(h_j/h_0=\zeta^{k_j}c_j\), \(c_j\in E\), and set
\(z_j=\zeta^{-k_j}y_j\). These track rotations preserve the integral
cubic metric, and the equation becomes \[
                                 \sum_j c_jy_j=0.
\] The power basis gives the integral orthogonal splitting \[
                          R=\bigoplus_{a=0}^{n/e-1}\zeta^a O_E.
 \tag{34.39}
\] The exponents \(a+b(n/e)\) enumerate the original coefficient basis.
Consequently the section is an orthogonal sum of \(n/e\) identical
kernels of one equation in \(O_E^{r+1}\).

Compute one such integer kernel, of ordinary rank \(re\), and solve
exact ordinary SVP there. The deterministic single-exponential algorithm
of \href{https://epubs.siam.org/doi/10.1137/100811970}{Micciancio and
Voulgaris} gives cost \[
                         2^{O(re)}\operatorname{poly}(n,\beta_h),
 \tag{34.40}
\] where \(\beta_h\) is the written row size. Put its minimizer in one
packet, zero the others, and undo the rotations. Any nonzero section
word pays at least one packet minimum, while two occupied packets pay at
least twice that grade. Hence this is an actual section minimum.

For fixed \(r\), a passing \(e=O(\log^2n)\) gives strict quasipolynomial
exact search with a fixed original-bit exponent after the compiler.
Arbitrary binary coefficient heights are allowed.

The criterion has a precise limitation. Let \(g(L)=\det(G)^{1/(nr)}\). A
sum of identical rank-\(re\) blocks has the same normalized minimum as
one block, at most \(re\) by Minkowski's cube bound. Relative metric
approximation on the same source gives \[
                     \frac{1-\epsilon}{1+\epsilon}
                     \frac{\mu(L)}{g(L)}\le re.
 \tag{34.41}
\] Thus on unary sources with linear normalized minimum, this particular
subfield gauge must have linear degree. This does not constrain a solver
that keeps distinct packets coupled.

\subsection{A two-tap line at arbitrary binary
height}\label{a-two-tap-line-at-arbitrary-binary-height}

There is also a small coupled example which does not require splitting
the equation into low-degree packets. For integers \(a,b\), consider the
unary line \[
                             v=(a+b\zeta)u,\qquad u\in R.
\] All its shortest words have \(u=\pm\zeta^j\), and their grade is
\(c=1+a^2+b^2\). To prove this when \(ab\ne0\), put \[
 d=|ab|,\qquad \varepsilon=-\operatorname{sign}(ab),\qquad
 \delta=1+(|a|-|b|)^2>0.
\] Then its squared norm is exactly \[
              \delta q_0(u)+d\,q_0((1-\varepsilon\zeta)u).
 \tag{34.42}
\] For nonzero integral \(u\), the second word is nonzero, and its
coefficient sum is even modulo two. Its coefficient norm is therefore at
least two. Also \(q_0(u)\ge1\). Equation (34.42) is at least
\(\delta+2d=c\), with equality forcing \(q_0(u)=1\). The signed power
monomials attain equality. If \(ab=0\), the norm is simply \(c q_0(u)\).
This provides an explicit exact solver at arbitrary binary coefficient
height; no novelty or general-row claim is attached to it.

\section{10. A measured frontier
algorithm}\label{a-measured-frontier-algorithm}

Expand written section equations into ordinary integer coefficient
equations, clearing denominators. A nonzero feasible word supplies an
integer squared cap \(B\). Every candidate through the cap has
coordinates in \[
                    [-\lfloor\sqrt B\rfloor,\lfloor\sqrt B\rfloor].
\] Fix a coordinate ordering. At each prefix retain the past coordinate
values that still occur in an unfinished equation, together with a bit
recording whether any nonzero coordinate has occurred. Store the least
partial sum of squares for each state and a predecessor.

Assign the next coordinate, add its square once, check completed
equations, and discard invalid or over-cap states. Histories with the
same state have exactly the same future constraints and possible
continuations; hence the smaller partial cost dominates. The final
nonzero flag excludes the origin, and traceback returns a genuine
minimum.

If at most \(w\) past coordinates are retained, the cost is polynomial
in the written system and its bit length times \[
                           (2\lfloor\sqrt B\rfloor+1)^{w+1}.
 \tag{34.43}
\] This charges the numerical alphabet. With a fixed number of
convolution tracks whose tap supports can be rotated into intervals of
width \(b\), cyclic processing retains \(O_r(b)\) recent and initial
wraparound values. Thus the measured bound \[
                         (w+1)\log(2+B)=O_r(\log^2n)
\] suffices. A single field equation or a bounded number of tracks alone
does not imply it.

\section{11. Totally unimodular circuit
sections}\label{totally-unimodular-circuit-sections}

A different solver has no frontier-width hypothesis. Let
\(A\in\mathbb Z^{s\times m}\) be a known totally unimodular matrix,
meaning every square minor is \(0,1\), or \(-1\). Let \(J_*\) be a
lattice with an already solved shortest-word problem, and let \(v_*\)
have its minimum grade \(\mu_*\). Give the section \[
 \mathcal S=\{z\in J_*^m:Az=0\},\qquad
 q(z)=\sum_i w_iq_{J_*}(z_i),\qquad w_i\in\mathbb Q_{>0}
 \tag{34.44}
\] the indicated track weights. Assume the kernel is nonzero.

A circuit is an inclusion-minimal dependent set of columns of \(A\).
Then \[
                   \mu(\mathcal S)=
                   \mu_*\min_{\text{circuits }C}\sum_{i\in C}w_i.
 \tag{34.45}
\] For a lower bound, apply a nonzero ordinary coordinate reading to a
nonzero section word. Its support is dependent and contains a circuit.
Every occupied track costs at least \(w_i\mu_*\).

Conversely, a circuit of \(\ell\) columns has rank \(\ell-1\). Choose
\(\ell-1\) independent rows on these columns. Its cofactor dependence
has entries in \(\{0,1,-1\}\) by total unimodularity, and minimality
makes every entry nonzero. This includes a single zero column, with its
one-coordinate relation. Multiplying this signed relation by \(v_*\)
attains the circuit cost.

There is a polynomial algorithm for the cheapest circuit. For each
column \(i\), solve \[
                  \min\sum_j w_j|t_j|,
                  \qquad At=0,\quad t_i=1,
 \tag{34.46}
\] discarding infeasible pins. Split \(t=t^+-t^-\) into nonnegative
variables. Appending the coordinate unit row preserves total
unimodularity, as does duplicating columns with their negatives. The
right-hand side is integral, so an optimal vertex is integral. Positive
weights give bounded sublevel sets and exclude simultaneous positive
parts at an optimum.

An integral optimum has objective at least the weight of a circuit in
its support, since every nonzero integer coordinate has magnitude at
least one. A cheapest signed circuit, oriented at any of its columns, is
feasible for one pin and attains its weight. The minimum over pins is
therefore exactly the cheapest circuit weight.

Delete columns from the winning support while dependence remains,
compute the resulting signed circuit relation, and multiply by \(v_*\).
This gives an actual shortest section word. All work beyond solving
\(J_*\) is polynomial in the matrix size and rational bit lengths,
including large binary weights.

Total unimodularity is the structural hypothesis, not an inferred
property of arbitrary compiler rows. For a concrete class, an oriented
graph-incidence matrix certifies it immediately. Taking \(J_*=R\), whose
coefficient roots are known shortest words, solves these graph-cycle
sections directly. This is one precise composability theorem, not a
theorem for arbitrary cyclotomic convolution constraints.

\section{12. Original costs and the remaining
search}\label{original-costs-and-the-remaining-search}

The compact compiler acquires every ideal, generator, retraction, Gram,
shear coefficient, one defining row, and inverse before a minimum is
known. Its number of tracks is \(r+1\), and its scale search and
grade-gap precision have polynomial original-bit cost. Every returned
section minimizer is therefore a certified original minimum.

The elementary exact padding preserves all grades and ties but may use
polynomially many height-dependent tracks. The previously proved exact
\(6r\) construction is available when its separate field-square
machinery is invoked. Neither route turns ambient coordinate
minimization into section minimization.

The subfield, frontier, and TU-circuit solvers each require an explicit
structural or measured condition. No theorem here makes arbitrary
compiler outputs satisfy those conditions. A uniform forward optimizer
for the single homogeneous cyclotomic equation in (34.4), within the
original conductor and original-bit budget, remains the missing
operation.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#19j-tensor-search-with-a-checkable-original-metric-certificate}{Chapter
47, Section 19J} adds an original-coordinate search for dense score
tensors of rank at most two across every split, and a separately proved
extension for genuine fixed CP rank. Its joint Gram certificate can
verify that completed searches cover every cheaper original word,
including by combining charts that each miss a shortest word. These are
measured search and certification results; they do not assert that every
compiler output has a passing chart.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md\#19k-connected-supports-acquired-banks-and-an-original-grade-cutoff}{Chapter
47, Sections 19K--19M} also prices connected-support searches, physical
split compatibility and complete logarithmic-radius balls from hidden
integral embeddings. The last theorem requires a fixed determinant-scale
ratio to the embedding's lower metric bound; the universal section
construction alone does not provide that ratio.

\subsection{Source and dependency
record}\label{source-and-dependency-record}

The full compact source is
\href{https://github.com/sashakolpakov/hooiwagen/blob/9039bae4f30846b963c3b53c574e8389e795246a/research-audits/dyadic-single-row/UNIVERSAL_CYCLOTOMIC_CUBE_SECTIONS_AND_THE_COST_OF_SHORTEST_WORD_SEARCH.md}{UNIVERSAL\_\allowbreak{}CYCLOTOMIC\_\allowbreak{}CUBE\_\allowbreak{}SECTIONS\_\allowbreak{}AND\_\allowbreak{}THE\_\allowbreak{}COST\_\allowbreak{}OF\_\allowbreak{}SHORTEST\_\allowbreak{}WORD\_\allowbreak{}SEARCH.md},
SHA256 720f2739\allowbreak{}aff2dfd7\allowbreak{}930501b2\allowbreak{}4f42b134\allowbreak{}b94cd512\allowbreak{}5ec4928e\allowbreak{}8dd0af6f\allowbreak{}4de02996.
The linked research checkpoint contains the exact frozen source used in
the review. The elementary exact padding source has SHA256
d4c7c284\allowbreak{}219e55b2\allowbreak{}9b6b6dd9\allowbreak{}68def535\allowbreak{}f59488e0\allowbreak{}aed8063e\allowbreak{}e5d8123a\allowbreak{}ad9692d6. Both
were fully read.

The original-coordinate flag antecedent is
\emph{MARKED\_\allowbreak{}PSEUDOBASES\_\allowbreak{}AND\_\allowbreak{}FIXED\_\allowbreak{}RANK\_\allowbreak{}PRIMITIVE\_\allowbreak{}CHARACTER\_\allowbreak{}BANKS.md},
SHA256 7402fdf7\allowbreak{}d864b58f\allowbreak{}8753904b\allowbreak{}e881a1a2\allowbreak{}8f43c4d6\allowbreak{}c31f4480\allowbreak{}ae7e09db\allowbreak{}5856b68f;
its operative pseudobasis and height proof were read. The two-generator
section is supplied explicitly in (34.11)--(34.13).

The exact fixed-rank predecessor is
\emph{SATURATED\_\allowbreak{}COEFFICIENT\_\allowbreak{}EMBEDDING.md}, SHA256
33d66684\allowbreak{}898452e6\allowbreak{}f2c811f1\allowbreak{}1fd81452\allowbreak{}b3cb80a9\allowbreak{}57f9bc74\allowbreak{}df74ddbe\allowbreak{}db090900,
available at the linked public revision. Its full source was read for
attribution; its deeper field-square normalization remains an imported
result. The circuit antecedent is
\emph{REGULAR\_\allowbreak{}KERNEL\_\allowbreak{}WINDOW\_\allowbreak{}PRICE.md}, SHA256
6ac06600\allowbreak{}bd6412a8\allowbreak{}ec76451b\allowbreak{}a1253702\allowbreak{}d179cba8\allowbreak{}3e3f4dd1\allowbreak{}77e17624\allowbreak{}7283a2d9; the
circuit proof needed here is reproduced in Section 11.

Ordinary integer normal forms, rational linear programming, and the
cited single-exponential ordinary SVP theorem are the standard
algorithmic primitives used by the section solvers. No mathematical
programs, numerical experiments, tests, or builds were executed in
preparing this working chapter.

\chapter{35. Module Gaussian Preparation and Independent Short
Vectors}\label{module-gaussian-preparation-and-independent-short-vectors}

Working Chapter 35, 10 December 2026.

The exact canonical-filtration algorithm can be used as a decoder inside
a finite Fourier circuit. This produces a broad discrete Gaussian on an
arbitrary written marked module. Repeated samples then give independent
short vectors. The purpose of this chapter is to prove this dependency,
including the decoder, the distribution bounds, the bounded circuits and
the original-height cost. We do not take module Gaussian preparation or
primary Theorem B(b) as an additional oracle.

Our constants are deliberately loose. We obtain the successive-minima
approximation factor \(\Phi_D=2000D\) in ordinary dimension \(D\). This
is enough for the polynomial numerical reading cap in Chapter 33. It
does not put noticeable mass on an exact first shell, and it is not an
exact shortest-vector algorithm.

\section{1. The two already proved
interfaces}\label{the-two-already-proved-interfaces}

Let \(R=\mathbb Z[\zeta]\), where \(\zeta\) is a primitive \(2n\)-th
root and \(n\) is a power of two. A written marked lattice \(M\) has an
ordinary integer basis, a positive rational Gram \(b\), and an integral
isometry \(J\) representing multiplication by \(\zeta\). Its native rank
is \(k\) and its ordinary dimension is \(D=nk\). The dual \(M^*\) is the
Euclidean dual for \(b\). It is again marked: an isometry preserving
\(M\) also preserves \(M^*\). Rational Gram inversion supplies its
actual basis and metric.

We use two earlier results, with their proved algorithms.

\begin{itemize}
\item
  \href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
  31} computes the exact canonical filtration of any such input, or
  returns recognized failure with probability at most one half. Every
  completed chain has a deterministic certificate. On native rank \(h\)
  and ring degree \(n\) its bounded cost is

  \[
  Q(n,h)\,\beta^C,\qquad Q(n,h)=2^{O(h^4\log^2(2n)+h^8)}.
  \tag{1}
  \]

  The exponent \(C\) is absolute. Repeated fresh attempts reduce failure
  to \(2^{-t}\) at \(t\) times this cost. The output terms have
  polynomial original-height bases; the larger certificates are included
  in (1).
\item
  \href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{Chapter
  6, Sections 1--3} proves a finite Fourier theorem for every rational
  Euclidean lattice \(\Lambda\), with no integrality assumption on its
  Gram. Its input includes a rational center \(c\) and a bounded decoder
  circuit on the cosets of \(\Lambda\) in a fine grid \(q^{-1}\Lambda\).
  Let \(P(z)\) be the probability that the decoder returns the exact
  residual \(z\) from its coset. In the metric used by that theorem put

  \[
  \begin{aligned}
  \delta_C&=\mathbb E_{z\sim D_{q^{-1}\Lambda,1/2}}\bigl[1-P(z)\bigr],\\
  \delta_\Lambda&=\rho_1(\Lambda\setminus\{0\}).
  \end{aligned}
  \]

  If \(\delta_C\leq 1/2\) and \(\delta_{\Lambda}\leq 1/3\), the finite
  circuit prepares the width-one Gaussian amplitude state on the metric
  dual within vector error

  \[
  \sqrt{2\delta_C+3\delta_\Lambda}+\epsilon/2.
  \tag{2}
  \]

  The residual register and every decoder ancilla are included in this
  bound. The circuit uses the deferred-measurement decoder, its inverse,
  and polynomial additional work. Its power-of-two grid \(q\) has
  polynomial binary length; no \(q^D\)-element table is formed.
\end{itemize}

For clarity, the vector norm in (2) is the Hilbert-space norm of two
normalized amplitude states. It bounds the statistical distance of their
measured outputs. The theorem is a construction, not an assumption about
an unknown Gaussian normalizer: it prepares a fine-grid Gaussian,
applies a center phase, computes the coset, subtracts the decoder
output, uncomputes the decoder, applies the finite Fourier transform and
performs exact centered dual-coordinate reduction. Chapter 6 proves the
complete residual and alias estimates for those operations.

The canonical algorithm in (1) ultimately uses the ordinary
integral-lattice sampler proved in the early chapters. It does not use
the module sampler developed here. Thus applying (1) inside (2)
introduces no circular sampling dependency.

\section{2. Determinants and canonical
prefixes}\label{determinants-and-canonical-prefixes}

Here \(\det A\) means the Euclidean covolume of a lattice \(A\), so
\(\det A\) is the square root of its Gram determinant. For positive
ordinary rank \(d\) define

\[
\operatorname{nd}(A)=(\det A)^{1/d}.
\]

These are length scales, not squared scales. A saturated sublattice is
the intersection of its real span with its ambient lattice. Quotients
have their orthogonal projection metrics.

Write the canonical filtration of \(M\) as

\[
\begin{gathered}
0=M_0<M_1<\cdots<M_l=M,\\
\alpha_i=\operatorname{nd}(M_i/M_{i-1}),\qquad \alpha_1<\cdots<\alpha_l.
\end{gathered}
\tag{3}
\]

The chain is the ordinary canonical chain, and all its terms are
\(R\)-submodules. Indeed the ordinary chain is unique and hence
invariant under every isometry, in particular \(J\). Chapter 31 proves
this identification while implementing the computation over the real
subfield. If its real-field interface is used, native rank \(h\) becomes
at most \(2h\); its returned unique chain is \(J\)-stable. Thus (1),
with an enlarged absolute constant, applies to the native ranks used
below.

We recall the required consequences and explain the determinant
arguments. Semistability at scale \(\alpha\) means that every nonzero
sublattice has normalized determinant at least \(\alpha\). Consequently

\[
\begin{aligned}
\operatorname{nd}_{\min}(M)&=\alpha_1,\\
\operatorname{nd}(A)&\geq\alpha_1\qquad\text{for every nonzero }A\subseteq M.
\end{aligned}
\tag{4}
\]

For \(t>0\) let \(M_{\leq t}\) be the last term whose quotient scales
are at most \(t\), or zero if there is none. Product of quotient
covolumes gives

\[
\det M_{\leq t}\leq t^{\operatorname{rk}_{\mathbb Z} M_{\leq t}}.
\tag{5}
\]

Every vector \(v\in M\) of length at most \(t\) belongs to this prefix.
Otherwise its nonzero projection into the remaining quotient would
generate a rank-one ordinary lattice of normalized determinant at most
\(t\), contradicting that quotient's least scale greater than \(t\).
This also proves

\[
\operatorname{nd}_j(M)\leq\lambda_j(M),
\tag{6}
\]

where \(\operatorname{nd}_j\) repeats \(\alpha_i\) for
\(\operatorname{rk}M_{i-1}<j\leq\operatorname{rk}M_i\), and
\(\lambda_j\) is the ordinary \(j\)-th successive minimum: \(j\)
independent vectors of length at most \(\lambda_j\) must lie in a prefix
of rank at least \(j\).

Duality reverses the chain and inverts its quotient scales. To check the
semistable step, every orthogonal lattice quotient \(Q/A\) by a
saturated \(A\) of a semistable \(Q\) at scale \(\alpha\) has normalized
determinant at most \(\alpha\), by \(\det Q=\det A\,\det(Q/A)\). A
saturated sublattice of \(Q^*\) is dual to such a quotient, so its
normalized determinant is at least \(\alpha^{-1}\). Thus \(Q^*\) is
semistable at scale \(\alpha^{-1}\), proving the assertion by
uniqueness. Define

\[
\eta_{\det}(M)=\frac{1}{\operatorname{nd}_{\min}(M^*)}=\alpha_l.
\tag{7}
\]

In particular \(\eta_{\det}(M_i)=\alpha_i\). These identities use the
actual quotient metric. Replacing a quotient by an arbitrary coordinate
complement would not preserve them.

All comparisons needed by the algorithms are exact. If \(A\) has rank
\(d\), then \(\operatorname{nd}(A)^{2d}=\det\operatorname{Gram}(A)\) is
rational. Prefix cutoff tests against \(t\) with \(t^2\) rational are
rational determinant-power comparisons. Constant-relative rational
approximations to any \(\alpha_i^2\) are also computed in polynomial
time by binary root comparisons. No minimum slope separation is assumed.

\section{3. One canonical query gives a half-scale
decoder}\label{one-canonical-query-gives-a-half-scale-decoder}

Let \(\Lambda\) have native rank \(h\), and let \(t\) be a rational
point in its span. Fix \(\rho>0\) with \(\rho^2\) rational. Form the
actual marked lattice

\[
\begin{aligned}
X&=(\Lambda,0)+R(t,1),\\
\lVert(y,a)\rVert_X^2&=\lVert y\rVert^2+\rho^2 q_0(a),
\end{aligned}
\tag{8}
\]

where \(q_0\) on \(R\) is the Euclidean coefficient norm. Its mark acts
simultaneously on both coordinates. An ordinary basis consists of the
supplied basis of \(\Lambda\) together with \(J^j(t,1)\), \(0\leq j<n\).
Its native rank is \(h+1\), and its rational Gram has polynomial height
in the written input.

The last-coordinate map \(z\colon X\to R\) has kernel \(\Lambda\). Its
orthogonal quotient is \(\rho R\), of normalized determinant \(\rho\).
Every \(x\in \Lambda\) with \(\lVert t-x\rVert\leq\rho\) gives

\[
(t-x,1)\in X,\qquad \lVert(t-x,1)\rVert\leq\sqrt{2}\,\rho.
\tag{9}
\]

Compute the full canonical prefix \(F=X_{\leq\sqrt{2}\rho}\). By Section
2 it contains every vector (9). Use exact integer linear algebra to test
whether \(1\) belongs to \(z(F)\).

If it does not, return the empty list. If it does, compute
\(D_{\ker}=F\cap\Lambda\). When \(D_{\ker}=0\), \(z\) is injective on
\(F\) and there is a unique \((y,1)\) in \(F\). Return \(t-y\) if
\(\lVert y\rVert\leq\rho\), and the empty list otherwise. These
membership, preimage and intersection computations are integer
normal-form computations in the actual bases.

Suppose instead \(D_{\ker}\) has positive native rank \(j\). The image
of \(F\) in \(\rho R\) has finite index and covolume at least
\(\rho^n\). Determinant additivity and contraction under projection give

\[
\det F\geq\det(D_{\ker})\,\rho^n.
\]

On the other hand \(\operatorname{rk}_R F=j+1\) and (5) gives
\(\det F\leq(\sqrt{2}\rho)^{(j+1)n}\). Hence

\[
\begin{aligned}
\operatorname{nd}(D_{\ker})^j&\leq 2^{(j+1)/2}\rho^j,\\
\operatorname{nd}(D_{\ker})&\leq2\rho.
\end{aligned}
\tag{10}
\]

The last inequality uses \((j+1)/(2j)\leq1\). Thus this case cannot
occur if

\[
2\rho<\operatorname{nd}_{\min}(\Lambda).
\tag{11}
\]

Under (11) the algorithm returns exactly all points within the closed
radius \(\rho\), and there is at most one. Uniqueness follows also from
\(\lambda_1(\Lambda)\geq \operatorname{nd}_{\min}(\Lambda)>2\rho\). On
unrestricted inputs the \(D_{\ker}\) branch can instead return that
explicit nonzero lattice satisfying (10); it must not silently assert
that a ball is empty.

\textbf{Lemma 1 (bounded canonical decoder).} Under (11), the decoder
returns the unique radius-\(\rho\) point or the empty list, or
recognized failure inherited from its one canonical query. Its cost is
\(Q(n,h+1)\) times a fixed polynomial in its input height. After a
prescribed number of retries its failure probability is correspondingly
reduced, while every completed output remains correct.

The cutoff in this construction has square \(2\rho^2\), so it is decided
exactly. The output is the actual lattice point, not only its field
line. No subfield descent or residual enumeration is needed when the
kernel is zero. This is the \(J=1\) case of primary Construction 11.13,
with its determinant proof included.

\section{4. A uniform Gaussian tail from Poisson
summation}\label{a-uniform-gaussian-tail-from-poisson-summation}

Put \(\rho_s(x)=\exp(-\pi\lVert x\rVert^2/s^2)\), and let \(D_{L,s}\)
denote the centered normalized discrete Gaussian on an arbitrary
Euclidean lattice \(L\) of ordinary rank \(D\). Poisson summation gives

\[
\begin{aligned}
\frac{\rho_{\sqrt{2}s}(L)}{\rho_s(L)} &=2^{D/2}\frac{\rho_{1/(\sqrt{2}s)}(L^*)}{\rho_{1/s}(L^*)}\\
&\leq 2^{D/2}.
\end{aligned}
\tag{12}
\]

Multiplying the Gaussian weight by
\(\exp\bigl(\pi\lVert x\rVert^2/(2s^2)\bigr)\) changes its width to
\(\sqrt{2}s\). Markov's inequality therefore proves, for every
\(R\geq 0\),

\[
\Pr_{x\sim D_{L,s}}\bigl[\lVert x\rVert\geq R\bigr]\leq 2^{D/2}\exp\!\left(-\frac{\pi R^2}{2s^2}\right).
\tag{13}
\]

This bound is uniform in the mesh, determinant and basis of \(L\). In
particular it applies to a very fine grid \(q^{-1}L\) without a factor
equal to its number of cosets.

There is also a direct nonzero-mass estimate. If \(a\leq \lambda_1(L)\)
and

\[
p_a=2^{D/2}\exp(-\pi s^2a^2/2)<1,
\]

then for \(u=\rho_{1/s}(L\setminus\{0\})\), equation (13) gives
\(u/(1+u)\leq p_a\), and consequently

\[
\rho_{1/s}(L\setminus\{0\})\leq\frac{p_a}{1-p_a}.
\tag{14}
\]

The same proof applies to \(L/2\), whose first minimum is half that of
\(L\). These elementary inequalities will control the fine-grid decoder
error, the Fourier alias mass and the distribution modulo twice the
original lattice. No counting of lattice points by numerical coordinate
boxes is used.

\section{5. Preparing a module Gaussian with an explicit
width}\label{preparing-a-module-gaussian-with-an-explicit-width}

Supply a marked \(M\), a rational center \(c\) in its span, and rational
\(0<\epsilon\leq 1/2\). Let \(\lambda\geq \eta_{\det}(M)\). The bound
\(\lambda\) may be represented by an integer \(a\geq 1\) in unary and a
positive rational \(\lambda^{2a}\). Let \(s>0\) have rational square and
satisfy

\[
\ell=\left\lceil\log_2(1/\epsilon)\right\rceil,\qquad s\geq 100\sqrt{D+\ell}\,\lambda.
\tag{15}
\]

All comparisons or constant-relative choices of these powers use
rational arithmetic. For example one can choose a rational squared
decoder radius with

\[
\frac{1}{8\lambda}\leq\rho\leq\frac{1}{4\lambda}.
\tag{16}
\]

Set \(\Lambda=M^*\), with its original dual metric \(b\). By (7),
\(\operatorname{nd}_{\min}(\Lambda)\geq 1/\lambda\). Thus (16) gives
\(2\rho<\operatorname{nd}_{\min}(\Lambda)\), uniformly for every
rational target in the decoder.

Use Lemma 1 on each fine-grid coset of \(\Lambda\), returning its short
residual \(z\) rather than the nearby lattice point. Execute enough
fresh bounded canonical attempts that failure is at most

\[
\delta_{\mathrm{dec}}=\frac{\epsilon^2}{64}
\tag{17}
\]

on every individual target. If all attempts fail, output \texttt{none}.
Empty balls also yield \texttt{none}. A successful near-target answer is
unique, and for every residual \(z\) with \(\lVert z\rVert\leq\rho\) the
probability \(P(z)\) of returning exactly \(z\) is at least
\(1-\delta_{\mathrm{dec}}\).

Apply the finite Fourier theorem in the rational metric \(S=s^2 b\) on
\(\Lambda\), with center \(s^{-2}c\). The fine-grid distribution
entering \(\delta_C\) is, in the original \(b\) metric,
\(D_{q^{-1}\Lambda,1/(2s)}\). Equation (13) and
\(\rho\geq 1/(8\lambda)\) give

\[
\begin{aligned}
\Pr\bigl[\lVert z\rVert>\rho\bigr]&\leq 2^{D/2}\exp(-2\pi s^2\rho^2)\\
&\leq 2^{D/2}\exp\!\left(-\frac{\pi s^2}{32\lambda^2}\right)\\
&\leq\epsilon^2/256.
\end{aligned}
\tag{18}
\]

Here and below the constants have substantial slack. To verify them
without numerical evaluation, use \(\pi>3\) and \(\exp(1)>2\) in (15).
The displayed exponential bound is smaller than \(2^{-10(D+\ell)}\),
which is at most \(2^{-2\ell-8}\leq\epsilon^2/256\). The latter
comparison uses \(D\geq 1\), \(\ell\geq 1\) and
\(\epsilon\geq 2^{-\ell}\).

Apply (14) to \(\Lambda\), with \(a=1/\lambda\). The same slack gives

\[
\delta_\Lambda=\rho_{1/s}(\Lambda\setminus\{0\})\leq\epsilon^2/256.
\tag{19}
\]

Consequently

\[
\begin{aligned}
\delta_C&\leq\epsilon^2/64+\epsilon^2/256,\\
2\delta_C+3\delta_\Lambda&\leq 13\epsilon^2/256<\epsilon^2/4.
\end{aligned}
\tag{20}
\]

The hypotheses of (2) hold. Giving its finite implementation tolerance
\(\epsilon\) yields total vector error at most \(\epsilon\).

There is an exact metric transport to identify the output. The
\(S\)-dual of \(\Lambda=M^*\) is \(s^{-2}M\). Under multiplication by
\(s^2\) its width-one Gaussian with center \(s^{-2}c\) becomes
\(D_{M,s,c}\), since

\[
S(y-s^{-2}c,y-s^{-2}c)=s^{-2}\lVert s^2y-c\rVert^2.
\tag{21}
\]

The integer dual-coordinate labels are unchanged by this transport:
\(S(s^{-2}x,e_i)=b(x,e_i)\). Thus no approximate rescaling of a measured
vector is needed.

\textbf{Theorem 2 (finite module Gaussian preparation).} Under (15), a
bounded quantum circuit prepares the Gaussian amplitude state for
\(D_{M,s,c}\), with zero ancillary reference state, within vector error
\(\epsilon\). Its measured lattice output has statistical error at most
\(\epsilon\). Its cost and circuit-description construction are

\[
Q(n,k+1)\,\operatorname{poly}\bigl(\beta,\log(1/\epsilon)\bigr),
\tag{22}
\]

with a fixed exponent, where \(\beta\) includes \(M,c,s^2,a\) and
\(\lambda^{2a}\). The output coordinates have polynomial binary length
in this written input and \(\log(1/\epsilon)\).

This is an approximate state-preparation theorem. It does not certify
that a measured sample has an ideal Gaussian probability, and it need
not return a certificate or a failure flag. Later exact norm and rank
checks provide the zero-error independent-vector interface.

\section{6. Uniform clocks, coherent work and
heights}\label{uniform-clocks-coherent-work-and-heights}

We spell out the circuit point because the decoder itself is quantum. On
the finite input range, every target has coordinates of the form
\(j_i/q\) with \(0\leq j_i<q\) in a fixed \(\Lambda\) basis. Chapter 6
chooses \(\log q\) polynomial in the total rational metric, center and
accuracy height. Hence every target and every embedding lattice (8) has
polynomial original height, uniformly over all targets in the
superposition.

Each canonical attempt is clocked as in Chapter 31. Its verifier rejects
incorrect chains. Defer each measurement by retaining its outcome and
using that register as the control for subsequent bounded operations.
Reversible classical control and a fixed maximal clock give a single
finite circuit for all these targets. A stopped attempt outputs
\texttt{failure}; the selection of the first completed certified answer
is also a bounded reversible computation. All records remain in scratch.

This deferred circuit is the \(C^{\circ}\) in the finite Fourier
theorem. That theorem uses its inverse after subtraction and proves (2)
for its actual probabilities \(P(z)\), even when its work registers and
certificates depend on the target and on internal outcomes. A clean
deterministic successful decoder is not assumed. Nor is any successful
branch postselected. If a clean canonical-answer oracle is wanted for
another composition, Chapter 32's unique-output copy-and-uncompute
construction applies; it is not needed to strengthen the \(P(z)\)
contract here.

The decoder output register has a uniform polynomial-height bound. On a
successful answer its residual norm is at most \(\rho\). In the fixed
rational basis, the smallest Gram eigenvalue is at least
\(2^{-\operatorname{poly}(\beta)}\); \(\rho\), the fine-grid denominator
and the basis heights have polynomial binary length. Thus every output
coordinate has polynomially many bits. A failed or empty answer has a
fixed short encoding. Chapter 6 chooses its finite Gaussian coordinate
cutoff, phase accuracy, binary Fourier rotations and subtraction range
from these bounds, avoiding unintended wraparound.

There are \(O\bigl(\log(1/\epsilon)\bigr)\) canonical retries per
target, but they are circuit blocks, not a numerical enumeration of
targets. Reversible simulation can raise a bounded clock to a fixed
polynomial power; replacing \(Q\) by such a power preserves the form (1)
and leaves a fixed original-height exponent. Gate-approximation errors
are allocated across the finite circuit with logarithmic accuracy cost.
Exact inverses mean inverses of the actual compiled unitary gates, so
the uncomputation uses the same finite implementation.

The lattice \(\Lambda\), its rational scale \(S\), its fine-grid cosets
and all target embeddings are formed directly from the original written
data. There is no sequence in which a new height bound is repeatedly
exponentiated in the preceding bound. The bound (22) follows from the
uniform polynomial source heights, Chapter 31's fixed-height clock, and
Chapter 6's proved finite preparation and Fourier estimates.

\section{7. A broad Gaussian leaves every proper
span}\label{a-broad-gaussian-leaves-every-proper-span}

We now use centered samples and constant accuracy \(\epsilon_0=1/64\).
Suppose (15) holds for this accuracy. Write \(\Lambda=M^*\) and put

\[
\xi=\rho_{1/s}\bigl((1/2)\Lambda\setminus\{0\}\bigr).
\]

Equation (14), using
\(\lambda_1\bigl((1/2)\Lambda\bigr)\geq1/(2\lambda)\), implies
\(\xi<1/8\). More explicitly its exponent is \(-\pi s^2/(8\lambda^2)\),
which is even smaller than the exponent in (18).

Poisson summation on \(2M\) gives, for each \(c\in M/2M\),

\[
\rho_s(c+2M)=\frac{s^D}{2^D\det M}(1+e_c),\qquad |e_c|\leq\xi.
\tag{23}
\]

Poisson on \(M\) gives \(\rho_s(M)\geq s^D/\det M\). Thus every residue
class modulo \(2M\) has probability at most \(2^{-D}(1+\xi)\). This
estimate uses the whole dual \((1/2)\Lambda\), rather than only the
primitive dual vectors.

Let \(E\) be a proper real subspace. The lattice \(A=M\cap E\) is
primitive in \(M\). If its rank is \(h<D\), then \(A\cap 2M=2A\), so its
image in \(M/2M\) has exactly \(2^h\) elements. Since every point of
\(A\) lies in one of those classes, (23) proves

\[
\Pr_{y\sim D_{M,s}}[y\in E]\leq 2^{h-D}(1+\xi)\leq 9/16<3/4.
\tag{24}
\]

This applies to a span chosen adaptively from earlier samples, because
for each fixed earlier history it is an ordinary proper subspace and the
next sample uses fresh registers.

The same Gaussian also has a simple length bound. At \(R=2\sqrt{D}s\),
equation (13) gives

\[
\Pr\bigl[\lVert y\rVert>2\sqrt{D}\,s\bigr]\leq 2^{D/2}\exp(-2\pi D)<1/64.
\tag{25}
\]

For the final strict inequality, use \(\pi>3\), \(\sqrt{2}<2\) and
\(\exp(1)>5/2\). Already at \(D=1\) the bound is below
\(2(2/5)^6<1/64\), and it decreases with \(D\). A measured Theorem 2
sample differs in statistical distance by at most \(1/64\), so its
probability of simultaneously leaving \(E\) and satisfying the norm
bound is at least

\[
1-3/4-1/64-1/64=7/32>1/8.
\tag{26}
\]

Only a constant probability is required. The factor \(s\) is still a
broad Gaussian width; this estimate says nothing about the first shell.

\section{8. Independent vectors at the last canonical
scale}\label{independent-vectors-at-the-last-canonical-scale}

Let \(\lambda\geq \eta_{\det}(M)\) have rational square, and set

\[
s^2=10000(D+6)\lambda^2,\qquad \tau^2=4Ds^2.
\tag{27}
\]

Both are rational. Theorem 2 applies with \(\epsilon_0=1/64\). Begin
with the zero \(K\)-span, where \(K=\mathbb Q(\zeta)\). For each sample,
first check its original membership and exact squared norm
\(\leq \tau^2\). Keep it only if it is \(K\)-independent of the samples
already kept. Field elimination, or rational elimination on all \(n\)
rotations, decides this exactly.

Stop after \(k\) accepted samples. Return those samples and their \(n\)
rotations. Their \(D\) vectors are ordinarily independent because
\(1,\zeta,\ldots,\zeta^{n-1}\) are a \(\mathbb Q\)-basis of \(K\); their
norms are unchanged by rotation. Signal \texttt{failure} if \(k\)
accepted samples have not appeared after \(16k\) trials.

While the \(K\)-span is proper it is a proper real subspace, so (26)
gives conditional progress probability at least \(1/8\). The expected
number of trials needed for \(k\) increases is at most \(8k\): for each
increase the conditional waiting-time tail is at most \((7/8)^j\).
Markov's inequality therefore bounds the probability of needing more
than \(16k\) trials by one half. This proof requires no independence
between the adaptively selected spans.

Every returned vector is an exact original lattice word, and its norm
and independence have been checked. Thus this is a bounded zero-error
computation with recognized failure, even though its sampler is
approximate. The final norm bound is

\[
\lVert y_j\rVert\leq\tau=200\sqrt{D(D+6)}\,\lambda\leq600D\lambda.
\tag{28}
\]

Here \(D+6\leq 7D\) and \(\sqrt{7}<3\). If \(\lambda\) is chosen in
\([\eta_{\det}(M),2\eta_{\det}(M)]\) with rational square, the upper
bound becomes \(1200D \eta_{\det}(M)\). Such a choice has polynomial
encoding and is computable from the last certified slope by exact binary
comparisons.

The number \(16k\) counts samples, not all lower-level elementary gates.
Every sample includes the cost (22), with its canonical query of native
rank \(k+1\). The total time and qubit budget remain
\(Q(n,k+1)\operatorname{poly}(\beta)\) after enlarging absolute
constants. No list of short vectors or lattice cosets is stored or
enumerated.

\section{9. The complete successive-minima
algorithm}\label{the-complete-successive-minima-algorithm}

Fix a rational failure bound \(0<\delta\leq 1/2\) and compute the
certified chain (3). There are at most \(k\) nonzero terms, since their
ranks over \(R\) strictly increase. For each \(M_i\), use its actual
original metric and choose \(\lambda_i\) with rational square such that

\[
\alpha_i\leq\lambda_i\leq2\alpha_i.
\]

Section 8, applied in ordinary dimension
\(D_i=\operatorname{rk}_{\mathbb Z}M_i\), returns a full-rank set
\(Y_i\) of vectors in \(M_i\) of length at most \(1200D_i \alpha_i\), or
recognized failure. On each term retry the bounded procedure enough
times that all term computations and the initial filtration succeed with
the desired total probability. For failure bound \(\delta\),
\(O\bigl(\log((k+1)/\delta)\bigr)\) repetitions per component suffice.
All completed component outputs are sound.

For \(i=1,\ldots,l\), extend the ordinary rational span of the
previously selected vectors, which is \(M_{i-1}\otimes\mathbb Q\), using
vectors of \(Y_i\) until it equals \(M_i\otimes\mathbb Q\). This is
exact rational elimination. Label the newly selected vectors \(y_j\) for
\(\operatorname{rk}_{\mathbb Z}M_{i-1}<j\leq\operatorname{rk}_{\mathbb Z}M_i\).
Their norms satisfy

\[
\begin{aligned}
\lVert y_j\rVert&\leq1200D\alpha_i\\
&\leq\Phi_D\operatorname{nd}_j(M)\leq\Phi_D\lambda_j(M),\\
\Phi_D&=2000D.
\end{aligned}
\tag{29}
\]

The extra constant slack is intentional. There is no need to optimize
the primary's asymptotic constant to obtain a polynomial coefficient
cap.

\textbf{Theorem 3 (independent short vectors from the written marked
Gram).} For every marked \(M\) of native rank \(k\), ring degree \(n\)
and ordinary dimension \(D=nk\), a bounded quantum algorithm returns
\(D\) ordinarily independent vectors satisfying (29), or recognized
failure with probability at most \(\delta\). Its cost is

\[
2^{O((k+1)^4\log^2(2n)+(k+1)^8)}\,\operatorname{poly}\bigl(\beta,\log(1/\delta)\bigr),
\tag{30}
\]

with an absolute exponent on the original data. In particular fixed
\(k\) gives strict \(2^{O_k(\log^2(2n))}\operatorname{poly}(\beta)\).
Repeating the \(\delta=1/2\) version until it succeeds has at most two
expected runs.

The same algorithm applies to \(M^*\) from rational inversion of the
original Gram. A primal first-index output gives an incumbent \(U\) with
\(\mu(M)\leq U\leq \Phi_D^2 \mu(M)\); a full dual output gives
independent integral covectors of lengths at most
\(\Phi_D \lambda_D(M^*)\). These are precisely the two preparation
inputs used by Chapter 33. They are now constructed, not supplied by an
independent module-SIVP oracle.

\section{10. Original-height and dependency
closure}\label{original-height-and-dependency-closure}

The canonical terms \(M_i\) are saturated sublattices of the original
\(M\), represented in polynomial original height by Chapter 31. Their
quotient Gram determinants are rational of polynomial bit length.
Constant-relative \(\lambda_i^2\), the squared widths (27), and the dual
matrices have the same property. Each sample's finite coordinate bound
comes from these actual source heights and its rational norm cutoff.

There is also a direct height bound for the accepted original outputs.
Their lengths are bounded by a constant times \(D \alpha_l\), whose
logarithm is polynomial in the original Gram height. If \(B\) is the
original basis and \(G\) its Gram,
\(\lambda_{\min}(G)\geq2^{-\operatorname{poly}(\beta)}\), by determinant
and eigenvalue bounds. Hence an accepted coordinate array \(z\)
satisfies
\(\lVert z\rVert_2\leq\lVert Bz\rVert/\sqrt{\lambda_{\min}(G)}\leq 2^{\operatorname{poly}(\beta)}\).
Its binary encoding is polynomial original height. Exact rotations and
the final span tests stay within that bound.

No recursive output-height estimate is needed for the sequence of terms:
every term is recomputed in the same original basis, and every accepted
word is bounded in the same original metric. At fixed \(k\) there are
only \(O\bigl(k^2\log((k+1)/\delta)\bigr)\) sample blocks across all
repeated term calls. The source heights, the fine-grid bit lengths and
the uniform decoder clocks therefore give the fixed exponent in (30),
rather than a bound merely quasipolynomial in the total bit length.

The dependency order is worth making explicit. Early chapters prove the
ordinary integral-lattice Gaussian machinery. Chapters 28--31 use it to
construct exact canonical filtrations, including their deterministic
certificates and bounded clocks. The general finite Fourier theorem of
Chapter 6 then uses the rank-\((k+1)\) canonical decoder of Section 3 to
prepare module Gaussians. Finally Sections 7--9 turn those broad samples
into independent short vectors. At no point does the canonical algorithm
call the module sampler whose construction it is enabling.

Theorem 2 supports coherent finite composition. Its ideal output is an
amplitude state and its error is charged before measurement, including
all work registers. Theorem 3 is instead a verified sampling algorithm:
independence and norm checks may be measured, and every completed
classical output is correct. Neither statement asserts a polynomial-time
normalized preparation of a cold affine first-shell Gaussian. The only
minimum-approximation conclusion here is (29).

We can also prove the weak transference inequality needed for the
reading cap without importing a sharper transference theorem.

\textbf{Lemma 4 (weak ordinary transference).} Every ordinary rank-\(D\)
Euclidean lattice \(L\) satisfies

\[
\lambda_1(L)\lambda_D(L^*)\leq C_TD,\qquad C_T=1000.
\tag{31}
\]

\textbf{Proof.} Put \(a=\lambda_1(L)>0\) and consider the exact
mathematical Gaussian on \(L^*\) of width \(s=100\sqrt{D}/a\). This is
an existence argument; we do not need to compute \(a\) or prepare this
particular Gaussian. Apply (14) to \(L/2\). Since
\(\lambda_1(L/2)=a/2\), its nonzero Gaussian mass is at most
\(p/(1-p)\), with \(p=2^{D/2}\exp(-\pi s^2 a^2/8)\). This is less than
\(1/8\) by the same elementary bounds as Section 5. The Poisson
calculation (23)--(24), with \(M=L^*\), shows that every proper real
span has Gaussian mass at most \(9/16\). Equation (25) gives mass less
than \(1/64\) outside the ball of radius \(2\sqrt{D}s=200D/a\).
Therefore a short point outside any given proper span exists. Choose
one, enlarge the span, and repeat \(D\) times. The resulting \(D\)
independent vectors show \(\lambda_D(L^*)\leq 200D/a\), which implies
(31) with the stated slack. No sampler or shortest-vector oracle is
involved. \(\square\)

In particular the primal and dual outputs used by Chapter 33 obey
\(\nu \sqrt{U}\leq C_T D \Phi_D^2\). The corresponding coefficient cap
contains the explicit factor \(C_T^2\). This changes only an absolute
constant, not the polynomial numerical cap or any quasipolynomial
exponent.

\section{11. Sources and scope}\label{sources-and-scope-2}

This chapter gives the module-preparation argument of primary
Construction 11.13, Theorem 11.14 and Corollary 11.15, followed by
Sections 13.1--13.3, using deliberately weaker absolute constants. The
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{primary
manuscript} is pinned at formal-math commit
487d5598\allowbreak{}5d80f85f\allowbreak{}6b749248\allowbreak{}c513ec43\allowbreak{}eae38336. Its Appendix B finite Fourier
operation has already been developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{Chapter
6}, including the complete residual-register bound used here. The
Poisson and moment estimates in Section 4 are elementary consequences of
the Gaussian chapter's Poisson formula and correspond to Appendix A.2.

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{completed
canonical algorithm} supplies actual exact chains and bounded recognized
failure. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COHERENT_EQUATION_ACQUISITION_AND_FINITE_ORIGINAL_WORD_READOUT.md}{coherent-composition
chapter} explains the general canonical-output copy/uncompute
convention; our Fourier application only needs the weaker randomized
decoder probability contract already proved in Chapter 6. No unproved
module Gaussian or independent-vector oracle is used in Theorems 2--3.

Ordinary Poisson summation, exact rational and integer normal forms,
finite-gate reversible compilation and the previously proved
canonical-filtration interface are the explicit foundations. The proofs
here use no mathematical program, numerical experiment, test or build.
The separate question of acquiring a minimum-bearing local model in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MIXED_FROBENIUS_READINGS_AND_COMPLETE_ORIGINAL_WORD_RECOVERY.md}{Chapter
33} is unchanged by the broad Gaussian and approximation results.

\chapter{36. Fourier carry sampling and equations on an original
minimum}\label{fourier-carry-sampling-and-equations-on-an-original-minimum}

Working Chapter 36, 11 December 2026.

A cyclic presentation makes the value of an individual lattice word easy
to compute, but leaves a potentially enormous set of residue labels to
search. This chapter constructs a different operation. A Fourier circuit
samples several correlated modular readings. With constant probability,
those readings give a nonzero, short tag of any fixed unknown shortest
word. An exact canonical-filtration call then puts that tag in a proper
subspace of a constant-rank target lattice. A stronger, separately
checked scale permits classical LLL to replace this call.

The resulting equation is genuine as a linear equation on the tag
coordinates. It need not be a useful equation on the original lattice.
Centering a modular reading is nonlinear, and a proper target subspace
can pull back to the whole source. We prove this distinction precisely:
under a separate, stronger height condition, all the readings become
linear on a protected original cap, and in unary rank successful capture
then gives the entire source as the inverse image. The forward
construction and this linearization result have different hypotheses.

The quantum operations used here are explicit finite circuits and the
certified canonical algorithm of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31}. We use the finite-precision and recognized-failure conventions
developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{Chapter
35}. No cold Gaussian preparation or exact shortest-vector oracle is
assumed.

The subsequent
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLASSICAL_SIMULATION_OF_FOURIER_CARRY_SAMPLING.md}{Chapter
37} shows that the measured Fourier law itself admits a classical
simulation under a certified dual-separation bound. In unary rank the
existing paired scale below already suffices. That result preserves the
proofs in this chapter and provides an additional classical
implementation; it does not simulate an arbitrary coherent continuation
or supply useful original-word progress.

\section{1. The cyclic input and the forward
theorem}\label{the-cyclic-input-and-the-forward-theorem}

Let \(n\ge2\) be a power of two, put \(K=\mathbb Q(\zeta)\), where
\(\zeta\) has order \(2n\), and set \(R=\mathbb Z[\zeta]\). Its
normalized trace norm is \[
 q_0(z)=\frac1n\operatorname{Tr}_{K/\mathbb Q}(z\bar z).
\] The power basis is orthonormal. We identify \(R^r\) with the
coefficient cube \(\mathbb Z^N\), where \(N=rn\), and use its Euclidean
norm throughout the forward construction. The native rank \(r\) is
fixed.

The written data are an odd integer \(q>1\), a residue
\(t\in(\mathbb Z/q)^{\times}\) with \(t^n=-1\), and residues
\(c_1,\ldots,c_r\) which jointly generate \(\mathbb Z/q\): on integer
lifts, \(\gcd(q,c_1,\ldots,c_r)=1\). Individual amplitudes need not be
units. Choose an integral vector \(u\in\mathbb Z^N\) satisfying \[
 u_{\nu,j}\equiv c_\nu t^j\pmod q,
 \qquad 1\le\nu\le r,\quad 0\le j<n,
 \qquad \gcd(q,u_1,\ldots,u_N)=1.
 \tag{36.1}
\] The last condition is equivalent to \(u\bmod q\) having additive
order \(q\).

Consider the full lattice \[
 V=\mathbb Z^N+\mathbb Z\frac uq.
 \tag{36.2}
\] An original-word inverse may be supplied with this presentation. The
all-input compiler that provides it is discussed in Section 8.

For an integer \(z\), let \([z]_q\) be its representative in

\[
 \left[-\frac{q-1}{2},\frac{q-1}{2}\right].
\] The unique least-length representative of the label
\(k\in\mathbb Z/q\) modulo the coefficient cube is \[
 x(k)=\frac{[ku]_q}{q}.
 \tag{36.3}
\] Centering is coordinatewise. Multiplication by \(\zeta\), denoted by
\(J\), is the signed cyclic shift on each track. It preserves \(V\), and
acts on its labels by \(k\mapsto t^{-1}k\).

We require a certified bound \[
 \lambda_1(V^*)>2\sqrt N,
 \tag{36.4}
\] where \(V^*\) is the Euclidean dual and \(\lambda_1\) denotes length.
This is not an invocation of a shortest-vector oracle: Section 8 gives a
direct matrix certificate for compiler outputs. For a supplied cyclic
lattice, the certificate is part of the input hypotheses.

Put \(m=r+1\). Compute a dyadic rational \(\eta\) such that \[
 q^{-1/N}\le\eta<2q^{-1/N},
 \qquad
 \tau=64(m+1)nN\eta,
 \qquad
 B=4mnq^2\tau^2.
 \tag{36.5}
\] For example, if \(a=\lfloor\log_2q\rfloor\), take
\(\eta=2^{-\lfloor a/N\rfloor}\). No transcendental comparison is
required. The remaining gates are \[
 \tau<\frac14,
 \qquad
 B^{nm}<q^{2nm-2}.
 \tag{36.6}
\] They are exact comparisons between written rational numbers.

\textbf{Theorem 1 (a proper target section containing a nonzero first
tag).} On a cyclic input satisfying (36.1)--(36.6), a bounded quantum
algorithm constructs residues \(A_1,\ldots,A_m\), a full \(R\)-lattice
\(\mathcal M\subset R^m\), and a certified saturated canonical term
\(\mathcal S\subset\mathcal M\) of native rank at most \(r\). For each
\(w\in V\), with label \(l(w)\), define \[
 Y_s(w)=\sum_{j=0}^{n-1}[A_st^{-j}l(w)]_q\zeta^{-j},
 \qquad
 Y(w)=(Y_1(w),\ldots,Y_m(w)).
 \tag{36.7}
\] For any fixed unknown shortest nonzero word \(w\in V\), the ideal
sampling model has probability at least \(103/400\) that \[
 0\ne Y(w)\in\mathcal S,
 \qquad
 \sum_{s=1}^m q_0(Y_s(w))\le B.
 \tag{36.8}
\] With finite circuits and the bounded canonical clock, the probability
is greater than \(1/5\). Every returned filtration is correct for its
actual sampled lattice; a failed filtration attempt is recognized. At
fixed \(r\), the cost is \[
 2^{O_r(\log^2(2n))}\operatorname{poly}(\beta),
 \tag{36.9}
\] where \(\beta\) is the original written size of the cyclic data and
certificates. The exponent on \(\beta\) is fixed.

A nonzero row over \(K\) annihilating \(K\mathcal S\) is computed by
field linear algebra. Thus the output gives an explicit field equation
in the centered readings (36.7). The row is nonzero as a functional on
\(K^m\); the theorem does not say that its composition with the original
tag map is nonzero as a function on the source. Nor does the algorithm
recognize whether a sampled branch captured a first.

We prove the theorem in Sections 2--7.

\section{2. Discriminant coordinates and
carries}\label{discriminant-coordinates-and-carries}

At every prime \(p\mid q\), the residue \(t\) has order exactly \(2n\).
Its order divides \(2n\), which is a power of two, but cannot divide
\(n\), since \(t^n=-1\ne1\) in odd characteristic. Consequently
\(p\equiv1\pmod{2n}\), and \(t^2-1\) is a unit modulo \(q\).

Summing the geometric progression in each track gives \[
 \|u\|^2\equiv
 \sum_{\nu=1}^r c_\nu^2\sum_{j=0}^{n-1}t^{2j}
 =0\pmod q.
\] Hence \[
 s_0=\frac{\|u\|^2}{q}\in\mathbb Z.
 \tag{36.10}
\] Changing the integral lift of \(u\) changes \(s_0\), but not the
validity of any construction below; one lift is fixed throughout.

The Euclidean dual has the simple description \[
 V^*=\{z\in\mathbb Z^N:u\cdot z=0\pmod q\}.
 \tag{36.11}
\] Indeed, pairing integrally with \(\mathbb Z^N\) first forces \(z\) to
be integral, and pairing with \(u/q\) gives the one displayed
congruence. In particular \(V^*\subset\mathbb Z^N\subset V\).

For \(w\in V\), let \(l=l(w)\in\mathbb Z/q\) be its label and set \[
 d(w)=\frac{s_0l}{2}-u\cdot w\pmod q,
 \qquad
 \Phi(w)=(l(w),d(w)).
 \tag{36.12}
\] Division by two means multiplication by its inverse modulo the odd
integer \(q\). The dot product is integral: if \(w=lu/q+z\), then
\(u\cdot w=s_0l+u\cdot z\). Formula (36.12) is independent of the chosen
integer representative of \(l\), and is additive.

Its kernel is \(V^*\). It is also onto \((\mathbb Z/q)^2\). The first
coordinate is onto by (36.2); on the integral cube the second coordinate
is \(-u\cdot z\), which is onto by the joint gcd condition in (36.1), or
explicitly by one integer Bezout row. No individual coordinate is
required to be a unit modulo \(q\). Thus \[
 V/V^*\simeq(\mathbb Z/q)^2.
 \tag{36.13}
\] The quadratic form on this quotient is hyperbolic: \[
 \|w\|^2\equiv-\frac{2l(w)d(w)}q\pmod{\mathbb Z}.
 \tag{36.14}
\] To check the sign, use \(w=lu/q+z\), so that
\(d(w)\equiv-s_0l/2-u\cdot z\pmod q\). Substitution in the right side of
(36.14) gives \(s_0l^2/q+2l(u\cdot z)/q\), which differs from
\(\|w\|^2\) by the integer \(\|z\|^2\). Each coordinate axis of (36.13)
is isotropic; the form pairs the two axes.

The mark acts by \[
 \Phi(Jw)=(t^{-1}l(w),t d(w)).
 \tag{36.15}
\] Here is a proof that also covers nonunit labels. The second
coordinate of the induced additive map has the form
\(\alpha l+\beta d\). Preservation of (36.14), first at \((l,d)=(1,0)\),
gives \(\alpha=0\pmod q\), because \(2t^{-1}\) is a unit. Preservation
at \((1,1)\) then gives \(\beta=t\pmod q\). No cancellation of an
unknown label is used.

Define \(D(k)=d(x(k))\). If \(r_i(k)\) is the integer removed when
centering \(ku_i/q\), then \[
 D(k)=\sum_i u_i r_i(k)-\frac{s_0k}{2}\pmod q.
 \tag{36.16}
\] The label \(k\mapsto(k,D(k))\) is a graph in the discriminant group,
with one point above each first coordinate. Equation (36.16) shows why
this graph is a carry graph: the deviation from a linear expression is
the weighted sum of the ordinary centering carries. It is computable
with \(O(N)\) exact arithmetic operations on polynomial-bit integers.

\section{3. The phase state is prepared
directly}\label{the-phase-state-is-prepared-directly}

Choose \(b\in\mathbb Z/q\) uniformly. For this known classical value,
prepare \[
 |f_b\rangle=\frac1{\sqrt q}\sum_{k\in\mathbb Z/q}
       e^{2\pi i bD(k)/q}|k\rangle.
 \tag{36.17}
\] Uniform range preparation uses the known number \(q\). One may
prepare it by the usual binary-prefix probabilities, whose counts are
computed by integer arithmetic, and approximate the resulting rotations
to a prescribed accuracy. Reversible evaluation of (36.16), a phase
rotation, and uncomputation implement the displayed phases. Neither
operation needs a table of \(q\) entries.

Use the plus-sign Fourier convention \[
 F_q|k\rangle=\frac1{\sqrt q}\sum_a e^{2\pi i ak/q}|a\rangle.
\] Measurement after applying \(F_q\) has probability \[
 p_b(a)=\frac1{q^2}
       \left|\sum_k e^{2\pi i(ak+bD(k))/q}\right|^2.
 \tag{36.18}
\] Approximation of \(F_q\) for arbitrary \(q\) costs polynomially in
\(\log q\) and the requested accuracy bits; this is the finite-circuit
theorem of Cleve and Watrous cited in Section 12.

Preparing the two-register graph state and Fourier-transforming both
registers would give amplitude \[
 q^{-3/2}\sum_k e^{2\pi i(ak+bD(k))/q}.
\] The marginal law of \(b\) is uniform, by Parseval in the
\(a\)-coordinate. This identity explains the conditional distribution
(36.18), but it is not how we obtain a chosen \(b\): the direct circuit
(36.17) avoids conditioning on an event of probability \(1/q\).

For the one chosen \(b\), take \(m+1\) conditionally independent samples
\[
 a_0,a_1,\ldots,a_m\sim p_b,
 \qquad A_s=a_s-a_0\pmod q\quad(1\le s\le m).
 \tag{36.19}
\] All outcomes are retained. Sharing \(b\), rather than resampling it
independently in each draw, will cancel its contribution to a short
word's discriminant coordinate.

\section{4. Wrap probabilities give a linear tail
bound}\label{wrap-probabilities-give-a-linear-tail-bound}

Fix a centered word \(w=x(l)\), and write \(\epsilon=\|w\|_1\). The
\(i\)-th coordinate can have a smaller denominator than \(q\). Put \[
 q_i=\frac q{\gcd(u_i,q)}.
\] For uniform \(k\), the coordinate \(x_i(k)\) is uniform on the
centered grid of order \(q_i\). To see this, divide \(u_i\) and \(q\) by
their gcd; multiplication by the resulting numerator permutes the
residues modulo \(q_i\), and each residue occurs equally often as \(k\)
ranges modulo \(q\). The increment \(w_i=x_i(l)\) lies on this same
grid. Adding it crosses the centering boundary at exactly \(q_i|w_i|\)
of its grid points. Thus the wrap probability is exactly \(|w_i|\),
including the case \(q_i=1\), when both quantities are zero. A union
bound gives probability at most \(\epsilon\) that some coordinate wraps.

This elementary grid observation is why individual unit taps are
unnecessary. The weaker joint-generation condition is enough for the
entire forward theorem.

When no coordinate wraps, \(x(k+l)=x(k)+w\). Additivity of \(d\) then
gives \[
 D(k+l)-D(k)=d(w).
 \tag{36.20}
\] Expanding the square in (36.18) and summing over \(a\) proves the
characteristic-function identity \[
 \mathbb E_{a\sim p_b}e^{2\pi i al/q}
 =\frac1q\sum_k e^{2\pi i b(D(k)-D(k+l))/q}.
 \tag{36.21}
\] The sign comes from the plus-sign Fourier transform: the sum over
\(a\) forces the second label in the squared modulus to be \(k+l\).

For an integer \(j\ge1\), telescope through \(j\) successive additions
of \(w\). Each intermediate starting label is uniform, so a union bound
gives exceptional probability at most \(j\epsilon\). Outside that
exception, \(D(k+jl)-D(k)=j d(w)\). Put \[
 Z=\frac{al+b d(w)}q\pmod{\mathbb Z}.
\] Equation (36.21), applied at \(jl\), therefore yields, for every
fixed \(b\), \[
 1-\operatorname{Re}\mathbb E e^{2\pi i jZ}
 \le2j\epsilon.
 \tag{36.22}
\] This estimate is valid even when \(j\epsilon>1\), where it is simply
a weaker bound.

We need a tail linear in \(\epsilon\), rather than a bound from just the
first cosine moment. Let \(0<\delta\le1/2\), and put
\(H=\lceil1/\delta\rceil\). For a point \(z\in\mathbb R/\mathbb Z\) at
distance at least \(\delta\) from the integers, the geometric-series
identity gives \[
 \left|\frac1H\sum_{j=1}^H e^{2\pi i jz}\right|
 \le\frac1{H|\sin(\pi z)|}\le\frac12.
\] The last inequality uses
\(|\sin(\pi z)|\ge2\operatorname{dist}(z,\mathbb Z)\). Consequently the
average of \(1-\cos(2\pi jz)\) is at least \(1/2\) on that tail.
Averaging (36.22) and applying this pointwise bound gives \[
 \Pr[\operatorname{dist}(Z,\mathbb Z)\ge\delta]
 \le2\epsilon(H+1)\le\frac{4\epsilon}{\delta}.
 \tag{36.23}
\] The final inequality follows from \(H+1\le1/\delta+2\le2/\delta\).
This finite trigonometric averaging argument is the tail estimate used
below. It concerns the actual law (36.18), without assuming an
interpretation as a mixture of short dual lifts.

The lattice \(V\) has covolume \(1/q\), since \(V/\mathbb Z^N\) has
order \(q\). Minkowski's cube bound and Cauchy--Schwarz imply, for every
first \(w\), \[
 \|w\|^2\le Nq^{-2/N},
 \qquad \|w\|_1\le Nq^{-1/N}\le N\eta.
 \tag{36.24}
\] The gate \(\tau<1/4\) makes this squared minimum less than one. Thus
a first is the centered representative of a nonzero label.

Apply (36.23), with \(\delta=\tau\), to all \(J^jw\), \(0\le j<n\), and
all \(m+1\) samples in (36.19). Their \(\ell^1\)-norms agree, and
(36.15) gives their discriminant coordinates. The union bound,
conditional on any \(b\), is at most \[
 n(m+1)\frac{4N\eta}{\tau}=\frac1{16}.
\] Hence, with probability at least \(15/16\), \[
 \big|[a_st^{-j}l+b t^j d(w)]_q\big|<q\tau
 \quad(0\le s\le m,\ 0\le j<n).
 \tag{36.25}
\] Subtract the reading with \(s=0\). Because \(2\tau<1/2\), the
difference remains in the centered interval and is exactly
\([A_st^{-j}l]_q\). The common term involving \(b\) has cancelled. The
powers \(\zeta^{-j}\), \(0\le j<n\), are an orthonormal signed
permutation of the usual power basis, so the tags (36.7) satisfy \[
 \sum_s q_0(Y_s(w))<4mnq^2\tau^2=B.
 \tag{36.26}
\] Reindexing (36.7), using both \(t^n=-1\) and \(\zeta^n=-1\), also
gives the exact covariance \(Y(Jw)=\zeta Y(w)\).

\section{5. The short tag is nonzero with constant
probability}\label{the-short-tag-is-nonzero-with-constant-probability}

The preceding argument alone would allow every sampled difference to
vanish on \(l\). We now bound that event, using the dual certificate
(36.4).

Let \(d>1\) be the additive order of \(l\ne0\) in \(\mathbb Z/q\). For
fixed \(b\), the probability that two independent samples have
\((a_1-a_0)l=0\) is the collision probability of the pushforward of
\(p_b\) under \(a\mapsto al\). Parseval on that cyclic image of order
\(d\) gives \[
 \Pr_b[(a_1-a_0)l=0]
 =\frac1d\sum_{j=0}^{d-1}|\rho_b(jl)|^2,
 \quad
 \rho_b(h)=\frac1q\sum_k e^{2\pi i b(D(k)-D(k+h))/q}.
 \tag{36.27}
\] The subscript on the probability here indicates that \(b\) is held
fixed.

Averaging over uniform \(b\in\mathbb Z/q\) turns \(|\rho_b(h)|^2\) into
the probability, for independent uniform \(k,k'\), that \[
 D(k+h)-D(k)=D(k'+h)-D(k')\pmod q.
 \tag{36.28}
\] This is exact character orthogonality, with no approximation or
numerical sum required by the algorithm.

Define the integral wrap vector \[
 e(k,h)=x(k)+x(h)-x(k+h).
\] Its \(i\)-th coordinate is either zero or the sign of \(x_i(h)\). By
additivity of (36.12), \[
 D(k+h)-D(k)=D(h)+u\cdot e(k,h)\pmod q.
\] Thus (36.28) means that the integral vector \(e(k,h)-e(k',h)\) lies
in \(V^*\). Its coordinates lie in \(\{0,1,-1\}\), so its norm is at
most \(\sqrt N\). Condition (36.4) forces this vector to be zero.
Equality of the two modular differences therefore implies equality of
the complete wrap patterns.

Choose one coordinate \(i\) for which \(lu_i\ne0\pmod q\). Such a
coordinate exists: otherwise the joint gcd condition would give \(l=0\),
contrary to the choice of the first's nonzero label. This choice is only
for the proof; the algorithm does not know the first or this coordinate.
Equality of the complete wrap patterns implies equality of that
coordinate's wrap indicator. The indicator is Bernoulli with parameter
\(p_h=|x_i(h)|\), so its collision probability is \[
 (1-p_h)^2+p_h^2.
\] Let \(d_i>1\) be the additive order of \(lu_i\bmod q\). It divides
\(d\). As \(j\) ranges from zero to \(d-1\), the chosen coordinate runs
through its centered \(d_i\)-grid exactly \(d/d_i\) times. Uniform
repetition, rather than a unit-coordinate permutation, is the needed
fact. Since \(d_i\) is odd, direct summation gives \[
 \frac1d\sum_{j<d}|x_i(jl)|=\frac{d_i^2-1}{4d_i^2},
 \qquad
 \frac1d\sum_{j<d}|x_i(jl)|^2=\frac{d_i^2-1}{12d_i^2}.
\] These follow by summing the positive integers \(1,\ldots,(d_i-1)/2\)
and their squares, with the two signs. Therefore \[
 \frac1d\sum_{j<d}\big((1-p_{jl})^2+p_{jl}^2\big)
 =\frac23+\frac1{3d_i^2}.
 \tag{36.29}
\] Combining (36.27)--(36.29), \[
 \Pr_{b,a_0,a_1}[(a_1-a_0)l\ne0]
 \ge\frac{1-d_i^{-2}}3\ge\frac8{25}.
 \tag{36.30}
\] For the last inequality, \(d_i>1\) divides \(q\), whose every prime
factor is at least \(2n+1\). Thus \(d_i\ge2n+1\ge5\). The event in
(36.30) already makes the \(j=0\) coefficient of \(Y_1(w)\) nonzero.

No independence is required between nonvanishing and smallness.
Subtracting the failure probability in (36.25) gives \[
 \Pr[Y(w)\ne0\text{ and }q_0(Y(w))\le B]
 \ge\frac8{25}-\frac1{16}=\frac{103}{400}.
 \tag{36.31}
\] Here \(q_0\) on a tuple means the sum of its track norms. This is the
promised probability for each fixed unknown first, obtained without
discarding an unfavorable Fourier outcome.

\section{6. A large-index target with a proper canonical
prefix}\label{a-large-index-target-with-a-proper-canonical-prefix}

The \(n\) elements \(t^{2j+1}\) are roots of \(X^n+1\) modulo \(q\),
with pairwise differences that are units. Indeed they are distinct
modulo every prime factor of \(q\), by the exact order \(2n\). Also
\(n\) is a unit modulo \(q\). Consequently the element \[
 e_-=\frac1n\sum_{j=0}^{n-1}t^{-j}\zeta^{-j}
       \quad\text{in }R/qR
 \tag{36.32}
\] has value one at \(\zeta=t^{-1}\) and zero at the other \(n-1\)
sites. This follows by the finite geometric sum; it is the idempotent
for that single site.

Choose an integral lift of \(e_-\), and construct the full \(R\)-lattice
\[
 \mathcal M=qR^m+R e_-(A_1,\ldots,A_m)\subset R^m.
 \tag{36.33}
\] Ordinary HNF on the displayed generators gives its actual basis,
coefficient Gram and mark. The reduction of \(Re_-\) modulo \(q\) has
exactly \(q\) elements, since it is the one-site factor isomorphic to
\(\mathbb Z/q\). Multiplication by the vector \(A\) can only decrease
this cardinality. Thus \[
 [R^m:\mathcal M]\ge q^{nm-1}.
 \tag{36.34}
\] No enumeration of these residue classes is performed.

For an ordinary lattice \(L\) of rank \(d\), write
\(\operatorname{nd}(L)=\operatorname{covol}(L)^{1/d}\), a length scale,
and \(g(L)=\operatorname{nd}(L)^2\). The coefficient cube \(R^m\) has
covolume one. Equation (36.34) therefore gives \[
 g(\mathcal M)\ge q^{2-2/(nm)}>B,
 \tag{36.35}
\] where the strict inequality is precisely the second gate in (36.6). A
nonprimitive sampled vector \(A\) only increases this determinant lower
bound.

On the other hand, reduction of the actual tags modulo \(q\) gives \[
 Y(w)\equiv n l(w)e_-(A_1,\ldots,A_m)\pmod{qR^m}.
\] Thus \(Y(w)\in\mathcal M\) exactly. We use a containing lattice for
all tags; we do not need to identify their full value module.

Apply Chapter 31 to \(\mathcal M\) in its coefficient metric, and let
\(\mathcal S\) be the canonical prefix through length cutoff
\(\sqrt B\). We recall why this retains every vector of squared length
at most \(B\). The scalar orbit of a nonzero \(y\) spans a \(K\)-line.
Its \(n\) ordinary vectors \(y,\zeta y,\ldots,\zeta^{n-1}y\) all have
norm \(\|y\|\). Hadamard bounds the normalized determinant of their
lattice by \(\|y\|\), and saturation only decreases its covolume.
Orthogonal projection to a later canonical quotient also cannot increase
this bound. A nonzero projected line of this size would contradict
semistability of a quotient whose first canonical scale exceeds
\(\sqrt B\). Hence \(y\in\mathcal S\).

The prefix is proper. If all canonical scales of \(\mathcal M\) were at
most \(\sqrt B\), multiplication of their quotient covolumes would give
\(g(\mathcal M)\le B\), contradicting (36.35). The chain is invariant
under the mark, so its terms are \(R\)-modules. Its proper term
\(\mathcal S\) has native rank at most \(m-1=r\).

Combining this retention with (36.31) proves the ideal-model assertion
of Theorem 1. Exact field elimination produces an annihilating row
whenever the certified prefix has been returned, including branches
whose prefix is zero. A row from a missed capture is not represented as
an equation on an actual first.

\section{7. Finite precision, bounded clocks and
repetitions}\label{finite-precision-bounded-clocks-and-repetitions}

The arithmetic defining \(D(k)\), the residues, the idempotent, and HNF
is exact. Only state preparation and Fourier gates are approximated.
Choose their accuracies so that the joint law of \(b,a_0,\ldots,a_m\) is
within total variation \(1/100\) of the ideal law. Uniform per-call
bounds, conditional on the chosen \(b\), give this joint estimate by the
usual telescoping or coupling argument. Phase approximation and
scratch-register uncomputation follow Chapter 35's finite-circuit
convention; inverses are inverses of the actual compiled gates.

There are \(m+1\) Fourier samples, each with \(O(\log q)\) output bits.
Arbitrary-modulus QFT and the phase arithmetic have cost polynomial in
\(N,\log q\), the written lift of \(u\), and the accuracy bits. No sum
over \(q\) labels is evaluated classically. Equations such as (36.27)
are used to prove the distribution bound, not as instructions to form a
numerical table.

For each sampled \(\mathcal M\), repeat the bounded, certified canonical
procedure enough times that recognized failure is at most \(1/100\). All
its inputs have ordinary dimension \(nm\), native rank \(m\), and
polynomial original-bit height. Its successful chains are exact.
Rational determinant-power comparisons extract the cutoff prefix even at
an arbitrarily small slope gap. Uniformly over the sampled residues, the
cost is (36.9).

Allowing the two error budgets gives capture probability at least \[
 \frac{103}{400}-\frac1{100}-\frac1{100}
 =\frac{95}{400}>\frac15.
 \tag{36.36}
\] The output may instead be recognized failure. It never includes an
incorrect certified filtration. A correct filtration may of course miss
the unknown first tag; capture itself is not verified by the algorithm.

Repeating independent trials gives a finite bank containing a capturing
branch with high probability for a fixed first. \(O(\log(1/\delta))\)
trials suffice for bank-failure probability \(\delta\). The same target
word is used in this probability statement, but no output label
identifies its branch. In particular equations from different branches
must not be conjoined: each can capture a different event, and the
individual probability bounds supply no common-capture certificate.

\section{8. The all-input compiler corollary and its
height}\label{the-all-input-compiler-corollary-and-its-height}

The main theorem is stated for a written cyclic lattice with checkable
gates. We now explain the existing compiler that supplies such an input
from an arbitrary fixed-rank marked Gram. This is an imported exact
reduction with its original-word inverse, rather than an assumed
short-coordinate presentation.

The coefficient-metric reduction first gives an integral coefficient
lattice \(L\subset\mathbb Z^N\), after clearing a rational denominator.
It retains an exact original-word map and uses a sufficiently accurate
metric comparison to preserve the first grade. Write
\(d_L=[\mathbb Z^N:L]\). A written nonzero word gives an incumbent, and
the integral grade gap fixes the necessary relative accuracy with
polynomially many bits.

Use the deterministic repository theorem
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SAME_RANK_CYCLIC_CUBE.md}{A
same-rank reduction to one cyclic quotient of the coefficient cube}. In
notation separating its scalar pencil parameter from the final residue
root, it constructs \[
 F=sI+W,\qquad s=d_LT,\qquad V=F^{-1}L,
 \tag{36.37}
\] where \(W\) is a known integral \(R\)-linear map with image in \(L\),
and \(T\) is an adjustable integer in a computed arithmetic progression.
Its quotient \(L/FR^r\) is additively cyclic. Its order is the residue
modulus \(q\), and a specified quotient generator gives \(u\bmod q\) of
order exactly \(q\). Thus \(\gcd(q,u_1,\ldots,u_N)=1\), which is
precisely the condition needed here. The mark supplies the geometric
strings (36.1).

The compiler constructs its good progression by polynomially many gcd,
modular-powering, ideal-normal-form and CRT operations, not by factoring
its defining integers. It accepts any supplied binary lower bound on
\(T\): the least member of the progression above that bound is computed
by one division. Enlarging \(T\) retains the cyclic-generator
certificate and improves the near-scalar metric accuracy. No
rough-modulus sampling and no individual unit-tap guarantee are needed.

The dual certificate is also deterministic. Since
\(L^*\subset d_L^{-1}\mathbb Z^N\) and \(V^*=F^{\mathsf T}L^*\), \[
 \lambda_1(V^*)\ge
 \frac{s-\|W\|_{\mathrm{op}}}{d_L}
 =\frac{d_LT-\|W\|_{\mathrm{op}}}{d_L}.
 \tag{36.38}
\] An integer upper bound on the operator norm, for example
\(N\max_{ij}|W_{ij}|\) in ordinary coordinates, makes (36.4) a direct
rational certificate. The pencil parameter \(T\) is distinct from the
final residue modulus \(q\) and residue root \(t\).

The determinant gate also requires only a binary lower bound. From
(36.5) and \(N=rn, m=r+1\), \[
 \frac{B}{q^{2-2/(nm)}}
 <65536m(m+1)^2n^3N^2\,q^{-2/(Nm)}.
 \tag{36.39}
\] Thus a sufficiently large polynomial lower bound on \(q^{1/(Nm)}\)
implies the strict determinant gate, and a polynomial lower bound on
\(q^{1/N}\) also gives \(\tau<1/4\). These are sufficient lower bounds
only. They do not assert that the final numerical modulus is small, and
no loop enumerates its labels.

The determinant of \(F\) grows as \(T^N\) once the fixed matrix \(W\) is
dominated. In particular,
\(q=|\det_{\mathbb Q}F|/d_L\ge(s-\|W\|_{\rm op})^N/d_L\). Explicit
singular-value bounds therefore give a binary lower bound on \(T\)
enforcing all the gates; the actual output is checked. The deterministic
compiler charges the length of this bound and of the computed arithmetic
progression. Every final number has polynomial length in the original
input, for fixed \(r\). All subsequent Fourier, HNF and canonical calls
therefore have a fixed polynomial exponent on the original height, as
required in (36.9).

\textbf{Corollary 2 (all-input source-derived tag sections).} From any
written fixed-rank marked lattice of dyadic degree \(n\ge2\), the
deterministic cyclic compiler followed by Theorem 1 produces, within a
bounded \(2^{O_r(\log^2(2n))}\operatorname{poly}(\beta_{\rm original})\)
clock, a certified proper target section with the stated fixed-first
capture probability, or recognized canonical failure. The fixed word in
this assertion is a first of the compiled lattice; its inverse is an
original first. We do not assert that compilation keeps every original
tie shortest. The original-word inverse is retained.

The preprocessing is deterministic classical polynomial bit time. The
quantum operations in this implementation are the conditional Fourier
samples and the bounded canonical procedure. There is no factoring or
rejection-sampling stage and no additional expected-time preprocessing
clock. Independent repetition gives the bank described in Section 7.
This remains a tag-section construction, not an exact-SVP algorithm.

\subsection{8.1. A classical section reader at a stronger determinant
scale}\label{a-classical-section-reader-at-a-stronger-determinant-scale}

The canonical algorithm is useful at the weaker gate (36.6). At a
larger, still polynomial-bit height, ordinary LLL suffices to obtain a
proper target section. This is a separate implementation of the same
sampled-tag event.

Let \(M\) be an actual marked lattice of native rank \(m\) and ordinary
dimension \(D=nm\), with an invariant positive rational metric. Suppose
a rational squared cap \(B\) satisfies \[
                 g(M)>2^{D+1}B.
 \tag{36.39a}
\] Compute a size-reduced \(3/4\)-LLL basis \(b_1,\ldots,b_D\), using
exact rational Gram arithmetic or a common denominator clearing. Write
\(h_i=\|b_i^*\|^2\) for its Gram--Schmidt squares. Let \(k\) be the
largest index with \(h_k\le B\), or zero if no such index exists.

Every vector of squared norm at most \(B\) lies in the rational span of
\(b_1,\ldots,b_k\). Indeed, its last nonzero integer basis coefficient,
at an index \(j\), gives an orthogonal component of squared norm at
least \(h_j\). Such an index must be at most \(k\). This argument uses
the last qualifying Gram--Schmidt index; it does not presume that the
qualifying indices form an initial interval.

The LLL recurrence and size reduction give \[
 h_i\le2h_{i+1},\qquad
 \|b_j\|^2\le h_j+\frac14\sum_{i<j}h_i
 \le 2^{k-j}B+\frac14\sum_{i<j}2^{k-i}B
 \le2^{D+1}B\quad(j\le k).
 \tag{36.39b}
\] The last constant is deliberately loose. Close the rational prefix
under the mark, take its \(K\)-span, and intersect that space with the
actual \(M\) by HNF. The result is a saturated marked section containing
every vector through \(B\).

This section is proper. Otherwise one could choose \(m\)
\(K\)-independent vectors from the prefix basis. Their \(D\) marked
rotations form an ordinary independent set in \(M\); all have squared
norm at most \(2^{D+1}B\). Their lattice is a full sublattice of \(M\).
Hadamard and the sublattice index would therefore give \[
 \operatorname{covol}(M)\le(2^{D+1}B)^{D/2},
 \qquad g(M)\le2^{D+1}B,
\] contrary to (36.39a). This proof uses the actual ambient lattice and
works equally for nonfree \(R\)-modules. It does not identify the
resulting section with a canonical term.

For the target \(\mathcal M\) of Section 6, it suffices to check \[
                 2^{nm+1}B<q^{2-2/(nm)}.
 \tag{36.39c}
\] Raising both sides to the integer power \(nm\) makes this an exact
rational comparison. Under (36.39c), replace the canonical-prefix call
by the LLL section just proved. Its native rank is at most \(r\), and it
retains the same nonzero sampled tag. The canonical failure budget is no
longer needed: the paid probability is at least \(103/400-1/100>1/5\).

Equation (36.39) shows that a sufficient extra lower bound on \(\log q\)
is \(O_r(n^2)\), beyond the other written lower bounds. The
deterministic compiler accepts the corresponding polynomial-bit lower
bound on its progression parameter. Classical LLL, field closure,
saturation and all false trials have polynomial bit cost. Consequently
this stronger-scale \textbf{forward tag-section construction has a
bounded polynomial quantum running time}, for fixed native rank. Its
only quantum operation is conditional Fourier sampling; the coefficient
reduction, cyclic compilation and proper-section extraction are
classical. The cost is polynomial in the original input length, with a
fixed exponent. Neither a proper inverse-image section nor a
shortest-word optimizer follows from this improvement.

The same LLL implementation also gives coherent candidate preparation in
the sense of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COHERENT_EQUATION_ACQUISITION_AND_FINITE_ORIGINAL_WORD_READOUT.md}{Chapter
32}. Prepare \(b\) in uniform superposition, retain it, and apply the
controlled phase-state and Fourier circuits to the \(m+1\) sample
registers without measuring them. Reversibly compute \(A\), the actual
target lattice, and the LLL/HNF section, using fixed deterministic
output conventions; in unary rank, under the paired gate below, the same
construction computes the candidate \(C\) or its failure flag. Copy this
output into a fresh register and reverse the classical workspace
computation, retaining all sampling registers. Uniform polynomial time
and bit bounds across every outcome give one bounded circuit. The
sampling registers are orthogonal labels, so the output has the same
Born capture probability as the measured procedure; choose uniform
operator-norm errors for the controlled phase and Fourier gates, and
state-vector errors for the \(b\)-independent range preparations, with
total at most \(1/200\). The resulting coherent-state bound preserves
the same \(1/100\) Born-probability budget at polynomial accuracy cost.
No readout branch is postselected. This prepares coherent candidate
sections or ideals, not a shortest-word state, and supplies no
probability of a proper first-retaining cut. Discarding the sampling
registers need not leave a pure candidate state.

\section{9. A separate stronger-height linearization
theorem}\label{a-separate-stronger-height-linearization-theorem}

We now impose a different height requirement. It controls the complete
original lattice basis, rather than just an unknown first. It is not
inferred from the forward gate (36.6), its LLL strengthening (36.39c),
or the paired gates (36.51)--(36.52).

Let \(v_1,\ldots,v_N\) be the complete ordinary basis of \(V\) obtained
by transporting the original basis into the compiled coordinates. Let
\(J_{ji}\) be the integral matrix of the mark in this basis, and put \[
 H_J=\max_i\sum_j|J_{ji}|.
\] Choose known integers \(X_i\ge1\), and protect the box \[
 \mathcal P=\left\{\sum_i z_iv_i:z_i\in\mathbb Z, |z_i|\le X_i\right\},
 \qquad Z_0=\sum_iX_i.
 \tag{36.40}
\] For an original Gram \(G_{\rm src}\) and source cap \(U\), the
inequality \(|z_i|^2\le U(G_{\rm src}^{-1})_{ii}\) supplies such a box.
Use the cap guaranteed by the preceding grade-gap reduction, so every
relevant compiled first is protected. The box has polynomial binary
description; its points are not enumerated.

Set \[
 \gamma=\frac1{16(1+Z_0+H_J)},\qquad
 \tau_0=\frac\gamma2,\qquad
 K_0=(m+1)nN.
\] The new, separately checked condition is \[
 E_0:=\max_i\|v_i\|_1\le\frac{\tau_0}{64K_0}.
 \tag{36.41}
\] In the all-input construction, the original coordinate box and the
mark matrix stay fixed as the \(R\)-linear pencil parameter grows. The
inverse of the near-scalar \(F\) shrinks every basis vector.
Consequently (36.41) can be imposed with polynomial additional binary
height, even if the original basis or coordinate box has very large
numerical entries. This may demand substantially more height than the
forward theorem's sufficient determinant cutoff. The actual rational
basis is tested.

For one sampled trial, define exact \(\mathbb Q\)-linear maps
\(T_s:KV\to K\) by their values on the complete basis: \[
 T_s(v_i)=\frac{Y_s(v_i)}q,
 \qquad T=(T_1,\ldots,T_m).
 \tag{36.42}
\] Residue additivity immediately gives \[
 T_s(w)\equiv\frac{Y_s(w)}q\pmod R
 \quad\text{for every }w\in V.
 \tag{36.43}
\] This is initially a congruence, not an equality or an assertion of
\(K\)-linearity.

Condition (36.41) makes each basis vector centered. Apply the tail
argument of Section 4 to these \(N\) words, their \(n\) rotations, and
the \(m+1\) samples, using \(\tau_0\). The total exceptional probability
is at most \[
 \frac{4K_0E_0}{\tau_0}\le\frac1{16}.
\] Outside that event, every power coefficient of every \(T_s(v_i)\) has
absolute value at most \(2\tau_0=\gamma\). This is an exact,
input-computable matrix test. A trial failing it can be rejected at
bounded cost; its rejection does not consult an unknown first.

\textbf{Theorem 3 (whole-cap linearization under the stronger gate).} On
every trial passing this matrix test, \(T\) is exactly \(K\)-linear,
\(qT(V)\subset\mathcal M\), and \[
 Y(w)=qT(w)\qquad\text{for every }w\in\mathcal P.
 \tag{36.44}
\]

\textbf{Proof.} By (36.43) and exact root covariance,
\(T_s(Jv_i)-\zeta T_s(v_i)\in R\). Each coefficient is bounded in
absolute value by \(\gamma(H_J+1)<1\), since the first term is the
integral linear combination with coefficients \(J_{ji}\), and
multiplication by \(\zeta\) only permutes and signs the second term's
coefficients. An integral coefficient strictly between \(-1\) and \(1\)
is zero. Thus \(T_sJ=\zeta T_s\) exactly. Commutation with the
cyclotomic generator makes \(T_s\) a \(K\)-linear map.

For \(w\in\mathcal P\), each coefficient of \(T_s(w)\) has absolute
value at most \(\gamma Z_0<1/2\). Its coefficients lie on the
\(q^{-1}\mathbb Z\) grid and agree modulo integers with those of
\(Y_s(w)/q\). The latter are the unique centered representatives on that
grid. Hence they agree exactly, proving (36.44).

Finally (36.43), without any cap restriction, gives
\(qT(w)-Y(w)\in qR^m\). Since \(Y(w)\in\mathcal M\) and
\(qR^m\subset\mathcal M\), it follows that \(qT(V)\subset\mathcal M\).
\(\square\)

The use of the complete ordinary basis is essential. A short orbit
generating only a finite-index sublattice would not justify (36.43) on
all of \(V\), the integral coefficient argument for the written mark, or
the claimed whole-cap equality.

\section{10. Pulling the section back, and the unary
conclusion}\label{pulling-the-section-back-and-the-unary-conclusion}

For a trial satisfying Theorem 3, compute the actual source subspace \[
 W_T=T^{-1}(K\mathcal S)\subset KV,
 \qquad L_T=V\cap W_T.
 \tag{36.45}
\] Field linear algebra computes \(W_T\), and HNF computes its integral
intersection. Retain the original source Gram on \(L_T\), through the
supplied original-word map. This is a complete original-domain
construction, with no residue-label enumeration.

If a protected first has a captured tag, it belongs to \(L_T\) by
(36.44). If \(W_T\) is proper, this is a genuine original rank
reduction. Properness is measured, not implied by the target rank bound.
Intersecting the ideal forward event with the complete-basis test leaves
probability at least \[
 \frac{103}{400}-\frac1{16}=\frac{39}{200}
 \tag{36.46}
\] before the separately budgeted circuit and canonical errors. No
independence between the two events is used.

In unary rank there is a stronger, exact description of this inverse
image.

\textbf{Proposition 4 (a unary captured linearized image is the whole
source).} Suppose \(r=1\), the stronger gate and matrix test hold, and a
protected first has a nonzero captured tag. Then \[
 K\mathcal S=\operatorname{image}T,
 \qquad W_T=KV,
 \qquad qT(V)\subset\mathcal S.
 \tag{36.47}
\]

\textbf{Proof.} A nonzero \(K\)-linear map from the one-dimensional
\(K\)-space \(KV\) has a line as its image. Nonzero capture makes \(T\)
nonzero. The proper target prefix has native rank at most one and
contains a nonzero point of that line, so its span is exactly the line.
This proves the first two equalities. The prefix is saturated in
\(\mathcal M\); together with \(qT(V)\subset\mathcal M\), equality of
spans implies \(qT(V)\subset\mathcal S\). \(\square\)

Every row annihilating \(\mathcal S\) therefore annihilates \(T\) on the
entire original unary source. On the protected cap its centered-reading
equation is this identity. It cannot automatically be interpreted as the
Gaussian line obtained from a nontrivial semilinear-ratio equation.

The proposition requires (36.41), not merely the forward cutter gates.
It says nothing about a lower-height execution in which the centered tag
map remains nonlinear on the original cap. It also does not discard the
additional computable data: in the unary nonzero case the pullback
metric \[
 H_T(x,y)=\langle qT(x),qT(y)\rangle
\] is positive, and the finite-index inclusion
\(qT(V)\subset\mathcal S\) is exact. A metric or ideal-descent algorithm
using these data must price their actual geometry and membership. No
uniformly successful such reader is proved here.

\section{11. A unary paired ideal and measurable original
descent}\label{a-unary-paired-ideal-and-measurable-original-descent}

There is another use of one sampled reading which does not require
whole-cap linearization. In this section the original unary source means
the supplied fractional ideal \(V\), with its actual coefficient metric
\(q_0\); a prior compiler's original-word map and original Gram are also
retained. Set \(r=1\), so \(N=n\) and \(m=2\). Write \(a\) for the unit
amplitude of the cyclic generator, to distinguish it from the Fourier
samples \(a_s\). Thus \[
 u_j\equiv a t^j\pmod q,
 \qquad u\equiv na e_-\pmod{qR}.
\] Use \(A=A_1\) and the first tag \(Y_1\). Its normalization is \[
 Y_1(w)\equiv nA l(w)e_-\pmod{qR},
 \qquad c\equiv Aa^{-1}\pmod q.
 \tag{36.48}
\] Therefore \(v=Y_1(w)/q\) belongs to \(V\) and satisfies
\(v-cw\in R\). The two factors \(n\) cancel. There is no extra \(n\) in
the multiplier \(c\), and \(c\) need not be a unit.

\subsection{11.1. The pair lattice and its separate scale
gate}\label{the-pair-lattice-and-its-separate-scale-gate}

Construct the actual native-rank-two lattice \[
 L_c=\{(x,v)\in V^2:v-cx\in R\},
 \qquad q_{L_c}(x,v)=q_0(x)+q_0(v).
 \tag{36.49}
\] The map \((x,v)\mapsto v-cx+R\) onto \(V/R\) is surjective, even for
nonunit \(c\). Its kernel is \(L_c\). Since
\(\operatorname{covol}(V)=q^{-1}\), \[
 [V^2:L_c]=q,
 \qquad \operatorname{covol}(L_c)=q^{-1},
 \qquad g(L_c)=q^{-1/n}.
 \tag{36.50}
\] All generators, the product Gram and the mark are acquired by normal
forms in ordinary dimension \(2n\).

Let \(U=n\eta^2\) and put \[
                E=U+B/q^2.
\] On the nonzero small-tag event of Sections 4--5, the actual pair
\((w,Y_1(w)/q)\) has squared norm at most \(E\). Impose the additional
gate \[
                      E<q^{-1/n},
                      \quad\text{equivalently }qE^n<1.
 \tag{36.51}
\] This is another exact rational check. It is not inferred from a
marginally passing forward determinant inequality. Since \(E\) is a
polynomial in \(n\) times \(\eta^2\), it can be supplied by a
polynomial-bit lower bound on \(q\).

The complete canonical prefix of \(L_c\) through squared cap \(E\) is
proper by (36.50)--(36.51). Its native rank is at most one, and it
retains the captured pair by the same orbit-Hadamard argument as in
Section 6. This paired execution does not need the original tag-lattice
canonical call. Allocating \(1/100\) to its own canonical failure and
\(1/100\) to the Fourier law leaves nonzero-pair capture greater than
\(1/5\), exactly as in (36.36).

Alternatively, the separate stronger gate \[
                      2^{2n+1}E<q^{-1/n}
 \tag{36.52}
\] permits the classical LLL construction of Section 8.1 on \(L_c\). Its
saturated \(K\)-span is a line on the capture event. The sampling error
alone then leaves probability at least \(103/400-1/100>1/5\). Gate
(36.52) has a sufficient lower bound
\(q^{1/n}>2^{O(n)}\operatorname{poly}(n)\), which has polynomial binary
height. In unary rank the joint-generator condition forces the single
amplitude to be a unit. This is stronger than what was needed for the
general-rank Fourier proof, and it justifies the inverse in (36.48). On
such a verified compiler output, this paired variant has polynomial
classical preparation and readout, with the conditional Fourier sampling
as its only quantum operation.

\subsection{11.2. The exact candidate in the original
ideal}\label{the-exact-candidate-in-the-original-ideal}

A zero section or a line with zero first projection is a recognized
unsuccessful trial. Otherwise compute its graph multiplier \(T\in K\),
so its span is \(K(1,T)\). Exact saturation gives \[
 L_c\cap K(1,T)=\{(x,Tx):x\in C\},
 \qquad
 C=\{x\in V:Tx\in V, (T-c)x\in R\}.
 \tag{36.53}
\] Ideal intersections or rational HNF acquire this full fractional
subideal, its basis, and its exact index in \(V\). Equation (36.53) uses
preimages, so \(T=0\) introduces no division problem. The coarser
candidate \[
                C_0=\{x\in V:Tx\in V\}
\] is equally explicit and contains \(C\).

Both candidates retain the original metric \(q_0\), rather than the
paired graph metric \(q_0(x)+q_0(Tx)\). Through the preceding compiler,
keep the original input Gram on their inverse images as well. On the
capture event they contain that same original first. On a missed branch
they may contain no first, even if their index is large. All membership,
projection and index computations are exact and are charged for every
trial.

The multiplier ring of a nonzero fractional ideal in the maximal order
\(R\) is \(R\). Consequently \[
                       C_0=V\quad\Longleftrightarrow\quad T\in R.
 \tag{36.54}
\] Also \(C=V\) implies \(T\in R\). The converse for \(C\) requires an
additional hypothesis: if the captured first has a unit label, its class
generates \(V/R\). For an integral \(T\), the relation \((T-c)w\in R\)
then implies \((T-c)V\subset R\), so \(C=V\). This argument works over
composite or nonsquarefree \(q\); it never cancels a nonunit label.
Without that hypothesis, an integral \(T\) can still give a proper
congruence cut in \(C\).

For a genuine hit let \(J_C=[V:C]\). The original squared determinant
scale and minimum satisfy \[
       g(C)=g(V)J_C^{2/n}=q^{-2/n}J_C^{2/n},
       \qquad \mu(C)=\mu(V).
 \tag{36.55}
\] For a nonzero \(x\in C\), ideal integrality gives
\(|N_{K/\mathbb Q}x|\ge N(C)\), and AM--GM gives
\(q_0(x)\ge N(C)^{2/n}=g(C)\). Combined with the Minkowski upper bound
\(\mu(V)\le nq^{-2/n}\), this proves \[
                         J_C\le n^{n/2}.
 \tag{36.56}
\] An index exceeding this bound certifies a miss and can be discarded.
This is a binary-size budget, not permission to enumerate the cosets. A
hypothetical strict nested chain retaining one fixed first has product
of indices at most \(n^{n/2}\), hence length at most \((n/2)\log_2 n\).
The chain bound does not give a randomized algorithm: useful capture is
not recognized, probabilities can multiply, and retaining all branches
can require exponentially many paths.

\subsection{11.3. What capture does and does not
guarantee}\label{what-capture-does-and-does-not-guarantee}

The paired construction gives a candidate \(C\) containing a fixed
unknown first with paid probability greater than \(1/5\); on the
nonzero-tag event its multiplier is nonzero. It gives no lower bound on
the joint event that this capture occurs and \(C\ne V\). In particular,
postselecting proper candidates does not preserve the unconditioned
probability bound. Repetitions create a bank containing a captured
candidate, possibly the unchanged ideal. Candidates from different
trials cannot be intersected without a same-first retention argument.

The complete-basis regime of Section 9 makes this limitation exact. For
\(r=1\), each normalized basis tag \(T_1(v_i)=Y_1(v_i)/q\) belongs to
\(V\) and satisfies \((T_1-c)v_i\in R\). If the coefficient test passes,
\(T_1\) is multiplication by a field element. Integer linearity on the
complete basis then gives \(T_1V\subset V\) and \((T_1-c)V\subset R\).
Thus \(T_1\in R\) and both candidates computed from this multiplier
equal \(V\). If a paired line captures a protected first, its multiplier
is this same \(T_1\). No unit-label assumption is needed for this
conclusion because the argument uses the complete basis.

The failure probability of that coefficient test can be made at most a
supplied \(\delta>0\) by replacing (36.41) with
\(E_0\le\delta\tau_0/(4K_0)\). Hence, in that separately checked regime,
the probability that the fixed first's actual tag pair is captured and
gives a proper candidate is at most \(\delta\), apart from the declared
implementation errors. This refers to the actual captured pair, not to
accidental first retention with a different second coordinate. It does
not exclude useful behavior at an intermediate height or for a different
observable.

\subsection{An affine correction containing every unary shortest
word}\label{an-affine-correction-containing-every-unary-shortest-word}

For an integral ideal \(I\subset R=\mathbb Z[\zeta_{2n}]\) with the
coefficient metric, there is an input-derived family of corrections
containing \textbf{every} first. The unknown integral map in the return
is essential. In the unary cyclic presentation let \(F\) be
multiplication by the compiling field element. From an ordinary basis
\(b_1,\ldots,b_n\) of \(I\), form the integral matrix \(S\) with rows
\(z\mapsto \operatorname{ct}(b_i z)\), where \(\operatorname{ct}\) takes
the constant coefficient in the power basis. For a positive integer
\(t\) set \(c(t)=-tS F^{-1}1\). For each \(0\ne w\in I\) the map
\(T=tS m_{1/w}\), with \(m_a\) denoting multiplication by \(a\),
satisfies \(TF^{-1}w+c(t)=0\). Testing its rows on the power-basis
monomials shows that \(T\) is integral exactly when \(tI\subseteq wR\).
Thus the least positive parameter for this factorization is the exponent
of the finite group \(I/wR\).

At a first \(w\), Parseval and AM--GM give
\(|N_{K/\mathbb Q}(w)|\le \mu^{n/2}\). Minkowski's cube bound gives
\(\mu\le n\operatorname{covol}(I)^{2/n}\). Consequently \[
 \exp(I/wR)\mid [I:wR]=|N_{K/\mathbb Q}(w)|/\operatorname{covol}(I)
             \le n^{n/2}.
\] The family has a parameter bound of polynomial binary length. At a
named \(t\), the remaining problem is to find a shortest factor with
\(tI\subseteq wR\subseteq I\). The product \(T m_w=tS\) is already known
and has full rank. For readout it suffices that the primitive integral
direction of some \(b_i/w\) at a first has squared coefficient norm at
most \(H\). Try the indices and nonzero integral vectors \(a\) through
\(H\), at most \(n(2n+1)^{\lfloor H\rfloor}\) trials. Saturate each
rational line \(\mathbb Q(b_i/a)\) in \(I\) and retain the least
original grade. On the successful line a primitive generator is a first.
Removing scalar content matters. By AM--GM the actual row satisfies
\(q_0(t b_i/w)\ge t^2([I:b_iR]/[I:wR])^{2/n}\ge t^2/n\).

The parameter required by a numerical scan grows as
\(\exp(\Omega(n\log\log n))\) for every first in almost every ideal
class. More precisely, the following count works with any fixed
\(0<c<1/8\) and \(Y=\exp(cn\log\log n)\). Outside a fraction
\(\exp(-\Omega_c(n\log\log n))\) of classes as the dyadic degree grows,
every integral representative and every coefficient-metric first have
\(\operatorname{rad}([I:wR])>Y\), where \(\operatorname{rad}\) is the
product of distinct rational prime divisors. A finite abelian group has
the same prime divisors in its order and its exponent. Indeed
\(J=wR I^{-1}\) is integral of norm at most \(X=n^{n/2}\), and all its
prime factors lie over divisors of \(t=\operatorname{rad}([I:wR])\). For
fixed \(t\le Y\) its \(s\) odd prime divisors satisfy \(s!\le t\), hence
\(s=O_c(n\log\log n/\log n)\). Each has residue degree \(f\), and the
distinct norms \(p^f\) are \(1\bmod 2n\). For \(2c<a<1/4\) put
\(\sigma=1/2-a\log\log n/\log n\). The number of eligible ideals for
this \(t\) is at most \[
 X^\sigma(1-2^{-\sigma})^{-1}\prod_{p\mid t,\ p\text{ odd}}
                  (1-p^{-f\sigma})^{-n/f}.
\] The \(i\)-th smallest odd norm is at least \(1+2ni\), so the
logarithm of the odd product is \(O(n^{1-\sigma}s^{1-\sigma})=o(n)\).
Sum over \(t\le Y\) and divide by the lower bound \(n^{n/4}\exp(-O(n))\)
on the number of classes. This also proves the fraction estimate within
the subgroup represented by \(V/\bar V\), using its class count. The
estimate applies to a numerical scan. Some large valid parameters can be
computed directly. If \(d\) generates \(I\cap\mathbb Z\) positively and
\([I:dR]<(123/100)^n\), the inverse-ideal shell theorem applied to
\(I/d=(dI^{-1})^{-1}\) makes \(d\) a shortest word. Smith form of
\(I/dR\) gives its least parameter.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/IDEAL_CLASS_MINIMUM.md}{Relative
class count} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/DENOMINATOR_SHELL_REFINEMENT.md}{Inverse-ideal
shell theorem}

\section{12. Dependencies, scope and
outcome}\label{dependencies-scope-and-outcome}

The canonical input in Section 6 has native rank \(r+1\). Chapter 31's
real-field implementation may double this native rank, as explained in
Chapter 35; fixed rank and the bound (36.9) are unchanged after
enlarging the absolute constants. All sampled lattices and all source
preimages are formed directly from the original written data. There is
no iteration of output-height exponents.

The cyclic source is supplied by
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SAME_RANK_CYCLIC_CUBE.md}{the
deterministic same-rank cyclic-cube reduction}, with reviewed SHA256
4f5ccf2a\allowbreak{}5666a23d\allowbreak{}c91a81eb\allowbreak{}74285982\allowbreak{}8f41d7c4\allowbreak{}9e625ebf\allowbreak{}c091b697\allowbreak{}b690c130. Its
specified additive generator is enough: Sections 2, 4 and 5 explicitly
prove that individual unit coordinates are unnecessary. The exact label
and phase conventions were developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/COHERENT_PERIODIC_CARRY_TRANSFERS_AND_ORBIT_MIXING.md}{Coherent
periodic carry transfers and orbit mixing}, published at commit
bfa23370\allowbreak{}4b8a460c\allowbreak{}5c98ec9d\allowbreak{}aa4f9455\allowbreak{}164d8bb9.

The external finite-transform statement is
\href{https://cs.uwaterloo.ca/~watrous/Papers/ParallelCircuitsQFT.pdf}{Cleve
and Watrous, Fast parallel circuits for the quantum Fourier transform,
conference Theorem 5}. It gives an approximate arbitrary-modulus QFT of
size polynomial in the modulus bit length and the accuracy bits. The
proof of the probability bounds here uses the ideal transforms, and
Section 7 accounts for the finite implementation. Chapter 35 supplies
the conventions for vector error, statistical distance, bounded clocks
and exact uncomputation; it is not being used as a cold-state oracle.

This chapter expands the companion proofs
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FOURIER_CARRY_SAMPLING_AND_A_PROPER_NATIVE_PREFIX.md}{Fourier
carry sampling and a proper native prefix},
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/CAP_LINEARIZATION_AND_ORIGINAL_READOUT_OF_THE_FOURIER_CUTTER.md}{Cap
linearization and original readout},
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/CLASSICAL_SHORT_PREFIX_READER_FOR_FOURIER_SECTIONS.md}{A
classical short-prefix reader}, and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/PAIRED_FOURIER_IDEALS_AND_MEASURED_ORIGINAL_DESCENT.md}{Paired
Fourier ideals and measured original descent}. The reviewed source-draft
hashes, in that order, are
cb5b45ed\allowbreak{}82c02451\allowbreak{}dca88874\allowbreak{}1dcb7871\allowbreak{}a523017c\allowbreak{}aeb12f05\allowbreak{}74789e52\allowbreak{}1ba67795,
19905bec\allowbreak{}76f10d82\allowbreak{}5274bd92\allowbreak{}ec17b8c9\allowbreak{}8db9ade7\allowbreak{}b41a5db3\allowbreak{}805028d4\allowbreak{}79f9bc2f,
0df46fca\allowbreak{}f6d32bd4\allowbreak{}b0152bed\allowbreak{}4b58fa5c\allowbreak{}8e9ae671\allowbreak{}51a1439a\allowbreak{}60a55ae9\allowbreak{}7ae42fb7, and
dff28d2c\allowbreak{}50d10012\allowbreak{}9ed50598\allowbreak{}95f03517\allowbreak{}fdf161c4\allowbreak{}55ebed52\allowbreak{}baca5198\allowbreak{}57c72a08. These
hashes identify the reviewed drafts before publication metadata changes.
The generalization used in this chapter is proved in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FOURIER_CARRY_SAMPLING_WITH_JOINTLY_PRIMITIVE_COORDINATES.md}{Fourier
carry sampling with jointly primitive coordinates}, reviewed
source-draft SHA256
d657c6cd\allowbreak{}0d0dc13d\allowbreak{}82aebf7d\allowbreak{}0b4a004a\allowbreak{}8a79059e\allowbreak{}a1c6d369\allowbreak{}adc7b6a1\allowbreak{}0ca719fd. Its
coordinate-grid argument replaces the stronger individual-unit
hypothesis of the earlier forward note and removes the need for rough
factoring. The subsequent requirement of a unit first label in one
paired properness equivalence remains explicitly separate.

The proved forward operation obtains a nonzero tag of a fixed unknown
first in a proper target prefix with constant probability and with all
sampling and arithmetic costs paid. It does not select an original
shortest label or establish a complete original-word reader. The
stronger-height result explains one way in which the target equation
becomes an identity on the original cap. Lower-height nonlinear readout,
and useful exploitation of the induced metric or finite-index image,
remain separate constructive questions.

All derivations use exact arithmetic, finite probability estimates and
the cited proved algorithms. No mathematical program, numerical
experiment, test or build was used to prepare this chapter.

\chapter{37. Classical sampling of Fourier carry
laws}\label{classical-sampling-of-fourier-carry-laws}

Working Chapter 37, 11 December 2026.

The Fourier circuit in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FOURIER_CARRY_SAMPLING_AND_EQUATIONS_ON_AN_ORIGINAL_MINIMUM.md}{Chapter
36} prepares a phase on a cyclic group and then measures its Fourier
transform. A direct evaluation of its probabilities would sum over a
modulus that can be exponentially large. Nevertheless, at a separately
certified scale, its measured distribution has a classical
polynomial-time sampler. The sampler uses one short frequency list per
physical coordinate. A dual-lattice bound makes the resulting frequency
sums distinct, so no exponentially large product list is formed.

The argument concerns the original zero-offset phase. It does not
randomize the physical coordinate offsets or assume that a coherent
alias sum is already a mixture. A finite Fejér approximation gives a
bound on the actual phase vector first. Only after proving that its
frequency sums are distinct do we replace its measured law by
independent scalar draws.

This has two consequences. At a scale satisfying both the
dual-separation and LLL bounds, the all-input forward tag-section
operation of Chapter 36 is entirely classical. In unary rank, even the
earlier paired scale already suffices to simulate the Fourier samples
classically, although that version still uses the canonical-filtration
algorithm for its readout. The same approximation also gives an upper
bound on the probability of a proper cut obtained by capturing an actual
first-word tag pair. This is a limitation of that particular capture
mechanism, not an exact shortest-vector algorithm or a general
impossibility theorem.

\section{1. The actual conditional
distribution}\label{the-actual-conditional-distribution}

Let \(n\ge2\) be dyadic, \(K=\mathbb Q(\zeta_{2n})\), and
\(R=\mathbb Z[\zeta]\). Use the standard power basis on each of \(r\)
tracks. Its ordinary dimension is \(N=rn\), and the squared coefficient
norm is \[
 q_0(x)=\frac1n\operatorname{Tr}_{K/\mathbb Q}
                    \left(\sum_{\nu=1}^r x_\nu\bar x_\nu\right).
 \tag{37.1}
\] Let \(q>1\) be odd. The written cyclic data consist of a root
\(t^n=-1\bmod q\) and an integral vector \(u\), whose track coordinates
are \(u_{\nu,j}=c_\nu t^j\bmod q\), with \[
 \gcd(q,u_1,\ldots,u_N)=1,\qquad
 V=\mathbb Z^N+\mathbb Z\,u/q.
 \tag{37.2}
\] Individual amplitudes \(c_\nu\) may be nonunits. The gcd condition
says that \(u/q\) has order \(q\) modulo the coefficient cube. We keep
fixed integer lifts of \(u\); all bit bounds include their written size.

For an integer \(z\), write \([z]_q\) for its representative in \[
 \left[-\frac{q-1}{2},\frac{q-1}{2}\right].
\] Center vectors coordinatewise and put \(x(k)=[ku]_q/q\). The
geometric strings give \[
 S=\frac{\|u\|^2}{q}\in\mathbb Z.
 \tag{37.3}
\] Indeed, at every prime dividing \(q\), the order of \(t\) is exactly
\(2n\). Thus \(t^2-1\) is a unit modulo \(q\), and each track's
geometric sum \(\sum_{j<n}t^{2j}\) vanishes. This proof needs no unit
amplitude.

The discriminant coordinate of the centered word is \[
 D(k)=S k\,2^{-1}-u\cdot x(k)\pmod q.
\] Here \(2^{-1}\) is the inverse modulo \(q\), while \(u\cdot x(k)\) is
an integer: writing \(x(k)=ku/q-z\) gives \(u\cdot x(k)=kS-u\cdot z\).

For a fixed \(b\bmod q\), set \(\alpha=bS\,2^{-1}\bmod q\), and define
\(e_q(z)=\exp(2\pi iz/q)\). The actual phase and its plus-sign Fourier
law are \[
 \begin{split}
 f_b(k)&=e_q(\alpha k)
       \exp\!\left(-\frac{2\pi i b\,u\cdot[ku]_q}{q^2}\right),\\
 \psi_b(a)&=\frac1q\sum_{k\bmod q}f_b(k)e_q(ak),\qquad
 p_b(a)=|\psi_b(a)|^2.
 \end{split}
 \tag{37.4}
\] The phase in the second exponential uses ordinary rational division.
Formula (37.4) is exactly \(e_q(bD(k))\), not an approximation or a
changed offset convention.

The Euclidean dual is \[
 V^*=\{z\in\mathbb Z^N:z\cdot u=0\bmod q\}.
 \tag{37.5}
\] Let \(\lambda_1(V^*)\) denote its shortest nonzero length.

\textbf{Theorem 1 (classical simulation at separated dual scale).} Fix a
rational \(0<\varepsilon\le1/4\) and an integer \[
 L\ge\frac{48N^2}{\varepsilon^2}.
\] Suppose a written certificate proves \[
                 \lambda_1(V^*)>2L\sqrt N.
 \tag{37.6}
\] There is a bounded classical randomized algorithm which, for every
fixed \(b\), samples a distribution within total variation
\(\varepsilon\) of \(p_b\), uniformly in \(b\). Its bit cost is
polynomial in \(N,L,\log q\), the original written lifts, and
\(\log(1/\varepsilon)\). It forms \(N\) lists of length \(2L+1\), not a
list of \(q\) labels or \((2L+1)^N\) tuples.

The dependence on accuracy is polynomial in \(1/\varepsilon\) through
\(L\). It is not asserted to be merely polynomial in
\(\log(1/\varepsilon)\). The construction samples a measured law; it
does not classically reproduce the pure phase state or an arbitrary
coherent continuation.

We prove the theorem, with a small error reserve useful later, in
Sections 2--5.

\section{2. Separate an integer character from each
coordinate}\label{separate-an-integer-character-from-each-coordinate}

The \(i\)-th physical coordinate runs on the grid of order \[
                      q_i=\frac q{\gcd(u_i,q)}.
 \tag{37.7}
\] In fact \(q_i e_i\in V^*\), so (37.6) implies \(q_i>2L\). In
particular no coordinate is zero modulo \(q\) at this scale. As \(k\)
ranges uniformly modulo \(q\), the value \([ku_i]_q/q\) runs uniformly
through the centered \(q_i\)-grid.

Write \[
                  \frac{bu_i}{q}=h_i+\delta_i,
                  \qquad h_i\in\mathbb Z,\quad
                  |\delta_i|\le\frac12,
 \tag{37.8}
\] using a nearest integer. The reduced denominator divides the odd
number \(q_i\), so no half-integer ambiguity occurs. Since centering
subtracts an integer, the \(i\)-th factor in (37.4) is exactly \[
 e_q(-h_i u_i k)\,g_i(k),\qquad
 g_i(k)=\exp\!\left(-2\pi i\delta_i\frac{[ku_i]_q}{q}\right).
 \tag{37.9}
\] The large integer part has become an exact character. The remaining
parameter \(\delta_i\) lies in a fixed interval.

For an odd integer \(Q\), define the real Dirichlet quotient \[
 D_Q(y)=\frac1Q\sum_{z=-(Q-1)/2}^{(Q-1)/2}e^{-2\pi i yz/Q}
       =\frac{\sin(\pi y)}{Q\sin(\pi y/Q)}.
 \tag{37.10}
\] At a removable singularity use its continuous value. The equality
follows by summing a finite geometric progression; pairing the positive
and negative indices makes the sum real.

On the \(q_i\)-grid, the discrete Fourier coefficients of \(g_i\) are \[
                    D_{q_i}(e+\delta_i),
 \tag{37.11}
\] where \(e\) is represented between \(-(q_i-1)/2\) and \((q_i-1)/2\).
The sign is worth recording. We expand in the positive characters
\(e_q(eu_i k)\), so the coefficient is the average of \(g_i\) against
the negative character; this adds \(e\) to \(\delta_i\).

\section{3. A finite Fejér approximation with a uniform
bound}\label{a-finite-fejuxe9r-approximation-with-a-uniform-bound}

A sharp frequency truncation need not remain bounded by one. Instead use
the Fejér taper \[
 w_L(e)=
 \begin{cases}
  1-|e|/(L+1),&|e|\le L,\\
  0,&|e|>L,
 \end{cases}
\] and set \[
 P_i(k)=\sum_{|e|\le L}a_i(e)e_q(eu_i k),\qquad
 a_i(e)=w_L(e)D_{q_i}(e+\delta_i).
 \tag{37.12}
\] The corresponding kernel on the \(q_i\)-grid is \[
 \sum_{|e|\le L}w_L(e)e^{2\pi i ez/q_i}
 =\frac1{L+1}\left|\sum_{j=0}^{L}e^{2\pi i jz/q_i}\right|^2.
 \tag{37.13}
\] It is nonnegative. Its grid average is one because \(q_i>2L\), so its
only constant character is the term \(e=0\). Convolution with this
kernel is a convex average of values of \(g_i\). Therefore \[
                         |P_i(k)|\le1
 \tag{37.14}
\] at every grid point.

Discrete Parseval gives \[
 \mathbb E_k|g_i(k)-P_i(k)|^2
 =\sum_e|1-w_L(e)|^2|D_{q_i}(e+\delta_i)|^2.
 \tag{37.15}
\] The coordinate need not be independent of any other coordinate: its
own marginal is the uniform grid, which is all this identity uses.

For \(1\le |e|<q_i/2\), we have \[
 |e+\delta_i|\ge |e|-\frac12,\qquad
 |e+\delta_i|\le\frac{q_i}{2}.
\] The inequality \(|\sin(\pi y/q_i)|\ge2|y|/q_i\) on this interval
gives \[
 |D_{q_i}(e+\delta_i)|^2
          \le\frac1{4(|e|-1/2)^2}.
 \tag{37.16}
\] Inside the window, the factor \(1-w_L(e)\) is \(|e|/(L+1)\). Using
\(|e|/(|e|-1/2)\le2\), both signs together contribute at most \[
                     \frac{2L}{(L+1)^2}\le\frac2L.
\] Outside the window the contribution is at most \[
 \frac12\sum_{e=L+1}^{\infty}\frac1{(e-1/2)^2}
 \le\frac1{2(L-1/2)}\le\frac1L.
\] The \(e=0\) error is zero. Hence the exact finite-grid estimate is \[
                    \mathbb E_k|g_i-P_i|^2\le\frac3L.
 \tag{37.17}
\]

\section{4. Why the product distribution becomes
legitimate}\label{why-the-product-distribution-becomes-legitimate}

Let \(|f\rangle=q^{-1/2}\sum_k f_b(k)|k\rangle\). Replace every \(g_i\)
in (37.9) by \(P_i\), keeping the exact common character \[
                   e_q\!\left((\alpha-\sum_i h_i u_i)k\right).
\] Call the resulting, possibly unnormalized, vector \(|P\rangle\).

Telescoping the product gives a sum of \(N\) differences, each
multiplied by factors of modulus at most one. Cauchy--Schwarz and
(37.17) imply \[
 \begin{split}
 d^2:=\||f\rangle-|P\rangle\|^2
 &\le N\sum_i\mathbb E_k|g_i(k)-P_i(k)|^2\\
 &\le\frac{3N^2}{L}.
 \end{split}
 \tag{37.18}
\] There is still no independence assumption on the physical
coordinates.

Now consider the map on integer frequency tuples \[
 [-L,L]^N\cap\mathbb Z^N\longrightarrow\mathbb Z/q,
 \qquad e\longmapsto\sum_i e_i u_i.
 \tag{37.19}
\] It is injective. If two tuples gave the same value, their nonzero
difference would belong to \(V^*\), by (37.5), and would have length at
most \(2L\sqrt N\), contrary to (37.6).

Expand the product in \(|P\rangle\), and apply the plus-sign Fourier
transform. A tuple \(e\) contributes to precisely the output \[
             a=-\alpha+\sum_i h_i u_i-\sum_i e_i u_i\pmod q
 \tag{37.20}
\] with amplitude \(\prod_i a_i(e_i)\). Injectivity says that no other
tuple contributes to that same output. This is the point where possible
coherent collisions have actually been excluded.

Put \[
                       Z_i=\sum_{|e|\le L}|a_i(e)|^2.
\] Then \[
               \||P\rangle\|^2=\prod_i Z_i.
 \tag{37.21}
\] The central coefficient gives a uniform scalar lower bound: \[
 D_{q_i}(\delta_i)\ge\frac{\sin(\pi|\delta_i|)}{\pi|\delta_i|}
                     \ge\frac2\pi,
 \qquad Z_i\ge\frac4{\pi^2}>\frac13.
 \tag{37.22}
\] The continuous value is one when \(\delta_i=0\). In particular
\(|P\rangle\ne0\).

The normalized Fourier law of \(|P\rangle\) is therefore obtained by
independent draws \[
          \Pr[e_i=e]=\frac{|a_i(e)|^2}{Z_i},
 \tag{37.23}
\] followed by (37.20). This conclusion is derived from the actual
phase-vector approximation and the exact injectivity argument. It is not
an assumed physical-dual mixture.

Since \(\|f\|=1\), the triangle and reverse-triangle inequalities give
\[
 \left\||f\rangle-\frac{|P\rangle}{\|P\|}\right\|
 \le d+|1-\|P\||\le2d.
\] Unitary Fourier transformation preserves that bound. Measurement
cannot give total variation larger than the distance of the two
pure-state vectors, so the exact product sampler differs from \(p_b\) by
at most \[
                  2\sqrt3\,\frac{N}{\sqrt L}
                       \le\frac{\varepsilon}{2}.
 \tag{37.24}
\] The possibly enormous tuple space is relevant only to the proof. The
algorithm samples its coordinates separately.

\section{5. Finite arithmetic and a bounded random-bit
implementation}\label{finite-arithmetic-and-a-bounded-random-bit-implementation}

Each array (37.23) has \(W=2L+1\) entries. Its parameters are rational
numbers of polynomial bit length. The trigonometric evaluations can be
certified to absolute error using rational interval arithmetic.
Reduction by integer periods, a polynomial-bit approximation of \(\pi\),
and the ordinary Taylor remainders on a bounded interval suffice.

There is no unpriced ill-conditioning in the sine quotient. A nonzero
\(e+\delta_i\) is separated from zero by at least \(1/q_i\). Its
denominator argument \((e+\delta_i)/q_i\) can be as small as
\(1/q_i^2\), but this costs only \(O(\log q)\) additional precision
bits. The zero case is decided exactly, and the continuous value is
used. The same sine inequality as in (37.16) controls division. Thus a
requested absolute error on \(a_i(e)\), and then on \(|a_i(e)|^2\), has
polynomial bit cost in the displayed parameters.

For completeness, the following allocation leaves room for choosing a
common \(b\) later. Approximate every weight to absolute error \[
                    \eta_{\rm wt}=\frac{\varepsilon}{32NW},
 \tag{37.25}
\] clipping negative approximations to zero. The total scalar-weight
error is at most \(W\eta_{\rm wt}\). By (37.22), the approximate
normalization remains at least \(1/4\). Normalization therefore changes
the probability vector by total variation at most \[
                    4W\eta_{\rm wt}
                      \le\frac{\varepsilon}{8N}.
\] Choose a power of two \(M\ge8NW/\varepsilon\). Round the normalized
probabilities down to integer counts out of \(M\), assigning the
remaining counts to one entry. Their total variation changes by at most
\(W/M\le\varepsilon/(8N)\). A single uniform binary integer in
\(\{0,\ldots,M-1\}\), with a cumulative-count lookup, samples this
dyadic law in bounded time. No rejection loop is needed.

The joint numerical error across \(N\) independent coordinate draws is
at most \(\varepsilon/4\). Adding (37.24) proves the stronger per-\(b\)
bound \[
                   \operatorname{TV}(\widetilde p_b,p_b)
                         \le\frac{3\varepsilon}{4}
                         \le\varepsilon.
 \tag{37.26}
\] Only \(N(2L+1)\) weights are stored. The product \(\prod_iZ_i\) is
never formed or used as a rejection probability.

The common value \(b\) also has a bounded implementation. Given a power
of two \(M_b\), draw \(U\) uniformly from \(\{0,\ldots,M_b-1\}\) and set
\(b=\lfloor qU/M_b\rfloor\). Each output has either
\(\lfloor M_b/q\rfloor\) or \(\lceil M_b/q\rceil\) preimages. Its total
variation from uniform is at most \(q/M_b\). Choosing
\(M_b\ge q/\delta_b\) therefore costs \(O(\log q+\log(1/\delta_b))\)
bits and supplies any declared allowance \(\delta_b\).

Uniformity of (37.26) in \(b\) permits the same common \(b\) to be
reused in several conditionally independent draws. If there are \(s\)
samples, their joint variation is at most \[
                         \delta_b+\frac{3s\varepsilon}{4}.
 \tag{37.27}
\] This proves Theorem 1 with a bounded clock and an explicit joint
error reserve.

\section{6. A fully classical forward operation on every compiled
input}\label{a-fully-classical-forward-operation-on-every-compiled-input}

Recall the deterministic same-rank cyclic compiler used in Chapter 36.
After a coefficient-metric reduction with the original integer grade
gap, it has an integral source \(L_0\subset R^r\) of index \(d_0\) and a
near-scalar map \[
 F=sI+W_0,\qquad V=F^{-1}L_0,\qquad
 \lambda_1(V^*)\ge\frac{s-\|W_0\|_{\rm op}}{d_0}.
 \tag{37.28}
\] The admissible scalar parameter lies in an explicitly computed
factor-free progression. The least member above any binary lower bound
is obtained by integer division. Thus (37.6) can be enforced by
polynomially many additional bits, together with any other proved cutoff
gates. The original-word inverse and the assertion that a compiled first
maps to an original first are retained. Different original ties may have
different compiled costs.

For fixed native rank \(r\), put \(m=r+1\). The forward tag construction
uses a dyadic \(\eta\) with \(q^{-1/N}\le\eta<2q^{-1/N}\), then \[
 \tau=64(m+1)nN\eta,\qquad B=4mnq^2\tau^2.
\] Its target is the actual module \[
 \mathcal M=qR^m+Re_-(A_1,\ldots,A_m),\qquad
 g(\mathcal M)\ge q^{\,2-2/(nm)},
 \tag{37.29}
\] where \(A_s=a_s-a_0\) and \(e_-\) is the idempotent at
\(\zeta=t^{-1}\). Under the separate LLL gate \[
                       2^{nm+1}B<q^{\,2-2/(nm)},
 \tag{37.30}
\] the classical last-Gram--Schmidt-prefix reader gives a saturated
proper marked section containing every \(B\)-short tag. Its proof and
exact original-bit bounds are in Chapter 36.

Use Theorem 1 for each of the \(m+1\) conditional samples, with \[
 \varepsilon=\frac1{100(m+1)},\qquad \delta_b=\frac1{400}.
\] Equation (37.27) bounds the joint error by \(1/100\). The necessary
\(L\) is polynomial in \(N\) for fixed \(r\). Deterministic compilation
enforces both (37.6) and (37.30); LLL, field closure and HNF then have
polynomial bit cost on every sampled branch. No integer factorization is
used.

\textbf{Corollary 2 (classical all-input tag sections).} At fixed native
rank, the stronger-scale forward operation of Chapter 36 has a bounded
classical randomized polynomial-time implementation in the original
written input length. For a fixed first of the compiled source, its
nonzero tag is captured by the returned proper target section with
probability at least \[
                         \frac{103}{400}-\frac1{100}>\frac15.
 \tag{37.31}
\] Every returned section is exact for its actual sampled target. The
algorithm does not recognize useful capture.

This corollary does not say that the inverse image in the original
source is proper. It also does not price a complete original-word
reader, a useful paired-ideal cut, or an arbitrary coherent
continuation. Repetition gives a bank whose chance of containing a
capturing branch increases; it does not identify that branch. The
original quantum implementation remains valid at its original scales,
where the extra separation (37.6) may not have been checked.

\section{7. In unary rank the paired scale already
suffices}\label{in-unary-rank-the-paired-scale-already-suffices}

For the rest of the chapter take \(r=1\), and write \[
                              Q=q^{1/n}.
\] This real number is used in inequalities, not as an additional exact
algebraic input. The corresponding comparisons can be made by integer
powers.

The normalized trace pairing makes \(R\) selfdual. Thus the Euclidean
dual of the fractional ideal \(V\) is \(\bar V^{-1}\), an ideal of norm
\(q\). For every nonzero \(z\in V^*\), the inclusion \((z)\subset V^*\)
gives \(|N_{K/\mathbb Q}(z)|\ge q\). Applying AM--GM to its conjugate
squares yields \[
                       q_0(z)\ge q^{2/n},
                       \qquad \lambda_1(V^*)\ge Q.
 \tag{37.32}
\] No shortest-vector computation is used.

The paired construction of Chapter 36 takes \(m=2\), \(\eta\ge Q^{-1}\),
\(\tau=192n^2\eta\), and squared cap \[
 E=n\eta^2+8n\tau^2
       =(n+294912n^5)\eta^2<Q^{-1}.
 \tag{37.33}
\] In particular \[
                              Q>294912n^5.
 \tag{37.34}
\] For dyadic \(n\ge4\), choose \[
       \varepsilon=\frac1{300},\qquad
       L=48n^2\,300^2=4320000n^2.
\] Then \[
        2L\sqrt n=8640000n^{5/2}<294912n^5<Q.
 \tag{37.35}
\] The strict comparison already holds at \(n=4\), and its ratio
increases thereafter. Equations (37.32)--(37.35) prove the separation
hypothesis of Theorem 1. There is no additional height condition.

Using the finite allocation of Section 5, each conditional draw has
variation at most \(1/400\). All three unary samples together contribute
at most \(3/400\), and a common \(b\) within variation \(1/400\) gives
the complete \(1/100\) allowance. The same \(L\) and the constants in
(37.35) are retained. Degree two is a fixed-dimensional ordinary
terminal; no asymptotic assertion from (37.35) is needed there.

At the original paired scale (37.33), the Fourier part is therefore
classical. The canonical-prefix readout is still the quantum
quasipolynomial procedure in that version. At the stronger gate
\(2^{2n+1}E<Q^{-1}\), the LLL reader is classical too. Neither statement
supplies a positive probability of a proper original cut.

\section{8. A comparison model that makes every actual first-pair
neutral}\label{a-comparison-model-that-makes-every-actual-first-pair-neutral}

We next use the approximation as a mathematical comparison, without
claiming an efficient enumeration at its chosen window size. Suppose
\(Q\ge16n\), and set \[
                        L=\left\lfloor\frac{Q}{8n}\right\rfloor.
 \tag{37.36}
\] Then \(L\ge Q/(16n)\), and \[
                   2L\sqrt n\le\frac{Q}{4\sqrt n}<Q
                                      \le\lambda_1(V^*).
\] The approximation and injectivity proofs of Sections 3--4 apply at
this finite \(L\), even if its numerical size is too large for a
polynomial-time implementation. Exact scalar weights define an exact
comparison distribution.

Its single-sample variation from the true conditional Fourier law is at
most \(2\sqrt3\,n/\sqrt L\), by the first inequality in (37.24). Two
samples at the same \(b\) therefore have joint variation at most \[
                  \frac{4\sqrt3\,n}{\sqrt L}
                         \le\frac{16\sqrt3\,n^{3/2}}{\sqrt Q}.
 \tag{37.37}
\] The estimate is uniform in \(b\), so averaging over the actual common
\(b\) does not change it.

In this comparison model, two exact sampled frequency tuples satisfy \[
 A=a_1-a_0=\sum_{j<n}z_j u_j\pmod q,\qquad
 z_j=e_{0,j}-e_{1,j},\qquad |z_j|\le2L.
 \tag{37.38}
\] The known character terms cancel because the samples share the same
\(b\). Let \(a_*\) be the unit unary amplitude, \(u_j=a_*t^j\bmod q\),
and put \[
                          T_z=\sum_{j<n}z_j\zeta^{-j}\in R.
 \tag{37.39}
\] Since the label action is evaluation at \(\zeta=t^{-1}\), \[
 T_z(t^{-1})=\sum_jz_jt^j=A/a_*\pmod q.
\] Consequently \[
                 T_zV\subset V,\qquad
                 (T_z-A/a_*)V\subset R.
 \tag{37.40}
\] The second inclusion means any integer lift of the displayed residue;
changing that lift by a multiple of \(q\) does not change the inclusion.
It holds for all of \(V\), including words with nonunit labels.

Minkowski's cube bound gives \(\|x\|\le\sqrt n/Q\) for every first \(x\)
of \(V\). A coefficient of the negacyclic product \(T_zx\) is a signed
scalar product of two coefficient vectors. Cauchy--Schwarz, rather than
an \(\ell^1\) bound, gives \[
 \left|\operatorname{coeff}_j(T_zx)\right|
 \le\|z\|_2\|x\|_2
 \le (2L\sqrt n)\frac{\sqrt n}{Q}
 =\frac{2nL}{Q}\le\frac14.
 \tag{37.41}
\] The actual centered tag of Chapter 36 satisfies \[
 Y(x)/q\equiv T_zx\pmod R.
\] Both sides have coefficients on the \(q^{-1}\mathbb Z\) grid, and
(37.41) places the right side strictly inside its centered interval.
Hence \[
                              Y(x)/q=T_zx
 \tag{37.42}
\] simultaneously for every first \(x\). No union bound over a shortest
shell is involved.

Recall the exact paired candidate. For \(c=A/a_*\bmod q\), the pair
lattice is \[
 L_c=\{(x,v)\in V^2:v-cx\in R\}.
\] A rank-one saturated section with nonzero first projection has span
\(K(1,T)\), and its original projection is \[
                 C=\{x\in V:Tx\in V,\ (T-c)x\in R\}.
 \tag{37.43}
\] If that line captures the actual pair \((x,Y(x)/q)\) of any nonzero
first, (37.42) forces \(T=T_z\). Equations (37.40) then imply \(C=V\).
This statement is deterministic for every frequency tuple drawn from the
comparison model; it does not use a complete original basis or a
cap-linearization test.

\section{9. The scope and size of the neutrality
estimate}\label{the-scope-and-size-of-the-neutrality-estimate}

For one fixed pair of conditional samples, the event that some first's
actual tag pair is captured by a proper paired candidate has probability
zero in the comparison model. Total variation bounds the probability of
every event, whether or not the event can be recognized efficiently.
Thus (37.37) gives the following statement for the ideal original
zero-offset law: \[
 \Pr\!\left[
 \begin{array}{c}
 \text{some first's actual pair is captured}\\
 \text{and the resulting }C\ne V
 \end{array}\right]
 \le
 \min\!\left(1,\frac{16\sqrt3\,n^{3/2}}{\sqrt Q}\right).
 \tag{37.44}
\] Any declared implementation variation and readout-error allowance is
added separately. The proof applies to either correct rank-one reader of
Chapter 36.

This event is narrower than mere retention of a first in \(C\). A line
could contain \((x,Tx)\) for a first \(x\), while its second coordinate
differs from the particular tag \(Y(x)/q\) and its graph norm lies
outside the protected pair cap. Such accidental retention is not bounded
by (37.44).

At the original paired scale, (37.34) gives the concrete consequence \[
 \Pr[\text{proper actual-pair capture}]
       <\frac{16\sqrt3}{\sqrt{294912}}\frac1n
        =\frac{\sqrt6}{48n}.
 \tag{37.45}
\] This is an upper bound of inverse-polynomial order. It does not
preclude a useful inverse-polynomial lower bound at an intermediate
scale; no such lower bound has been proved here.

The stronger LLL paired gate is \(2^{2n+1}E<Q^{-1}\). Together with the
lower bound on \(E\) in (37.33), it implies \[
                  Q>2^{2n+1}\,294912n^5.
\] Consequently the ideal-law bound becomes \[
       \Pr[\text{proper actual-pair capture}]
          <\frac{\sqrt6}{48n}\,2^{-n-1/2}.
 \tag{37.46}
\] At this scale the particular proved capture route cannot have an
inverse-quasipolynomial success lower bound. The conclusion does not
exclude another observable, another original-word reader, useful
accidental retention, or coherent operations beyond the measured sample
law. Nor does a finite total-variation allowance by itself turn the
upper bound into an efficient exact search algorithm.

\section{10. Dependencies and the remaining
operation}\label{dependencies-and-the-remaining-operation}

The source of the cyclic presentation and its adjustable deterministic
scale is the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SAME_RANK_CYCLIC_CUBE.md}{same-rank
cyclic-cube compiler}, reviewed SHA256
4f5ccf2a\allowbreak{}5666a23d\allowbreak{}c91a81eb\allowbreak{}74285982\allowbreak{}8f41d7c4\allowbreak{}9e625ebf\allowbreak{}c091b697\allowbreak{}b690c130.
Chapter 36 proves the actual conditional Fourier law, the tag capture
constant, both section readers, and the precise paired projection
(37.43). The present chapter supplies a classical sampler for that
measured law at the stated separation; the Fejér estimates and finite
arithmetic are proved above.

The complete analytical source is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/CLASSICAL_SIMULATION_OF_ZERO_OFFSET_FOURIER_CARRIES.md}{Classical
simulation of zero-offset Fourier carries}. The manuscript review
records the exact source version and the finite-clock clarification;
publication metadata does not change the proof.

Classical replacement of the Fourier stage strengthens the
implementation theorem but does not supply the missing useful original
step. At a sufficient scale, one can sample a candidate target section,
or a paired ideal, at bounded classical polynomial cost. One still needs
a proved original minimum-preserving progress event with adequate
probability, or another complete original-word reader. A quantum circuit
can also retain coherence that a classical measured-law sampler does not
reproduce; no claim about such a continuation follows from this chapter.

\chapter{38. Weighted Fourier pairs and the original shortest-word
problem}\label{weighted-fourier-pairs-and-the-original-shortest-word-problem}

Working Chapter 38, 11 December 2026.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FOURIER_CARRY_SAMPLING_AND_EQUATIONS_ON_AN_ORIGINAL_MINIMUM.md}{Chapter
36} constructs an actual pair consisting of an unknown original shortest
word and a Fourier-derived tag. A short pair lies in an acquired field
line, and that line projects to a computable subideal of the original
source. The source word and its tag need not have comparable norms.
Giving both coordinates the same weight therefore imposes a stronger
determinant condition than necessary.

This chapter balances the two coordinates. It also estimates the squared
norm of the entire tag directly, instead of requiring a simultaneous
small bound on every coordinate. The resulting sufficient scale is
\(q^{1/n}>2048n^{5/2}\). All constants are explicit, the metric is
rational, and neither the shortest word nor its label is supplied to the
algorithm.

The conclusion remains a one-step acquisition theorem. With a paid
constant probability, the output contains a fixed unknown original
first. The acquired subideal may be the whole source. A probability of
obtaining a \textbf{proper} subideal while retaining a first is a
further requirement, and is not proved here.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLASSICAL_SIMULATION_OF_FOURIER_CARRY_SAMPLING.md}{Chapter
37} also shows that the measured Fourier distribution can be classical
at appropriate scales. We keep that implementation issue separate from
original-lattice progress.

\section{1. The actual unary source and Fourier
pair}\label{the-actual-unary-source-and-fourier-pair}

Let \(n\ge2\) be dyadic, let \(K=\mathbb Q(\zeta_{2n})\), and put
\(R=\mathbb Z[\zeta]\). The coefficient metric is \[
 q_0(x)=\frac1n\operatorname{Tr}_{K/\mathbb Q}(x\bar x).
 \tag{38.1}
\] In the standard power basis this is the ordinary sum of squared
coefficients.

The written source is the fractional ideal \[
 V=R+\mathbb Z\,u/q,\qquad
 u_j\equiv a_*t^j\pmod q,\qquad
 t^n=-1\pmod q,
 \tag{38.2}
\] where \(q>1\) is odd and \(a_*\) is a unit modulo \(q\). Its length
covolume is \(1/q\), and \(V/R\) is cyclic of order \(q\). Write
\(\ell:V\to\mathbb Z/q\) for the label relative to the generator
\(u/q\), and set \[
                         Q=q^{1/n}.
\] This last quantity is convenient for analysis; the algorithm will
test its gates by rational arithmetic.

For an integer \(z\), let \([z]_q\) be its representative between
\(-(q-1)/2\) and \((q-1)/2\). The centered source word of label \(k\) is
\(x(k)=[ku]_q/q\). The geometric residue strings imply that
\(S=\|u\|^2/q\) is integral. If \[
 R(k)=\sum_i u_i\,\operatorname{round}(ku_i/q),
 \qquad D(k)=R(k)-Sk/2\pmod q,
\] the half in \(D(k)\) means multiplication by \(2^{-1}\bmod q\). The
actual conditional law is \[
 p_b(a)=\left|\frac1q\sum_{k\bmod q}
              \exp\!\left(\frac{2\pi i}{q}(ak+bD(k))\right)\right|^2.
 \tag{38.3}
\] It is the normalized zero-offset Fourier law already constructed in
Chapter 36. We do not replace it by a random-offset mixture.

Fix any shortest nonzero word \(w\in V\). Suppose that a positive
rational \(U<1\) bounds \(q_0(w)\). Then \(w\notin R\), since every
nonzero integral coefficient word has squared norm at least one.
Moreover, each coefficient of \(w\) is centered: subtracting an integral
coordinate vector would otherwise shorten it. Thus \(w=x(l)\) for a
nonzero label \(l=\ell(w)\). This label can be a nonunit.

Choose uniform \(b\bmod q\), then take two independent conditional
samples \(a_0,a_1\) from \(p_b\). Put \[
 A=a_1-a_0\pmod q,\qquad
 r_j=\frac{[At^{-j}l]_q}{q},\qquad
 v=\sum_{j<n}r_j\zeta^{-j}.
 \tag{38.4}
\] The algorithm does not know \(l,w\), or \(v\). It knows the sample
difference \(A\), which is enough to construct the paired lattice below.

The exact residue identity is \[
                v\in V,\qquad v-cw\in R,\qquad
                c\equiv A a_*^{-1}\pmod q.
 \tag{38.5}
\] To see the normalization, rewrite the negative powers in \(qv\) in
the ordinary power basis. Its \(i\)-th coefficient modulo \(q\) is
\(Al\,t^i\), using \(t^n=-1\) at the signed seam. The corresponding
coefficient of \(qw\) is \(l a_*t^i\). Their difference after
multiplication by \(c\) is zero modulo \(q\). This proves (38.5) without
cancelling \(l\).

In particular, the construction never divides by an unknown first label.
The only inverse in \(c\) is that of the supplied unit \(a_*\).

\section{2. A weak tail for one difference
reading}\label{a-weak-tail-for-one-difference-reading}

Write \(\epsilon=\|w\|_1\), and let \(\bar\epsilon\ge\epsilon\) be a
known rational bound. The wrap estimate of Chapter 36 says the
following. For each rotation \(\zeta^j w\), each fixed \(b\), and every
positive integer \(h\), the phase reading \[
 Z_j=\frac{a t^{-j}l+b t^j d(w)}q\pmod{\mathbb Z}
\] from one sample satisfies \[
 1-\operatorname{Re}\mathbb E e^{2\pi i h Z_j}
                         \le2h\epsilon.
 \tag{38.6}
\] Here \(d(w)=D(l)\), with the same discriminant convention as Chapter
36. The bound comes from telescoping a translation by the centered word;
the exceptional wrap fraction is at most its coefficient
\(\ell^1\)-norm. Rotation preserves that norm.

Let \(\varphi_h=\mathbb E e^{2\pi i h Z_j}\). Conditional independence
of \(a_0,a_1\) gives characteristic function \(|\varphi_h|^2\) for their
difference. The common \(b\)-term cancels, leaving \(r_j\) modulo one.
Since \(|\varphi_h|\le1\), \[
 1-|\varphi_h|^2
       \le2(1-\operatorname{Re}\varphi_h),
\] and therefore \[
              1-\mathbb E\cos(2\pi h r_j)\le4h\epsilon.
 \tag{38.7}
\] This is a direct estimate for the difference. It avoids a union bound
on two separately centered phase readings.

We turn (38.7) into a tail bound. Let \(0<t\le1/2\), and choose
\(H=\lceil1/t\rceil\). If a circle point \(z\) has distance at least
\(t\) from zero, the finite geometric sum gives \[
 \left|\frac1H\sum_{h=1}^H e^{2\pi i h z}\right|
 \le\frac1{H|\sin\pi z|}
 \le\frac1{2Ht}\le\frac12.
\] Hence the average of \(1-\cos(2\pi h z)\) over these \(h\) is at
least \(1/2\). Averaging (38.7) and applying this lower bound yields \[
 \Pr[|r_j|\ge t\mid b]
     \le4\epsilon(H+1)
     \le\frac{8\epsilon}{t}.
 \tag{38.8}
\] The last inequality uses \(H+1\le1/t+2\le2/t\). For \(t>1/2\) the
left side vanishes, so the same upper bound remains valid. Nothing in
this argument assumes independence between different rotations.

\section{3. From coordinate tails to the whole tag
norm}\label{from-coordinate-tails-to-the-whole-tag-norm}

A simultaneous coordinate bound would pay for the worst coordinate at
every rotation. We instead estimate the squared norm directly. For any
deterministic real vector \(r\) and \(B>0\), \[
 {\bf1}_{\sum_j r_j^2>B}
                  \le\sum_j\min(1,r_j^2/B).
 \tag{38.9}
\] If one coordinate exceeds \(\sqrt B\), one summand on the right is
already one. Otherwise the right side equals \(\sum_jr_j^2/B\), which
exceeds one on the indicated event.

For a random variable between zero and one, its expectation is the
integral of its tail probability. Since the powers \(\zeta^{-j}\) are an
orthonormal coefficient basis, \(q_0(v)=\sum_jr_j^2\). Thus (38.8) and
(38.9) give \[
 \begin{aligned}
 \Pr[q_0(v)>B\mid b]
 &\le\sum_{j<n}\int_0^1
       \Pr[|r_j|>\sqrt{Bs}\mid b]\,ds\\
 &\le\sum_{j<n}\int_0^1
                \frac{8\epsilon}{\sqrt{Bs}}\,ds
 \le\frac{16n\epsilon}{\sqrt B}.
 \end{aligned}
 \tag{38.10}
\] The integrand is integrable at zero. Where the displayed probability
estimate exceeds one, replacing it by one would only improve the result.
This calculation uses linearity of expectation, not independence of the
coordinates.

Choose a rational \(0<\beta<8/25\), and define the rational squared cap
\[
                   B_v=\left(\frac{16n\bar\epsilon}{\beta}\right)^2.
 \tag{38.11}
\] Then \(q_0(v)\le B_v\) except with probability at most \(\beta\),
uniformly in \(b\).

The nonzero-event theorem of Chapter 36, under
\(\lambda_1(V^*)>2\sqrt n\), gives \[
                         \Pr[Al\ne0]\ge8/25.
 \tag{38.12}
\] It applies to these same two samples, including when \(l\) is a
nonunit. The event \(Al\ne0\) is exactly \(v\ne0\). Subtracting the
norm-failure event, without any independence assumption, gives \[
             \Pr[v\ne0,\ q_0(v)\le B_v]\ge8/25-\beta.
 \tag{38.13}
\]

\section{4. The actual paired lattice and its balanced
metric}\label{the-actual-paired-lattice-and-its-balanced-metric}

From the known sample difference compute \(c\) in (38.5), and construct
\[
                L_c=\{(x,y)\in V^2:y-cx\in R\}.
 \tag{38.14}
\] This is a written \(R\)-module of native rank two. The map
\(V^2\to V/R\), \((x,y)\mapsto y-cx+R\), is onto, regardless of whether
\(c\) is a unit. Consequently \(L_c\) has index \(q\) in \(V^2\). Since
\(V\) has length covolume \(q^{-1}\), the unweighted length covolume of
\(L_c\) is \(q^{-1}\).

Give it the rational metric \[
 q_\rho(x,y)=q_0(x)+\rho q_0(y),\qquad
                         \rho=U/B_v.
 \tag{38.15}
\] The weight makes the two known contributions to the pair cap equal:
\[
                q_\rho(w,v)\le U+\rho B_v=2U=:E
 \tag{38.16}
\] on (38.13). This is balancing of supplied bounds, not optimization
using the unknown word.

For clarity, length covolume is the square root of the determinant of a
Gram matrix. In an ordinary \(D\)-dimensional lattice its squared
normalized determinant is the \(2/D\)-th power of that length covolume.
Here \(D=2n\). Weighting the second \(n\)-dimensional block by \(\rho\)
multiplies length covolume by \(\rho^{n/2}\). Therefore \[
            g_\rho(L_c)=\bigl(q^{-1}\rho^{n/2}\bigr)^{1/n}
                        =\frac{\sqrt\rho}{Q}.
 \tag{38.17}
\] The square root is only a way of expressing the determinant. The
actual written Gram is rational; no field square-root input is required.

Use the complete-prefix algorithm proved in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31}, with the retention interface of Chapter 36. A complete canonical
prefix through squared cutoff \(E\) contains every pair of squared norm
at most \(E\). If \(E<g_\rho(L_c)\), that prefix is proper: if all its
canonical slopes lay below the cutoff, their determinant average could
not exceed it. In native rank two a proper prefix has rank at most one.

The required gate is \[
 2U<\frac{\sqrt{U/B_v}}Q
 \quad\Longleftrightarrow\quad
                   2\sqrt{UB_v}<Q^{-1}.
 \tag{38.18}
\] Its exact rational test is \[
                         q^2(4UB_v)^n<1.
 \tag{38.19}
\] Thus neither the \(n\)-th root \(Q\) nor an approximate comparison of
real determinants is part of the input.

On (38.13), the proper prefix contains \((w,v)\) with both coordinates
nonzero. Its span is therefore a graph \(K(1,T)\) with \(T\ne0\). The
multiplier \(T\) is computed from a written direction of this line.
Empty, vertical and other rejected branches are processed at the same
bounded cost.

\section{5. Returning to the original
metric}\label{returning-to-the-original-metric}

Saturating the field line in the actual module \(L_c\) gives \[
 L_c\cap K(1,T)=\{(x,Tx):x\in C\},\qquad
 C=\{x\in V:Tx\in V,\ (T-c)x\in R\}.
 \tag{38.20}
\] The ideal \(C\) is computed by exact intersections or integer normal
forms. Its metric is the original \(q_0\), not the weighted graph
metric. On the capture event it contains \(w\), and since
\(C\subseteq V\), \[
                              \mu(C)=\mu(V).
 \tag{38.21}
\]

The following distinctions are essential. The algorithm can test
membership, equality \(C=V\), and the index \(J=[V:C]\). It does not
thereby test whether the unknown first was captured. A proper ideal
obtained on a miss branch may omit every first. Conversely, a
successfully captured pair can give \(C=V\).

As already proved in Chapter 36, the exact original determinant change
is \[
                         g(C)=g(V)J^{2/n}.
 \tag{38.22}
\] On a genuine hit this improves the normalized original minimum by
that measured factor. The bound \(J\le n^{n/2}\) also holds on every
hit: ideal integrality and AM--GM give \(q_0(w)\ge g(C)\), whereas
Minkowski gives \(\mu(V)\le n g(V)\). This is a bound on the index and
its encoding, not permission to enumerate all its cosets.

No label-unit hypothesis was used in (38.20)--(38.22). In particular, we
must not infer \(C=V\) from \(T\in R\) merely by cancelling the first
label. The implication \(C=V\Rightarrow T\in R\) always holds; its
converse on a captured pair needs the additional congruence on all of
\(V\), or the unit-label argument supplied in Chapter 36.

Repeating trials gives more candidate ideals, each with exact membership
data. It does not justify intersecting candidates from different trials:
their capture events need not protect the same first. Nor does
postselecting proper candidates preserve the unconditional capture
probability. A recursive original solver needs a separately proved
progress and retention argument.

\section{6. Explicit parameters and success
probability}\label{explicit-parameters-and-success-probability}

Choose a positive dyadic rational \(\eta\) such that \[
                       Q^{-1}\le\eta<2Q^{-1}.
\] Integer powering comparisons find such a number at polynomial written
cost. Minkowski and Cauchy--Schwarz give \[
 \mu(V)\le n/Q^2,\qquad
 \|w\|_1\le\sqrt n\,\|w\|,
\] so take \[
 U=n\eta^2,\qquad \bar\epsilon=n\eta,\qquad \beta=1/16.
\] The resulting values are \[
 B_v=65536n^4\eta^2,\qquad
 \rho=\frac1{65536n^3},\qquad E=2n\eta^2.
 \tag{38.23}
\] Equation (38.18) becomes \[
                       512n^{5/2}\eta^2<Q^{-1}.
 \tag{38.24}
\] It is still tested by (38.19). The simpler sufficient bound \[
                             Q>2048n^{5/2}
 \tag{38.25}
\] follows from \(\eta<2/Q\). It also gives \(U<1\) and \(Q>2\sqrt n\),
covering the premises used above. In fact the exact gate alone covers
them: \(\eta\ge Q^{-1}\) in (38.24) forces \(Q>512n^{5/2}\), and the
same inequality gives \(U<1/(512n^{3/2}Q)<1\). The dual lower bound
\(\lambda_1(V^*)\ge Q\) is the unary ideal AM--GM estimate proved in
Chapter 37.

The ideal-law probability of nonzero capture is \[
                       \frac8{25}-\frac1{16}=\frac{103}{400}.
\] Allocate total variation at most \(1/100\) to the joint sampling of
\(b,a_0,a_1\), and recognized canonical-algorithm failure at most
\(1/100\). The paid capture probability is then at least \[
                             \frac{95}{400}>\frac15.
 \tag{38.26}
\] The statement holds for any fixed original first; it does not require
the algorithm to name that first before sampling.

\textbf{One-step theorem.} On a written unary cyclic source satisfying
the exact gate (38.19) with parameters (38.23), the bounded computation
outputs exact original candidates such that, with probability at least
(38.26), one candidate is obtained from a nonzero actual tag pair of the
fixed first and retains that first. The native rank of the canonical
query is two. No lower bound is asserted for the joint event that this
capture occurs and \(C\ne V\).

For comparison, balancing the older coordinate-union bound
\(B_{\mathrm{old}}=294912n^5\eta^2\) would give
\(\rho_{\mathrm{old}}=1/(294912n^4)\) and sufficient scale
\(Q>3072\sqrt2\,n^3\). The whole-vector quantile improves the sufficient
power from three to five-halves.

\section{7. Classical line extraction and written
costs}\label{classical-line-extraction-and-written-costs}

A separate stronger gate lets ordinary LLL replace the canonical query:
\[
                    2^{2n+1}E<g_\rho(L_c).
 \tag{38.27}
\] Its rational test is \[
                    q^2\bigl(2^{4n+2}\,4UB_v\bigr)^n<1.
 \tag{38.28}
\] Here is the relevant short-prefix argument. Compute an ordinary
\(3/4\)-LLL basis of the rational weighted lattice in dimension \(2n\).
Let \(k\) be the last Gram--Schmidt index whose squared length is at
most \(E\). Every vector of squared norm at most \(E\) belongs to the
span of the first \(k\) basis vectors: its last nonzero integral basis
coefficient contributes at least the corresponding squared Gram--Schmidt
length.

LLL's consecutive Gram--Schmidt inequality and size reduction bound the
squared norm of every vector in this prefix basis by \(2^{2n+1}E\). If
their \(K\)-span had rank two, two \(K\)-independent prefix vectors and
their marked rotations would generate a full sublattice of \(L_c\).
Hadamard would then give \[
                            g_\rho(L_c)\le2^{2n+1}E,
\] contrary to (38.27). The marked closure is therefore a line on every
captured nonzero-pair event. Its saturation yields (38.20). It need not
equal the canonical prefix; its retention and rank properties suffice.

A sufficient scale for this version is \[
                       Q>2^{2n+1}\,2048n^{5/2}.
 \tag{38.29}
\] The additional required binary height is polynomial in \(n\). No
algorithm enumerates to the numerical value of \(q\).

All exact module construction, rational Gram arithmetic, saturation,
ideal intersection, index computation and LLL work is classical
polynomial in the written data. The weight in (38.23) adds only
\(O(\log n)\) bits. At (38.19) the canonical computation retains its
previously proved fixed-native-rank quasipolynomial cost, with a fixed
polynomial exponent in original bit length. Every false or vertical
trial is included.

The bounded quantum Fourier circuit of Chapter 36 implements the joint
law when no classical certificate is used. For an entirely classical
version, also require the actual separation certificate of Chapter 37.
The sufficient scale (38.29) implies the numerical certificate below for
dyadic \(n\ge8\); it can be imposed separately at the two smaller fixed
degrees. The resulting one-step candidate computation is classical
polynomial time.

These statements do not assume that a compiler can place \(Q\) in a
specified short interval. The deterministic compiler can exceed a
prescribed lower bound at polynomial written cost. That does not give a
matching upper bound on its attained scale.

\section{8. Classical sampling and actual frequency
collisions}\label{classical-sampling-and-actual-frequency-collisions}

For the two-sample operation, use the Chapter 37 sampler with
\(\varepsilon=1/200\) and \[
                           L=1920000n^2.
\] Its analytical error per conditional sample is at most
\(\varepsilon/2\); take numerical error at most \(\varepsilon/4\). Two
conditional samples then contribute \(3/400\). An additional \(1/400\)
for the common \(b\) gives the joint \(1/100\) allowance used in
(38.26).

The AM--GM dual certificate \(\lambda_1(V^*)\ge Q\) makes the required
finite-frequency injection hold under \[
                           Q>3840000n^{5/2}.
 \tag{38.30}
\] The bounds (38.25) and (38.30) leave a nonempty numerical interval.
This only says that weighted capture does not imply this particular
universal separation certificate. It does not exhibit an attained source
with interfering aliases in that interval.

The exact collision criterion is a nonzero vector \[
                       z\in V^*\cap[-2L,2L]^n.
 \tag{38.31}
\] Indeed, two frequency tuples in \([-L,L]^n\) give the same syndrome
precisely when their difference belongs to \(V^*\). Every integral
vector in the larger box is a difference of two such tuples. A written
\(z\) is consequently a directly checkable collision certificate.
Failure of the stronger Euclidean inequality
\(\lambda_1(V^*)>2L\sqrt n\) is not itself such a certificate.

For unit taps and \(b\ne0\bmod q\), each residual
\(\delta_i=bu_i/q-h_i\) in the Fejér construction is nonintegral. Thus
every scalar coefficient in its retained window is nonzero. A witness
(38.31) gives a collision of nonzero product amplitudes. Cross terms may
still cancel after summation, so this does not by itself quantify a
difference between two probability laws or yield a useful original pair.

There is an additional qualification for canonical sources. Suppose the
actual scalar compiler has \[
 V=F^{-1}I,\qquad I\bar I=R,\qquad
 a\le|\sigma F|^2\le b\ \text{at every embedding},\qquad
 \kappa=b/a.
\] Then \(I\) is selfdual in the normalized trace metric,
\(Q^2=|N(F)|^{2/n}\), and \(V^*=\bar F I\). Since \(a\ge Q^2/\kappa\),
\[
                      \lambda_1(V^*)\ge Q\sqrt{\mu(I)/\kappa}.
 \tag{38.32}
\] At the sufficient scale (38.25), the condition \[
                             \mu(I)/\kappa\ge1875^2
 \tag{38.33}
\] already implies the classical separation bound \(3840000n^{5/2}\).
This uses the exact ratio \(3840000/2048=1875\).

A near-flat scalar compiler on a family with growing linear normalized
minimum therefore eventually lies in this classically simulable regime
even at the improved sufficient scale. This conclusion concerns that
actual scalar presentation. It neither applies automatically to every
cyclic ideal nor excludes useful nonlinear centering in a classically
sampled law.

\section{9. The actual-pair neutrality bound and the remaining
step}\label{the-actual-pair-neutrality-bound-and-the-remaining-step}

Chapter 37 proves, for the ideal zero-offset law and one fixed pair of
conditional samples, \[
 \Pr[\text{some first's actual pair is captured and }C\ne V]
 \le\min\!\left(1,\frac{16\sqrt3\,n^{3/2}}{\sqrt Q}\right).
 \tag{38.34}
\] Its comparison model has an integral multiplier that agrees with the
centered tag throughout the entire first ball. Consequently the bound is
simultaneous over all firsts and needs no union bound on their number.
It applies to either correct line reader used here.

The weighted LLL gate (38.27), together with \(\eta\ge Q^{-1}\), forces
\[
                         Q>2^{2n+1}\,512n^{5/2}.
\] Substituting in (38.34) gives \[
 \Pr[\text{proper actual-pair capture}]
                  <\frac{\sqrt3}{2}\,n^{1/4}2^{-n}.
 \tag{38.35}
\] Declared implementation and readout errors are added separately. This
estimate concerns actual centered-tag capture. A candidate may retain a
first through a different second coordinate outside the protected graph
cap; such accidental retention is not bounded by (38.35). Alternative
observables and arbitrary coherent continuations are also outside this
comparison.

At the weaker weighted canonical scale, the same upper bound is
generally vacuous. A useful intermediate operation remains possible. The
missing claim is precise: acquire an actual cyclic source at an
appropriate scale and prove a sufficiently large probability that its
short captured pair has a \textbf{proper} exact candidate (38.20).
Neither failure of a Euclidean gap certificate nor properness on an
unrecognized miss branch supplies that claim.

One possible next result would combine a written dual-box relation
(38.31), a passing weighted gate, and a lower bound on proper captured
pairs under the actual law. Another could prove such pairs arise from
nonlinear centering even in the classically sampled product law. The
latter would require no coherent alias interference.

The coefficient equation and the original ideal can both be computed.
The unresolved step is useful original-minimum progress with a charged
probability, not an uncertainty between acquiring coefficients and
reading their consequences.

\section{10. Provenance and
dependencies}\label{provenance-and-dependencies}

This chapter adapts the fully reviewed analytical note
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/WEIGHTED_PAIRED_FOURIER_QUANTILES.md}{Weighted
paired Fourier quantiles at an intermediate scale}, source SHA256
453606f9\allowbreak{}912f29fe\allowbreak{}8355c5d0\allowbreak{}76457bee\allowbreak{}a5426a19\allowbreak{}0b288390\allowbreak{}c1d36525\allowbreak{}ba30d4bb.

Chapter 36 supplies the exact conditional law, wrap and collision
estimates, actual paired module, original projection and measured-index
facts. Chapter 37 supplies the finite Fejér sampler and actual-pair
neutrality theorem. Chapter 31 supplies the certified canonical
algorithm; it is not an unproved shortest-vector oracle. The new
estimates developed here are the direct difference tail, its
whole-vector integration, the balanced metric and their resulting scale
comparisons.

\chapter{39. Compact cyclic frames for a marked
lattice}\label{compact-cyclic-frames-for-a-marked-lattice}

Chapter 39, 11 December 2026.

A cyclic quotient is a useful way to describe lattice words. It replaces
an ordinary integer vector by one residue label, while retaining a
formula for the actual word and its energy. Such a description is useful
only if its modulus, its physical scale and the change of coordinates
have been acquired from the input. A statement that some favorable
quotient exists does not provide that acquisition.

This chapter constructs the quotient from a written marked Gram matrix
at every fixed native rank. The modulus has \(O_{r,a}(n\log(2n))\) bits,
independently of the numerical height of the input presentation. Every
original shortest word survives in an acquired primitive prefix and
becomes the centered representative of a nonzero label. The exact
original quadratic form is retained. No minimizing label is supplied or
selected.

The construction has two distinct parts. The canonical and
independent-vector algorithms developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{Chapter
35} first provide a suitable prefix and a short \textbf{integer basis}.
Classical rounding then produces a random pencil of nearly scalar
isometries. Local matrix probabilities control small primes. Determinant
discriminants and column-replacement resultants reduce all large-prime
defects to a short list in the proof, without requiring the algorithm to
factor or enumerate that list.

\section{1. The statement and its exact
objective}\label{the-statement-and-its-exact-objective}

Let \(n\ge4\) be dyadic, let \[
 R=\mathbb Z[X]/(X^n+1),\qquad K=\mathbb Q(\zeta_{2n}),
\] and let \(L\) be a written ordinary lattice of dimension \(N_0=rn\).
Its data are a positive rational Gram matrix and an integral isometry
\(J\) defining an \(R\)-module of native rank \(r\). Thus \(J^n=-1\).
The bound on \(r\) is fixed. No free \(R\)-basis of \(L\) is assumed.

Fix an accuracy exponent \(a\ge1\), and put \(A=\lceil a\rceil\). The
algorithm uses only the integer \(A\). We prove the stronger relative
error \[
                        \varepsilon=N_0^{-A}\le N_0^{-a}.
 \tag{39.1}
\] Write \(\beta\) for the original binary input length.

\textbf{Theorem 1 (a compact cyclic frame).} With any prescribed failure
allowance \(0<\delta\le1/2\), there is a bounded algorithm of cost \[
 2^{O_{r,a}(\log^2(2n))}\operatorname{poly}(\beta,\log(1/\delta))
 \tag{39.2}
\] which returns the following data, or recognized failure. Every
completed output is correct.

\begin{enumerate}
\tightlist
\item
  A primitive marked sublattice \(M\subseteq L\), of native rank
  \(1\le r'\le r\), containing \textbf{every} original shortest word.
\item
  An odd integer \(q>1\), a unit \(\xi\bmod q\) satisfying
  \(\xi^n=-1\bmod q\), and units \(c_1,\ldots,c_{r'}\bmod q\).
\item
  The actual coefficient lattice \[
   V=R^{r'}+\mathbb Z\,v/q,\qquad
   v_{j,i}\equiv c_j\xi^i\pmod q
   \quad(1\le j\le r',\ 0\le i<n),
   \tag{39.3}
  \] and a written marked isomorphism \(\mathcal F:V\longrightarrow M\).
\end{enumerate}

With \(N=nr'\) and \[
                  s=\operatorname{covol}(M)^{1/N},
\] there is a positive integer \(D=N_0^{O_{r,a}(1)}\) for which \[
 (1-\varepsilon)Ds\|z\|_2
       \le\|\mathcal Fz\|_L
       \le(1+\varepsilon)Ds\|z\|_2.
 \tag{39.4}
\] Moreover, \[
                         \log q=O_{r,a}(n\log(2n)).
 \tag{39.5}
\] Every original first has inverse image of coefficient length less
than \(1/2\), and hence is the unique centered word of its nonzero
cyclic label. The full pulled-back rational Gram is output. Consequently
its physical energy can be evaluated exactly at any supplied label, with
its original-word inverse.

The quantum work consists only of the already developed canonical and
independent-vector algorithms. After their successful preprocessing, the
construction is classical randomized polynomial bit time. Its
repetitions include every failed trial. Integer factorization is not
used.

The near-isometry does not by itself justify optimizing the ordinary
coefficient norm instead of the original rational objective. Section 11
gives the precise additional grade-gap condition under which that
replacement is valid.

\section{2. The two developed quantum
contracts}\label{the-two-developed-quantum-contracts}

For a Euclidean lattice \(P\), write
\(\operatorname{nd}(P)=\operatorname{covol}(P)^{1/\operatorname{rank}P}\).
All normalized determinants in this chapter are in \textbf{length
units}. The canonical filtration has increasing normalized determinants;
denote its smallest and largest by \(s_{\min}(P)\) and \(s_{\max}(P)\).

Chapter 31 computes the exact canonical filtration of a written
fixed-native-rank marked lattice. Each completed answer has a
deterministic certificate. Its terms have polynomial original-height
bases, and failed attempts are recognized and bounded. The terms are
invariant under every isometry, hence under the mark. Their ordinary
ranks are therefore multiples of \(n\).

Chapter 35, Theorem 3, returns an ordinarily independent list
\(y_1,\ldots,y_d\) in a marked lattice of ordinary dimension \(d\), with
\[
                 \|y_j\|\le 2000d\,\operatorname{nd}_j(P),
 \tag{39.6}
\] or recognized failure. Here \(\operatorname{nd}_j\) repeats each
canonical normalized determinant according to its ordinary multiplicity.
Its bounded cost is \[
 2^{O((k+1)^4\log^2(2n)+(k+1)^8)}
                  \operatorname{poly}(\beta_P,\log(1/\eta))
 \tag{39.7}
\] at native rank \(k\) and failure allowance \(\eta\). Every returned
lattice word, norm and independence assertion is checked exactly.

We use the developed constant \(2000d\), rather than the sharper
constant from the primary short-vector theorem. This changes only
absolute polynomial factors in the frame size. No additional
short-vector oracle is assumed.

Apply (39.6) to \(L\), and retain its first output \(y\ne0\). Put \[
                     t=\|y\|\le2000N_0s_{\min}(L).
\] Compute the exact primitive prefix \[
                              M=L_{\le t}.
 \tag{39.8}
\] Every vector of length at most \(t\) belongs to this prefix. To see
this, project such a vector to the quotient by the prefix. If the image
were nonzero, its length would be at least the smallest normalized
determinant of that quotient, which is strictly greater than \(t\).
Projection cannot increase length. This is a contradiction. The
assertion includes equality at the cutoff.

In particular \(y\in M\), so \(M\ne0\); and every original first has
length at most \(\|y\|\), so all of them belong to \(M\). The canonical
scales of \(M\) lie in \[
 [s_{\min}(L),2000N_0s_{\min}(L)]
\] after taking the prefix. Since \(s\) is their dimension-weighted
geometric mean, \[
 s_{\max}(M)\le2000N_0s,
 \qquad \mu(L)^{1/2}=\mu(M)^{1/2}\le2000N_0s.
 \tag{39.9}
\] All cutoff comparisons use rational determinant powers. They require
no lower bound on a difference between successive slopes.

Apply Chapter 35 once more, now on the actual original metric of \(M\).
It supplies \(N\) independent vectors of lengths at most \[
                              (2000N_0)^2s.
 \tag{39.10}
\] Only the one original prefix is used. There is no recursive
enlargement of native rank or iteration of a polynomial in the input
height.

\section{3. From independent words to an integer
basis}\label{from-independent-words-to-an-integer-basis}

Independent short vectors need not generate the lattice. The
finite-index correction must be performed, because the residue
distributions used later require a genuine basis.

Let the vectors in (39.10) be \(y_1,\ldots,y_N\). Set \[
 M_i=M\cap\operatorname{span}_{\mathbb Q}(y_1,\ldots,y_i),
 \qquad M_0=0.
\] Each \(M_i\) is primitive, and \(M_i/M_{i-1}\) is infinite cyclic. In
the \(y_i\)-coordinate, its image is a discrete subgroup of
\(\mathbb Q\) containing \(\mathbb Z\), since \(y_i\in M_i\). Its
positive generator is therefore at most one.

Lift that generator to \(M_i\). Subtract integer multiples of the
preceding \(y_j\) so that its first \(i-1\) coordinates in the ordered
independent list lie in \([-1/2,1/2]\). Call the resulting vector
\(e_i\). Its last coordinate remains a generator, so induction shows
that \(e_1,\ldots,e_i\) is a basis of \(M_i\). All subtractions are by
actual lattice vectors.

The triangle inequality gives the safe estimate \[
 \|e_i\|\le (N+1)(2000N_0)^2s
           \le C_B N_0^3s,
 \qquad C_B=2\cdot2000^2.
 \tag{39.11}
\] Primitive intersections, the rank-one coordinate image and the lifts
are computed by rational elimination and integer normal forms. They have
polynomial bit cost. The procedure never lists the finite quotient
generated by the initial independent vectors.

This proves that the full prefix has a true short ordinary basis. It
does not assert a small condition number for that basis; no such
assertion is needed below.

\section{4. An approximate intertwining
isometry}\label{an-approximate-intertwining-isometry}

We now need a real isometry from the standard coefficient space onto the
physical space of \(M\), respecting the mark. We will approximate only
its \(r'\) native generator columns.

Choose a rational \(K\)-basis of \(M\otimes\mathbb Q\), by testing
rational ranks of marked orbits. Let \(T\) be the ordinary orbit-basis
matrix, and let \(J_0\) be the standard block signed shift on the
coefficient cube. Then \[
                     J_MT=TJ_0,
 \qquad B=T^{\!t}G_MT>0.
\] Since \(J_0\) is orthogonal and the physical mark is an isometry, \[
                         BJ_0=J_0B.
\] The positive inverse square root \(B^{-1/2}\) also commutes with
\(J_0\). Thus \[
                            C=TB^{-1/2}
 \tag{39.12}
\] is an isometry from the ordinary Euclidean coefficient space to the
physical space, and intertwines the marks.

Only certified rational approximations are used. Here is one explicit
way to acquire them. Clear the rational denominators in the
characteristic polynomial of \(B\), isolate its distinct real roots,
and, for a distinct eigenvalue \(\lambda\), use the spectral projector
\[
              P_\lambda=
                 \prod_{\mu\ne\lambda}
                    \frac{B-\mu I}{\lambda-\mu}.
\] Then \(B^{-1/2}=\sum_\lambda\lambda^{-1/2}P_\lambda\). Repeated
eigenvalues cause no difficulty: the product is over distinct
eigenvalues, and a rational symmetric matrix is diagonalizable.

Integer polynomial bounds give inverse lower bounds of polynomial bit
length for distinct-root separations and positive eigenvalues.
Determinant bounds do the same for the coordinate-to-physical norm.
Outward rational intervals therefore approximate each required target
column to physical error at most \(s\), in polynomial bit time. The
scalar \(s\) is obtained from the positive rational determinant by root
comparisons. No field containing all eigenvalues is constructed.

For the main growing-dimensional construction, put \[
 H=N_0^{16},\qquad T_0=N_0^8,\qquad K_0=N_0^5,
 \qquad D=2^{30}N_0^{A+40}.
 \tag{39.13}
\] For each native generator of the source cube, approximate its target
\(DsCe\), round the resulting coordinates in the actual basis
\(e_1,\ldots,e_N\), and add independent uniform integer coefficients
from \(\{0,\ldots,H-1\}\). These \(r'\) columns form \(U\).

Independently choose \(r'\) columns \(V_1\) from the same boxes around
zero. Also choose \(r'\) auxiliary columns \(W_j\), independently from
those boxes. The latter are needed only in the probability proof and may
be discarded afterward. Extend each native column by its \(n\) signed
rotations to obtain ordinary integer matrices from the coefficient cube
to \(M\).

Finally choose an integer \(t\) uniformly from \(\{0,\ldots,T_0-1\}\)
and set \[
                              \mathcal F=U+tV_1.
 \tag{39.14}
\] All randomness is in these finite boxes. No successful outcome has
been postselected at a small probability without a cost bound.

The approximation, rounding and random additions give, on each native
generator, error at most \[
                [1+2C_BN_0^4H(1+T_0)]s.
\] The same bound holds on its rotations. Hence the ordinary operator
error is at most \[
 \sqrt{N_0}[1+2C_BN_0^4H(1+T_0)]s
       \le(1+4C_B)N_0^{57/2}s
       <\varepsilon Ds.
 \tag{39.15}
\] The last inequality follows from (39.13), \(1+4C_B<2^{30}\), and
\(57/2<40\). This proves (39.4) on \textbf{every} trial, not just on a
favorable residue event. It also proves that \(U\) and \(\mathcal F\)
are invertible over \(\mathbb Q\).

The ordinary integer determinant of \(\mathcal F\), computed in the
basis of \(M\), is its index. Dividing physical covolumes by \(s^N\)
gives \[
 (1-\varepsilon)^ND^N
       \le |\det_{\mathbb Z}\mathcal F|
       \le(1+\varepsilon)^ND^N.
 \tag{39.16}
\] This already proves the bit-size bound (39.5). It does not yet prove
that the quotient is cyclic or that every track amplitude is a unit.

\section{5. The exact local
conditions}\label{the-exact-local-conditions}

At a rational prime \(p\), reduce the map \(\mathcal F:R^{r'}\to M\)
modulo \(p\). Since \(R\) is a Dedekind ring, \(M\) is projective. Over
the finite semilocal ring \(R/pR\), its reduction is free of rank
\(r'\). Equivalently, choose a basis independently at every local factor
and combine them by CRT. The algorithm need not know those local bases;
they justify the probability calculation.

At \(p=2\), the ring is local with residue field \(\mathbb F_2\). We
require invertibility on that residue field, which is equivalent to odd
index.

At an odd prime, the polynomial \(X^n+1\) is separable. Its roots have
order \(2n\), and Frobenius acts by raising a root to its \(p\)-th
power. Thus every residue factor has degree \[
                    f=\operatorname{ord}_{2n}(p),
\] and there are \(n/f\) factors. They are unramified.

The desired local conditions are as follows.

\begin{itemize}
\tightlist
\item
  If \(f>1\), all native matrices must be invertible.
\item
  If \(f=1\), at most one site may be singular. At that site the native
  matrix must have corank one and its kernel vector must have every
  track coordinate nonzero.
\end{itemize}

The first two requirements make the ordinary additive cokernel cyclic:
any singular site of degree \(f>1\), or two different singular sites
over the same \(p\), gives ordinary corank at least two modulo \(p\). A
single degree-one site can contribute an arbitrary power \(p^e\), still
cyclic. The last requirement will force every amplitude in (39.3) to be
a unit.

\section{6. Small primes: a positive probability without
factoring}\label{small-primes-a-positive-probability-without-factoring}

Fix \(V_1,t\). At each \(p\le K_0\), the \(r'\) random columns of \(U\)
are within total variation \[
                            \frac{r'Np}{H}
 \tag{39.17}
\] of uniform on \((M/pM)^{r'}\). For one integer coordinate, each
residue class receives either \(\lfloor H/p\rfloor\) or
\(\lceil H/p\rceil\) points. Its variation is at most \(p/H\); product
coupling gives (39.17). Translation by the rounded center or by \(tV_1\)
does not change the bound.

Summing over all small primes costs at most \[
                           \frac{r'NK_0^2}{H}=o_r(1).
 \tag{39.18}
\] No independence between distinct rational primes is assumed in this
sum.

Under the uniform model the matrices at distinct residue factors of one
prime are independent. At two, the probability of invertibility is \[
                        \prod_{i=1}^{r'}(1-2^{-i})>0.28.
 \tag{39.19}
\] For a direct lower bound, take the product through \(i=4\) and
multiply it by \(1-\sum_{i\ge5}2^{-i}=15/16\). The result exceeds
\(0.28\), and bounds all finite products from below.

Over a field of size \(z\), the singular probability of a uniform square
native matrix is \[
 1-\prod_{i=1}^{r'}(1-z^{-i})
             \le\sum_{i=1}^{r'}z^{-i}\le\frac1{z-1}.
 \tag{39.20}
\] For \(f>1\), sum this over the \(n/f\) sites. The total over nonsplit
primes is \(o(1)\), as the following elementary bounds show.

For \(f=2\), the possible odd primes satisfy \(p\equiv\pm1\pmod n\) and
\(p\ge n-1\). Summing reciprocal squares in these progressions gives
\(O(1/n)\) after the factor \(n/f\).

For \(4\le f\le\sqrt n\), the order \(f\) is dyadic. Repeated squaring
gives \[
 \nu_2(p^f-1)=\nu_2(p-1)+\nu_2(p+1)+\nu_2(f)-1.
\] One of \(p-1,p+1\) has valuation one. It follows that \(2n/f\)
divides the other, so \(p\ge2\sqrt n-1\). The crude sum
\(O(n\sum_{j\ge\sqrt n}j^{-4})\) is \(O(n^{-1/2})\). For \(f>\sqrt n\),
use \(O(n\sum_{j\ge3}j^{-\sqrt n})=o(1)\). These bounds also cover the
harmless replacement of \(p^f\) by \(p^f-1\).

At a split prime \(p=2n\ell+1\), exclude two distinct singular sites.
Their probability is at most \(\binom n2/(p-1)^2\), and \[
 \sum_{\ell\ge1}\binom n2(2n\ell)^{-2}
                       \le\frac{\pi^2}{48}.
 \tag{39.21}
\] This sum includes all possible positive integers in the progression,
so it needs no prime-counting estimate.

To control amplitudes, delete one native column. For \(r'>1\), the
remaining \(r'\times(r'-1)\) random matrix is dependent with probability
at most \[
              \sum_{j=0}^{r'-2}p^{j-r'}
                        \le\frac1{p(p-1)}.
 \tag{39.22}
\] A corank-one square matrix has a kernel vector with zero \(j\)-th
coordinate precisely when the columns remaining after deletion of column
\(j\) are dependent. If its corank is at least two, the same deletion
test also fails. Summing (39.22) over sites, deletions and split primes
costs \(O_r(1/n)\). For \(r'=1\) this event is empty.

Combining (39.18)--(39.22), all desired small-prime conditions hold with
probability at least \[
                         0.28-\pi^2/48-o_r(1)
                             >0.07-o_r(1).
 \tag{39.23}
\] This is an unconditional estimate. Later large-prime bounds will be
added to its failure probability, not conditioned on small-prime
success.

\section{7. Generic determinant
witnesses}\label{generic-determinant-witnesses}

A defect at an unknown large prime must be caught without a scan over
primes. Define the ordinary integer polynomials \[
 \begin{split}
 f(Z)&=\det_{\mathbb Z}(U+ZV_1),\\
 f_j(Z)&=\det_{\mathbb Z}\bigl((U+ZV_1)
                  \text{ with native column }j\text{ replaced by }W_j\bigr).
 \end{split}
 \tag{39.24}
\] Replacing a native column replaces that generator and all of its
rotations. Consequently \[
                   \deg f\le N,\qquad \deg f_j\le N-n.
\] The polynomials are used in the proof; the algorithm does not need to
factor their values or enumerate their exceptional primes.

Their coefficients have \(O_{r,a}(N\log(2N_0))\) bits. To see this
without using the condition number of the written input basis, expand a
coefficient multilinearly. It is a sum of at most \(2^N\) physical
determinants. Every column has length at most \(P(N_0)s\), for a fixed
polynomial \(P\). Hadamard bounds the physical determinant by
\(P(N_0)^Ns^N\). The ordinary determinant in the actual basis of \(M\)
is obtained by dividing by its covolume \(s^N\). Thus the coefficient
magnitude is at most \[
                              2^NP(N_0)^N.
 \tag{39.25}
\] The original-coordinate height has cancelled from this bound.

We require that \(\deg f=N\), that \(f\) have no repeated complex root,
and that \[
                           \operatorname{Res}(f,f_j)\ne0
 \tag{39.26}
\] for all relevant columns. The last conditions may be omitted at
native rank one.

Here is an explicit witness that these are nonzero polynomial conditions
in the sampled coefficients. Complexify the native module. It becomes a
product of \(n\) independent embedding components of dimension \(r'\).
The ordinary coordinate variables for each generator are an invertible
linear coordinate system on that whole product.

Choose an invertible complex matrix \(B_0\) whose inverse has no zero
entry. At each component \(\sigma\), set \[
 U_\sigma=\operatorname{diag}(\lambda_{\sigma,1},\ldots,
                         \lambda_{\sigma,r'})B_0,
 \qquad V_{1,\sigma}=B_0,
 \tag{39.27}
\] with all \(N\) values of \(\lambda_{\sigma,i}\) distinct. The
ordinary determinant has exactly the \(N\) distinct roots
\(-\lambda_{\sigma,i}\). At such a root only one component is singular,
and its kernel is spanned by \(B_0^{-1}e_i\), whose coordinates are all
nonzero.

After any one native column is deleted, the remaining columns are
independent at every component, including that singular component. For
each auxiliary \(W_j\), avoid the finitely many corresponding
hyperplanes at all roots. Also avoid the spans of the remaining leading
columns, if a full leading degree for \(f_j\) is needed. These finitely
many proper hyperplanes cannot cover the component space. Thus each
replacement determinant is nonzero at every root of \(f\), proving
(39.26).

This witness need not be a physical near-isometry. It proves that the
polynomial in the independent ordinary sampling variables is not
identically zero. Translating the variables for \(U\) by its fixed
rounded center does not change that fact.

A determinant has total degree at most \(N\) in its entries. A Sylvester
determinant has size \(O(N)\), so the product of the
leading-coefficient, discriminant and replacement-resultant tests has
total degree \(O_r(N^2)\). A nonzero polynomial of total degree \(d\)
vanishes on independent interval samples of size \(H\) with probability
at most \(d/H\). For completeness, write it as a polynomial in the last
variable: outside the zero set of its leading coefficient it has at most
its degree in that variable many roots; induction on the other variables
gives the remaining degree contribution. Hence the probability that any
of the generic conditions fails is \[
                                  O_r(N^2/H).
 \tag{39.28}
\] There is no algebraic-existence assumption hidden in this probability
estimate.

\section{8. Large primes: nonzero reductions and bounded exceptional
support}\label{large-primes-nonzero-reductions-and-bounded-exceptional-support}

We first ensure that \(f\) does not become the zero polynomial modulo a
large prime. The integer \(\det U\) is nonzero by the physical
comparison. By (39.25), it has only \(O_{r,a}(N)\) rational prime
divisors greater than \(K_0\).

At each such prime require \(\det V_1\not\equiv0\pmod p\). For fixed
\(p,U\), this determinant is a nonzero polynomial in the independent
ordinary coefficients of \(V_1\): the free module \(M/pM\) has a basis
of \(r'\) native generators, which gives an invertible example. Its
degree is \(N\).

An interval coefficient modulo \(p\) has maximal point mass at most
\(1/p+1/H\). The same induction used above, with this bound in place of
\(1/H\), gives failure probability at most \(N(1/p+1/H)\). Therefore the
total loss is \[
                     O_{r,a}(N^2(K_0^{-1}+H^{-1}))=o_{r,a}(1).
 \tag{39.29}
\] For every other large prime the constant coefficient \(\det U\) is
nonzero; for a divisor of \(\det U\), the leading coefficient
\(\det V_1\) is now nonzero. Thus \(f\bmod p\) is a nonzero polynomial
for every \(p>K_0\).

Fix choices of \(U,V_1,W_j\) satisfying (39.26)--(39.29), before drawing
\(t\). If \(\mathcal F\bmod p\) has ordinary corank at least two, all
cofactors vanish. The determinant differentiation formula then gives \[
                          f(t)=f'(t)=0\pmod p.
\] Consequently \(p\) divides the nonzero integer
\(\operatorname{Res}(f,f')\).

If the ordinary corank is one, the singularity lies at exactly one split
degree-one site. If its kernel has zero \(j\)-th native coordinate,
deletion of that column leaves a dependence. The dependence survives
replacement by \(W_j\), so \[
                           f(t)=f_j(t)=0\pmod p.
\] Then \(p\mid\operatorname{Res}(f,f_j)\). These two cases cover every
large-prime defect in Section 5.

By (39.25) and the Sylvester determinant bound, all these nonzero
integer resultants together have \[
                         O_{r,a}(N^2\log(2N_0))
 \tag{39.30}
\] bits. Their large-prime support therefore has at most
\(O_{r,a}(N^2)\) members. At each such prime, the already nonzero
polynomial \(f\bmod p\) has at most \(N\) roots. The final interval draw
of \(t\) hits them with probability at most \(N(1/p+1/T_0)\). Hence the
total remaining risk is \[
                 O_{r,a}(N^3(K_0^{-1}+T_0^{-1}))=o_{r,a}(1).
 \tag{39.31}
\] The list of exceptional primes is a proof device. Neither that list
nor the resultants need be computed by the trial verifier. We have
conditioned only on choices made before \(t\); no step assumes
independence from small-prime success.

Equations (39.23), (39.28), (39.29) and (39.31) give a fixed positive
trial-success probability for all sufficiently large \(n\), at fixed
\(r,a\). For example it is eventually greater than \(1/32\).

\section{9. Bounded dimensions and exact trial
verification}\label{bounded-dimensions-and-exact-trial-verification}

The finitely many smaller degrees do not require an unproved limiting
argument. Here \(n,r\) are bounded constants. At every prime there is a
positive probability of satisfying the desired local conditions; taking
all native matrices invertible is one example. At odd primes the local
failure probability is \(O_{n,r}(p^{-2})\), because a single split
corank-one site is permitted and the other defects have at least two
linear conditions. This summable bound makes the product of the local
success probabilities positive.

The constants can be made effective. Choose a fixed cutoff past which
the explicit \(C_{n,r}/p^2\) bound applies and its tail is small.
Compute the finite product of local success probabilities up to that
cutoff. Increase the cutoff until the remaining reciprocal-square tail
is small compared with that positive product. Joint near-uniformity
modulo the product of those finitely many primes follows by increasing
the coefficient box. For intermediate primes use the one-prime bounds
and interval errors exactly as above.

More concretely, replace the parameters in (39.13) by \[
 H=Z^{16},\quad T_0=Z^8,\quad K_0=Z^5,
 \quad D=2^{30}Z^{A+40},
\] where \(Z\ge N_0\) is a sufficiently large computable constant for
these bounded dimensions. The number of exceptional large primes remains
bounded, since its logarithmic-height bound is divided by \(\log K_0\).
Every large-prime and interval error tends to zero as \(Z\) grows. The
physical error remains smaller than the fixed desired relative error.
These finitely many constants are absorbed into \(N_0^{O_{r,a}(1)}\);
none depends numerically on the original presentation height.

On every trial, compute the Smith form of the ordinary matrix
\(\mathcal F\) in the actual basis of \(M\). Require odd determinant and
a cyclic cokernel of order \(q>1\). If these tests pass, compute the
cyclic generator and the track data as follows.

The coefficient lattice \[
                            V=\mathcal F^{-1}M
\] contains \(R^{r'}\), because the columns and rotations of
\(\mathcal F\) belong to \(M\). Its quotient by that cube is isomorphic
to \(M/\mathcal F R^{r'}\). Smith form gives an integral \(v\) such that
\(v/q\) generates this quotient. Its exact order is \(q\), so \[
                           \gcd(q,v_1,\ldots,v_N)=1.
\] The standard mark acts on the cyclic group by a unit \(t_*\bmod q\),
and \(t_*^n=-1\). It is computed by a Bezout combination of the
coordinates of \(v\), or directly in the Smith coordinates.

Writing \(\xi=t_*^{-1}\), the signed shift equation \(J_0v=t_*v\pmod q\)
gives \[
                          v_{j,i}=c_j\xi^i\pmod q,
\] including the signed seam. Test \(\gcd(c_j,q)=1\) for every track.

The successful local conditions imply these gcd tests. For any
\(p\mid q\), the vector \(v\bmod p\) is nonzero, since otherwise \(v/q\)
would have order at most \(q/p\). It belongs to the ordinary kernel of
\(\mathcal F\bmod p\), whose dimension is one by cyclicity. In the
split-field decomposition this is the unique native kernel line. Its
every track coordinate is nonzero by the deletion conditions. The
coefficient vector of the primitive split idempotent has nonzero
entries, since \(p\nmid2n\); equivalently use the geometric progression
with unit ratio. Thus \(c_j\not\equiv0\pmod p\) for every track. This
proves unit amplitudes even when \(p\) occurs to a high power in \(q\).

Conversely, Smith form and the computed gcds directly certify the
required cyclic presentation. No local basis, prime factorization or
exceptional-prime list is supplied to the verifier. The near-isometry
can also be checked by exact algebraic comparisons of the rational
pulled-back Gram with the two scalar multiples in (39.4), using
\(s^2=(\det G_M)^{1/N}\).

\section{10. Word recovery, clocks and original
heights}\label{word-recovery-clocks-and-original-heights}

The exact word map is the composition of the written matrix
\(\mathcal F\) with the primitive inclusion \(M\hookrightarrow L\). Its
inverse on \(M\) is retained. The objective on coefficient words is
precisely \[
                           G_V=\mathcal F^{\!t}G_M\mathcal F.
 \tag{39.32}
\] It may retain large original rational denominators. A near-isometry
in physical norm is not a bounded-denominator assertion.

For every original first \(x\), equations (39.4) and (39.9) give \[
          \|\mathcal F^{-1}x\|_2
                   \le\frac{2000N_0}{(1-\varepsilon)D}<\frac12.
 \tag{39.33}
\] It therefore lies strictly inside the centered coefficient cube. Its
label is nonzero: a nonzero integral coefficient vector has length at
least one. Two representatives of the same label differ by an integral
vector, so there is at most one representative whose coordinates all lie
strictly between \(-1/2\) and \(1/2\). Every original first is this
centered representative of its own label.

At a supplied label \(k\), compute the actual coefficient word \[
                              z(k)=[kv]_q/q.
 \tag{39.34}
\] Then \(\mathcal Fz(k)\) is an original lattice word, and its exact
energy is obtained from (39.32). The list of all nonzero labels contains
every original first, but its numerical size \(q\) is not charged as a
polynomial. The theorem supplies the compact presentation and exact
evaluation, not optimization over that list.

All three preprocessing stages---the first independent-vector call, the
exact prefix, and the second independent-vector call---use the developed
bounded recognized-failure contracts. Allocate total failure at most
\(\delta/2\) to them by fresh retries. Conditional on their successful
exact outputs, the pencil trials have a fixed positive success
probability uniform over the actual input at these parameters. In the
growing-dimensional case \(1/32\) is a valid eventual bound; use the
effective positive bound of Section 9 in the remaining fixed dimensions.
Bounded independent repetitions make pencil exhaustion at most
\(\delta/2\). A failed preprocessing stage or exhausted pencil returns
recognized failure, not an incomplete presentation.

The output height has a direct bound. Chapter 31 gives a
polynomial-height basis of \(M\). Chapter 35's accepted vectors have
polynomial original-coordinate height from their actual norm cutoffs and
the least eigenvalue bound for the input Gram. Primitive intersections
and the true-basis construction have determinant-bounded rational and
integer descriptions. The approximate intertwiner requires only
polynomially many bits, as shown in Section 4. All sampled coefficients
and scalar parameters have \(O_{r,a}(\log(2n))\) bits; rounded target
coordinates have polynomial original height.

Consequently every trial matrix, Smith transformation, inverse map and
pulled-back Gram has polynomial original height. The quantum costs
remain (39.2), and the remaining work is classical polynomial bit work
per trial. The exponent on \(\beta\) is fixed: no recursive processing
takes a power of a previous input height. The especially small bound
(39.5) concerns the quotient modulus; it does not erase the
original-height cost of the exact word maps or objective.

This proves Theorem 1.

\section{11. When ordinary Euclidean minimization is
valid}\label{when-ordinary-euclidean-minimization-is-valid}

Suppose \(c>0\) is a common rational step for the original squared
grades: \[
                             q_L(L)\subseteq c\mathbb Z.
\] One possible choice is the positive rational gcd of the Gram diagonal
entries and twice its off-diagonal entries. If \[
                   \frac{4\varepsilon\mu(L)}{(1-\varepsilon)^2}<c,
 \tag{39.35}
\] then every ordinary Euclidean first of \(V\) maps to an original
first.

Indeed, compare an ordinary first \(z\) with the preimage \(z_0\) of any
original first, which belongs to \(M\). The two-sided physical estimate
gives \[
 \|\mathcal Fz\|_L^2
  \le\left(\frac{1+\varepsilon}{1-\varepsilon}\right)^2\mu(L)
  =\mu(L)+\frac{4\varepsilon\mu(L)}{(1-\varepsilon)^2}
  <\mu(L)+c.
\] It is a nonzero word of \(L\), so its grade cannot lie strictly
between the first grade and the next possible grade. It must be an
original first.

For an integral unimodular original lattice, use \(c=1\). Minkowski's
ordinary cube bound gives \(\mu(L)\le N_0\), whether or not the selected
prefix is proper. Taking \(a=3\) gives (39.35) in every allowed
dimension. More generally, a known polynomial bound on \(\mu(L)/c\)
permits a sufficiently large fixed accuracy exponent.

For an arbitrary rational metric, \(\mu(L)/c\) may be binary-large. No
fixed polynomial relative-error choice is asserted to preserve the
unweighted minimizer in that case. The exact objective (39.32), and
every original first's centered label, remain valid without that extra
promise. Even in the integral unimodular case, the corollary still
requires optimizing the resulting cyclic lattice; it is not a
shortest-vector solver.

\section{12. Source attribution and the remaining
operation}\label{source-attribution-and-the-remaining-operation}

The constructive source is the peer proof
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/NEARLY_ISOMETRIC_CYCLIC_CUBE_FRAMES_AT_FIXED_NATIVE_RANK.md}{Nearly
isometric cyclic cube frames at fixed native rank}, frozen local SHA256
a4436747\allowbreak{}4d7ecc7f\allowbreak{}73e8bba6\allowbreak{}52d8bfb6\allowbreak{}eb7d20ca\allowbreak{}faa6fe20\allowbreak{}bf051f58\allowbreak{}15677da0. The
linked source at peer checkpoint
\texttt{1057c52b\allowbreak{}82eff593\allowbreak{}8f430e04\allowbreak{}1c1289cb\allowbreak{}80e0669a} preserves those
reviewed bytes. The present development uses the already proved Chapter
35 constant \(2000d\), and the fixed multiplier \(2^{30}\) in (39.13),
instead of importing the sharper primary constant used in that source.

The minimum-preserving prefix antecedent is Section 5 of the reviewed
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FIXED_RANK_BALANCED_DYADIC_BASES_BY_CANONICAL_FILTRATION_RESET.md}{fixed-rank
filtration-reset note}. Chapters 31 and 35 provide its operative
algorithms and all quantum/failure costs. The earlier same-rank cyclic
compiler and the unary random-pencil construction are credited in the
peer source; no novelty claim about cyclic reduction or local generator
selection is needed here.

The output is an input-acquired compact finite quotient, with all track
amplitudes units, an exact objective and complete original first-shell
coverage. The remaining question is how to select a minimizing label or
a minimum-preserving useful section within that quotient. Neither
compactness of its binary description nor the near-isometry supplies
that selection.

\chapter{40. Calibrated Fourier sections and original shortest-word
retention}\label{calibrated-fourier-sections-and-original-shortest-word-retention}

Chapter 40.

The preceding chapter constructs a compact cyclic presentation of an
arbitrary fixed-rank marked lattice. In native rank one it retains the
entire original ideal, together with its exact weighted objective. This
chapter explains a further operation on that presentation: retain the
Fourier phase parameter, use one Fourier output to form an actual
rank-two lattice, and project a canonical line back to the original
ideal.

The operation can retain any fixed original first with probability
arbitrarily close to one at a suitably priced scale. A retained ideal
may nevertheless be the whole input. We therefore measure its actual
proper-output probability and compare that probability with the proved
omission bound. A passing comparison supplies a conditional progress
guarantee and a coherent filter with a fully specified normalization. It
does not supply a theorem that the comparison passes on every input.

We also give finite source-derived phase banks, a bounded sequence of
calibrated cuts, and two genuine word terminals. The last section
distinguishes these conclusions from an unconditional shortest-vector
algorithm.

\section{1. Original data and the compact unary
presentation}\label{original-data-and-the-compact-unary-presentation}

Let \(n\ge4\) be dyadic, \[
 K=\mathbb Q(\zeta_{2n}),\qquad R=\mathbb Z[\zeta],
\] and let the original source be an invertible fractional ideal \(I\),
with totally positive weight \(\alpha\in K^+\). Its metric and squared
determinant scale are \[
 q_I(z)=\frac1n\operatorname{Tr}(\alpha z\bar z),\qquad
 g_I=(NI)^{2/n}(N\alpha)^{1/n}.
 \tag{40.1}
\] The original binary input length is denoted by \(B_{\rm in}\). Tail
probabilities below use a different symbol, \(\beta\).

The unary specialization of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COMPACT_CYCLIC_FRAMES_FOR_MARKED_LATTICES.md}{Chapter
39} gives, or reports recognized failure, an actual multiplier
\(F\in I\setminus\{0\}\) and a large polynomial numerical scale
\(D_{\rm fr}\). For a fixed \(0<\varepsilon\le1/4\), its exact output
satisfies \[
 \mathfrak A=(F)I^{-1}\subset R,\quad
 V=\mathfrak A^{-1}=F^{-1}I,\quad q=N\mathfrak A,\quad Q=q^{1/n},
 \tag{40.2}
\] \[
 \mathfrak A+\bar{\mathfrak A}=R,\qquad
 (1-\varepsilon)D_{\rm fr}\le Q\le(1+\varepsilon)D_{\rm fr},
 \qquad \log q=O(n\log(2n)).
 \tag{40.3}
\] The additive quotient \(V/R\) is cyclic and odd in that construction.
The arguments below also work for any written conjugate-coprime ideal
\(\mathfrak A\), with an arbitrary finite abelian quotient.

The actual map back to the source is \(x\mapsto Fx\). It retains the
rational objective \[
 q_I(Fx)=\frac1n\operatorname{Tr}(\alpha F\bar F x\bar x).
 \tag{40.4}
\] We never replace this objective by the coefficient norm when choosing
an original minimum.

In unary rank, the nonzero marked prefix in Chapter 39 must be the
entire source. Its physical comparison and the ordinary Minkowski bound
\(\mu(I)\le ng_I\) give the rational common cap \[
 U=\frac{n}{(1-\varepsilon)^2D_{\rm fr}^2}
       \le\frac{25n}{9Q^2}<\frac{3n}{Q^2}.
 \tag{40.5}
\] Every original first \(z\), on every accepted compiler output, has
\(x=z/F\in V\) and \(q_0(x)\le U\), where \[
 \langle x,y\rangle=\frac1n\operatorname{Tr}(x\bar y),
 \qquad q_0(x)=\langle x,x\rangle.
\] The power basis is orthonormal for this pairing. We choose the scale
so that \(U<1/4\); each protected word is then coefficientwise centered
and has a nonzero label modulo \(R\).

This quantifier matters. The compiler may be randomized and may change
the ordering of coefficient lengths. Its accepted physical comparison
protects all original ties. No favorable-frame event concerning an
unknown minimum is assumed.

Only the developed canonical and independent-vector algorithms are
quantum in the compiler. Their bounded clocks, recognized failures and
polynomial original-height outputs are supplied by Chapters 31 and 35.
The subsequent pencil trials and their exact Smith tests are classical.
Increasing a declared polynomial frame magnitude remains within the
proof and cost of Chapter 39.

\section{2. The finite carry phase, including arbitrary known
phases}\label{the-finite-carry-phase-including-arbitrary-known-phases}

Put \[
 H=V/R,\qquad B=R/\bar{\mathfrak A},\qquad
 W=\bar{\mathfrak A}\mathfrak A^{-1}.
 \tag{40.6}
\] The lattice \(R\) is selfdual in the normalized trace metric, so \[
 V^*=\bar{\mathfrak A},\quad W\bar W=R,\quad
 R+W=V,\quad R\cap W=\bar{\mathfrak A}.
 \tag{40.7}
\] For the last two equalities, multiply by \(\mathfrak A\), and use
coprimality and
\(\mathfrak A\cap\bar{\mathfrak A}=\mathfrak A\bar{\mathfrak A}\). Thus
\(W\) is an actual integral selfdual lattice.

There is a perfect pairing \[
 \lambda:H\times B\longrightarrow\mathbb Q/\mathbb Z,\qquad
 \lambda(h,d)=\langle\widetilde h,\widetilde d\rangle\bmod\mathbb Z.
 \tag{40.8}
\] Smith coordinates compute both groups and this pairing. No numerical
enumeration of their \(q\) elements is needed.

Choose \(a_0\in\mathfrak A\) with \(a_0\equiv1\bmod\bar{\mathfrak A}\),
by an ideal-sum decomposition. For \(v\in V\), let \[
 \ell(v)=v\bmod R,\qquad d(v)=-a_0v\bmod\bar{\mathfrak A}.
\] The map \(d\) is additive and \(R\)-linear. On \(R\) it is minus
reduction modulo \(\bar{\mathfrak A}\). Let \(x(h)\) be the
coefficientwise centered representative of \(h\), and put
\(\mathcal D(h)=d(x(h))\).

For a known parameter \(b\in H\), use a written lift
\(\widetilde b\in V\) and set \(\gamma=\bar a_0\widetilde b\in W\).
Prepare the normalized phase state \[
 |f_b\rangle=q^{-1/2}\sum_{h\in H}
       e^{2\pi i\lambda(b,\mathcal D(h))}|h\rangle
   =q^{-1/2}\sum_{h\in H}
       e^{-2\pi i\langle\gamma,x(h)\rangle}|h\rangle .
 \tag{40.9}
\] The equality follows by moving \(a_0\) through the Hermitian pairing.
Apply the plus-sign Fourier transform, with output \(d\in B\). Its exact
conditional law is \[
 p_b(d)=q^{-2}\left|
     \sum_{h\in H}
       e^{2\pi i(\lambda(h,d)+\lambda(b,\mathcal D(h)))}
                       \right|^2 .
 \tag{40.10}
\] This is the actual zero-offset law. No independent-coordinate or
dephased substitute is used.

Any known \(\gamma\in W\) is also allowed. Its class modulo \(R\)
supplies \(b\); two \(W\)-representatives of the same class differ by
\(V^*\), so they give exactly the same phase. We may therefore use a
supplied finite phase list or a source-computed distribution, provided
its formation and preparation are charged. No output conditioning is
included in that permission.

The finite circuit is explicit. It prepares the known uniform
Smith-coordinate ranges, computes centered rational coefficients by
reversible integer division, applies controlled rational phases, and
uses the Fourier transforms of the written cyclic factors. Chapter 6
supplies the bounded approximate finite transforms. Range preparation is
charged in state-vector norm, and controlled phases and transforms in
uniform operator norm. Phase representatives and denominators have
polynomial written height. There is no Gaussian normalizer or
exponentially small state-preparation postselection.

\section{3. One output and a tunable actual-pair
cap}\label{one-output-and-a-tunable-actual-pair-cap}

Retain \(b\) and its physical phase. For one Fourier output, choose an
integral lift \(d\in R\) and define \[
                  a=\overline{d-\gamma}\in\bar V.
 \tag{40.11}
\] Changing either lift changes \(a\) by an element of \(\mathfrak A\).
The actual graph, centered tag, canonical prefix and projected ideal are
invariant under that change. A spectral test on the embedding magnitudes
of \(a\), as in Section 12, instead uses one fixed written
representative; that test need not be representative-invariant.

Fix a protected centered \(x\in V\). Adding its label to a uniform
\(h\in H\) wraps the \(i\)-th coefficient with probability exactly
\(|x_i|\): the coordinate marginal is uniform on its actual finite
cyclic grid, and the increment belongs to the same grid. There is no
independence assumption between coordinates. If no coordinate wraps,
\(x(h+\ell(x))=x(h)+x\). Telescoping \(t\) additions and applying
Fourier orthogonality to (40.10) gives \[
 1-\operatorname{Re}\mathbb E_{d\mid b}
       e^{2\pi i t\langle\zeta^j x,d-\gamma\rangle}
       \le2t\|x\|_1
 \quad(t\ge1).
 \tag{40.12}
\] Indeed the phase ratio is the required constant off the wrap event;
on that event two unit complex numbers differ by at most two. Rotations
preserve the coefficient \(\ell^1\)-norm.

For a centered real residue \(Z\), average \(1-\cos(2\pi tZ)\) over
\(1\le t\le\lceil1/u\rceil\). When \(|Z|\ge u\), the geometric-sum bound
makes that average at least \(1/2\). Averaging the right side of (40.12)
is at most \(2\|x\|_1/u\) for \(0<u\le1/2\). Therefore \[
 \Pr[|[\langle\zeta^jx,d-\gamma\rangle]_{\mathbb R/\mathbb Z}|
                  \ge u\mid b]\le4\|x\|_1/u.
 \tag{40.13}
\] The reversed power-basis readings in (40.13) are exactly the
coefficients of \[
                         y_a(x)=\operatorname{center}(ax).
 \tag{40.14}
\] Thus \(y_a(x)-ax\in R\), and \(y_a(x)\in V\bar V\).

Choose rational \(0<\beta<1/8\). For a vector \(y\), the event
\(\sum_i y_i^2>B\) implies \(\sum_i\min(1,y_i^2/B)\ge1\). Integrating
(40.13) gives \[
 \begin{split}
 \Pr[q_0(y_a(x))>B\mid b]
 &\le\sum_i\int_0^1
              \Pr(|y_i|>\sqrt{Bt}\mid b)\,dt\\
 &\le 8n\|x\|_1/\sqrt B
 \le 8n^{3/2}\sqrt U/\sqrt B .
 \end{split}
 \tag{40.15}
\] The tail is zero above \(1/2\); using the larger displayed bound is
harmless. Set \[
 B_\beta=\frac{64n^3U}{\beta^2},\qquad
 \rho=\frac{\beta^2}{64n^3},\qquad E=2U.
 \tag{40.16}
\] Then the tail in (40.15) is at most \(\beta\), pointwise in every
phase.

Construct the actual module \[
 \Gamma_a=\{(z,w):z\in V,\ w-az\in R\},\qquad
 q_\rho(z,w)=q_0(z)+\rho q_0(w).
 \tag{40.17}
\] It is the determinant-one shear of \(V\oplus R\). Its ordinary
covolume is \(q^{-1}\), and its weighted squared normalized determinant
in ordinary dimension \(2n\) is \[
                              g_\rho(\Gamma_a)=\sqrt\rho/Q.
 \tag{40.18}
\] The second projection is \(R+aV\), contained in \(V\bar V\). It must
not be silently replaced by \(V\), or treated as an independent full
product lattice.

Require the strict gate \[
 E<\sqrt\rho/Q
 \quad\Longleftrightarrow\quad
 \beta>16n^{3/2}QU
 \quad\Longleftrightarrow\quad
                       q^2(4UB_\beta)^n<1 .
 \tag{40.19}
\] The last test is rational and exact. A basis of (40.17), its metric,
and every false branch have polynomial written height.

\section{4. Complete prefixes, horizontal lines and
omission}\label{complete-prefixes-horizontal-lines-and-omission}

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31} computes the entire canonical prefix through a squared cutoff,
including equality. Every word of squared norm at most the cutoff
belongs to that prefix: its nonzero projection beyond the prefix would
generate an \(R\)-line whose orbit Hadamard determinant is at most the
cutoff, contradicting the next canonical scale.

Apply this contract to (40.17) at \(E\). Its prefix is proper by
(40.19), and hence has native rank at most one. If zero or vertical,
record an invalid candidate. Otherwise write its field line as
\(K(1,T)\), \textbf{including \(T=0\)}, and compute \[
                       C_T=V\cap(T-a)^{-1}R .
 \tag{40.20}
\] The inverse means multiplication preimage; if \(T=a\), it imposes no
condition. Exact ideal intersections or ordinary HNF compute the full
ideal \(C_T\).

On the event \(q_0(y_a(x))\le B_\beta\), the actual pair \((x,y_a(x))\)
has \(q_\rho\)-norm at most \(E\). Its first coordinate is nonzero, so
the prefix is a graph, with \[
                      T x=y_a(x),\qquad x\in C_T.
 \tag{40.21}
\] This proves more than possible membership with another second
coordinate.

\textbf{Theorem 1 (pointwise actual-pair retention).} For every fixed
protected word \(x\), the ideal exact reader contains its actual pair
with probability at least \(1-\beta\), for each fixed phase and hence
for any charged source-derived phase distribution. Invalid candidates
count as failures. The original output is \(FC_T\subset I\) with its
unchanged \(\alpha\)-metric.

Keeping the horizontal graph is essential. If the centered second
coordinate is zero, the pair \((x,0)\) is still nonzero and must not be
discarded. Also \[
                         C_T=V\quad\Longleftrightarrow\quad
                                   T-a\in\mathfrak A.
 \tag{40.22}
\] There is no extra requirement \(TV\subseteq V\).

The two-output alternative has integral \(c=\overline{d_1-d_0}\), with
the outputs independent conditional on their common phase. Its
vector-tail constant is \(16n\|x\|_1/\sqrt B\); replace \(64\) by
\(256\) in (40.16), and \(16\) by \(32\) in (40.19). All arguments below
then apply to that actual module as well. The one-output formulation
avoids any nonzero-tag collision premise.

\section{5. An executable calibration of actual
properness}\label{an-executable-calibration-of-actual-properness}

Let \(P\) be an exact predicate on a valid graph candidate. It may
require \(C_T\subsetneq V\), a measured original-index budget, or a
separately specified terminal test. Invalid candidates have \(P=0\). For
the ideal law and exact canonical output, put \[
 \pi=\Pr[P],\qquad
 p_x=\Pr[P\text{ and the actual pair of }x
                         \text{ belongs to the prefix}].
\] Theorem 1 gives, without independence, \[
                    p_x\ge\pi-\beta,\qquad
 \Pr[\text{actual pair captured}\mid P]\ge1-\beta/\pi
 \quad(\pi>0).
 \tag{40.23}
\]

Fix an integer \(\kappa\ge2\), with \((\kappa+1)\beta<1\). Run bounded
independent implementations whose Bernoulli \(P\)-probability differs
from \(\pi\) by at most \(\beta/16\). With \[
 N_{\rm cal}\ge8\beta^{-2}\log(2/\delta_{\rm cal}),
 \tag{40.24}
\] the sample mean differs from that implemented probability by at most
\(\beta/4\), except with probability \(\delta_{\rm cal}\). This follows
directly from \(2\exp(-2N_{\rm cal}(\beta/4)^2)\le\delta_{\rm cal}\).
Including the implementation bias gives an error strictly below
\(\beta/2\).

Accept calibration only if \[
                           \widehat\pi\ge(\kappa+1/2)\beta.
 \tag{40.25}
\] Except on its declared confidence error, acceptance implies
\(\pi\ge\kappa\beta\); if \(\pi\ge(\kappa+1)\beta\), acceptance occurs
except on that error. On a correctly accepted calibration, every fixed
protected first obeys \[
                  \Pr[\text{actual pair captured}\mid P]
                                  \ge1-\kappa^{-1}.
 \tag{40.26}
\] All calibration trials, rejected predicates and recognized failures
are paid.

This is a probabilistic confidence statement, not a deterministic
algebraic certificate of a quantum probability. Rejection means only
that these parameters did not provide the specified progress
certificate. It does not assert that no original first exists or that
every other phase or scale fails.

\section{6. The clean reader used by a coherent
filter}\label{the-clean-reader-used-by-a-coherent-filter}

A bounded canonical algorithm returns a certified correct filtration or
recognized failure. Its filtration is mathematically unique. Encode the
selected prefix uniquely by HNF in the fixed actual lattice basis, exact
determinant comparisons, and a fixed field row-echelon convention.
Candidate ideals and the predicate \(P\) then have unique exact
encodings.

Here is the bounded coherent implementation, recalling the argument of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COHERENT_EQUATION_ACQUISITION_AND_FINITE_ORIGINAL_WORD_READOUT.md}{Chapter
32}. Fix a worst-case clock and register bound for every label in the
prepared family. Purify all measurements by retaining their outcome
registers. Run \(t\) fresh bounded attempts, select the first verified
result reversibly, and retain all histories. The probability of no
successful result on each input is at most \(2^{-t}\). Copy only the
unique prefix encoding to a clean output register, then reverse the
entire producer.

If the producer's failure probability is \(e\), this clean operation
differs from ideal canonical XOR by at most \(2\sqrt e\) in operator
norm on clean workspace. On the successful sector the copied string is
exactly the same regardless of the history; on the complementary sector
the two possible XOR actions differ by at most two. Uncomputation
removes producer phases. Orthogonality of the input-label blocks makes
the maximum error bound uniform on arbitrary superpositions, including
those entangled with an external register.

Thus \(t=O(\log(1/\eta_{\rm coh}))\) gives error at most
\(\eta_{\rm coh}\), with polynomial reversible overhead. Retained
measurement histories, bounded memory access, certificate verification
and gate synthesis are all included. No quantum random-access-memory
primitive or variable-time unit-cost subroutine is assumed.

For a chosen phase law \(\nu\), the ideal preparation and clean reader
give \[
 |\Psi\rangle
  =\sum_{b,d} A_{b,d}\,
      |b,d,\gamma,a,C_{b,d},P(b,d)\rangle,
 \qquad
 \sum_{P(b,d)=1}|A_{b,d}|^2=\pi .
 \tag{40.27}
\] For a list with repeated phases, keep its list index as well. This is
a normalized state on known labels and computed candidates, not a state
initialized at an unknown first.

Every finite approximation is charged at the interface where it occurs:
state-vector error for label-independent range preparation, uniform
operator error for controlled phases, Fourier transforms and clean
canonical calls. Divide the final error allowance among the bounded
number of operations. Only logarithmically many additional precision
bits and repetitions are required.

\section{7. Coherent conditioning preserves the proven
law}\label{coherent-conditioning-preserves-the-proven-law}

Assume calibration has correctly certified \(\pi\ge\pi_0:=\kappa\beta\).
Choose a power of two \(L\) with \[
                         2/\sqrt{\pi_0}\le L<4/\sqrt{\pi_0}.
\] A filtering trial chooses with equal probability either no Grover
iteration, or a uniform \(j\in\{0,\ldots,L-1\}\) iterations. Each
iteration uses the reflection about \(|\Psi\rangle\), implemented by the
bounded preparation and its inverse, and the sign flip on the exactly
computed flag \(P\).

If \(\pi\ge1/4\), the no-iteration half alone succeeds with probability
at least \(1/8\). Otherwise let \(\sin^2\theta=\pi\). The
uniform-iteration half has mean success \[
 \frac1L\sum_{j<L}\sin^2((2j+1)\theta)
   =\frac12-\frac{\sin(4L\theta)}{4L\sin(2\theta)}
   \ge\frac12-\frac1{4L\sqrt{3\pi_0}}>\frac14 .
 \tag{40.28}
\] Thus the whole trial succeeds with probability at least \(1/8\).

For every \(j\), the successful component is a scalar multiple of the
original good component of (40.27). Conditional on success, its
candidate distribution is therefore exactly the original law conditioned
on \(P\). Mixing the iteration counts does not change it. In particular
(40.26), including actual-pair capture, survives this amplification.

Use \(O(\log(1/\delta_{\rm stop}))\) trials, with a declared exhaustion
outcome. The total number of preparation/reader uses is \[
 O\!\left((\kappa\beta)^{-1/2}\log(1/\delta_{\rm stop})\right).
 \tag{40.29}
\] A telescoping operator-norm bound budgets all circuit errors so that
the entire bounded output experiment changes by at most
\(\delta_{\rm out}\) in total variation. There is no unpriced division
by the small original \(\pi\): the ideal amplified trial has the proved
constant success probability.

After measurement, check original ideal inclusion, nonzeroness, the
predicate and every claimed index exactly. Recompute the canonical
prefix on the measured label with its bounded certified algorithm if
exact canonical provenance is required; recognized failure returns
exhaustion. The resulting extra error is included in the declared output
budget. Spurious strings never authorize an invalid lattice output.

The classical-label wrapper may instead repeat measured trials until
\(P\), costing \(O(\pi^{-1})\) candidate calls with a bounded clock. It
still invokes the quantum canonical algorithm unless a separate
classical implementation has been proved. Coherent filtering improves
this dependence to inverse square root. Calibration itself costs (40.24)
and may dominate; no complexity-class separation is asserted.

\section{8. Scale, height and complete
cost}\label{scale-height-and-complete-cost}

The tail parameter cannot be reduced without checking (40.19). For the
compact cap (40.5), its threshold is \[
                         16n^{3/2}QU<48n^{5/2}/Q.
 \tag{40.30}
\] Select the smallest negative power of two above the exact threshold
that also satisfies \((\kappa+1)\beta<1\), or report that the declared
scale provides no admissible parameter. This uses the rational test in
(40.19), not approximate slope comparisons.

For any fixed polynomial budget on \(\kappa\), the declared compiler
magnitude can be increased by a polynomial factor to ensure an
admissible interval. Its accepted \(Q\) remains between known polynomial
bounds independent of original numerical heights. A suitable \(\beta\)
has polynomial numerical inverse. All such choices and clocks are fixed
before observing a favorable outcome.

The formation cost, every rejected trial, calibration and filtering
therefore have total bound \[
             2^{O(\log^2(2n))}
                      \operatorname{poly}(B_{\rm in})
 \tag{40.31}
\] when \(\kappa,\beta^{-1}\) and the inverse confidence allowances are
polynomial in \(n\), with fixed degree bounds. More generally their
displayed numerical factors in (40.24) and (40.29) must be included. A
short binary encoding of a very small probability is not sufficient.

The native rank of the graph algorithm is two. Canonical query inputs
have polynomial original bit height, uniformly over all labels: field
lifts, CRT maps, rational shears and weights do not hide a scan over
\(q\). Clean compilation raises cost only to a fixed polynomial in this
bounded cost. The exponent on \(B_{\rm in}\) is consequently fixed.

The stronger classical LLL line reader requires its own inequality
\(2^{2n+1}E<g_\rho(\Gamma_a)\). Classical measured-law Fourier
simulation requires its separately proved frequency-separation or
structural contract. Neither follows from the balanced gate. Increasing
the compiler scale can alter the actual properness rate, so it cannot be
assumed to improve \(\pi/\beta\).

There is a useful finite-accuracy distinction. The finite-Fejér
simulator of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLASSICAL_SIMULATION_OF_FOURIER_CARRY_SAMPLING.md}{Chapter
37} reaches sampling accuracy \(\epsilon_{\rm sam}\) under the
sufficient conditions \[
 L_F\ge48n^2/\epsilon_{\rm sam}^2,\qquad
                  \lambda_1(V^*)>2L_F\sqrt n.
\] Calibration at bias scale \(\beta\) may take
\(\epsilon_{\rm sam}\le\beta/16\). Even an independently improved
actual-dual certificate is bounded by ordinary Minkowski,
\(\lambda_1(V^*)\le\sqrt n\,Q\). Thus this particular simulator requires
\[
                           Q>24576n^2/\beta^2.
\] For the smallest admissible negative-power-of-two tail parameter,
(40.5) also gives \[
              16n^{5/2}/Q<\beta\le96n^{5/2}/Q.
\] Combining the last two inequalities would force \(Q<(3/8)n^3\),
incompatible with Chapter 39's declared large polynomial frame scale.
The norm-only dual certificate is still stronger. Quantum phase
preparation and canonical computation pay only logarithmic dependence on
their approximation accuracy, while the empirical estimator still pays
its numerical \(\beta^{-2}\) trial count. This comparison concerns the
known sufficient Fejér certificate; it proves neither a classical lower
bound nor positive proper mass.

\section{9. Finite phase banks acquired before
calibration}\label{finite-phase-banks-acquired-before-calibration}

Uniform \(H\) is already preparable. A finite bank nevertheless makes
phase-by-phase calibration explicit without enumerating \(H\).

First, let \(\gamma_1,\ldots,\gamma_n\) be any written ordinary basis of
\(W\), and put \[
 M=2\lceil Q\rceil\lceil\sqrt n\rceil+1,\qquad
 \Omega_{\rm det}=\{r\zeta^j\gamma_i: i\le n,\ j<n,\ 0\le r<M\}.
 \tag{40.32}
\] Every nonzero \(z\in V\) has \(q_0(z)\ge Q^{-2}\), because
\((z)\mathfrak A\) is integral and AM--GM bounds its norm. For
\(w\in R\setminus\bar{\mathfrak A}\), selfduality supplies \(i\) with
\(\langle\gamma_i,w\rangle\notin\mathbb Z\). Center the coefficients of
\(\gamma_i\bar w\). This is a nonzero word of \(V\), so one coefficient
has centered absolute value at least \(1/(Q\sqrt n)\). A root rotation
reads it. The finite geometric-sum estimate then gives \[
 \left|M^{-1}\sum_{r<M}e^{2\pi i r\langle\zeta^j\gamma_i,w\rangle}\right|
             \le\frac14 .
\] Consequently the uniform list, including multiplicities, satisfies \[
 1-\operatorname{Re}\mathbb E_{\gamma\in\Omega_{\rm det}}
                           e^{2\pi i\langle\gamma,w\rangle}
                         \ge\frac1{2n^2}.
 \tag{40.33}
\] Its size is \(O(n^{5/2}(Q+1))\), polynomial at compact scale. Its
phases need only have polynomial written height; physical shortness is
not assumed.

There is a smaller randomized bank. For rational
\(0<\epsilon,\delta<1/2\), take \[
 L_{\rm bank}=\left\lceil16\epsilon^{-2}
      (2+\lceil\log_2q\rceil+\lceil\log_2\delta^{-1}\rceil)\right\rceil
 \tag{40.34}
\] independent uniform labels and their actual \(W\)-representatives.
With probability at least \(1-\delta\), \[
 \left|\mathbb E_{\gamma\in\Omega}
             e^{2\pi i\langle\gamma,w\rangle}\right|\le\epsilon
 \quad\text{for all }w\notin\bar{\mathfrak A}.
 \tag{40.35}
\] For each nonzero character its uniform mean is zero. The
bounded-variable exponential-moment bound on real and imaginary
components gives failure at most \(4e^{-L_{\rm bank}\epsilon^2/8}\); a
proof-only union over \(q-1\) characters proves (40.35). The algorithm
performs no such enumeration or test. Finite uniform rejection clocks
add their declared failure.

For comparison with the two-output nonzero-tag calculation, cyclic
Parseval on a protected label \(h_0\) of order \(d\) gives \[
 \Pr[\lambda(h_0,\Delta)\ne0]
 =d^{-1}\sum_{j<d}\mathbb E_{h,h'}
   [1-\operatorname{Re}\phi_\Omega(
       U_{jh_0}(h)-U_{jh_0}(h'))],
 \tag{40.36}
\] where \(U_a(h)=\mathcal D(h+a)-\mathcal D(h)\) and
\(\phi_\Omega(w)=\mathbb E_\gamma e^{2\pi i\langle\gamma,w\rangle}\).
The differences are actual integer carry classes modulo
\(\bar{\mathfrak A}\). Under the usual dual-separation hypothesis, the
repeated odd-grid collision proof gives \(8/27\) with uniform phases. A
bank of contrast \(\kappa_{\rm ph}\) therefore gives at least
\(\kappa_{\rm ph}8/27\); use \(\kappa_{\rm ph}=1/(2n^2)\) or
\(1-\epsilon\).

The one-output retention theorem does not need this nonzero-tag
estimate. Its tail is pointwise in phase, so every known bank can be
tested directly by Sections 5--7. Exhaustive calibration costs the bank
size times its per-phase budget; randomized banks carry their failure
probability. Neither contrast nor the small number of phase parameters
proves a useful proper-output rate.

If a stage tests at most \(J\) phase/scale candidates and selects the
first empirical pass, assign each candidate calibration confidence at
most \(\delta_{\rm cal}/J\), and likewise divide every probabilistic
sampler/preprocessing confidence allocated to that search. The union
bound then controls the whole bounded, possibly adaptive search; the
calibration logarithm grows by \(\log J\), while the \(J\) candidate
trials themselves remain fully charged.

\section{10. A bounded original-index
chain}\label{a-bounded-original-index-chain}

Let \(I_0,G_0\) denote the original source and Gram, and let \(U_0\) be
the squared norm of an acquired incumbent. The developed
independent-vector algorithm gives one with \(U_0\le(2000n)^2\mu(I_0)\).
Keep every later ideal in original coordinates. Include in \(P\) the
exact condition \[
                       [I_0:C]^2\det G_0\le U_0^n.
 \tag{40.37}
\] Any subideal retaining an original first satisfies it: the rotations
of that first span a sublattice contained in \(C\), and Hadamard bounds
their Gram determinant by its squared norm to the \(n\)-th power.

Every accepted proper cut has index at least two. Thus a branch has at
most \[
 T_0=\left\lfloor\frac n2\log_2(U_0/g_{I_0})\right\rfloor
                                      =O(n\log(2n))
 \tag{40.38}
\] proper cuts. Use an integer upper bound and (40.37) to implement the
clock; no transcendental comparison is necessary.

Choose, for example, \(\kappa=32(T_0+1)\). At each stage recompile the
actual current ideal and recalibrate its actual rate. Assign
calibration, exhaustion and output-error allowances each at most
\(1/[32(T_0+1)]\). On a correctly passed stage, a fixed original first
still in the current ideal remains there with conditional probability at
least \(1-1/\kappa\). These statements hold for every previous
successful history. A union bound over the bounded chain preserves that
fixed first with probability at least \(7/8\). If Section 12's
probabilistically acquired lower bounds are used, assign them a further
total budget at most \(1/16\); the combined bound is still greater than
\(3/4\).

Each displayed stage allowance applies to the entire portfolio search,
with the subdivision just specified, rather than independently to every
unadjusted phase test. Any randomized phase-bank guarantee used in the
inference is charged within that same stage budget.

Recognized preprocessing failure, compiler exhaustion or rejected
calibration halts and returns the current ideal. Such a halt creates no
new first-loss event. It is not declared a solved shortest-vector
instance.

Write every accepted subideal by HNF relative to \(I_0\), and recompute
its Gram from \(G_0\). The index bound gives polynomial
original-coordinate height in \(B_{\rm in}+\log[I_0:C]\). It prevents
repeated transformations from taking a new power of the previous input
height. Oversized candidates are rejected before recursion, and all
branch clocks remain bounded by (40.31).

\section{11. Principal firsts and a measured word
terminal}\label{principal-firsts-and-a-measured-word-terminal}

If a protected first \(x\) generates the current ideal, every proper
\(R\)-subideal omits it. The omission theorem therefore forces \[
                                  \pi\le\beta.
 \tag{40.39}
\] A correctly calibrated properness test must reject. This concerns a
first that generates the ideal, not every weighted ideal which happens
to be principal. Rejection alone does not certify principality or
identify a word.

There is an input-checkable terminal when an actual acquired word \(u\)
passes the exact HNF test \(I=Ru\). Write \[
 \tau=\alpha u\bar u,\quad M=q_\tau(1),\quad
 0<l\le\min_\sigma\tau_\sigma
\] with certified rational \(l\). Every original first \(uz\) then has
\[
                                  q_0(z)\le M/l.
 \tag{40.40}
\] If \(K=\lceil M/l\rceil=O(\log n)\), enumerate the complete
coefficient ball through \(K\), evaluate the original metric exactly and
return all minima. There are at most \((2n+1)^{O(K)}\) trials: an
integer coefficient vector of squared norm at most \(K\) has
\(\ell^1\)-norm at most \(K\) and can be written as at most \(K\) signed
unit steps.

If \(2\min_\sigma\tau_\sigma>M\), every nonroot word has cost greater
than \(M\), so the first shell is exactly the root orbit of \(u\).
Boundary cases belong to the complete enumeration. Neither a generator
nor a small ratio in (40.40) is assumed to appear whenever an unknown
first generates the current ideal.

\section{12. A source-only cofactor bound and a second word
terminal}\label{a-source-only-cofactor-bound-and-a-second-word-terminal}

A further measured criterion uses the known unitary ideal \[
                                  W_0=I\bar I^{-1}.
\] For every nonzero \(z\in I\), its integral cofactor
\(\mathfrak C_z=(z)I^{-1}\) obeys \[
                         \mu(\mathfrak C_z,q_0)\ge\mu(W_0,q_0).
 \tag{40.41}
\] If \(0\ne w\in\mathfrak C_z\), then \(w\bar z/z\in\bar I I^{-1}\),
with exactly the same magnitude at every embedding as \(w\). Conjugation
proves (40.41). This needs no shortestness or class-number assertion.
Moreover the compiled \(W=(\bar F/F)W_0\) is isometric to \(W_0\).

For an actual captured pair let \[
 w=ax-y_a(x)=(a-T)x\in R,\qquad
                  \mathfrak C_x=(x)\mathfrak A .
\] The exact projection formula gives \[
                             C_T=V\quad\Longleftrightarrow\quad
                                          w\in\mathfrak C_x .
 \tag{40.42}
\] Indeed \(T-a=-w/x\), so (40.22) is precisely \(w/x\in\mathfrak A\).
This includes nonintegral \(a\) and nonunit labels. Changing the residue
lift changes \(w\) by an element of \(\mathfrak C_x\).

Suppose a rational \(L>0\) has been certified below \(\mu(W_0,q_0)\).
The developed
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CLOSED_RADIUS_ONE_LIST_DECODING.md}{closed
radius-one algorithm}, including its acquired dual advice, is always
sound and complete with any prescribed confidence \(1-\delta_L\). An
empty unit list gives \(L=2\) on its completeness event, since this
integral selfdual lattice has integer squared grades. Charge the
possible omission to a separate failure budget; emptiness by itself is
not a deterministic certificate. On a fixed source \(W_0\), acquire the
list once and reuse that event over all phases and compiler outputs. If
the current ideal changes during a chain, sum the budgets over the
bounded number of new acquisitions, as in Section 10. Alternatively use
a deterministically proved lower bound. Higher empty caps can be used
only when their complete listing cost and confidence have independently
been paid. Choose rational \(0<u_0\le Q^{-2}\), \(r_x,r_y>0\) with
\(r_x^2\ge U\), \(r_y^2\ge B_\beta\), and certified embedding bounds
\(0\le l_a\le\min|a_\sigma|\), \(h_a\ge\max|a_\sigma|\). The sufficient
test is \[
                    l_a^2u_0>B_\beta,\qquad
                         (h_a r_x+r_y)^2<L .
 \tag{40.43}
\] The first inequality forces \(w\ne0\); otherwise \(y=ax\) is too
large. The second gives \(q_0(w)<L\). Equation (40.41) then excludes
\(w\in\mathfrak C_x\), proving properness on actual-pair capture. These
are source- and outcome-dependent rational tests, not a supplied first.
Fix a finite interval-refinement budget; unresolved tests are rejected.

There is also a complete word reader. If (40.43) and actual-pair capture
hold, then \[
                         x=\frac{w}{a-T},\qquad
                          0<q_0(w)<L,\quad w\in R.
 \tag{40.44}
\] For numerical \(L=O(\log n)\), enumerate all such coefficient words
and divide by the known nonzero \(a-T\). Test original membership and
the original objective after multiplying by \(F\). The complete list
contains a first; its least verified nonzero word is therefore a first.
All false trials and duplicates are paid.

For \(L=2\), \(w\) is a coefficient root. Thus \(F/(a-T)\), when the
actual pair is captured, is itself an original first up to rotation. One
field division suffices. A false branch may give an invalid word or a
valid nonminimum; membership and norm tests alone do not certify that
the unknown first was captured. The calibrated actual-pair guarantee, or
a separately proved event, supplies the success probability. Complete
listing in (40.44) introduces no extra root-hit factor.

The spectral flag (40.43) can be computed before the canonical call. If
that flag is the entire predicate, calibrate and coherently filter the
sampler together with the bounded interval arithmetic, then run the
canonical reader on the accepted multiplier. The same \(p-\beta\) bound
follows from (40.15). This can reduce the cost per calibration trial. A
predicate using actual properness or an original-index bound still
requires its candidate computation. No positive probability for either
flag is inferred.

This criterion puts a computable lower bound in place of an unknown
cofactor minimum. It still needs a paid probability of a passing event.
Phase contrast modulo \(\bar{\mathfrak A}\) is not that event:
properness in (40.42) concerns the different unknown ideal
\(\mathfrak C_x\).

\section{13. An explicit selected-phase
control}\label{an-explicit-selected-phase-control}

The following example demonstrates a genuine proper captured pair, while
also making clear why such a control is not a general rate theorem.

Let \(b\ge8\) divide \(n\) dyadically, \(\theta=\zeta^{n/b}\),
\(\pi_b=1-\theta\), and take \[
                I=R,\qquad \alpha=(\pi_b\bar\pi_b)^{-1}.
\] Its first shell is \(\pi_b\zeta^j\). In the lower field, the other
coset of \(\pi_b^{-1}R/R\) has all \(b\) coefficients half-integral and
norm at least \(b/4>1\); orthogonal extension proves this assertion.

Choose fixed even \(m\ge16\), \(F=m+i\), \(q_G=m^2+1\). Here
\(N(FR)=q_G^{n/2}\), so the paired determinant scale is \(q_G^{-1/2}\).
Prepare the known phase \[
                \gamma_*=(\bar F/F)\sum_{\ell<b/2}\theta^\ell.
 \tag{40.45}
\] The Gaussian factors in these positions have phase \(\bar F/F\); all
others have phase zero and deterministic zero Fourier output.

For completeness, the relevant exact scalar bound is elementary. Put
\(s=m/2\), \(h=(q_G-1)/2\), and parameterize centered
\(F^{-1}\mathbb Z[i]/\mathbb Z[i]\) by \(x(t)=([-mt]_{q_G}+it)/q_G\),
\(-h\le t\le h\). Writing \(z(t)=\operatorname{round}(mt/q_G)\), the
residual phase after the integer character \(1\) is
\(e^{4\pi i z(t)/q_G}\). At \(d_0=1\) the amplitude has real part at
least \(1/2\). At \(d_1=1-s(1+i)\), let \(k=s(1-m)\). The internal jumps
occur at \(jm-s\) for \(j\le0\), and \(jm-s+1\) for \(j\ge1\). Each half
is geometric with ratio \(-e^{\pi i(5-m)/q_G}\), whose distance from
\(1\) is at least one. Their total discrete-derivative Fourier
contribution is at most \(16\pi/q_G\). The cyclic seam has magnitude
\(2\sin(2\pi m/q_G)\ge8m/q_G\). Summation by parts, whose denominator is
at most two, gives \[
                   p(d_0)\ge1/4,\qquad p(d_1)\ge4m^2/q_G^4.
 \tag{40.46}
\]

Use two outputs at the fixed phase. The ordered target pair in every
active factor has probability at least \((m^2/q_G^4)^{b/2}\).
Conjugation of their difference gives \[
 c=\frac{1+i}{2}\sum_{\ell<b/2}\theta^{-\ell}
                         =\frac{-i\theta}{\pi_b}\pmod{FR}.
\] The actual tag of \(x=\pi_b/F\) is exactly \(-i\theta/F\), with no
outside components. In the unweighted pair metric its squared norm is
\(3/q_G<q_G^{-1/2}\). The proper canonical line therefore has
\(T=-i\theta/\pi_b\), and exact projection gives \[
                                C=\pi_bV,\qquad FC=\pi_bR .
 \tag{40.47}
\] It retains every original first and has index \(2^{n/b}\).

For fixed \(b,m\) this is a constant-probability actual-law control. The
completely independent Gaussian factors may instead be sampled locally
until their named ordered pairs occur, costing expected
\(O(bq_G^4/m^2)\) local trials. That is an altered conditioned
procedure, not the original unconditioned law. Its cap certificate is
the exact displayed pair, not an inherited tail bound.

All scalar factor probabilities can also be approximated and sampled
classically in polynomial numerical \(q_G\) time. The target residue is
writable directly, and the family already has an elementary first-shell
description. Thus the example proves neither a quantum advantage nor a
universally passing calibration. It illustrates what a source-acquired
phase structure and an independently justified cap pattern can
accomplish.

\section{14. The proved boundary}\label{the-proved-boundary}

\textbf{Theorem 2 (bounded calibrated unary processing).} On an
arbitrary weighted unary input, the compact compiler and single-output
construction provide a bounded actual candidate reader with omission at
most \(\beta\), uniformly for every fixed original first and every
accepted frame. A correctly passed properness calibration yields a
conditional actual-pair retention probability at least \(1-1/\kappa\).
The coherent filter preserves that conditioned law with the stated
query, clock and approximation costs. A sequence obeying the
original-index budget has bounded length and polynomial original height,
and retains a fixed first with the declared overall confidence.

The algorithm may halt at the original input because calibration does
not pass. It may halt at a proper ideal without producing a word. The
measured generator terminal or the finite-wrap terminal gives exact
original-word recovery only on its explicitly checked and
probabilistically retained branch. No universal passing rate,
universally acquired terminal, or unconditional exact-SVP conclusion
follows.

The two central missing quantitative claims are now distinct: an actual
phase/reader family must supply useful proper mass at an admissible cap;
and an eventual retained source must pass a complete original-word
terminal. Compact coordinates, a unique canonical prefix and coherent
amplification do not establish either claim by themselves.

\section{15. Sources and attribution}\label{sources-and-attribution}

The compact original-input acquisition is developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COMPACT_CYCLIC_FRAMES_FOR_MARKED_LATTICES.md}{Chapter
39}; canonical computation, coherent compilation and independent-vector
preparation are respectively
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31},
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COHERENT_EQUATION_ACQUISITION_AND_FINITE_ORIGINAL_WORD_READOUT.md}{Chapter
32} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{Chapter
35}. The finite carry operation and weighted quantile are developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FOURIER_CARRY_SAMPLING_AND_EQUATIONS_ON_AN_ORIGINAL_MINIMUM.md}{Chapters
36} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/WEIGHTED_FOURIER_PAIRS_AND_ORIGINAL_READOUT.md}{38},
with the actual general quotient proof
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FINITE_ABELIAN_FOURIER_CARRIES_AND_PAIRED_IDEALS.md}{Finite
abelian Fourier carries and paired ideals}.

The single-output graph was independently derived in the frozen source
\emph{Programmed primary images and uncancelled Fourier affine graphs},
SHA-256
f3c59e07\allowbreak{}6446a192\allowbreak{}4b7cb7c2\allowbreak{}c5708037\allowbreak{}ac5db818\allowbreak{}bf443280\allowbreak{}774a94d6\allowbreak{}0655b0dd. The
calibration, coherent filter and bounded chain were developed in
\emph{Calibrated properness filters and original first retention},
SHA-256
d0d4bea3\allowbreak{}162327d9\allowbreak{}0c74faed\allowbreak{}99bc89d2\allowbreak{}d8662cbe\allowbreak{}dcc44fed\allowbreak{}7832afeb\allowbreak{}79f62e79. Their
operative arguments are proved in full above; these identifiers give
provenance, not inaccessible missing proofs.

The finite phase-bank source is
069904da\allowbreak{}f9fb9961\allowbreak{}14b8a9e4\allowbreak{}afa0bbba\allowbreak{}09254c03\allowbreak{}11c62d67\allowbreak{}81ac760b\allowbreak{}f146485f; the
unitary cofactor bound is
8779e842\allowbreak{}fa636d5b\allowbreak{}6c9f9654\allowbreak{}eb150516\allowbreak{}12e55231\allowbreak{}3d4356cd\allowbreak{}a804b142\allowbreak{}2707765a, with
the completeness-confidence clarification frozen separately at
39084221\allowbreak{}8db3d609\allowbreak{}67c78e6b\allowbreak{}b98de037\allowbreak{}fd8adbb6\allowbreak{}48f95d8f\allowbreak{}e96931be\allowbreak{}a40fd9a7. The
randomized simultaneous phase bank was supplied by the parent
derivation. The finite-wrap division reader was sharpened in independent
review and frozen at
7500cd31\allowbreak{}c844171a\allowbreak{}dfbcb24e\allowbreak{}c3f2a270\allowbreak{}db4f8054\allowbreak{}e278c0e6\allowbreak{}ef4b65d2\allowbreak{}dcbfe0b2. The
fine-accuracy comparison is the analytically reviewed source
4dbcd2a3\allowbreak{}8b05363f\allowbreak{}049ad827\allowbreak{}e2109460\allowbreak{}724ace89\allowbreak{}9dfa36f0\allowbreak{}673edf2c\allowbreak{}e817a1d4; its
operative algebra appears in Section 8. The selected-phase control
ace1c428\allowbreak{}29a31100\allowbreak{}972382a2\allowbreak{}c8eecd2f\allowbreak{}cfe54516\allowbreak{}b06448b5\allowbreak{}b073c836\allowbreak{}90b23e12 uses
the published
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/PROPER_FOURIER_PAIR_CAPTURE_FROM_A_GAUSSIAN_CARRY_SEAM.md}{Gaussian
carry-seam proof}, frozen corrected source
8e747065\allowbreak{}6957366f\allowbreak{}09a15da4\allowbreak{}e94c6cc3\allowbreak{}20e05eff\allowbreak{}0c946e94\allowbreak{}f35c1cfe\allowbreak{}656ab3f2.

The finite-wrap reader's corresponding completeness-confidence
clarification is frozen at
61d0afda\allowbreak{}9a0d3cb1\allowbreak{}bb84b53f\allowbreak{}7a4619c7\allowbreak{}3c77fd43\allowbreak{}73c4876b\allowbreak{}752e5bd9\allowbreak{}77055ecf.
Section 12 includes that qualification explicitly.

\chapter{41. Deterministic frames and scalar Fourier
equations}\label{deterministic-frames-and-scalar-fourier-equations}

Chapter 41.

A finite quotient can be useful even when it has no preferred generator.
This chapter constructs a suitable quotient directly from an arbitrary
fixed-rank marked lattice and then uses one scalar Fourier reading to
obtain an equation on a protected original shortest word. The
construction requires neither a cyclic quotient nor a conjugate-coprime
ideal.

There are two distinct operations. First, short independent vectors let
us round an approximate isometry to a free submodule of the original
lattice. This step is deterministic after the developed quantum
preprocessing. Second, an explicitly prepared phase on the resulting
finite abelian quotient gives a short scalar tag. A polynomial-size bank
of half-integral phases ensures that this tag is nonzero with constant
probability. A canonical prefix of the actual tag lattice then gives a
section of the original source, with its exact original metric.

A proper prefix in the enlarged tag lattice need not project to a proper
section of the source. We prove the formation, probability and readout
statements without assuming that useful original progress follows. The
distinction is the same one that motivates the calibration in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CALIBRATED_FOURIER_SECTIONS_AND_ORIGINAL_RETENTION.md}{Chapter
40}.

\section{1. The input, the output, and the two notions of
rank}\label{the-input-the-output-and-the-two-notions-of-rank}

Fix a dyadic integer \(n\ge4\), and write \[
 K=\mathbb Q(\zeta_{2n}),\qquad R=\mathbb Z[\zeta].
\] The original input is an ordinary lattice \(L\) of dimension
\(N_0=rn\), given by an integer basis, a positive rational Gram matrix,
and an integral isometry \(J\) satisfying \(J^n=-1\). The bound on \(r\)
is fixed. Multiplication by \(\zeta\) means applying \(J\).

An ordinary lattice is a free abelian group with a positive quadratic
form. Its ordinary rank is its dimension over \(\mathbb Q\). Its native
rank is its dimension over \(K\) after extending scalars. Thus one
native coordinate consists of \(n\) ordinary coordinates. The input is
not assumed free as an \(R\)-module.

Write \(B_{\rm in}\) for the original binary input length and \(\mu(L)\)
for the least squared norm of a nonzero word. We use length units for
normalized determinants of the original lattice: \[
          \operatorname{nd}(P)=\operatorname{covol}(P)^{1/\operatorname{rank}P}.
\] For the later graph lattices it is convenient to use the squared
quantity \[
          g(P)=\operatorname{covol}(P)^{2/\operatorname{rank}P}.
 \tag{41.1}
\] Every occurrence below states which convention is used.

\textbf{Theorem 1 (an acquired scalar equation).} From the written
input, a bounded algorithm returns the following correct preprocessing
data or recognized failure, charged in the stated error allowance: an
actual marked prefix \(M\subseteq L\) containing every original first,
an invertible marked map \[
                       F:K^k\longrightarrow M\otimes\mathbb Q,
                     \qquad 1\le k\le r,
\] and the finite abelian quotient of the actual overmodule \[
                  V=F^{-1}M\supset R^k,\qquad H=V/R^k.
 \tag{41.2}
\] At fixed accuracy parameters the index \(|H|\) has \(O_r(n\log(2n))\)
bits, independently of the numerical height of the input presentation.

The subsequent scalar Fourier construction has the following properties.

\begin{itemize}
\tightlist
\item
  A single output at any supplied rational phase retains each fixed
  original first in an acquired original section, with ideal-law
  omission at most a chosen \(\beta\).
\item
  A deterministic bank of \(O_r(n^2)\) phases and two outputs at a
  common phase retain each fixed original first with a nonzero scalar
  tag at total paid probability strictly greater than \(1/5\).
\item
  The tag lattice has native rank \(k+1\), and its acquired canonical
  prefix has rank at most \(k\). Its original projection is computed
  exactly, including vertical prefixes.
\item
  Every candidate is returned with its actual inclusion in \(L\) and
  exact original Gram. No approximate objective is substituted when
  comparing original words.
\end{itemize}

The bounded cost is \[
 2^{O_r(\log^2(2n))}
   \operatorname{poly}\!\left(
       B_{\rm in},\operatorname{bits}(\gamma),
       \operatorname{bits}(\beta),\operatorname{bits}(\varepsilon),
       \log(1/\delta)\right).
 \tag{41.3}
\] Here \(\gamma\) is an optional supplied phase, \(\varepsilon\) is the
frame accuracy, and \(\delta\) is an implementation-error allowance. For
the stated finite bank and fixed parameters, their written sizes are
already polynomial in the original input length.

The theorem does not assert that the original section is proper, that
the algorithm recognizes which candidate retained a first, or that a
shortest word has been recovered.

\section{2. The developed algorithmic
contracts}\label{the-developed-algorithmic-contracts}

We use four previously proved interfaces.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31} computes the exact canonical filtration of a marked lattice, with
bounded clocks, recognized failures, exact verification, and polynomial
original-height output bases. Its increasing quotient scales are
normalized determinants in length units. Denote the least and greatest
scales by \(s_{\min}\) and \(s_{\max}\).

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{Chapter
35} gives ordinarily independent original words with \[
                    \|y_j\|\le2000d\,\operatorname{nd}_j(P)
 \tag{41.4}
\] in ordinary dimension \(d\). The repeated scale
\(\operatorname{nd}_j\) is the canonical scale occupying the \(j\)-th
ordinary position. Each returned word, norm and independence assertion
is checked. At fixed native rank its bounded cost is quasipolynomial in
the field degree and polynomial in the written height. The factor
\(2000d\), rather than a sharper primary-source constant, is used
throughout this chapter.

The finite range and Fourier constructions of Chapter 6 implement
transforms of written finite abelian groups with error at most \(\nu\),
using time polynomial in the logarithms of their orders and in
\(\log(1/\nu)\). They do not enumerate the group. Their controlled
coherent versions use operator-norm errors for gates and a state-vector
error for initial range preparation.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COHERENT_EQUATION_ACQUISITION_AND_FINITE_ORIGINAL_WORD_READOUT.md}{Chapter
32} supplies the bounded coherent copy-and-uncompute interface for a
unique canonical output. We only need it if candidate formation is to
remain coherent. The measured-label algorithm below already follows from
the preceding three contracts.

These are developed algorithms, not additional ideal-lattice sampling or
filtration oracles. We charge every invocation and every failed attempt.

\section{3. A prefix containing every original
first}\label{a-prefix-containing-every-original-first}

Apply (41.4) to \(L\) and retain its first output \(y\ne0\). Then \[
                       t=\|y\|\le2000N_0s_{\min}(L).
\] Compute the primitive canonical prefix \[
                                M=L_{\le t}.
 \tag{41.5}
\] This means the last term whose quotient scales are at most \(t\).

Every lattice vector of length at most \(t\) belongs to this prefix.
Otherwise its nonzero projection to the remaining quotient would
generate a rank-one ordinary lattice of normalized determinant at most
\(t\), although that quotient has least canonical scale greater than
\(t\). Orthogonal projection cannot increase length. The assertion
includes equality at the cutoff.

Consequently \(M\ne0\) and contains every original first. Uniqueness of
the canonical filtration makes its terms invariant under the isometry
\(J\), so their ordinary ranks are multiples of \(n\). Let \[
       \operatorname{rank}_R M=k,\qquad N=kn,\qquad
       s=\operatorname{covol}(M)^{1/N}.
\] The canonical scales of \(M\) lie between \(s_{\min}(L)\) and
\(2000N_0s_{\min}(L)\). Since \(s\) is their dimension-weighted
geometric mean, \[
                              s_{\max}(M)\le2000N_0s.
 \tag{41.6}
\]

Apply Chapter 35 again to the actual original metric of \(M\). It gives
\(N\) ordinary independent words \(b_1,\ldots,b_N\in M\) satisfying \[
                  \|b_j\|\le C_0s,\qquad C_0=(2000N_0)^2.
 \tag{41.7}
\] They need not generate \(M\) over \(\mathbb Z\). This will not cause
an index loss: we use their parallelepiped only to round target columns
into \(M\).

Since \(\mu(M)=\mu(L)\), the ordinary Minkowski bound gives \[
                              \mu(L)\le Ns^2.
 \tag{41.8}
\] All cutoff and determinant comparisons can be made by rational
powers. No lower bound on a gap between canonical slopes is required.

\section{4. Field coordinates and the physical
target}\label{field-coordinates-and-the-physical-target}

Choose a \(K\)-basis of \(M\otimes\mathbb Q\) by rational linear algebra
on the root orbits of ordinary input basis vectors. Greedily retaining a
vector whose \(n\) rotations enlarge the current span suffices. The
resulting rational coordinate transformations have polynomial written
height.

The original rational bilinear form determines a Hermitian \(K\)-valued
form. To see this explicitly, let \(B(u,v)\) be the real bilinear
pairing, and define \[
                       h(u,v)=\sum_{j=0}^{n-1}B(J^j u,v)\zeta^j.
 \tag{41.9}
\] The normalized trace of \(\zeta^{-j}h(u,v)\) is \(B(J^j u,v)\). Mark
invariance implies that \(h\) is conjugate-linear in its first variable,
linear in its second, and conjugate-symmetric. Its normalized trace is
\(B\). In a \(K\)-basis it is represented by a positive Hermitian matrix
\(\mathcal H\).

At each complex embedding \(\sigma\), choose a matrix \(B_\sigma\) such
that \[
                          B_\sigma^*\mathcal H_\sigma B_\sigma=I_k.
 \tag{41.10}
\] For example, take an inverse Cholesky factor. At the conjugate
embedding choose the conjugate matrix. Thus the \(k\) columns define
targets in the real extension of \(M\), compatible with the cyclotomic
action.

Write \[
                       q_0(z)=\frac1n\operatorname{Tr}\sum_{i=1}^kz_i\bar z_i.
\] This is the ordinary sum of the \(N=kn\) squared power-basis
coefficients. The real map with matrices \(B_\sigma\) is an isometry
from this coefficient metric to the physical original metric.

Fix rational \(0<\varepsilon\le1/4\). Let \(D_{\rm fr}\) be a positive
integer scale, chosen later. Multiply the target columns by
\(D_{\rm fr}s\). No exact algebraic square root or compositum is formed:
certified approximations to the embeddings and these fixed-size matrices
are sufficient for the rounding step.

\section{5. Deterministic rounding to a free
frame}\label{deterministic-rounding-to-a-free-frame}

Express each target column in the real basis \(b_1,\ldots,b_N\).
Approximate each coefficient to absolute error at most \(1/4\), and
round the approximation to an integer. The result is a word
\(F_i\in M\). Define \[
                         F:K^k\longrightarrow M\otimes\mathbb Q
\] by these columns.

The coefficient error is at most \(3/4\). By (41.7), each column error
has physical norm at most \(3NC_0s/4\). At a particular embedding its
Hermitian norm is at most \(\sqrt n\) times this amount. Combining \(k\)
columns by the elementary Frobenius bound gives \[
 \left\|\mathcal H_\sigma^{1/2}
      (F_\sigma-D_{\rm fr}sB_\sigma)\right\|_{\rm op}
       \le\frac34N^{3/2}C_0s
       \le C_0N_0^2s.
 \tag{41.11}
\] Therefore the sufficient choice \[
                            D_{\rm fr}\ge2C_0N_0^2/\varepsilon
 \tag{41.12}
\] gives, for every vector in the real extension, \[
 (1-\varepsilon)D_{\rm fr}s\|z\|_0
       \le\|Fz\|_L
       \le(1+\varepsilon)D_{\rm fr}s\|z\|_0.
 \tag{41.13}
\] In particular \(F\) is invertible. Since its columns are in \(M\) and
\(M\) is an \(R\)-module, \(FR^k\subset M\).

There is no hidden requirement that the \(b_j\) form a true integer
basis. The rounded columns are integer combinations of actual words,
which is all that is needed. The original or canonical-certificate basis
of \(M\) is still available for exact normal-form computations.

The coordinate approximation has polynomial bit cost. A nonzero
determinant of a rational matrix of polynomial written height is bounded
away from zero by an inverse exponential of a polynomial in that height.
Cofactor formulas bound the inverse in the opposite direction. The same
argument controls the positive Gram eigenvalues. Thus the target
columns, including the factor \(s\), can be approximated sufficiently
accurately using polynomially many bits. Rounding an approximation
rather than an exact real coefficient avoids any exact tie decision. The
resulting integers and \(F\) have polynomial written height.

\section{6. The actual finite quotient and the original
cap}\label{the-actual-finite-quotient-and-the-original-cap}

Define \[
 V=F^{-1}M\supset R^k,\qquad
 q=[M:FR^k]=[V:R^k],\qquad Q=q^{1/N}.
 \tag{41.14}
\] Taking determinants in (41.13) and cancelling
\(\operatorname{covol}(M)=s^N\) gives \[
                      (1-\varepsilon)D_{\rm fr}\le Q\le(1+\varepsilon)D_{\rm fr}.
 \tag{41.15}
\] The numerical index \(q\) may be exponentially large. Its written
length is only \(O_r(n\log n)\) when \(D_{\rm fr}\) is a fixed
polynomial in \(n\).

For any original first \(z\in L\), its inverse image \(x=F^{-1}z\)
obeys, by (41.8) and (41.13), \[
                        q_0(x)\le U:=
               \frac{N}{(1-\varepsilon)^2D_{\rm fr}^2}.
 \tag{41.16}
\] Choose \(D_{\rm fr}\) large enough that \(U<1/4\). Then \(x\) is
coefficientwise centered and has a nonzero label in \(H=V/R^k\), because
a nonzero word of \(R^k\) has coefficient norm at least one.

The exact original objective is \[
                                  q_L(Fx).
 \tag{41.17}
\] It is retained as a rational Gram matrix. Near-isometry proves the
common cap; it does not authorize replacing this objective by \(q_0\)
when choosing an original minimum. Every original tie is protected on
every successful preprocessing output.

The quotient may have arbitrary Smith factors. It need not be cyclic or
odd. There are no prime-factor, local-unit, or conjugate-coprimality
tests in this construction.

\section{7. Arbitrary rational phases on the
quotient}\label{arbitrary-rational-phases-on-the-quotient}

Let \(V^*\) denote the ordinary dual in the standard normalized trace
metric on \(K^k\). Since \(R^k\subset V\) and \(R^k\) is selfdual, \[
                      V^*\subset R^k,\qquad
                      H^\vee=R^k/V^*.
\] The groups \(H\) and \(H^\vee\) have order \(q\), with perfect
pairing \[
 \lambda(h,d)=\langle\widetilde h,\widetilde d\rangle\bmod\mathbb Z,
 \qquad
 \langle x,y\rangle=\frac1n\operatorname{Tr}\sum_i x_i\bar y_i.
 \tag{41.18}
\] Smith normal forms compute the groups, their pairing and character
lifts from actual bases.

For \(h\in H\), write \(z(h)\) for its coefficientwise representative in
\([-1/2,1/2)^N\). Let \(\gamma\in K^k\) be any supplied rational field
vector. Prepare \[
 |f_\gamma\rangle=q^{-1/2}\sum_{h\in H}
                   e(-\langle\gamma,z(h)\rangle)|h\rangle,
 \qquad e(t)=\exp(2\pi i t).
 \tag{41.19}
\] We use \(f_\gamma(h)=e(-\langle\gamma,z(h)\rangle)\) for the
unit-modulus phase function; the factor \(q^{-1/2}\) belongs only to the
state.

The centered representative makes this a well-defined phase even when
\(\gamma\) is not a character of the quotient and belongs to no
prescribed ideal.

The plus-sign Fourier transform on \(H\) produces an integral character
lift \(d\in R^k\), with exact law \[
 p_\gamma(d)=q^{-2}\left|
       \sum_{h\in H}
          e(\langle z(h),d\rangle-\langle\gamma,z(h)\rangle)
                              \right|^2.
 \tag{41.20}
\] This is the actual conditional law. No mixture of independent
physical coordinates is substituted.

Uniform Smith-coordinate range preparation, reversible centering,
rational phase evaluation and the finite cyclic transforms implement
(41.19)--(41.20) with bounded polynomial-bit circuits. Their size is
polynomial in the logarithms of the Smith factors, the written phase
height and the number of requested accuracy bits, not in \(q\). No rare
favorable phase or Fourier output is postselected.

\section{8. Why a protected word gives small
readings}\label{why-a-protected-word-gives-small-readings}

Fix a nonzero protected \(x\in V\) with \(q_0(x)\le U<1/4\). Uniform
\(h\in H\) gives a uniform marginal on the finite cyclic grid of each
coefficient. The increment \(x_i\) belongs to that same grid. Adding it
wraps the centered interval with probability exactly \(|x_i|\). This
remains true for an even-order grid and either sign of the increment,
using the fixed half-open convention.

The probability of any wrap is therefore at most \[
                          \varepsilon_x=\|x\|_1\le\sqrt{NU}.
 \tag{41.21}
\] Off that set, \[
                          z(h+\ell(x))=z(h)+x .
\] Fourier orthogonality in (41.20) gives \[
 \mathbb E_d e(\langle x,d\rangle)
   =q^{-1}\sum_h f_\gamma(h)\overline{f_\gamma(h+\ell(x))}.
\] The summand off the wrap set is \(e(\langle\gamma,x\rangle)\).
Telescoping \(j\) translations thus proves \[
       \left|1-\mathbb E e(j\langle x,d-\gamma\rangle)\right|
                              \le2j\varepsilon_x.
 \tag{41.22}
\] Only the unit modulus of the phase on the exceptional set is used.
The bound is pointwise in every rational \(\gamma\).

Here is the elementary weak-tail consequence. For \(0<\tau\le1/2\), put
\(m=\lceil1/\tau\rceil\). If a centered real number \(Z\) has
\(|Z|\ge\tau\), then \[
 \left|\frac1m\sum_{j=1}^m e(jZ)\right|
        \le\frac1{m|\sin(\pi Z)|}\le\frac12.
\] Hence the average of \(1-\cos(2\pi jZ)\) is at least \(1/2\). Apply
this to the reading in (41.22) and average over \(j\): \[
 \Pr\!\left(\operatorname{dist}(\langle x,d-\gamma\rangle,\mathbb Z)
                      \ge\tau\right)
       \le2\varepsilon_x(m+1)\le4\varepsilon_x/\tau .
 \tag{41.23}
\] The same statement holds for every root rotation \(\zeta^j x\), with
the same \(\varepsilon_x\).

Set \[
                 a_i=\overline{d_i-\gamma_i},\qquad
                 y=\left[\sum_{i=1}^k a_ix_i\right]_R .
 \tag{41.24}
\] There are \(n\) ordinary coefficients of this scalar field tag. In
reversed power-basis order they are exactly the centered rotation
readings in (41.23). The input has \(N=kn\) coefficients, but the output
tag has only \(n\); this is the source of the factor \(k\), rather than
an extra vector of \(k\) tags, below.

No independence of the readings is needed. The event \(q_0(y)>B\)
implies \(\sum_j\min(1,y_j^2/B)\ge1\). Integrating (41.23) yields \[
 \Pr(q_0(y)>B)
 \le\sum_j\int_0^1\Pr(|y_j|>\sqrt{Bu})\,du
 \le\frac{8n\varepsilon_x}{\sqrt B}.
 \tag{41.25}
\] Thus the rational choice \[
                              B_1=\frac{64k n^3U}{\beta^2}
 \tag{41.26}
\] gives omission at most \(\beta\).

Changing the lift \(d\) by \(w\in V^*\) changes the uncentered tag by
\(\sum_i\bar w_i x_i\in R\). This is field-valued integrality, not
merely an integral trace: apply duality to every \(\zeta^j x\), so all
coefficients of that field pairing are integers. The tag and its graph
are therefore independent of the chosen integral character lift.

\section{9. The actual scalar graph and its
determinant}\label{the-actual-scalar-graph-and-its-determinant}

Form the native-rank-\((k+1)\) lattice \[
 \Gamma_a=\{(u,v):u\in V,\ v-a\cdot u\in R\},
 \qquad q_\rho(u,v)=q_0(u)+\rho q_0(v).
 \tag{41.27}
\] Its exact scalar projection is \(R+a\cdot V\). There is no reason for
that projection to be a component of \(V\), and no such assumption is
used.

The map \[
                         V\oplus R\longrightarrow\Gamma_a,
              \qquad (u,w)\longmapsto(u,a\cdot u+w)
\] is a determinant-one shear. Since \(\operatorname{covol}(V)=q^{-1}\),
the metric-weighted covolume is \(\rho^{n/2}q^{-1}\). In ordinary
dimension \(n(k+1)\), its squared normalized determinant is \[
                 g(\Gamma_a)=
                 \rho^{1/(k+1)}Q^{-2k/(k+1)}.
 \tag{41.28}
\] The rational denominators of \(a\) do not introduce another index
factor.

Take \[
                         \rho=U/B,\qquad E=2U.
\] The pair \((x,y)\) from (41.24) has squared graph norm at most \(E\)
whenever \(q_0(y)\le B\). The determinant gate \(E<g(\Gamma_a)\) is
exactly \[
       2^{k+1}U^kB<Q^{-2k},
 \quad\text{or equivalently}\quad
       q^2(2^{k+1}U^kB)^n<1.
 \tag{41.29}
\] The second form is a rational exact test.

Compute the complete canonical prefix through squared cutoff \(E\). It
contains every graph word of squared norm at most \(E\). If it were the
whole graph, all canonical scales would be at most \(\sqrt E\), forcing
\(g(\Gamma_a)\le E\), a contradiction. Its ordinary rank is a multiple
of \(n\), so its native rank is at most \(k\).

The choice of frame scale can enforce this gate before any unknown word
is named. For \[
                          B=c k n^3U/\beta^2,
                    \qquad c=64\ \text{or}\ 256,
\] a sufficient condition, using (41.15)--(41.16), is \[
 D_{\rm fr}^2>
 \frac{2^{k+1}c k n^3N^{k+1}(1+\varepsilon)^{2k}}
      {\beta^2(1-\varepsilon)^{2(k+1)}}.
 \tag{41.30}
\] Choose a power of two satisfying (41.12), \(U<1/4\), and (41.30). At
fixed \(r\) and fixed or polynomial-inverse parameters, it is a
polynomial numerical scale. Its selection uses binary comparisons and
does not enumerate a quotient or a prime.

\section{10. Exact projection back to the original
source}\label{exact-projection-back-to-the-original-source}

Let \(W\subset K^{k+1}\) be the \(K\)-span of the computed prefix, and
let \(P\subset K^k\) be its first-coordinate projection. The exact
original coefficient section is \[
                         C=\operatorname{pr}_1(W\cap\Gamma_a).
 \tag{41.31}
\] This is computed by rational elimination and integer normal forms on
the actual lattices. Its image \(FC\subset M\subset L\) receives the
restricted original Gram.

If \(W\) contains a nonzero vertical vector, it contains the full
vertical \(K\)-line. Then \[
                            C=V\cap P,\qquad \dim_KP\le k-1.
 \tag{41.32}
\] Indeed, a lift in \(W\) of any \(u\in P\) can have its scalar
coordinate changed arbitrarily, in particular to \(a\cdot u\). On the
capture event this case gives a genuine original rank reduction.

If \(W\) has no nonzero vertical vector, it is the graph of a
\(K\)-linear form \(T:P\to K\), and \[
                       C=\{u\in V\cap P:(T-a)\cdot u\in R\}.
 \tag{41.33}
\] A proper projected space \(P\) again gives original rank reduction.
If \(P=K^k\), however, the output is only a full-rank congruence
section, and it can equal \(V\).

For \(k=1\), a captured nonzero first coordinate excludes a vertical
prefix. The formula reduces to \[
                              C=V\cap(T-a)^{-1}R,
\] including \(T=a\), when \(C=V\). If the protected first generates
\(V\) as an \(R\)-ideal, every ideal containing it is \(V\). This is an
elementary reason that high capture and useful proper-output probability
must not be conflated.

Zero original sections are recorded as misses; all other valid
structural outputs may be returned as candidates. Their construction and
canonical processing have the same charged clocks. The algorithm does
not test whether an unknown first was captured.

\section{11. A small phase bank that separates literal
carries}\label{a-small-phase-bank-that-separates-literal-carries}

The single-output bound gives no nonzeroness guarantee for the scalar
tag. To obtain one, choose two outputs independently conditional on the
same phase and then subtract them.

The needed phases can be constructed deterministically. Use the \(N=kn\)
ordinary coefficient positions of \(K^k\). Let \(S=2^\ell\) be the least
power of two at least \(16N\), so \(S<32N\). For every
\(s,t\in\mathbb F_S\), form \[
 \epsilon_j(s,t)=\operatorname{Tr}_{\mathbb F_S/\mathbb F_2}(st^j),
                        \qquad0\le j<N.
 \tag{41.34}
\] Interpret these bits as the coefficients of \[
                             \gamma_\epsilon\in\tfrac12R^k.
\] Keep all \(S^2=O_r(n^2)\) list entries with their multiplicities.
Sampling the list means choosing the two finite-field elements
uniformly, not choosing uniformly among distinct bit patterns.

For a nonzero binary pattern \(w\), the polynomial
\(P_w(T)=\sum_{j<N}w_jT^j\) is nonzero of degree at most \(N-1\).
Orthogonality in \(s\) gives the exact average \[
 \phi(w):=\mathbb E_{s,t}(-1)^{\sum_j\epsilon_j(s,t)w_j}
        =S^{-1}\#\{t:P_w(t)=0\}<1/16.
 \tag{41.35}
\] The important extra fact is \(\phi(w)\ge0\). For \(w=0\),
\(\phi(w)=1\). Thus every nonzero pattern has multiplicative contrast at
least \(15/16\).

The finite field and the whole bank are acquired at polynomial cost.
Search the \(2^\ell=S\) monic binary polynomials of degree \(\ell\),
testing irreducibility by Frobenius powers and polynomial gcds. At least
one is irreducible. Since \(S=O(N)\), this is a polynomial numerical
search, unlike enumerating the original quotient \(H\). Field traces and
the \(N\) bits of each bank entry then require polynomial work. The
phase coefficients have height at most one.

For a translation label \(b\in H\), define its actual centered carry \[
                    r_b(h)=z(h+b)-z(h)-z(b)\in R^k.
 \tag{41.36}
\] Each coefficient, as \(h\) varies, is either zero or one fixed signed
unit. Therefore \[
                         r_b(h)-r_b(h')\in\{-1,0,1\}^N.
 \tag{41.37}
\] This holds for even grids as well as odd grids. A nonzero difference
in (41.37) remains nonzero modulo two. The half-integral phases give \[
                     e(\langle\gamma_\epsilon,w\rangle)
                              =(-1)^{\epsilon\cdot w},
\] so (41.35) separates literal unequal carry patterns. There is no
reduction of their difference modulo an ideal, and no lower bound on a
dual-lattice minimum is needed.

\section{12. Exact nonzero probability for two common-phase
outputs}\label{exact-nonzero-probability-for-two-common-phase-outputs}

Let \(h_0=x\bmod R^k\), of additive order \(d_0\), and draw
\(d_0',d_1'\) independently conditional on a common bank phase. Write \[
                              \Delta=d_1'-d_0'\in H^\vee.
\] The primes on these symbols distinguish the two samples from the
order \(d_0\).

For a translation label \(b\), the one-output characteristic function is
\[
 \mathbb E_d e(\lambda(b,d))
   =e(\langle\gamma,z(b)\rangle)
             \mathbb E_h e(\langle\gamma,r_b(h)\rangle).
 \tag{41.38}
\] The squared modulus removes the displayed scalar. Orthogonality on
the cyclic group generated by \(h_0\) therefore gives \[
 \Pr(\lambda(h_0,\Delta)\ne0)
  =\frac1{d_0}\sum_{j<d_0}\mathbb E_{h,h'}
       \bigl[1-\phi(r_{jh_0}(h)-r_{jh_0}(h'))\bigr].
 \tag{41.39}
\] The expectation over the common phase bank has already been taken in
\(\phi\). The identity uses two independent quotient samples conditional
on that phase; independent phases would be a different law.

Some coefficient of \(x\) is nonzero modulo \(\mathbb Z\). Otherwise
\(x\in R^k\), impossible for nonzero \(x\) with norm below \(1/4\). Its
additive order \(m\) is at least three: an order-two coordinate has
centered magnitude \(1/2\).

As \(j\) ranges modulo \(d_0\), this coordinate of \(z(jh_0)\) runs
equally often through its \(m\)-point grid. At a centered step of
magnitude \(p\), two independent coefficient carries differ with
probability \(2p(1-p)\). Complementary residues give the same product,
including the half-grid boundary when \(m\) is even. Hence \[
 \frac1{d_0}\sum_{j<d_0}
       \Pr(r_{jh_0}(h)\ne r_{jh_0}(h'))
 \ge\frac1m\sum_{a=0}^{m-1}2\frac am\left(1-\frac am\right)
 =\frac{m^2-1}{3m^2}\ge\frac8{27}.
 \tag{41.40}
\] Only one coordinate is used to prove this lower bound; the algorithm
neither knows nor guesses it.

For every unequal pattern, (41.35) gives \(1-\phi\ge15/16\).
Substituting in (41.39) proves \[
                           \Pr(\lambda(h_0,\Delta)\ne0)\ge5/18.
 \tag{41.41}
\]

Choose integral lifts and set \(c_i=\overline{\Delta_i}\). The actual
scalar tag is \[
                                  y=[c\cdot x]_R.
\] The event in (41.41) makes its zeroth trace coefficient nonzero, so
\(y\ne0\).

The direct difference characteristic has twice the one-output error.
Indeed, if a centered one-output reading has characteristic \(\chi_j\),
its difference has characteristic \(|\chi_j|^2\), and \[
                    1-|\chi_j|^2\le2(1-\Re\chi_j).
\] The weak-tail constant is therefore \(8\|x\|_1/\tau\), and the
integrated scalar bound is \(16n\|x\|_1/\sqrt B\). Thus \[
                              B_2=\frac{256k n^3U}{\beta^2}
 \tag{41.42}
\] gives smallness failure at most \(\beta\).

Use the actual scalar shear (41.27) with \(a=c\), weight \(\rho=U/B_2\),
and gate (41.29). It is not an assumed \(V^2\) module when \(k>1\). The
proper tag prefix captures a pair with both \(x\ne0\) and \(y\ne0\) with
probability at least \(5/18-\beta\).

Take \(\beta=1/32\). Allocate total preprocessing, finite-circuit and
recognized-reader error at most \(1/25\). The remaining probability
exceeds \(1/5\), since \[
                      \frac5{18}-\frac1{32}-\frac1{25}
                              =\frac15+\frac{47}{7200}.
 \tag{41.43}
\]

\section{13. The unary flat-element
specialization}\label{the-unary-flat-element-specialization}

For a unary weighted ideal \(I\) with weight \(\alpha\), put \[
 q_I(z)=\frac1n\operatorname{Tr}(\alpha z\bar z),\qquad
 g_I=(NI)^{2/n}(N\alpha)^{1/n}.
\] The marked unary canonical filtration has a single nonzero term:
every canonical term is \(J\)-invariant, and its rank is a multiple of
\(n\). Thus Chapter 35 supplies \(n\) independent words of length at
most \(2000n\sqrt{g_I}\).

One can round a single physical target \[
                         t_\sigma=D_{\rm fr}\sqrt{g_I/\alpha_\sigma}
\] directly in their real basis. The \(3/4\) coefficient error gives the
embedding estimate \[
 |\sqrt{\alpha_\sigma}F_\sigma-D_{\rm fr}\sqrt{g_I}|
                              \le1500n^{5/2}\sqrt{g_I}.
 \tag{41.44}
\] For example \(D_{\rm fr}\ge3000n^3/\varepsilon\) makes this a
relative \(\varepsilon\)-approximation. The exact ideal and map are \[
                   \mathfrak A=(F)I^{-1},\qquad V=F^{-1}I.
\] Taking norms cancels both \(NI\) and the weight: \[
            (1-\varepsilon)D_{\rm fr}
               \le(N\mathfrak A)^{1/n}\le(1+\varepsilon)D_{\rm fr}.
\] Every original first has coefficient norm at most
\(n/((1-\varepsilon)^2D_{\rm fr}^2)\).

This is a simpler formation step than requiring a cyclic or
conjugate-coprime cofactor. It suffices because the phase and
literal-carry arguments above work on every finite abelian quotient. It
leaves the exact weighted objective \(q_I(Fx)\) in place, and it does
not select an original minimizing label.

\section{14. Bounded workflow, coherent implementation, and
costs}\label{bounded-workflow-coherent-implementation-and-costs}

The measured-label procedure has a clear dependency order.

First run the certified canonical and independent-vector algorithms to
obtain \(M\) and the independent rounding list. Then perform the
deterministic frame construction, exact quotient arithmetic, and
phase-bank formation. These steps protect all original firsts on every
accepted output. Prepare one or two actual conditional Fourier samples.
Form the sampled scalar graph and its rational metric. Finally compute
its certified canonical prefix and the exact original section (41.31).

The field arithmetic, rational approximation, normal forms, finite-field
bank, and original readout are classical. Quantum work is the developed
short-vector preparation, finite Fourier sampling, and canonical
computation. We make no assertion that every Fourier instance is
intrinsically quantum; separately proved classical samplers or
stronger-height LLL readers can replace their corresponding operations
where applicable.

For coherent formation, keep the phase and Fourier outcome registers.
All branches have a common polynomial written-height bound. Chapter 32
therefore lets the unique canonical output and a canonical HNF encoding
of \(C\) be copied coherently with bounded error and bounded work
registers. Use operator-norm accuracy for controlled phase and Fourier
gates and state-vector accuracy for initial range preparation. This
controls coherent relative phases as well as measured probabilities. No
additional successful-reader postselection or normalization factor is
omitted.

The preprocessing may depend on quantum outcomes. Fix an original first
for the analysis and condition on any successful preprocessing history.
Equations (41.13)--(41.16) then place its actual inverse image in the
same stated cap. All subsequent probability estimates are uniform for
that fixed word and phase history. Averaging over histories and adding
the charged failure probability gives the original-input retention
claim. It does not give simultaneous capture of every original first in
one trial.

At fixed \(r\), \(\varepsilon\), and \(\beta\), the chosen
\(D_{\rm fr}\) is polynomial numerically, while \(q\) can be
exponentially large with \(O_r(n\log n)\) bits. Smith-factor transforms
operate in the latter bit length. The finite-field bank search has only
polynomial numerical size, \(S=O_r(n)\). These are different uses of a
size bound and must not be interchanged.

An arbitrary supplied \(\gamma\) can have larger written height; its
bits are charged explicitly in (41.3). A smaller binary-written
\(\beta\) is also allowed: (41.30) increases \(\log D_{\rm fr}\) by
\(O_r(\log(1/\beta))\), and \(\log q\) by \(O_r(n\log(1/\beta))\). The
rational parameter lengths charge this increase. The exact cap and
determinant tests are unchanged.

All lattice bases and metrics are formed from the original written data
and these parameters. There is no repeated exponentiation of a previous
output-height bound. At fixed native rank the quantum calls consequently
have the quasipolynomial dimension dependence and fixed polynomial
original-bit exponent in (41.3). False outputs, recognized failures, and
every clocked attempt are included.

\section{15. What this supplies to original
progress}\label{what-this-supplies-to-original-progress}

The theorem supplies an actual finite quotient, an actual phase law, a
paid short scalar tag, a proper tag prefix, and an exact original
section. The bank additionally supplies a constant probability that the
tag is nonzero. It does not supply a useful rate of original rank
reduction or strict original congruence cuts.

In particular, a nonvertical prefix can project onto all \(K^k\), and
(41.33) can equal \(V\). Even an apparently nontrivial tag equation may
therefore leave the full original source. A procedure that filters
proper original sections must still measure or prove its proper-output
probability and compare it with the omission allowance, as in Chapter
40.

Repeating the bank gives a candidate collection containing a captured
first-bearing section with high probability. The useful hit is not
identified merely by repetition. A complete original-word terminal or a
justified progress criterion is an additional operation.

The improvement proved here is an unconditional simplification of
acquisition at every fixed native rank. It removes cyclicity, oddness,
conjugate-coprimality, short-basis conversion, factorization, and
randomized frame pencils from this equation interface. It does not
establish unrestricted exact shortest-vector search.

\section{16. Sources and attribution}\label{sources-and-attribution-1}

The full fixed-rank analytical source is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/DETERMINISTIC_FIXED_RANK_FRAMES_AND_SCALAR_FOURIER_EQUATIONS.md}{Deterministic
free frames and scalar Fourier equations}, reviewed analytical-source
SHA-256
9f41ea4f\allowbreak{}48a78e47\allowbreak{}1643a4cd\allowbreak{}b04212fb\allowbreak{}696d6051\allowbreak{}b90f1f98\allowbreak{}95ef7609\allowbreak{}dffd4246. The
unary formation and binary-bank derivation are
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/DETERMINISTIC_FLAT_FRAMES_AND_BINARY_PHASE_BANKS.md}{Deterministic
flat frames and binary carry-phase banks}, reviewed source
e139bcfd\allowbreak{}5441213a\allowbreak{}6e0240c9\allowbreak{}77c85993\allowbreak{}17768d8c\allowbreak{}1e75bc59\allowbreak{}e2b0f52c\allowbreak{}fc6c08eb. The
unrestricted rational-phase step is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ARBITRARY_RATIONAL_PHASES_AND_ONE_OUTPUT_CARRY_GRAPHS.md}{Arbitrary
rational phases and one-output carry graphs}, reviewed source
5483a3f5\allowbreak{}8a663650\allowbreak{}4ce227cf\allowbreak{}cea41de3\allowbreak{}2af1a4fa\allowbreak{}a0ca3575\allowbreak{}a12ab91c\allowbreak{}f2c0ac06.

The first-bearing prefix and determinant-relative conditioning are
developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COMPACT_CYCLIC_FRAMES_FOR_MARKED_LATTICES.md}{Chapter
39}. We retain its initial canonical preparation, but replace the
subsequent cyclic pencil by deterministic rounding into an independent
sublattice. The exact canonical algorithm, coherent interface, and
independent-vector algorithm are respectively
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapters
31},
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COHERENT_EQUATION_ACQUISITION_AND_FINITE_ORIGINAL_WORD_READOUT.md}{32},
and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{35}.
The finite transforms are the developed Chapter 6 interface. The scalar
quantile expands the weighted argument of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/WEIGHTED_FOURIER_PAIRS_AND_ORIGINAL_READOUT.md}{Chapter
38}.

\chapter{42. Compact canonical frames and joint Fourier
equations}\label{compact-canonical-frames-and-joint-fourier-equations}

Working Chapter 42, 11 December 2026.

A lattice may have canonical blocks at enormously different metric
scales. This chapter constructs a compact free frame without paying
their ratio. At each block we prepare the already developed module
Gaussian near a rational approximation to its desired physical frame
column. Uniform shifted normalization and a directional tail bound give
a verified frame with geometric-mean index
\(Q=O_r(n\sqrt{\log(2n)}/\varepsilon)\), at fixed native rank.

The proof keeps every original shortest word and its exact metric. Each
frame column is normalized by its own canonical block scale, and the
product of those scales cancels exactly from the index. We also give a
simpler deterministic quadratic-rounding construction after short-vector
preparation, at a larger scale. It is an alternative proof, not a claim
of optimal classical rounding.

Several scalar Fourier outputs can then be tested in one actual joint
lattice. Sparse fractional phases improve the joint retention estimate.
At fixed native rank, every fixed \(\delta>0\) permits a sufficient
determinant gate at geometric-mean index of order \(n^{1+\delta}\), with
strict quasipolynomial cost. This gives a proper tag section containing
a fixed original first outside the stated omissions. It does not supply
a useful original projection or a minimizing label; scalar outputs may
be zero. Those distinctions are kept explicit in the final scope
statement and unary neutral theorem.

An ordinary rank counts integer coordinates; a native rank counts field
coordinates, each containing \(n\) ordinary coordinates. The canonical
quantities \(s_j\) are length scales, while \(g\) is squared normalized
determinant. \(Q\) is the index raised to the reciprocal ordinary
dimension. Exact membership, ordering and ties always use the original
rational Gram. The construction requires no cyclic quotient, ideal
factorization or supplied shortest word.

\section{1. Deterministic rounding in an acquired short
span}\label{deterministic-rounding-in-an-acquired-short-span}

Let \(b_1,\ldots,b_N\) be ordinarily independent vectors in a rational
positive quadratic space, with \[
\|b_i\|\le C_0s.
\tag{42.1}
\] They need not be a basis of the full lattice. Let a real target \(u\)
have coefficient vector \(t\) in this basis. Compute rational, for
example dyadic, approximations \[
|t_i-t_i'|\le\frac1{4N}.
\tag{42.2}
\] Write \(t_i'=\lfloor t_i'\rfloor+p_i\), \(0\le p_i<1\).

Consider, only as an analysis device, independent random integers
\(X_i\) equal to the floor or ceiling, with mean \(t_i'\). For
\(u'=\sum_i t_i'b_i\), independence and zero mean give \[
\mathbb E\left\|\sum_iX_ib_i-u'\right\|^2
=\sum_i p_i(1-p_i)\|b_i\|^2
\le\frac{NC_0^2s^2}{4}.
\tag{42.3}
\] There is a deterministic algorithm attaining this bound.

Suppose the first \(j-1\) coefficients have been fixed, and let
\(v=\sum_{i<j}(X_i-t_i')b_i\). The two conditional expected final costs
are \[
\|v-p_jb_j\|^2+\sum_{i>j}p_i(1-p_i)\|b_i\|^2
\] and \[
\|v+(1-p_j)b_j\|^2+\sum_{i>j}p_i(1-p_i)\|b_i\|^2.
\tag{42.4}
\] Their weighted mean is the current conditional expected cost. Choose
the smaller, breaking an exact tie in a fixed order. If \(p_j=0\), there
is only one choice. All comparisons in (42.4) are exact rational
comparisons in the original Gram. Inner-product updates require
\(O(N^2)\) rational arithmetic operations for the whole target.

For the resulting lattice word \(F=\sum_iX_ib_i\), (42.2) and the
triangle inequality imply \[
\|u-u'\|\le C_0s/4,
\] and hence \[
\|F-u\|\le
\left(\frac12\sqrt N+\frac14\right)C_0s
\le\frac34\sqrt N\,C_0s.
\tag{42.5}
\] No random rounding, high-probability branch, integer-factorization
algorithm, true lattice basis or closest-vector algorithm is used. The
only target approximation is (42.2), made before the exact rational
conditional-expectation choices.

\section{2. The proved preprocessing
contract}\label{the-proved-preprocessing-contract}

Let \(L\) be a written marked module of native rank \(r\), ring degree
\(n\), and ordinary rank \(N_0=rn\). Here \(n\ge2\) is dyadic,
\(K=\mathbf Q(\zeta_{2n})\), and \(R=\mathbf Z[\zeta_{2n}]\). The
degree-one fixed-dimensional lattice case is separate. The integral mark
\(J\) is an isometry of the given rational positive Gram and satisfies
\(J^n=-1\).

Write \(B_{\rm in}\) for the total original binary input length and
\(\mu(L)\) for the least nonzero squared norm. The standard coefficient
norm on \(K^r\) is \(q_0(x)=n^{-1}\operatorname{Tr}\sum_jx_j\bar x_j\).
For an ordinary rank-\(d\) lattice, define \[
\operatorname{nd}(M)=\operatorname{covol}(M)^{1/d},\qquad
 g(M)=\operatorname{covol}(M)^{2/d}.
\] We also write \(\det M\) for this ordinary covolume, not the squared
Gram determinant.

Use the developed
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{canonical-filtration
algorithm} to acquire the full chain \[
0=L_0\subset L_1\subset\cdots\subset L_t=L.
\tag{42.6}
\] It is saturated, isometry invariant, and therefore \(R\)-stable. Let
\[
k_j=\operatorname{rk}_R(L_j/L_{j-1}),\qquad
N_j=n\sum_{i\le j}k_i,\qquad
s_j=\operatorname{covol}(L_j/L_{j-1})^{1/(nk_j)}.
\tag{42.7}
\] Quotients use the original orthogonal quotient metric. The scales are
nondecreasing, and \[
\prod_{j=1}^t s_j^{nk_j}=\operatorname{covol}(L).
\tag{42.8}
\] The powers \(s_j^{2nk_j}\) are positive rationals obtained from exact
Gram determinants. Their logarithmic magnitudes have polynomial original
bit length; the numbers themselves need not have polynomial numerical
size.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{Chapter
35}, Section 8, applied to each \(L_j\), supplies \(N_j\) ordinarily
independent original words \[
b_{j,1},\ldots,b_{j,N_j}\in L_j,\qquad
\|b_{j,i}\|\le2000N_j s_j.
\tag{42.9}
\] The actual stated bound there is at most \(1200N_j s_j\); we keep the
established safe constant \(2000\). The largest canonical scale of
\(L_j\) is exactly \(s_j\), so this invocation does not pay the ratio
\(s_j/s_1\). It uses the last-scale construction, not the
successive-minimum inequality as a substitute.

There are at most \(r\) such calls. Membership, norm and independence
are verified. Each call has a bounded clock and recognized failure;
repeating within a specified finite clock makes their total failure
probability at most any supplied \(\eta>0\). Every completed output is
sound. At fixed \(r\), the cost is \[
2^{O_r(\log^2(2n))}
\operatorname{poly}(B_{\rm in},\log(1/\eta)),
\tag{42.10}
\] with an absolute polynomial exponent on original written height. This
is the quantum preprocessing for the deterministic-rounding construction
in Sections 3--6. The direct Gaussian construction in Section 7 uses the
shifted sampler separately.

\section{3. Physical target blocks without a field
compositum}\label{physical-target-blocks-without-a-field-compositum}

The mark gives a \(K\)-structure on \(L\otimes\mathbf Q\). Its rational
invariant Gram corresponds to a positive Hermitian \(K\)-valued form.
One reconstructs that form from its traces against the powers of
\(\zeta\); this is rational linear algebra in the degree-\(n\) field.

Let \(W_j\) be the Hermitian orthogonal complement of \(K L_{j-1}\) in
\(K L_j\). It is a \(K\)-subspace of dimension \(k_j\), computable by
field linear algebra. At each complex embedding choose an orthonormal
basis of each \(W_j\), using conjugate bases at conjugate embeddings.
The collection specifies a physical orthonormal frame with \(r\)
columns. Matrix square roots or Cholesky inverses at the embeddings are
only numerical tools for defining targets; their entries need not lie in
\(K\).

For a positive rational scale \(D\), multiply every column in block
\(j\) by \(Ds_j\). Denote these target vectors by \(u_{j,\ell}\). They
lie in the real span of \(L_j\), and hence have real coordinates in the
independent list (42.9). Approximate those coordinates to (42.2), with
\(N=N_j\), and apply the deterministic rounding of Section 1. The
resulting \[
F_{j,\ell}\in L_j
\tag{42.11}
\] are actual original words.

At a fixed embedding, a vector's local Hermitian norm is at most
\(\sqrt n\) times its global normalized-trace norm. Therefore (42.5) and
(42.9) give \[
\|(F_{j,\ell}-u_{j,\ell})_\sigma\|
\le1500\sqrt n\,N_j^{3/2}s_j.
\tag{42.12}
\] Let \(S\) be the diagonal \(r\times r\) matrix with \(s_j\) repeated
\(k_j\) times. In the physical orthonormal target frame write \[
F_\sigma=(D I+E_\sigma S^{-1})S.
\tag{42.13}
\] Combining (42.12) over all \(r\) columns gives \[
\|E_\sigma S^{-1}\|_{\rm op}
\le
\left(\sum_j k_j\,1500^2 nN_j^3\right)^{1/2}
\le1500N_0^2.
\tag{42.14}
\] The last inequality uses \(N_j\le N_0\) and \(rn=N_0\). Crucially,
every column is divided by its own canonical scale. No ratio of distinct
\(s_j\)'s occurs.

Choose rational \(0<\varepsilon\le1/4\) and an integer \[
D\ge\frac{3000N_0^2}{\varepsilon}.
\tag{42.15}
\] Then the normalized operator error in (42.13) is at most
\(\varepsilon D/2\). In particular \(F\) is an invertible \(K\)-linear
map, \(FR^r\subset L\), and the following looser inequalities hold at
every embedding and hence globally: \[
(1-\varepsilon)D\|Sx\|_0
\le\|Fx\|_L
\le(1+\varepsilon)D\|Sx\|_0.
\tag{42.16}
\] This is a canonical-adapted frame, not an assertion that the original
metric is nearly a scalar multiple of the unweighted coefficient metric.

\section{4. Binary precision and
certification}\label{binary-precision-and-certification}

All target computations take place in written original coordinates. A
nonzero rational determinant of an independent coordinate matrix, its
adjugate, and a denominator-cleared positive Gram bound its inverse and
its positive eigenvalues by exponentials of polynomials in the written
input. The same bounds apply to the computed canonical subspaces and
quotient Grams, whose heights are already paid by Chapter 31.

Consequently certified embedding approximations, positive real roots for
\(s_j\), and fixed-size matrix calculations can achieve the absolute
coefficient accuracy \(1/(4N_j)\) with polynomially many bits. No exact
algebraic compositum or exact field square root is constructed. Integer
parts of target coefficients may be numerically large, but their binary
lengths are polynomial in the source height and \(\log D\).

For explicit certification one may work with the normalized Gram
matrices of \(F_\sigma S^{-1}/D\). The proven singular-value interval is
\([1-\varepsilon/2,1+\varepsilon/2]\), strictly inside the desired
interval \([1-\varepsilon,1+\varepsilon]\). Use rational interval
enclosures with operator error at most \(\varepsilon/16\), then verify
the resulting rational Loewner inequalities with the outer interval. The
positive margin makes a fixed polynomial precision sufficient. One never
refines indefinitely to decide an exact boundary equality.

The target-coordinate enclosures and the original rational comparisons
in (42.4) already prove correctness of the output. The additional Gram
enclosure is a checkable certificate, not a rejection step depending on
an unknown first word. Conditional on successful preprocessing, this
rounding construction is deterministic and succeeds for every input.

The whole classical postprocessing cost is polynomial in \[
B_{\rm in},\ n,\ r,\ \log D,\ \log(1/\varepsilon).
\tag{42.17}
\] It includes all \(r\) rounded columns, exact coordinate changes, HNF
and the finite-precision certificates. There is no enumeration to the
numerical index below.

\section{5. Exact determinant cancellation and the original first
shell}\label{exact-determinant-cancellation-and-the-original-first-shell}

Define the actual free-frame overmodule \[
V=F^{-1}L\supset R^r,\qquad
q=[L:FR^r]=[V:R^r],\qquad Q=q^{1/N_0}.
\tag{42.18}
\] An ordinary HNF computes \(V\), the full finite abelian quotient and
its index. The physical volume of the ideal target frame is \[
D^{N_0}\prod_js_j^{nk_j}
=D^{N_0}\operatorname{covol}(L)
\] by (42.8). Taking determinants of (42.13) therefore gives \[
(1-\varepsilon)D\le Q\le(1+\varepsilon)D.
\tag{42.19}
\] The entire spread of the canonical polygon cancels exactly from this
index estimate.

The first prefix \(L_1\) has ordinary dimension \(N_1=nk_1\) and
covolume \(s_1^{N_1}\). The elementary Hermite bound yields \[
\mu(L)\le\mu(L_1)\le N_1s_1^2.
\tag{42.20}
\] Since \(S\ge s_1 I\), every original shortest word \(w\), with
\(x=F^{-1}w\), satisfies \[
q_0(x)\le
U:=\frac{N_1}{(1-\varepsilon)^2D^2}
\le\frac{N_0}{(1-\varepsilon)^2D^2}.
\tag{42.21}
\] This is simultaneous for all original firsts, including ties. At the
scale (42.15), \(U<1/4\); thus every first is centered in the
coefficient torus and has a nonzero class modulo \(R^r\).

The exact objective is \[
q_{\rm orig}(x)=q_L(Fx).
\tag{42.22}
\] Membership, comparison and ties use this exact rational Gram.
Minimizing \(q_0\) has not been substituted for minimizing (42.22). No
cyclicity, parity, factorization, local unit condition or
minimum-bearing quotient label is supplied.

Taking \(D=\lceil3000N_0^2/\varepsilon\rceil\), or a fixed polynomial
enlargement as below, for fixed \(r\) and polynomial numerical
\(\varepsilon^{-1}\), (42.19) implies \[
\log q=O_r(n\log n).
\tag{42.23}
\] For arbitrary binary-written accuracy at the minimal scale, add
\(O_r(n\log(1/\varepsilon))\). More generally,
\(\log q=O(N_0\log(2D))\). This index bound is independent of the
original metric's potentially enormous numerical spread.

\section{6. Unary specialization and relation to earlier safe
scales}\label{unary-specialization-and-relation-to-earlier-safe-scales}

For a unary input \(I\), the canonical flag has only its full
\(K\)-line. Put \(s=\operatorname{covol}(I)^{1/n}\). Chapter 35 supplies
\(n\) independent words of length at most \(2000ns\). Formula (42.5)
gives global error at most \(1500n^{3/2}s\), and hence local error at
most \(1500n^2s\). Thus \[
D\ge3000n^2/\varepsilon
\tag{42.24}
\] gives a nearly flat scalar \(F\in I\), with \(Q=N((F)I^{-1})^{1/n}\)
in the interval (42.19).

This replaces the larger deterministic triangle bound by conditional
expectation in the original quadratic metric. It makes no claim that the
cofactor is cyclic, coprime to its conjugate, or principal in any
prescribed chart. Earlier constructions with larger scales remain valid.

A bounded-spread prefix with arbitrary short-list constant \(C_0\) also
benefits directly from (42.5): its local frame error is at most
\((3/4)NC_0s\), so \(D\ge(3/2)NC_0/\varepsilon\) suffices. The
canonical-adapted construction above is stronger because it uses the
last-scale lists on all prefixes and avoids paying a global spread
parameter.

The earlier
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ORBIT_FRAME_STOCHASTIC_ROUNDING.md}{orbit-frame
rounding proof} uses unbiased nearest-plane errors in orthogonal
coordinates and controls all character blocks. It also gives a
deterministic pessimistic-estimator version after the charged source
preparation. Those sharper postprocessing bounds are not re-proved here.
The quadratic conditional-expectation argument above is a simpler
alternative, not a best-possible classical rounding claim. The next
construction obtains a smaller scale by direct centered sampling.

\section{7. Direct Gaussian sampling near canonical frame
targets}\label{direct-gaussian-sampling-near-canonical-frame-targets}

The following sharper construction applies the shifted sampler already
proved in Chapter 35. It does not posit a new oracle. We re-establish
the normalization and directional estimates needed for this application,
and certify every accepted output on a bounded clock.

\subsection{7.1. Input, scales, and
conclusion}\label{input-scales-and-conclusion}

Let \(R=\mathbb Z[\zeta_{2n}]\), with \(n\geq2\) dyadic, and let \(L\)
be a positive rational marked lattice of native rank \(r\geq1\) and
ordinary dimension \(N_0=nr\). Its ordinary basis and rational Gram are
supplied, and the integral mark is an isometry representing
multiplication by \(\zeta\). No free \(R\)-basis is assumed.

Compute the certified canonical chain \[
 0=L_0<L_1<\cdots<L_t=L,
 \qquad h_i=\operatorname{rk}_R L_i,
 \qquad
 s_i=\operatorname{nd}(L_i/L_{i-1}).
                                                               \tag{42.25}
\] Here normalized determinants are length scales, and quotients have
their actual projection metrics. The scales strictly increase. Assign a
scale \(a_j=s_i\) to each \(h_{i-1}<j\leq h_i\), and put
\(S=\operatorname{diag}(a_1,\ldots,a_r)\).

The rational invariant metric is the normalized trace of a positive
Hermitian form at the \(n/2\) complex places: \[
       \|x\|^2=\frac2n\sum_{\sigma\ {\rm complex}}
                                      \|x_\sigma\|_\sigma^2.   \tag{42.26}
\] For example the field-valued form is recovered from the original
bilinear form by \(h(u,v)=\sum_{j=0}^{n-1}b(u,J^jv)\zeta^j\). This is
ordinary finite Fourier coefficient recovery, not a hidden Hermitian
chart.

Fix rational \(0<\varepsilon\leq1/4\). We construct
\(f_1,\ldots,f_r\in L\), with \(f_j\in L_i\) when \(h_{i-1}<j\leq h_i\),
and a positive integer power of two \(T\), such that at every complex
place \[
 (1-\varepsilon/4)T\|Sz\|
       \leq\|F_\sigma z\|_\sigma
       \leq(1+\varepsilon/4)T\|Sz\|,\qquad z\in\mathbb C^r,
                                                               \tag{42.27}
\] where \(F e_j=f_j\). In particular \(F\) is invertible over \(K\),
and its initial \(h_i\) columns span \(KL_i\).

The smallest scale \(T\) used below satisfies \[
       T=O_r\!\left(\frac{n\sqrt{\log(2n)}}{\varepsilon}\right).
                                                               \tag{42.28}
\] Larger written powers of two may also be used. If \[
        I_F=[L:FR^r],\qquad Q=I_F^{1/N_0},
 \] then the exact index obeys \[
            (1-\varepsilon/4)T\leq Q
                            \leq(1+\varepsilon/4)T.             \tag{42.29}
\] The failure probability can be made any supplied rational
\(0<\eta_{\rm fail}\leq1/2\) by bounded repetitions, without increasing
\(T\). The dependence on \(\eta_{\rm fail}\) is logarithmic.

\subsection{7.2. The shifted sampler is already
proved}\label{the-shifted-sampler-is-already-proved}

For a marked lattice \(M\) of ordinary dimension \(d\), define \[
 \eta_{\rm det}(M)=1/\operatorname{nd}_{\min}(M^*).
\] For \(M=L_i\), this equals \(s_i\), the last scale of its canonical
chain.

For \(w>0\), put \(\rho_w(v)=\exp(-\pi\|v\|^2/w^2)\) and
\(\rho_w(M-c)=\sum_{u\in M}\rho_w(u-c)\). The normalized discrete
Gaussian is \[
D_{M,w,c}(u)=\frac{\rho_w(u-c)}{\rho_w(M-c)},\qquad u\in M.
\] Its Gaussian amplitude state has amplitudes equal to the square roots
of these probabilities.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{Chapter
35}, Theorem 2, has the following explicit interface. Supply any
rational center \(c\in\operatorname{span}_{\mathbb Q}M\), a bound
\(\lambda\geq\eta_{\rm det}(M)\) with rational square, and a rational
state accuracy \(0<\epsilon_{\rm st}\leq1/2\). If \(w^2\) is rational
and \[
       w\geq100\sqrt{d+\lceil\log_2(1/\epsilon_{\rm st})\rceil}
                                                       \lambda, \tag{42.30}
\] its bounded circuit prepares \(D_{M,w,c}^{1/2}\), including clean
reference ancillas, within vector norm \(\epsilon_{\rm st}\). Its
measured output is within the same total variation distance. Its cost is
\[
  2^{O((h+1)^4\log^2(2n)+(h+1)^8)}
       \operatorname{poly}(\mathcal B_M,\log(1/\epsilon_{\rm st})),      \tag{42.31}
\] where \(h\) is the native rank and \(\mathcal B_M\) is the written
size of this sampler instance, including its actual center, metric and
width. The polynomial exponent is absolute.

There is no centered-only restriction to extend. Chapter 35 applies the
finite Fourier theorem to \(M^*\), in the scaled metric \(w^2b\), with
center \(w^{-2}c\). The center is inserted by a unitary phase. The
decoder's residual distribution and its bounded canonical clock do not
depend on that phase. The dual-label transport gives exactly
\(D_{M,w,c}\), rather than an unspecified translate. Chapter 6 includes
the normalization and all decoder scratch in its full-state bound; no
successful coset or unknown shifted Gaussian mass is postselected.

At the width (42.30), Chapter 35 also proves \[
      \xi:=\rho_{1/w}(M^*\setminus\{0\})
                              \leq\epsilon_{\rm st}^2/256.      \tag{42.32}
\] Poisson summation therefore gives, for every real center \(z\), \[
 \rho_w(M-z)=\frac{w^d}{\det M}(1+e_z),
                    \qquad |e_z|\leq\xi.                       \tag{42.33}
\] In particular the required shifted normalization is uniformly bounded
away from zero. There is no factor depending on a numerical index, a
target's distance from \(M\), or a useful-coset probability.

\subsection{7.3. A uniform directional tail at every
center}\label{a-uniform-directional-tail-at-every-center}

Let \(X\) have the exact mathematical distribution \(D_{M,w,c}\), and
let \(\ell\) be any real linear functional on
\(\operatorname{span}_{\mathbb R}M\). Write \(\ell^\#\) for its
metric-dual vector and \(\|\ell\|_*\) for its dual norm. Completing the
square gives \[
 \mathbb E\exp(t\ell(X-c))
   =\exp\!\left(\frac{w^2t^2\|\ell\|_*^2}{4\pi}\right)
     \frac{\rho_w(M-c-w^2t\ell^\#/2\pi)}
          {\rho_w(M-c)}.
                                                               \tag{42.34}
\] By (42.33) the ratio is at most \((1+\xi)/(1-\xi)\leq2\). Chernoff's
inequality with \(t=2\pi u/(w^2\|\ell\|_*^2)\), and then the opposite
sign, proves \[
       \Pr(|\ell(X-c)|\geq u)
           \leq4\exp\!\left(-\frac{\pi u^2}
                                      {w^2\|\ell\|_*^2}\right). \tag{42.35}
\] The zero functional is treated directly. The shifted argument of the
numerator in (42.34) is used only in the mathematical identity and need
not be a rational circuit input.

Choose an orthonormal complex coordinate at one place of \(KM\). By
(42.26), either of its real component functionals has squared dual norm
\(n/2\) in the full real metric. Splitting a complex absolute value into
real and imaginary parts gives \[
   \Pr\bigl(|(X-c)_{\sigma,j}|\geq u\bigr)
           \leq8\exp\!\left(-\frac{\pi u^2}{nw^2}\right).       \tag{42.36}
\] This bound is uniform in the center, the source's anisotropy, and the
chosen local orthonormal coordinate. No independence between places or
coordinates is asserted or needed.

\subsection{7.4. Actual rational approximations to the
targets}\label{actual-rational-approximations-to-the-targets}

Acquire a \(K\)-basis \(b_1,\ldots,b_r\) adapted to (42.25), by exact
elimination on the written ordinary bases. At each complex place,
Gram--Schmidt in the physical Hermitian metric gives an orthonormal
basis \(e_{\sigma,1},\ldots,e_{\sigma,r}\) adapted to the same flag. For
each column \(j\) in block \(i\), the desired target has local
components \[
                      t_{\sigma,j}=Ts_i e_{\sigma,j}.      \tag{42.37}
\] The conjugate components are chosen conjugately. This defines a real
vector in \(\operatorname{span}_{\mathbb R}L_i\); it need not be an
algebraic vector with these components exactly.

We compute a rational center
\(c_j\in\operatorname{span}_{\mathbb Q}L_i\) satisfying \[
           \|c_j-t_j\|\leq\frac{s_i}{16\sqrt n}.            \tag{42.38}
\] Consequently every local error is less than \(s_i\), by (42.26). This
step does not assume a supplied orthonormal \(K\)-basis. Express the
real target in the actual ordinary HNF basis of \(L_i\), approximate
those real coefficients by rationals, and retain that rational linear
combination.

All approximations here have polynomial original bit height. To see this
without a numerical conditioning assumption, form the rational Gram of
the \(n\) rotations of the adapted \(K\)-basis. Its determinant and
trace give explicit lower and upper bounds
\(2^{-\operatorname{poly}(B_{\rm in})}\) and
\(2^{\operatorname{poly}(B_{\rm in})}\) for its eigenvalues. Under the
normalized Fourier decomposition, these also bound all local positive
Gram matrices. The same determinant argument bounds every nonzero
Gram--Schmidt denominator. The \(s_i\) are positive roots of rational
quotient Gram determinants and have logarithmic size polynomial in the
original input.

Thus approximating the embeddings, positive square roots, \(s_i\), and
the coordinate solution to a predetermined polynomial number of bits
proves (42.38). An input-computable norm bound for the HNF basis
converts coordinate errors into the required physical error. Only
\(\log T\), rather than numerical \(T\), enters this precision. No
equality comparison between independently approximated algebraic
orthonormal vectors is required.

\subsection{7.5. Parameters and one verified
batch}\label{parameters-and-one-verified-batch}

Set \[
 \epsilon_{\rm st}=\frac1{128r},\qquad
 \ell=\left\lceil\log_2(128r)\right\rceil.
 \] Choose the least integer \(\ell_1\geq1\) with
\(2^{\ell_1}\geq512rN_0\), and put \[
                 W^2=10000\,n(N_0+\ell)\ell_1.                    \tag{42.39}
\] For each canonical term choose \(\lambda_i^2\in\mathbb Q_{>0}\),
using rational root comparisons, such that \[
                  s_i\leq\lambda_i\leq2s_i.
\] Choose any integer power of two \(T\) satisfying \[
                         T^2\geq400r^2W^2/\varepsilon^2.         \tag{42.40}
\] The least such power has \(T<40rW/\varepsilon\), proving (42.28).

For the column \(j\) in block \(i\), sample near its rational center
(42.38) in the actual lattice \(L_i\), with \[
               w_i^2=10000(nh_i+\ell)\lambda_i^2.               \tag{42.41}
\] These inputs meet (42.30). Apply (42.36) with \(u=W\lambda_i\). There
are \(nh_i/2\leq N_0/2\) complex coordinates across all places, so the
exact Gaussian's probability that any one exceeds this threshold is at
most \[
          4N_0 e^{-\pi\ell_1}\leq4N_0 2^{-\ell_1}\leq\frac1{128r}.   \tag{42.42}
\] On the complementary event every local vector error has squared norm
at most \(rW^2\lambda_i^2\). The implemented sample's additional total
variation error is \(1/(128r)\).

Now check the actual returned word for membership in \(L_i\). At every
complex place compute a certified interval for \(\|f_j-c_j\|_\sigma^2\),
of width at most \(rW^2\lambda_i^2\). Accept the column only if every
interval's upper endpoint is at most \[
                         4rW^2\lambda_i^2.                     \tag{42.43}
\] Reject ambiguous or failing checks on a fixed clock. The good event
in (42.42) passes these tests with a strict margin. Every accepted
column satisfies (42.43) exactly, independently of the probability
analysis.

The interval computation is polynomial-bit arithmetic on the actual
field-valued Hermitian norm. Its comparison threshold is rational. The
finite sampler's output coordinates have a uniform polynomial height by
Chapter 35, so a single polynomial precision bound works for all its
outputs. A correct interval never falsely accepts a norm above (42.43);
equality or proximity to the outer threshold cannot force an unbounded
refinement loop.

Sample and verify all \(r\) columns as one batch. Conditional on any
earlier outcomes the same uniform estimate applies, and a union bound
gives failure probability at most \(1/64\). No assumption of
independence between the locally observed errors is used. Rejected
batches are explicitly discarded as recognized construction failures,
not conditioned upon an unknown first-bearing event.

\subsection{7.6. From verified columns to a flag
frame}\label{from-verified-columns-to-a-flag-frame}

For any accepted column \(j\) in block \(i\), (42.38), (42.43), and
\(\lambda_i\leq2s_i\) give \[
       \|f_{\sigma,j}-Ts_i e_{\sigma,j}\|_\sigma
            \leq(4\sqrt r\,W+1)s_i
            \leq5\sqrt r\,Ws_i.                          \tag{42.44}
\] Thus the matrix of normalized column errors, after division of column
\(j\) by \(a_j\), has operator norm at most its Frobenius norm: \[
 \|(F_\sigma-T E_\sigma S)S^{-1}\|_{\rm op}
                                  \leq5rW\leq\varepsilon T/4. \tag{42.45}
\] Here \(E_\sigma\) is the local orthonormal frame, an isometry. The
singular-value bounds in (42.45) prove (42.27) for all complex vectors.
In particular each \(F_\sigma\) is invertible and the actual \(f_j\) are
\(K\)-independent. Their exact membership in the appropriate \(L_i\)
makes the free frame flag-adapted.

The index computation is independent of original height because the
canonical determinant factors cancel. In normalized-trace coordinates,
the ordinary covolume of the free frame is the product of the local
complex determinant absolute values squared. Equation (42.27) therefore
gives \[
 ((1-\varepsilon/4)T)^{N_0}\prod_{j=1}^r a_j^n
   \leq\det(FR^r)\leq
 ((1+\varepsilon/4)T)^{N_0}\prod_{j=1}^r a_j^n.
\] On the other hand the determinant product along (42.25) says exactly
\[
                         \det L=\prod_{j=1}^r a_j^n.
\] Dividing proves (42.29). The actual integer \(I_F\) is computed by
HNF, with no ideal factorization. For the minimal choice (42.40), \[
       \log I_F=O_r\bigl(n(\log(2n)+\log(1/\varepsilon))\bigr).  \tag{42.46}
\] This does not assert that the finite quotient is cyclic, odd, or has
unit coordinates.

\subsection{7.7. Exact objective and simultaneous retention of all
firsts}\label{exact-objective-and-simultaneous-retention-of-all-firsts}

Compute the actual overmodule \[
                  V=F^{-1}L\supset R^r.
\] Keep the original pulled-back quadratic form \(q_F(z)=q_L(Fz)\), and
write \(q_0(z)=n^{-1}\sum_j\operatorname{Tr}(z_j\bar z_j)\) for the
coefficient norm. The original pulled-back Gram is rational and is
computed exactly. No optimization is performed in a replacement flat
objective.

Taking normalized traces in (42.27) gives \[
 (1-\varepsilon/4)^2T^2\sum_j a_j^2q_0(z_j)
       \leq q_F(z)\leq
 (1+\varepsilon/4)^2T^2\sum_j a_j^2q_0(z_j).                    \tag{42.47}
\] An ordinary Minkowski cube in the first canonical term gives
\(\mu(L)\leq nh_1s_1^2\leq N_0s_1^2\). For completeness, the term's
covolume is \(s_1^{nh_1}\); a cube of side just larger than \(2s_1\), in
physical orthonormal coordinates, contains a nonzero word by Minkowski's
theorem, of squared norm approaching \(nh_1s_1^2\).

Since every \(a_j\geq s_1\), every original first \(x=Fz\) satisfies the
same deterministic coefficient bound \[
             q_0(z)\leq
             U:=\frac{N_0}{(1-\varepsilon/4)^2T^2}.               \tag{42.48}
\] The chosen \(T\) makes \(U<1/4\), so these words are coefficientwise
centered. Equation (42.29) also bounds this cap by a constant times
\(N_0/Q^2\). Every accepted frame has this property for every original
first; no useful-frame probability is left uncharged. Any later solver
must still use the exact original \(q_F\), and the inverse map
\(z\mapsto Fz\) is exact.

\subsection{7.8. Bounded clocks, confidence, and total
cost}\label{bounded-clocks-confidence-and-total-cost}

Compute (42.25) with Chapter 31's bounded certified algorithm and
retries. If these attempts all fail, return recognized failure. All
completed chains are correct. Given one such chain, center construction
is deterministic, and each batch above has acceptance probability at
least \(63/64\). Repeat batches a prescribed
\(O(\log(1/\eta_{\rm fail}))\) times; if none passes, return recognized
failure. Allocating half the failure budget to the filtration and half
to batches proves overall failure at most \(\eta_{\rm fail}\).

The center coordinates, rational widths, actual term bases, local
verification thresholds, and sampled output coordinates all have
polynomial original height, with additional polynomial dependence on
\(\log T\) and \(\log(1/\varepsilon)\). Every Gaussian circuit uses the
already-proved native rank at most \(r+1\) decoder. With fixed \(r\),
the total bounded cost is \[
 2^{O((r+1)^4\log^2(2n)+(r+1)^8)}
     \operatorname{poly}\bigl(B_{\rm in},\log(1/\varepsilon),
                             \log T,\log(1/\eta_{\rm fail})\bigr),       \tag{42.49}
\] after enlarging absolute exponents to include all \(r\) sample blocks
and verifications. These exponents are fixed on original written height.
Numerical \(T\), the quotient index, and a count of its cosets never
appear as loops. The dependence on \(r\) is charged by the displayed
rank budget, rather than hidden in a claimed uniform polynomial.

The success analysis is distributional, but correctness of every
returned frame is deterministic from its certified chain, rational
centers, and interval inequalities. The Gaussian circuits require no
postselection and do not need to return a sample-probability
certificate. Their state approximation only affects the probability of a
batch passing the exact output tests.

\section{8. Sparse phases and several scalar
outputs}\label{sparse-phases-and-several-scalar-outputs}

Let \(V\supset R^r\) be either verified frame overmodule, with
geometric-mean index \(Q\) and a coefficient cap \(0<U<1/4\) containing
every original first. The exact original objective is retained. We use
the actual finite-abelian experiment of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DETERMINISTIC_FRAMES_AND_SCALAR_FOURIER_EQUATIONS.md}{Chapter
41}, on \(H=V/R^r\).

For a written rational row \(\gamma\in K^r\), prepare the unit-modulus
phase \[
f_\gamma(h)=\exp(-2\pi i\langle\gamma,z(h)\rangle)
\] on the uniform state on \(H\). Its positive-sign Fourier output is
represented by \(d\in R^r/V^*\), and the actual scalar tag of \(x\in V\)
is \[
a=\overline{d-\gamma},\qquad y=[a\cdot x]_R.
\] The scalar has \(n\) ordinary coefficients. A different character
lift changes its raw value by an element of \(R\), because dual
integrality applies to every root rotation.

If \(h_0\in R^r\), adding \(h_0\) to \(\gamma\) multiplies the input
phase by an integral character. It relabels the output by
\(d\mapsto d+h_0\), leaving \(a\) and the tag law unchanged. Remove the
integer parts of all phase coefficients. Let \(S_\gamma\) be the
remaining support, with \(\nu_\ell\) supported positions on track
\(\ell\), and write \[
s_{\rm ph}=\sum_\ell \nu_\ell.
\] Assume \(s_{\rm ph}\ge1\) in the positive metric formulas. For empty
fractional support the scalar tag is identically zero.

Fix a protected original first \(x\), and for \(i=0,\ldots,n-1\) put \[
\epsilon_i=\sum_{(\ell,j)\in S_\gamma}
                 |(\zeta^i x)_{\ell,j}|.
\] Each coordinate image of \(H\) is a finite cyclic grid. Translation
by its centered shift wraps exactly the absolute fraction of that grid,
including even orders with a fixed half-open convention. Unsupported
wraps contribute an integral phase and do not change the translation
identity. Thus its characteristic error is at most \(2j\epsilon_i\)
after \(j\) translations. \[
\left|1-\mathbb E e^{2\pi i j\langle\zeta^ix,d-\gamma\rangle}\right|
\le2j\epsilon_i.
\]

Averaging the first \(\lceil1/t\rceil\) characters gives the same
one-reading weak tail as before, now with the smaller loss: \[
\Pr(|Z_i|>t)\le\min\{1,4\epsilon_i/t\},
\qquad 0<t\le\tfrac12,
\] where \(Z_i=\langle\zeta^ix,d-\gamma\rangle\bmod\mathbf Z\). These
readings are the coefficients of \(y\), up to order and signs. Every
signed rotation visits every coefficient position on its track once, so
\[
\begin{aligned}
\sum_i\epsilon_i
 &=\sum_\ell \nu_\ell\|x_\ell\|_1\\
 &\le\sqrt n\sum_\ell \nu_\ell\|x_\ell\|_2
 \le\sqrt{nU}\left(\sum_\ell \nu_\ell^2\right)^{1/2}
 \le s_{\rm ph}\sqrt{nU}.
\end{aligned}
\] The support count, rather than all \(rn\) coordinates at every
reading, controls the total loss.

Take \(m\) actual outputs whose fractional supports have size at most
\(s_{\rm ph}\). They may use a common phase, or phases chosen under the
same conditional sampler contract. The following argument uses no
independence. Layer-cake integration gives \[
\mathbb E\min(|Z_{ji}|^2,B)\le8\epsilon_{ji}\sqrt B.
\] The indicator of \(\sum_{j,i}|Z_{ji}|^2>B\) is at most
\(B^{-1}\sum_{j,i}\min(|Z_{ji}|^2,B)\). Summing the preceding rotation
bounds therefore proves \[
\Pr\left(\sum_{j=1}^m q_0(y_j)>B\right)\le\beta,\qquad
B=\frac{64m^2s_{\rm ph}^2nU}{\beta^2},
\quad 0<\beta<1.
\tag{42.50}
\] For independent outputs conditional on a common phase, their
differences have the safe constant \(256\) in place of \(64\). The
original common-phase law must be retained; a different physical-offset
model cannot be substituted.

Form the actual shear lattice \[
\Gamma_{\symbfit{a}}
=\{(u,v_1,\ldots,v_m):
u\in V,\ v_j-a_j\cdot u\in R\}.
\tag{42.51}
\] Its ordinary covolume is \(q^{-1}\), where \(q=[V:R^r]\). In the
invariant metric \(q_0(u)+\rho\sum_jq_0(v_j)\), its squared normalized
determinant is \[
g(\Gamma)=
\left(\rho^mQ^{-2r}\right)^{1/(r+m)}.
\tag{42.52}
\] All integral correction tracks are present in this actual lattice.

On (42.50), the tag has cost at most \(U+\rho B\). Minimizing
\((U+\rho B)^{r+m}/\rho^m\) gives \[
\rho=\frac{mU}{rB},\qquad E=\frac{r+m}{r}U.
\] Thus a sufficient strict gate is \[
A_{r,m}U^rB^m<Q^{-2r},\qquad
A_{r,m}=\frac{(r+m)^{r+m}}{r^rm^m}.
\tag{42.53}
\] Raising this inequality to the \(n\)-th power replaces the right side
by \(q^{-2}\), so the test is exact rational arithmetic.

Compute the canonical prefix through squared scale \(E\). A full prefix
would have every canonical squared scale at most \(E\), forcing their
weighted geometric mean \(g(\Gamma)\le E\), contrary to the gate. The
prefix therefore has native rank at most \(r+m-1\), not necessarily at
most \(r\).

Every tag of cost at most \(E\) lies in this prefix. Otherwise its
nonzero projection to the quotient generates, by its \(n\) root
rotations, a native line of squared normalized determinant at most
\(E\), by Hadamard's inequality. Saturating the line only lowers its
covolume. This contradicts the quotient's first squared canonical scale
being greater than \(E\). Exact HNF computes the saturated section and
its original projection.

Total finite-sampler error and recognized canonical failure are added to
the omission \(\beta\). This is a fixed-original-word retention theorem.
It does not inherit the dense binary bank's nonzero-scalar probability:
a sparse phase can miss the active coordinates of a word. The full tag
remains nonzero through its first coordinate \(x\).

For comparison, without a support restriction the earlier bound is
\(B=64m^2r n^3U/\beta^2\), with the same exact determinant gate.
Sparsity changes the retention estimate, not the lattice or the original
objective.

\section{9. The accessible scale and complete
costs}\label{the-accessible-scale-and-complete-costs}

Write \(D\) for the chosen enlargement in either frame construction.
Both satisfy the looser inequalities
\(Q\in[(1-\varepsilon)D,(1+\varepsilon)D]\) and the original-first
coefficient bound. Consequently \[
U\le c\,n/Q^2,\qquad
c=r\left(\frac{1+\varepsilon}{1-\varepsilon}\right)^2.
\tag{42.54}
\] Substituting the sparse bound (42.50) into the exact gate (42.53)
gives the sufficient scale \[
Q>
\frac{8ms_{\rm ph}}{\beta}\,
A_{r,m}^{1/(2m)}
c^{(r+m)/(2m)}
n^{\,1+r/(2m)}.
\tag{42.55}
\] All constants are known. The equivalent integer-power inequality
selects and verifies a scale without an oracle for irrational powers.

Fix positive \(\varepsilon,\beta\), native rank \(r\), and support bound
\(s_{\rm ph}\). For any fixed \(\delta>0\), choose a fixed integer
\(m\ge r/(2\delta)\). The direct Gaussian base scale is
\(O_r(n\sqrt{\log(2n)}/\varepsilon)\). A sufficiently large enlargement
of order \(n^{1+\delta}\) satisfies both that base requirement and
(42.55) for every original input. No source-specific favorable
determinant or unknown word is used to choose it.

The native rank \(r+m\) remains fixed. Including frame construction,
Fourier sampling, actual graph formation and the certified canonical
prefix, the total bounded cost is \[
2^{O_{r,m}(\log^2(2n))}
\operatorname{poly}(\mathcal B,\log(1/\eta)),
\tag{42.56}
\] where \(\mathcal B\) includes the original written input, all
externally supplied phase rows, retention and finite-accuracy lengths;
\(\eta\) is the total recognized-failure allowance. The polynomial
exponent on written height is absolute. For the all-input
specialization, a single chosen half-integral coefficient phase is
already source-computable and has bounded height.

Taking \(m=\lceil\log(2n)\rceil\), (42.55) is
\(O_{r,s_{\rm ph},\beta}(n\log(2n))\), which also dominates the Gaussian
base scale. The exact canonical call now has growing native rank.
Chapter 31 uses \[
M_*=(2n)^{O((r+m)^2)}2^{O((r+m)^4)}
\] and a bounded clock \(2^{O(\log^2(2M_*))}\mathcal B^C\). Therefore
the complete cost in this range is \[
2^{O(\log^8(2n))}\operatorname{poly}(\mathcal B,\log(1/\eta)).
\tag{42.57}
\] This is general quasipolynomial time, rather than the strict
fixed-native-rank bound.

For dense phases, the unrestricted retention bound at the end of Section
8 instead gives the sufficient exponent \(2+r/(2m)\). Thus the same
construction still has its earlier \(n^{2+\delta}\) range. The smaller
exponent in (42.55) specifically uses fractional phase sparsity.

\subsection{A one-coordinate phase can be sampled
classically}\label{a-one-coordinate-phase-can-be-sampled-classically}

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ARBITRARY_RATIONAL_PHASES_AND_ONE_OUTPUT_CARRY_GRAPHS.md}{arbitrary-phase
analytical proof}, Section 5, gives an explicit sine-law sampler. Its
cyclic argument extends directly to the present arbitrary finite group.

Choose one ordinary coefficient functional, represented in the
coefficient metric by a power-basis vector \(e_i\) on one track, and set
\(\gamma=e_i/2\). The phase factors through the cyclic image of that
coordinate on \(H=V/R^r\). Let its order be \(a\), computed from a true
basis by gcd and normal forms. Orthogonality on the kernel shows that
the Fourier support consists precisely of the characters represented by
\(d=j e_i\), \(j\bmod a\). The centered coordinate takes \(a\)
consecutive values \(k/a\), so a geometric sum gives \[
\Pr(d=j e_i)
=\left|\frac1a\sum_k
e^{2\pi i(j-1/2)k/a}\right|^2
=\frac1{a^2\sin^2(\pi(j-1/2)/a)}.
\] For \(a=1\), this is the sole probability one.

Put \(r_j=\operatorname{dist}(j-\tfrac12,a\mathbf Z)\). Since
\(0<r_j\le a/2\), the probability is at most \(1/(4r_j^2)\). At each
positive half-integer distance there are at most two residues. Hence the
total mass with \(r_j>K\), for an integer \(K\ge2\), is at most \(1/K\).

List only the at most \(2K+2\) residues with \(r_j\le K\), merging
duplicates. Approximate and renormalize their probabilities by certified
trigonometric evaluation and bounded finite sampling. Taking
\(K\ge2/\nu\), and spending another \(\nu/2\) on finite arithmetic,
gives total variation error at most \(\nu\), at cost polynomial in the
written data, \(\log a\), and the numerical inverse accuracy
\(\nu^{-1}\). No \(a\)-entry table or unbounded rejection is used.

For \(m\) copies allocate \(\nu\) so their total error is within the
stated budget. At fixed error, or polynomial inverse accuracy, this
removes the quantum Fourier-sampling primitive from this prescribed
sparse-phase implementation. The canonical frame preparation and exact
canonical readout still use the developed quantum algorithms. General
rational phases retain the finite-QFT option of Chapter 6, whose
accuracy cost is polynomial in \(\log(1/\nu)\).

All candidate paths have the same bounded formation and verification
cost. Repetition can increase the probability that a bank contains a
captured tag section, but it does not recognize that hit. A proper tag
section can project to the whole original source; the next theorem
records one exact instance of that phenomenon.

\section{10. The shared-word neutral
theorem}\label{the-shared-word-neutral-theorem}

This theorem concerns unary \(V=\mathfrak A^{-1}\supset R\), including
nonprincipal ideals. For each measured \(a_j\), suppose the individual
rank-two reader has produced a line \(K(1,T_j)\) whose original
projected ideal is all of \(V\). This is exactly \[
(T_j-a_j)V\subseteq R,\qquad T_j-a_j\in\mathfrak A.
\tag{42.58}
\] The scalar \(T_j\) is allowed to be zero.

Suppose all these individual lines capture the same nonzero protected
word, so \(y_j=T_jx\). Its joint tag spans \(K(1,T_1,\ldots,T_m)\), and
(42.58) places the full copy \[
\{(u,T_1u,\ldots,T_mu):u\in V\}
\] in the joint lattice. Every field-linear joint section containing the
tag contains this whole copy. Therefore \[
\operatorname{pr}_0(W\cap\Gamma_{\symbfit{a}})=V.
\tag{42.59}
\] This uses no property of the joint metric and no bound on the rank of
\(W\).

If the individual reader \(j\) has total omission probability at most
\(\beta_j\) for this fixed \(x\), including implementation and
recognized-failure errors, then \[
\Pr\{\text{joint capture and proper original projection,
all individual projections equal }V\}
\le\sum_j\beta_j.
\tag{42.60}
\] The event on the left forces at least one individual omission. This
is an unconditional union bound, not a claim after conditioning on a
rare neutral event. It does not apply when the joint gate passes but the
individual readers are unavailable. For higher native rank, one word
spans only one field line, so conclusion (42.59) is specifically unary.

There is a separate metric constraint on the neutral copy. Write an
original unary metric as
\(q_\alpha(u)=\operatorname{av}(\alpha u\bar u)\), with \(\alpha\)
totally positive, and let the output weights \(\omega_j\) be positive. A
diagonal joint metric restricts to \[
q_\tau(u)=\operatorname{av}(\tau u\bar u),\qquad
\tau=\alpha+\sum_j\omega_jT_j\bar T_j.
\] For every nonzero \(x\in V\), AM--GM yields \[
\frac{q_\tau(x)}
{\operatorname{GM}(\tau)(NV)^{2/n}}
\ge N\bigl((x)V^{-1}\bigr)^{2/n}.
\tag{42.61}
\] Here \(NV\) is fractional ideal norm,
\(\operatorname{av}=n^{-1}\operatorname{Tr}\), and \(\operatorname{GM}\)
is the geometric mean of the positive embedding values. The integral
cofactor on the right is unchanged by scalar transport of the original
lattice and word. Changing the scalar metric does not erase this lower
bound. A measured favorable metric may still be useful; no uniformly
favorable ratio follows from stacking.

\section{11. Dependencies and the remaining original
problem}\label{dependencies-and-the-remaining-original-problem}

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SHIFTED_GAUSSIANS_AND_LOW_SCALE_CANONICAL_FRAMES.md}{shifted-Gaussian
frame proof} gives the direct-center construction and its complete
constants. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/DETERMINISTIC_QUADRATIC_ROUNDING_AND_CANONICAL_ADAPTED_FRAMES.md}{quadratic-rounding
proof} gives the simpler deterministic alternative. Both use the
developed
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{exact
canonical-filtration algorithm} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{module
Gaussian preparation}, not a new oracle.

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SPARSE_FRACTIONAL_PHASES_AND_JOINT_FOURIER_RETENTION.md}{sparse
fractional-phase proof} develops the peer-suggested support restriction
together with the summed-rotation and joint-determinant refinement. The
actual finite-group law is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DETERMINISTIC_FRAMES_AND_SCALAR_FOURIER_EQUATIONS.md}{Chapter
41} and its
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/DETERMINISTIC_FIXED_RANK_FRAMES_AND_SCALAR_FOURIER_EQUATIONS.md}{analytical
companion}. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/STACKED_SCALAR_FOURIER_OUTPUTS_AND_SHARED_WORD_NEUTRALITY.md}{stacked-output
proof} supplies the exact joint determinant, measured-content
distinction and shared-word neutrality theorem.

Finite range preparation and Fourier transforms use
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/DUAL_GAUSSIAN_BOOTSTRAP.md}{Chapter
6}. Bounded coherent composition uses the operator-error convention
explained in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COHERENT_EQUATION_ACQUISITION_AND_FINITE_ORIGINAL_WORD_READOUT.md}{Chapter
32}. Keeping sample registers coherent does not identify which section
contains an original first and does not supply an additional
postselection probability.

Every accepted frame preserves all original firsts and their exact
objective. Every subsequent fixed-word capture probability is paid under
the actual sampling law. A conversion from such a retained tag section
to useful original progress is still required: neither a proper enlarged
section, a sparse phase, nor a smaller quotient index establishes an
unrestricted exact shortest-vector algorithm.

\chapter{43. Original carry chambers and compatible polynomial
metrics}\label{original-carry-chambers-and-compatible-polynomial-metrics}

Working Chapter 43, 11 December 2026.

An equation can be useful without describing the entire lattice. It is
enough that it vanish on a region containing an original shortest word
and admit a complete recovery algorithm there. This chapter constructs
such regions and the polynomial metrics used to test them.

For a unary marked lattice, the compact frame of Chapter 42 and one
short dual word give a finite, input-built bank of carry chambers. With
declared confidence, one chamber contains exactly one original shortest
word after fixing its root rotation. The construction produces the bank
without identifying its occupied member. Each chamber is an explicit
rational rectangle.

We then acquire polynomial metrics in two ways. Rectangle moments are
exact rational expressions. Intersecting the rectangle with the original
energy ball instead gives a convex body; a finite classical volume
procedure acquires one compatible number-field metric for that body with
a stated error probability. Both metrics act on an explicitly acquired
lattice of polynomials integral on the whole original source. A strict
canonical-slope test turns them into equations, and in a univariate bank
ordinary number-field factorization gives every original word in the
tested region.

The formation and metric constructions are unconditional operations with
charged costs. Original minimum recovery additionally requires a nonzero
equation on a first-bearing member of the bank. Singleton occupancy does
not establish that slope condition. This is the only extra coverage
premise in the recovery theorem below.

\section{1. Original data and the composition
theorem}\label{original-data-and-the-composition-theorem}

Let \(n\ge2\) be dyadic, \[
 K=\mathbb Q(\zeta_{2n}),\qquad R=\mathbb Z[\zeta_{2n}],
\] and let \(I\) be an actual fractional \(R\)-ideal with its original
positive rational invariant metric \(q_I\). A first word is a nonzero
word minimizing this original squared norm. Let \(\mu(I)\) denote that
minimum.

The coefficient norm on \(K\) is \[
 q_0(z)=\frac1n\operatorname{Tr}_{K/\mathbb Q}(z\bar z).
\] Its ordinary power basis is orthonormal. A nonzero frame \(F\in I\)
gives \[
 V=F^{-1}I\supseteq R,\qquad
 Q=[I:FR]^{1/n},\qquad q_F(u)=q_I(Fu).
 \tag{43.1}
\] Here \(Q\) is the geometric mean of the index, not the index itself.
Every objective comparison below uses \(q_F\).

Fix a rational confidence parameter and a paid degree bound \(T\).
Supply a rational upper energy \(U\ge\mu(I)\); the norm of any known
nonzero original word is one possible choice. No exact value of
\(\mu(I)\) is needed to form the reference bodies.

\textbf{Composition theorem.} One can form a finite bank of pairs
\((F,c)\), where \(c\) is a positive half-integer, with these
properties.

\begin{enumerate}
\tightlist
\item
  Every member has the exact inverse (43.1), and every original first
  remains an actual word in its coordinates.
\item
  With declared confidence, some member has exactly one original first
  in its normalized carry-one chamber.
\item
  On every member, empty or occupied, one can acquire the global
  integer-valued coefficient lattice for a written polynomial span of
  degree at most \(T\), and either an exact rectangle metric or a
  bounded-error compatible upper metric for its intersection with
  \(q_F\le U\).
\item
  For the span \(1,X,\ldots,X^T\), every nonzero polynomial in the
  specified strict canonical prefix gives a complete finite list of the
  source words in that region. Testing all roots and all bank members
  returns an original first if a first-bearing member has a nonzero
  prefix.
\end{enumerate}

The last condition is measured on the acquired metric. It is not implied
by item 2. A failed test declines; it is not a certificate that the
original source has no first word.

The proof separates the arithmetic bank, the continuous reference
measure and the integral coefficient lattice. In particular, it never
acquires a lattice of values on an unknown finite first shell.

\section{2. Integer readings isolate a first without enumerating
firsts}\label{integer-readings-isolate-a-first-without-enumerating-firsts}

The unary case of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COMPACT_CANONICAL_FRAMES_AND_JOINT_FOURIER_EQUATIONS.md}{Chapter
42} supplies a verified \(F_0\in I\) with polynomial numerical
\(Q_0=[I:F_0R]^{1/n}\), at a chosen scale such that \[
 q_0(x/F_0)\le \tfrac14
 \quad\text{for every original first }x.
 \tag{43.2}
\] Choose an integer \(Q_0\le P_0\le2Q_0\). The coefficient dual
\(V_0^*\), where \(V_0=F_0^{-1}I\), is an actual ideal contained in
\(R\), of squared determinant scale \(Q_0^2\).

The proved short-word construction of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/MODULE_GAUSSIAN_PREPARATION_AND_INDEPENDENT_SHORT_VECTORS.md}{Chapter
35} acquires and verifies a nonzero \[
 v\in V_0^*,\qquad \|v\|_0\le H:=2000nP_0.
 \tag{43.3}
\] Its bounded failure clock is charged separately. The readings \[
 \ell_i(z)=\langle z,\zeta^iv\rangle_0
          =\operatorname{coeff}_0(z\bar v\zeta^{-i}),
 \qquad 0\le i<n,
 \tag{43.4}
\] are integers on \(V_0\). They distinguish all its words, because the
rotations of nonzero \(v\) span \(K\). On the unknown finite set \[
 S=\{x/F_0:x\text{ is an original first}\}
\] they lie in \([-B,B]\cap\mathbb Z\), where \(B=\lceil H/2\rceil\).

We use the following elementary isolation lemma. If finitely many
objects have distinct integer reading vectors in \([-B,B]^n\), give them
arbitrary fixed real biases \(b(z)\). For independent uniform integers
\(a_i\in[-R_0,R_0]\), the score \[
 L_a(z)=b(z)-\sum_i a_i\ell_i(z)
\] fails to have a unique maximum separated by at least \(\Delta\) with
probability at most \[
 \frac{2nB(\lfloor2\Delta\rfloor+1)}{2R_0+1}.
 \tag{43.5}
\] To prove this, condition on all weights except \(a_i\), and maximize
within each attained reading group. The resulting functions of \(a_i\)
are lines of distinct integer slopes. Their upper envelope has at most
\(2B\) breakpoints. A different group within \(\Delta\) of the winning
line forces \(a_i\) within \(\Delta\) of a breakpoint: moving toward the
two lines' intersection travels less than \(\Delta\), and an envelope
change must occur before the competing line overtakes. Each such
interval contains at most \(\lfloor2\Delta\rfloor+1\) integers. Distinct
near-maximal objects differ in some reading, so union over \(i\) proves
(43.5). No envelope is computed.

Take \[
 \Delta=32,\quad R_0=2^{16}nB,\quad
 g=\sum_i a_i\bar v\zeta^{-i},\quad
 L_0=256nR_0H.
 \tag{43.6}
\] The isolation failure is below \(1/512\). To sample a weight, draw
from a register of \(\lceil\log_2(2R_0+1)\rceil\) bits and accept values
in \(\{0,\ldots,2R_0\}\), translating by \(-R_0\). Each trial accepts
with probability greater than one half. At most
\(\lceil\log_2(512n)\rceil\) trials per coordinate give another total
failure at most \(1/512\); conditional on the clocks succeeding, the
weights are still independent and uniform.

The signed rotation matrix has squared row norms \(q_0(v)\). Centering
the weights therefore gives \[
 \mathbb E g_j^2\le R_0^2H^2,\qquad
 \mathbb E\|g\|_1\le nR_0H.
\] Reject if \(\|g\|_1>L_0\), at cost at most \(1/256\). This exact norm
test need not be independent of isolation.

Choose the least power of two \(M\ge16L_0^2\), before the weights are
drawn, and set \[
 F=F_0(M+g).
 \tag{43.7}
\] Every accepted \(M+g\) is nonzero at every embedding. Moreover \[
 (M-L_0)Q_0\le Q\le(M+L_0)Q_0.
 \tag{43.8}
\] Thus the new geometric-mean index is polynomial numerical, with a
larger fixed exponent than the sharp Chapter 42 construction.

Use the fixed bias \(b(z)=M\operatorname{coeff}_0(z)\) in the isolation
lemma. The exact identity \[
 M^2\operatorname{coeff}_0\!\left(\frac z{M+g}\right)
 =\operatorname{coeff}_0(Mz-zg)
   +\operatorname{coeff}_0\!\left(\frac{zg^2}{M+g}\right)
 \tag{43.9}
\] has remainder at most \(1/16\), uniformly over \(S\): its absolute
value is bounded by \(\|z\|_0L_0^2/(M-L_0)\le L_0^2/M\). On the joint
good event, the new constant coefficient has a unique maximum with gap
greater than \(31/M^2\). The total omitted probability is at most \[
                  1/512+1/512+1/256=1/128.
 \tag{43.10}
\]

\section{3. From the isolated coefficient to a rational
chamber}\label{from-the-isolated-coefficient-to-a-rational-chamber}

Write \([u]_R\) for coefficientwise reduction into \([-1/2,1/2)\). Root
invariance of the original first shell means its largest positive
constant coefficient equals its largest absolute coefficient at any
position. Let this maximum, after (43.7), be \(t>0\). Then \(t\le1/M\),
while every competing normalized coefficient is smaller by more than
\(31/M^2>8t^2\).

Choose the half-integer immediately preceding \(1/(2t)\); if that
endpoint is itself a half-integer, choose the preceding one a full unit
earlier. At this \(c\), the isolated word \(u_*\) satisfies \[
 cu_*\in[-1/2,1/2)^n,\qquad
 (c+1)u_* -[(c+1)u_*]_R=1.
 \tag{43.11}
\] The coefficient gap prevents any other normalized first from crossing
at that step. Indeed \(c+1\le1/(2t)+1\), and a competing absolute
coefficient \(s<t-8t^2\) satisfies \((c+1)s<1/2\). The maximizing
coefficient reaches \(1/2\) and remains below \(3/2\), since
\(t\le1/M<1\). The half-open convention includes a positive
lower-boundary crossing and excludes a preceding equality. Negative
rotations need not cross at the same step.

The chamber in (43.11) is exactly \[
 \frac1{2(c+1)}\le u_0<\frac1{2c},\qquad
 -\frac1{2(c+1)}\le u_i<\frac1{2(c+1)}\quad(i>0).
 \tag{43.12}
\] It contains exactly one original first on the good event. It has the
same singleton intersection with the unknown closed minimum ball, since
zero is excluded.

The algorithm does not calculate \(t\). Every nonzero \(u\in V\)
satisfies \(q_0(u)\ge Q^{-2}\), by ideal containment and AM--GM. Hence
its largest coefficient is at least \(1/(\sqrt n Q)\). The complete
required menu is therefore contained in \[
 c=j-\tfrac12,\quad
 1\le j\le\left\lceil n(M+L_0)P_0/2\right\rceil+2.
 \tag{43.13}
\] This is a polynomial numerical bank. Bounded repetitions reduce
(43.10), together with the separately allocated preparation failures, to
any declared confidence. The occupied member remains unrecognized.

The complete formation proof is the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/BIASED_INTEGRAL_ISOLATION_AND_SINGLETON_FIRST_SHELL_CHAMBERS.md}{singleton-chamber
companion}.

\section{4. Two reference measures on the original
region}\label{two-reference-measures-on-the-original-region}

Close the intervals in (43.12), obtaining a rational box \(B_c\).
Closing a box preserves its volume moments and safely includes boundary
lattice words. Exact physical membership at the end still uses (43.12).

For a complex polynomial of total degree at most \(T\), product Legendre
orthogonality gives \[
 |P(x)|^2\le A_{\rm box}\,\mathbb E_{B_c}|P|^2,\qquad
 A_{\rm box}=\sum_{|\alpha|\le T}\prod_i(2\alpha_i+1)
       \le3^T\binom{n+T}{T}.
 \tag{43.14}
\] Indeed the normalized tensor Legendre basis has squared value at most
\(\prod_i(2\alpha_i+1)\); Cauchy--Schwarz gives the sum. This bound is
independent of the side widths. Each coordinate moment is exactly \[
 \mathbb E_{[\ell,h]}x^j
       =\frac{h^{j+1}-\ell^{j+1}}{(j+1)(h-\ell)}.
 \tag{43.15}
\]

Alternatively retain the original energy in the reference body: \[
                 C=B_c\cap\{x:q_F(x)\le U\}.
 \tag{43.16}
\] For every compact convex body with interior, \[
 |P(x)|^2\le A_{\rm vol}\,\mathbb E_C|P|^2,\qquad
                 A_{\rm vol}=\binom{n+T}{T}^{\!2}.
 \tag{43.17}
\] Here is the dimension-dependent constant. On \([0,1]\) with
probability density \(nt^{n-1}\), the endpoint reproducing sum for
degrees \(0,\ldots,T\) is \[
 \sum_{j=0}^T\frac{n+2j}{n}\binom{n+j-1}{j}^{\!2}
          =\binom{n+T}{T}^{\!2}.
\] The equality telescopes; orthogonality follows by integrating the
Rodrigues expression \[
 \frac{1}{j!\,t^{n-1}}\frac{\mathrm d^{\,j}}{\mathrm d t^{\,j}}
 \bigl[t^{n+j-1}(t-1)^j\bigr].
\] For a point \(x\in C\), disintegrate volume into rays from \(x\).
Convexity makes each ray an interval, and its scaled radial law is
\(nt^{n-1}dt\). Applying the endpoint inequality on each ray proves
(43.17), also at boundary points.

Neither inequality is an assertion about the number or distribution of
lattice words. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/RECTANGULAR_CARRY_CHAMBERS_EXACT_METRICS_AND_INTEGRAL_POLYNOMIAL_PREFIXES.md}{rectangle
proof} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/CONVEX_BODY_POINT_FACTORS_AND_COMPATIBLE_HOMOGENEOUS_CAP_GRAMS.md}{convex
point-factor proof} give the complete derivations.

\section{5. The actual integral coefficient
lattice}\label{the-actual-integral-coefficient-lattice}

Choose a written \(K\)-linear polynomial span of total physical degree
at most \(T\), remove formal identities, and retain a basis
\(f_1,\ldots,f_u\) with exact polynomial lifts. Let \(b_1,\ldots,b_n\)
be an actual ordinary basis of \(V\).

For a polynomial \(P\), substitution \(x=\sum b_i z_i\) and the
multivariate Newton identity show \[
 P(V)\subseteq R
 \quad\Longleftrightarrow\quad
 P\!\left(\sum_i b_i\beta_i\right)\in R
 \quad\text{for all }\beta_i\ge0,\ |\beta|\le T.
 \tag{43.18}
\] The differences at zero are integral combinations of these simplex
values, and the binomial polynomials are integral on all integers,
including negative ones.

Form the evaluation matrix \(E\) on these \(N_{\rm val}=\binom{n+T}{T}\)
actual source words. The simplex is unisolvent, so \(E\) has full
\(K\)-column rank after the formal quotient. The full module is \[
                   \Lambda=\{a\in K^u:Ea\in R^{N_{\rm val}}\}.
 \tag{43.19}
\] Select an invertible row submatrix \(E_0\), write \(b=E_0a\in R^u\),
and impose the remaining rational congruences on \(b\) by HNF. Pull back
by \(E_0^{-1}\). This acquires an actual lattice basis and its
\(R\)-action. No finite-shell saturation is used.

For the box, (43.15) gives the exact compatible Hermitian form \[
                    H_{ij}=\mathbb E_{B_c}\bar f_i f_j\in K.
 \tag{43.20}
\] The same physical box is used at every embedding. Formal independence
and the nonempty interior imply positivity at every place.

\section{6. Acquiring a metric on the original energy
cap}\label{acquiring-a-metric-on-the-original-energy-cap}

Write \(q_F(x)=x^{\mathsf T}G_Fx\) in the actual coefficient
coordinates. For (43.16), first minimize \(q_F\) over \(B_c\) by exact
rational convex quadratic programming, obtaining \(p\).

\begin{itemize}
\tightlist
\item
  If \(q_F(p)>U\), discard the empty body.
\item
  If \(q_F(p)=U\), strict convexity gives the singleton body \(\{p\}\).
  Test \(p\) directly against \(V\), the half-open chamber and the
  original objective.
\item
  If \(q_F(p)<U\), acquire a rational inner ball and use the following
  finite volume construction.
\end{itemize}

For clarity, put \(\Delta=U-q_F(p)>0\), let \(b\) be the box midpoint,
and take \[
 t_0=\min\left(\tfrac12,\frac{\Delta}{4(1+q_F(b))}\right),
 \qquad z=(1-t_0)p+t_0b.
\] If \(L\ge\max(1,\|G_F\|_{\rm op})\) and
\(R_0\ge\max(1,\sup_{B_c}\|x\|)\) are rational bounds, then \[
 r=\min\left(1,\frac{t_0\min_i(h_i-\ell_i)}4,
                \frac{\Delta}{4L(2R_0+1)}\right)
 \tag{43.21}
\] gives \(B_2(z,r)\subset C\). Convexity leaves energy slack at \(z\),
and the last term controls its variation throughout the ball. All
relevant logarithmic radii and slacks have polynomial written height.
The same construction applies to every subbox below.

Write \(A=A_{\rm vol}\). The volume metric
\(H_\sigma=\mathbb E_C[\bar f_i f_j]_\sigma\) need not have entries in
\(K\). Nevertheless one can acquire a single \(K\)-Hermitian upper form.
No least-eigenvalue estimate is needed.

Endpoint Markov on the two segments from \(x\) to \(z\pm rv\) gives \[
 |D_vP(x)|\le\frac{2T^2}{r}\sup_C|P|.
\] Together with (43.17), this shows that feasible points a distance
\(\eta\) apart have evaluation outer products differing, relative to
\(H_\sigma\), by at most \[
                         4T^2A\eta/r.                 \tag{43.22}
\] Thus cells of diameter at most \(r/(1024T^2A)\) suffice. The case
\(T=0\) is constant and is handled directly.

Bisect each box coordinate \(L_{\rm cell}\) times to achieve that
diameter, and put \(d_{\rm cell}=nL_{\rm cell}\). Only individual paths
are explored. At each node exact quadratic programming identifies the
positive-volume children. For such children, the standard classical
relative-volume algorithm supplies numerical volume estimates with
relative accuracy \[
 \epsilon_{\rm vol}=\frac1{2^{14}A\max(1,d_{\rm cell})}.
 \tag{43.23}
\] Round the resulting selection probability to a dyadic probability
within \(\epsilon_{\rm vol}\). Replace invalid numerical estimates by
any fixed positive fallback and charge them to the estimator-failure
event. Exact geometric checks still ensure that every reached leaf has a
rational feasible representative.

The ideal finite distribution chooses cells according to their volume;
it is used only in the proof. Replacing an inaccurate volume estimate by
its true value defines an auxiliary process with independent seeds
across samples. Its path law is within \(1/(1024A)\) in total variation
of the ideal finite law. This comparison is between two finite
distributions, not between a rational atomic law and continuous volume.

Take \[
 s=\left\lceil2^{14}A
       \left(1+\left\lceil\log_2(8nu/\delta_{\rm met})\right\rceil\right)
       \right\rceil.
 \tag{43.24}
\] For a rational feasible \(y\), write
\(Q(y)=[\bar f_i(y)f_l(y)]_{i,l}\), an exact matrix over \(K\). At most
\(2sd_{\rm cell}\) volume calls occur. Give each its conditional failure
budget \(\delta_{\rm met}/(16s\max(1,d_{\rm cell}))\). The total
coupling failure is at most \(\delta_{\rm met}/8\). The pointwise bound
\(Q(y)\preceq AH_\sigma\), (43.22), and matrix Chernoff give,
simultaneously at every embedding, \[
 \tfrac34H_\sigma\preceq\sigma(\widehat H)
                    \preceq\tfrac54H_\sigma,
 \qquad
 \widehat H=\frac1s\sum_{j=1}^s
                [\bar f_i(y_j)f_l(y_j)]_{i,l},
 \tag{43.25}
\] outside total failure below \(\delta_{\rm met}\). Every \(y_j\) is a
feasible rational point. Hence the exact field matrix
\(H_+=\tfrac43\widehat H\) satisfies \[
          H_\sigma\preceq\sigma(H_+)\preceq\tfrac53H_\sigma.
 \tag{43.26}
\] Its positivity is checked exactly. That check does not certify the
comparison (43.26); the latter retains its explicitly allocated
probability.

The imported classical primitives are exact rational convex quadratic
programming, relative convex-volume approximation with finite
weak-membership arithmetic, and matrix Chernoff concentration. Their
exact interfaces, primary references and all adaptive budgets are
recorded in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FINITE_VOLUME_SAMPLING_AND_COMPATIBLE_POLYNOMIAL_GRAMS_ON_ORIGINAL_CAPS.md}{finite-volume
companion}. This construction samples the continuous reference body
through finite cells; it samples no physical lattice word.

\section{7. Canonical equations and complete original-word
recovery}\label{canonical-equations-and-complete-original-word-recovery}

Use (43.20) with \(A_{\rm box}\), or (43.26) with \(A_{\rm vol}\), on
the actual lattice (43.19). The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{canonical-filtration
algorithm} computes the complete prefix with squared constituent slopes
strictly below \(1/A\).

Every polynomial in that prefix vanishes on every actual word of \(V\)
in the reference region, on the metric-confidence event. For a first
semistable term of squared scale \(\lambda<1/A\), suppose evaluation at
a protected word is nonzero. Quotient by its saturated kernel.
Semistability bounds the rank-one quotient scale above by \(\lambda\);
the point inequality bounds the nonzero integral image ideal's scale by
\(A\lambda<1\). An integral ideal contained in \(R\) has scale at least
one, a contradiction. Evaluation descends to the orthogonal quotient
without increasing its norm, so the same argument applies successively
to the entire prefix.

For the univariate span \(1,X,\ldots,X^T\), choose any nonzero lifted
polynomial in a nonzero prefix. Classical number-field factorization
lists all its \(K\)-roots, at most \(T\). Check each against \(V\),
(43.12), \(q_F\le U\) when imposed, and any other written original
filters. Discard zero, return \(Fu\), and compare original norms.

On an occupied branch the polynomial cannot be a nonzero constant. On an
empty branch a constant simply returns no roots. All returned candidates
are genuine source words, even on a failed metric-confidence event.
Correct minimum recovery follows when at least one first-bearing branch
has a nonzero prefix and all allocated confidence events hold. If only a
general multivariate span is supplied, its finite original-word recovery
algorithm must be separately specified and charged.

\section{8. The separate exact-grade sphere
comparison}\label{the-separate-exact-grade-sphere-comparison}

The volume construction allows arbitrary mixed degrees. A different,
sometimes sharper comparison applies on a prescribed original sphere
\(q_F=B>0\), with Gaussian-induced angular measure on a linear cap.

For a homogeneous polynomial of degree \(T\), \[
 A_{\rm sph}=\frac{n}{n+2T}\binom{n+T}{T}^{\!2}
 \tag{43.27}
\] is a point factor independent of angular cap height. For a cap
contained in a hemisphere, its radial cone intersected with the ball is
convex, and homogeneous radial integration contributes precisely
\(n/(n+2T)\) to (43.17). For a larger cap, antipodal symmetry and the
full-sphere reproducing dimension give the same bound. The constant case
is exact.

A bank with degrees of one parity has the same sphere values as its
homogeneous lift \[
 \widetilde f=\sum_{j\equiv T\ (2)}
                    (q_F/B)^{(T-j)/2}f_j.
 \tag{43.28}
\] Its original sphere Gram and integral evaluations are unchanged. For
mixed parity, replace the metric by the sum of the separate even and odd
Grams and use \(2\max(A_{\rm sph,e},A_{\rm sph,o})\). This split metric
has its own determinant; cancellation in the original mixed metric may
make the two very different.

This sphere branch uses the already acquired sphere-identity quotient
and coefficient-image lattice of the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ISOLATED_SPHERICAL_CAP_COMPATIBLE_GRAM.md}{compatible
spherical-cap construction}. This inherited arithmetic interface retains
its \(n\ge4\) hypothesis; the geometric point factor itself holds for
\(n\ge2\). Its selected finite-counter moment interface gives a
compatible upper form within factor \(3/2\). It is not identified with
the global formal module (43.19). The degree, selected rank, moment
counters and prescribed-grade coverage remain charged as in the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/CONVEX_BODY_POINT_FACTORS_AND_COMPATIBLE_HOMOGENEOUS_CAP_GRAMS.md}{homogeneous-cap
companion}.

\section{9. Costs, implementation boundary and final
scope}\label{costs-implementation-boundary-and-final-scope}

Let \(\beta\) include the original source, frame, actual basis,
polynomial expansion, energy and interval data, and all supplied
parameters. Exact expansion, simplex acquisition, rectangle moments and
the finite volume construction cost \[
 (n+T+u)^{O(T+1)}
             \operatorname{poly}(\beta,\log(1/\delta_{\rm met})).
 \tag{43.29}
\] The volume algorithm has polynomial numerical dependence on the
inverse relative accuracy in (43.23), hence on \(A d_{\rm cell}\). That
factor is retained in (43.29), not replaced by its logarithm. Thin boxes
and energy slacks enter the number of precision bits; there is no loop
of numerical length \(1/r\) or \(1/\Delta\).

The coefficient module has native rank \(u\). Its generic
canonical-filtration clock is \[
 \exp\!\bigl(O(u^4\log^2(2n)+u^8)\bigr)
                      \operatorname{poly}(\text{acquired height}).
 \tag{43.30}
\] Fixed \(T,u\) therefore give strict quasipolynomial total work. If
\(T=O(\log n)\), the classical acquisition remains strict
quasipolynomial, but the univariate rank \(u=T+1\) still pays (43.30).

The frame and short-dual preparation use the developed quantum
algorithms of Chapters 31, 35 and 42. The additional integer isolation,
chamber enumeration, normal forms, rectangle moments, convex quadratic
programming, volume sampling and factorization are classical.
Canonical-prefix extraction is a second quantum stage with the explicit
rank cost (43.30). These are repeated, separately budgeted invocations,
not one quantum call. A supplied verified frame and short dual word
remove the first preparation calls, not this later prefix cost.

All bank members and all false root branches are charged. An adaptive
bounded portfolio allocates one global error budget across frame
acquisition, metric estimation and filtration calls. Coherent
compilation under
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/COHERENT_EQUATION_ACQUISITION_AND_FINITE_ORIGINAL_WORD_READOUT.md}{Chapter
32} requires its separate finite-output and error contracts; no new
coherent volume-sampler claim is needed here.

The resulting theorem acquires a geometrically isolated region, a
continuous cap-sensitive metric, an actual global integral coefficient
module, and a complete univariate terminal. It leaves one concrete
requirement: a first-bearing branch must yield a nonzero strict prefix.
No finite-shell evaluation lattice, occupied branch, or protecting
tensor metric is supplied implicitly.

\section{10. Extensions: fixed-rank chambers and scalar
packing}\label{extensions-fixed-rank-chambers-and-scalar-packing}

The unary development above separates the geometric and arithmetic
ideas. Two extensions now remove its rank restriction in different
places. First, a matrix perturbation isolates a complete original word
at every fixed native rank. Second, injective scalar packing gives the
same coefficient-module and root-recovery construction for every
ordinary rational lattice. The latter extension needs no mark on the
source; it constructs a mark on the polynomial coefficient lattice.

\subsection{10.1. A singleton chamber at every fixed native
rank}\label{a-singleton-chamber-at-every-fixed-native-rank}

Let the source have native rank \(r\) over \(K\), and write \(d=rn\).
Chapter 42 gives an actual frame \(F_0:R^r\to L\) for which \[
 V_0=F_0^{-1}L\supseteq R^r,\qquad
 Q_0=[V_0:R^r]^{1/d}=n^{O_r(1)},\qquad
 \|F_0^{-1}x\|_0^2\le\tfrac14
 \quad(x\text{ an original first}).                  \tag{43.31}
\] Choose an integer \(Q_0\le P_0\le2Q_0\). The actual coefficient dual
\(V_0^*\subseteq R^r\) has covolume \(Q_0^d\). Every sublattice of it
has an integral positive Gram, so its covolume is at least one. Its
first canonical length scale is therefore at least one, and monotonicity
gives the same lower bound for every constituent. Their product, counted
with ordinary-rank multiplicity, is \(Q_0^d\). A nonzero constituent has
ordinary rank at least \(n\); consequently the last length scale
satisfies \[
                   \eta_{\det}(V_0^*)\le Q_0^r.        \tag{43.32}
\] Chapter 35, Section 8, can thus be called at the explicit rational
parameter \(P_0^r\). It returns and verifies \(r\) vectors
\(v_1,\ldots,v_r\in V_0^*\), independent over \(K\), with
\(\|v_j\|_0\le H:=2000dP_0^r\), or reports a failure under its bounded
confidence contract. The calls have native rank at most \(r+1\). This is
a last-scale acquisition, not an assumption that a short ordinary basis
has been supplied.

The \(d\) readings \[
 \ell_{j,i}(z)=\langle z,\zeta^iv_j\rangle_0
 =\operatorname{coeff}_0\!\left(
          \sum_{l=1}^r z_l\bar v_{j,l}\zeta^{-i}\right)
 \quad(1\le j\le r,\ 0\le i<n)                         \tag{43.33}
\] are integral and jointly injective. On the unknown first set their
absolute values are at most \(B=\lceil H/2\rceil\). Apply the already
proved isolation lemma with these \(d\) readings, \(\Delta=32\), and
\(R_0=2^{16}dB\). For independent symmetric integer weights \(a_{j,i}\),
set \[
 g_l=\sum_{j,i}a_{j,i}\bar v_{j,l}\zeta^{-i},\qquad
 L_0=256r^2nR_0H.
\] Every coefficient of \(g\) has variance at most \(rR_0^2H^2\), so
\(\mathbb E\|g\|_1\le rnR_0\sqrt rH\). The exact test \(\|g\|_1\le L_0\)
fails with probability at most \(1/256\). Bounded weight sampling and
isolation each lose at most \(1/512\), exactly as in Section 2.

Fix the least power of two \(M\ge16L_0^2\) before drawing the weights.
Put \[
 B_g=e_1g,\qquad A=MI_r+B_g,\qquad F=F_0A,
 \qquad V=A^{-1}V_0.                                  \tag{43.34}
\] Coefficient convolution and each embedding have operator norm at most
\(\|g\|_1\). On an accepted row, \(A\) is invertible, its singular
values lie between \(M-L_0\) and \(M+L_0\), and \(R^r\subseteq V\).
Hence the new geometric-mean index lies between \((M-L_0)Q_0\) and
\((M+L_0)Q_0\). The exact inverse and original form \(q_L(Fu)\) are
retained.

The matrix need not be symmetric. The exact identity \[
 M^2A^{-1}=MI_r-B_g+B_g^2A^{-1}                        \tag{43.35}
\] shows that its first constant coefficient equals the score with fixed
bias \(M\operatorname{coeff}_0(z_1)\), up to error at most
\(L_0^2/[2(M-L_0)]\le1/16\). Thus a unique complete original word
maximizes that coefficient, with gap greater than \(31/M^2\). All
transformed firsts have norm at most \(1/M\). Root invariance identifies
this maximum \(t\) with the largest absolute coefficient in the first
track, and comparison with the distinct negative word gives \[
           \frac{31}{2M^2}<t\le\frac1M,
           \qquad \frac{31}{M^2}>8t^2.                 \tag{43.36}
\] This argument remains valid when first-track projection has a kernel:
injectivity was supplied by all the readings in (43.33).

Use the half-integer choice of Section 3 on the first track alone. The
bank \(c=j-\tfrac12\), \(1\le j\le\lceil M^2\rceil\), contains a chamber
in which \(cu_1\) is centered and \((c+1)u_1\) has carry exactly \(1\).
Give the other tracks the closed coefficient bounds \([-1/M,1/M]\),
which retain all firsts. The unique score distinguishes complete words,
so only one original first lies in this chamber. Closing its reference
box is harmless; the final decoder applies the exact half-open carry
test. Conditional on verified preparation, the three formation losses
sum to at most \(1/128\); repetitions and preparation failures have
separate budgets. At fixed \(r\), all these constants and the complete
chamber bank are polynomial numerical, with fixed polynomial dependence
on original binary height. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SINGLETON_CARRY_CHAMBERS_AT_EVERY_FIXED_NATIVE_RANK.md}{fixed-rank
formation proof} gives the full contract.

\subsection{10.2. Pack the source additively, mark the
coefficients}\label{pack-the-source-additively-mark-the-coefficients}

Now let \(L=B\mathbb Z^d\subseteq\mathbb Q^d\), \(d\ge2\), be any
ordinary rational lattice with its unchanged positive rational form
\(q\). Choose the least power of two \(N\ge d\), set
\(K'=\mathbb Q(\eta)\), \(\eta=\zeta_{2N}\), and \(R'=\mathbb Z[\eta]\).
The map \[
 Y(x)=\sum_{i=0}^{d-1}\eta^i x_i,
 \qquad V=Y(L),\quad W=Y(\mathbb Q^d),\quad d\le N<2d
                                                               \tag{43.37}
\] is rationally injective, with an exact coefficient inverse on \(W\).
The objective remains \(q\) on the physical \(d\) coordinates. The
source \(V\) need not be an \(R'\)-module, and is never enlarged to its
ideal span.

For a marked source of rank \(r\) over \(K\), a particularly transparent
packing uses the least power of two \(M\ge r\), \(N=Mn\),
\(\eta^M=\zeta_{2n}\), and \[
 Y(x_0,\ldots,x_{r-1})=\sum_{j<r}\eta^j x_j.
                                                               \tag{43.38}
\] The physical coefficients occupy the distinct powers \(\eta^{j+Mi}\),
\(j<r,i<n\), below \(N\). Thus the inverse is literal coefficient
extraction. An exact \(K\)-chart is obtained by rational elimination on
independent scalar orbits; a compact frame, if used, is separately paid.
For fixed \(r\), \(M<2r\) is fixed. No source mark is needed for
(43.37); the ordinary rank-one case is handled directly by its two
signed basis vectors.

For numerical degree \(T\), the formal polynomials \(1,Y,\ldots,Y^T\)
are independent over \(K'\): restriction to any rational line on which
\(Y\ne0\) gives independent powers of one variable. This holds at every
embedding. The actual coefficient module is \[
 \Lambda_T=\{a\in(K')^{T+1}:P_a(v)\in R'
                  \text{ for every }v\in V\},\qquad
 P_a(X)=\sum_{j=0}^T a_jX^j.                            \tag{43.39}
\] Multiplying all coefficients by an element of \(R'\) preserves output
integrality. Thus \(\Lambda_T\) is an \(R'\)-module even though \(V\) is
not. If an integer \(D_0\) clears the denominators of an actual ordinary
basis of \(V\), it contains \(\bigoplus_{j=0}^TD_0^jR'\). Conversely
evaluation at \(0,v,2v,\ldots,Tv\), for any nonzero basis word \(v\),
embeds it in the inverse image of \((R')^{T+1}\) under an invertible
Vandermonde matrix. It is therefore a full lattice of native rank
\(u=T+1\).

Apply the Newton proof of Section 5 to the actual \(d\)-element ordinary
basis of the additive source. The \(\binom{d+T}{T}\) simplex evaluations
are necessary and sufficient for global integrality, and the same
rational congruences and HNF acquire the full module, its scalar action
by \(\eta\), and polynomial lifts. Source stability under \(R'\) has not
entered this construction.

\subsection{10.3. Original-cap metric, complete roots and separated
costs}\label{original-cap-metric-complete-roots-and-separated-costs}

Supply a rational box in the physical \(d\) coordinates and a rational
energy bound \(U\); use its intersection \(C\) with \(q\le U\). Empty
and singleton bodies have the exact handling of Section 6, with zero
explicitly discarded as an SVP candidate. On a body with interior, the
point factor is \[
 A=\binom{d+T}{T}^{\!2},
 \qquad |\sigma(P(Y(x)))|^2
       \le A\,\mathbb E_C|\sigma(P(Y))|^2.              \tag{43.40}
\] Its dimension is \(d\), not the larger field degree \(N\). The
finite-volume proof applies unchanged to the physical polynomials,
except that its all-place union now has \(N\) embeddings. In (43.24)
replace \(n\) by \(N\) and use \(u=T+1\); the cell depth uses \(d\)
physical coordinates. Exact samples give one \(K'\)-Hermitian matrix
with the same simultaneous \(H_C\preceq H_+\preceq(5/3)H_C\) confidence
contract. Rectangle moments instead give an exact compatible metric and
the corresponding physical-dimension rectangle factor.

On \(\Lambda_T\), multiplication by \(\eta\) is integral and isometric
in the normalized trace metric. This supplies the marked input for
canonical filtration. If one uses the maximal-real-subfield interface,
the native rank is \(2u\); uniqueness makes its canonical terms stable
under \(\eta\), recovering \(K'\)-linear terms. Evaluation at a fixed
source word is an \(R'\)-linear map on coefficients into \(R'\). The
argument of Section 7 therefore makes the entire strict prefix below
\(1/A\) vanish on \(L\cap C\), although multiplication of that source
word by \(\eta\) need not preserve \(L\).

A nonzero prefix polynomial has at most \(T\) field roots. Classical
factorization lists them all. For each root \(z\), solve \(Y(x)=z\),
reject \(z\notin W\), test \(B^{-1}x\in\mathbb Z^d\), and apply the
original body, half-open chamber and nonzero tests. Compute the original
\(q(x)\). Every nonzero actual word satisfying the final filters in the
protected body is recovered on the declared correctness events; all
other roots have a paid exact rejection. This is the complete scalar
terminal of the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SCALAR_PACKING_ORIGINAL_CAP_GRAMS_AND_FIXED_RANK_WORD_READOUT.md}{packing
companion}.

Keep the physical dimension \(d\), field degree \(N\), and coefficient
native rank \(u=T+1\) distinct. With all supplied chart, metric, body
and parameter heights in \(\beta\), the classical bound and the separate
filtration bound are \[
 (d+N+T+1)^{O(T+1)}
       \operatorname{poly}(\beta,\log(1/\delta_{\rm met})),
 \qquad
 \exp\!\bigl(O(u^4\log^2(2N)+u^8)\bigr)
       \operatorname{poly}(\text{acquired height},
                          \log(1/\delta_{\rm fil})).     \tag{43.41}
\] For fixed \(T\) and \(N<2d\), these give strict quasipolynomial cost
in \(d\), with fixed polynomial dependence on original bit height. The
fixed-native-rank specialization has \(d=rn\), \(N=O_r(n)\). Growing
\(T\) retains the displayed rank cost. All bodies and preparation,
volume and filtration failures share a declared global budget.

Injectivity also gives a useful necessary condition: a passing
degree-\(T\) scalar polynomial forces \(|L\cap C|\le T\), including zero
if present. A root-invariant marked cap containing a nonzero word
contains its \(2n\) rotations, so a chamber or other restriction is
essential for low degree. The fixed-rank singleton bank isolates one
first at its actual minimum grade; it neither supplies that grade nor
bounds the count in an arbitrary larger incumbent cap. In every
extension, \(U\) is supplied and the nonzero strict-prefix condition
remains a measured requirement.

\chapter{44. From an original cap to an equation: ellipse metrics and
exact energy
search}\label{from-an-original-cap-to-an-equation-ellipse-metrics-and-exact-energy-search}

Working Chapter 44, 11 December 2026.

A small continuous region can make a polynomial inexpensive without
revealing any of its lattice points. The purpose of this chapter is to
turn that observation into an exact algorithmic test. We enclose the
complex projections of an original energy cap by ellipses, build one
compatible number-field metric on polynomials, and compute its
determinant on the actual integer-valued coefficient lattice. A strict
determinant inequality forces an equation. Classical factorization then
recovers every original word protected by that equation.

The energy of an original minimum need not be supplied. A conservative
implementation of the ellipse test is monotone in the original energy.
Binary search on the exact rational grade lattice finds the largest
passing cap with polynomially many bit operations and at most one final
canonical-filtration call per chamber. Independently chosen local
orientations are assembled into one field element; their determinant
pays a product of radii rather than their largest radius.

The passing inequality is a measured condition on the acquired cap. The
chapter proves its construction, exact search and complete recovery
algorithm, including every failed branch. It does not show that a
first-bearing chamber passes on every input. The singleton chambers of
Chapter 43 supply a possible family of original regions; geometric
isolation alone supplies no determinant estimate.

\section{1. The source, its original energy, and the
theorem}\label{the-source-its-original-energy-and-the-theorem}

We begin with a unary source, so that the arithmetic determinant has a
particularly explicit form. Let \[
 K=\mathbb Q(\zeta_{2n}),\quad R=\mathbb Z[\zeta_{2n}],
 \quad n\ge2\text{ dyadic},\qquad
 q_0(x)=\operatorname{Tr}_{K/\mathbb Q}(x\bar x)/n.
 \tag{44.1}
\] The coefficient power basis of \(R\) is orthonormal for \(q_0\). Let
\(V\) be an actual fractional \(R\)-ideal, supplied by an ordinary
rational basis. Its squared normalized determinant is \[
             g(V)=\operatorname{covol}(V)^{2/n}
                  =\mathrm N(V)^{2/n}.                  \tag{44.2}
\] The fractional ideal norm \(\mathrm N(V)>0\) is an exact rational
number.

Keep the original positive rational objective \(q(x)=x^{\mathsf T}Gx\)
in these coordinates. If \(V=F^{-1}I\) is a frame chart, this means
exactly \(q(x)=q_I(Fx)\), with its retained word inverse. The
coefficient norm in (44.1) is used to normalize determinants; it does
not replace \(q\).

Supply a positive-sided rational box \(B\). Let \(p\) be the exact
minimizer of \(q\) on \(B\), acquired by rational convex quadratic
programming, and put \[
                 C_U=B\cap\{x:q(x)\le U\}.              \tag{44.3}
\] At \(U<q(p)\) the body is empty. At equality it is the singleton
\(\{p\}\), which is tested directly for actual source membership and all
original conditions; zero is discarded for SVP. At \(U>q(p)\) it has
interior. Half-open chamber conditions remain exact final filters; using
a closed reference box safely includes boundary words.

\textbf{Cap-to-equation theorem.} Fix a numerical degree \(T\ge1\) and
write \(u=T+1\). From the source, box, original metric and written
approximation parameters, one can acquire a full native-rank-\(u\)
coefficient module and a compatible ellipse metric. An exact rational
determinant test forces a nonzero canonical prefix whose polynomials
vanish on every original word in the tested cap. A finite classical root
algorithm recovers every nonzero such word satisfying the final filters.
The conservative local-product version of the test is monotone in \(U\);
from any genuine nonzero incumbent it finds its largest passing original
grade in polynomial bit time. If one member of a paid chamber bank
passes at an original first, processing the bank returns an original
first.

For a general ordinary rational lattice the same statement holds after
injective scalar packing, proved in Section 8. The physical dimension,
field degree and coefficient native rank are then different parameters.
No mark on that original source is required.

\section{2. The actual integer-valued coefficient
lattice}\label{the-actual-integer-valued-coefficient-lattice}

The polynomial module is \[
 \Lambda_T=\{P\in K[X]:\deg P\le T,\ P(V)\subseteq R\}.
 \tag{44.4}
\] It is integral on the whole source, not merely on an unknown finite
shell. It contains the raw direct sum \[
 \Lambda_{\rm raw}=\bigoplus_{j=0}^T V^{-j}X^j.
 \tag{44.5}
\] The complete module and its index over (44.5) are acquired by the
developed native-variable q-ordering algorithm. The following
specialization explains both the arithmetic gain and its cost.

In a discrete valuation ring with uniformizer \(\varpi\) and residue
size \(q\), choose \(q\) residue lifts. Construct \(a_j\) from the
base-\(q\) digits of \(j\), replacing powers of \(q\) by powers of
\(\varpi\). Among the first \(j\) nodes every residue class modulo
\(\varpi^h\) occurs at least \(\lfloor j/q^h\rfloor\) times, and the
class of \(a_j\) occurs exactly that often. Therefore \[
 w_q(j)=\sum_{h\ge1}\lfloor j/q^h\rfloor,
 \qquad
 v_\varpi\!\left(\prod_{i<j}(a_j-a_i)\right)=w_q(j).
 \tag{44.6}
\] The Newton polynomial with numerator \(\prod_{i<j}(X-a_i)\) divided
by that denominator is integer-valued. Successive evaluation at the
nodes makes its basis triangular with unit diagonal and proves that
these polynomials give the full local module. Rescaling by a local
generator of \(V\) introduces the factors \(V^{-j}\) already present in
(44.5), without changing the extra index.

Consequently the exact additive index is \[
 J=[\Lambda_T:\Lambda_{\rm raw}]
   =\prod_{\mathfrak p}\mathrm N(\mathfrak p)^{
                 \sum_{j=0}^T w_{\mathrm N(\mathfrak p)}(j)}.
 \tag{44.7}
\] It depends on the field and degree, not on the source ideal. Only
residue norms at most \(T\) contribute. This arithmetic factor is
useful, but it is not additional information about the unknown first
shell.

For \(T\le2n\), every odd residue norm is at least \(2n+1\), since it is
congruent to one modulo \(2n\). The unique dyadic prime
\(\pi=1-\zeta_{2n}\) has norm two. In this range \[
                    J=2^{\sum_{j=0}^T w_2(j)}.           \tag{44.8}
\] Choose an actual ideal-basis word \(v_0\in V\) attaining the least
dyadic valuation of \(V\); exact valuation checks on the basis suffice.
Let \(a_j\) use binary digits and powers of \(\pi\), and put
\(N_j(X)=\prod_{i<j}(X-v_0a_i)\). Then the full global module is the
ideal-weighted triangular sum \[
          \Lambda_T=\bigoplus_{j=0}^T
                       \pi^{-w_2(j)}V^{-j}N_j(X).        \tag{44.9}
\] At \(\pi\) this is the local Newton basis. At every odd prime the
triangular change from monomials has the appropriate powers of \(V\) and
unit diagonal; no factorial denominator contributes there. These local
equalities prove (44.9) globally, including nonprincipal \(V\).

For general numerical \(T\), enumerate rational primes at most \(T\),
factor the known cyclotomic polynomial over their finite fields, and
retain the necessary residue primes and local Newton conditions. Actual
source words attaining local valuations provide the nodes. Integer HNF
combines the conditions at depth at most \(T+1\). The published
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/Q_ORDERING_JOINT_E_VALUE_MODULES.md}{q-ordering
acquisition} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/DIVIDED_POWER_Q_ORDERING_VALUE_ACQUISITION.md}{divided-power
implementation} prove polynomial cost in \(n,T\) and original written
height. No large input ideal norm or evaluation determinant is factored.

\section{3. Chebyshev polynomials give one compatible
metric}\label{chebyshev-polynomials-give-one-compatible-metric}

For rational \(\rho>1\), let \(E_\rho\) be the filled ellipse with
semiaxes \[
                L_\rho=\rho+\rho^{-1},\qquad
                S_\rho=\rho-\rho^{-1}.                  \tag{44.10}
\] Suppose the original cap has a certified enclosure \[
        \sigma(C_U)\subseteq\sigma(z)+\sigma(b)E_\rho
        \quad\text{at every complex place},\quad b\ne0.
 \tag{44.11}
\] The center and scale are field elements. Sections 5 and 6 acquire
them from the written source; they do not name an occupied point.

Define \(T_0(t)=1\), \(T_1(t)=t\), and
\(T_{j+1}(t)=2tT_j(t)-T_{j-1}(t)\). The recurrence proves \[
 T_j((w+w^{-1})/2)=(w^j+w^{-j})/2.
 \tag{44.12}
\] On the boundary \(w=\rho e^{i\theta}\), and then throughout the
filled ellipse by maximum modulus, \[
 |T_j(v/2)|\le d_j:=(\rho^j+\rho^{-j})/2,
 \qquad d_0=1.                                         \tag{44.13}
\] Set \(P_j(X)=T_j((X-z)/(2b))\). These are a field basis of
degree-at-most-\(T\) polynomials. For \(P=\sum_j a_jP_j\), give the
coefficient vector the metric \[
                  \|P\|_H^2=\sum_{j=0}^T d_j^2|a_j|^2.
 \tag{44.14}
\] The weights are rational; the change of basis has entries in \(K\).
Thus (44.14) is one exactly written positive \(K\)-Hermitian matrix in
monomial coordinates. It is not a collection of unrelated local forms.
Cauchy--Schwarz and (44.11)--(44.13) give \[
       |\sigma(P(x))|^2\le u\|\sigma(P)\|_H^2
            \quad(x\in C_U),\qquad u=T+1.               \tag{44.15}
\] The point factor is independent of the ordinary source dimension.

For \(j\ge1\), the leading coefficient of \(P_j\) is \(1/(2b^j)\). The
determinant of the triangular basis change is therefore
\(2^{-T}b^{-T(T+1)/2}\). At each embedding the monomial metric satisfies
\[
 \det H_\sigma=\prod_{j=1}^T
       |\sigma(b)|^{2j}(\rho^j+\rho^{-j})^2.             \tag{44.16}
\] Write \(\operatorname{GM}\) for geometric mean over all embeddings,
including conjugates, and define \[
 D=\frac{\rho^2\operatorname{GM}|b|^2}{g(V)},\qquad
 K_T(\rho)=\prod_{j=1}^T(1+\rho^{-2j})^{2/u}<4.
 \tag{44.17}
\] The raw ideal powers, (44.16), and the index (44.7) give exactly \[
       g(\Lambda_T,H)=K_T(\rho)D^{T/2}J^{-2/(nu)}.
 \tag{44.18}
\] Translation by \(z\) has not changed the determinant. The formula
includes fractional and nonprincipal ideals and makes no Gram-content
assumption.

\section{4. The strict test and complete original
recovery}\label{the-strict-test-and-complete-original-recovery}

The sufficient inequality is \[
       uK_T(\rho)D^{T/2}J^{-2/(nu)}<1.                  \tag{44.19}
\] In an actual ordinary basis of \(\Lambda_T\), let \(G_{\Lambda,H}\)
be its rational normalized-trace Gram. The same test is the exact
rational comparison \[
                    u^{nu}\det G_{\Lambda,H}<1.         \tag{44.20}
\] Thus no approximate determinant sign is used.

The first squared canonical slope is at most the full squared normalized
determinant. A passing test therefore supplies a nonzero canonical
prefix with all constituent squared slopes strictly below \(1/u\). For
any actual word \(x\in V\cap C_U\), evaluation is an \(R\)-linear map
from \(\Lambda_T\) into \(R\). If it is nonzero on the first semistable
term of squared scale \(\lambda<1/u\), quotient by its saturated kernel.
Semistability bounds the rank-one quotient scale above by \(\lambda\);
(44.15) bounds the nonzero integral image scale by \(u\lambda<1\). A
nonzero integral ideal in \(R\) has scale at least one, a contradiction.
Evaluation vanishes, descends to the orthogonal quotient without
increasing its norm, and the same argument applies to every selected
constituent.

Choose one nonzero lifted polynomial from the prefix. A nonzero constant
gives no candidates. Otherwise classical number-field factorization
lists all its linear \(K\)-roots, at most \(T\). Test each against the
actual source, original energy and half-open chamber; discard zero,
transport through the actual frame if present, and compare the unchanged
original costs. This is complete root recovery, with no root-hit
probability. Every genuine nonzero word satisfying the protected
conditions is returned on the stated correctness events.

A passing degree-\(T\) polynomial can protect at most \(T\) distinct
source words, counting zero if present. That is consistent with an
isolated chamber, but isolation does not imply (44.19). An explicit
geometric sufficient margin is \(D\le1-\eta\): any fixed degree with \[
                     4(T+1)(1-\eta)^{T/2}<1             \tag{44.21}
\] passes even after ignoring \(J\). One may find such a numerical
degree by rational comparisons. Its size is
\(O(\eta^{-1}\log(2/\eta))\); a tiny encoded margin does not make the
resulting degree or native rank free.

\section{5. Finite support queries with exact endpoint
handling}\label{finite-support-queries-with-exact-endpoint-handling}

Use the fixed center \(z=p\) from (44.3). At each complex place, real
and imaginary parts of \(\sigma(x-p)\) are real linear functionals on
the physical coefficients. Their coefficients are algebraic but can be
approximated by rationals with certified uniform error on the written
bounded box. Approximate them once, so the rational forms vanish at
\(p\) exactly, and reuse them at every energy.

For a local accuracy \(\tau>0\), make the uniform coefficient error at
most \(\tau/8\), fix support grid \(h_s=\tau/4\), and choose an integer
\(J_s\) with \(|\widetilde\ell|<J_sh_s\) on the box for each signed
rational functional. For a signed rational functional
\(\widetilde\ell\), decide \[
 \exists x\in B:\quad\widetilde\ell(x)\ge jh_s,
                         \quad q(x)\le U               \tag{44.22}
\] by linear feasibility followed by exact rational convex QP.
Lower-dimensional halfspace intersections and equality are included.
Integer bisection finds the largest feasible \(j\); use
\((j+1)h_s+\tau/8\) as an upper bound. The extra grid step at exact
equality is deliberate. Maximizing the two signs gives safe absolute
supports \(A_\sigma(U),B_\sigma(U)\), each nondecreasing in \(U\), with
excess at most \(\tau/2\).

The simplest factory tries orientations \(e=1,i\) globally. For one
orientation a common rational radius bounds \[
       \max_\sigma\left(
             A_\sigma(U)^2/L_\rho^2+
             B_\sigma(U)^2/S_\rho^2\right).
 \tag{44.23}
\] Round its square root upward on a fixed positive rational grid. The
resulting radius is positive and nondecreasing. All support and radius
bisections use polynomially many steps in the written bits, not a
numerical scan through a narrow width or a large denominator. The next
construction improves the maximum in (44.23) to a product and allows
different local orientations.

\section{6. Independent local choices, one field
element}\label{independent-local-choices-one-field-element}

At each representative complex place fix support accuracy
\(\tau_\sigma\) and radius grid \(h_\sigma>0\) before the energy search.
Use equal radii and conjugate orientations at conjugate places. Define
\[
 R_{\sigma,0}=A_\sigma^2/L_\rho^2+B_\sigma^2/S_\rho^2,
 \qquad
 R_{\sigma,1}=B_\sigma^2/L_\rho^2+A_\sigma^2/S_\rho^2.
 \tag{44.24}
\] Choose orientation \(e_\sigma=1\) or \(i\) by their minimum, with a
fixed tie rule, and set \[
 r_\sigma(U)=h_\sigma\left[
       1+\left\lfloor\sqrt{\min(R_{\sigma,0},R_{\sigma,1})}/h_\sigma
                    \right\rfloor\right].              \tag{44.25}
\] The square-root floor is computed by integer squared comparisons.
Both entries of the minimum are nondecreasing, so \(r_\sigma\) is
nondecreasing even when the selected orientation changes. Each local
ellipse \(e_\sigma r_\sigma E_\rho\) contains the entire local cap
projection. We are not selecting different unknown words at different
places.

If \(r_\sigma^*\) is the same rectangle radius from exact supports,
elementary Lipschitz control gives \[
 r_\sigma\le r_\sigma^*+\tau_\sigma/S_\rho+h_\sigma.
 \tag{44.26}
\] Thus local grids may be chosen relative to highly unequal known
scales, paying their logarithmic bit lengths.

The independently chosen ellipses must now be represented by one field
parameter. Fix rational \(0<\theta\le1/4\), put
\(\kappa=L_\rho/S_\rho\), and set \[
 \epsilon=\theta/(4\kappa),\qquad
 b_\sigma^*=(1+\theta)e_\sigma r_\sigma.
 \tag{44.27}
\] The conjugate-symmetric target array is an element of
\(K\otimes_{\mathbb Q}\mathbb R\). For embeddings
\(\sigma_k(\zeta)=\zeta^{2k+1}\), its inverse Fourier coefficients are
real: \[
 t_j=\frac1n\sum_{k=0}^{n-1}
                  b_k^*\zeta^{-(2k+1)j},\quad0\le j<n.
 \tag{44.28}
\] Approximate each \(t_j\) by a rational coefficient with error at most
\(\epsilon(1+\theta)r_{\min}/(2n)\). Their field sum \(b\in K\) then
satisfies \[
              |\sigma(b)-b_\sigma^*|
                       \le\epsilon|b_\sigma^*|.         \tag{44.29}
\] This uses independent certified trigonometric intervals and rational
rounding, not a field containing all local radicals. The precision
depends polynomially on the input heights and
\(\log(r_{\max}/r_{\min})\); fixed \(h_\sigma\) supply a positive lower
bound and the box supplies an upper bound. Only \(O(n)\) orientation
decisions and \(O(n^2)\) Fourier terms are used, not an exponential
orientation bank.

Containment survives the interpolation. In the ellipse norm with
diagonal matrix \(\operatorname{diag}(L_\rho,S_\rho)\), multiplication
by a complex scalar \(a\) has operator norm at most \(\kappa|a|\). Write
\(\sigma(b)=(1+\theta)e_\sigma r_\sigma(1+\delta_\sigma)\),
\(|\delta_\sigma|\le\epsilon\). The inverse normalization has
ellipse-norm bound \[
 \frac{1+\kappa\epsilon/(1-\epsilon)}{1+\theta}
      \le\frac{1+\theta/2}{1+\theta}<1.
 \tag{44.30}
\] Hence (44.11) holds for this one field element. Also \[
             |\sigma(b)|\le c r_\sigma,
             \qquad c=1+2\theta.                       \tag{44.31}
\] All embeddings are nonzero. The parameter need not be integral or a
unit; it belongs to the coefficient metric, not to a claimed lattice
automorphism.

\section{7. Product determinants and the exact energy
search}\label{product-determinants-and-the-exact-energy-search}

Let \(K_\Lambda>0\) be the rational determinant of the actual trace Gram
on \(\Lambda_T\) at the fixed center and scale \(b=1\). Formula (44.16)
implies \[
 \det G_{\Lambda,H_b}
     =K_\Lambda|\mathrm N_{K/\mathbb Q}(b)|^{T(T+1)}.
 \tag{44.32}
\] Define the rational product \(\Pi(U)=\prod_\sigma r_\sigma(U)\),
counting both conjugates. The conservative test is \[
       u^{nu}K_\Lambda[c^n\Pi(U)]^{T(T+1)}<1.
 \tag{44.33}
\] It implies the actual test (44.20). Every quantity in it is rational.
Its left side is nondecreasing in \(U\), since every \(r_\sigma\) is
nondecreasing. The interpolated field element and its exact norm need
not be monotone; the search uses (44.33), and constructs \(b\) only at
the final energy.

Acquire a positive integer \(D_q\) clearing the denominators of the
original Gram in an actual ordinary \(\mathbb Z\)-basis of \(V\). Thus
if that basis matrix is \(B_V\) in the ambient power coordinates, clear
\(B_V^{\mathsf T}GB_V\), not merely \(G\). Then \[
 q(V)\subseteq D_q^{-1}\mathbb Z.
 \tag{44.34}
\] Choose a genuine nonzero incumbent of original norm \(M\); an
original basis word suffices. The integer \(K_{\max}=D_qM\) has
polynomial binary length. Declare empty and tangent bodies passing,
handling the tangent point directly at the terminal. This preserves the
initial-interval property of the passing predicate on
\(0\le k\le K_{\max}\).

The entire search can be stated as follows.

\begin{verbatim}
Acquire the actual coefficient module and its determinant K_Lambda.
Fix p, degree, ellipse shape, support grids, radius grids and padding.
Compute D_q and the original incumbent bound K_max.
Define Pass(k):
    U := k/D_q.
    If U <= q(p), return true.
    Acquire monotone local supports and rounded local radii at U.
    Return the exact rational comparison (44.33).
If Pass(K_max), set k_* := K_max.
Otherwise binary-search the last true integer between 0 and K_max.
At U_* := k_*/D_q:
    discard an empty body;
    test a tangent singleton directly, discarding zero;
    otherwise interpolate b, form its actual metric,
        acquire the strict canonical prefix and factor one equation.
Test every root in the actual original source and all original filters.
\end{verbatim}

There are \(O(\log(K_{\max}+1))\) predicate calls, regardless of the
numerical grade range. There is at most one final metric/prefix call per
chamber. If the rounded conservative predicate passes at an original
first's grade \(\mu\), then \(D_q\mu\) is a searched integer and
\(U_*\ge\mu\). The complete root list therefore contains that first.
Processing a paid chamber bank and comparing genuine original costs
gives exact minimum recovery under this same first-bearing passing
premise. Within any chamber that returns a candidate, the least returned
norm is its true chamber minimum: a smaller word would lie in the same
final cap and would also be returned.

This search concerns a fixed-center conservative ellipse determinant. It
is not a claim that normalized continuous-volume Grams are monotone, or
that an arbitrary adaptively chosen field metric can be searched in the
same way.

\section{8. Arbitrary ordinary sources by scalar
packing}\label{arbitrary-ordinary-sources-by-scalar-packing}

Let now \(L=B_L\mathbb Z^d\subseteq\mathbb Q^d\), \(d\ge2\), be any
ordinary rational lattice, with its original positive rational form. The
ordinary rank-one case is handled directly by its two signed basis
vectors. Choose a dyadic field \(K'=\mathbb Q(\eta)\) of degree
\(d\le N<2d\), and define \[
             Y(x)=\sum_{i=0}^{d-1}\eta^i x_i.
 \tag{44.35}
\] It is injective over \(\mathbb Q\), with an exact rational inverse on
its image. For a marked rank-\(r\) source over the degree-\(n\) field,
choose the least power of two \(m\ge r\), set \(N=mn\),
\(\eta^m=\zeta_{2n}\), and pack
\(Y(x_0,\ldots,x_{r-1})=\sum_{j<r}\eta^jx_j\). Its occupied coefficient
positions \(j+mi\) are distinct. The original objective is unchanged in
either case.

The image \(Y(L)\) need not be an \(R'=\mathbb Z[\eta]\)-ideal. Do not
enlarge it to one. Instead acquire \[
 \Lambda=\{P\in K'[X]:\deg P\le T,
                         P(Y(L))\subseteq R'\}.          \tag{44.36}
\] This is an \(R'\)-module because multiplication of the coefficients
preserves output integrality. Denominator clearing gives a full
sublattice and a Vandermonde evaluation gives discreteness. The scalar
powers are formally independent: restricting the physical variables to a
rational line with nonzero \(Y\) proves independence at every embedding.

For an actual ordinary source basis \(b_1,\ldots,b_d\), multivariate
Newton differences show that integrality is equivalent to the
\(\binom{d+T}{T}\) conditions at \(Y(\sum_i\alpha_i b_i)\),
\(\alpha_i\ge0\), \(|\alpha|\le T\). Rational congruences and HNF
acquire the whole module and its integral \(\eta\)-action. The unary
ideal formula (44.7) is not asserted for this additive source; its
actual determinant is computed from the acquired basis.

All support QPs still take place in physical dimension \(d\). They now
use the \(N\) embedded functionals \(\sigma(Y(x)-Y(p))\). Sections 5--7
apply with \(N\) replacing \(n\) in field products and trace
normalization. In particular \[
 \det G_{\Lambda,H_b}=K_\Lambda
                      |\mathrm N_{K'/\mathbb Q}(b)|^{T(T+1)},
 \qquad
 u^{Nu}K_\Lambda[c^N\Pi(U)]^{T(T+1)}<1.                \tag{44.37}
\] Evaluation at any fixed original word is \(R'\)-linear on
coefficients, even though its source is not \(R'\)-stable. The canonical
marked-lattice input is legitimate because multiplication by \(\eta\) is
integral and isometric on \(\Lambda\). If the real-field adapter is
used, its native rank is \(2u\); canonical uniqueness recovers
\(K'\)-linear terms. This constant factor is retained in the generic
rank bound.

Factor the resulting univariate polynomial over \(K'\). For each field
root solve \(Y(x)=z\), reject roots outside the rational image, test
\(x\in L\), apply all original energy and chamber filters, and discard
zero. The inverse is injective, so there are at most \(T\) candidates.
The energy grade denominator is taken from the actual original Gram
\(B_L^{\mathsf T}GB_L\); the same integer bisection is valid. Thus no
cyclotomic mark is required on an arbitrary ordinary source. Its
coefficient module carries the newly constructed mark.

\section{9. What the product radius
gains}\label{what-the-product-radius-gains}

For a unary weighted source
\(q_\alpha(x)=\operatorname{Tr}(\alpha x\bar x)/n\), \(\alpha\gg0\), let
\(g_\alpha(V)=\operatorname{GM}(\alpha)g(V)\). Suppose the acquired
local radii satisfy the measured bounds \[
                   \alpha_\sigma r_\sigma^2\le R_0^2.
 \tag{44.38}
\] Then a sufficient test is \[
 uK_T(\rho)
   \left[\frac{\rho^2c^2R_0^2}{g_\alpha(V)}\right]^{T/2}
                       J^{-2/(nu)}<1.                 \tag{44.39}
\] The relevant source scale is the geometric mean of the weights, not
their minimum. With \(\rho=6/5\), \(\theta=1/100\) and
\(R_0^2/g_\alpha(V)\le3/5\), the bracket is at most
\(280908/312500<9/10\). The fixed degree \(T=256\) passes even with
\(J=1\), since \((9/10)^8<1/2\) gives
\(4(T+1)(9/10)^{T/2}<1028/65536<1\).

For comparison, the same unpadded local ellipse has weighted
enclosing-disk expression \(3721/1500>2\) at equality in that ratio.
This compares two sufficient tests on that same enclosure. It is not a
lower bound against other affine centers or existing recovery
algorithms.

Compared with the factory that takes the maximum of these same rounded
local radii, the measurable improvement is \[
          \Xi=\frac{\max_\sigma r_\sigma^2}
                         {\operatorname{GM}r_\sigma^2}.
 \tag{44.40}
\] It can be binary-large under nonuniform weights. For example the
totally positive units \((3+2\sqrt2)^m\) in dyadic degree at least four
have geometric mean one and exponentially small minimum conjugate, at
linear written height in \(m\). The product construction pays only that
height. This comparison is with the specified common-radius factory, not
with every possible common enclosure.

Nor does the elementary full-energy ellipsoid alone supply a new
high-minimum class. First-order optimality at \(p\) gives
\(q(x)-q(p)\ge q(x-p)\) on the box. With \(\Delta=U-q(p)\), the trivial
local supports are bounded in square by \(n\Delta/(2\alpha_\sigma)\).
Ignoring the separate arithmetic degree factor, the sufficient geometric
inequality from these trivial bounds is
\(\rho^2c^2n\Delta(L_\rho^{-2}+S_\rho^{-2})/2<g_\alpha(V)\). Since
\(\rho^2(L_\rho^{-2}+S_\rho^{-2})/2\ge1\), it requires
\(\Delta<g_\alpha(V)/n\), and can be narrower for a fixed thin ellipse.
This particular sufficient range is already inside the developed
affine-center reader. A better geometric regime must use the actual cap
supports or additional arithmetic gain, rather than this trivial bound.
No all-input upper bound on those improved supports is asserted here.

\section{10. Costs, quantum boundary and
dependencies}\label{costs-quantum-boundary-and-dependencies}

Let \(\beta\) include the original source and metric, exact chart and
inverse if any, box, incumbent, all local accuracy grids and supplied
parameters. Numerical \(T\), physical dimension \(d\), field degree
\(N\), and coefficient native rank \(u=T+1\) are charged separately.

For an actual unary ideal, all geometry, native q-ordering, exact metric
formation, determinant tests, energy search and field-root filtering
cost \(\operatorname{poly}(n,T,\beta)\), with a fixed exponent on
original height. For an arbitrary packed additive source the bound is
\((d+N+T+1)^{O(T+1)}\operatorname{poly}(\beta)\), retaining the simplex
size. The support bisections depend on the written accuracy bits; the
Fourier interpolation depends on logarithmic local scale ratios. There
is no numerical scan through an ideal norm, denominator, original grade
interval or orientation-product set.

The final coefficient-filtration call has the separate developed clock
\[
 \exp\!\left(O(u^4\log^2(2N)+u^8)\right)
       \operatorname{poly}(\text{acquired height},
                          \text{confidence bits}).      \tag{44.41}
\] At fixed \(T\), \(N=O(d)\), and a polynomial-size bank, this gives
the stated strict quasipolynomial algorithm times a fixed polynomial in
original bits. A larger bank multiplies the displayed per-branch cost by
its charged size. A growing degree retains (44.41). Frame preparation,
if used, and every final filtration invocation have bounded, separately
allocated failure budgets. Deterministic support acquisition,
interpolation, exact grade search and root testing add no sampling
failures. The final canonical-filtration algorithm is invoked separately
on each processed chamber, with any earlier preparation calls paid in
addition. The complete computation is not identified with one quantum
invocation.

The complete proofs are the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/CHEBYSHEV_ELLIPSE_METRICS_ON_SOURCE_ACQUIRED_CAPS.md}{Chebyshev
ellipse metric},
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/MONOTONE_ENERGY_SEARCH_FOR_CERTIFIED_ELLIPSE_CAPS.md}{monotone
energy search},
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SCALAR_PACKED_ELLIPSE_GATES_AND_MONOTONE_ORIGINAL_CAP_READOUT.md}{scalar-packed
adapter}, and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/LOCAL_ELLIPSE_ORIENTATIONS_AND_PRODUCT_RADIUS_ORIGINAL_READOUT.md}{local-orientation
product-radius construction}. The classical Chebyshev/capacity
principle, Bhargava q-ordering, exact rational convex QP and
number-field factorization retain the attributions in those proofs. The
inverse-Fourier compatibility method also has the published
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/COMMON_FIELD_WHITENERS_AND_JOINT_PROJECTIVE_CELLS.md}{common-field
whitener predecessor}.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31} supplies the fully developed canonical algorithm;
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/ORIGINAL_CARRY_CHAMBERS_AND_COMPATIBLE_POLYNOMIAL_METRICS.md}{Chapter
43} supplies the original-cap and packing context.

\chapter{45. Acquiring rectangle metrics and recovering original
words}\label{acquiring-rectangle-metrics-and-recovering-original-words}

Working Chapter 45, 11 December 2026.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/ELLIPSE_METRICS_AND_EXACT_ENERGY_SEARCH.md}{Chapter
44} turned a specified ellipse metric into an equation on an original
energy cap. This chapter removes the need to supply the coefficient
metric when the local enclosures are rectangles. For a fixed polynomial
degree, an exact classical procedure constructs one number-field metric
whose ordinary determinant is within any written relative margin of the
best value allowed by those same rectangles. Its conservative
determinant test is monotone in the original energy, so the algorithm
can search for the largest passing original grade before constructing
the final equation.

At degree two the local optimization becomes elementary. Symmetry
reduces its infinitely many evaluation inequalities to four tests. The
optimizer then has a closed formula involving at most one quadratic
square root. An exact Gaussian-integer example passes the
acquired-metric test while every enclosing metric from the standard
degree-two Chebyshev factory, with its standard evaluation factor three,
fails the same determinant test.

The rectangle is still an enclosure supplied or acquired from the actual
source. Optimizing its metric does not show that some first-bearing
rectangle passes on every input. The theorem below states the
quantitative coverage condition, and every construction retains it. The
new metric acquisition, energy search and root filtering are classical.
The final strict canonical prefix uses the fully developed quantum
filtration algorithm of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31}.

\section{1. Original words, scalar coordinates and the
theorem}\label{original-words-scalar-coordinates-and-the-theorem}

Let \[
 K=\mathbb Q(\eta),\qquad \eta=\zeta_{2N},\qquad
 R=\mathbb Z[\eta],\qquad N\ge2\text{ dyadic}.
 \tag{45.1}
\] Keep three dimensions distinct. The original lattice has ordinary
dimension \(d\). The scalar coordinate field has degree \(N\).
Polynomials of degree at most \(T\) have native coefficient rank
\(u=T+1\), hence ordinary coefficient dimension \(Nu\).

The input is an actual rational lattice \(L\), its original positive
rational quadratic form \(q\), and an injective rational map
\(Y:L\otimes\mathbb Q\longrightarrow K\), with an exact inverse on its
image. A fractional ideal can use \(Y(x)=x\). An arbitrary ordinary
lattice can use the scalar packing of Chapters 43--44. An attained
affine source \(p+L_0\), with its offset retained, is also allowed; in
that case \(d\) denotes its positive dimension. On an affine source,
\(Y\) may equivalently be specified as an injective rational affine map
in its actual integer coordinates, with its constant term retained. A
zero-dimensional source is checked directly. We write \(\mathcal S\) for
whichever actual source is being used.

Fix a written chamber and let \(C_U\) be its closed reference body
through original energy \(U\). Exact final filters may impose the
original half-open boundary convention. Fix a center \(z\in K\) before
varying \(U\). At each conjugate pair of embeddings, acquire rational
widths satisfying \[
 \sigma(Y(C_U)-z)\subseteq
 [-A_\sigma(U),A_\sigma(U)]
       +i[-B_\sigma(U),B_\sigma(U)].
 \tag{45.2}
\] The widths are nondecreasing in \(U\), are the same at conjugate
places, and have written pre-energy bounds \[
 0<a_0\le A_\sigma(U)\le A_{\max},\qquad
 0<b_0\le B_\sigma(U)\le B_{\max}.
 \tag{45.3}
\] Their numerical values may be very large or small; their binary
encodings are charged.

Fix the numerical degree \(T\ge1\). The coefficient module is \[
 \Lambda=\{P\in K[X]:\deg P\le T,\ P(Y(\mathcal S))\subseteq R\}.
 \tag{45.4}
\] It is integral on the entire source. No integrality module defined
only by an unknown finite shell is an input.

\textbf{Metric-acquisition and recovery theorem.} Given the preceding
data and rational \(0<\theta\le1/4\), there is a deterministic classical
procedure that computes a rational monotone bound \(D(U)\). For every
tested energy, \[
                 D_*(U)\le D(U)\le(1+\theta)D_*(U),
 \tag{45.5}
\] where \(D_*(U)\) is the infimum ordinary determinant of the actual
coefficient lattice over all compatible positive Hermitian metrics with
evaluation norm at most one on the whole rectangles (45.2). When
\(D(U)<1\), the procedure constructs such a compatible metric with
actual ordinary determinant at most \(D(U)\).

The strict canonical prefix of this metric produces a nonzero polynomial
vanishing on every actual source word in \(C_U\). Complete classical
field-root filtering recovers every nonzero protected word satisfying
the original filters. A fixed monotone implementation finds the largest
passing original grade using polynomially many binary comparisons and at
most one final prefix call per chamber. Thus, if a member of a fully
charged chamber bank satisfies \[
                    D_*(\mu)<\frac1{1+\theta}
 \tag{45.6}
\] at an original first's grade \(\mu\), processing that bank recovers
an original first with the declared filtration confidence.

The comparison is over the same entire rectangles, degree and actual
coefficient module. A metric that is valid only on a smaller physical
subset need not be feasible in this comparison.

\section{2. Acquiring the source-integral module and rectangle
data}\label{acquiring-the-source-integral-module-and-rectangle-data}

For completeness, the additive-source construction of (45.4) has a
finite exact description. Write the affine source, including the linear
case, as \[
 \mathcal S=p+\sum_{j=1}^d\mathbb Z b_j.
\] For any polynomial of degree at most \(T\), multivariate Newton
differences give \[
 P(Y(\mathcal S))\subseteq R
 \quad\Longleftrightarrow\quad
 P\!\left(Y\!\left(p+\sum_j\alpha_jb_j\right)\right)\in R
 \quad
 (\alpha_j\ge0,\ |\alpha|\le T).
 \tag{45.7}
\] Indeed the forward differences are integral combinations of these
simplex values. Conversely the Newton expansion uses products of
integer-valued binomial polynomials, including at negative integer
arguments. There are \(\binom{d+T}{T}\) conditions. Denominator clearing
and integer HNF acquire their full solution lattice and its
multiplication-by-\(\eta\) action.

The module is full and discrete. Denominator clearing first supplies a
full submodule of valid coefficient vectors. For discreteness, select a
nonzero source direction \(b_j\). The \(T+1\) distinct field elements
\(Y(p+kb_j)\), \(0\le k\le T\), give an invertible Vandermonde
evaluation matrix. Requiring those values to lie in \(R\) bounds the
coefficient set inside a full lattice. Multiplying a valid polynomial by
any element of \(R\) preserves output integrality, even when
\(Y(\mathcal S)\) is not an ideal.

For a unary ideal, the native q-ordering construction developed in
Chapter 44 improves acquisition to polynomial time in \(N,T\) and the
source height. The more general simplex bound will be retained for
additive and affine sources. Their actual index is computed from their
acquired basis; an ideal index formula is not substituted for it.

Use the fixed coefficient basis \[
       \Phi(X)=(1,X-z,\ldots,(X-z)^T)^{\mathsf T}.
 \tag{45.8}
\] For a compatible positive coefficient matrix \(H\), the ordinary
squared norm is \[
 q_H(a)=\frac1N\operatorname{Tr}_{K/\mathbb Q}
                    (\overline a^{\mathsf T}Ha).
\] In particular the coefficient power basis of \(R\) is orthonormal for
\(q_0(x)=\operatorname{Tr}(x\bar x)/N\). Let \(K_\Lambda>0\) be the
exact rational determinant of the normalized-trace Gram on an actual
ordinary \(\mathbb Z\)-basis of \(\Lambda\), when the Hermitian
coefficient matrix in (45.8) is the identity. It is an ordinary
determinant in dimension \(Nu\), not its normalized root.

The rectangle hypotheses also have an input-only implementation for the
cap bodies of Chapter 44. Minimize \(q\) on the written rational box,
obtaining its exact rational minimizer \(p_*\), and set \(z=Y(p_*)\).
Approximate the real and imaginary embedding functionals by rational
forms with a certified uniform error on that box. Fix positive support
grids and upper bounds before varying energy. For each signed
functional, rational convex quadratic feasibility decides whether its
value can reach a given grid point subject to \(q(x)\le U\). Binary
search gives the largest feasible grid point; add one grid step and the
approximation allowance. The maxima of the two signed bounds give
(45.2).

This construction handles equality conservatively, has positive grid
floors as in (45.3), and remains monotone as the cap expands. Its cost
depends on the written accuracy and coordinate bounds. It does not
enumerate the numerical reciprocal of a narrow width. Empty and tangent
bodies are separated before the positive-volume metric calculation.

\section{3. Evaluation norms and a compact local optimization
problem}\label{evaluation-norms-and-a-compact-local-optimization-problem}

For one local rectangle, put \(v(w)=(1,w,\ldots,w^T)^{\mathsf T}\). If
the coefficient vector of \(P\) is \(a\), then
\(P(z+w)=a^{\mathsf T}v(w)\). A positive Hermitian matrix \(H\) gives
coefficient norm \(a^*Ha\). With \(Q=H^{-1}\), Cauchy--Schwarz gives the
exact evaluation bound \[
 |a^{\mathsf T}v(w)|^2
 \le (a^*Ha)\bigl(v(w)^{\mathsf T}Q\overline{v(w)}\bigr).
 \tag{45.9}
\] The transpose and conjugation order in this formula will be used
throughout.

At a place \(\sigma\), define \[
 m_\sigma(U)=\min\{\det H:
       H>0,\ v(w)^{\mathsf T}H^{-1}\overline{v(w)}\le1
       \text{ on its rectangle}\}.
 \tag{45.10}
\] Equivalently, maximize \(\det Q\) under linear evaluation
inequalities in \(Q\). The optimizer is not supplied. We first obtain
explicit rational bounds ensuring that it exists in a compact positive
set.

Choose \(u\) distinct rational real nodes \(t_0,\ldots,t_T\) in
\([-a_0,a_0]\), and form \[
 V=(v(t_0),\ldots,v(t_T)),\qquad
 M=\max\{1,\ u\,\operatorname{tr}((VV^{\mathsf T})^{-1})\}.
 \tag{45.11}
\] Every feasible \(Q\ge0\) satisfies \[
 \operatorname{tr}(QVV^{\mathsf T})
     =\sum_{j=0}^T v(t_j)^{\mathsf T}Qv(t_j)\le u,
 \qquad Q\le MI.
 \tag{45.12}
\] To see the second implication, the least eigenvalue of
\(VV^{\mathsf T}\) is at least
\(1/\operatorname{tr}((VV^{\mathsf T})^{-1})\). Its trace pairing with
\(Q\) therefore bounds \(\operatorname{tr}Q\), hence every eigenvalue of
\(Q\).

There is also one positive matrix feasible uniformly in every rectangle.
Set \[
 R_*=1+A_{\max}+B_{\max},\qquad
 Q_0=\operatorname{diag}\left(\frac1{uR_*^{2j}}\right)_{j=0}^T,
 \qquad
 \ell=\det Q_0=u^{-u}R_*^{-T(T+1)}.
 \tag{45.13}
\] Since \(|w|\le A_{\max}+B_{\max}<R_*\), each of the \(u\) summands in
its evaluation norm is at most \(1/u\). The feasible semidefinite set
inside \(0\le Q\le MI\) is closed and bounded. Its determinant maximum
is attained and is at least \(\ell>0\), so every maximizer is positive
definite.

If its other eigenvalues are at most \(M\), its least eigenvalue is at
least \(\ell/M^{u-1}\). Consequently, with \[
                    \delta=\frac{\ell}{2M^{u-1}},
 \tag{45.14}
\] the optimum is unchanged by imposing \[
                         \delta I\le Q\le MI.
 \tag{45.15}
\] The node matrices and numbers \(M,\ell,\delta\) have bit length
polynomial in \(T\) and the rectangle data. The lower eigenvalue may be
tiny, but its logarithm has a written bound. This is the conditioning
estimate needed for finite rational extraction.

\section{4. Exact decisions at general fixed
degree}\label{exact-decisions-at-general-fixed-degree}

For a positive rational trial value \(r\), ask whether \[
 \begin{split}
 \exists\,Q=Q^*:\quad&
       \delta I\le Q\le MI,\qquad \det Q\ge1/r,\\
 &\forall(a,b)\in[-A,A]\times[-B,B],\quad
 v(a+ib)^{\mathsf T}Q\overline{v(a+ib)}\le1.
 \end{split}
 \tag{45.16}
\] A Hermitian \(u\times u\) matrix has \(u^2\) real coordinates. Write
the two semidefinite inequalities through all principal minors; their
\(2^u\) count is charged. After positive denominator clearing, (45.16)
is a formula over integers with two quantifier blocks, of sizes \(u^2\)
and \(2\), polynomial degree \(O(T)\), and \(\exp(O(T))\) defining
polynomials.

The fixed-block quantifier-elimination theorem gives a deterministic
decision cost \[
                 \exp(\operatorname{poly}(T))
                         \operatorname{poly}(\text{written bits}),
 \tag{45.17}
\] with a fixed exponent on the coefficient-bit factor. The operative
result is
\href{https://www.math.purdue.edu/~sbasu/raag_survey2011_final-sep4-2014.pdf\#page=16}{Basu's
survey, September 4, 2014 version, Section 2.5.2, Theorem 2.27}. Its
block-dependent arithmetic bound and linear input-bit bound on
intermediate integers give (45.17) for these two blocks. Adding rational
coordinate-box inequalities for \(Q\) preserves the same structure.

This is an exact rational decision method, including equality and
feasible sets with boundary or smaller dimension. There is no numerical
positive-definite optimization oracle in (45.16). At degree two, Section
11 will replace this general decision step by elementary quadratic
arithmetic.

\section{5. A determinant grid represented by its binary
index}\label{a-determinant-grid-represented-by-its-binary-index}

The eigenvalue and feasible-point bounds imply \[
                   M^{-u}\le m_\sigma(U)\le\ell^{-1}.
 \tag{45.18}
\] Choose a written integer \(E\), polynomial numerically in the
relevant bit lengths, so that \(2^{-E}<M^{-u}\) and \(\ell^{-1}<2^E\).
Fix a precision integer \(p\ge1\). Consider the ordered grid \[
 r_{e,j}=2^e(1+j/2^p),\qquad
 -E\le e\le E,\quad 0\le j<2^p.
 \tag{45.19}
\] It is never enumerated. Its index is \((e+E)2^p+j\), with
\(O(\log(E+1)+p)\) bits. A value has \(O(E+p)\) bits. Consecutive
ratios, including the transition between consecutive exponents, are at
most \(1+2^{-p}\).

Decision (45.16) is false exactly below \(m_\sigma(U)\) and true at or
above it. Binary search therefore returns its first feasible grid value
\(r_\sigma(U)\), with \[
 m_\sigma(U)\le r_\sigma(U)
                    \le(1+2^{-p})m_\sigma(U).
 \tag{45.20}
\] Only \(O(\log(E+1)+p)\) exact decisions are used. Large precision
does not produce \(2^p\) trials.

As \(U\) increases, the rectangle expands and its feasible set of
inverse metrics decreases. Hence \(m_\sigma(U)\) is nondecreasing. The
grid was fixed beforehand, so \(r_\sigma(U)\) is also nondecreasing.
This argument does not require an optimizer matrix to change
monotonically or continuously.

\section{6. Rational witnesses, then one compatible field
matrix}\label{rational-witnesses-then-one-compatible-field-matrix}

We construct local matrices only after choosing the final energy. At its
feasible threshold \(r_\sigma\), restrict every real coordinate of \(Q\)
to \([-M,M]\). Bisect a coordinate interval and retain a closed half for
which (45.16), with all current restrictions, is feasible. If necessary
test both halves. Their union is the previous interval, so one works.

After finitely many such decisions the nested coordinate box is small
and still contains a common feasible matrix \(Q_\sigma^*\). Its rational
midpoint is close to that one matrix. In particular, the separate
coordinate refinements are not selecting incompatible witnesses. We know
\[
 \delta I\le Q_\sigma^*\le MI,\qquad
                   \det Q_\sigma^*\ge1/r_\sigma.
 \tag{45.21}
\] For \(0<\epsilon<1/4\), coordinate widths \(\epsilon\delta/(4u)\)
suffice to make the Hermitian midpoint's operator error at most
\(\epsilon\delta/2\). The bit cost is polynomial in
\(\log(1/\epsilon)\), \(\log(1/\delta)\) and the existing heights.

Choose the computed rational midpoint matrix for each conjugate pair,
and mirror it by complex conjugation. The corresponding feasible
witnesses can also be mirrored because the rectangles are
conjugation-symmetric. The next step turns these rational target
matrices into one matrix over \(K\); it never asks for exact coordinates
of the unknown witnesses \(Q_\sigma^*\).

For a single entry, write the computed, conjugate-symmetric rational
midpoint entries as \(q_k^{\mathrm{mid}}\), at embeddings
\(\eta\mapsto\eta^{2k+1}\). Their inverse Fourier coefficients are real:
\[
       c_j^*=\frac1N\sum_{k=0}^{N-1}
                     q_k^{\mathrm{mid}}\eta^{-(2k+1)j},
                   \qquad 0\le j<N.
 \tag{45.22}
\] Approximate each coefficient by a rational number within
\(\epsilon\delta/(16Nu)\), including certified root-of-unity evaluation
in that allowance. The resulting field element has local entry error at
most \(\epsilon\delta/(16u)\). Perform this for every entry, and replace
the field matrix by its Hermitian part if needed. Hermitian
symmetrization does not enlarge the operator-error bound.

Together with the local midpoint error, this gives one exactly written
\(K\)-Hermitian matrix \(\widehat Q\) satisfying \[
 (1-\epsilon)Q_\sigma^*
       \le \sigma(\widehat Q)
       \le (1+\epsilon)Q_\sigma^*
                     \quad\text{at every place}.
 \tag{45.23}
\] Indeed an absolute operator error at most \(\epsilon\delta\) is at
most \(\epsilon Q_\sigma^*\) in Loewner order by (45.21). All precision
estimates use separate certified intervals and rational coefficients. No
field containing independent local optimizer radicals is formed.

Set \[
 Q=\frac{\widehat Q}{1+\epsilon},\qquad
 H=Q^{-1},\qquad
 \kappa=\frac{1+\epsilon}{1-\epsilon}.
 \tag{45.24}
\] Then \(H\) is positive and compatible, and \[
 \begin{split}
 v(w)^{\mathsf T}\sigma(Q)\overline{v(w)}&\le1,\\
 \det\sigma(H)&\le\kappa^u r_\sigma
 \end{split}
 \qquad\text{on every rectangle}.
 \tag{45.25}
\] The evaluation factor is exactly one. Approximation was followed by a
downward rescaling of the inverse metric, so an unquantified
approximate-feasibility error is not left in the statement.

\section{7. Ordinary determinants and quantified
completeness}\label{ordinary-determinants-and-quantified-completeness}

On the actual ordinary coefficient basis, normalized-trace restriction
gives \[
       \det G_{\Lambda,H}
             =K_\Lambda\prod_\sigma\det\sigma(H).
 \tag{45.26}
\] There are \(N\) embeddings in the product; a conjugate pair
contributes twice. One way to verify (45.26) is to compare with the
identity metric in the real decomposition of \(K^u\). The real
determinant ratio of a complex Hermitian factor is its squared complex
determinant. This is precisely the product over both embeddings. The
fixed ordinary basis of \(\Lambda\) contributes the same change-of-basis
determinant on both sides.

The actual source-integral coefficient index is already included in
\(K_\Lambda\). The algorithm uses the rational conservative bound \[
       D(U)=K_\Lambda\kappa^{Nu}\prod_\sigma r_\sigma(U).
 \tag{45.27}
\] By (45.25), it bounds the actual ordinary determinant. It is rational
and monotone in \(U\). Constructing the matrices is unnecessary for
evaluating it.

For comparison define the analytical quantity \[
                    D_*(U)=K_\Lambda\prod_\sigma m_\sigma(U).
 \tag{45.28}
\] Every compatible metric with point factor one has determinant at
least \(D_*(U)\), by local optimality. Conversely, simultaneous field
approximation with arbitrarily small slack, as in Section 6, approaches
the independent local optima. Thus (45.28) is the infimum over
compatible field metrics. It need not be attained by a field matrix, and
the algorithm need not multiply algebraic representations of its
individual factors.

For rational \(0<\theta\le1/4\), choose before the search \[
             \epsilon=\frac{\theta}{16Nu},\qquad
                       2^{-p}\le\frac{\theta}{8N}.
 \tag{45.29}
\] Since \(\log\kappa\le3\epsilon\), \[
 1\le\frac{D(U)}{D_*(U)}
   \le\kappa^{Nu}(1+2^{-p})^N,\qquad
 \log\frac{D(U)}{D_*(U)}\le\frac{5\theta}{16}.
 \tag{45.30}
\] The inequality \(e^{\theta/2}\le1+\theta\) in this range proves
(45.5).

This is a relative margin for the ordinary determinant in dimension
\(Nu\). It is not a margin for its normalized \(Nu\)-th root. The
distinction matters because a fixed loss at each embedding can otherwise
grow exponentially in the field degree.

More generally, suppose some compatible coefficient metric \(H_1\) has
point factor \(A\) on these same rectangles. The metric \(AH_1\) has
point factor one. Therefore \[
             \det G_{\Lambda,AH_1}<\frac1{1+\theta}
 \quad\Longrightarrow\quad D(U)<1.
 \tag{45.31}
\] For the degree-\(T\) Chebyshev construction of Chapter 44 one may
take \(A=u\). This comparison is within the full rectangle constraint;
it does not compare with every metric valid only on a smaller clipped
cap.

The cost of the margin is polynomial in its written bits and
\(\log(1/\theta)\). An exponentially small written margin is allowed.
Alternatively, a supplied height bound on a passing rational-field
metric gives a bound on the rational height of its ordinary Gram
determinant. Any strict gap below one is then at least an explicitly
bounded inverse power of two, and one may preselect \(\theta\) below
that gap. Such a height bound is a quantitative promise, not a metric or
a gap acquired for free.

\section{8. Why the determinant produces an original
equation}\label{why-the-determinant-produces-an-original-equation}

Suppose \(D(U)<1\), and construct \(H\) as above. The marked coefficient
lattice has ordinary dimension \(Nu\) and squared normalized determinant
\[
                 g(\Lambda,H)
                       =(\det G_{\Lambda,H})^{1/(Nu)}<1.
 \tag{45.32}
\] Its first squared canonical slope is at most this value. Hence its
strict prefix consisting of successive terms of squared slope below one
is nonzero.

For an actual \(x\in\mathcal S\cap C_U\), the evaluation map \[
                    \operatorname{ev}_x:\Lambda\longrightarrow R,
                    \qquad P\longmapsto P(Y(x))
 \tag{45.33}
\] is \(R\)-linear and integral by construction. Equation (45.25) bounds
its norm at every embedding by one. The canonical contraction argument
of Chapter 44 now forces it to vanish on the entire strict prefix.

Here is the argument with its arithmetic content exposed. On a
semistable constituent of squared scale \(\lambda<1\), a nonzero
evaluation map gives a rank-one quotient after taking its saturated
kernel. Semistability bounds the quotient scale above by \(\lambda\),
and the contraction bounds the scale of its image by that number. But a
nonzero integral ideal in \(R\), with normalized coefficient metric, has
squared scale at least one. This is a contradiction. Evaluation
therefore vanishes on the first selected term, descends to the
orthogonal quotient without increasing norm, and the same argument
applies to every selected constituent.

Multiplication by \(\eta\) is an integral isometry on the coefficient
lattice because it multiplies all coefficient entries by local scalars
of modulus one. Thus this is an actual marked input for Chapter 31,
including nonfree coefficient modules. The real-field implementation can
have native rank \(2u\); the constant factor is included in the rank
cost below.

Choose a nonzero polynomial from the returned prefix. A nonzero constant
has no roots and is a paid empty branch. Otherwise classical
number-field factorization lists all its linear roots in \(K\), at most
\(T\). For each root, apply the exact rational inverse of \(Y\),
rejecting values outside its image. Test source membership, the original
chamber, the original energy and nonzeroness. Every genuine nonzero word
satisfying the protected conditions appears on the resulting list.

In particular, a passing degree-\(T\) cap contains at most \(T\) actual
words, counting zero if it lies there. This necessary restriction is
compatible with a singleton chamber, but a singleton chamber does not
imply the determinant test.

\section{9. Searching the unknown original
energy}\label{searching-the-unknown-original-energy}

All centers, support grids, positive floors, upper bounds, determinant
grids and precision choices have been fixed before \(U\) varies.
Consequently (45.27), rather than the synthesized matrix, provides the
monotone predicate.

Clear the original grading in actual integral source coordinates. For a
lattice basis matrix \(B_L\), clear \(B_L^{\mathsf T}GB_L\), not merely
an ambient-coordinate Gram. For an affine source, include its offset,
linear and constant terms. This yields an integer \(D_q>0\) with \[
                         q(\mathcal S)\subseteq D_q^{-1}\mathbb Z.
 \tag{45.34}
\] Take a genuine nonzero original incumbent of energy \(U_{\max}\).
Increase \(D_q\), if needed, to clear this energy as well; this also
covers an incumbent outside the current affine branch. The upper grade
index \(K_{\max}=D_qU_{\max}\) is then an integer of polynomial binary
length.

Let \(E\) be the exact real minimum energy on the written chamber's
closed reference box or affine body. Empty caps are assigned a passing
Boolean value. The tangent cap at \(E\) is assigned true as well, and
its unique point is checked independently whenever \(E\le U_{\max}\).
Any verified nonzero tangent word is retained even if the binary search
never visits \(E\). These conventions preserve an initial passing
interval.

For each member of the paid chamber bank, the algorithm is:

\begin{verbatim}
Acquire the entire source-integral module Lambda and K_Lambda.
Fix the center, support rules, matrix bounds, determinant grid and margin.
Compute the actual original grade denominator and incumbent index.
Check the real tangent point independently, retaining any valid nonzero word.
Define Pass(k):
    U := k / D_q.
    If the cap is empty or tangent, return true.
    Acquire its monotone rectangle widths.
    Find each first feasible determinant-grid value r_sigma(U).
    Return the exact rational comparison D(U) < 1.
Find the largest passing integer k_* in [0,K_max] by binary search.
If its cap has positive volume:
    acquire local rational witnesses and one compatible H;
    compute the strict canonical prefix below one;
    factor a nonzero prefix polynomial;
    test every field root in the exact original source and objective.
Retain the smallest verified nonzero original output.
\end{verbatim}

There are \(O(\log(K_{\max}+1))\) energy predicates. Each local
determinant threshold is itself found by binary index, so neither search
scans a numerical grade range, width reciprocal or determinant mesh.

If (45.6) holds on a first-bearing chamber, its original minimum grade
is a searched integer and passes. The final retained cap has at least
that energy and contains the protected first. Complete filtering returns
it. All unsuccessful chambers, non-source roots and zero outputs have
their stated costs. Without a passing output, the algorithm may retain
its original incumbent; it does not certify that incumbent to be
shortest.

\section{10. Degree two: symmetry turns infinitely many tests into
four}\label{degree-two-symmetry-turns-infinitely-many-tests-into-four}

Fix a rectangle \(\mathcal R=[-A,A]+i[-B,B]\), with \(A,B>0\). For every
degree, feasibility is preserved by \(Q\mapsto DQD\), where
\(D=\operatorname{diag}((-1)^j)\), and by \(Q\mapsto\overline Q\). These
operations correspond to \(w\mapsto-w\) and \(w\mapsto\overline w\),
preserve determinant, and commute. Average over their four-element
group. The feasible set is convex, and concavity of \(\log\det\) shows
that this average does not decrease the determinant. An optimizer can
therefore be real symmetric with no interaction between even and odd
degrees.

The actual coefficient module need not share those symmetries. It stays
fixed in \(K_\Lambda\); the metric optimization depends on it only
through that fixed factor in (45.26).

For \(T=2\), the symmetrized matrix is \[
 Q=\begin{pmatrix}a&0&c\\0&b&0\\c&0&d_2\end{pmatrix},
 \qquad b>0,\ a>0,\ d_2>0,\ ad_2>c^2.
 \tag{45.35}
\] The symbol \(d_2\) denotes a matrix entry, distinct from the original
dimension \(d\). Put \(X=(\Re w)^2\), \(Y=(\Im w)^2\). Its evaluation
polynomial is \[
             F(X,Y)=a+b(X+Y)+d_2(X+Y)^2+2c(X-Y).
 \tag{45.36}
\] Its Hessian is \(2d_2\begin{pmatrix}1&1\\1&1\end{pmatrix}\ge0\).
Every point of a rectangle is a convex combination of its vertices, so
convexity bounds its value by the largest vertex value. Conversely the
vertices are present. Feasibility is therefore exactly \[
 \begin{split}
 a&\le1,\\
 a+bA^2+d_2A^4+2cA^2&\le1,\\
 a+bB^2+d_2B^4-2cB^2&\le1,\\
 a+b(A^2+B^2)+d_2(A^2+B^2)^2+2c(A^2-B^2)&\le1,
 \end{split}
 \tag{45.37}
\] together with positivity. The determinant is \(b(ad_2-c^2)\). The
four evaluation tests alone do not enforce positivity.

This already replaces the universal rectangle block by four rational
inequalities in four variables. The following formulas remove the
general quantifier-elimination call altogether.

\section{11. The closed degree-two
optimizer}\label{the-closed-degree-two-optimizer}

Rotate \(w\) by \(i\), if necessary, so that \[
                         P=A^2\ge S=B^2>0.
 \tag{45.38}
\] The rotation is a diagonal unitary coefficient change and preserves
the determinant.

An optimum can be chosen with \(c\le0\). If \(c>0\), change it to
\(-c\). The real and corner values in (45.37) decrease. The new
imaginary value is no larger than the old real value, since \(P\ge S\).
Positivity and determinant are unchanged. For \(c\le0\), the derivative
of (45.36) in \(Y\) is \(b+2d_2(X+Y)-2c>0\). Only the two vertices with
\(Y=S\) remain to be tested: \[
 \begin{split}
 a+(b-2c)S+d_2S^2&\le1,\\
 a+b(P+S)+d_2(P+S)^2+2c(P-S)&\le1.
 \end{split}
 \tag{45.39}
\]

\subsection{11.1. The corner alone determines the
optimizer}\label{the-corner-alone-determines-the-optimizer}

The second inequality is \(\operatorname{tr}(QM_c)\le1\), where \[
 M_c=\begin{pmatrix}
 1&0&P-S\\
 0&P+S&0\\
 P-S&0&(P+S)^2
 \end{pmatrix},
 \qquad \det M_c=4PS(P+S)>0.
 \tag{45.40}
\] Apply arithmetic-geometric mean to the three positive eigenvalues of
\(M_c^{1/2}QM_c^{1/2}\). Their sum is at most one, so their product is
at most \(1/27\), with equality precisely at \(Q_c=M_c^{-1}/3\). Thus \[
 \begin{aligned}
 a&=\frac{(P+S)^2}{12PS},&
 b&=\frac1{3(P+S)},\\
 c&=-\frac{P-S}{12PS},&
 d_2&=\frac1{12PS},\\
 \det(Q_c^{-1})&=108PS(P+S).
 \end{aligned}
 \tag{45.41}
\] Its imaginary-vertex value is \(P/(12S)+1/3+S/[3(P+S)]\). It is at
most one exactly when \[
                          P^2-7PS-4S^2\le0.
 \tag{45.42}
\] In that range \(Q_c\) is feasible for the full rectangle and already
maximizes over the larger corner-only feasible set, proving global
optimality.

\subsection{11.2. Thin rectangles have two active
constraints}\label{thin-rectangles-have-two-active-constraints}

Suppose \(P^2-7PS-4S^2>0\). At an optimizer with \(c\le0\), both
inequalities in (45.39) are active.

First, the corner cannot be slack. If \(c<0\), increasing it slightly
toward zero raises \(ad_2-c^2\) and decreases the imaginary value; a
sufficiently small change preserves a slack corner. If \(c=0\), the
diagonal problem under the imaginary inequality maximizes \(ab d_2\)
subject to \(a+Sb+S^2d_2\le1\). Its unique stationary maximizer makes
these three summands equal to \(1/3\), but then its corner value exceeds
one. Every other positive diagonal point has a locally improving move
before a slack corner binds.

Second, if the imaginary constraint were slack, move slightly toward
\(Q_c\). Positivity and the corner bound persist by convexity, and
strict concavity of log-determinant gives an increase unless the
starting point is \(Q_c\). Small movement preserves the initial
imaginary slack. But \(Q_c\) violates that constraint in the present
range, so equality is impossible.

Subtract the two active equations and write \(r=b/d_2>0\). Straight
elimination gives \[
 \begin{split}
 c&=-\frac{d_2(r+P+2S)}2,\\
 a&=1-d_2(2Sr+PS+3S^2),\\
 C(r)&=\frac{(r+P)^2}{4}+3Sr+2PS+4S^2,\\
 \det Q&=r d_2^2(1-C(r)d_2).
 \end{split}
 \tag{45.43}
\] Positivity is equivalent to \(d_2>0\) and \(C(r)d_2<1\). For fixed
\(r\), differentiating in \(d_2\) gives the unique maximum at \[
                      d_2=\frac2{3C(r)},\qquad
                      \det Q=\frac{4r}{27C(r)^2}.
 \tag{45.44}
\] The last expression tends to zero at both endpoints \(r=0\) and
\(r=\infty\). Its derivative has a unique positive zero: \[
 \begin{split}
 3r^2+(2P+12S)r-(P+4S)^2&=0,\\
 r&=\frac{-(P+6S)+
       \sqrt{(P+6S)^2+3(P+4S)^2}}3.
 \end{split}
 \tag{45.45}
\] Equations (45.43)--(45.45), with \(b=rd_2\), give a positive feasible
optimizer. Its coefficient determinant is \[
                           m(P,S)=\frac{27C(r)^2}{4r}.
 \tag{45.46}
\] At equality in (45.42), the two formulas agree by uniqueness of the
positive log-determinant optimizer.

Thus each local optimum requires at most a quadratic real extension of
the rational width field. Equality against rational determinant-grid
thresholds can be decided exactly. Certified approximation costs
polynomially many bits even for a thin rectangle; the formula does not
enumerate its width reciprocal. The algorithm still multiplies rational
upper grid values, not \(N\) independently represented quadratic optima,
and still applies the compatible interpolation and downward scaling of
Section 6.

\section{12. An exact passing example}\label{an-exact-passing-example}

A simple comparison matrix makes the improvement visible without
evaluating the quadratic radical. For real \(A>0\), use the
interpolation nodes \(-A,0,A\): \[
 H_0=\sum_{t\in\{-A,0,A\}}v(t)v(t)^{\mathsf T}
   =\begin{pmatrix}
      3&0&2A^2\\0&2A^2&0\\2A^2&0&2A^4
     \end{pmatrix},
 \qquad \det H_0=4A^6.
 \tag{45.47}
\] For \(z=w/A\), its dual evaluation norm is \[
 v(w)^{\mathsf T}H_0^{-1}\overline{v(w)}
   =|L_-(z)|^2+|L_0(z)|^2+|L_+(z)|^2,
 \quad
 L_-(z)=\frac{z(z-1)}2,\quad
 L_0(z)=1-z^2,\quad
 L_+(z)=\frac{z(z+1)}2.
 \tag{45.48}
\] These are the Lagrange coefficients of evaluation in the three-node
basis. For real \(|x|\le1\), \[
                 \sum_j|L_j(x)|^2
                         =1-\frac32x^2+\frac32x^4\le1.
 \tag{45.49}
\] For \(z=x+iy\), \(|x|\le1\), \(|y|\le h\le1\), direct subtraction
gives \[
 |L_0(z)-L_0(x)|\le3h,\qquad
 |L_{\pm}(z)-L_{\pm}(x)|\le2h.
\] The Euclidean norm of the three differences is below \(5h\). By the
triangle inequality, \[
 H=(1+5h)^2H_0,\qquad
 \sup_{|\Re w|\le A,\ |\Im w|\le Ah}
     v(w)^{\mathsf T}H^{-1}\overline{v(w)}\le1,
 \qquad
 \det H=4[A(1+5h)]^6.
 \tag{45.50}
\] When \(A,h\) are rational this is already a compatible rational
matrix. It is an elementary contact-design metric, within the prior
optimal-design framework.

Now take the whole source \(I=\mathbb Z[i]\), original energy
\(q(x)=|x|^2\), and \[
 C=\left\{i+w:
       |\Re w|\le\frac{17}{20},\;
       |\Im w|\le\frac{17}{4000}\right\}.
 \tag{45.51}
\] It lies in original grade at most two: the real squared part is below
\(3/4\), and the imaginary squared part is below \((101/100)^2<5/4\).
Its only Gaussian integer is \(i\). The center is explicit; no hidden
occupied region is being acquired in this example.

The full degree-two module integral on all of \(\mathbb Z[i]\) has raw
additive index two. To prove this, write \(W=X-i\) and \[
                  P=c_0+c_1W+c_2W(W-1).
\] Values at \(W=0,1\) force \(c_0,c_1\in R\). Values at \(W=2,i\) force
\(2c_2\) and \(i(i-1)c_2\) to be integral. These coefficients generate
the ideal \((1+i)\), so \(c_2\in(1+i)^{-1}R\). Conversely \(W(W-1)\) is
divisible by \(1+i\) for every \(W\in R\), because
\(R/(1+i)=\mathbb F_2\). Hence an actual basis is \[
                    1,\qquad W,\qquad
                          \frac{W(W-1)}{1+i}.
 \tag{45.52}
\] Translation by \(i\) has coefficient determinant one, and the norm of
\(1+i\) is two.

Use \(A=17/20\) and \(h=1/200\) in (45.50). Then
\(A(1+5h)=697/800<7/8\), and \[
       \det H=4(697/800)^6
                 <4(7/8)^6<\frac{15}{8}.
 \tag{45.53}
\] The last step is the exact integer comparison \(117649<122880\). On
the actual module (45.52), normalized trace gives \[
                 \det G_{\Lambda,H}
                      =\frac{(\det H)^2}{4}
                      <\frac{225}{256}<1.
 \tag{45.54}
\] The metric has point factor one, so the strict prefix and root reader
recover \(i\). More to the point, the general acquisition theorem does
not need this matrix as input. With \(\theta=1/8\), comparison with it
gives a conservative bound below \[
                    (1+\theta)\frac{225}{256}
                             =\frac{2025}{2048}<1.
 \tag{45.55}
\] This is therefore a passing example for the acquired-metric
algorithm.

\section{13. What the Chebyshev comparison
says}\label{what-the-chebyshev-comparison-says}

Consider precisely the degree-two Chebyshev factory of Chapter 44, with
its standard evaluation factor three. For shape parameter \(\rho>1\),
put \(L=\rho+\rho^{-1}\ge2\), and let \(b\ne0\) be its complex scale.
Its semimajor axis is \(|b|L\), and its complex coefficient determinant
after absorbing the factor three is \[
                \det(3H_{\rm Cheb})
                     =27|b|^6L^2(L^2-2)^2.
 \tag{45.56}
\] Any enclosing ellipse for the real segment \([-A,A]\) has semimajor
axis at least \(A\), whatever its center or orientation. Translations of
the degree-two polynomial basis have determinant one. Thus every such
metric satisfies \[
       \det(3H_{\rm Cheb})
          \ge27A^6(1-2/L^2)^2
          \ge\frac{27}{4}A^6.
 \tag{45.57}
\] For \(A=17/20\), \(A^2>7/10\), so \(A^6>343/1000>8/27\). The last
quantity in (45.57) exceeds two. Since the actual raw index is two, the
ordinary determinant test fails for every metric in this standard
factor-three family enclosing (45.51).

The comparison allows arbitrary ellipse center and orientation within
that factory. It does not exclude using its sharper actual point factor
on the smaller rectangle, choosing another degree, using an affine
recovery algorithm, or applying the previous optimal-design methods. The
successful comparison metric (45.50) is itself a contact design. This is
an exact separation between the stated sufficient tests on an elementary
source, not a new difficult lattice family.

\section{14. Costs, quantum use and prior
constructions}\label{costs-quantum-use-and-prior-constructions}

Let \(\beta\) include the original source and form, scalar packing and
inverse, chamber or affine-source data, incumbent, support grids,
bounds, rational margin \(\theta\), and any supplied module description.
Thus a needlessly long rational encoding of \(\theta\) is charged as
well as its useful accuracy \(\log(1/\theta)\).

The coefficient module costs \(\operatorname{poly}(N,T,\beta)\) for a
unary ideal by the developed q-ordering algorithm, or
\((d+N+T)^{O(T+1)}\operatorname{poly}(\beta)\) by the additive-source
simplex. The general local decisions, witness boxes and field synthesis
cost \[
             N\exp(\operatorname{poly}(T))\,
                  \operatorname{poly}(d,N,\beta,\log(1/\theta)),
 \tag{45.58}
\] with a fixed exponent on written heights. The binary energy search
multiplies this by a polynomial number of decisions. At degree two the
closed formulas replace general quantifier elimination, with
polynomial-bit rational and quadratic arithmetic.

All field coefficients, ordinary Grams and candidate roots have charged
polynomial heights in their constructed descriptions. Thin widths, large
original grade denominators and small written determinant margins
require precision bits, not numerical-size enumeration. The actual
module rank is always \(u=T+1\), regardless of the original scalar
source's stability under \(R\).

The final canonical-filtration invocation retains the developed clock \[
       \exp\!\left(O(u^4\log^2(2N)+u^8)\right)
          \operatorname{poly}(\text{acquired height},
                              \text{confidence bits}).
 \tag{45.59}
\] At fixed degree this is strict quasipolynomial in field dimension
with a fixed original-height exponent. Growing \(T\) retains both
(45.58) and (45.59); a short binary description of a large degree does
not make its work free. Every chamber in a larger bank multiplies the
per-branch cost by its charged size.

Within the construction developed here, only the final strict-prefix
step is quantum. It uses the proved marked canonical-filtration
algorithm of Chapter 31, with its finite precision, original-height and
confidence bounds. If a bank requires several final prefixes, each is a
separate paid invocation. Any earlier quantum frame or chamber
preparation is also charged separately. Classical matrix decisions,
compatible interpolation, exact grade search and complete root filtering
add no sampling failure. Every returned word passes the exact original
filters even on a failed filtration run. The filtration confidence event
guarantees completeness of the list.

The detailed analytical companions are
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ACQUIRING_OPTIMAL_FIXED_DEGREE_RECTANGLE_METRICS_AND_ORIGINAL_WORDS.md}{fixed-degree
metric acquisition} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/DEGREE_TWO_RECTANGLE_METRICS_FROM_FOUR_TESTS.md}{degree-two
metrics from four tests}.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/ORIGINAL_CARRY_CHAMBERS_AND_COMPATIBLE_POLYNOMIAL_METRICS.md}{Chapter
43} supplies actual cap and additive-source constructions; Chapter 44
supplies exact support acquisition, grading and scalar-root interfaces.

The published predecessors
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/OPTIMAL_DESIGN_FOR_AUTOMATIC_MIXED_RELATION_CAPTURE.md}{automatic
mixed-relation optimal design} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/OPTIMAL_DESIGN_ON_CAPS_AND_CONSTANT_DEGREE_CAPTURE.md}{optimal
design on caps} already acquire compatible all-combination metrics, use
the same fixed-block real-algebraic theorem, and combine local matrices
into one field metric.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/COMMON_FIELD_WHITENERS_AND_JOINT_PROJECTIVE_CELLS.md}{Common-field
whiteners} also develop the compatibility mechanism. Those principles,
as well as Lagrange interpolation and contact design, are antecedents.

The quantitative result here is the comparison within \(1+\theta\) in
ordinary determinant against the entire Hermitian class on written
rectangles, together with decision-only witness extraction, a fixed
monotone determinant grid and complete original-word recovery. The
degree-two reduction makes that local optimizer explicit. A proper
small-slope constituent in an earlier design criterion can pass even
when a full determinant test fails; no domination of those criteria is
claimed. The remaining all-input question is whether a charged
source-derived chamber bank necessarily supplies a first-bearing passing
rectangle.

\chapter{46. From convex original caps to acquired
equations}\label{from-convex-original-caps-to-acquired-equations}

Working Chapter 46, 11 December 2026.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/ACQUIRING_RECTANGLE_METRICS_AND_RECOVERING_ORIGINAL_WORDS.md}{Chapter
45} acquired a coefficient metric on a written rectangle and used a
passing determinant to recover original words. This chapter makes two
improvements. First, metric acquisition on rectangles can be polynomial
in the numerical polynomial degree: exact edge tests and rational
ellipsoid cuts replace quantifier elimination over all matrix entries.
Second, the rectangle can be replaced by the actual image of an
arbitrary written convex original cap. A small outer polygon represents
that image closely enough for every metric in the chosen polynomial
class at once.

The construction keeps every original linear inequality and the original
quadratic objective. It does not require a short list of inequalities
that already describes the projection. Its geometric part uses support
optimization with actual feasible rational lifts, and its metric part
returns one compatible number-field matrix with an exact evaluation
bound.

What remains conditional is the determinant needed for an equation. The
procedure acquires a metric near the best value in the entire stated
class on the actual projected cap. It does not prove that this best
value is below one on every shortest-word input. The final
canonical-prefix step is quantum; all new support, polygon, matrix and
energy-search steps are deterministic classical algorithms.

\section{1. The actual source and the metric-acquisition
theorem}\label{the-actual-source-and-the-metric-acquisition-theorem}

Let \[
 K=\mathbb Q(\zeta),\qquad \zeta=\zeta_{2N},\qquad
 R=\mathbb Z[\zeta],\qquad N\ge2\text{ a power of two}.
 \tag{46.1}
\] An actual rational lattice or affine lattice \(\mathcal S\) has
ordinary coordinate dimension \(d\). Its source points have written
integer coordinates, and its real affine span is identified with
\(\mathbb R^d\). The positive original quadratic objective is \[
 q(x)=E_{\rm aff}+(x-p_{\rm aff})^{\mathsf T}
                       G(x-p_{\rm aff}),\qquad G>0,
 \tag{46.2}
\] with rational data and \(E_{\rm aff}\ge0\). A written rational affine
packing \(Y\) maps these coordinates injectively into \(K\), with an
exact inverse on its rational image. For a unary ideal this can be the
original field coordinate. The general scalar packing from Chapters
43--45 also applies.

The physical cap is \[
 C_U=P\cap\{x:q(x)\le U\},
 \tag{46.3}
\] where \(P\) is a written rational polytope. Rational affine-hull
constraints are incorporated into the source first; empty or
zero-dimensional branches are checked directly. Henceforth \(d\ge1\) and
\(P\) has interior in these coordinates. A rational box containing the
whole incumbent ellipsoid can be added, so we may assume that \(P\) is
bounded.

Fix a field center \(z\in K\), a numerical degree \(T\ge1\), and
\(u=T+1\), before varying \(U\). Use the coefficient basis \[
 \Phi(X)=(1,X-z,\ldots,(X-z)^T)^{\mathsf T}
\] and the full-source module \[
 \Lambda=\{P_0\in K[X]:\deg P_0\le T,\
                         P_0(Y(\mathcal S))\subseteq R\}.
 \tag{46.4}
\] This is an \(R\)-module of native rank \(u\), even when the packed
source is only an additive subgroup. Its ordinary dimension is \(Nu\),
not \(du\). No module defined only by the unknown finite cap words is
assumed.

Let \(K_\Lambda\) be the exact rational ordinary Gram determinant of
\(\Lambda\) for coefficient matrix \(I\), using normalized trace. For a
compatible \(K\)-Hermitian matrix \(H>0\), coefficient norm is \[
 q_H(a)=\frac1N\operatorname{Tr}_{K/\mathbb Q}
                    (\overline a^{\mathsf T}Ha).
\] At a complex embedding put \[
 K_\sigma(U)=\sigma(Y(C_U)-z),\qquad
 v(w)=(1,w,\ldots,w^T)^{\mathsf T}.
 \tag{46.5}
\] The set \(K_\sigma(U)\) is a compact convex planar body or a
nontrivial segment whenever \(C_U\) has positive volume. The evaluation
convention is \[
 |a^{\mathsf T}v(w)|^2
 \le (a^*Ha)\,
             v(w)^{\mathsf T}H^{-1}\overline{v(w)}.
 \tag{46.6}
\]

Define \(D_*(U)\) to be the infimum ordinary determinant on \(\Lambda\),
over compatible positive metrics for which the second factor in (46.6)
is at most one on every exact image \(K_\sigma(U)\).

\textbf{Acquisition theorem.} For a written rational \(0<\theta\le1/4\),
the classical procedure below returns a compatible metric and an exact
rational certificate \(D(U)\) such that \[
 \det G_{\Lambda,H}\le D(U),\qquad
 D_*(U)\le D(U)\le(1+\theta)D_*(U).
 \tag{46.7}
\] For a supplied \(\Lambda\), its cost is polynomial in \(d,N,T\), the
written heights and the numerical reciprocal \(1/\theta\). On written
rectangles, the corresponding metric-acquisition cost is polynomial in
\(\log(1/\theta)\) instead. Both statements retain a fixed exponent on
the separate original-height factor.

A passing certificate \(D(U)<1\) supplies a complete original-word
reader through that cap. With a paid chamber bank, the sufficient
first-word condition is \[
 D_*(\mu)<\frac1{1+\theta}
 \tag{46.8}
\] on at least one first-bearing member at its original first grade
\(\mu\). The algorithm searches grades by binary length and invokes the
canonical-prefix reader only at its final passing cap. It does not
assume that the approximating polygons or computed certificates are
monotone.

\section{2. Source formation and conditioning before the energy
search}\label{source-formation-and-conditioning-before-the-energy-search}

Chapter 45 gives the complete construction of (46.4). In actual affine
integer coordinates, a degree-\(T\) polynomial is integral on the whole
source exactly when it is integral at the Newton simplex \[
 p+\sum_{j=1}^d\alpha_jb_j,\qquad
 \alpha_j\ge0,\quad \sum_j\alpha_j\le T.
 \tag{46.9}
\] Forward differences prove necessity and sufficiency, including
negative integer arguments. HNF after denominator clearing acquires the
full solution module. Its cost is \[
 (d+N+T)^{O(T+1)}\operatorname{poly}(\beta),
 \tag{46.10}
\] or \(\operatorname{poly}(N,T,\beta)\) for a unary ideal by the
developed native q-ordering construction. Here and below \(\beta\)
charges the actual written source and maps. These costs are separate
from metric acquisition.

Take a genuine nonzero original incumbent of energy \(U_{\max}\). Clear
the quadratic grading in actual integer source coordinates, including
affine linear and constant terms, and also clear \(U_{\max}\). This
gives \[
 q(\mathcal S)\subseteq D_q^{-1}\mathbb Z,\qquad
 K_{\max}=D_qU_{\max}\in\mathbb Z.
 \tag{46.11}
\] The bit length of \(K_{\max}\) is polynomial; its numerical value
need not be.

Exact rational convex quadratic minimization on \(P\) gives its unique
minimizer \(p\) and value \(E=q(p)\). The standard rational linear and
convex quadratic algorithms used in Chapter 44 have polynomial bit cost.
Rationality and height bounds can also be seen from the linear
optimality equations on the attained active face. Check \(p\) directly
for original membership whenever \(E\le U_{\max}\). Below \(E\) the cap
is empty; at \(E\) it is the single point \(p\).

The first possible source grade strictly above \(E\) is \[
 U_0=\frac{\lfloor D_qE\rfloor+1}{D_q}.
 \tag{46.12}
\] If \(U_0>U_{\max}\), only the direct tangent test remains. Otherwise
we acquire a physical inner ball valid at every subsequent grade.

Rational linear programming supplies \(b\) and \(r_P>0\) with
\(B(b,r_P)\subset P\). For example, in each row inequality use its
rational \(\ell_1\) norm to bound its Euclidean norm and maximize an
inscribed radius, capped at one. Full interior makes that radius
positive. Put \[
 \Delta_0=U_0-E,\quad
 \lambda=\min\left\{\frac12,
       \frac{\Delta_0}{4(1+q(b)+q(p))}\right\},\quad
 c=(1-\lambda)p+\lambda b.
 \tag{46.13}
\] Convexity gives \(q(c)\le E+\Delta_0/4\), and
\(B(c,\lambda r_P)\subset P\). Write
\(q(x)=x^{\mathsf T}Gx+2g^{\mathsf T}x+q_{\rm const}\). With rational
\(A\ge\|G\|_{\rm op}\) and \(C\ge\|Gc+g\|\), take \[
 r_0=\min\left\{\frac{\lambda r_P}{2},
              \frac{\Delta_0}{8(1+C+A)},1\right\}.
 \tag{46.14}
\] For \(\|h\|\le r_0\), the increase in \(q\) is at most
\(2Cr_0+Ar_0^2\le\Delta_0/4\). Thus \(B(c,r_0)\) lies inside
\(C_{U_0}\), and hence in every \(C_U\) with \(U\ge U_0\).

Positive definiteness and the incumbent give a rational outer ball about
\(c\). For example
\(\lambda_{\min}(G)\ge\det G/(\operatorname{tr}G)^{d-1}\) bounds the
incumbent ellipsoid. Choose a dyadic upper bound on its radius and on
its distance from \(c\). Every radius and inverse radius has polynomial
logarithmic height. A very thin cap is therefore charged by precision
bits, not supplied through an unknown condition number.

\section{3. A bounded feasibility
engine}\label{a-bounded-feasibility-engine}

We use one standard convex-optimization engine, with its arithmetic
contract exposed. Let a convex target in \(\mathbb R^m\) lie in a
written rational outer ball of radius \(R\). Suppose that at any
rational query an oracle either returns exact membership or a rational
central half-space containing the target.

The outward-rounded ellipsoid algorithm preserves containment and
decreases volume by a factor \(\exp(-c/m)\) per cut, for an absolute
\(c>0\). Consequently, after \[
 O\!\left(m^2\log\frac{2R}{r}\right)
 \tag{46.15}
\] iterations, it either has returned an exact rational member or can
conclude that the target contains no Euclidean ball of radius \(r\). All
center and shape-matrix precisions are polynomial in the displayed
logarithms and the input size; rational cuts are normalized before
updates. The center of a possible inner ball need not be known.

This is the containment, volume and bit-rounding content of Lemmas
2.1--2.3 and the argument following Theorem 3.1 in
\href{https://ir.cwi.nl/pub/10046/10046D.pdf}{Grötschel--Lovász--Schrijver,
The ellipsoid method and its consequences in combinatorial
optimization}, printed pages 173--177. We use its bounded radius-ball
conclusion, not a nonexistent general exact-feasibility oracle for thin
convex sets.

The physical cap has an exact rational separation oracle. Test its
linear inequalities and its quadratic bound. If \(q(x)>U\), convexity
gives the valid cut \[
 \nabla q(x)\cdot(y-x)\le U-q(x)<0
                      \qquad(y\in C_U).
 \tag{46.16}
\] Linear superlevel constraints can be added without changing this
interface. These cuts and the common balls from Section 2 are sufficient
for the support algorithm next.

\section{4. Actual rational support points and enclosing support
values}\label{actual-rational-support-points-and-enclosing-support-values}

Let a nonempty rational convex body satisfy \[
 B(b,\rho)\subset C\subset B(b,R),\qquad 0<\rho\le R,
 \tag{46.17}
\] with exact rational separation. For a rational objective
\(\ell(y)=a\cdot y+a_0\), choose rational \(C_a\ge\|a\|\). A constant
objective returns \(b\). Given rational tolerance \(\tau>0\), put \[
 \lambda_s=\min\left\{\frac14,
                    \frac{\tau}{8(1+C_aR)}\right\}.
 \tag{46.18}
\] Let \(h=\max_C\ell\) and let \(y_*\) be an analysis-only maximizer.
Convexity puts the ball \[
 B((1-\lambda_s)y_*+\lambda_s b,\lambda_s\rho)
                                                        \subset C.
\] On this whole ball, \[
 \ell(y)\ge h-\lambda_s C_aR-\lambda_s\rho C_a
                                      \ge h-\tau/4.
 \tag{46.19}
\] Thus every superlevel target \(C\cap\{\ell\ge t\}\) with
\(t\le h-\tau/2\) contains a ball of the known radius \(\lambda_s\rho\).

Run the bounded feasibility engine with that radius. Success returns an
actual rational feasible point; failure implies \(t>h-\tau/2\). Start
with lower value \(\ell(b)\), storing \(b\), and upper value
\(\ell(b)+C_aR\). Bisect: on success retain the point and raise the
lower endpoint; on failure lower the upper endpoint. Stop when their
difference is at most \(\tau/2\). The upper endpoint always exceeds
\(h-\tau/2\), so the returned point \(y\) obeys \[
 y\in C\text{ exactly},\qquad \ell(y)>h-\tau.
 \tag{46.20}
\] Answers in the narrow unresolved zone need not be monotone. The
invariant, rather than exact feasibility there, proves (46.20). The cost
is polynomial in written sizes and \(\log(1/\tau)\); neither \(R/\rho\)
nor \(1/\tau\) is enumerated.

Now allow the objective coefficients to lie in one ordered real number
field. Approximate the objective uniformly on the written outer ball to
error \(\tau/8\) by a rational one. Optimize that approximation to
additive error \(\tau/4\). The returned physical point is still rational
and exactly feasible, while its true objective is at least \(h-\tau/2\).
Compute a rational upper approximation to its true value with error at
most \(\tau/4\), then add \(\tau/2\). The resulting rational support
bound \(\beta_\ell\) satisfies \[
 h\le\beta_\ell\le h+3\tau/4.
 \tag{46.21}
\] All algebraic evaluations use one isolated embedding, with polynomial
bit precision. We have both objects needed below: an actual near-support
physical lift, and a certified upper support value.

\section{5. Relative image balls and an attained
triangle}\label{relative-image-balls-and-an-attained-triangle}

At one representative of a conjugate pair, write the real and imaginary
reading as \[
 F(x)=Dx+a,\qquad D:\mathbb R^d\longrightarrow\mathbb R^2.
 \tag{46.22}
\] Its coefficients lie in the one ordered real field \(\sigma(K^+)\).
Exact field rank tests distinguish a planar image from a segment. The
rank cannot be zero: a nonzero rational source direction has a nonzero
field image, and its value cannot vanish at an embedding.

A rational upper singular-value bound and positive lower bound for the
nonzero singular values turn (46.17) into relative image balls. In rank
two use \(DD^{\mathsf T}\): a positive lower bound for its determinant
divided by an upper bound for its trace bounds the smaller eigenvalue.
Rank one uses its nonzero direction. Exact field operations, root
isolation and dyadic square-root bounds give polynomial logarithmic
height. Hence write \[
 B(a_K,r)\subset K\subset B(a_K,R_K),\qquad r>0,
 \tag{46.23}
\] in its affine image space, with rational radii. The center may be
field-valued.

Assume first that the image is planar. Acquire extrema in the four
coordinate directions to additive error \(r/100\). If \(w_i\) is the
true width and \(W_i\) the attained width, then \[
 w_i-2r/100\le W_i\le w_i.
\] Choose the larger attained width \(W\), with actual image endpoints
\(q_0,q_1\). Since \(\max_iw_i\ge2r\), \[
 W\ge0.99\max_iw_i,\qquad
 \operatorname{diam}(K)\le\sqrt2\max_iw_i<2W.
 \tag{46.24}
\] Put \(d_0=q_1-q_0\), \(L_0=\|d_0\|\). Thus \(r<L_0\le2R_K\) and
\(\operatorname{diam}(K)<2L_0\). The computation uses \(L_0^2\), not an
adjoined square root.

The affine functional \[
 \nu(v)=\frac{\det(d_0,v)}{L_0^2}
\] has \(H_\nu=\max_{q\in K}|\nu(q-q_0)|\ge r/L_0\ge r/(2R_K)\). Two
support calls to error \(r/(100R_K)\) give an actual image point \(q_2\)
such that \[
 |\nu(q_2-q_0)|\ge49H_\nu/50>H_\nu/2.
 \tag{46.25}
\] With \(e_0=q_2-q_0\), write \(q=q_0+a'd_0+b'e_0\). The determinant
formula gives \(|b'|\le2\), and then \[
 |a'|L_0\le\|q-q_0\|+|b'|\|e_0\|\le6L_0.
\] Convexity puts the standard triangle with vertices
\((0,0),(1,0),(0,1)\) in the transformed body. Around
\(c_{\triangle}=(1/3,1/3)\), \[
 B(c_{\triangle},1/8)\subset K'
                         \subset B(c_{\triangle},16).
 \tag{46.26}
\] Both constants are deliberately loose.

The chart is well conditioned in the required bit sense: \[
 |\det(d_0,e_0)|\ge rL_0/2>r^2/2.
 \tag{46.27}
\] Its columns have norm at most \(2R_K\), so inversion needs polynomial
logarithmic precision in the original image-ball bounds. All chart
operations stay in the same ordered field. Its vertices are images of
actual rational feasible physical points; a nonempty triangle is not
guessed from support estimates alone.

\section{6. A finite outer polygon and exact segment
handling}\label{a-finite-outer-polygon-and-exact-segment-handling}

Translate the chart by \(c_{\triangle}\), so
\(B(0,1/8)\subset K_0\subset B(0,16)\). For rational \(0<\delta\le1/4\),
take a rational unit-direction net with mesh at most \[
 \tau_{\rm net}=\delta/2048.
\] For example, sample the rational parametrization \[
 \left(\frac{1-t^2}{1+t^2},\frac{2t}{1+t^2}\right),
 \qquad -1\le t\le1,
 \tag{46.28}
\] and its negative at rational spacing small enough for the desired
mesh. Its derivative has norm at most two. Include the coordinate
directions. There are \(O(1/\delta)\) directions with logarithmic
coordinate heights.

For each direction \(v\), acquire a rational support upper bound \[
 h_{K_0}(v)\le\beta_v\le h_{K_0}(v)+\varepsilon_{\rm net},
 \qquad \varepsilon_{\rm net}\le\delta/2048.
 \tag{46.29}
\] Let \(P_0=\bigcap_v\{x:v\cdot x\le\beta_v\}\). It contains \(K_0\). A
net direction near \(x/\|x\|\) bounds \(\|x\|\le32\) for \(x\in P_0\).
For any unit \(u\), choose a net vector within \(\tau_{\rm net}\). Then
\[
 \begin{aligned}
 u\cdot x
 &\le h_{K_0}(v)+\varepsilon_{\rm net}+32\tau_{\rm net}\\
 &\le h_{K_0}(u)+\varepsilon_{\rm net}+48\tau_{\rm net}\\
 &\le h_{K_0}(u)+\delta/8
 \le(1+\delta)h_{K_0}(u).
 \end{aligned}
 \tag{46.30}
\] The last inequality uses the inner radius \(1/8\). Support functions
characterize containment, so \(K_0\subset P_0\subset(1+\delta)K_0\). Map
back to obtain \[
 K_\sigma(U)\subset P_\sigma(U)
 \subset c_\sigma+(1+\delta)(K_\sigma(U)-c_\sigma),
 \qquad c_\sigma\in K_\sigma(U).
 \tag{46.31}
\] The center is the image of the actual triangle barycenter. Pairwise
line intersections, with exact feasibility tests, find the polygon
vertices in polynomial time. The normalized polygon is rational; after
mapping back its edges lie in the same ordered field.

For a segment, keep its exact affine line. Its relative inner ball gives
a positive lower bound \(r_t\) for its half-length in a chosen scalar
coordinate. Approximate its two endpoints from inside to error
\(r_t/100\), obtaining attained gap \(W\ge1.98r_t\). Normalize the
attained endpoints to \(0,1\). The true interval contains \([0,1]\) and
lies in \([-1/198,1+1/198]\). Around \(1/2\) it has inner radius
\(1/2\). Outer endpoint bounds to error at most \(\delta/4\) therefore
give the one-dimensional version of (46.31). No artificial transverse
thickness is introduced.

Construct each enclosure at one representative of a complex-conjugate
pair and mirror it. Mirror the local metric matrices later as well. This
makes the interpolation data compatible without relying on coincident
independent tie-breaking.

Real affine rounding is only a geometric device. It need not be
complex-linear and is not a change of the polynomial coefficient field
or module. All polynomial evaluations below use the original
\(w=\sigma(Y(x)-z)\).

\section{7. One extrapolation bound for every
metric}\label{one-extrapolation-bound-for-every-metric}

Suppose a real polynomial \(g\) of degree at most \(m\) has \(|g|\le1\)
on \([-1,1]\). Then \[
 |g(x)|\le T_m(x)\qquad(x\ge1).
 \tag{46.32}
\] To prove the normalization, use the nodes \(s_i=\cos(i\pi/m)\), in
descending order. For \(x>1\), the corresponding Lagrange basis
\(L_i(x)\) has sign \((-1)^i\). Since \(T_m(s_i)=(-1)^i\), \[
 T_m(x)=\sum_i(-1)^iL_i(x)=\sum_i|L_i(x)|.
\] Interpolation and \(|g(s_i)|\le1\) prove (46.32); the endpoint
follows by continuity.

Let \(Q\succeq0\) be feasible with point factor one on a convex set
\(K\), and let \(P\) satisfy (46.31) about \(c\in K\). For
\(y=c+(1+\delta)(x-c)\), \(x\in K\), the real polynomial \[
 p(t)=v(c+t(x-c))^{\mathsf T}Q
                           \overline{v(c+t(x-c))}
\] has degree at most \(2T\), and \(0\le p(t)\le1\) on \([0,1]\).
Convexity supplies that whole segment even when \(K\) is asymmetric.
Rescaling (46.32) gives the uniform bound \[
 \sup_P\phi_Q\le C_\delta,\qquad
 \phi_Q(w)=v(w)^{\mathsf T}Q\overline{v(w)},\qquad
 C_\delta=T_{2T}(1+2\delta).
 \tag{46.33}
\] This holds for every feasible \(Q\), independently of its eigenvalues
or coefficient sizes.

The useful quantitative estimate is \[
 \log C_\delta\le8T^2\delta.
 \tag{46.34}
\] Indeed \(T_m(x)=\cosh(m\,\operatorname{arcosh}x)\) for \(x\ge1\), \[
 \operatorname{arcosh}(1+2\delta)\le2\sqrt\delta,
 \qquad
 \log\cosh t=\int_0^t\tanh s\,ds\le t^2/2.
\] Thus the required padding is linear, rather than quadratic, in the
desired determinant accuracy. This inequality also applies to segments
and allows different centers at different places and grades.

\section{8. Coefficient conditioning fixed at the first positive
grade}\label{coefficient-conditioning-fixed-at-the-first-positive-grade}

We next acquire the metric on an enclosure, rather than presuming one.
All matrix bounds must be fixed before the energy search.

Use the physical inner ball \(B(c,r_0)\) from Section 2. Choose \(u\)
distinct rational \(t_j\in[-r_0/2,r_0/2]\) and one rational coordinate
direction \(e_1\). The field elements \[
 z_j=Y(c+t_je_1)-z,\qquad
 V=(v(z_0),\ldots,v(z_T))
 \tag{46.35}
\] are distinct, because the linear part \(Y_{\rm lin}(e_1)\) is
nonzero. The Vandermonde matrix is invertible in \(K\) and at every
embedding. These are actual real cap points, not necessarily lattice
points, and they remain in all caps subsequently searched.

For any positive \(Q\) feasible on an enclosing image, \[
 \sum_jv(\sigma z_j)^{\mathsf T}Q\overline{v(\sigma z_j)}
       =\operatorname{tr}\!\left(Q\,\sigma(\overline V V^{\mathsf T})\right)
       \le u.
 \tag{46.36}
\] The conjugation is important. A rational house bound on \[
 u\,\operatorname{tr}\!\left(
               (\overline V V^{\mathsf T})^{-1}\right)\in K^+
\] gives a common rational \(M\ge1\) with \(Q\preceq MI\). A house bound
may be obtained by summing absolute power-basis coefficients; no
algebraic maximum is needed.

Let \(R_{\rm img}\) bound every actual incumbent image in modulus.
Equation (46.31), with its center in the image, bounds every polygon by
\((1+2\delta)R_{\rm img}\). Fix a rational \(R_*\ge1\) exceeding this
bound. Define \[
 Q_0=\operatorname{diag}\left(\frac1{uR_*^{2j}}\right)_{j=0}^T,
 \quad
 \ell=\det Q_0=u^{-u}R_*^{-T(T+1)},\quad
 \lambda_*=\frac{\ell}{M^{u-1}}.
 \tag{46.37}
\] The matrix \(Q_0\) is feasible everywhere. The local determinant
maximum over the compact positive semidefinite feasible set is attained,
is at least \(\ell\), and has least eigenvalue at least \(\lambda_*\).
The same bound holds for \(Q_0\). Thus imposing \[
 \gamma I\preceq Q\preceq2MI,\qquad
 \gamma=\lambda_*/8,
 \tag{46.38}
\] does not change the optimum. The extra room in the upper bound will
make an interior-ball estimate simple.

All these numbers have polynomial bit height in \(d,N,T\) and the
original data. In particular the common matrix conditioning comes from
actual cap points and remains valid for every acquired polygon, even
when its chart changes with energy. For a written rectangle one can
instead use \(u\) rational real nodes inside a fixed positive width
floor; this is the simpler conditioning construction of Chapter 45.

\section{9. Exact edge separation with rational matrix
cuts}\label{exact-edge-separation-with-rational-matrix-cuts}

For \(Q\succeq0\), write \(Q=C^*C\). Then \[
 \phi_Q(w)=\|C\overline{v(w)}\|^2
\] is a sum of squared absolute antiholomorphic polynomials, so it is
subharmonic. Its maximum on a planar polygon occurs on the boundary. On
each edge its affine real parametrization makes \(\phi_Q-1\) a real
polynomial of degree at most \(2T\). A segment is tested on its whole
one-dimensional interval.

For rational edges, exact square-free extraction and real-root isolation
decide whether this polynomial is positive anywhere. Signs are constant
between consecutive roots; include the interval endpoints. If a strict
violation exists, a rational parameter with positive value can be found.
Its bit size is polynomial: the discriminant of a square-free integer
polynomial, together with a root-modulus bound, gives an
inverse-exponential lower bound on distinct-root separation in the
coefficient bit size and degree. Sturm subdivision visits polynomially
many occupied intervals. See Sections 4--6 of
\href{https://who.paris.inria.fr/Elias.Tsigaridas/files/emt-lncs-2006.pdf}{Emiris--Mourrain--Tsigaridas,
Real Algebraic Numbers: Complexity Analysis and Experimentation}.

Edges transported from the geometric chart have coefficients in one
ordered real field. Retain its primitive element, minimal polynomial and
isolating interval. Exact sign sampling then has only one edge variable
and this one field parameter. The query matrix is fixed rational data,
not a block of quantified variables. Fixed-dimensional real-algebraic
methods therefore have polynomial numerical-degree, field-degree and bit
cost here; their sampling and bit interfaces are developed in
\href{https://www.math.purdue.edu/~sbasu/raag_survey2011_final-sep4-2014.pdf}{Basu's
September 2014 survey, Sections 2.2 and 2.5}.

An algebraic violating point must still produce a rational cut. In the
\(u^2\) real coordinates of a Hermitian matrix, write its evaluation as
\(a\cdot X\), with \[
 a\cdot Q=1+\Delta,\qquad \Delta>0.
\] The algebraic witness has polynomial degree and height. Value
isolation, or a root bound for the reciprocal of the nonzero number
\(\Delta\), gives a positive rational lower bound with polynomial bits.
Test an outer coordinate ball \(\|X\|\le R_Q\) first. Approximate \(a\)
rationally with error allowance \[
 \|\widetilde a-a\|\le\varepsilon_a,\qquad
                       2R_Q\varepsilon_a<\Delta.
\] Then the rational inequality \[
 \widetilde a\cdot X\le1+R_Q\varepsilon_a
 \tag{46.39}
\] holds for every feasible matrix and is violated at \(Q\). Its central
weakening is a valid ellipsoid cut. This explicitly pays for small
positive violations; there is no implicit algebraic separation oracle of
unbounded precision.

The matrix bounds (46.38) are tested by rational symmetric elimination,
using realification for Hermitian matrices. A failure supplies a
rational negative quadratic witness, hence a linear cut. Fraction-free
elimination has polynomial bit cost; it does not enumerate all principal
minors.

\section{10. Determinant cuts and a guaranteed interior
ball}\label{determinant-cuts-and-a-guaranteed-interior-ball}

Fix one polygon or segment and let \(D_{\max}\) be its maximum
\(\det Q\) under the point bound. For a rational determinant threshold
\(t>0\), consider \[
 {\cal A}_t=\{Q:\gamma I\preceq Q\preceq2MI,\
                       \phi_Q\le1,\ \det Q\ge t\}.
 \tag{46.40}
\] It is convex by concavity of \(\log\det\). First apply the exact
matrix and edge tests. If they pass and \(\det Q\ge t\), we have an
exact rational member. If instead \(\det Q<t\), every \(X\in{\cal A}_t\)
satisfies \[
 \det(Q^{-1/2}XQ^{-1/2})>1,\qquad
                       \operatorname{tr}(Q^{-1}X)>u.
\] Arithmetic--geometric mean therefore gives the rational central cut
\[
                       \operatorname{tr}(Q^{-1}X)\ge u.
 \tag{46.41}
\] Only the rational inverse is computed. Neither logarithms nor matrix
square roots enter the algorithm.

Use the \(m_0=u^2\) real matrix coordinates consisting of diagonal
entries and real and imaginary parts above the diagonal. Coordinate
error \(e\) gives a matrix error \(E\) with \(\|E\|_{\rm op}\le2\|e\|\).
For rational \(0<\eta\le1/4\), put \[
 a=\frac{\eta}{4u},\qquad L_{\rm ev}=uR_*^{2T},\qquad
 r_Q=\min\left\{\frac a{4L_{\rm ev}},
                   \frac{a\lambda_*}{4},\frac M4\right\}.
 \tag{46.42}
\] Let \(Q^*\) be an analysis-only optimum, and consider
\(Q_s=(1-a)Q^*\). Every coordinate perturbation of norm at most \(r_Q\)
obeys \[
 \phi_{Q_s+E}\le1-a+2r_QL_{\rm ev}\le1-a/2,
\] and stays strictly within the matrix bounds. Moreover \[
 Q_s+E\succeq(1-3a/2)Q^*,
\] so Bernoulli's inequality gives \[
 \det(Q_s+E)\ge(1-3a/2)^uD_{\max}
                \ge(1-3\eta/8)D_{\max}
                >(1-\eta)D_{\max}.
 \tag{46.43}
\] Thus every threshold \(t\le(1-\eta)D_{\max}\) has a full coordinate
ball of the known radius \(r_Q\) inside \({\cal A}_t\). Its center is
not required. All radius logarithms are polynomially bounded.

The feasible matrices lie in a coordinate ball of radius \(4uM\). Apply
the bounded engine of Section 3 with this radius and (46.42). It returns
either \[
 \begin{array}{ll}
 {\rm YES}:&Q\text{ rational, exactly feasible, }\det Q\ge t,\\
 {\rm FAIL}:&t>(1-\eta)D_{\max}.
 \end{array}
 \tag{46.44}
\] Each call makes \(O(u^4\log(8uM/r_Q))\) cuts, with polynomial bit
precision. A FAIL is not claimed to decide emptiness near the optimum.

Start determinant bisection with lower value \(\ell\), storing \(Q_0\),
and upper value \(M^u\). On YES raise the lower endpoint and store its
matrix; on FAIL lower the upper endpoint. Stop when the interval width
is at most \(\eta\ell\). The upper endpoint always exceeds
\((1-\eta)D_{\max}\), while the lower endpoint has an actual feasible
witness. Consequently \[
 (1-2\eta)D_{\max}\le\det Q_{\rm loc}\le D_{\max}.
 \tag{46.45}
\] The number of threshold calls is \(O(\log(2M^u/(\eta\ell)))\). It is
polynomial in written heights, not in \(1/\ell\). No monotonicity of the
unresolved YES/FAIL zone is needed.

This proves the polynomial-degree rectangle improvement already: a
rectangle has four edges, so the entire local supplier has cost
polynomial in \(T\), the heights and \(\log(1/\eta)\). The same
statement holds for a polygon with its number of edges and
coefficient-field degree charged.

\section{11. One field matrix and the ordinary
determinant}\label{one-field-matrix-and-the-ordinary-determinant}

The local optimizers have so far been independent Hermitian matrices.
They must now be assembled into one matrix over \(K\). Choose one
representative of each conjugate pair of embeddings throughout the
geometric and local optimization steps, and mirror its polygon and
matrix at the other embedding.

Let \(m_\sigma^P=1/D_{\max,\sigma}\) be the best local coefficient
determinant on the acquired polygon. For an internal rational accuracy
\(0<\vartheta\le1/4\), use \[
 \eta=\frac{\vartheta}{32N},\qquad
 \epsilon=\frac{\vartheta}{32Nu},\qquad
 \kappa=\frac{1+\epsilon}{1-\epsilon}.
 \tag{46.46}
\] The preceding algorithm gives exact rational local matrices
\(Q_{\sigma,\mathrm{loc}}\), with \[
 m_\sigma^P\le r_\sigma:=(\det Q_{\sigma,\mathrm{loc}})^{-1}
       \le \frac{m_\sigma^P}{1-2\eta}.
 \tag{46.47}
\]

The archimedean interpolation is explicit. If an entry has desired
values \(q_k\) at \(\zeta\mapsto\zeta^{2k+1}\), its power coefficients
are \[
 c_j=\frac1N\sum_{k=0}^{N-1}q_k\zeta^{-(2k+1)j},
                  \qquad 0\le j<N.
 \tag{46.48}
\] The conjugacy conditions make these coefficients real. Approximate
them by rational numbers, including the root-of-unity evaluations, to
error at most a fixed small multiple of \(\epsilon\gamma/(Nu)\).
Hermitian symmetrization then gives one \(\widehat Q\in K^{u\times u}\)
with operator error at most \(\epsilon\gamma\) at every place. Use a
common lower \(\gamma\) from Section 8. Since each local matrix is at
least \(\gamma I\), \[
 (1-\epsilon)Q_{\sigma,\mathrm{loc}}
 \preceq\sigma(\widehat Q)
 \preceq(1+\epsilon)Q_{\sigma,\mathrm{loc}}.
\] Set \[
 Q=\frac{\widehat Q}{1+\epsilon},\qquad H=Q^{-1}.
 \tag{46.49}
\] This is positive, and its evaluation factor is at most one on every
polygon. Its exact field entries have polynomial height. Moreover
\(\det\sigma(H)\le\kappa^u r_\sigma\).

Ordinary determinants multiply over \textbf{all} \(N\) embeddings,
counting both members of a conjugate pair: \[
 \det G_{\Lambda,H}
       =K_\Lambda\prod_\sigma\det\sigma(H).
 \tag{46.50}
\] There is no physical-dimension exponent in this formula. Put \[
 D_P^*=K_\Lambda\prod_\sigma m_\sigma^P,\qquad
 D_P=K_\Lambda\kappa^{Nu}\prod_\sigma r_\sigma.
 \tag{46.51}
\] The first number is also the infimum over compatible field matrices:
one direction is immediate, and the reverse follows by the interpolation
and downward scaling above with arbitrarily small positive error. Thus
compatibility does not introduce a hidden gap between independent local
optima and the compatible infimum. The second number is an exact
rational certificate. Equations (46.46)--(46.50) give \[
 \det G_{\Lambda,H}\le D_P,\qquad
 D_P^*\le D_P\le(1+\vartheta)D_P^*.
 \tag{46.52}
\] Indeed the logarithm of the extra factor is at most
\(3Nu\epsilon+4N\eta=7\vartheta/32<\vartheta/2\), and
\(e^{\vartheta/2}\le1+\vartheta\) in this range.

Now compare the acquired polygons with the actual images. The uniform
inequality of Section 7 applies to every feasible matrix, including an
optimal one. If \(Q\) is feasible on \(K_\sigma(U)\), then
\(Q/C_\delta\) is feasible on \(P_\sigma(U)\). Consequently \[
 D_*(U)\le D_P^*(U)\le C_\delta^{Nu}D_*(U).
 \tag{46.53}
\] For the accuracy \(\theta\) in the theorem choose \[
 \delta=\frac{\theta}{32NuT^2},\qquad
 \vartheta=\theta/4.
 \tag{46.54}
\] Since \(\log C_\delta\le8T^2\delta\), the final certificate satisfies
\[
 \begin{split}
 D_*(U)\le D(U):=D_P(U)
 &\le(1+\theta/4)e^{\theta/4}D_*(U)\\
 &\le e^{\theta/2}D_*(U)
 \le(1+\theta)D_*(U).
 \end{split}
 \tag{46.55}
\] The metric itself already has point factor one. The factor
\(C_\delta\) is used to compare optimal values, not to assume a further
unverified evaluation bound.

The number of polygon edges is \(O(NuT^2/\theta)\) per place under the
elementary net construction. Every optimization and interpolation
operation is polynomial in that number and the written heights. This
proves (46.7), with numerical \(1/\theta\) charged. For a written
rectangle the polygon approximation is omitted, giving logarithmic
accuracy dependence.

\section{12. Searching original grades without scanning their numerical
values}\label{searching-original-grades-without-scanning-their-numerical-values}

The exact image optimum is nondecreasing in \(U\): enlarging the cap
only adds evaluation constraints. The certificates produced by rounded
optimizers and changing polygon charts need not be monotone. A
stronger-margin argument is sufficient.

At a positive-volume grade declare YES precisely when the exact rational
certificate \(D(U)\) is below one. Store the local matrices for each
YES. Use YES as a convention for an empty or tangent cap, after
performing the exact direct tangent check described in Section 2. This
convention is for grade search only; it does not manufacture a
polynomial equation on an empty body.

Suppose a branch contains a nonzero original first \(x_*\), of grade
\(\mu=k_*/D_q\), and satisfies (46.8). For every queried positive-volume
grade \(U\le\mu\), \[
 D(U)\le(1+\theta)D_*(U)
       \le(1+\theta)D_*(\mu)<1.
 \tag{46.56}
\] Thus every query at or below the true grade returns YES. This
conclusion holds regardless of the optimizer's behavior above that
grade.

Use integer endpoints \(\mathrm{lo}=0\) and \(\mathrm{hi}=K_{\max}+1\),
with the latter a formal NO sentinel. At an interior midpoint raise
\(\mathrm{lo}\) on YES and lower \(\mathrm{hi}\) on NO. Every actual NO
lies above \(k_*\), so the invariant is \(\mathrm{hi}>k_*\). At
termination, \[
 \mathrm{lo}=\mathrm{hi}-1\ge k_*.
 \tag{46.57}
\] The final YES therefore contains the first. If the first is the real
tangent point it was already checked; otherwise the final YES is a
positive-volume cap with stored feasible matrices. There are
\(O(\log(2+K_{\max}))\) queries. The algorithm does not claim to locate
the largest passing grade.

This is an instance of a useful distinction. Exact monotonicity belongs
to the underlying best-value function. The algorithm uses an
approximation with a uniform factor and a margin at the unknown target.
That margin makes all lower queries reliable, which is enough for
bisection. No numerical scan of binary-high grades is introduced.

A branch without the stated margin is still processed on the same clock.
It may yield no passing cap, or valid words that do not include a first.
A bank is charged by its actual size; the completeness promise is that
at least one member contains a first and passes the margin. Formation of
a chamber bank and passage of the metric test are separate hypotheses.

\section{13. From the acquired metric to all original words in the
cap}\label{from-the-acquired-metric-to-all-original-words-in-the-cap}

It remains to explain why the determinant test gives a complete reader,
rather than merely an attractive coefficient norm.

For the final passing cap, (46.49) supplies an actual rational marked
lattice \((\Lambda,q_H)\) with ordinary determinant below one. Its
average normalized squared slope is below one, so the complete canonical
filtration has a nonzero strict prefix consisting of all slopes below
one. The algorithm of
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31} computes that prefix, with its developed bounded correct-output or
recognized-failure contract. Multiplication by \(\zeta\) is an integral
isometry of the coefficient lattice; uniqueness of the canonical
filtration makes the prefix an \(R\)-submodule. The real-field
implementation uses the corresponding restriction of scalars, changing
the native rank by at most a factor two.

Fix any original word \(x\) in the processed cap. Evaluation is the
actual integral map \[
 \operatorname{ev}_x:\Lambda\longrightarrow R,\qquad
                  P_0\longmapsto P_0(Y(x)).
 \tag{46.58}
\] It is a contraction at every archimedean place by (46.6). A nonzero
image is an integral ideal of \(R\), whose normalized squared scale in
the standard output metric is at least one.

Here is why this forces the \textbf{whole} strict prefix to vanish. On
its first semistable piece of squared slope \(\lambda<1\), a nonzero
evaluation image would be a rank-one quotient. Semistability and the
determinant identity for a saturated kernel imply that the quotient's
normalized squared scale is at most \(\lambda\). The contraction can
only decrease its determinant when it is mapped to the output ideal.
That would give a nonzero integral ideal of scale below one, a
contradiction. Evaluation therefore kills this first piece. It descends
through its orthogonal quotient, with the same contraction bound, and
the argument repeats on each subsequent piece of slope below one. This
is the complete-prefix evaluation argument developed in Chapters 43--45;
it does not assume that separately short coefficient vectors span the
prefix.

Choose a nonzero polynomial \(P_0\) from the acquired prefix. It has
degree at most \(T\) and vanishes on every original word in the cap.
List its complete set of roots in \(K\), using exact number-field
polynomial algorithms with the degree, field degree and coefficient
heights charged. There are at most \(T\) distinct roots. For each root
apply the exact rational inverse of \(Y\), and test \[
 x\in\mathcal S,\qquad x\in P,\qquad 0<q(x)\le U.
 \tag{46.59}
\] Reject roots outside the packing image, nonmembers and the original
zero word. The test \(q(x)>0\) expresses that last condition in an
affine coordinate chart, whose coordinate origin need not be the
original zero. A nonzero constant polynomial has no roots and is a fully
paid empty branch. The surviving list contains every nonzero original
word in the cap and contains only genuine original cap words. The
cardinality bound before discarding zero is still \(T\).

The reader is complete on the successful canonical-filtration event.
Every reported word is independently verified by (46.59), even when a
preceding randomized step misses its completeness event. Evaluate the
exact original objective on all reported words and retain the least
value. Under (46.8) on one first-bearing branch, that value is the true
original minimum. Every tied minimum in a processed passing cap is
retained; a complete global tie list requires the corresponding coverage
and passing promise for all ties.

The coefficient rank is \(u=T+1\). Using the conservative established
canonical-filtration bound, the final call has cost \[
 \exp\!\left(O\!\left(u^4\log^2(2N)+u^8\right)\right)
       \operatorname{poly}\bigl(\text{acquired written height},
                                \log(1/\delta_{\rm fail})\bigr).
 \tag{46.60}
\] The field-root and inverse-source operations have their established
polynomial cost in numerical degrees and written heights. The
module-acquisition cost (46.10) is separate. There is one final
canonical call per processed chamber, not one at each grade query. If
earlier preprocessing or a bank uses random or quantum steps, charge
their confidence budgets separately; allocate the final filtration
failure over the bounded bank. No favorable branch is postselected
without its probability being paid.

\section{14. A non-tangent same-cap
comparison}\label{a-non-tangent-same-cap-comparison}

A small Gaussian example shows that keeping the full convex shape can
matter even in degree one. It is a geometric control, not a hard-family
shortest-word theorem.

Take \(R=\mathbb Z[i]\), original objective \(q(x)=|x|^2\), field center
\(z=1\), and \(T=1\). Write \(w=x-1=s+it\), and impose the rational
octagon \[
 |s|,|t|\le\frac37,\qquad |s+t|,|s-t|\le\frac35.
 \tag{46.61}
\] Its vertices have coordinate magnitudes \(15/35\) and \(6/35\). It
contains the centered disk of squared radius \(9/50\), and is contained
in the centered disk of squared radius \[
 R_{\rm out}^2=\frac{261}{1225}.
 \tag{46.62}
\] The original incumbent \(x=2\) has grade four. On this entire
octagon, \[
 \max q(x)=\frac{2536}{1225}<4,
 \qquad
 \min_{x\in P}q(x)=\frac{16}{49}<1.
 \tag{46.63}
\] Thus \(C_4\) is exactly the octagon, and the first word is not a
tangent point. The only Gaussian integer in it is \(x=1\): its real part
must lie in \([4/7,10/7]\) and its imaginary part in \([-3/7,3/7]\).

For the coefficient basis \((1,w)\), take \[
 H=\operatorname{diag}\left(2,\frac{522}{1225}\right).
 \tag{46.64}
\] Its evaluation factor is \[
 \frac12+\frac{|w|^2}{2R_{\rm out}^2}\le1.
\] The degree-one integer-valued coefficient module is the ordinary
Gaussian coefficient module, with baseline determinant one. Therefore \[
 \det G_{\Lambda,H}
       =\left(\frac{1044}{1225}\right)^2,\qquad
 \frac54\left(\frac{1044}{1225}\right)^2<1.
 \tag{46.65}
\] The full-shape supplier passes with accuracy \(\theta=1/4\).

Compare this with \textbf{any} enclosing rectangle at this same cap,
allowing arbitrary center and orientation. Since the octagon contains a
centered disk of radius \(r=\sqrt{9/50}\), both half-widths \(A,B\) of
that rectangle are at least \(r\). Translation of the degree-one
polynomial basis has determinant one, and rotation has determinant of
modulus one. In centered rectangle coordinates, reflection averaging
reduces an optimal inverse metric to \(\operatorname{diag}(a,b)\).
Feasibility is exactly \(a+b(A^2+B^2)\le1\). Maximizing \(ab\) gives the
best local coefficient determinant \[
 4(A^2+B^2)\ge8r^2=\frac{36}{25}>1.
 \tag{46.66}
\] Thus no degree-one point-factor-one metric on an enclosing rectangle
at \(U=4\) passes. This does not assert failure of every rectangle at
other grades. The example can be solved directly without quantum
computation; its purpose is to distinguish the newly acquired full-shape
class from its rectangle relaxation.

\section{15. Costs, attribution and the remaining
condition}\label{costs-attribution-and-the-remaining-condition}

The inputs to every complexity statement include the actual rational
source, the original Gram, all linear inequalities, packing and inverse
maps, the field center, the numerical degree and the written rational
accuracy. Physical dimension \(d\), field degree \(N\), coefficient rank
\(u=T+1\), and the number of written inequalities play different roles
and have been kept separate.

For a supplied coefficient module, all support, polygon, edge, matrix
and grade-search operations cost \[
 \operatorname{poly}\bigl(d,N,T,1/\theta,\beta\bigr),
 \tag{46.67}
\] with a fixed exponent on original written height. The rectangle
metric supplier has instead polynomial dependence on \(\log(1/\theta)\).
A rational \(\theta\) may have a short encoding and a huge reciprocal:
the general-projection statement charges its numerical reciprocal, not
merely its encoding. For fixed or inverse-polynomial accuracy this is a
polynomial classical formation cost. Scalar-packing module formation
retains (46.10); the native unary module has its better
polynomial-degree acquisition. The final quantum cost is (46.60), and
all bounded banks and repeated confidence budgets multiply or add as
explicitly stated.

The full-class optimum here means the class of compatible univariate
coefficient metrics with point factor one on each exact complex image.
It does not mean an unrestricted metric using additional cap
correlations, a coefficient module known only on the finite first shell,
or an automatically passing metric. Every original cap is eligible for
acquisition; minimum recovery still requires the stated determinant
margin.

Several ingredients have established predecessors. The general
compatible optimal-design viewpoint and constant-degree capture appear
in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/OPTIMAL_DESIGN_ON_CAPS_AND_CONSTANT_DEGREE_CAPTURE.md}{Optimal
design on caps and constant-degree capture} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/OPTIMAL_DESIGN_FOR_AUTOMATIC_MIXED_RELATION_CAPTURE.md}{Optimal
design for automatic mixed-relation capture}.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ACTUAL_ANGULAR_SECTOR_MOMENTS_AND_QUANTUM_EQUATION_GATES.md}{Actual
angular sectors: compact moments and a valid equation gate}, Section 4,
already uses radial Chebyshev extrapolation from an inner ball, with a
coarse \((5/\rho)^T\) conditioning bound. This chapter does not
introduce that method. Its additional quantitative composition is a
relative-dilation approximation of the exact projected body, a uniform
bound for every feasible \(Q\), and a controlled near-optimal
\textbf{ordinary} determinant after common-field synthesis.

The support construction uses the standard rounded ellipsoid theorem
cited in Section 3, while Section 9 uses polynomial-time real-root
isolation and fixed-dimensional algebraic sampling. The integral module,
complete canonical-prefix evaluation lemma and fully priced original
root reader are developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/ACQUIRING_RECTANGLE_METRICS_AND_RECOVERING_ORIGINAL_WORDS.md}{Chapter
45}. The passage from an original cap to an acquired equation is
therefore concrete: form the actual module, acquire the actual projected
shape, optimize and certify its compatible metric, and test the
resulting determinant. Whether a given high-minimum source passes that
final test remains a separate mathematical question.

\chapter{47. Finite-cap arithmetic certificates and original-word
recovery}\label{finite-cap-arithmetic-certificates-and-original-word-recovery}

Working Chapter 47, 11 December 2026.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/CONVEX_ORIGINAL_CAPS_AND_ACQUIRED_EQUATIONS.md}{Chapter
46} acquired a metric whose evaluation bound holds throughout a
continuous convex cap. Actual lattice words satisfy additional
arithmetic inequalities: an integer \(t\) always has \(t(t-1)\ge0\),
although the real interval between zero and one does not. This chapter
uses such information in a finite polynomial certificate and retains the
exact original source and objective.

There are now two acquired outcomes. A passing metric has a complete
original-word algorithm: a canonical prefix, a scalar affine-ball list,
or a small physical-fiber search. In a specifically constructed
scalar-menu class, every failed test instead supplies exact rational
normalized positive moment data whose original mean energy is at most
the queried grid grade plus one quarter of the grade spacing. This
second outcome is obtained by an explicit classical convex computation,
without assuming a representing measure or a hidden shortest shell.

The moment data have further exact terminals. Small covariance rank
leads to an original closest-vector problem; flat moments admit complete
atom extraction; a negative polynomially weighted integer gap gives an
original-valid cut. Two additional tests acquire a scalar
inverse-covariance metric or an integral content-normalized statistic
from the same query. When their measured gates pass, complete unary
lists and actual original inverses return a competitor or a cap-valid
cut negative at that unchanged query. We prove the formation, readout
and bit costs, with every zero exclusion, false candidate and
list-completeness error charged. For the homogeneous marked-lattice
task, a certified score frame also gives one orbit-constant quartic tag
with a complete inverse on every written small affine tag plane. A
controlled first covariance replacement retains one projector statistic
at rank at most eight; cuts obtained from a later replacement are still
tested at the unchanged original query. A primitive-domain version
reduces the tag modulus to a linear function of the certified score
bound while retaining every first. Covariance objectives can be
optimized before exact low-rank compression, and small positive
conjugate labels give a separate complete linear-fiber reader.

A separate complete-list theorem now handles every fixed native rank and
every fixed multiple of the least squared canonical slope, at arbitrary
rational targets. It applies to nonfree modules and arbitrary positive
rational invariant metrics. Its equations, dyadic residue covers and
original affine lifts are acquired from the input. Section 19H proves
this full fixed-rank result from the earlier unary, projective and curve
constructions. The rank and radius multiple are fixed before the degree
varies; the parameter constants can be extremely large and give no
practical efficiency or unrestricted high-minimum guarantee.

A weighted coefficient bank also gives a quantified growing unary
cutoff, with a general quasipolynomial clock and an absolute exponent on
the original input height. Combining its complete list with the primary
independent-vector and closest-vector routines yields an approximation
guarantee on every unary input. The SVP branch is exact if its complete
cutoff list contains a nonzero point; the CVP branch is exact if its
complete cutoff list contains any point. The fallback carries the
explicit length factor, not an unrestricted exact-minimum claim.

A shared finite menu also makes the homogeneous rank-two cutoff tend to
infinity, with a uniform quasipolynomial clock and an absolute
original-height exponent. Its full multihomogeneous value lattice
protects saturated lines through their actual content ideals; both the
binary equation and every resulting unary list are paid at the same
cutoff. It gives an all-input rank-two SVP length factor tending to zero
relative to the field degree. This predecessor by itself is not a
growing affine rank-two theorem; Section 19I supplies the later all-rank
growing cutoff and approximation result. Neither gives unrestricted
exact minimum recovery.

Mixed bracket forms give a further fixed-radius extension. A supplied
geometrically integral spanning curve admits complete line lists at
every fixed determinant multiple. Without a supplied curve, the
resulting homogeneous bounds are every fixed ratio below \(\exp(5/6)\)
in rank three and below \(\exp(3/4)\) in every fixed native rank. An
actual tag-one construction also gives complete affine balls through
\(1.34\,s_1(L)\) in rank two and \(1.28\,s_1(L)\) in higher fixed ranks,
at arbitrary rational targets. Section 19H removes these numerical
radius restrictions for every fixed native rank, using a dichotomy on
the acquired joint variety. Section 19H alone gives a fixed-multiple
theorem; Section 19I separately supplies uniform growing affine cutoffs
and improves the approximation factors.

Section 19I then converts complete affine lists into Gaussian sampling
on every canonical prefix, including unequal slopes. Pooling all
quotient cuts gives approximation of arbitrary-target CVP and all
ordinary successive minima. For unary inputs the explicit cutoff
improves the length factor to \(O_\varepsilon(N/R_\varepsilon(N))\). A
separate height reduction and budgeted uniform program give every fixed
native rank an input-reported affine cutoff with a uniformly diverging
worst-case lower bound, and an all-input \(o_r(N)\) length
approximation, at \(2^{O_r(L^2w(N))}\operatorname{poly}_r(\beta)\),
where \(L=\lceil\log_2(2N)\rceil\) and any efficiently computable
\(1\le w(N)\le L\) tends to infinity. The reported cutoff is not
asserted to equal \(w(N)\). These conclusions still leave unrestricted
exact minima and practical running times open.

The ordinary physical certificate degree, the native coefficient rank
and the original binary height remain separate. Metric and moment
acquisition are classical after the stated source data are present.
Their original-word algorithms use the quantum constructions already
developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/EXACT_CANONICAL_FILTRATIONS_BY_ELEMENTARY_MODIFICATIONS.md}{Chapter
31}, the complete unary decoder, and the charged ordinary CVP
algorithms. No new quantum primitive is introduced.

The distinction between a competitor and a first is essential. A
candidate through the unknown first grade is a first; a candidate
through a larger trial grade need not be. The chapter gives robust grade
search when a first-bearing metric margin is proved. It does not
guarantee low rank, flatness, a passing covariance/content gate, a
useful negative localizer or a bounded number of refinements on every
failed test. These are the remaining requirements for turning the new
acquired data into unrestricted exact minimum recovery.

\section{1. Sources, targets, and three different
dimensions}\label{sources-targets-and-three-different-dimensions}

Let \[
 K=\mathbb Q(\zeta_{2N}),\qquad
 R=\mathbb Z[\zeta_{2N}],\qquad N\ge2\text{ dyadic},
 \qquad \operatorname{av}=N^{-1}\operatorname{Tr}_{K/\mathbb Q}.
 \tag{47.1}
\] An attained rational affine lattice \(\mathcal L\) is supplied by an
offset and an ordinary integral basis. Use its actual integer
coordinates \(y\in\mathbb Z^d\). The unchanged original objective is \[
 q(y)=E+(y-p)^{\mathsf T}G(y-p),\qquad
 G=G^{\mathsf T}>0,\quad E\ge0,
 \tag{47.2}
\] with rational data. A written rational polytope \(P\) specifies the
branch, and \[
 C_U=P\cap\{q\le U\},\qquad 0\le U\le U_{\max}.
 \tag{47.3}
\] The positive incumbent \(U_{\max}\) is written; its attaining
original word may belong to another branch. Exact affine equalities may
first be eliminated. A zero-dimensional source is tested directly. No
continuous interior or actual point in \(C_U\) is assumed.

A rational affine packing \(Y:\mathbb Q^d\to K\) is injective, and its
exact inverse on its image is retained. The constructions in Chapters
43--46 supply this interface also for ordinary lattices without a
pre-existing field action. The packed additive source need not be an
ideal.

Initially use a nonconstant polynomial \(g\in K[X]\), of degree \(D\), a
field center \(z\), and the feature \[
 v(y)=\bigl(1,g(Y(y))-z,\ldots,(g(Y(y))-z)^T\bigr)^{\mathsf T}.
 \tag{47.4}
\] Put \(e=DT\), \(u=T+1\), and choose a separate integer \(s\ge e\).
The relevant sizes are

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Quantity & Meaning \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(d\) & ordinary physical source dimension \\
\(N\) & degree of the packing field \\
\(u=T+1\) & native rank of the coefficient module \\
\(Nu\) & ordinary coefficient dimension \\
\(2s\) & maximum degree of the positivity certificate \\
\(W=\binom{d+s}{s}\) & size of its real monomial Gram matrix \\
\end{longtable}
}

Increasing \(s\) does not enlarge the coefficient rank \(u\). Increasing
\(T\) does. Both costs will be charged.

Fix a protected subset \[
 \mathcal A\subseteq\mathcal L\cap C_{U_{\max}}.
 \tag{47.5}
\] The set need not be enumerated. It may be the whole actual cap, or
only the original firsts remaining after explicitly saved exceptions.
Supply written rational polynomials \(h_1,\ldots,h_m\), of degree at
most \(2s\), with proofs that \[
 h_j(y)\ge0\qquad(y\in\mathcal A).
 \tag{47.6}
\] These polynomials, their sign justifications, the target subset and
the budget are fixed before the energy search.

Here is the main conditional guarantee. For the bounded class
constructed below, let \(D_M^*(U)\) be its optimal ordinary coefficient
determinant. If a branch protects an original first of grade \(\mu\) and
\[
 D_M^*(\mu)<1-2\eta,\qquad 0<\eta\le\tfrac14,
 \tag{47.7}
\] the algorithm recovers an original minimum at the stated finite cost.
For the scalar and conjugate-feature terminals, explicit larger
thresholds replace one. The algorithm does not need \(\mu\), a named
protected word, or a test recognizing an occupied branch.

\textbf{Acquired alternative at every queried grade.} Under the actual
source and scalar-fiber interfaces of Section 12, choose the structural
floors, budgets and independent radial budget as in Section 13. At every
original grid grade \(U\), a bounded classical computation returns
either a passing scalar menu or an exact rational functional \(\ell\)
satisfying \[
 \ell(1)=1,\qquad M_s(\ell)\succeq0,\qquad
 \ell(q)\le U+\frac1{4D_q}.
\] Here \(M_s(\ell)\) records the values \(\ell(y^{\alpha+\beta})\) for
monomials of degree at most \(s\), and \(D_q\) clears the objective in
the actual integer source coordinates. Its positivity means that
\(\ell(p^2)\ge0\) through degree \(2s\); it does not by itself give a
probability measure on original words. Sections 13--15 prove
acquisition; Sections 16--19C develop the original word-or-cut
terminals, with each complete-list confidence and cap-validity scope
stated separately. The budget is constructed for this theorem, rather
than being an arbitrary previously chosen finite budget.

\section{2. Acquiring arithmetic inequalities and retaining
exceptions}\label{acquiring-arithmetic-inequalities-and-retaining-exceptions}

An affine reading \(\ell\) is integral on \(\mathcal L\) precisely when
its value at the supplied offset and its values on the difference basis
are integers. This is an exact rational test. For every written integer
\(k\), \[
 (\ell-k)(\ell-k-1)\ge0
 \tag{47.8}
\] on all source words. Products of these gaps, squares, and nonnegative
branch clauses are permitted when their degree and expanded list size
are charged. A complete gap list over a numerical range \([-B,B]\) costs
\(O(B+1)\) per reading; binary length alone does not pay that
enumeration. Section 17 later gives a different operation: exact
separation of all integer indices in a dual moment query, without
writing that entire primal predicate bank.

The published singleton-chamber construction supplies short integral
readings with polynomial numerical first-word range on its declared
successful preprocessing event. This is useful input to (47.8). It does
not supply the actual values of those readings at the isolated word.

There is a second source of predicates that is valid only on firsts.
Here ``first'' means a nonzero minimum of the original homogeneous
lattice, even when the current branch is an affine section. For an
affine or constrained original optimization problem, the move must
preserve that original admissible domain before optimality implies the
sign below. Preservation of the ambient lattice alone does not replace
this requirement. Let \(A\) be an injective rational linear map
preserving the original lattice, and let \(w\) be an actual original
lattice word. Every original first \(x\) with \(Ax+w\ne0\) satisfies \[
 q(Ax+w)-q(x)\ge0.
 \tag{47.9}
\] The zero image is an exception, not evidence for this inequality.
Solve \(Ax=-w\) rationally, test original membership and nonzeroness,
and save any solution through the incumbent. For a finite move bank, put
all such solutions in a separate candidate pool. Define \(\mathcal A\)
to be the original firsts in the branch excluding that pool. Then every
predicate (47.9) is valid on \(\mathcal A\). If an excluded word is
first, it is already available for original comparison. Otherwise every
first remains protected. No polynomial disjunction is needed.

The move bank itself must be acquired. One priced construction is the
public
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/LOW_RANK_AFFINE_MOVES_AND_NECESSARY_INEQUALITIES_ON_FIRST_WORDS.md}{low-rank
affine-move portfolio}. For completeness, let \(M_0\) be a nonzero
written ordinary rank-\(k\) correction lattice with \(k\ge1\), let
\(m_0=\mu(M_0)\), and verify \(\|A\|_{q\to q}\le C\). Through an
incumbent at most \(m_0\), every lowering correction satisfies \[
 \|w\|\le(C+1)\sqrt{m_0}.
\] Choose \(t=1+\lfloor2(C+1)\rfloor\). A closed ball of that radius
contains at most one point in each coset of \(tM_0\): two would have
distance both at most \(2(C+1)\sqrt{m_0}\) and at least \(t\sqrt{m_0}\).
One exact rank-\(k\) CVP call per coset therefore lists all corrections,
including ties. Exact fixed-rank SVP supplies \(m_0\). The price is \[
 (1+C)^{O(k)}2^{O(k)}\operatorname{poly}(\text{written height},d).
 \tag{47.10}
\] For the rank-zero correction lattice, test its sole correction zero
directly, without defining or computing a nonzero minimum. The numerical
\(C\), every selected sublattice, and every rejected trial are charged.
This proves acquisition of the predicates; it does not prove local
optimality implies global optimality.

\section{3. The whole-source coefficient module and the metric
convention}\label{the-whole-source-coefficient-module-and-the-metric-convention}

For (47.4), acquire \[
 \Lambda_g^{\rm un}=\{P_0\in K[S]:\deg P_0\le T,
                           P_0(g(Y(\mathcal L)))\subseteq R\}.
 \tag{47.11}
\] This is integrality on the entire unbounded source. In actual integer
coordinates, the composition has total degree at most \(e\). Its values
on the Newton simplex \[
 \alpha\in\mathbb Z_{\ge0}^d,\qquad |\alpha|\le e
 \tag{47.12}
\] determine all forward differences. Integral values there are
equivalent to integral values at every integer point, because all
multivariate binomial coefficients are integers even at negative
arguments. Clearing denominators and taking an integral dual by HNF
gives \(\Lambda_g^{\rm un}\).

The module has full native rank \(u\). Indeed a nonzero coefficient
polynomial cannot vanish identically on the infinite image of a
nonconstant affine line under \(g\circ Y\). The generic acquisition
price is \[
 (d+N+e+1)^{O(e+1)}\operatorname{poly}(\beta).
 \tag{47.13}
\] This is independent of the auxiliary order \(s\). Faster unary
q-ordering methods may be used under their established input hypotheses;
they are not needed for the bound here.

The feature (47.4) uses the centered variable \(S=g(Y)-z\), so its
operative coefficient module must be transported into that basis. Define
\[
 \tau_zP(S)=P(S+z),\qquad
 \Lambda_g:=\tau_z\Lambda_g^{\rm un}
   =\{P_c:\deg P_c\le T,\ P_c(g(Y(\mathcal L))-z)\subseteq R\}.
\] Indeed \(P_c=\tau_zP_{\rm old}\) satisfies
\(P_c(g(Y)-z)=P_{\rm old}(g(Y))\), and the inverse is
\(P_{\rm old}(T)=P_c(T-z)\). Apply this exact field translation to every
acquired basis vector BEFORE forming coefficient Grams or running a
canonical algorithm. If \(C_z\) is its ordinary rational coefficient
matrix and \(B_{\rm un}\) the acquired ordinary basis, the centered
basis is \(B_c=C_zB_{\rm un}\); a centered coefficient metric
\(H_{\rm ord}\) therefore gives the actual Gram
\(B_c^{\mathsf T}H_{\rm ord}B_c\). Equivalently its unshifted-coordinate
metric is \(C_z^{\mathsf T}H_{\rm ord}C_z\).

The translation is triangular with diagonal one over \(K\), and hence
has ordinary determinant one. Thus the raw coefficient determinant is
unchanged, although the basis and metric coordinates must be changed.
Its binomial coefficients and powers of the written center have
polynomial bit cost in the numerical degree and written heights. From
this point onward, \(\Lambda_g\) denotes this centered module.

We use one convention throughout this chapter. A positive Hermitian
value matrix \(Q\) gives \[
 \Psi_Q(y)=\operatorname{av}\bigl(v(y)^*Qv(y)\bigr).
 \tag{47.14}
\] Coefficient evaluation is bilinear, \(a^{\mathsf T}v\). Its
coefficient metric is therefore \[
 H=\overline{Q}^{\,-1},
 \tag{47.15}
\] so that its squared dual evaluation norm is \(v^*Qv\). This is
equivalent to the \(v^{\mathsf T}H^{-1}\bar v\) convention of Chapter
46. A center computed in one convention must not be inserted into the
other without conjugating.

Let \(Q_{\mathrm{ord}}\) be the normalized-trace ordinary matrix of
\(Q\), of size \(D_0=Nu\), and let \(J_0\) be the simultaneous signed
scalar rotation on its tracks. Compatibility is the rational linear
condition \[
 J_0^{\mathsf T}Q_{\mathrm{ord}}J_0=Q_{\mathrm{ord}}.
 \tag{47.16}
\] The ordinary realization is linear and reconstructs one
\(K\)-Hermitian matrix. The real coefficient vector of \(v(y)\) is
\(Fv_s(y)\), where \(v_s\) lists all monomials of degree at most \(s\)
and \(F\) is rational. Thus \[
 \Psi_Q(y)=v_s(y)^{\mathsf T}F^{\mathsf T}
                       Q_{\mathrm{ord}}Fv_s(y).
 \tag{47.17}
\] All entries and expanded coefficients are retained exactly.

If \(K_\Lambda\) is the raw ordinary Gram determinant of \(\Lambda_g\),
then conjugation has ordinary determinant of absolute value one and \[
 \mathcal D(Q)=\det G_{\Lambda_g,H}
             =K_\Lambda/\det Q_{\mathrm{ord}}.
 \tag{47.18}
\] No source ideal factor or affine offset is discarded.

\section{4. Fixed budgets and an identity that survives energy
search}\label{fixed-budgets-and-an-identity-that-survives-energy-search}

Introduce nonnegative scalars \(\lambda,\mu_1,\ldots,\mu_m\) and a
symmetric \(W\)-by-\(W\) matrix \(Z\). Impose the polynomial identity \[
 1-\Psi_Q+\lambda\bigl((1+q)^s-(1+U_{\max})^s\bigr)
       -\sum_j\mu_jh_j=v_s^{\mathsf T}Zv_s.
 \tag{47.19}
\] Its coefficient equalities do not depend on the queried grade. At
grade \(U\), require \[
 S_U=Z+\lambda\Delta(U)e_0e_0^{\mathsf T}\succeq0,\qquad
 \Delta(U)=(1+U_{\max})^s-(1+U)^s,
 \tag{47.20}
\] where \(e_0\) denotes the constant monomial. Equation (47.19) then
becomes an SOS identity with \((1+U)^s\) in place of \((1+U_{\max})^s\).

For a protected word through \(U\), the energy term is nonpositive, all
\(h_j\) are nonnegative, and the SOS is nonnegative. Hence
\(\Psi_Q\le1\). This implication uses no sign information at nonlattice
points.

Choose a rational budget \(M\) and impose \[
 0\preceq Q_{\mathrm{ord}}\preceq MI,\quad
 -MI\preceq Z\preceq MI,\quad
 0\le\lambda,\mu_j\le M.
 \tag{47.21}
\] The bounded variable is \(Z\), not the changing \(S_U\). Lowering
\(U\) adds a positive semidefinite matrix to (47.20), so every
certificate remains feasible at every smaller grade with exactly the
same bounded variables. This gives genuine nesting even when the cap is
empty, tangent or supported only on lattice points.

Only \(\log(2+M)\) is charged numerically in optimization. This does not
assert that a useful unknown certificate fits a particular budget.

\subsection{A strict rational baseline without target
points}\label{a-strict-rational-baseline-without-target-points}

Rational LDL gives an invertible rational affine coordinate change in
which \[
 q=E+\sum_i d_iw_i^2,\qquad d_i>0.
\] The multinomial expansion of \((1+E+\sum_i d_iw_i^2)^s\) has a
positive coefficient on every squared monomial of degree at most \(s\).
Pulling its positive diagonal Gram back gives \[
 (1+q)^s=v_s^{\mathsf T}Cv_s,\qquad C>0
 \tag{47.22}
\] with rational entries. Let \(c_0>0\) be a rational lower eigenvalue
bound, for example \(\det C/(\operatorname{tr}C)^{W-1}\).

Write \(h_j=v_s^{\mathsf T}H_jv_s\) by splitting each monomial into
factors of degrees at most \(s\). The \(H_j\) need not be positive.
Acquire rational operator-norm bounds \(B_j\ge\|H_j\|\) and
\(R_F\ge\|F^{\mathsf T}F\|\) from absolute entries. Define \[
 \lambda_0=\frac1{4(1+U_{\max})^s},\qquad
 t_0=\frac{\lambda_0c_0}{4(1+R_F)},\qquad
 Q_0=t_0I,
 \tag{47.23}
\] and, when \(m>0\), \[
 \mu_{j,0}=\frac{\lambda_0c_0}{16m(1+B_j)}.
\] Set \[
 Z_0=\lambda_0C-t_0F^{\mathsf T}F
       +\tfrac34e_0e_0^{\mathsf T}-\sum_j\mu_{j,0}H_j.
 \tag{47.24}
\] This satisfies (47.19) exactly, and \[
 Z_0\succeq\tfrac12\lambda_0c_0I+
                  \tfrac34e_0e_0^{\mathsf T}>0.
\] The estimate follows by charging at most \(\lambda_0c_0/4\) to the
feature matrix and at most \(\lambda_0c_0/16\) to all predicate Grams.
No target-node interpolation is involved.

For a rational \(B_Z\ge\|Z_0\|\), every \[
 M\ge M_0=4\left(1+t_0+\lambda_0+
                         \sum_j\mu_{j,0}+B_Z\right)
 \tag{47.25}
\] puts this baseline strictly inside the scalar and matrix bounds. Its
positivity remains strict at every \(U\), because
\(S_{U,0}\succeq Z_0\). All logarithmic slack bounds have polynomial
height in the expanded data.

\section{5. A finite rational
optimizer}\label{a-finite-rational-optimizer}

Let \(\operatorname{OPT}_M(U)\) be the maximum of
\(\det Q_{\mathrm{ord}}\) in (47.16), (47.19)--(47.21). This is a
compact set with nonempty relative interior. Real optimal variables can
be approximated by rational feasible ones after mixing with the rational
strict baseline, so the real optimum is the relevant limit for rational
acquisition.

Put \[
 \ell=t_0^{D_0},\qquad
 \lambda_*=\ell/M^{D_0-1}.
 \tag{47.26}
\] The optimum lies in \([\ell,M^{D_0}]\). Every maximizing
\(Q_{\mathrm{ord}}\) has least eigenvalue at least \(\lambda_*\), since
its other eigenvalues are at most \(M\). Adding \[
 Q_{\mathrm{ord}}\succeq(\lambda_*/8)I
\] therefore preserves the optimum and leaves the baseline strict.

Eliminate the rational coefficient and compatibility equalities once. In
the resulting affine equality space, the baseline is the origin, the
budget gives a finite enclosing radius \(R_{\mathrm{out}}\), and the
explicit slacks give an inner radius \(\rho_0>0\). For (47.20), use the
common variation bound involving \(\Delta(0)\); it controls every grade.
All coordinate-map norms and logarithms of these radii have polynomial
written height. A zero-dimensional equality space is simply tested.

To price approximation near a possibly singular boundary optimum, choose
\[
 a=\eta/(8D_0),\qquad
 h=\min\{a\rho_0/2,\ a\lambda_*/(2C_Q)\},
 \tag{47.27}
\] where the positive rational \(C_Q\ge1\) bounds the matrix change per
equality-coordinate displacement. Mix an optimal full certificate
\(x_*\) with the baseline \(x_0\): \[
 x_a=(1-a)x_*+ax_0.
\] Convexity supplies a feasible ball of radius \(a\rho_0\) there. On
the smaller radius \(h\), the matrix is at least \((1-3a/2)Q_*\), so its
determinant exceeds \((1-\eta)\operatorname{OPT}_M(U)\). The center
\(x_a\) is used only in the proof.

At a rational query, exact symmetric elimination either verifies each
PSD condition or gives a rational negative quadratic witness. Scalar
constraints are rational. If all constraints hold but
\(\det Q_{\mathrm{ord}}<b\), matrix AM--GM gives the valid central cut
\[
 \operatorname{tr}(Q_{\mathrm{ord}}^{-1}X_{\mathrm{ord}})
       \ge D_0
 \tag{47.28}
\] for every candidate with determinant at least \(b\). Indeed the
determinant ratio is greater than one, so the trace of the relative
positive matrix exceeds its dimension.

The rounded rational ellipsoid algorithm proved in Chapter 46 now
returns an exact feasible witness or certifies that the target has no
radius-\(h\) ball. The latter answer implies
\(b>(1-\eta)\operatorname{OPT}_M(U)\); it is not an exact emptiness
answer. Bisect \([\ell,M^{D_0}]\), keeping the feasible lower witness,
until the interval width is at most \(\eta\ell\). The output satisfies
\[
 (1-2\eta)\operatorname{OPT}_M(U)
    \le\det Q_{\mathrm{ord}}\le\operatorname{OPT}_M(U).
 \tag{47.29}
\] If a negative answer occurs, its upper endpoint remains above
\((1-\eta)\operatorname{OPT}\); if none occurs, the original upper bound
does. Subtracting the final width proves (47.29), even when ambiguous
threshold answers are not monotone.

This is a deterministic classical algorithm polynomial in \(W,N,u,s,m\),
expanded coefficient heights, original input height, \(\log(2+M)\), and
the written accuracy bits. It makes no numerical loop over a small
eigenvalue, a large budget, or an unknown word count.

\section{6. From a mean certificate to original
words}\label{from-a-mean-certificate-to-original-words}

For any fixed protected word, let \(A_\sigma\) be its local squared
evaluation norm. The mean certificate implies \[
 \operatorname{GM}_\sigma A_\sigma
      \le\operatorname{av}_\sigma A_\sigma\le1.
 \tag{47.30}
\] Evaluation is an integral map \(\Lambda_g\to R\), because
\(\Lambda_g\) was acquired on the entire source.

We recall the complete-prefix argument. Let a semistable canonical
constituent have squared scale \(\lambda<1\). If evaluation there were
nonzero, quotient by its saturated kernel. Semistability and
multiplicativity of covolumes bound that quotient's squared scale by
\(\lambda\). The evaluation operator changes a rank-one scale by at most
the product of its local squared norm bounds. Its image is a nonzero
integral ideal of \(R\), with coefficient squared scale at least one.
Equation (47.30) therefore contradicts \(\lambda<1\).

After evaluation kills a term, it descends to the orthogonal quotient.
Minimum-norm lifts do not increase the local operator bound. Induction
kills the entire strict prefix, not just its first line. If \[
 \mathcal D(Q)<1,
 \tag{47.31}
\] that prefix is nonzero: the determinant scale of the whole module is
the dimension-weighted geometric mean of the constituent squared scales.

Choose a nonzero centered polynomial \(P_c\) in the prefix. Then
\(P_c(g(X)-z)\) is a nonzero polynomial of degree at most \(e\).
Equivalently, first translate back to
\(P_{\rm old}(T)=P_c(T-z)\in\Lambda_g^{\rm un}\) and factor
\(P_{\rm old}(g(X))\). Classical exact factorization over the specified
field lists all its roots in \(K\). Invert \(Y\), and test actual source
membership, original clauses, original energy and nonzeroness.
Constants, false field roots and empty inverse images are all charged.
Every protected nonzero word through \(U\) is returned on the canonical
algorithm's complete-success event.

If \(\mathcal A\) is the full actual cap, this lists that cap apart from
zero. If \(\mathcal A\) consists only of retained firsts, it need not
list every other cap word. It need not recognize membership in
\(\mathcal A\): the least verified original candidate is enough once one
original first is present. The degree bound constrains
\(|\mathcal A\cap C_U|\), counting zero if it belongs to the protected
set, rather than the size of an unprotected cap.

\subsection{Original grades and bounded
search}\label{original-grades-and-bounded-search}

Handle grade zero first. In (47.2) it is possible only when \(E=0\), at
the unique real point \(y=p\). Test that point exactly for source
membership, original admissibility and nonzero original-word status. If
it is admissible, it is already a minimum; otherwise every admissible
grade is positive. For ordinary homogeneous SVP the sole zero word is
excluded.

Acquire a common denominator \(D_q\) in the actual integer source
coordinates, including all affine terms of \(q\) and the written
external incumbent. Then \(D_qq(\mathcal L)\subseteq\mathbb Z\) and
\(K_{\max}=D_qU_{\max}\) is an integer of polynomial binary length.
Equivalently one may use \(\lfloor D_qU_{\max}\rfloor\) if only source
grades were cleared.

Set \[
 D_M^*(U)=K_\Lambda/\operatorname{OPT}_M(U).
\] It is nondecreasing with \(U\). The returned determinant obeys \[
 D_M^*(U)\le\widehat D(U)
                  \le D_M^*(U)/(1-2\eta).
 \tag{47.32}
\] Use this bounded procedure:

\begin{verbatim}
Acquire the fixed source module, feature map, predicates and budget.
Put lo = 0 (YES sentinel), hi = Kmax + 1 (NO sentinel).
While hi - lo > 1:
    j = floor((lo + hi)/2).
    Acquire an exact bounded certificate at U = j/Dq.
    If its determinant is below the selected threshold:
        lo = j; store this certificate.
    Else:
        hi = j.
If lo = 0, return only the separately saved original exceptions.
Otherwise run the selected complete terminal once at the stored grade.
Compare all verified terminal words and exceptions in the original norm.
\end{verbatim}

Under (47.7), every actual query through \(\mu\) is YES. Thus every
encountered NO is above \(\mu\), and the final lower YES is at least
\(\mu\). This invariant does not require approximate answers above
\(\mu\) to be monotone. The sentinel at zero is not treated as a metric
certificate.

For the polynomial-prefix terminal, the final canonical call has native
rank \(u\) and cost \[
 \exp\!\bigl(O(u^4\log^2(2N)+u^8)\bigr)
      \operatorname{poly}(\text{acquired heights},\log(1/\varepsilon)).
 \tag{47.33}
\] This is the developed algorithm, not an unpriced oracle. At fixed
\(u\), \(s=O(\log n)\), polynomial physical/field dimensions and cut
counts, and polynomial \(\log(2+M)\), both \(W\) and (47.13) are strict
quasipolynomial in \(n\), with a fixed exponent on separate original
binary height.

A bank of branches, budgets or move lists is processed at its full size.
Allocate the completeness error over all final calls and over the
source-preparation events. Checking returned candidates certifies their
validity, not completeness of a possibly failed quantum computation.

\section{7. An exact degree-four finite-cap
gain}\label{an-exact-degree-four-finite-cap-gain}

The following example makes the distinction from continuous caps
concrete. On the coefficient lattice \(R\), write \[
 x=1+\sum_{i=0}^{N-1}t_i\zeta^i,\qquad |t_i|\le\tfrac34.
 \tag{47.34}
\] Every actual \(t_i\) is an integer, so the only source word in the
box is \(x=1\). It is not a tangent point of the real energy constraint:
the real minimum of \(q_0\) on the box is \(1/16\). The written
incumbent \[
 b=2+\sum_{i=1}^{N-2}\zeta^i,\qquad q_0(b)=N+2
\] contains the entire box, whose maximum energy is \((9N+40)/16<N+2\).

For a scalar integer \(t\) in \([-\delta,\delta]\), \(0<\delta<1\), set
\[
 h(t)=t^2(t^2-1),\qquad k(t)=t^2(\delta^2-t^2).
\] The first is nonnegative at integers, and the second is nonnegative
on the interval. Their sum is \[
 h(t)+k(t)=-(1-\delta^2)t^2.
 \tag{47.35}
\] These are products of the ordinary adjacent-integer gaps and of the
actual endpoint clauses with a square multiplier.

Take \(\delta=3/4\), \(T=1\), \(z=1\), and
\(Q=\operatorname{diag}(1/2,4)\). Then \[
 1-\Psi_Q-\frac{64}{7}\sum_i(h(t_i)+k(t_i))=\frac12.
 \tag{47.36}
\] The feature degree is one, the native coefficient rank is two, and
the certificate degree is four. Its physical Gram size is
\(\binom{N+2}{2}\).

The actual coefficient module is \(R^2\), and
\(H=\operatorname{diag}(2,1/4)\) has ordinary determinant \(2^{-N}\).
Its strict prefix is explicitly \(RS\) in the centered variable;
translating back gives \(R(X-1)\), recovering the original word.

This witness can be made strict in the entire degree-two monomial Gram
cone. Let \(C>0\) represent \((1+q_0)^2\), and choose \[
 0<\lambda\le
 \min\{[4(1+U_{\max})^2]^{-1},[4(1+\|C\|)]^{-1}\}.
\] Then the fixed Gram \[
 Z=\lambda C+
       \bigl(\tfrac12-\lambda(1+U_{\max})^2\bigr)e_0e_0^{\mathsf T}
 \tag{47.37}
\] is positive definite with norm below one. The grade-dependent matrix
is \(Z+\lambda\Delta(U)e_0e_0^{\mathsf T}\). The entries of \(Q\),
multipliers \(64/7\), and \(Z\) fit explicit polynomial-bit budgets with
room. This is an actual bounded witness, not merely an unbounded
determinant infimum.

For comparison, suppose an arbitrary compatible degree-one mean matrix
bounds the entire real box. Average it under \(x-1\mapsto-(x-1)\).
Feasibility is preserved, and concavity of log determinant increases or
preserves \(\det Q_{\mathrm{ord}}\). The averaged field matrix is
diagonal, say \(\operatorname{diag}(A,d)\). Corner averaging gives \[
 a+N\delta^2 b\le1,\qquad
 a=\operatorname{av}A,\quad b=\operatorname{av}d.
\] AM--GM gives \[
 \det Q_{\mathrm{ord}}\le(ab)^N
                \le(4N\delta^2)^{-N}.
\] Thus every continuous-mean coefficient metric, including every
acquired center, has \[
 \mathcal D_{\mathrm{continuous}}\ge(9N/4)^N.
 \tag{47.38}
\] Constant weights attain equality. Likewise every invariant affine
ball covering the whole box has normalized squared radius at least
\(N\delta^2=9N/16\), by averaging its cost over signed corners. For
dyadic \(N\ge4\), this exceeds two, while (47.38) exceeds \(8^N\).

This compares the full degree-one continuous class and the displayed
finite-cap class at the same incumbent cap. It does not rule out
continuous metrics at smaller grades or larger features. The example
itself is easy by direct coordinate rounding; its purpose is to verify a
strict difference between the certificate classes.

\section{8. A scalar mean metric gives an affine-ball
terminal}\label{a-scalar-mean-metric-gives-an-affine-ball-terminal}

For degree one, the full prefix is often unnecessary. Let the actual
scalar source be \(w_0+A\subset K\), with ideal hull \(J=RA\ne0\). It
may be a proper additive subset of \(w_0+J\). For the basis \((1,X-z)\),
integrality on the entire source is \[
 \Lambda=\{a_0+a_1(X-z):
       a_1\in J^{-1},\ a_0+a_1(w_0-z)\in R\}.
 \tag{47.39}
\] Its raw ordinary determinant is \(\operatorname{Norm}(J)^{-2}\); the
translation has determinant one.

Write
\(Q=\left(\begin{smallmatrix}A&b\\\bar b&d\end{smallmatrix}\right)>0\).
In the column convention (47.14), put \[
 \delta=A-b\bar b/d,\quad
 s_0=\operatorname{av}\delta,\quad
 c=z-\bar b/d.
\] Then \[
 \Psi_Q=s_0+q_d(Y-c),\qquad
 Y\in w_0+J,\quad q_d(Y-c)\le R_0:=1-s_0.
 \tag{47.40}
\] Negative \(R_0\) excludes protected points. At zero radius test the
sole scalar \(c\) directly. If \(J=0\), test the already supplied scalar
value instead.

Let \(g_d(J)=\operatorname{Norm}(J)^{2/N}\operatorname{GM}(d)\). The
actual coefficient determinant obeys \[
 g_d(J)\operatorname{GM}(\delta)=\mathcal D^{-1/N},
\qquad
 \frac{R_0}{g_d(J)}
 \le s_0(1-s_0)\mathcal D^{1/N}
 \le\frac{\mathcal D^{1/N}}4.
 \tag{47.41}
\] Therefore \[
 \mathcal D\le8^N
 \tag{47.42}
\] suffices for \(R_0\le2g_d(J)\). The sharper direct test is
\(R_0\le2g_d(J)\) itself; both are exact rational tests after positive
integer powers.

Apply the published complete unary affine-ball decoder to \(J\), target
\(c-w_0\), and squared radius \(R_0\). It lists every point in the ball
through the closed \(2g\) threshold with bounded-error cost
\(2^{O(\log^2(2N))}\operatorname{poly}(\beta,\log(1/\varepsilon))\). Its
list size and every false candidate are included. Translate, invert the
scalar packing, and apply all original filters. The decoder is an
established algorithmic import, including its quantum development; ``one
final call'' does not mean one internal quantum invocation.

Original-grade search uses threshold \(8^N\) in place of one, with
sufficient optimum margin \(D_M^*(\mu)<(1-2\eta)8^N\). This remains
valid for the bounded class without any rescaling argument.

There is a further optimization interpretation only for certificate
families closed under positive rescaling. For \(0<s_0<1\), replace the
Schur complement by \(1/2\) and \(d\) by \(d/(2R_0)\), keeping the
center: \[
 1-\Psi_{\mathrm{bal}}=\frac{1-\Psi_Q}{2R_0},
\qquad
 \mathcal D_{\mathrm{bal}}=(4\rho)^N\le\mathcal D,
\quad \rho=R_0/g_d(J).
 \tag{47.43}
\] Every finite multiplier or SOS certificate rescales with it.
Conversely a certified positive-radius affine ball gives this balanced
mean matrix. On a nontrivial target image, the infimum determinant
equals \((4\inf\rho)^N\), with both center and invariant metric
optimized.

The fixed budget (47.21) need not be closed under this rescaling. Thus
(47.43) does not automatically identify the optimum of one fixed-budget
class with an unrestricted radius optimum. Its direct radius conversion
and the sufficient gate (47.42) require no such closure.

\subsection{Semistability explains a full-ellipsoid
comparison}\label{semistability-explains-a-full-ellipsoid-comparison}

The current public unary analysis also shows that every occupied success
of the first squared-scale test \(\lambda_1(\Lambda)<1\) implies
\(g_d(J)>1\). Indeed integral evaluation kills that first term, so it is
the saturated kernel line \(J^{-1}(-(Y-z),1)\). The coefficient norm is
at least \(|a_1|^2/d\) placewise, making the kernel scale at least
\(1/g_d(J)\).

For a whole affine ellipsoid with direction \(A=I\cap U\), any invariant
metric \(q'\le q_\alpha\) on \(U\) satisfies \[
 g_{q'}(J)\le g_{q'}(A)\le g_\alpha(A),\qquad J=RA.
 \tag{47.44}
\] The first inequality is unary semistability: uniqueness makes the
first ordinary canonical term invariant under the irreducible scalar
mark, so it is the entire unary space. The second is determinant
monotonicity on the ordinary direction.

If \(k\) independent dual rows cut out \(U\) and each has
\(g_\alpha(I)\|v_i\|_\#^2\le H\), projection duality gives \[
 \frac{g_\alpha(A)}{g_\alpha(J)}
       \le H^{k/(N-k)}.
 \tag{47.45}
\] To see this, let \(S=I^\#\cap U^{\perp}\). Then
\(\operatorname{covol}(A)=\operatorname{covol}(I)\operatorname{covol}(S)\),
and Hadamard bounds \(\operatorname{covol}(S)\) by the product of the
supplied dual lengths. The exponents in (47.45) follow by raising to
\(2/(N-k)\).

Opposite-point symmetrization of a mean bound on the entire ellipsoid
now controls its original radius. This is useful for comparing the
terminals, but cannot be applied to a clipped chamber whose corners have
been removed. The direct conversion (47.40) remains valid on any
protected subset.

\section{9. Combining original energy with all carry
intervals}\label{combining-original-energy-with-all-carry-intervals}

The scalar construction has a fixed-rank analogue that produces an
original affine section. Suppose \[
 R^r\subset V\subset K^r,\qquad q=[V:R^r],\qquad
 q_H(x)=\operatorname{av}(x^*Hx).
\] The full affine-linear coefficient module is \(R\oplus V^\vee\), with
\[
 V^\vee=\{a:a^{\mathsf T}V\subset R\},\qquad
 K_\Lambda=q^2.
 \tag{47.46}
\] This follows from the normalized unimodular trace pairing and
\(R\)-stability, including nonfree \(V\).

For a written positive-width coefficient box centered at \(z_0\), let
\(R_{\mathrm{box}}\) be the sum of its squared half-widths. At original
energy \(U\), any rational \(t\ge0\) gives \[
 B_t=H+tI,\quad z_t=tB_t^{-1}z_0,\quad
 C_t=tq_0(z_0)-t^2\operatorname{av}(z_0^*B_t^{-1}z_0),
\] \[
 q_{B_t}(x-z_t)\le R_t:=U+tR_{\mathrm{box}}-C_t.
 \tag{47.47}
\] The difference between right and left is exactly the original energy
slack plus \(t\) times the sum of lower-clause times upper-clause
products for every interval. Thus it is a written quadratic certificate
using all coordinates together.

For \(R_t>0\), use the centered feature \((1,x-z_t)\); translating the
coefficient module is a determinant-one shear. Use value matrix \[
 Q_t=\operatorname{diag}\left(
    \frac1{r+1},\frac{rB_t}{(r+1)R_t}\right).
\] In our standard column convention no extra conjugation is placed in
this value block; its coefficient metric still uses (47.15). Its actual
ordinary determinant is \[
 \mathcal D_t=
 \frac{q^2}{\operatorname{Norm}(\det B_t)}
   \left(\frac{(r+1)^{r+1}R_t^r}{r^r}\right)^N.
 \tag{47.48}
\] Negative residual proves emptiness, and zero residual gives a single
exact center to test.

On an occupied protected branch, a strict pass produces a nonconstant
affine equation \(a_0+a^{\mathsf T}x=0\). A constant prefix row is
rejected as an empty-target trial. Acquire the ideal \(a^{\mathsf T}V\),
test attainment of \(-a_0\), and compute its actual fiber by HNF. An
occupied fiber has native rank \(r-1\), with the exact induced original
objective. For \(r=1\), the preceding scalar-ball terminal can instead
use its larger direct gate.

For the fixed-rank singleton bank, the closed containing box has \[
 \frac1{2(c+1)}\le x_{1,0}\le\frac1{2c},\quad
 |x_{1,i}|\le\frac1{2(c+1)}\ (i>0),\quad
 |x_{j,i}|\le1/M\ (j>1).
\] Thus \[
 z_0=\frac{2c+1}{4c(c+1)}e_1,\quad
 R_{\mathrm{box}}=
 \frac1{16c^2(c+1)^2}+
 \frac{N-1}{4(c+1)^2}+\frac{(r-1)N}{M^2}.
 \tag{47.49}
\] Every quantity is acquired before any first is known. Exact half-open
source checks remain at the terminal. A written parameter \(t\) gives a
direct sufficient test. Its explicit quadratic certificate also belongs
to the bounded mean class at order \(s=1\), once the budget includes its
written multipliers and Gram entries. No arbitrary fixed budget is
assumed to contain every parameter \(t\).

Under scalar frame enlargement by \(k\), the index gains \(k^{Nr}\), the
original weight gains \(k^2\), and all coordinates and widths lose
\(k\). The factors cancel in (47.48). Therefore coefficient shrinkage
alone is not an improvement of this original gate.

\section{10. Conjugate readings give small physical
fibers}\label{conjugate-readings-give-small-physical-fibers}

There is another complete terminal whose feature remains linear in
ordinary coordinates. Assume \(N\ge4\), put \(\sigma(\zeta)=\zeta^5\),
and let \(E=\mathbb Q(i)\), its fixed field. Use \[
 T_h(x)=(x,\sigma x,\ldots,\sigma^{h-1}x)^{\mathsf T},
 \qquad h=2,
\] or \(h=3\) when \(N\ge8\). More generally the public fiber theorem
permits \(h\le N/2\).

For an actual additive difference lattice \(A\), acquire \[
 \Gamma_0=R\,T_h(A)
 \tag{47.50}
\] by applying \(T_h\) to an ordinary basis of \(A\) and taking all
scalar rotations and HNF. If the original additive source rank
\(\operatorname{rank}_{\mathbb Z}A\) is at most \(2(h-1)\), direct exact
physical CVP/SVP is affordable. Otherwise \(\Gamma_0\) has full native
rank \(h\). This threshold concerns the source rank, not the ordinary
rank of its scalar closure \(\Gamma_0\).

The algebra behind this statement is useful. A nonzero operator \[
 D(x)=\sum_{i=0}^{l}d_i\sigma^i x,\qquad d_l\ne0,
\] has \(E\)-kernel dimension at most \(l\). Divide by a nonzero
solution \(y\). The equation on \(x=yz\) becomes an order-\((l-1)\)
operator applied to \(\sigma z-z\); its highest coefficient remains
nonzero. Induction and \(\ker(\sigma-1)=E\) prove the bound.
Equivalently, the first \(j\) conjugate columns of \(j\)
\(E\)-independent inputs have nonzero Moore determinant.

Complete the square in an acquired protecting value matrix on
\((1,T_h)\). Let \(B\) be its direction metric, \(c\) the center, and
\(R_0=1-\operatorname{av}s>0\) the squared residual. Compute the last
canonical quotient \(P\Gamma_0\), of native rank \(k\) and squared scale
\(\lambda\). The already proved Theorem B(a) lists its actual affine
labels if \[
 R_0\le\lambda/\gamma^2
 \tag{47.51}
\] for fixed rational \(\gamma>1\); at \(k=1\) the complete unary
decoder permits \(R_0\le2\lambda\).

For each label, \(PT_h(x)=y\) is an affine \(E\)-linear system. Its
homogeneous dimension is at most \(h-k\): otherwise that many
independent Moore columns would exceed \(\dim_K\ker P\). Rational
elimination and source intersection give an actual physical affine
lattice of ordinary rank at most \(2(h-k)\). Original-metric CVP finds
its least word. If the fiber contains zero and the objective is the
original norm centered there, use nonzero SVP. For a shifted objective,
first solve CVP; if zero is a minimizer, solve CVP on all nonzero cosets
modulo \(2L\) of the fiber difference lattice \(L\). A least nonzero
word cannot be \(2y\): strict midpoint convexity and \(q(0)\le q(y)\)
give \(q(y)<q(2y)\). Thus these \(2^{\operatorname{rank}L}-1\) cosets
recover the least nonzero word and all its ties, still at
\(2^{O(\operatorname{rank}L)}\) cost. All local minimum ties are
obtainable in the declared fixed dimension.

For original minimum search, auxiliary chamber predicates may be dropped
at this terminal. A fiber containing an original first cannot contain a
cheaper nonzero original word. This does not provide constrained
optimization under arbitrary additional inequalities, or a binary-height
listing of every point of a large fiber.

\subsection{The exact global module on a unary fractional
ideal}\label{the-exact-global-module-on-a-unary-fractional-ideal}

For \(V\supset R\) a fractional ideal, put
\(Q_{\mathrm{fr}}=[V:R]^{1/N}\). The whole-source module has exact
indices \[
 \left[\bigoplus_{i<h}\sigma^iV:\Gamma_h(V)\right]
       =2^{\kappa_h},\qquad \kappa_2=4,\quad\kappa_3=16.
 \tag{47.52}
\] Here is a proof retaining all fractional ideal factors. For \(V=R\),
the first \(h\) columns \(T_h(\zeta^j)\) generate all later columns by
the monic polynomial with roots \(\alpha_i=\zeta^{5^i}\). Their
determinant is \[
 \prod_{i<j}(\alpha_j-\alpha_i).
\] At \(\pi=1-\zeta\), the difference valuations are \(4\) for \(h=2\),
and \(4,8,4\) for \(h=3\). The matrices have a unit entry, all two-row
minors are divisible by \(\pi^4\), and one has exact valuation four.
Their elementary exponents are respectively \((0,4)\) and \((0,4,12)\).
Every difference is a dyadic unit away from \(\pi\).

At the unique dyadic prime, choose an actual \(t\in V\) generating
\(V_\pi\). Because \(R_\pi=R\otimes\mathbb Z_{(2)}\), its power-basis
coefficients are fixed by \(\sigma\). This gives the exact local
equivalence \[
 \Gamma_h(V)_\pi
   =\operatorname{diag}(t,\sigma t,\ldots)\Gamma_h(R)_\pi.
\] At an odd prime choose \(t\) generating \(V\) simultaneously at its
finitely many inverse-\(\sigma\) translates. The unit Vandermonde
determinant then generates the entire direct sum there. These local
generators prove the identity; the algorithm uses the global ordinary
basis and HNF and needs no factorization.

Consequently \[
 \operatorname{covol}_0\Gamma_h(V)
       =2^{\kappa_h}Q_{\mathrm{fr}}^{-Nh},\qquad
 K_\Lambda=2^{-2\kappa_h}Q_{\mathrm{fr}}^{2Nh}
 \tag{47.53}
\] for the algebraic coefficient dual of \(R(1,0)+(0,\Gamma_h(V))\).

The bounded optimizer applies to this rational linear feature, with
native coefficient rank \(h+1\) and independent SOS order \(s\). It uses
this actual module and the physical-fiber terminal, not the holomorphic
root terminal.

Unitriangular Schur completion gives \[
 g_B(\Gamma_h)^h\operatorname{GM}(s)=\mathcal D^{-1/N},
\qquad \lambda\ge g_B(\Gamma_h).
\] Maximizing \((1-s_0)s_0^{1/h}\) for \(0<s_0<1\) yields the sufficient
determinant gate \[
 \mathcal D\le
 \left(\frac{(h+1)^{h+1}}{\gamma^{2h}h^h}\right)^N.
 \tag{47.54}
\] It is a rational powered test. Use this threshold in the same robust
grade search; the actual last-quotient gate can be weaker. At fixed
\(h,\gamma\), all quotient labels and all physical CVP fibers have the
declared strict quasipolynomial cost.

\section{11. What the actual chamber covariance
says}\label{what-the-actual-chamber-covariance-says}

The thin first coefficient of a singleton chamber does not make all
conjugate directions thin. This can be quantified on its closed
continuous box, without enumerating corners.

For a unary half-integer \(c\ge1/2\), write \[
 m=\frac{2c+1}{4c(c+1)},\qquad
 a=\frac1{4c(c+1)},\qquad b=\frac1{2(c+1)}.
\] The constant coefficient has midpoint \(m\) and half-width \(a\); the
other \(N-1\) coefficients have half-width \(b\). At every embedding the
columns \(p_j=T_h(\zeta^j)\) satisfy \[
 \sum_{j=0}^{N-1}p_jp_j^*=NI_h,\qquad p_0=\mathbf1.
\] The off-diagonal geometric sums vanish because the chosen powers of
\(\sigma\) are distinct. Signed-corner averaging therefore gives
covariance \[
 L=Nb^2I_h-(b^2-a^2)\mathbf1\mathbf1^*,\qquad
 \det L=(Nb^2)^{h-1}\bigl((N-h)b^2+ha^2\bigr).
 \tag{47.55}
\] For every direction matrix \(B\) and every center \(d\), \[
 \mathbb E_{\mathrm{corners}}q_B(T_h(x)-d)
   =q_B(m\mathbf1-d)+\operatorname{av}\operatorname{tr}(BL).
\] Translate by \(m\mathbf1\), preserving determinant. If a positive
value metric bounds the entire box by one, AM--GM on the \(N(h+1)\)
local positive eigenvalues gives \[
 \mathcal D^{1/N}\ge
   2^{-2\kappa_h/N}Q_{\mathrm{fr}}^{2h}(h+1)^{h+1}\det L.
 \tag{47.56}
\] Thus meeting the sufficient gate (47.54) on that whole box requires
\[
 Q_{\mathrm{fr}}^2Nb^2
 \left(1-\frac hN+\frac hN(a/b)^2\right)^{1/h}
 \le \frac{2^{2\kappa_h/(Nh)}}{\gamma^2h}.
 \tag{47.57}
\] The formula includes \(c=1/2\). It exhibits exactly the rank-one
covariance subtraction due to the thin coordinate and the fixed dyadic
module gain.

This comparison bound applies only to a metric valid on the whole
continuous box and to the displayed determinant sufficient gate. An
original-energy cap can remove its corners. Lattice-valid predicates may
fail at those corners even when they protect every actual target.
Neither case is covered by this lower bound. No restriction on every
possible last-quotient terminal is inferred.

\section{12. Optimizing complete scalar weights and their
centers}\label{optimizing-complete-scalar-weights-and-their-centers}

The last-quotient construction can be replaced by a union of unary lists
when the direction metric is diagonal in a fixed family of rows. This
choice also makes the coverage objective linear. It is the class used
for the failed-test theorem below; that theorem is not asserted for an
arbitrary old determinant budget.

Continue with the exact ordinary source and packing of Section 1. Write
its packed image as \(w_0+A\), and take \(N\ge4\), \(1\le h\le N/2\). If
\(d\le2(h-1)\), exact ordinary CVP already has the required cost.
Otherwise Section 10 proves that \[
 \Gamma=R\,T_h(A)
 \tag{47.58}
\] has full native rank \(h\). Fix an input-computable
\(L\in\operatorname{GL}_h(K)\), before the grade search. Its rows
\(\ell_i\) give actual nonzero ideals \(J_i=\ell_i\Gamma\). Applying the
rows to the attained offset gives the known scalar offsets
\(a_i=\ell_iT_h(w_0)\). Every value \(f_i(y)=\ell_iT_h(Y(y))\) lies in
\(a_i+J_i\). A different row bank is a separately charged trial; an
advantageous row basis is not supplied by notation.

Use row coordinates for the value metric: \[
 \widehat Q=
 \begin{pmatrix}A_0&b^*\\ b&\operatorname{diag}(d_1,\ldots,d_h)\end{pmatrix}>0,
 \qquad d_i\in K^+\text{ totally positive}.
 \tag{47.59}
\] Thus \(Q_{\rm val}=\operatorname{diag}(1,L)^*
\widehat Q\operatorname{diag}(1,L)\). The conversion is exact. Bounds on
its rational ordinary matrices convert using explicit operator bounds
for \(L\) and \(L^{-1}\); their binary heights are paid.

Let \(S\in K^+\) satisfy
\(\widehat Q-\operatorname{diag}(S,0)\succeq0\). Complete the square: \[
 s_0=A_0-\sum_i|b_i|^2/d_i\ge S,\qquad c_i=-b_i/d_i,
 \qquad
 \Psi_{\widehat Q}=\operatorname{av}s_0+
                  \sum_iq_{d_i}(f_i-c_i).
 \tag{47.60}
\] Here \(s_0\) is field-valued; its average is a real scalar. This
convention follows (47.59), whose lower-left block is \(b\).

Introduce rational variables \(\rho_i\ge0\) with \[
 \rho_i\le g_i(d_i):=\operatorname{Norm}(J_i)^{2/N}
                            \operatorname{GM}(d_i),
 \qquad \Phi=\operatorname{av}S+2\sum_i\rho_i.
 \tag{47.61}
\] If a certificate proves \(\Psi_{\widehat Q}\le1\) on the protected
set and \(\Phi\ge1\), every protected word satisfies at least one \[
 q_{d_i}(f_i-c_i)\le2g_i(d_i).
 \tag{47.62}
\] Indeed failure of all these inequalities would make their sum
strictly greater than \(2\sum_i\rho_i\), contradicting (47.60)--(47.61).

Run the complete closed-\(2g\) decoder on each actual \(J_i\), at center
\(c_i-a_i\), then add \(a_i\) to each label. This is a union of \(h\)
lists, not a Cartesian product. For every label solve the original
equation \(f_i(y)=a_i+j\). Its homogeneous physical dimension is at most
\(2(h-1)\) by the difference-operator argument in Section 10. Exact
original CVP, with the original offset and forbidden-zero rule, finds
its minimum. A fiber containing an original first supplies an original
minimum even when its minimizing word leaves the auxiliary chamber. This
does not promise to list all higher-grade protected words in a
positive-dimensional fiber.

At \(h=O(\log^2(2d))\), all such original CVPs have cost \(2^{O(h)}\),
and only unary quantum list algorithms are used after metric
acquisition. The native rank \(h\) need not be passed to a
canonical-filtration computation. All labels, false fibers and
completeness probabilities are charged.

\subsection{A rational separation oracle for the entire
weight}\label{a-rational-separation-oracle-for-the-entire-weight}

Each \(g_i\) is a positive multiple of a geometric mean, hence concave
and homogeneous on its positive cone. Its hypograph is convex. Moreover
\[
 g_i(d_i)^N=\operatorname{Norm}(J_i)^2
                  \operatorname{Norm}_{K/\mathbb Q}(d_i)\in\mathbb Q_{>0}.
 \tag{47.63}
\] This permits exact separation without isolating radicals in the
cutting loop. At a rational field point \(d_0>0\) and rational
\(\rho_0\ge0\), compare their \(N\)th powers. If
\(\rho_0^N>R_0:=g_i(d_0)^N\), put \[
 \Delta=\rho_0^N-R_0,\quad
 \epsilon_0=\frac{\Delta}{N\max(1,\rho_0)^{N-1}},
 \quad u_0=\rho_0-\epsilon_0/2.
 \tag{47.64}
\] The difference-of-powers formula gives
\(\epsilon_0\le\rho_0-g_i(d_0)\), so \(g_i(d_0)<u_0<\rho_0\). For every
positive \(d\), AM--GM gives \[
 g_i(d)\le g_i(d_0)\operatorname{av}(d/d_0)
             <u_0\operatorname{av}(d/d_0).
 \tag{47.65}
\] Consequently \(\rho_i\le u_0\operatorname{av}(d_i/d_0)\) is a valid
rational separating halfspace. Field inversion and trace compute all its
coefficients. Their lengths are polynomial in the query and ideal bit
lengths, even for a very small rational violation. Equality in (47.63)
is accepted. Nonpositive proposed weights are first separated by their
rational matrix floors.

Keep explicit floors and upper budgets on the ordinary compatible
matrices: \[
 \epsilon I\preceq\widehat Q_{\rm ord},S_{\rm ord}\preceq MI,\qquad
 \widehat Q_{\rm ord}-\operatorname{diag}(S_{\rm ord},0)\succeq\epsilon I.
 \tag{47.66}
\] For \(j_i=\operatorname{Norm}(J_i)^{2/N}\), exact power comparisons
acquire \(0<j_i^-\le j_i\le j_i^+\le2j_i^-\). Add
\(0\le\rho_i\le Mj_i^+\), as well as (47.61). The bounds are written in
the row coordinates and include the actual \(L\). The fixed rows, rather
than their condition number or an assumed small image index, are the
source data of this class.

All these constraints have exact rational cuts and a strict rational
baseline constructed in the next section. Maximizing \(\Phi\) is a
linear convex optimization problem. For a compact class with known
baseline ball, mixing an optimum with the baseline loses at most
\(\eta P_{\max}\) and creates an \(\eta\)-multiple of that ball. A
further shrink by the norm of the linear objective gives a known ball
within any prescribed additive optimum error. The rounded rational
algorithm of Section 5 therefore applies with additive objective
accuracy and exact returned feasibility.

We now choose the radial budget and SOS treatment more carefully. This
is what makes a failed metric test supply normalized positive moments,
rather than an arbitrary coefficient functional.

\section{13. An automatic bound for the SOS
Gram}\label{an-automatic-bound-for-the-sos-gram}

The determinant class of Sections 4--11 remains valid with its stated
budgets. We now construct a different class for the linear scalar-menu
objective: keep the non-SOS budgets, but derive the SOS Gram bound from
the identity. This change is responsible for the positive dual
alternative.

Continue with the actual integer coordinates \(y\in\mathbb Z^d\), the
original objective (47.2), and the fixed protected subset from Section
1. Write \(y_{\rm forbid}\) for the known coordinate of an excluded
original zero when it lies in this source.

Let \(U_{\max}\ge0\) be a written incumbent. Choose an integer
\(D_q\ge1\) clearing every coefficient of the original \(q\) in these
actual coordinates and the incumbent. Put \[
 \delta=D_q^{-1},\qquad U=j\delta,\qquad
 0\le j\le D_qU_{\max}.
 \tag{47.67}
\] The queried grade itself is on this grid. Thus two different original
objective values differ by at least \(\delta\). A possible admissible
zero objective is tested directly before positive-grade search, as in
the ordinary-affine-source adapter.

Fix physical SOS order \(s\ge1\), the full monomial column \(v_s\), and
\[
 W=\binom{d+s}{s},\quad p=\binom{d+2s}{2s},\quad
 A(q)=(1+q)^s,\quad A_U=(1+U)^s.
 \tag{47.68}
\] These are ordinary physical polynomial dimensions. They are unrelated
to the native module rank of the scalar decoder.

The non-SOS variables \(b\) are those of the scalar-menu class of
Section 12: a compatible Hermitian feature matrix, a Schur lower scalar
\(S\), scalar shape variables and their geometric-mean hypograph
variables, a radial multiplier \(\nu\), and independent predicate
multipliers \(\mu_j\). Their rational objective is \[
 \Phi(b)=\operatorname{av}S+2\sum_i\rho_i.
 \tag{47.69}
\] The exact rational mean feature polynomial is denoted \(\Psi_b(y)\).
The fixed predicates \(h_j(y)\), of degree at most \(2s\), have proved
signs on the protected target subset through \(U_{\max}\). First-only
exceptions are pooled separately. Their signs on all real points are not
required.

Let \(\mathcal B\) retain all structural equalities, positive metric
floors, upper metric and shape budgets, geometric-mean hypographs, and
independent intervals \[
 0\le\nu\le B_\nu,\qquad 0\le\mu_j\le B_j.
 \tag{47.70}
\] It has no SOS variable. It is compact, convex, and supplied with the
rational strict baseline and exact separation contracts of Section 12
and the baseline below. All its bounds are fixed before the grade
search.

Introduce a symmetric \(W\)-by-\(W\) matrix \(Z\), and impose \[
 \Psi_b-\nu(A(q)-A_{U_{\max}})
       +\sum_j\mu_jh_j+v_s^tZv_s=1,
 \qquad
 Z_U=Z+\nu(A_{U_{\max}}-A_U)e_0e_0^t\succeq0.
 \tag{47.71}
\] There is NO independent upper or lower norm budget on \(Z\). In the
variables \(b,Z_U\), this is \[
 E_U(b,Z_U):=\Psi_b+\nu(A_U-A(q))
                  +\sum_j\mu_jh_j+v_s^tZ_Uv_s=1,
 \qquad Z_U\succeq0.
 \tag{47.72}
\] On every protected word with \(q\le U\), these equations imply
\(\Psi_b\le1\). A feasible \(\Phi\ge1\) therefore gives the already
proved union of unary scalar lists and exact original fibers. Its
coverage proof is Section 12, independently of any dual moments.

\subsection{Choosing the structural point and radial
budget}\label{choosing-the-structural-point-and-radial-budget}

The positive radial Gram construction gives a rational matrix \[
 C\succ0,\qquad v_s^tCv_s=A(q),
 \tag{47.73}
\] with a rational positive lower eigenvalue bound of polynomial
logarithmic height. An affine positive original quadratic causes no
difficulty: \(1+q\) has a positive definite homogenized quadratic Gram,
and its multinomial expansion gives (47.73).

Construct the baseline before imposing any passing gate, as in Section
4. In row coordinates it has \[
 \nu_0=\frac1{4A_{U_{\max}}},\quad
 \widehat Q_0=t_0I,\quad S_0=t_0/2,\quad
 \rho_{i,0}=t_0j_i^-/4,
 \tag{47.74}
\] where \(j_i^-\) is a positive rational lower bound for the actual
ideal scale. Explicitly, take a rational \(c_0>0\) with
\(C\succeq c_0I\), a coefficient Gram \(H_F\succeq0\) for the identity
feature metric with norm bound \(B_F\), and coefficient Grams \(H_j\)
for the predicates with norm bounds \(B'_j\). For \(m>0\) predicates one
may take \[
 t_0=\frac{\nu_0c_0}{8(1+B_F)},\qquad
 \mu_{j,0}=\min\left\{\frac{B_j}{4},
                  \frac{\nu_0c_0}{16m(1+B'_j)}\right\}.
\] Omit zero-budget predicates and the multiplier formula when \(m=0\).
Then \(Z_0=(3/4)e_0e_0^t+\nu_0C-t_0H_F-\sum_j\mu_{j,0}H_j\) has lower
bound \((13\nu_0c_0/16)I+(3/4)e_0e_0^t\). In particular its fixed
\(Z_0\) satisfies \[
 Z_0\succeq\epsilon_0 I,\qquad
 Z_{U,0}\succeq\epsilon_0 I\quad(0\le U\le U_{\max})
 \tag{47.75}
\] for a written rational \(\epsilon_0>0\). This baseline and \(\nu_0\)
do not depend on the later choice of \(B_\nu\). Its objective \(\Phi_0\)
is nonnegative.

Choose the other budgets to contain both this baseline strictly and the
following fixed structural point: \[
 \widehat Q_*=tI,\quad S_*=t/2,\quad
 d_{i,*}=t,\quad \rho_{i,*}=tj_i^-/4,\quad t\ge4.
 \tag{47.76}
\] The positive floors are chosen below the baseline margins. The Schur
and hypograph constraints at (47.76) have slack, and
\(\Phi_*:=\Phi(b_*)\ge t/2\ge2\). This point need not satisfy the
polynomial identity. It is used only inside the structural support
function.

Let \(H_*\succeq0\) be the rational coefficient Gram for \(\Psi_*\) in
\(v_s\). It exists because \(\Psi_*\) is a positive quadratic mean
evaluation of actual affine features. Set \[
 \kappa=2+\operatorname{tr}(C^{-1}H_*)\ge2.
 \tag{47.77}
\] The largest eigenvalue of \(C^{-1/2}H_*C^{-1/2}\) is at most its
trace. Consequently \[
 \kappa C-H_*\succeq2C,\qquad
 \kappa A(q)-\Psi_*\ \hbox{is SOS of degree at most }2s.
 \tag{47.78}
\] All data in (47.76)--(47.78) are fixed before the radial budget.
Define \[
 w_{\min}=\frac1{4\kappa A_{U_{\max}}},\qquad
 B_\nu\ge
 \max\left\{\kappa+1,\ \nu_0+\frac8{\delta w_{\min}}\right\}.
 \tag{47.79}
\] This has polynomial logarithmic height in the expanded original data.
Its numerical magnitude is not enumerated. The independence of the
interval (47.70) for \(\nu\) is essential below.

\subsection{A rational reference that bounds every feasible
Gram}\label{a-rational-reference-that-bounds-every-feasible-gram}

An explicit rational positive definite reference moment matrix suffices.
Let \[
 \mathcal N_s=\{\alpha\in\mathbb Z_{\ge0}^d:|\alpha|\le s\}.
 \tag{47.80}
\] There are \(W\) nodes. The evaluation matrix
\(V_{\alpha,\beta}=\alpha^\beta\), for \(\alpha,\beta\in\mathcal N_s\),
is invertible. Indeed the multivariate Newton polynomials
\(\prod_i\binom{y_i}{\beta_i}\), ordered by total degree and a
compatible refinement, have triangular evaluation matrix with diagonal
one on these nodes. Their change of basis from monomials is invertible
over \(\mathbb Q\).

Define the rational reference functional and its moment matrix by \[
 L_{\rm ref}(f)=W^{-1}\sum_{\alpha\in\mathcal N_s}f(\alpha),
 \qquad M_{\rm ref}=W^{-1}V^tV\succ0.
 \tag{47.81}
\] Put \(H=\max(1,s)^{2s}\). Every reference moment through degree
\(2s\) has absolute value at most \(H\). Since \(V\) is an invertible
integer matrix, \[
 \det M_{\rm ref}\ge W^{-W},\quad
 \operatorname{tr}M_{\rm ref}\le WH,\quad
 \lambda_{\min}(M_{\rm ref})
 \ge\lambda_{\rm ref}:=\frac{W^{-W}}{(WH)^{W-1}}>0.
 \tag{47.82}
\] The formula also covers \(W=1\). We only use this reference for
finite-dimensional conditioning; its nodes need not be actual cap
points.

For a feasible identity, put \[
 R_U=1-\Psi_b+\nu(A(q)-A_U)-\sum_j\mu_jh_j
       =v_s^tZ_Uv_s.
 \tag{47.83}
\] The bounded variables \(b\), their fixed coefficient maps and
\(0\le U\le U_{\max}\) supply a rational uniform bound
\(\|\operatorname{coeff}R_U\|_1\le B_R\). It has polynomial logarithmic
height. Thus \[
 0\le\operatorname{tr}(Z_UM_{\rm ref})
       =L_{\rm ref}(R_U)\le B_RH,\qquad
 \|Z_U\|_{\rm op}\le\operatorname{tr}Z_U
       \le B_RH/\lambda_{\rm ref}.
 \tag{47.84}
\] Also \(\|Z\|_{\rm op}\le B_RH/\lambda_{\rm ref}
+B_\nu A_{U_{\max}}\).

For primal numerical optimization one may therefore add the redundant
fixed bound \[
 -M_ZI\preceq Z\preceq M_ZI,\qquad
 M_Z=2\left(1+B_RH/\lambda_{\rm ref}
                         +B_\nu A_{U_{\max}}\right).
 \tag{47.85}
\] It excludes no feasible identity at any grade and leaves strict
upper-budget room. The original compensated variable \(Z\), rather than
\(Z_U\), is bounded, so nesting as \(U\) decreases is preserved.

This is a bound for solving the primal. Its artificially bounded dual is
NOT the dual used below. Replacing the natural SOS support by a finite
matrix budget would destroy the automatic PSD conclusion.

\section{14. Acquiring the natural positive
dual}\label{acquiring-the-natural-positive-dual}

For a real functional \(\Lambda\) on polynomials through degree \(2s\),
let \(w=\Lambda(1)\) and \[
 M_s(\Lambda)_{\alpha,\beta}=\Lambda(y^{\alpha+\beta}).
 \tag{47.86}
\] Dualizing only the coefficient identity (47.72), with \(Z_U\succeq0\)
unbounded, gives the natural dual \[
 D_U(\Lambda)=
 \begin{cases}
 f_U(\Lambda),&M_s(\Lambda)\succeq0,\\
 +\infty,&\text{otherwise},
 \end{cases}
 \tag{47.87}
\] where the everywhere finite function is \[
 f_U(\Lambda)=w+\sup_{b\in\mathcal B}
 \left[\Phi(b)-\Lambda(\Psi_b)
       +\nu\{\Lambda A(q)-A_Uw\}
       -\sum_j\mu_j\Lambda h_j\right].
 \tag{47.88}
\] For PSD \(M_s\), the supremum of \(-\operatorname{tr}(Z_UM_s)\) over
\(Z_U\succeq0\) is zero. For a negative quadratic-form direction it is
infinite. This proves (47.87) exactly.

The primal feasible set is compact after the redundant bound (47.85),
and its strict baseline is in the relative interior before imposing the
coefficient identity. More explicitly, every coefficient polynomial
\(p\) has a symmetric rational Gram \(G_p\) with \[
 v_s^tG_pv_s=p,\qquad
 \|G_p\|_F\le\|\operatorname{coeff}p\|_2.
 \tag{47.89}
\] Choose one monomial split for each coefficient, with half entries off
the diagonal; different monomial sums occupy different pairs. Perturbing
only \(Z_{U,0}\) by \(G_p\) realizes an entire coefficient ball around
\(E_U=1\), without leaving its PSD cone. This is the equality-constraint
qualification for finite-dimensional convex strong duality.
Equivalently, the concave primal value as a function of the coefficient
right side is finite in a neighborhood of 1 and has a supporting
hyperplane there. The uniform bound (47.84), also valid for bounded
perturbations of that right side, supplies local compactness. It follows
that \[
 \max\{\Phi:E_U=1\}=\min_\Lambda D_U(\Lambda).
 \tag{47.90}
\]

Write \(\rho=\epsilon_0/2\). Choosing the perturbation in (47.89)
opposite \(\Lambda\) shows, on the finite cone, \[
 D_U(\Lambda)\ge\Phi_0+\rho\|\Lambda\|_2.
 \tag{47.91}
\] Take a rational \(P_{\max}\ge\max_{\mathcal B}\Phi\). Since
\(D_U(0)\le P_{\max}\), the minimum is attained, and every minimizer
lies in \[
 \|\Lambda_*\|<R,\qquad
 R=(P_{\max}-\Phi_0+1)/\rho.
 \tag{47.92}
\] The cone extension \(D_U\) is lower semicontinuous and coercive. It
is not claimed to be a finite Lipschitz function outside the PSD cone.

\subsection{A paid rational near-minimizer, even at a singular
optimum}\label{a-paid-rational-near-minimizer-even-at-a-singular-optimum}

The non-SOS support function \(f_U\) IS globally Lipschitz. Its affine
slopes are the coefficient vectors of \[
 1-\Psi_b+\nu(A(q)-A_U)-\sum_j\mu_jh_j.
 \tag{47.93}
\] The fixed budgets give a rational bound \(K\ge1\) for their Euclidean
norms, uniformly over all grades. Its logarithmic height is polynomial
in the expanded data.

We give the interior needed by the bounded rounded-ellipsoid contract.
Regard \(L_{\rm ref}\) in (47.81) as a coefficient vector
\(y_{\rm ref}\in\mathbb Q^p\), and put \[
 \alpha=\frac{R}{8(1+\|y_{\rm ref}\|_1)},\qquad
 \Lambda_G=\alpha L_{\rm ref},\qquad
 b_G=\min\left\{R/8,\frac{\alpha\lambda_{\rm ref}}{2W}\right\}.
 \tag{47.94}
\] Then \(\|\Lambda_G\|\le R/8\) and \(M_s(\Lambda_G)\succeq
\alpha\lambda_{\rm ref}I\). A perturbation \(\Delta\Lambda\) changes the
moment matrix by operator norm at most \(W\|\Delta\Lambda\|_2\).
Therefore the ball of radius \(b_G\) around \(\Lambda_G\) is entirely in
the PSD cone and in the norm ball of radius \(R/4\).

For a desired level slack \(a>0\), take \[
 H_0=1+P_{\max}+|\Phi_0|+KR,\quad
 \eta=\min(1/4,a/(8H_0)),\quad
 \Lambda_\eta=(1-\eta)\Lambda_*+\eta\Lambda_G.
 \tag{47.95}
\] Since \(f_U(\Lambda_G)\le P_{\max}+KR/8\) and the optimum is at least
\(\Phi_0\), convexity gives \(f_U(\Lambda_\eta)\le D_*+a/8\). Convexity
of the PSD cone and the ball in (47.94) give a ball of radius
\(\eta b_G\) around \(\Lambda_\eta\) inside that cone. Consequently, for
every threshold \(\tau\ge D_*+a\), the exact sublevel inside
\(\|\Lambda\|\le2R\) contains a ball of radius \[
 r_a=\min\{\eta b_G/2,\ a/(8K),\ R/4\}.
 \tag{47.96}
\] Its logarithmic reciprocal is polynomial in the expanded data and
\(\log(1/a)\). No positive eigenvalue of an unknown optimal moment
matrix is assumed.

At a rational query, first separate the outer ball and the exact moment
PSD constraint. A rational negative LDL witness gives a linear
coefficient cut for the latter. At an accepted PSD point \(\Lambda\),
maximize the linear expression in (47.88) over \(\mathcal B\) to
additive error \(\epsilon\), returning an EXACTLY FEASIBLE rational
\(b\). The inherited known-ball optimizer applies: \(\mathcal B\) has
the structural strict point, and all objective coefficients have the
written query height. Its geometric-mean cone separators are rational,
and no exact optimum on a thin boundary is required.

Let \(L\) be the value of (47.88) at this \(b\), and let \(g\) be the
coefficient vector (47.93) for this \(b\). Then \[
 L\le f_U(\Lambda)\le L+\epsilon.
 \tag{47.97}
\] If \(L>\tau\), the exact cut \[
 g\cdot(\Lambda'-\Lambda)\le\tau-L<0
 \tag{47.98}
\] contains every natural-dual point with \(D_U(\Lambda')\le\tau\). For
\(g=0\) the level is empty. Otherwise its weaker central cut suffices.
If \(L\le\tau\), return an approximate YES with an exact rational PSD
point satisfying \(D_U(\Lambda)\le\tau+\epsilon\).

Using (47.96), a fixed rounded-ellipsoid clock with no YES implies
\(D_*>\tau-a\). Run the robust threshold bisection with
\(a=\epsilon=\varepsilon/16\), initial bounds \(\Phi_0,P_{\max}\), and
stored witness \(\Lambda=0\). A YES replaces the upper bound by
\(\min(\mathrm{UB},\tau+\epsilon)\); a timed NO replaces the lower bound
by \(\max(\mathrm{LB},\tau-a)\). The interval width is at most half its
previous width plus \(\varepsilon/16\). Stopping at width
\(\varepsilon/2\) returns an exact rational PSD functional with \[
 D_U(\Lambda)\le D_*+\varepsilon/2.
 \tag{47.99}
\] The stored upper bound is a sound certificate of this objective
estimate; the support maximum need not be evaluated exactly.

All inner and outer queries, cuts and endpoints are rational. Rounded
ellipsoid arithmetic bounds the query heights; the inner objective and
accuracy then have polynomial written heights. The complete cost is a
fixed polynomial in \(p,W\), the structural dimensions, coefficient and
budget bit lengths, and \(\log(1/\varepsilon)\). All false threshold
calls use the same finite clocks. This is the bounded-dual acquisition
engine applied to the natural PSD cone, with the interior
(47.94)--(47.96) supplied explicitly.

\section{15. Positive mass and the original energy
bound}\label{positive-mass-and-the-original-energy-bound}

Suppose the acquired functional has a certified upper bound \[
 D_U(\Lambda)\le5/4.
 \tag{47.100}
\] Its moment matrix is exactly PSD, so \(w\ge0\). Test (47.88) at the
fixed point (47.76), with \(\nu=\kappa\) and all \(\mu_j=0\). Equations
(47.78) and PSD positivity give \[
 D_U(\Lambda)\ge
 \Phi_*+(1-\kappa A_U)w.
 \tag{47.101}
\] Since \(\Phi_*\ge2\), \(\kappa\ge2\), and \(A_U\ge1\), \[
 w\ge\frac{3}{4(\kappa A_U-1)}
       \ge \frac1{4\kappa A_{U_{\max}}}=w_{\min}>0.
 \tag{47.102}
\] Thus \(\ell=\Lambda/w\) is an exactly normalized positive truncated
moment functional. PSD alone would not imply \(w>0\); (47.101) is the
needed additional argument.

The full Lagrangian expression at the actual strict primal baseline
equals \(\Phi_0\), because \(E_U=1\). Now hold its \(Z_{U,0}\) and all
other variables fixed and vary only \(\nu\) upward in its independent
interval. This is legal in the unbounded structural support; it does not
require the perturbed coefficient identity. It gives \[
 D_U(\Lambda)\ge
 \Phi_0+(B_\nu-\nu_0)
          [\,\Lambda A(q)-A_Uw\,]_+.
 \tag{47.103}
\] The fixed \(Z_{U,0}\) contributes a nonpositive term to the full
support, which is allowed; equivalently one may use it as a lower test
before eliminating the SOS supremum. With (47.100), \(\Phi_0\ge0\),
(47.102), and (47.79), \[
 \ell A(q)\le A_U+
 \frac{5}{4(B_\nu-\nu_0)w_{\min}}
 \le A_U+5\delta/32
 < A_U+\delta/4.
 \tag{47.104}
\] There is no circular dependence: \(Q_*,\kappa,w_{\min},\nu_0\) are
fixed before \(B_\nu\), and the baseline uses the same \(\nu_0\).

\subsection{Jensen inside the available truncated
degree}\label{jensen-inside-the-available-truncated-degree}

The required Jensen inequality follows inside the available truncated
degree. Since \(q\) is a globally nonnegative quadratic, it is SOS, and
\(\ell(q)\ge0\). Put \[
 T=1+q,\qquad a=1+\ell(q)\ge1.
 \tag{47.105}
\] For \(s\ge2\), the exact identity \[
 T^s-a^s-sa^{s-1}(T-a)
  =(T-a)^2\sum_{j=0}^{s-2}(j+1)a^jT^{s-2-j}
 \tag{47.106}
\] is SOS of degree at most \(2s\). Indeed \(T\) and every nonnegative
integer power of \(T\) are SOS, and all scalar coefficients on the right
are nonnegative. Applying \(\ell\), with \(\ell(T-a)=0\), gives \[
 \ell((1+q)^s)\ge(1+\ell q)^s.
 \tag{47.107}
\] For \(s=1\) this is equality. No representing measure, moment
extension or univariate integral representation is used.

The derivative of \((1+x)^s\) is at least one for \(x\ge0\). Combining
(47.104)--(47.107) therefore yields \[
 \ell(q)\le U+\delta/4.
 \tag{47.108}
\] The weaker \(\delta/4\) margin is retained for later use. The
functional and all its first/second moments are exact rationals.

\subsection{The complete passing-menu or positive-moment
algorithm}\label{the-complete-passing-menu-or-positive-moment-algorithm}

The primal with the redundant bound (47.85) has exactly the natural
primal optimum, and the same uniform strict baseline. Its known-ball
optimizer returns a feasible rational certificate within any fixed
additive accuracy. Take accuracy at most \(1/16\). If its exact
\(\Phi\ge1\), run the established scalar-menu readout when that trial is
selected for readout.

Otherwise the primal optimum is less than \(1+1/16\). By (47.90),
acquiring a natural dual within \(1/16\) produces a certified bound
below \(9/8<5/4\). Equations (47.102) and (47.108) then apply. This
gives, on every paid trial, either a passing actual menu or an exact
rational functional satisfying \[
 \ell(1)=1,\qquad M_s(\ell)\succeq0,\qquad
 \ell(q)\le U+\delta/4.
 \tag{47.109}
\] No separate numerical rank reconstruction is part of this assertion.
A rational matrix can have full rank even when it is close to a singular
matrix.

All source preparation, actual ideals, row data and any prior quantum
calls retain their original costs. The two convex optimizations and
moment tests added here are deterministic classical. The scalar decoder
remains the established unary quantum operation; ordinary
small-dimensional fiber CVP has its independently priced cost.

\section{16. Small covariance rank gives an original word or a
cut}\label{small-covariance-rank-gives-an-original-word-or-a-cut}

Form the exact covariance
\(\Sigma_{ij}=\ell(y_iy_j)-\ell(y_i)\ell(y_j)\succeq0\). When its rank
is \(k\) within the paid ordinary-CVP dimension limit, the complete
low-rank alternative applies with the following grid refinement.

For this terminal the original optimization domain is the full supplied
affine lattice, apart from its stated forbidden zero. Auxiliary branch
clauses may be dropped when seeking an original competitor. If the
original problem itself imposes further constraints, the fiber minimum
needs a separately paid constrained solver; an unconstrained but
inadmissible fiber word is not accepted as a solution of that original
problem.

Acquire the saturated integer row lattice of \(\ker_{\mathbb Q}\Sigma\),
with basis \(T_0\), and put \(m=\ell(y)\). If any component \(a\) of
\(T_0m\) is nonintegral, its zero-variance reading gives \[
 \ell((t y-\lfloor a\rfloor)(t y-\lfloor a\rfloor-1))
       =(a-\lfloor a\rfloor)(a-\lfloor a\rfloor-1)<0.
 \tag{47.110}
\] This is a valid original integer-word cut. Otherwise \(a=T_0m\) is
integral. The integer row lattice of the rational kernel is saturated:
an integer row with a nonzero multiple in it already belongs to it. Its
Smith factors are therefore all one, so
\(T_0\mathbb Z^d=\mathbb Z^{d-k}\). Rational elimination and saturation
acquire these rows with polynomial written heights. This gives the
actual nonempty affine fiber \[
 C=\{y\in\mathbb Z^d:T_0y=a\}.
 \tag{47.111}
\] Minimize the ORIGINAL objective on it, excluding \(y_{\rm forbid}\)
when necessary, using the exact ordinary rank-\(k\) CVP contract. For an
excluded minimizer, nonzero parity-coset CVPs and exact tie checks keep
cost \(2^{O(k)}\); homogeneous SVP is used only when the original
objective is centered at that point.

If its allowed minimum \(\mu_C\le U\), return the verified original
minimizers. If \(\mu_C>U\), (47.67) gives \(\mu_C\ge U+\delta\). The
globally valid polynomial \[
 h_C=q-\mu_C+\max(1,\mu_C)\|T_0y-a\|^2
 \tag{47.112}
\] then satisfies \[
 \ell(h_C)=\ell(q)-\mu_C\le-3\delta/4.
 \tag{47.113}
\] Validity holds inside \(C\) by its exact original minimum, and
outside \(C\) because its integer residual has squared norm at least one
and \(q\ge0\).

A rank-zero fiber containing only the forbidden original zero instead
uses \(\|T_0y-a\|^2-1\), with expectation \(-1\). All these are actual
original-coordinate cuts. Their validity does not presume that (47.111)
contains an unknown first. At \(U=\mu\), a returned original word is a
first; at a larger grade it is an actual competitor.

The one-step cost is \(2^{O(k)}\) times a fixed polynomial in the
written source and moment bits. For \(k=O(\log^2(2d))\), this is strict
quasipolynomial. Every false and forbidden-point case is included. On a
zero-free sign source \(x=A\sigma/2\), a positive unit-diagonal query
\(\Gamma\succeq0\) also gives a section test when its measured grade is
at most the cap. Clear the columns \(A\Gamma e_i\) needed to span
\(\operatorname{im}(A\Gamma A^{\mathsf T})\) into the original lattice
with denominators at most \(D\). Either a scanned difference gives a cap
word or ellipsoid packing bounds the section rank by \(2^{53D^2}\). If
\(2\Gamma\) is integral, a root factor gives rank at most 15 after
testing its rows. A complete section miss separates the original query.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/LOW_RANK_DUAL_MOMENTS_AND_ORIGINAL_FIBER_CUTS.md}{Bounded
denominators and original sections}

\section{17. All integer gaps and the exact flat-moment
terminal}\label{all-integer-gaps-and-the-exact-flat-moment-terminal}

Low covariance rank is not the only checkable structure. A negative
polynomially weighted integer gap gives a valid cut without any
representation by atoms. When an exact moment matrix is flat, rational
multiplication algebra extracts every atom and either verifies an
original word or supplies such a cut.

\subsection{Separating every adjacent-integer
gap}\label{separating-every-adjacent-integer-gap}

Fix one ORIGINAL coordinate \(x=y_j\), and let \(v\) contain every
monomial through degree \(s-1\), with \(m=\binom{d+s-1}{s-1}\) entries.
From the available moments form \[
 A_i=\ell(x^ivv^{\mathsf T})\quad(i=0,1,2),\qquad
 H(a)=A_2-(2a+1)A_1+(a^2+a)A_0.
 \tag{47.114}
\] The assertion \(H(a)\succeq0\) means \(\ell(p^2(x-a)(x-a-1))\ge0\)
for every polynomial \(p\) in this written space. We can separate these
inequalities for ALL integers \(a\), without enumerating a numerical
coordinate interval.

Compute the exact bivariate polynomial \[
 \det(I+uH(T))=\sum_{k=0}^m c_k(T)u^k,\qquad
 r=\max\{k:c_k\not\equiv0\},\qquad f(T)=c_r(T).
 \tag{47.115}
\] There are \(O(m^2)\) coefficients because \(\deg c_k\le2k\).
Fraction-free polynomial arithmetic, or bounded-degree exact
interpolation, computes them in polynomial written cost and height.

For every real \(T\), symmetry gives real eigenvalues and
\(\det(I+uH(T))=\prod_i(1+u\lambda_i(T))\). Its degree in \(u\) equals
the rank of \(H(T)\): the product of its nonzero eigenvalues cannot
vanish. Therefore the rank is at most \(r\) everywhere and equals \(r\)
whenever \(f(T)\ne0\).

If \(r=0\), \(H\) is identically zero. Otherwise \(f\ne0\),
\(\deg f\le2r\), and the inertia of \(H(T)\) is constant on each open
interval between consecutive real roots of \(f\). A change in a nonzero
eigenvalue's sign would force a rank decrease. Test one integer in each
interval containing an integer, and separately every integer root of
\(f\). There are at most \(4r+1\) tests.

Exact real-root isolation and algebraic floor/ceiling tests find these
integers, including in unbounded intervals. Root magnitude and
separation bounds have polynomial binary height in the coefficients of
\(f\). Exact rational LDL at a test point either confirms PSD or returns
\(w\in\mathbb Q^m\) with \(w^{\mathsf T}H(a)w<0\). In the latter case \[
 h(y)=(w^{\mathsf T}v(y))^2(y_j-a)(y_j-a-1)
 \tag{47.116}
\] is nonnegative on every original integer word, has degree at most
\(2s\), and satisfies \(\ell(h)<0\). Its expanded coefficients have
polynomial written height.

Run this oracle for each original coordinate. It is exact separation in
moment space for infinitely many integer indices and all square
multipliers in a finite written space. It does not solve arbitrary thin
SDP feasibility, force a low rank, or imply that nonflat moments have an
underlying measure. The final subsection below explains its
finite-budget insertion.

This also resolves a common integrality pitfall. If \(b+Ty\) is a
full-rank integral score map, integer scores alone do not imply
\(y\in\mathbb Z^d\): \(T=(2)\), \(y=1/2\) is a counterexample. One must
also impose the actual image \(T\mathbb Z^d\), or test original
coordinates as above.

\subsection{Flatness gives finitely many positive
atoms}\label{flatness-gives-finitely-many-positive-atoms}

Suppose the exact rational moments pass \[
 M_s(\ell)\succeq0,\quad \ell(1)=1,\quad
 R=\operatorname{rank}M_s(\ell)
      =\operatorname{rank}M_{s-1}(\ell).
 \tag{47.117}
\] The Curto--Fialkow flat-extension theorem gives a unique representing
measure for these truncated moments with exactly \(R\) distinct real
atoms and positive masses. This is the named moment-theoretic import;
flatness is an exact rank test, not a consequence of a true singleton
target. The following finite extraction is the multiplication-algebra
method developed by Laurent--Rostalski.

Choose \(R\) monomials \(\mathcal B=(b_1,\ldots,b_R)\) of degree at most
\(s-1\), including one, whose moment columns are independent. Put \[
 G=(\ell(b_ib_j))_{i,j}>0,\quad
 H_j=(\ell(b_i y_j b_k))_{i,k},\quad X_j=G^{-1}H_j.
 \tag{47.118}
\] For the representing measure \(\ell=\sum_\nu w_\nu\delta_{a_\nu}\),
the evaluation matrix \(V_{\nu i}=b_i(a_\nu)\) is invertible, and \[
 G=V^{\mathsf T}\operatorname{diag}(w_\nu)V,\qquad
 X_j=V^{-1}\operatorname{diag}(a_{\nu j})V.
\] Thus the rational \(X_j\) commute and are self-adjoint for the
\(G\)-inner product.

For an integer \(c\ge0\), form \[
 X(c)=X_1+cX_2+\cdots+c^{d-1}X_d.
 \tag{47.119}
\] A pair of distinct atoms has equal value here at at most \(d-1\)
values of \(c\). Testing \(c=0,\ldots,(d-1)\binom R2\) therefore finds a
matrix whose characteristic polynomial \(\chi_c\) is squarefree. For
\(d=1\), use \(X_1\). All its roots are real and distinct.

Every \(X_j\) is a unique polynomial \(p_j(X(c))\) of degree less than
\(R\), found by rational linear algebra. Isolate each root
\(\theta_\nu\) of \(\chi_c\); the complete atom list is \[
 a_\nu=(p_1(\theta_\nu),\ldots,p_d(\theta_\nu)).
 \tag{47.120}
\] Each atom is handled in one real algebraic field of degree at most
\(R\), without forming a compositum of independent coordinate roots. If
\(e\) represents the constant monomial, its mass is \[
 w_\nu=e^{\mathsf T}G E_\nu e,\qquad
 E_\nu=e_\nu(X(c)),\qquad
 e_\nu(T)=\frac{\chi_c(T)}{(T-\theta_\nu)\chi_c'(\theta_\nu)}.
 \tag{47.121}
\] The division is polynomial division, not inversion of a singular
matrix.

Rational minor bounds control the matrices, characteristic polynomials
and \(p_j\) by polynomial bit lengths in \(W,d\) and the written
moment/source heights. Exact root isolation and algebraic signs have the
same polynomial written cost. They pay close roots, small masses, large
coordinate magnitudes and exact integer-boundary cases. No numerical gap
or lower atom-mass promise is supplied.

\subsection{Original words or rational localizer
cuts}\label{original-words-or-rational-localizer-cuts}

For a rational quadratic \(h\) and the basis \(\mathcal B\), its
localizer is \[
 L_h=(\ell(b_i b_jh))_{i,j}
    =V^{\mathsf T}\operatorname{diag}(w_\nu h(a_\nu))V.
 \tag{47.122}
\] If \(h\) is negative at an atom, this rational matrix is not positive
semidefinite. An exact rational negative LDL vector gives
\(p\in\operatorname{span}\mathcal B\) with \(\ell(p^2h)<0\). If
\(h\ge0\) on the original target, so is \(p^2h\); its degree is at most
\(2s\). No approximate interpolation selector or inverse atom weight is
needed.

A nonintegral original coordinate \(a_{\nu j}\) is separated by
\(h=(y_j-\lfloor a_{\nu j}\rfloor)(y_j-\lfloor a_{\nu j}\rfloor-1)\). If
all the integer-gap oracles pass, no positive atom can be nonintegral,
by (47.122). The forbidden original zero at
\(y_{\rm forbid}\in\mathbb Z^d\) is separated by \[
 h_0(y)=\|y-y_{\rm forbid}\|^2-1,
 \tag{47.123}
\] which is nonnegative at every other integer point. This handles
shifted objectives as well: a nonzero word of objective zero must not be
discarded by an inappropriate \(q-\delta\) predicate.

If neither defect occurs, every positive atom is an allowed original
integer word. They cannot all have grade above \(U\), because then every
grade would be at least \(U+\delta\), contradicting the acquired
mean-energy bound \(U+\delta/4\). Hence at least one actual original
word through \(U\) is extracted. This is a complete word-or-cut
alternative for the full original affine source with at most the stated
zero exclusion. It does not presume that the measure contains the
unknown first.

For a constrained original problem, include the actual admissibility
tests. A violated proved quadratic gives the same cut. Higher-degree
support requires sufficient truncation: for \(\deg h_j\le2a_j\), put
\(a_{\max}=\max(1,a_j)\). The exact conditions \[
 \operatorname{rank}M_s=\operatorname{rank}M_{s-a_{\max}},
 \qquad M_{s-a_j}(h_j\ell)\succeq0
 \tag{47.124}
\] force every atom to satisfy every \(h_j\), by choosing a full
evaluation basis in degree at most \(s-a_{\max}\) in (47.122). Scalar
inequalities \(\ell(h_j)\ge0\) alone do not do this. For example the
equally weighted atoms \(-1,1/2\) have positive mean \(y(y-1)\),
although the second atom violates that gap.

All extracted candidates are checked in the original source and
objective. At \(U=\mu\), an admitted nonzero word is a first. At a
larger grade it is a competitor. Complete extraction lists the atoms of
this measure; it need not list every original minimum tie. A kernel
polynomial of a flat moment matrix vanishes on those atoms, not
automatically on every retained first.

\subsection{The exact price of adding a valid
cut}\label{the-exact-price-of-adding-a-valid-cut}

For any returned valid cut \(h\) with \(\Lambda(h)<0\), normalize
\(\widetilde h=h/(-\Lambda h)\). Add an independent multiplier in
\([0,2]\). In the NATURAL dual (47.88) its exact contribution is \[
 2[-\Lambda\widetilde h]_+=2
 \tag{47.125}
\] at the old functional. Thus that particular witness can no longer
certify an objective at most \(5/4\). This prices the removal of one
functional; it does not prove that the next optimum has smaller
covariance rank or is flat.

Old primal certificates remain feasible at new multiplier zero. A strict
baseline persists by choosing a small positive new multiplier and
subtracting its coefficient Gram from \(Z_0\). The degree is at most
\(2s\), so the physical monomial dimension does not grow. Updated cut
heights, automatic \(M_Z\), coercivity margins and optimization clocks
are all charged. The fixed comparison point uses zero cut multipliers,
so \(\kappa,w_{\min}\) and the chosen radial budget need not depend on
the new cuts. The baseline keeps the same \(\nu_0\).

The cuts (47.110), (47.112), (47.116) remain valid on later original
caps. On bounded integral atom features, a certified rational row is a
positive combination of small integral valid rows, one of which is
strict at the same query. Their bit heights depend on the feature
dimension and coordinate bounds. Each row retains the validity domain
and exceptions of the original cut. All budgets in (47.71) stay fixed
during the search.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/MARKED_SVP_HEIGHT_COMPRESSION.md}{Compression
at a rational query}

For a prescribed portfolio, total cost is the sum of the expanded
classical optimization costs and the paid source preparation, scalar
lists and original CVP calls. In particular \(s=O(\log d)\),
quasipolynomially many written cuts and trials, and the stated
polynomial-logarithmic budget heights give quasipolynomial expanded work
with a fixed original-bit exponent. A potentially long adaptive sequence
has no asserted bound. Confidence is allocated to all inherited
randomized or quantum preparation/readout calls; the new rational convex
and algebraic operations themselves are deterministic.

\section{18. A scalar covariance supplies an affine-ball
test}\label{a-scalar-covariance-supplies-an-affine-ball-test}

A scalar projection gives a complete affine list and an original fiber
test. For the whole marked module of any fixed native rank, the
canonical filtration also determines the optimal normalized price of one
centered affine list.

Retain the actual affine source coordinates \(y\in\mathbb Z^d\), the
original objective \(q\), the queried cap \(U\), and the specified
forbidden original word. In this section an output may leave an
auxiliary chamber, but must satisfy the original problem. As in Section
16, extra constraints belonging to that original problem require a
separately paid constrained fiber solver. The default domain is the
whole supplied affine lattice apart from the forbidden word.

Let \(m=\ell(y)\) and
\(\Sigma=\ell(yy^{\mathsf T})-mm^{\mathsf T}\succeq0\). Choose a written
rational linear map \[
 L_1:\mathbb Q^d\longrightarrow K,\qquad
 A=L_1\mathbb Z^d,\qquad J=RA,\qquad
 k_0=\dim_{\mathbb Q}\ker L_1.
 \tag{47.126}
\] The actual additive image \(A\) and its fractional ideal closure
\(J\) are different objects. Compute the former from the image columns
and the latter from all their scalar rotations by rational HNF. For
\(L_1\ne0\), \(J\) is a full nonzero fractional ideal, even when the
ordinary rank of \(A\) is less than \(N\). Ideal membership will supply
a containing list; only membership in \(A\) gives an original inverse
fiber. A known affine offset in the reading can be absorbed into its
target.

Put \[
 c=\ell\bigl(|L_1(y-m)|^2\bigr)
   =\sum_{a,b}\Sigma_{ab}L_1(e_a)\overline{L_1(e_b)}\in K^+,
 \qquad g_0(J)=|\operatorname{Norm}(J)|^{2/N}.
 \tag{47.127}
\] Rational LDL writes \(c\) as a sum of positive rational multiples of
squared absolute values of field elements. Consequently either \(c=0\),
or \(c\) is positive at every embedding. No representing probability
measure is used.

\textbf{Inverse-covariance cap theorem.} If \(c\ne0\) and \[
 \operatorname{GM}(c)<2g_0(J),\qquad\text{equivalently}\qquad
 \operatorname{Norm}_{K/\mathbb Q}(c)
       <2^N|\operatorname{Norm}(J)|^2,
 \tag{47.128}
\] a complete unary affine list followed by rank-\(k_0\) original fiber
minimization returns either an allowed original word through \(U\), or a
rational quadratic nonnegative on that original cap and strictly
negative at the supplied \(\ell\). Completeness has the explicitly
allocated confidence of the list algorithm. Failure of (47.128) leaves
this test unresolved.

Here is the metric and a rational radius with a paid strict margin: \[
 \omega=c^{-1},\quad
 A_*={2^N|\operatorname{Norm}(J)|^2\over\operatorname{Norm}(c)}>1,
 \quad \eta=\min\left\{\tfrac12,{A_*-1\over N2^N}\right\},
 \quad R_*=1+\eta.
 \tag{47.129}
\] For \(q_\omega(z)=\operatorname{av}(\omega z\bar z)\), the old
expected energy is exactly one. Also
\((1+\eta)^N\le1+N2^{N-1}\eta<A_*\), and hence \[
 \ell\bigl(q_\omega(L_1(y-m))\bigr)=1,
 \qquad 1<R_*<2g_\omega(J).
 \tag{47.130}
\] All these quantities are exact field or rational data of polynomial
written height. A small strict margin costs its binary precision,
without enumeration up to \(1/\eta\).

Use the established complete closed-\(2g\) decoder on \(J\), with center
\(L_1m\), metric \(\omega\), and squared radius \(R_*\). For every
listed \(z\), decide whether \(z\in A\). If attained, integer normal
forms acquire \(\{y\in\mathbb Z^d:L_1y=z\}\), an actual ordinary
rank-\(k_0\) affine lattice. Minimize the original objective on this
fiber, retaining the forbidden-point and all-tie conventions of Section
16. A singleton is tested directly. The cost is \(2^{O(k_0)}\) times
polynomial written arithmetic per label; no fractional-ideal metric is
assigned to this ordinary fiber.

If one fiber has an allowed word through \(U\), return it. If every
listed attained fiber has complete NO through \(U\), every original cap
word has \(q_\omega(L_1(y-m))>R_*\). Thus \[
 h(y)=q_\omega(L_1(y-m))-R_*\ge0
       \quad\text{on the original cap},\qquad
 \ell(h)=-\eta<0.
 \tag{47.131}
\] The negativity is at the query that supplied \(m,\Sigma\), rather
than at a substitute covariance. Unattained ideal labels and false
original fibers are explicitly included in the cost.

This metric is optimal for the stated fixed-feature test. For any
totally positive scalar weight \(e\), arithmetic--geometric mean gives
\[
 {\ell(q_e(L_1(y-m)))\over g_e(J)}
  ={\operatorname{av}(ec)\over g_0(J)\operatorname{GM}(e)}
  \ge {\operatorname{GM}(c)\over g_0(J)}.
 \tag{47.132}
\] Equality holds at \(e=c^{-1}\) and center \(L_1m\). Thus (47.128) is
exact for this scalar test. On the full module average the centered
covariance over the mark, retaining the original mean \(m\). When this
average is positive, let \(d_i,s_i\) be the ordinary dimensions and
squared slopes of its inverse metric in the canonical filtration. The
optimal centered price divided by the least squared slope is
\(\sum_i d_i/s_i\). Rescaling the graded blocks gives a rational metric
within a factor two. At a fixed price budget the complete affine list
returns a cap word or a cut violated at this query. For a singular
average, first solve the integral affine slice of its range. Even the
uniform rotations of a unary first can have optimal price of order
\(n\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/INVERSE_COVARIANCE_AFFINE_CAP_ORACLES_AND_SCHUR_RESIDUAL_READOUT.md}{Fixed-rank
optimum and affine slices}

If \(c=0\), take a saturated integer row basis \(T_0\) of the rational
row space of \(L_1\). Then \(T_0\Sigma T_0^{\mathsf T}=0\),
\(\ker T_0=\ker L_1\), and saturation makes its integer target full. A
nonintegral component of \(T_0m\) gives the negative integer gap
(47.110). Otherwise the fiber \(T_0y=T_0m\) is attained. Its complete
original minimization either returns a word through \(U\), or gives the
cap-valid cut \[
 \|T_0y-T_0m\|^2-1,\qquad
 \ell\bigl(\|T_0y-T_0m\|^2-1\bigr)=-1.
 \tag{47.133}
\] This includes forbidden singletons and allowed singletons above the
cap. For \(L_1=0\), the fiber is the whole original source, so its full
dimension is charged. No dimension reduction is claimed in that case.

\subsection{An exact source grid extends the radius
test}\label{an-exact-source-grid-extends-the-radius-test}

There is an arithmetic strengthening of (47.128), including its closed
endpoint. Keep \(c\ne0\), the same metric \(\omega=c^{-1}\), and the
unchanged query. In the ACTUAL integral source coordinates write \[
 \phi(y)=q_\omega(L_1(y-m))
        =b+\lambda^{\mathsf T}y+y^{\mathsf T}Hy,
 \qquad \ell(\phi)=1.
\] Compute the positive rational gcd \[
 h=\gcd_{\mathbb Q}\left(
 \{\phi(e_i)-b\}_i,\ \{2H_{ii}\}_i,\
 \{2H_{ij}:i<j\}\right).
\] The identity \[
 \phi(y)=b+\sum_i(\phi(e_i)-b)y_i+
       \sum_i2H_{ii}\binom{y_i}{2}+
       \sum_{i<j}2H_{ij}y_iy_j
\] places every original value in \(b+h\mathbb Z\). Conversely its
coefficients are first and second finite differences of actual source
values, so this is the exact additive difference grid. Not every grid
level need be attained. Here \(h>0\), since a nonzero \(L_1\) and the
positive scalar metric give \(H\ne0\).

Set \[
 R_0=b+h\left\lfloor\frac{1-b}{h}\right\rfloor,
 \qquad R_0\le1<R_0+h.
\] If \(R_0<0\), nonnegativity of \(\phi\) immediately gives the
globally source-valid cut \(\phi-(R_0+h)\), with OLD value
\(1-(R_0+h)<0\). If \(R_0\ge0\) and \(R_0\le2g_\omega(J)\), list through
squared radius \(R_0\) using the same center, actual-image filtering and
original fibers as above. Complete NO implies \(\phi\ge R_0+h\) on the
original cap, giving the same strictly negative cut. At \(R_0=0\), only
the center label and its one original fiber need be tested.

The radius comparison is exact: \[
 R_0^N\operatorname{Norm}(c)
     \le2^N|\operatorname{Norm}(J)|^2.
\] Thus \(\operatorname{GM}(c)\le2g_0(J)\) suffices, including equality,
and the source grid may also pass when \(1>2g_\omega(J)\). The
continuous optimality statement (47.132) remains valid: the extra
separation comes from the next integer-source value, rather than a
radius above the OLD mean. A zero-content written quadratic is constant
and is handled directly; the \(c=0\) branch above is unchanged.

The grid uses \(O(d^2)\) rational coefficients, gcd and one floor,
without a numerical grade or denominator scan. Positive-radius readout
has the same cost (47.136), original-height exponent and
list-completeness confidence. A NO cut retains the searched cap as its
validity ceiling. Filtering cannot certify completeness of a
probabilistic list, and a branch-restricted inverse gives only a
branch-valid cut.

For a calibrated example, take \(K=\mathbb Q(i)\), source
\(\mathbb Z[i]\), identity reading, original squared norm, excluded zero
and \(U=3\). The PSD query \(m=(1/2,0)\), \(\Sigma=(17/16)I_2\) has
expected original energy \(19/8<3\). Its field covariance is
\(c=17/8>2\), so (47.128) fails. Yet \[
 \phi(y)=\frac8{17}\bigl((y_1-\tfrac12)^2+y_2^2\bigr),
 \quad b=\frac2{17},\quad h=\frac8{17},\quad
 R_0=\frac{10}{17}<\frac{16}{17}=2g_\omega(J),
 \quad R_0+h=\frac{18}{17}>1.
\] The new list contains the original word \(1\). This separates the two
acquired tests on the same easy source and query; it supplies no general
passing guarantee. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ACTUAL_SOURCE_VALUE_GRIDS_AND_INVERSE_COVARIANCE_CAP_TESTS.md}{standalone
value-grid proof} records the full source, boundary and confidence
contract.

\subsection{A Schur residual with few ordinary inverse
coordinates}\label{a-schur-residual-with-few-ordinary-inverse-coordinates}

There is an input-computable family of maps with a small inverse
dimension. Suppose the source has a full unary chart \(x=a_0+By\), where
\(B\) is an ordinary basis of a fractional ideal and
\(y\in\mathbb Z^N\). From a written matrix \(f\) of \(k\) ordinary
readings choose covariance-independent rows \(f_0\). Define \[
 P=f_0\Sigma f_0^{\mathsf T}>0,\quad C=\Sigma f_0^{\mathsf T},
 \quad \Pi=CP^{-1}f_0,\quad
 \Sigma_0=\Sigma-CP^{-1}C^{\mathsf T}.
 \tag{47.134}
\] An empty independent bank means \(\Pi=0\) and \(\Sigma_0=\Sigma\).
Since \(f_0C=P\), direct multiplication gives \[
 \Pi^2=\Pi,\qquad
 (I-\Pi)\Sigma(I-\Pi)^{\mathsf T}=\Sigma_0\succeq0.
 \tag{47.135}
\] Use \(L_1=B(I-\Pi)\). Its ordinary kernel is
\(\operatorname{im}\Pi\), of dimension
\(\operatorname{rank}(f\Sigma f^{\mathsf T})\le k\). The scalar
covariance (47.127) is computed from \(\Sigma_0\), so the variance
removed by the Schur complement does not enter its test. Recompute the
actual image and ideal closure for this map. Its binary denominators and
the enlargement from \(A\) to \(J\) affect the measured scale;
projection is not assumed to improve (47.128). The map need not be
\(K\)-linear, and a proper ordinary source must use its own written map
rather than this full-span formula.

For a paid bank of \(M\) maps, let \(k_{\max}\) bound their actual
inverse dimensions. Complete affine lists, original fibers, and all
failed labels cost \[
 M\,2^{O(\log^2(2N))}\,2^{O(k_{\max})}
       \operatorname{poly}(N,d,\beta,\log(1/\varepsilon)).
 \tag{47.136}
\] Here \(\beta\) includes the original source, query and acquired map
heights. There is a fixed exponent on that binary height. The new
formation is classical; the affine list is the existing unary quantum
algorithm. The bound is quasipolynomial for a quasipolynomial bank and
\(k_{\max}=O(\log^2(2N))\).

\section{19. Integral content supplies a second cap
test}\label{integral-content-supplies-a-second-cap-test}

\textbf{Primitive Hermitian values below twice the minimum.} Let
\(L=\bigoplus_i I_i e_i\) be a projective \(R\)-module with positive
invariant metric, squared minimum \(\mu\), and \(C=\sum_i(x_i)I_i^{-1}\)
for \(0\ne x\in L\). In the ordinary lattice underlying
\(L\otimes_R\bar L\), the tensor \(x\otimes\bar x\) is divisible by a
rational prime \(p\) exactly when \(C\bar C\subseteq pR\), by its
coordinates in the tensor pseudo-basis. Such divisibility gives a
nonzero original word of grade at most \(q(x)/2\).

Indeed, at \(2\) the unique prime valuation forces \(x/(1+i)\in L\). For
odd \(p\) the entire \(p\)-part of \(C\) descends to an ideal \(D\) of
the standard subfield of degree \(d=\min(N,2^{v_2(p-1)-1})\) for
\(p\equiv1\bmod4\), or \(d=\min(N,2^{v_2(p+1)})\) otherwise. When
\(d<N\), the order of \(p\) modulo \(2N\) is \(N/d\) times its order
modulo \(2d\), so each lower place has one unramified extension. Then
\(D\bar D\subseteq(p)\) gives \((\operatorname{N}D)^{2/d}\ge p\). The
original lattice contains \(D^{-1}x\). Its squared determinant scale is
at most \(q(x)/p\), since the normalized trace metric of the lower power
basis is the identity and the geometric mean of the induced weights is
at most their mean \(q(x)\). The Euclidean ball bound gives
\(\gamma_d\le(d+2)/\pi<p/2\) for \(p\ge7\), as \(d\le p+1\). It suffices
also for \(p=5\), where \(d\le2\). Over \(3\), divide by an occurring
\(1\pm\sqrt{-2}\), of constant squared modulus three, or by \(3\) in
degree two.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/SMALL_FIELD_COFACTOR_CUTS.md}{Subfield
cofactor descent} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/NO_ODD_PRIME_OF_RESIDUE_DEGREE_AT_LEAST_ONE_EIGHTH_ON_NEAR_FIRST_WORDS.md}{Odd
prime descent}

Thus every \(q(x)<2\mu\) has primitive Hermitian tensor. The endpoint is
sharp at \((1+i)x\) for a first \(x\). In unary coordinates
\(q(x)=\operatorname{av}(\alpha x\bar x)\), a specified totally positive
rational ray contains at most one such value \(\alpha x\bar x\). Take
its primitive positive generator in the fractional ideal
\(\alpha I\bar I\) by HNF. Finding a word representing that value is a
separate norm equation.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/FLAT_PROFILE_GRADE_AND_SPREAD.md\#primitive-hermitian-profiles-on-the-first-shell}{Earlier
first-shell result on canonical ideal classes} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/GLOBAL_PROFILE_RAY_SEARCH.md}{Profile-ray
search}

For an arbitrary cap, an integral statistic from uncentered moments
gives a complete list below expectation eleven and a deterministic
variant below two.

This section has a more specific source hypothesis than Section 18.
Supply a full homogeneous \(R\)-module \[
 \mathcal L=B\mathbb Z^{Nr}\subset K^r
 \tag{47.137}
\] with its actual ordinary basis and positive native Hermitian original
objective. The module can be nonfree over \(R\). Original zero is
excluded. This hypothesis must be checked in the current original chart:
a general affine source or a packed additive source is not silently
substituted for (47.137). The order-one restriction of the acquired
\(\ell\) suffices; no higher moments or true first-shell distribution
are needed.

Form \(H=\ell(xx^*)\), including the contribution of the mean. It is PSD
at every embedding. Acquire its field image \(W\), a basis
\(E:K^k\to W\), a left inverse \(F\), and a \(K\)-linear annihilator
\(P\) of \(W\). Then \(k=\operatorname{rank}_K H\) and \(FHF^*\) is
positive definite at every embedding when \(k>0\). Rational elimination
and HNF acquire the actual section \(\mathcal L_W=\mathcal L\cap W\) and
its coordinate ideals \[
 I_j=F_j(\mathcal L_W),\qquad h_j=(FHF^*)_{jj}\gg0.
 \tag{47.138}
\] Each \(I_j\) is a full fractional ideal. It is obtained from the
actual section, not from the formal field support alone.

On an ordinary integral basis \(b_{j,1},\ldots,b_{j,N}\) of \(I_j\),
compute \[
 (G_j)_{ab}=\operatorname{av}(b_{j,a}\overline{b_{j,b}}/h_j).
 \tag{47.139}
\] Let \(a_j>0\) generate the rational subgroup spanned by ALL entries
of \(G_j\). A common denominator and one integer gcd compute this
bilinear content. The Gram \(G_j/a_j\) is integral and primitive.
Consequently \[
 q_j(z)=\operatorname{av}(|z|^2/(a_jh_j)),\quad
 T(x)=\sum_{j=1}^k q_j(F_jx),\quad
 \rho=\ell(T)=\sum_{j=1}^k a_j^{-1}
 \tag{47.140}
\] are acquired exactly. On \(\mathcal L_W\), \(T\) is integer-valued
and positive on nonzero words. It is nonnegative on the whole vector
space. Changing the ordinary basis of an ideal leaves its content
unchanged; multiplying a coordinate by a nonzero field scalar gives an
isometric actual Gram and also leaves the content unchanged. Scaling a
reading alone cannot improve \(\rho\).

To cover cap words outside \(W\), choose an ordinary integer \(c>0\)
with \(cP(\mathcal L)\subset R^{r-k}\), and put \[
 B_W(x)=\sum_{i=1}^{r-k}\operatorname{av}|c(Px)_i|^2.
 \tag{47.141}
\] The dyadic power basis is orthonormal, so \(B_W\) is zero on \(W\)
and a positive integer on every source word outside it. Also
\(\ell(B_W)=0\), because \(PHP^*=0\). Denominator clearing has
polynomial binary cost. For \(W=K^r\), use \(B_W=0\). For \(H=0\), take
\(P=I\); then \(B_W-1\) already is a globally valid nonzero-word cut
with expectation \(-1\).

\textbf{Content cap theorem.} If \(k>0\) and \(\rho<11\), the algorithm
below returns an actual nonzero original word through \(U\), or a native
Hermitian quadratic plus a constant that is nonnegative on the entire
original energy cap and negative at this same \(\ell\). Every
complete-list error is charged. The statistic and the test are always
acquired; the inequality \(\rho<11\) is a conditional gate.

For each actual integral unary lattice \((I_j,q_j)\), invoke the public
complete ball theorem through squared grade ten. It supplies every
\(z_j\) with \(q_j(z_j)\le10\), including zero and all ties, in unary
quantum cost
\(2^{O(\log^2(2N))}\operatorname{poly}(\beta,\log(1/\varepsilon_j))\).
No unimodularity or principal ideal hypothesis is imposed. Form only
tuples satisfying \(\sum_jq_j(z_j)\le10\), and reconstruct \(x=Ez\).
Check \(x\in\mathcal L\), \(x\ne0\), and its ORIGINAL energy
\(q(x)\le U\). The product of coordinate ideals can strictly contain
\(F(\mathcal L_W)\); the original membership test is essential.

The shared grade bound keeps tuple processing polynomial even in written
\(k\). In an integral lattice of ordinary dimension \(D\), a shell of
integer squared grade \(s>0\) has at most \(\binom{D+2s}{2s}\) points.
For each shell vector \(v\), the polynomial
\(\prod_{a=-s}^{s-1}(\langle v,X\rangle-a)\) vanishes on every other
shell vector and not on \(v\). These polynomials are linearly
independent in degree at most \(2s\), proving the bound. Applied to
successive direct sums, the number of partial tuples through grade ten
is at most \[
 1+\sum_{s=1}^{10}\binom{jN+2s}{2s}
 \tag{47.142}
\] after \(j\) coordinates. Extending these lists under the common
budget therefore costs \((Nk)^{O(10)}\) polynomial-bit operations,
rather than a full Cartesian product of \(k\) lists.

If no tuple gives an allowed original cap word, completeness and
integrality force \(T\ge11\) on the nonzero original cap inside \(W\).
Outside \(W\), use \(B_W\ge1\). Thus \[
 h_{10}(x)=T(x)-11+11B_W(x)\ge0
       \quad\text{on that original cap},\qquad
 \ell(h_{10})=\rho-11<0.
 \tag{47.143}
\] All terms are native Hermitian plus a constant. In particular their
expectation is determined by the uncentered \(H\). The proof did not
assume that all cap words lie in its image, or that \(H\) came from
actual words.

\subsection{The deterministic grade-one
option}\label{the-deterministic-grade-one-option}

Set \(w_j=a_jh_j\). Integrality of every bilinear pairing and its scalar
rotations gives \(w_j^{-1}I_j\bar I_j\subset R\): its power-basis
coefficients are precisely these pairings. If \(q_j(z)=1\), the totally
positive algebraic integer \(z\bar z/w_j\) has average one. Its positive
integer norm and AM--GM force it to equal one. Hence \[
 w_jR=(z\bar z)R\subset I_j\bar I_j\subset w_jR,
 \qquad I_j=zR.
 \tag{47.144}
\] The last equality follows also by taking norms of the two fractional
ideals \(zR\subset I_j\).

First test \(I_j\bar I_j=w_jR\). If it fails, the nonzero grade-one list
is empty. If it holds, the established prescribed-generator algorithm
decides whether there is \(z\) with \(I_j=zR\) and \(z\bar z=w_j\), and
constructs one on YES. Its exact input hypothesis is now met.
Multiplication by the \(2N\) roots of unity gives every grade-one word:
the quotient of any two is a unit of absolute square one, hence a root
of unity. Include zero and test the single-coordinate unit tuples in the
original source and energy. If \(\rho<2\), a complete NO gives the cut
\[
 \rho<2,\qquad h_1=T-2+2B_W,
 \qquad \ell(h_1)=\rho-2<0.
 \tag{47.145}
\] This variant is deterministic classical. It makes no arbitrary
prescribed-norm call and enumerates no unknown cofactor.

The full grade-ten cost is \[
 k\,2^{O(\log^2(2N))}
   \operatorname{poly}(N,r,\beta,\log(k/\varepsilon))
   +(Nk)^{O(10)}\operatorname{poly}(N,r,\beta).
 \tag{47.146}
\] Only the complete unary lists are new calls to a previously developed
quantum algorithm. Ideal formation, contents, support penalties and
tuple processing are classical. All written coordinate choices and their
heights are charged. A source-computed bank of alternative field bases
is processed at its full size; no favorable orientation is assumed.

\subsection{Cap validity, confidence, and the original
query}\label{cap-validity-confidence-and-the-original-query}

The data from (47.109) have \(\ell(q)\le U+\delta/4\), but these readers
test actual words against the exact original cap \(q\le U\). They
neither round the mean energy down nor assume that the query is
supported in that cap. Both sections obtain a cut from a COMPLETE NO of
an original inverse. Exact output checks certify every returned word,
but do not certify that a quantum list omitted none. For a bounded
portfolio, allocate the total error over every unary list and every
outer call before accepting NO-based cuts. A recognized failure returns
a miss. A summable schedule such as \(\varepsilon/[j(j+1)]\) is also
valid, with its logarithmic amplification cost, but supplies no bound on
the number of calls.

The cuts (47.131), (47.133), (47.143), and (47.145) are valid through
their queried cap and every smaller cap, rather than automatically at
all larger energies. They may be inserted into the bounded processor
after fixing that validity ceiling as \(U_{\max}\), or into a later
search entirely below it. One must not add them to a larger fixed-grade
family without a new validity proof. On the joint list-completeness
event, their validity holds on every original word in the stated domain,
and hence on any retained first subset there.

Each cut has degree two in original coordinates. Its negative
expectation is evaluated at the original \(\ell\); with
\(\Lambda=w\ell\), the independent multiplier normalization (47.125)
therefore applies to that same dual witness. The physical SOS order does
not increase, although new coefficient heights and baseline bounds are
charged. A word through \(U\) is a first only when \(U\) is the original
first grade or an independent original-grade certificate proves
optimality. Neither gate is asserted to pass uniformly, and repeated cap
cuts have no asserted termination bound.

\section{19A. One homogeneous tag and a controlled first projector
cut}\label{a.-one-homogeneous-tag-and-a-controlled-first-projector-cut}

The next two results add a complete inverse for small affine tag planes
and a way to retain one deliberately chosen projector statistic during
covariance replacement. The replacement does not make the unchanged
original query have small rank.

\subsection{A bounded integral tag with a complete original
inverse}\label{a-bounded-integral-tag-with-a-complete-original-inverse}

Here the all-input score construction concerns the original homogeneous
marked-lattice shortest-vector problem, of native rank \(r\), field
degree \(N\) and ordinary dimension \(d=rN\). Thus
\(q(y)=y^{\mathsf T}Gy\) in the actual integer coordinates; this
original norm and its ties are retained. The paid
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/TIGHT_ORBIT_READINGS.md}{orbit-score
construction} acquires a square integral nonsingular matrix \(S\), with
its rows grouped into \(r\) signed root orbits, and an actual nonzero
incumbent of grade \(U_0\). It supplies an explicit integer score bound
\(Q=O_r(d^4)\) at fixed native rank. Check the orbit identities, the
incumbent and, for every row \(s_i\), \[
 U_0s_iG^{-1}s_i^{\mathsf T}\le Q^2.
 \tag{47.147}
\] Cauchy--Schwarz then certifies \(|s_i y|\le Q\) for EVERY original
word with \(q(y)\le U_0\). Accepted cap coverage is exact; the source
preparation retains its proved quantum clock and confidence. No
recognition of the incumbent's approximation ratio to the unknown
minimum is needed for this check. Use this construction only at queried
grades \(U\le U_0\).

Let \(e\) be the least dyadic integer at least \(r\), and put \(M=eN\),
\(K'=\mathbb Q(\eta)\), \(R'=\mathbb Z[\eta]\), where
\(\eta=\zeta_{2M}\) and \(\eta^e=\zeta_{2N}\). With
\(\zeta=\zeta_{2N}\), put \(z_i(y)=\sum_{j<N}(Sy)_{ij}\zeta^j\),
ordering each score orbit so that \(z_i(\zeta y)=\zeta z_i(y)\), and
define \[
 w(y)=\sum_{i<r}\eta^i z_i(y),\qquad
 \sigma(\eta)=\eta^{-3},\qquad F(y)=w(y)^3\sigma(w(y)).
 \tag{47.148}
\] The score coefficients occupy distinct powers \(\eta^{i+ej}\); hence
packing is injective, with ordinary coefficient extraction and
\(S^{-1}\) as inverse. Unused power coordinates and actual integral
source membership are checked. The packed source is additive and need
not be an \(R'\)-ideal. The tag is integral, homogeneous of degree four
and constant on every original signed root orbit.

Signed convolution bounds every tag coefficient on the cap by
\(H=M^3Q^4\). Choose \[
 q_{\rm tag}=2^m>2H\text{ minimally},\qquad q_{\rm tag}\le4H.
 \tag{47.149}
\] A tag residue modulo \(q_{\rm tag}R'\) therefore specifies at most
one possible exact bounded tag, obtained by centering the coefficients.
The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ONE_QUARTIC_INTEGER_READING_FOR_ORIGINAL_SHORTEST_ORBIT_FIBERS.md}{complete
quartic inverse} lists every bounded \(w\) for that exact tag in
deterministic polynomial written time, including false tags. It keeps
the automorphism unit in its ramified normalization; it assumes neither
a supplied valuation nor a unit tag. Exact unpacking, original
membership, nonzeroness and the ORIGINAL norm filter the list. An exact
tag has at most \(2M\) roots, possibly several original rotation orbits;
all are checked.

A written ordinary-rank-\(b\) affine plane \(\mathcal P\subset K'\) has
either no integral point or an attained rank-\(b\) affine lattice
\(\mathcal P\cap R'\). Reduce each integer basis coefficient modulo
\(q_{\rm tag}\), giving at most \(q_{\rm tag}^b\) trials. Center each
residue, test its EXACT tag against \(\mathcal P\), and run the
preceding inverse. This reads every original cap word mapping to the
plane, in \[
 (MQ)^{O(b+1)}\operatorname{poly}(d,\beta)
   =N^{O_r(b+1)}\operatorname{poly}(\beta)
   \quad\text{at fixed }r,
 \tag{47.150}
\] after score preparation. The polynomial exponent on original binary
height \(\beta\) is fixed. Binary-tall offsets do not create a
numerical-height scan. Thus \(b=O(\log N)\) gives strict quasipolynomial
readout; fixed \(b\) gives polynomial post-preparation time.

Supply an exact rational normalized positive order-one TAG query, with
mean \(v\) and covariance \(\Sigma_F\). It may be a separate block, or
be computed from physical moments through degree eight with sufficient
moment positivity; ordinary physical order-one data alone do not
determine it. Take a saturated integer basis \(T\) of \(\ker\Sigma_F\).
A nonintegral coordinate of \(Tv\) gives the adjacent-integer cut of
Section 16. Otherwise \(Tv=a\) is attained over the integral tag
coordinates. The plane \(Tz=a\) has dimension
\(b=\operatorname{rank}\Sigma_F\), so (47.150) either returns an
original cap word or proves the cap-valid OLD-query separator \[
 h(z)=\|Tz-a\|^2-1\ge0,
 \qquad \ell(h)=-1.
 \tag{47.151}
\] This is a complete original inverse, not an assumption of an occupied
tag center. The pulled-back cut has physical degree at most eight, so
using it in the physical certificate requires the corresponding order,
at least \(s=4\). Its validity ceiling is the queried original cap. A
true query on one original rotation orbit has tag covariance zero, but
no algorithm supplying that true query is inferred.

\subsection{Retaining one first projector price at rank
eight}\label{retaining-one-first-projector-price-at-rank-eight}

There is a further operation for ANY supplied scalar tag query over a
dyadic field. Write \(F^+=(K')^+\), choose a written totally positive
\(\alpha\in F^+\), use
\(\operatorname{av}_{K'}=M^{-1}\operatorname{Tr}_{K'/\mathbb Q}\), and
put \[
 c=\ell((F-v)\overline{(F-v)}),\qquad
 E=\operatorname{av}_{K'}(\alpha c),\qquad
 c=b_1^2+\cdots+b_4^2,\quad b_j\in F^+.
 \tag{47.152}
\] If \(c=0\), positivity implies \(\Sigma_F=0\), and the point inverse
applies directly. Otherwise \(c\) is totally positive. The already
proved
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/original-target-2026-12-05/continuation/FOUR_SQUARE_COMPILER_AUDIT.md}{real-dyadic
four-square compiler} acquires the four \(b_j\) in classical Las Vegas
expected polynomial bit time, with recognized bounded-clock
amplification.

Let \(V=\operatorname{span}_{\mathbb Q}\{b_1,\ldots,b_4\}\) and let
\(\Sigma_R\) be their ordinary column-square covariance. Keep the same
mean \(v\). Its range has dimension at most four and its native
covariance is \(c\). Multiplication by \(i\) gives a second covariance
\(\Sigma_I\) with range \(iV\) and the same native covariance. Since
\(\alpha\) and the \(b_j\) are real at the CM involution, \(V\) and
\(iV\) are orthogonal for
\(q_\alpha(z)=\operatorname{av}_{K'}(\alpha z\bar z)\).

Write \(G_\alpha\) for the ordinary power-basis Gram of \(q_\alpha\).
Compute the rational \(q_\alpha\)-orthogonal projection \(P\) onto
\(V\), its complementary quadratic matrix
\(Q_{\perp}=(I-P)^{\mathsf T}G_\alpha(I-P)\), and the OLD price \[
 \tau=\operatorname{tr}(Q_{\perp}\Sigma_F),\quad
 0\le\tau\le E,\qquad
 \widehat\Sigma=(1-\tau/E)\Sigma_R+(\tau/E)\Sigma_I.
 \tag{47.153}
\] The two endpoints have projector prices zero and \(E\). Hence this
exact rational mixture has rank at most eight and preserves the OLD
mean, native covariance and this ONE projector price. All supplied
\(\alpha\), source-chart and coset heights are included in the
polynomial bit cost. It does not preserve arbitrary other tag quadratics
or mixed physical/tag moments. Separate physical moment blocks can be
left unchanged; an unchanged cross block in a joint covariance requires
a separate proof of positivity.

The first plane \(v+V\) has ordinary dimension at most four. For the
integral tag \(F\), its complete inverse is (47.150). If that inverse
returns NO, set \(\psi(z)=(z-v)^{\mathsf T}Q_{\perp}(z-v)\). Its values on
\(R'\), or a tighter known actual tag coset, lie in a computed rational
grid \(b_0+h\mathbb Z\). The finite-difference formula of Section 18
gives \(h\), without enumerating grid levels. Its least strictly
positive grid value is \[
 \eta_{\rm grid}=b_0+h\left(\left\lfloor-b_0/h\right\rfloor+1\right)>0,
 \qquad \psi-\eta_{\rm grid}\ge0\text{ on the original cap}.
 \tag{47.154}
\] A zero-content constant restriction is handled directly. The cut's
OLD expectation is \(\tau-\eta_{\rm grid}\). If negative, it already
separates the unchanged query. Otherwise (47.153) retains that same,
nonnegative old value at rank at most eight. The new covariance plane
can again be read completely, now at dimension at most eight. Any new
cut is negative at the replacement to which its plane belongs; it must
be evaluated on the unchanged OLD tag moments before being called an
old-query separator.

Thus the first-plane and new-plane readouts are both paid polynomial
post-preparation operations at fixed original native rank. There is no
automatic two-step guarantee of an original word or an old-query cut.
For a nontrivial mixture the new range is \(V+iV\), already invariant
under \(i\), so the same rotation no longer gives opposite projector
endpoints. No uniform rank bound, pin bound or number of later
refinements follows. One scalar field tag makes these individual
readouts affordable; it does not remove the original selection problem.

\section{19B. Smaller primitive tags and covariance chosen for an
objective}\label{b.-smaller-primitive-tags-and-covariance-chosen-for-an-objective}

The preceding tag reads the whole original cap. A second tag improves
the residue modulus on a smaller domain that still contains every
original first. Separately, a supplied quadratic objective can guide the
covariance replacement. These operations retain different information,
so their composition must keep the original query and the protected
domain explicit.

\subsection{A linear score modulus on the primitive
domain}\label{a-linear-score-modulus-on-the-primitive-domain}

Keep the homogeneous marked source, incumbent \(U_0\), and certified
score matrix \(S\) of (47.147). Independently acquire integral
\(R\)-linear rows \(W_i:L\to R\), \(0\le i<r\), whose reductions form a
dual basis modulo \(\pi=1-\zeta\). They are obtained by ordinary normal
forms on \(\operatorname{Hom}_R(L,R)\) and binary elimination.
Projectivity of \(L\) over \(R\) makes the reduced dual pairing perfect.
Consequently the ordinary square matrix \(A_W\) of \(W=(W_i)\) has odd
determinant, which is checked exactly. Its coefficients may be
numerically large; their binary heights are polynomial in the source.

Use the same relative field \(K'\), degree \(M=eN\), and basis as in
Section 19A, but pack these local readings: \[
 w_{\rm loc}(x)=\sum_{i<r}\eta^iW_i x,\qquad
 L_{\rm prim}=L\setminus(1+\mathrm i)L,\qquad
 0\le v_{\pi'}(w_{\rm loc}(x))<M/2\quad(x\in L_{\rm prim}),
 \quad\pi'=1-\eta .
 \tag{47.155}
\] Here \(\mathrm i=\zeta^{N/2}=\eta^{M/2}\). To prove the valuation
assertion, the exact relative basis gives
\(w_{\rm loc}(x)\in(1+\mathrm i)R'\) if and only if every \(W_i x\) lies
in \((1+\mathrm i)R\). The cokernel \(R^r/W(L)\) has odd order.
Multiplication by \(1+\mathrm i\) is invertible on it, since its square
is \(2\mathrm i\). Thus the displayed divisibility is equivalent to
\(x\in(1+\mathrm i)L\). Finally \(q((1+\mathrm i)y)=2q(y)\) in the
original invariant metric, so every nonzero original first belongs to
\(L_{\rm prim}\). This proof includes possible cancellations among
packed lanes.

Define a new tag, distinct from the bounded-score tag \(F\): \[
 F_{\rm prim}(x)=w_{\rm loc}(x)^3\sigma(w_{\rm loc}(x)),\qquad
 \sigma(\eta)=\eta^{-3},\qquad
 a=\min\{j\ge1:2^j>2Q\},\quad q_{\rm prim}=2^{a+4}\le64Q .
 \tag{47.156}
\] It remains integral, homogeneous and constant on original signed root
orbits. The field values themselves need not have small numerical
coefficients.

\textbf{Primitive residue theorem.} Every proposed residue of
\(F_{\rm prim}\) modulo \(q_{\rm prim}R'\) has a complete deterministic
polynomial-bit inverse on \(L_{\rm prim}\cap\{q\le U\}\), for every
\(0\le U\le U_0\). There are at most \((2M)^3\) candidates per residue
before exact filtering.

Indeed a true primitive word has \(h=v_{\pi'}w_{\rm loc}<M/2\), and the
proposed tag residue has visible valuation \(4h<2M\). Reject zero, a
valuation not divisible by four, or \(h\ge M/2\). In every other case
divide by the known factor \[
 \alpha_h=(\pi')^{3h}\sigma(\pi')^h,\qquad
 (a+4)M-4h\ge(a+2)M+4 .
 \tag{47.157}
\] The normalized target is a unit known beyond \(a+2\) binary digits.
The published finite-unit algorithm lists every solution of
\(u^3\sigma(u)\) at that precision, with at most \((2M)^3\) survivors at
every uniformizer depth. Its clock is polynomial, including false
labels. The automorphism unit in \(\alpha_h\) cannot be discarded.

Multiplication by \((\pi')^h\) gives every possible
\(w_{\rm loc}\bmod2^aR'\). Unpack the relative lanes and reject nonzero
unused lanes. Invert the odd matrix \(A_W\) modulo \(2^a\), giving
\(x\bmod2^aL\). Evaluate \(Sx\) modulo \(2^a\). Its coefficients center
uniquely into \([-Q,Q]\) by (47.147), and rational \(S^{-1}\) then gives
the only possible original word for that score vector. Check actual
integral membership, nonzeroness, primitivity, the original cap and the
proposed tag residue exactly. Thus the local readings need no
archimedean bound, and the short scores need no odd determinant.

For a written ordinary-dimension-\(b\) affine tag plane, enumerate the
residues of its actual integral affine lattice, retaining its offset,
and test each reconstructed EXACT tag against the plane. The complete
cost after score preparation is \[
 q_{\rm prim}^{\,b}\operatorname{poly}(M,d,\beta,\log Q)
       =(2Q)^{O(b)}\operatorname{poly}(M,d,\beta).
 \tag{47.158}
\] All cap ties and false branches are included. A low-rank positive
query in these tag coordinates therefore has the same kernel-plane
terminal as (47.151), but its NO-based cut is valid only on the
primitive queried cap. This is enough for the retained-first formulation
of Section 2, because every first is primitive. It is not a whole-cap
infeasibility certificate. The tag data still require physical degrees
four and eight, and the strict quasipolynomial plane regime remains
\(b=O(\log N)\) at fixed \(r\). Source preparation retains its original
quantum clock; the residue inverse is classical and deterministic.

\subsection{Optimizing a written covariance
objective}\label{optimizing-a-written-covariance-objective}

Let \(z\) be any scalar field coordinate in a dyadic field of degree
\(M\), with rational mean \(v\) and native covariance
\(c=\ell((z-v)\overline{(z-v)})\). A normalized positive semidefinite
rational query has either \(c=0\), in which case its covariance is zero,
or \(c\) totally positive. In the latter case write \(\mathcal T\) for
the rational native-moment map and \(M_c\) for multiplication by \(c\)
in the ordinary power basis. The full real completion class has an exact
rational center: \[
 \mathcal N_c=\{\Sigma\succeq0:\mathcal T(\Sigma)=c\},
 \qquad \Sigma_0=M_c/M\succ0,\qquad
 \mathcal T(\Sigma_0)=c,\qquad
 \operatorname{tr}\Sigma=\operatorname{av}(c).
 \tag{47.159}
\] The power basis is orthonormal for \(\operatorname{av}(x\bar x)\), so
\(M_c\) is symmetric. Its eigenvalues are the positive conjugates of
\(c\). The identity follows by summing \((c\eta^j)\bar\eta^j/M\). It
also gives a rational right inverse of \(\mathcal T\), hence its full
equality space. The fixed trace bounds every feasible covariance.

For a rational symmetric objective \(A\) of rank \(a>0\) and rational
error \(\epsilon>0\), put \(f(\Sigma)=\operatorname{tr}(A\Sigma)\). The
acquired outputs satisfy \[
 \begin{array}{c|c|c}
 \text{objective}&\text{additive guarantee}&\text{ordinary output rank}\\ \hline
 \max\operatorname{tr}(A\Sigma),\ A\succeq0&
       f(\widehat\Sigma)\ge\max_{\mathcal N_c}f-\epsilon&
       \max(2,a)\\
 \max\operatorname{tr}(A\Sigma),\ A=A^{\mathsf T}&
       f(\widehat\Sigma)\ge\max_{\mathcal N_c}f-\epsilon&9a\\
 \min\operatorname{tr}(A\Sigma),\ A=A^{\mathsf T}&
       f(\widehat\Sigma)\le\min_{\mathcal N_c}f+\epsilon&9a .
 \end{array}
 \tag{47.160}
\] All outputs are rational PSD, retain \(v\) and \(c\) exactly, and
have classical Las Vegas expected polynomial bit cost in the full input
and \(\log(2+1/\epsilon)\). An objective \(A=0\) needs only the
two-complex-norm completion. The first row is a sharper PSD-maximization
theorem; it is not being asserted for minimization or arbitrary signs.

Here is its operative factor identity. Factor \(A=C_0DC_0^{\mathsf T}\)
rationally, with \(D>0\) diagonal. Let
\(\mathcal E:K'\otimes_{\mathbb Q}\mathbb R\to\bigoplus_{j=1}^{M/2}\mathbb R^2\)
be the real embedding map, choosing one place from each conjugate pair
and writing \(c_j=\sigma_j(c)\). In these coordinates let
\(C=\mathcal E^{-\mathsf T}C_0\), and let \(C_j\) be its two rows at
complex place \(j\). Frobenius duality gives \[
 \sqrt{\max_{\mathcal N_c}\operatorname{tr}(A\Sigma)}
   =\max_{\substack{H\succeq0\\\operatorname{tr}(D^{-1}H)=1}}
       \sum_j\sqrt{c_j\,\operatorname{tr}(C_j^{\mathsf T}C_jH)}.
 \tag{47.161}
\] For \(H=ZZ^{\mathsf T}\), choose the place factor
\(B_j=\sqrt{c_j}\,C_jZ/\|C_jZ\|_F\), using any factor of the required
norm if the denominator is zero. This produces a real factor of rank at
most \(a\) attaining the dual lower bound. Introduce nonnegative
variables \(t_j\) with
\(t_j^2\le c_j\operatorname{tr}(C_j^{\mathsf T}C_jH)\); this is a
conditioned convex hypograph, not an arbitrary nonconvex maximization.
The full proof supplies rational cuts in one ordered real field and
explicit near-optimal interior radii.

The remaining issue is exact common-field output. The real-dyadic
four-square compiler supplies a rational-field point on each required
norm sphere. Simultaneous approximation followed by exact field
Householder reflections approaches the target place factors while
preserving their field norm identically. Pairing real components gives
at most \(\max(2,a)\) ordinary rational factors. The objective error is
bounded by
\(\|A\|_{\rm op}\|B-\widetilde B\|_F(\|B\|_F+\|\widetilde B\|_F)\), with
the coordinate-map norms included. The proof prices the approximation
using logarithmic accuracy and a separated reflection direction; it does
not adjoin independently chosen algebraic optimizers.

For signed objectives there is a simpler full-space optimizer. Eliminate
the equality in (47.159) over \(\mathbb Q\). Bounds on that rational
basis and its left inverse give an outer coordinate ball; rational
inversion of \(\Sigma_0\) gives a positive lower eigenvalue bound. If
\(\Sigma_*\) is a real maximizer, its mixture with the center obeys \[
 \Sigma_\tau=(1-\tau)\Sigma_*+\tau\Sigma_0,\qquad
 \lambda_{\min}(\Sigma_\tau)\ge\tau\lambda_{\min}(\Sigma_0),
 \qquad f(\Sigma_\tau)\ge\max f-2B_0\tau,
 \tag{47.162}
\] where \(B_0> \max_{\mathcal N_c}|f|\) is a written rational bound.
Choosing \(\tau\) proportional to \(\min(\epsilon,1)/B_0\) gives every
threshold at least \(\epsilon/2\) below the optimum a full relative ball
of explicitly bounded logarithmic radius. Rational PSD elimination and
the objective give exact separating cuts. The rounded ellipsoid contract
of Chapter 46 and its one-sided gray-zone bisection therefore return an
exactly feasible rational optimizer to error \(\epsilon\). Applying this
to \(-A\) gives minimization, without deciding whether an optimum is
exactly zero.

Finally let \(F_A\) be a rational row basis of \(A\), and write
\(A=F_A^{\mathsf T}DF_A\) with symmetric \(D\), whose signs are
unrestricted. The covariance-column theorem applied to this acquired
optimizer \(\widetilde\Sigma\) gives \[
 \widehat\Sigma F_A^{\mathsf T}=\widetilde\Sigma F_A^{\mathsf T},\qquad
 \operatorname{rank}\widehat\Sigma\le a+8\max(a,1)=9a,\qquad
 \operatorname{tr}(A\widehat\Sigma)=\operatorname{tr}(A\widetilde\Sigma).
 \tag{47.163}
\] Its exact Schur peel handles singular reading variance. This proves
the last two rows of (47.160), including their arithmetic cost.

These constructions concern a full scalar field coordinate. A full
rational chart is pulled back at its written height; preservation of a
proper ordinary source subspace or an unchanged physical/tag cross block
is not automatic. In particular, objective preservation in (47.163) is
at the newly acquired optimizer, not generally at the OLD query. A
supplied projection objective can guide a replacement, but it supplies
no original hit and no guaranteed negative old-query cut. After either
quartic plane inverse, the cap-valid separator is evaluated on the
unchanged old tag moments. For \(a=O(\log N)\), both rank bounds make
the individual plane readouts strictly quasipolynomial; a bank or
repeated sequence has its own charged count.

\section{19C. Small numerical conjugate labels give small linear
fibers}\label{c.-small-numerical-conjugate-labels-give-small-linear-fibers}

There is a separate complete reader for an acquired linear equation with
small positive automorphism labels. Let \(K=\mathbb Q(\zeta_{2N})\),
\(N\ge4\) dyadic, and let \[
 \mathcal L(x)=\sum_{\substack{a\in\mathcal A\\a\text{ positive odd},\,a\le D}}
       c_a\sigma_a(x),\qquad
 \sigma_a(\zeta)=\zeta^a,\quad c_a\in K,\qquad
             \dim_{\mathbb Q}\ker\mathcal L<2D .
 \tag{47.164}
\] The bound assumes a nonzero row after combining repeated
automorphisms and cancelling zero coefficients. Take \(D\) to be the
largest remaining positive label; replacing a supplied upper bound by
this odd integer can only strengthen the conclusion. If the row is zero,
an inconsistent right side rejects and a zero right side gives no
dimension reduction. The coefficients in (47.164) can lie in the full
field and have arbitrary charged binary height. ``Small'' refers to the
positive odd integer labels \(a\), not to arbitrary cyclic exponents or
their discrete logarithms.

We give the mechanism of the bound; the linked proof supplies its
complete formal lifting. Over \(K_2=\mathbb Q_2(\zeta_{2N})\), put
\(\delta=\sigma_5-1\). It raises uniformizer valuation by at least
three. The bounded skew-series ring \(O[[T;\sigma_5,\delta]]\) therefore
acts by \(T=\delta\), with reduction \(\mathbb F_2[[T]]\). Normalize the
coefficients so that at least one is a dyadic unit. Write each signed
positive label as \(a=(-1)^{\epsilon_a}5^{b_a}\) in the two-adic units.
For the least dyadic \(J>D/2\), the residues \(b_a\bmod J\) are distinct
when \(2D<N\). The parity matrix of \(\binom{b_a}{j}\), \(j<J\), then
shows that the combined reduced series has order \(s<J\).

Couple the part without conjugation and the conjugated part into two
rows. The reduced two-row determinant is the square of that series, so
its order is \(2s\). Exact complete lifting gives a free quotient of
rank \(2s\) over \(O\). Horizontal solutions have dimension at most
\(2s\) over \(\operatorname{Fix}(\sigma_5)=\mathbb Q_2(i)\). Conjugation
descent gives \[
                  \dim_{\mathbb Q_2}\ker\mathcal L\le2s<2J\le2D.
 \tag{47.165}
\] For \(N<2D\), the dimension bound is immediate; the remaining
endpoint is excluded by the dyadic degree and largest active odd label.
Extension of scalars preserves the rank of the global rational matrix,
proving (47.164).

The algorithm computes no infinite series. Form the ordinary rational
matrix of \(\mathcal L\), solve \(\mathcal L(x)=b\), and intersect with
the actual original source by HNF/SNF. Every nonempty attained fiber has
ordinary rank at most \(2D-1\). Its exact original minimum and all
minimizing ties are read in \[
                              2^{O(D)}\operatorname{poly}(N,\beta).
 \tag{47.166}
\] Use the nonzero-aware affine CVP convention of Section 10; a
singleton is tested directly. Degree two is a separate
bounded-dimensional case. Thus an acquired equation containing an
original first has complete first readout at this cost, and
\(D=O(\log^2N)\) is a strict quasipolynomial regime. The theorem does
not acquire that first-bearing equation, enumerate a binary-large cap,
or invert a nonlinear equation from its Jacobian rank.

\section{19D. Complete affine balls at every fixed determinant
multiple}\label{d.-complete-affine-balls-at-every-fixed-determinant-multiple}

The small affine lists used above have a further extension. Its radius
is measured against the determinant of the actual ideal and its original
metric. The constant in that comparison is fixed before the field degree
varies.

Let \(K=\mathbb Q(\zeta_{2N})\), with \(N\ge2\) dyadic, and let
\(I\ne0\) be a fractional ideal of \(R\). For a written totally positive
\(\alpha\in K^+\), put \[
 q_\alpha(x)=\operatorname{av}_K(\alpha x\bar x),\qquad
 g_\alpha(I)=\operatorname{covol}_{q_\alpha}(I)^{2/N}
          =(NI)^{2/N}\operatorname{GM}(\alpha).
 \tag{47.167}
\] Thus \(g_\alpha(I)\) is a squared length scale. The absolute norm
\(NI\) is a positive rational number for a fractional ideal.

\textbf{Fixed-radius theorem.} Fix a positive rational \(C\). For every
such \(I,\alpha\), every rational target \(t\in K\), and every supplied
cap \(0\le B\le Cg_\alpha(I)\), the complete closed list \[
 \{x\in I:q_\alpha(x-t)\le B\}
 \quad\text{is obtained in}\quad
 2^{O_C(\log^2(2N))}\operatorname{poly}(\beta)
 \tag{47.168}
\] expected quantum time with zero error, including ties and certified
empty lists, by the filtration argument in Section 19H. Here \(\beta\)
includes the ideal, metric, target and cap. The ideal need not be
principal, and the weight and target may be uneven across embeddings. A
given affine source \(a+I\) is handled by replacing \(t\) with \(t-a\),
then restoring the offset.

There is also a homogeneous native-rank-two theorem. Let \(P\) be a
projective \(R\)-module of rank two, with any positive invariant metric,
and let \(s_1(P)\) be its least squared canonical slope. For every fixed
\(C\), the complete ball \[
                  \{x\in P:q(x)\le C s_1(P)\}
 \tag{47.169}
\] has the same form of quasipolynomial cost. Zero is included or
excluded according to the original task. No free module basis is
assumed. A nonempty list of nonzero words gives a global minimum by
comparison in the original metric; the theorem does not assert that this
list is nonempty.

\subsection{Forming a common equation without a supplied
word}\label{forming-a-common-equation-without-a-supplied-word}

Choose a finite set \(\mathcal P\) of primes congruent to one modulo
four. Use \(s=2^{|\mathcal P|}\) slots with positive odd labels
\(u_A=\prod_{p\in A}p\), one for each subset \(A\subseteq\mathcal P\).
The slot at \(A\) evaluates at \(\sigma_{u_A}x\). The multiprime
construction chooses \(\mathcal P\) so that \[
 G_{\mathcal P}=\prod_{p\in\mathcal P}p^{\,1/(2p)-1/(6p^2)},
 \qquad C<\frac{\sqrt{\mathrm e}}2G_{\mathcal P}^2 .
 \tag{47.170}
\] The divergent sum of \((\log p)/p\) in this fixed progression makes
such a finite choice possible. For fixed \(C\), the number of slots, the
numerical labels and the degree \(k\) below are constants. Label
collisions occur only in a fixed finite set of degrees, treated by
fixed-dimensional complete lattice listing.

For one slot use the actual integral-valued coefficient module \[
 M_1=\bigoplus_{j=0}^k I^{-j}Z^j,\qquad
 g(M_1)=
 \left(\prod_{j=0}^k j!\right)^{1/(k+1)}
                \left(\frac{\rho}{g_\alpha(I)}\right)^{k/2}.
 \tag{47.171}
\] The metric makes the shifted monomials \((Z-t)^j\) orthogonal, with
squared lengths \(j!(\rho/\alpha)^j\) at each embedding. The module
remains in the original, unshifted coefficient coordinates; the binomial
change of basis computes its exact rational Gram. Evaluation at a word
in the ball has geometric-mean squared operator norm at most
\(\exp(B/\rho)\). This trace estimate uses the original cap, without
replacing it by separate large embedding bounds.

Tensor the \(s\) conjugated copies. At each \(p\), pair the slots
differing by \(p\), normalize by local generators of their actual
ideals, and insert divided Frobenius factors \((X^p-Y)/p\). These have
integral values on every original word. The triangular local basis
changes are glued by HNF in a finite quotient. This works at every prime
above \(p\), including for fractional input ideals; the target is used
only in the archimedean metric.

With \(\rho=2B/k\), the strict inequality (47.170) and a sufficiently
large fixed \(k\) give \[
 g(M)\operatorname{GM}_\sigma
       \|\operatorname{ev}_{(\sigma_{u_A}x)_A}\|_\sigma^2<1,
 \qquad \operatorname{rank}_R M=(k+1)^s.
 \tag{47.172}
\] The complete determinant calculation is the multiprime interpolation
theorem. Its first canonical term is acquired using Chapter 31. If
evaluation were nonzero on that term, its rank-one quotient would map to
a nonzero integral ideal of squared scale at least one, contradicting
(47.172). Thus every form in the same term vanishes at every protected
tuple. Choose a nonzero form \(F\). A nonzero constant certifies
emptiness; otherwise this is a nonconstant equation obtained from the
input. At \(B=0\), test \(t\in I\) directly.

\subsection{Singular residue reading and the exact original
lift}\label{singular-residue-reading-and-the-exact-original-lift}

The required local reader is stronger than ordinary nonsingular Hensel
lifting. For fixed total degree \(d\), number of slots \(s\), and
maximum positive label \(U_*\), it accepts a formally nonconstant
mixed-conjugate polynomial, normalized so that some nonconstant
coefficient is a dyadic unit. At target precision \(Na\), it returns a
residue list containing every exact integral local root, with all false
branches charged, in \[
 2^{O_{d,s,U_*}((a+\log(2Na))\log(2N))}
           \operatorname{poly}(\text{written bits},N,a).
 \tag{47.173}
\] It imposes no unit-partial condition. It also covers roots known at
normalized precision \(dNa+N\). It does not list every root of the
congruence at precision \(Na\) itself; those can be exponentially
numerous.

Here is a proof of the bound. Write \(\pi=1-\zeta_{2N}\),
\(O=\mathbb Z_2[\zeta_{2N}]\), \(v(\pi)=1\), \(v(2)=N\), and
\(B_h=O/\pi^hO\).

\textbf{Linear congruences at block precision.} For \(1\le h\le N\) and
a row \(A=\sum c_u\sigma_u\) with integral coefficients, at least one a
unit, each nonempty fiber of \(A\) on \(B_h\) has size at most
\(2^{O(U_*\log(2N))}\). Smith normal form computes the fiber and
enumerates it with polynomial bit cost per entry. The distinction
between a field kernel and a congruence kernel matters here.

For \(N\le2U_*\) count the whole ring. Otherwise put \(m=N/2\),
\(\sigma=\sigma_5\), \(\iota=\sigma_{-1}\), and write
\(u=(-1)^{\epsilon_u}5^{b_u}\bmod 2N\), \(0\le b_u<m\). Work in the
finite free \(O\)-algebra with basis \(1,S,\ldots,S^{m-1}\), \(S^m=1\),
\(Sc=\sigma(c)S\). Its action on \(B_h\) sends \(S\) to \(\sigma\). Set
\(A_i=\sum_{\epsilon_u=i}c_uS^{b_u}\). If \(Ax=0\), the two equations
for \(x,\iota x\) have matrix \[
 F=\begin{pmatrix} A_0&A_1\\ \iota(A_1)&\iota(A_0)\end{pmatrix},
\] where \(\iota\) acts on coefficients. Modulo \(\pi\), the algebra is
\(\mathbb F_2[T]/(T^m)\), \(T=S-1\). Before truncation the determinant
of the reduced matrix is \(f(T)^2\), where
\(f=\sum\bar c_u(1+T)^{b_u}\). Let \(J\) be the least power of two
greater than \(U_*/2\). The \(b_u\bmod J\) are distinct: their signed
labels lie in an interval of diameter less than \(4J\), and
\(v_2(5^t-1)=2+v_2(t)\) for \(t>0\). Modulo \(T^J\), \((1+T)^b\) depends
only on \(b\bmod J\) and these \(J\) polynomials are linearly
independent by their leading degrees. Thus \(\operatorname{ord}_T f<J\).
Smith form over \(\mathbb F_2[[T]]\) bounds the dimension of the reduced
row cokernel by \(2\operatorname{ord}_T f\), also after truncation.
Nakayama's lemma gives at most \(2J\) generators over \(O\) for the
original row quotient by the two relations.

Evaluation on \((x,\iota x)\) gives a module map from that quotient to
\(B_h\), determined by its values \(y\) on the generators. Expressing
their \(S\)-translates in those generators gives a system
\(\sigma y=D y\). In a \(k\)-coordinate system of this kind, divide all
solutions by the largest common power of \(\pi\), reducing the precision
and multiplying \(D\) by a unit. If there is a nonzero solution, one
reduced solution is primitive. Use it as the first basis vector. Its
equation makes the first column of the transformed matrix the first unit
vector. Each fiber over the last \(k-1\) coordinates then has size at
most \(\max_{j\le h}|B_j^\sigma|\), by subtraction. Induct on \(k\).
Each \(B_j\) is an equivariant quotient of \(O/2O\). For an endomorphism
of a finite abelian group the kernel and cokernel have the same size,
and the cokernel of \(\sigma-1\) surjects onto that for the quotient.
Modulo \(2\), \(\sigma\) permutes the power basis by multiplication by
\(5\) on the exponents modulo \(N\). Each nontrivial additive order has
at most two cycles, since \(5\) has order \(2^{s-2}\bmod 2^s\) for
\(s\ge2\). There are at most \(2\log_2 N\) cycles altogether. With
\(k\le2J\), this proves the stated kernel bound.

\textbf{From a polynomial to linear congruences.} Let \(H=Na\) and write
\(s_u=\sigma_u\). For the proof, expand the normalized polynomial at a
protected root \(y\): \[
 F((s_u y)_u+Z)=\sum_\gamma A_\gamma Z^\gamma .
\] Integral translation in either direction preserves the ideal
generated by the nonconstant coefficients. Thus some \(A_\gamma\) of
positive degree is a unit. Guess the minimum valuation \(v_i\) in each
positive degree \(i\le d\), rounding values greater than \(dH+N\) to
infinity. There are at most \((dH+N+2)^d\) guesses. Fix a guess with a
zero. At prefix depth \(j\), let \(m(j)=\min_i(v_i+ij)\). Include
\(0,H\) with the intersection depths of the finite lines. Put
\(L=\binom{s+d}{d}\), \(K=(L+3)d\). Within distance \(2K\) of a
breakpoint take both one-digit extensions. Else advance by \(b\), the
minimum of \(\lfloor N/K\rfloor\),
\(\lfloor\operatorname{dist}(j,\text{breakpoints})/K\rfloor\), and
\(H-j\). For bounded \(N<2K\) ordinary enumeration already suffices. On
a longer step, the minimizing degree \(q\) is unique and the others
exceed it in valuation by at least \(Kb\). There are
\(O_{s,d}(a+\log(2H))\) steps: at most \(O_K(a)\) have size
\(\lfloor N/K\rfloor\), and on each side of the midpoint between
consecutive breakpoints the remaining distances change geometrically
until they are bounded.

At prefix \(r\bmod\pi^j\) compute \[
 Q_r(Z)=\pi^{-m(j)}F\big((s_u r+(s_u\pi)^j Z_u)_u\big).
\] Reject nonintegral coefficients. At a correct prefix \(y=r+\pi^j z\),
the corresponding \(Q_y\) has a unit coefficient in degree \(q\), while
every other degree, including the constant, vanishes modulo
\(\pi^{Kb}\). The same assertion holds for an input root known to
precision \(dH+N\), since \(m(j)\le dj\). Also
\(Q_r(Z)=Q_y(Z-(s_u z)_u)\).

Order the valuations of the nonzero degree-\(q\) coefficients of
\(Q_y\). Keep the segment from zero up to its first gap of size at least
\(db\), or all the coefficients when there is no gap. Its valuations are
at most \(Ldb\). Among the retained terms choose an exponent vector
\(\gamma\) with the largest total number of binary ones. Remove one set
bit \(2^e\) to obtain \(\alpha\). In the Hasse derivative
\(D^{[\alpha]}\) a term \(Z^\lambda\) contributes the factor
\(\binom{\lambda}{\alpha}\), which is odd precisely when each bit of
\(\alpha\) occurs at the same coordinate of \(\lambda\). Every retained
term with odd factor therefore leaves just one bit of weight \(2^e\), so
it gives a pure power \(Z_u^{2^e}\). The chosen term survives. Even
factors gain valuation at least \(N\). Excluded terms and other degrees
have valuation at least \(db\) above the valuation of the chosen term.
After removing the common nonconstant power of \(\pi\), the derivative
of \(Q_y\) is a sum of pure powers with a unit coefficient modulo
\(\pi^{2^e b}\). Translation commutes with Hasse differentiation. Since
\(2^e b\le N\), the quotient has characteristic two, and translation
gives an affine sum of the same powers for \(Q_r\).

The algorithm tries every permitted \(e,\alpha\), normalizes the
computed derivative, and checks the affine pure-power condition and its
unit coefficient. Solve its linear congruence for \(w=z^{2^e}\) using
the preceding lemma. In \(B_{2^e b}=\mathbb F_2[\pi]/(\pi^{2^e b})\), a
power \(z^{2^e}\) has digits only at multiples of \(2^e\), determining
\(z\bmod\pi^b\) uniquely. Keep every such extension. A correct extension
occurs in at least one trial, and the linear bound limits the cost of
false trials as well. Multiplying the per-step bound over the common
schedule and summing over all guesses proves (47.173). For fixed
\(s,d,U_*\), powers of the uniformizer through \(dH+O(N)\), their
conjugates and all the Smith systems have polynomial bit length in the
input, \(N\) and \(a\).

Choose an element \(c\) of an ordinary basis of \(I\) with least dyadic
valuation. Then \(IO=cO\) and \(cR\subset I\). Substitute
\(X_A=\sigma_{u_A}(c)Y_A\) into \(F\), clear denominators, and divide
its common nonconstant dyadic content. A nonintegral remaining constant
excludes every integral local root. Otherwise any remaining odd
denominators can be cleared by a dyadic unit. Formal nonconstancy is
preserved.

Choose \(a\ge1\), depending only on \(C\), with \(4^a>9C\). The singular
reader lists the necessary residues of \(x/c\) modulo \(2^aO\).
Multiplication by \(c\) induces an isomorphism modulo \(2^a\): the
finite quotient \(I/cR\) has odd order. Thus each returned
representative \(y\in R\) gives an actual attained coset \[
 cy+2^aI,\qquad
 g_\alpha(2^aI)=4^a g_\alpha(I),\qquad
 \frac{B}{g_\alpha(2^aI)}<\frac19.
 \tag{47.174}
\] Keep the original weight, and change the target to \(t-cy\).
Degree-one Gaussian interpolation on \(2^aI\), with \(\rho=2B\), has \[
 g(M_{\mathrm{lin}})
    \operatorname{GM}_\sigma\|\operatorname{ev}\|_\sigma^2
       \le \sqrt{\frac{2\mathrm e B}{g_\alpha(2^aI)}}<1.
 \tag{47.175}
\] Its acquired first term therefore gives a nonzero linear polynomial
vanishing at every true point of this coset. A constant rejects the
coset; a nonconstant polynomial gives one field candidate. Test it in
the actual coset, the original ideal and the closed original ball. This
includes every tie and rejects every false leaf. No score bound on
\(x/c\), supplied label or generator of the global ideal is needed.

\subsection{The two projective charts and higher-rank
scope}\label{the-two-projective-charts-and-higher-rank-scope}

For rank two the preceding multiprime construction instead uses
multihomogeneous forms with the complex Bombieri metric. Choosing
\(G_{\mathcal P}>C/\sqrt{\mathrm e}\) and a sufficiently large fixed
degree makes the first canonical term vanish on every saturated line
\(S\subset P\) with \(g(S)\le Cg(P)\). The evaluation ideal includes the
point's actual algebraic content, so nonfree modules are included.

Choose two global elements whose reductions form a basis of \(P/\pi P\);
they form a basis of \(PO\). Use their conjugates at the other slots. In
each of the two charts set one coordinate to one in every slot.
Dehomogenization on a fixed multidegree is injective, and every
primitive local vector has a unit coordinate in one chart. The same
singular reader therefore covers all matching line residues.

For \(2^a>C\), a returned chart residue defines a free line in
\(P/2^aP\). Its inverse image \(P_v\) satisfies \[
 [P:P_v]=2^{aN},\qquad g(P_v)=2^a g(P).
 \tag{47.176}
\] A matching saturated line stays in \(P_v\) in full and has scale
strictly below \(g(P_v)\). The first canonical term is therefore a line
of no greater scale. It is the matching line: two distinct contained
lines of these scales would have product below \(g(P_v)^2\), contrary to
exterior volume and integral index. Saturate in \(P\), check the
original scale, and remove duplicates.

Every nonzero word through \(Cs_1(P)\) spans such a line, with
\(s_1(P)\le g(S)\le q(x)\). Apply the unary theorem on each retained
line at the original cap. All projective false branches and all
subsequent affine lists have the same fixed-\(C\) quasipolynomial
budget.

A supplied saturated unary flag gives the complete affine ball through
\(C\) times its least quotient scale, by descending its actual
orthogonal quotients and subtracting the exact perpendicular cost at
each lift. In rank three, a supplied nonzero incumbent \(w\) with
\(B=q(w)\le Cs_1(L)\), \(C\ge1\), also suffices. For \(S=L\cap Kw\) and
\(T=L/S\), determinant multiplicativity gives \[
 s_1(T)\ge s_1(L)/C,\qquad
 B\le C^2s_1(T),\qquad B\le Cg(S).
 \tag{47.177}
\] Use the binary theorem on \(T\), then the affine unary theorem on
each original residual fiber. These are conditional flag or incumbent
extensions; no general higher-rank low-scale flag or incumbent is
acquired here.

\subsection{Parameters, confidence and the actual
limitation}\label{parameters-confidence-and-the-actual-limitation}

All constants can be selected by finite certified tests. For example
take successive primes \(p\equiv1\bmod4\) until
\(G_{\mathcal P}>2(1+C)\), then increase \(k\) until the Gaussian and
projective determinant tests both pass. Their relevant limiting roots
are \[
 \frac{\sqrt{6C}\,\mathrm e^{-3/4}}{G_{\mathcal P}}<1,
 \qquad
 \frac{C}{\sqrt{\mathrm e}\,G_{\mathcal P}}<1.
 \tag{47.178}
\] The factor \(6C\) uses the rational upper bound \(\mathrm e<3\).
Clearing rational exponents makes the finite tests exact. The full
tensor rank, numerical labels and derivative trials are charged, even
when the returned form happens to be sparse.

At fixed \(C\), (47.173) supplies a quasipolynomial ceiling on leaves
and failed nodes. Each physical lift uses a fixed-rank canonical call,
and each unary leaf supplies at most one point. The two charts and any
fixed-depth flag multiply only fixed-\(C\) quasipolynomial bounds.
Certified filtration output or recognized failure permits bounded
retries and amplification over that entire work ceiling. Rational outer
approximations with fixed slack suffice in formation, followed by exact
comparisons at the original cap. All written heights enter polynomially,
including arbitrary fractional ideals and large target denominators.

These are asymptotic algorithms, with no practical efficiency claim. The
displayed conservative common schedule is already enormous: for
\(C\ge1\), it requires at least nine primes, hence at least \(512\)
slots and auxiliary rank at least \(2^{512}\). Indeed
\(G_{\mathcal P}\le5^{|\mathcal P|/10}\), while eight primes give at
most \(5^{4/5}<4\). This concerns that schedule only; earlier
small-radius constructions are much smaller.

More generally, writing the tensor already costs at least
\(2^{2^{|\mathcal P|}}\). A strict quasipolynomial budget for this
explicit representation allows only \(O(\log\log N)\) primes. Its
displayed sufficient threshold therefore does not reach \(C\) of order
\(N\). This is a limit of the construction and its representation, not a
lower bound for other algorithms.

The theorem gives a complete original terminal whenever the relevant
normalized radius is bounded by a fixed constant. It does not bound the
normalized minimum of every unary ideal, force a moment query onto such
a radius, or make an arbitrary replacement cut negative at the old
query. Those distinctions remain necessary in the workflow below.

\section{19E. A quantitative growing radius and all-input unary
approximation}\label{e.-a-quantitative-growing-radius-and-all-input-unary-approximation}

The fixed-\(C\) conclusion has a quantitative extension on every unary
ideal, using a different coefficient bank. Fix a rational
\(\varepsilon>0\), retain the original \(I,\alpha\) and squared scale
\(g=g_\alpha(I)\) from Section 19D, and let \(v\in K\) be a written
rational target. There is a computable nondecreasing rational cutoff
with \[
 R_\varepsilon(N)=\Theta_\varepsilon\!\left(
       \sqrt{\log\log N}\,(\log\log\log N)^2\right),
 \qquad
 \mathcal T_\varepsilon(N,\beta)
   =2^{O_\varepsilon((\log(2N))^{2+\varepsilon})}\operatorname{poly}(\beta),
 \tag{47.179}
\] such that the complete closed affine ball through
\(R_\varepsilon(N)g\) is obtained in time \(\mathcal T_\varepsilon\).
The asymptotic radius describes large \(N\); the following finite
definition governs every algorithmic test. The exponent on the separate
original height \(\beta\) is absolute. This is not a strict
\(2^{O(\log^2N)}\) clock.

For an integer \(1\le D<2N\), give \(X_u\) weight \(u\) for positive odd
\(u\le D\), and use \[
 \mathcal A_D=\{\gamma\in\mathbb Z_{\ge0}^{\{u\ {\rm odd}\le D\}}:
                 \textstyle\sum_u u\gamma_u\le D\},
 \qquad \nu=|\mathcal A_D|.
 \tag{47.180}
\] The shared odd-Witt construction acquires an actual projective
coefficient module on precisely this bank and a rational Gaussian
metric. Set \(A=\nu^{-1}\sum_{\gamma\in\mathcal A_D}|\gamma|\),
\(t=D/(D+A)\), \(S_D(t)=\sum_{u\ {\rm odd}\le D}t^u\),
\(P_0=\prod_{\gamma,u}u^{\gamma_u}\), and
\(J_0=\prod_{\gamma,u}\gamma_u!\). Its exact rational cutoff is \[
 H_0=(P_0^2t^{D\nu}/J_0)^{1/(\nu A)},\qquad
 h_0=\max\{2^j:j\in\mathbb Z,\ 2^j\le H_0\},\qquad
 c_D=\frac{A h_0}{4S_D(t)}.
 \tag{47.181}
\] Positive rational power comparisons compute \(h_0\) and \(c_D\) in
time polynomial in \(\nu,D\). The predecessor proves
\(c_D=\Theta(D^{1/4}(\log D)^2)\), and \(\nu\le e^{3m}\) when \(D=m^2\).
At \(0<B\le c_Dg\), its squared determinant scale times the geometric
mean of every protected squared evaluation norm is at most
\((\mathrm e/4)^A<1\). Thus one acquired first-term equation vanishes
throughout the original ball, with fixed strict slack. The target and
uneven weight remain in the original Gaussian metric; no finite-shell
value module is assumed.

Here is the finite schedule. Put \(L=\lceil\log_2(2N)\rceil\),
\(\ell=\lfloor\log_2L\rfloor\), and
\(\varepsilon_0=\min(\varepsilon,1)\). Define \[
 m=\max(1,\lfloor\varepsilon_0\ell/60\rfloor),\qquad
 R_\varepsilon(N)=
 \max\bigl(1,\{c_{j^2}:1\le j\le m,\ j^2<2N\}\bigr).
 \tag{47.182}
\] Every entry is a deterministic rational number. The candidate sets
are nested as \(N\) grows, so the cutoff is nondecreasing. A maximum
equal to one uses Section 19D's fixed-radius-one theorem; otherwise use
a degree attaining the maximum. The asymptotic order in (47.179) follows
from the stated \(c_D\) estimate and \(m=\Theta_\varepsilon(\log L)\).

The growing bank must also be charged in the reader. It is downward
closed, so translations, scalings and Hasse derivatives preserve its
support. The successful Hasse index in Section 19D is obtained by
removing one binary bit from an existing exponent and remains in this
bank. The coefficient-band count is therefore \(\nu\), not the size of a
dense total-degree simplex. With \(a=O(\log(2D))\), the uniform
logarithmic costs are \[
 \log\mathcal T_{\rm formation}
    =O((\nu+1)^4L^2+(\nu+1)^8),\qquad
 \log\mathcal T_{\rm residue}
    =O((\nu+3)(D+1)^4L^2),
 \tag{47.183}
\] apart from polynomial written-height factors. The residue bound
counts all degree-valuation profiles, derivative trials and false
branches. Reusing the original equation at each prefix keeps the
exponent on \(\beta\) fixed. Since
\(\nu\le e^{3m}=O(L^{\varepsilon_0/10})\) and \(D\le m^2\), both costs
fit (47.179); the growing native coefficient rank has not been treated
as constant.

Choose the actual local generator \(c\in I\) as in Section 19D,
substitute \(x=cy\), and normalize the nonconstant dyadic content. The
bank is unchanged. Taking the least \(a\ge1\) with \(4^a>8c_D\), the
singular reader covers all protected residues of \(y\) modulo \(2^a\).
Each gives the attained coset \(cy_0+2^aI\), whose original residual cap
is below one eighth of its squared determinant scale. The complete
small-radius reader and exact original filters recover all points,
including ties. Empty and false cosets are charged; no original score
bound or occupied label is supplied.

For a possibly irrational endpoint, acquire a common denominator \(D_0\)
for the entire affine quadratic \(q_\alpha(x-v)\) on an actual ordinary
basis of \(I\), including its constant. Use \[
 B_0=\frac{\lfloor D_0R_\varepsilon(N)g\rfloor}{D_0}.
 \tag{47.184}
\] Because \(g^N\) is rational, exact power comparisons compute this
floor with polynomial written-bit cost. Every actual energy lies on that
grid, so the closed list is unchanged. A negative cap is empty, and a
zero cap is the exact membership test \(v\in I\).

There is a separate consequence on \textbf{every} unary input, including
an empty cutoff ball. Write
\(\lambda_1=\min_{0\ne x\in I}\sqrt{q_\alpha(x)}\) and
\(d(v,I)=\min_{x\in I}\sqrt{q_\alpha(x-v)}\). The primary
independent-vector and approximate-CVP algorithms have the length
constants \[
 \Phi_N=\frac{(\sqrt N+7)^2}{2\pi},\qquad
 \Psi_N=\sqrt{\tfrac14+\Phi_N^2}.
 \tag{47.185}
\] A marked unary lattice is canonically semistable: uniqueness makes
each canonical term invariant under multiplication by \(\zeta_{2N}\),
whereas a nonzero proper term would span a nonzero proper \(K\)-subspace
of \(K\). Consequently all its successive normalized determinants equal
\(\sqrt g\). The primary algorithms therefore return a nonzero original
\(y_{\rm S}\) of length at most \(\Phi_N\sqrt g\), or an original
\(y_{\rm C}\) at distance at most \(\Psi_N\sqrt g\) from any rational
target. Their fixed-native-rank-two, correct-or-reported-failure clocks
are \(2^{O(\log^2(2N))}\operatorname{poly}(\beta)\).

For SVP, list the homogeneous cutoff ball and discard zero. If any word
remains, its least-energy words are all global firsts. If the complete
list contains only zero, then \(\lambda_1>\sqrt{R_\varepsilon(N)g}\);
return \(y_{\rm S}\). For CVP, first return \(v\) if \(v\in I\).
Otherwise a nonempty cutoff list contains every global closest point;
minimize its original distance. On an empty complete list,
\(d(v,I)>\sqrt{R_\varepsilon(N)g}\); return \(y_{\rm C}\). These two
algorithms have length factors \[
 \max\!\left(1,\frac{\Phi_N}{\sqrt{R_\varepsilon(N)}}\right)
 \quad\hbox{and}\quad
 \max\!\left(1,\frac{\Psi_N}{\sqrt{R_\varepsilon(N)}}\right),
 \tag{47.186}
\] respectively, in the same time (47.179). Zero is allowed in CVP; only
SVP excludes it. If a displayed quotient is below one, the corresponding
empty branch is impossible on success. For large \(N\), both factors are
\(O_\varepsilon(N/((\log\log N)^{1/4}\log\log\log N))=o(N)\).
Squared-energy factors are the squares of (47.186).

For written \(0<\eta<1\) and overall confidence \(1-\eta\), allocate at
most \(\eta/2\) to list completeness, over its explicit finite work
bound, and at most \(\eta/2\) to the fallback's bounded repetitions.
Exhausting a reported-failure budget remains failure, not an empty-ball
certificate. Exact filtering certifies membership and energy but cannot
certify that an apparently empty list omitted nothing. The exact
branches and approximation bounds have the declared joint confidence;
amplification costs polynomially in \(\log(1/\eta)\).

The approximation statement is unconditional on unary ideal shape,
original weight and rational target. Exact recovery remains the nonempty
cutoff branch; the fallback is not an exact-minimum claim. No
higher-native-rank extension, practical moderate-degree performance or
unrestricted exact SVP/CVP theorem follows from this composition.

\section{19F. A uniform growing homogeneous ball in rank
two}\label{f.-a-uniform-growing-homogeneous-ball-in-rank-two}

The fixed-multiple binary theorem also has a uniform growing version.
Its cutoff comes from a finite parameter menu, rather than the sharper
weighted unary estimate in Section 19E. There is a computable
nondecreasing integer \(C_2(N)\to\infty\) such that every marked
projective module \(P\) of native rank two, with its original positive
invariant metric, has the complete homogeneous list \[
 \{w\in P:q(w)\le B\},\quad 0\le B\le C_2(N)s_1(P),
 \qquad
 2^{O(L^2\log(2+L))}\operatorname{poly}(\beta),
 \quad L=\lceil\log_2(2N)\rceil .
 \tag{47.187}
\] Here \(s_1(P)\) is the first squared canonical slope. The clock is
bounded-error quantum time, includes every false candidate and boundary
tie, and has an absolute exponent on the original height \(\beta\). The
same cutoff is available for affine unary lists. No global free basis of
\(P\) is needed.

\subsection{One menu pays for both the line equation and its unary
reader}\label{one-menu-pays-for-both-the-line-equation-and-its-unary-reader}

Take \(T\ge1\) largest with \(2^{T^4}\le2+L\), or one if necessary. For
integers \(1\le C,k\le T\), try prefixes \(\mathcal P\) of the primes
congruent to one modulo four, beginning at five. With
\(U_*=\prod_{p\in\mathcal P}p\), require \[
 \begin{gathered}
 U_*\le T,\quad U_*<2N,\quad
 s=2^{|\mathcal P|},\quad m=(k+1)^s,\quad d=sk,\\
 A_*=\left(\binom{s+d}{d}+3\right)d,\qquad
 m,d,A_*\le T,\qquad N\ge2A_* .
 \end{gathered}
 \tag{47.188}
\] Put \(A_{p,k}=(k+1)^{-2}\sum_{i,j=0}^k\min(\lfloor i/p\rfloor,k-j)\),
\(J_k=(\prod_{i=0}^k\binom{k}{i})^{1/(k+1)}\), and use
\(G_{\mathcal P}\) from (47.170). Require \[
 \begin{gathered}
 G_{\mathcal P}>2(1+C),\\
 \left(\prod_{j=0}^k j!\right)^{1/(k+1)}
       (6C/k)^{k/2}\prod_p p^{-A_{p,k}}<1,\qquad
 C^kJ_k^{-1}\prod_p p^{-A_{p,k}}<1 .
 \end{gathered}
 \tag{47.189}
\] The two last inequalities are respectively the unary Gaussian and
binary projective tests. They must hold at the SAME \(C\). Also require
\(a\le T\), where \(a\ge1\) is least with \(2^a>2(1+C)\) and \(4^a>8C\).
Rational powers decide all tests exactly; counts exceeding \(T\) can be
stopped, while factorial tests have polynomial written bit length in
\(T\).

Choose the largest passing \(C\), with the established
fixed-multiple-one algorithms as fallback. Once parameters pass they
remain available at larger \(N\). For each fixed integer \(C\), a finite
prime prefix and sufficiently large \(k\) pass (47.189), by the strict
limiting inequalities (47.178). Thus this finite menu defines an
unbounded \(C_2(N)\). It need not become appreciable at practical
degrees.

\subsection{Full-source acquisition preserves the content
ideal}\label{full-source-acquisition-preserves-the-content-ideal}

For slots \(u_A=\prod_{p\in A}p\), let \(V\) consist of forms
homogeneous of degree \(k\) in each conjugate pair of coordinates on
\(KP\simeq K^2\). Its native dimension is \(m\) and its total physical
degree is \(d\). Acquire the FULL actual value lattice \[
 \Lambda_P=\{F\in V:
     F((\sigma_{u_A}w)_A)\in R\text{ for all }w\in P\}.
 \tag{47.190}
\] In an ordinary basis \(b_1,\ldots,b_{2N}\) of \(P\), it is enough to
impose the integral power-basis output conditions on \(w=\sum z_jb_j\),
where \(z_j\ge0\) and \(\sum z_j\le d\). Forward differences and the
multivariate binomial expansion prove sufficiency at every integer
tuple, including negative coordinates. There are at most \((2N+d+1)^d\)
such nodes.

Artin independence makes the \(2s\) conjugate coordinate forms
independent after scalar extension, separately on the two tracks.
Substitution is therefore injective on \(V\), so the evaluation matrix
has full ordinary rank \(Nm\). Rational HNF acquires a full lattice;
coefficient multiplication by \(R\) preserves it, giving an actual
projective \(R\)-module of rank \(m\).

The enlargement to all integer-valued forms needs one extra argument.
For \(0\ne w\in P\), let \(\mathfrak a=P^\vee(w)\subset R\) be its
content ideal. Every acquired form satisfies \[
 F((\sigma_{u_A}w)_A)\in\prod_A\sigma_{u_A}(\mathfrak a)^k.
 \tag{47.191}
\] To prove this, fix a rational prime \(p\), and choose
\(\lambda\in K^{\times}\) with
\(v_{\mathfrak q}(\lambda)=-v_{\mathfrak q}(\mathfrak a)\)
simultaneously at all \(\mathfrak q\mid p\), by ideal CRT after clearing
a denominator. Then \(\lambda w\) is in the completed module at every
such place. Global \(P\) is dense in their product; continuity and
closedness of integral outputs extend (47.190) to \(\lambda w\).
Multihomogeneity gives
\(F((\sigma_{u_A}(\lambda w))_A)=\prod_A\sigma_{u_A}(\lambda)^k F((\sigma_{u_A}w)_A)\).
Taking valuations proves (47.191) at all places over \(p\), and varying
\(p\) proves it globally. Simultaneous scaling is essential because
conjugations permute those places. This is a proof of integral
evaluation, not an algorithm requiring a content generator of an unknown
word.

Use the same tensor Bombieri metric as Section 19D. The earlier
multiprime coefficient module lies inside \(\Lambda_P\), so its
determinant bound is still an upper bound. For
\(S=P\cap Kw=\mathfrak a^{-1}w\), content-normalized evaluation gives \[
 \frac{g(\Lambda_P)\operatorname{GM}\|\operatorname{ev}_w\|^2}
      {\bigl(\operatorname{N}(\prod_A\sigma_{u_A}(\mathfrak a)^k)\bigr)^{2/N}}
 \le
 \left(\frac{(g(S)/g(P))^k}{J_k}\right)^s
                     \prod_p p^{-sA_{p,k}} .
 \tag{47.192}
\] The symbol \(N\mathfrak b\) in the denominator denotes the absolute
ideal norm, as in (47.167). Thus (47.189) makes the first canonical term
vanish on every saturated line with \(g(S)\le Cg(P)\). A nonzero
equation is acquired from the input. The Bombieri Gram is computed
rationally from symmetric powers of the inverse original Hermitian
matrix and normalized trace; no algebraic orthonormal chart is acquired.

\subsection{Complete projective lifts, original words and a fixed height
exponent}\label{complete-projective-lifts-original-words-and-a-fixed-height-exponent}

Choose two global elements giving an \(O\)-basis of \(PO\), by reduction
modulo \(\pi\), and use their conjugates at the slots. Setting one
coordinate to one in every pair gives two injective dehomogenizations on
the fixed multidegree. Nonzero constants reject a chart. Otherwise the
normalized singular reader covers every integral ratio of a protected
line through precision \(Na\), including singular roots.

Each returned ratio defines the actual free line in \(P/2^aP\), with
preimage \(P_v\) as in (47.176). Since \(2^a>C\), its first canonical
term recovers the matching line by the same exterior-volume argument.
Saturate in the ORIGINAL \(P\), verify the scale, and deduplicate. Every
nonzero word through the requested cap has \[
          s_1(P)\le g(S)\le q(w)\le B\le C s_1(P),
                   \qquad B\le Cg(S).
 \tag{47.193}
\] The last inequality holds for every retained line, including extra
candidates. The unary half of the shared menu therefore lists its entire
original ball at the same cap. Test original membership and energy, then
add zero once. No supplied line, short word or finite-shell value module
is used.

Newton formation and its output length cost
\(2^{O(TL)}\operatorname{poly}(\beta)\): all monomials have degree at
most \(d\), and HNF and rational Gram arithmetic have fixed polynomial
dependence on written dimensions and heights. The two larger costs
satisfy \[
 \log T_{\rm filtration}=O((m^2L+m^4)^2)=O(T^4L^2),
 \qquad
 \log T_{\rm residue}=O(T^4L^2).
 \tag{47.194}
\] For the latter, the capped degree-valuation profiles number at most
\((dNa+N+2)^d\); each schedule has \(O(T^3L)\) starts and branching at
most \(2^{O(TL)}\). Every failed derivative and affine solve is counted.
Reusing the original equation at each prefix keeps the original-height
exponent fixed. The two projective charts, their fixed-native-rank
filtrations and the subsequent unary trees are a fixed number of
algorithmic layers; their output heights and all false lines compose by
fixed powers. With \(T^4=O(\log(2+L))\), this proves (47.187).

Compute \(s_1(P)\) by the original canonical filtration. If its first
term has native rank \(r_1\), then \(s_1(P)^{Nr_1}\) is a rational Gram
determinant. Clearing an original grade denominator \(D_0\) and using
\(\lfloor D_0C_2(N)s_1(P)\rfloor/D_0\) realizes the exact endpoint,
including all ties, by rational power comparisons. The zero cap returns
only zero. Allocate completeness confidence over the known total number
of quantum calls, with bounded retries; positive membership checks do
not certify that an empty list omitted nothing.

Finally primary B(b) returns a nonzero vector of length at most
\(\Phi_{2N}\sqrt{s_1(P)}\). This uses the first canonical slope and does
not require \(P\) to be semistable. If the complete cutoff list contains
a nonzero word, the least original grade is exact. Otherwise its nonzero
minimum length exceeds \(\sqrt{C_2(N)s_1(P)}\), so the fallback gives
the all-input LENGTH factor \[
                   \max\!\left(1,\frac{\Phi_{2N}}{\sqrt{C_2(N)}}\right)
                           =o(N)
 \tag{47.195}
\] at the same clock, with its own bounded reported-failure budget. The
empty-list inference is conditional on the charged completeness event.

This is a homogeneous rank-two theorem and approximation corollary. An
arbitrary affine rank-two target is not covered: its translate does not
preserve the content-normalized line condition. No practical efficiency,
unrestricted exact minimum, or higher-native-rank guarantee follows. The
full proof is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/UNIFORM_GROWING_RANK_TWO_BALLS_AND_MULTIHOMOGENEOUS_VALUE_LATTICES.md}{Uniform
growing homogeneous balls in native rank two}. Its full-source content
lemma and uniform Newton acquisition extend the peer's finite-menu unary
theorem; the fixed-multiple projective construction and original line
recovery are those of Section 19D.

\section{19G. Mixed bracket curves and complete affine section
balls}\label{g.-mixed-bracket-curves-and-complete-affine-section-balls}

There is also an unconditional improvement at fixed radius in every
fixed native rank. Let \(K=\mathbb Q(\zeta_{2N})\), with \(N\) dyadic,
and let \(P\) be a marked, possibly nonfree, \(R=O_K\)-lattice of native
rank \(r\), in its original rational positive invariant metric. Write
\(g(P)=\operatorname{covol}(P)^{2/(Nr)}\) and let \(s_1(P)\) be its
least squared canonical slope. A \(K\)-line \(\ell\) has height
\(g(P\cap\ell)\), using its saturated original lattice. For every fixed
rational \(c>0\) in the indicated range, the complete closed homogeneous
ball satisfies \[
 \{x\in P:q(x)\le B\}\quad\text{is computable whenever}\quad
 \begin{cases}
 B\le c\,s_1(P),\quad c<\exp(5/6),&r=3,\\
 B\le c\,s_1(P),\quad c<\exp(3/4),&r\text{ any fixed rank}.
 \end{cases}
 \tag{47.196}
\] The cost is bounded-error quantum
\(2^{O_{r,c}(\log^2(2N))}\operatorname{poly}(\beta)\), with an absolute
exponent on the original written height \(\beta\). No seed, curve,
incumbent or unary flag is supplied. Section 19D already admits every
fixed multiple of \(g(P)\) in rank one and every fixed multiple of
\(s_1(P)\) in rank two. The present argument supplies the higher-rank
constants in (47.196).

The new ingredient first solves a different, supplied-curve problem. If
a geometrically integral curve \(Y\subset\mathbb P(KP)\) spans the
ambient space, then for every fixed \(C>0\) all its \(K\)-lines of
height at most \(B\le Cg(P)\) can be listed in
\(2^{O_{r,C,\deg Y}(\log^2(2N))}\operatorname{poly}(\beta)\). Its
equations and the original Gram may have arbitrary binary height; its
degree is fixed. On those lines the complete physical ball through
\(B\le C s_1(P)\) follows from the unary lists. The distinction between
the determinant bound for lines and the least-slope bound for words is
essential.

To construct the binary form used in the proof, choose fixed primes
\(p\equiv1\bmod4\). Index \(s=2^{|\mathcal P|}\) slots by their subsets,
with conjugate label \(u_A=\prod_{p\in A}p\). In each slot use binary
forms of degree \(k\), so the rational coefficient space has dimension
\(m=(k+1)^s\). At a chosen \(p\), pair each slot \(A\) omitting \(p\)
with \(A\cup\{p\}\). Call their variable pairs \((X,Y)\) and \((U,V)\).
On the conjugates of any integral input pair, \(U\equiv X^p\) and
\(V\equiv Y^p\bmod pR\), since \(\sigma_p\) acts by Frobenius modulo
\(p\). Thus \(D=(X^p V-Y^p U)/p\) takes integral values at every prime
over \(p\).

Replace each two-slot monomial \(X^iY^{k-i}U^jV^{k-j}\) by \[
 X^{i-pv}Y^{k-i}U^jV^{k-j-v}D^v,\qquad
 v=\min(\lfloor i/p\rfloor,k-j).
\] Its leading term in \(X\) is the original monomial divided by
\(p^v\). This is a triangular change of basis. Tensor it over the
\(s/2\) disjoint pairs. The average of \(v\) on one pair is \(A_{p,k}\)
below, so the squared covolume to the power \(1/m\) is multiplied by
\(p^{-sA_{p,k}}\). Impose each of these finitely many local lattices at
its prime and the ordinary integral monomial lattice elsewhere. Their
intersection is acquired by clearing denominators and solving the
resulting integer congruences. Its forms are integral-valued on every
original conjugate tuple.

In the binary Bombieri norm the squared norm of the \(i\)-th monomial is
\(1/\binom{k}{i}\). Hence the initial squared determinant scale is
\(J_k^{-s}\). Minkowski's theorem gives a nonzero vector of squared
length at most \(m\) times the final scale (use a cube inside the
Euclidean ball). Exact shortest-vector search in this fixed rational
coefficient lattice therefore supplies a form \(E\) with \[
 \|E\|^2\le (k+1)^sJ_k^{-s}\prod_{p\in\mathcal P}p^{-sA_{p,k}},\qquad
 J_k=\left(\prod_{i=0}^k\binom{k}{i}\right)^{1/(k+1)},\quad
 A_{p,k}=\frac{\sum_{i,j=0}^k\min(\lfloor i/p\rfloor,k-j)}{(k+1)^2}.
 \tag{47.197}
\] One rational form works at every embedding. Stirling's formula gives
\(\lim k^{-1}\log J_k=\int_0^1[-x\log x-(1-x)\log(1-x)]\,dx=1/2\).
Similarly \(A_{p,k}/k\) tends to
\(\int_0^1\int_0^1\min(x/p,1-y)\,dy\,dx=1/(2p)-1/(6p^2)\). Thus
\(\prod_p p^{A_{p,k}/k}\to G_{\mathcal P}\) from (47.170), which can
exceed any fixed constant.

Put \(Z=\prod_A\sigma_A Y\). In multidegree \(j\) per slot, acquire the
full module \(\mathcal I_j\) of forms integral-valued on
\((\sigma_A w)_A\) for every \(w\in P\), and then its image \(M_j\) on
\(Z\), with the quotient Bombieri metric. This is an actual whole-source
module. Independence of the distinct field automorphisms makes the
ambient slot-coordinate linear forms independent over \(K\); a Newton
simplex through ordinary degree \(sj\) on an actual integral basis of
\(P\) acquires the evaluation span and its dual by HNF. At most
\(\binom{rN+sj}{sj}\) nodes are needed. Taking the image modulo the
vanishing ideal and projecting its rational Gram are fixed-degree linear
algebra. In particular \(\operatorname{rank}_R M_j\le b_j^s\), where
\(b_j=\binom{r-1+j}{r-1}\).

The evaluation ideal is also retained. For \(w\ne0\), let
\(\mathfrak a=P^\vee(w)\) be its algebraic content. At any finite place,
choose a scalar in \(\mathfrak a^{-1}\) attaining the minimal valuation
simultaneously at all inverse-image places under the chosen conjugates.
CRT supplies this local normalization, and the rescaled word lies in
\(P\). Undoing the separate homogeneities proves that every evaluation
from \(\mathcal I_j\) belongs to \(\prod_A(\sigma_A\mathfrak a)^j\).
Restriction to \(Z\) preserves this conclusion; no coefficient module of
an unknown finite shell is used.

Use \(r+2\) independently varying points of \(Y\), with \(r-2\) common
anchors \(T\), and put \(F=[T,1,2][T,3,4]\), \(G=[T,1,3][T,2,4]\). Their
degrees \(b(i)\) in a point are two on anchors and one on the remaining
four, with \(\sum_i b(i)=2r\). Independent anchors project the spanning
curve nonconstantly to \(\mathbb P^1\); the remaining cross-ratio
\(F/G\) is dominant. Thus substitution into \(E\) stays nonzero on
\(Z^{r+2}\) and gives an integral map \[
 \mathcal D=\bigotimes_A(\det\sigma_A P)^{-2k}
       \longrightarrow\bigotimes_{i=1}^{r+2}M_{b(i)k},
 \qquad g(\mathcal D)=g(P)^{-2rsk}.
 \tag{47.198}
\] Integrality here is tested on independent tuples of actual source
words. Their evaluation spans tensor, so duality over the Dedekind
domain gives the tensor product of the individual integral-valued
modules. Simultaneous local normalization of the determinant ideal
supplies precisely the source line in (47.198). It does not assert
independent integrality at unrelated conjugate slots of one word.

On unit inputs \(|F|,|G|\le1\), so the squared supremum is at most
\(2^{sk}\|E\|^2\). Integrating the squared absolute value of a
homogeneous form over the unit sphere gives its squared Bombieri norm
divided by the dimension of the form space. Applying this in each slot
and input bounds the squared coefficient norm by a further factor
\(\prod_i b_{b(i)k}^{s}\). For the Hermitian tensor product we use Bost
and Chen's arithmetic slope inequality. In squared determinant scales it
bounds the product of the least slopes of the factors by the least slope
of their tensor product times the product of their ranks. Indeed their
maximal logarithmic slope is \(-\tfrac12\log s_1\) in the coefficient
normalization. Their Theorem A adds at most
\(\tfrac12\log\min(\operatorname{rk}E_1,\operatorname{rk}E_2)\) in each
two-factor product. Iterate and use
\(\operatorname{rk}_R M_{b(i)k}\le b_{b(i)k}^{s}\).
\href{https://webusers.imj-prg.fr/~huayi.chen/Recherche/bost_chen.pdf\#page=17}{Bost
and Chen, \emph{Concerning the semistability of tensor products in
Arakelov geometry}, Theorem A}

Consequently \[
 \prod_i\bigl[s_1(M_{b(i)k})B^{s b(i)k}\bigr]
 \le \left(\prod_i b_{b(i)k}^{2s}\right)
       \|E\|^2\,2^{sk}\,(B/g(P))^{2rsk}.
 \tag{47.199}
\] Choose the fixed primes so
\(\sqrt{\mathrm e}\,G_{\mathcal P}>2C^{2r}\), then a fixed \(k\) making
the right side strictly less than one. Integer-power comparisons select
these parameters. At degree \(j=k\) or \(2k\), a nonzero first canonical
term has \(s_1(M_j)B^{sj}<1\). The content-normalized geometric mean of
squared evaluation norms on every protected line is at most \(B^{sj}\);
a nonzero integral evaluation would contradict semistability of that
term. A returned vector therefore lifts to a polynomial \(\Phi\) nonzero
on \(Z\) and zero on every protected conjugate tuple.

This equation is converted to an original subspace only because the
source is a curve. Acquire global vectors giving a basis of \(P\) at
two, with coordinate rows \(l_1,\ldots,l_r\). Try each denominator
\(l_i\) and any different numerator \(l_j\). A primitive local generator
of each line has a unit denominator in some chart. There \(y=l_j/l_i\)
is integral at two. The open graph of the \(s\) conjugate ratios inside
\(\Phi=0\) has dimension at most \(s-1\); elimination with the
denominators inverted produces a nonzero scalar relation
\(H((\sigma_A y)_A)=0\). A nonzero constant means the chart is empty.
The singular mixed-conjugate reader of Section 19D returns all protected
residues modulo \(2^a\), at a fixed precision chosen so that \[
 2^{2a/r}>C,\qquad
 P_b=\{w\in P:l_j(w)-b\,l_i(w)\equiv0\pmod{2^aO}\},\qquad
 [P:P_b]=2^{aN},\quad g(P_b)=2^{2a/r}g(P)>B.
 \tag{47.200}
\] Here \(O=\mathbb Z_2[\zeta_{2N}]\). Every matching saturated line
remains in full. The last canonical block of \(P_b\) has squared slope
greater than \(B\); orthogonal contraction and semistability therefore
put every protected line into the preceding proper prefix. Uniqueness
makes that prefix marked. A proper linear subspace meets the original
spanning curve in finitely many points. Zero-dimensional elimination and
number-field factorization recover its \(K\)-points, after which
saturation, exact height and original membership tests remove false
candidates. Unary lists through \(B\le Cs_1(P)\) recover all physical
words on the retained lines.

All slots, auxiliary degrees and elimination dimensions depend only on
\(r,C,\deg Y\). Newton acquisition has polynomial original-height cost;
fixed-degree factorization, saturation and rational metric projection do
also. All dyadic residue branches, including wrong and empty ones, are
charged within the stated quasipolynomial clock. The finitely many field
degrees with conjugate-label collisions instead use all primitive
projective residues at the same fixed precision in bounded ordinary
dimension. A mixed equation on a product of higher-dimensional varieties
need not have a proper one-ratio image; this curve argument does not
establish arbitrary-fixed-\(C\) coverage on full projective space.

To supply the curve at rank three, use the ordinary homogeneous module
\(\operatorname{Sym}^k(P^\vee)\). Its original Bombieri metric gives \[
 g(\operatorname{Sym}^k(P^\vee))=g(P)^{-k}/J_{3,k},\qquad
 J_{3,k}=\left(\prod_{\alpha_1+\alpha_2+\alpha_3=k}
       \binom{k}{\alpha_1,\alpha_2,\alpha_3}\right)^{1/\binom{k+2}{2}},
 \qquad \lim_{k\to\infty}\frac{\log J_{3,k}}{k}=\frac56.
 \tag{47.201}
\] The determinant character proves the formula also for nonfree
modules. Stirling's uniform error \(O(\log(2k)/k)\) reduces the limit to
the simplex entropy integral \(-6\int_0^1x(1-x)\log x\,dx=5/6\). For
fixed \(c<e^{5/6}\), choose fixed \(k\) with \(c^k<J_{3,k}\). The
first-term evaluation test then gives one ordinary equation cutting the
projective plane to a curve whenever \(B\le cg(P)\). Each nonlinear
geometrically integral component spans the plane and uses the curve
theorem. A line component is an actual saturated binary module; under
\(B\le c s_1(P)\) its complete word list is priced by Section 19D. A
\(K\)-irreducible but geometrically reducible plane component has all
its \(K\)-points in the finite intersection of its conjugate components,
hence in its singular locus, and is read there directly. These cases
prove the ternary part of (47.196). The earlier determinant-product
recursion cuts each higher-rank spanning component at every fixed ratio
below \(e^{1-1/t}\) in rank \(t\). Every saturated span has squared
scale at least the original \(s_1(P)\), so the same original cap remains
covered. Stop at rank three with this stronger terminal and at ranks one
and two with Section 19D. The least higher-rank threshold is
\(e^{3/4}\), proving the remaining assertion. Restrictions to retained
components and exact original filters persist at every stage.

Arbitrary rational targets admit a separate affine conclusion. Let \(L\)
have native rank \(r\), original metric \(q\), and \(s=s_1(L)\). For
every written \(z\in KL\), the complete closed list
\(\{x\in L:q(x-z)\le B\}\) is obtained in
\(2^{O_{r,c}(\log^2(2N))}\operatorname{poly}(\beta)\) at \[
 B\le cs,\qquad
 \begin{cases}
 0<c<2e^{5/4}/(3\sqrt3),&r=2,\\
 0<c<3e/4^{4/3},&r\ge3.
 \end{cases}
 \quad\text{In particular, }c=1.34\text{ and }c=1.28\text{ respectively.}
 \tag{47.202}
\] For \(B>0\), form the actual tagged module and keep its metric fixed
throughout the recursion: \[
 V=L\oplus R,\qquad
 \widetilde q(x,f)=q(x-fz)+\lambda\operatorname{av}_K(f\bar f),\qquad
 \lambda=B/2\ (r=2),\quad \lambda=B/3\ (r\ge3).
 \tag{47.203}
\] Every sought word gives \([x:1]\), whose saturated line has height at
most \(B+\lambda\). In any reached saturated span \(P\) of native rank
\(t\ge2\) with nonzero tag, the kernel \(P_0\subset L\) has squared
scale at least \(s\), and the actual tag image is an integral ideal of
\(R\) with quotient metric at least \(\lambda q_0\). Covolume
multiplicativity therefore gives \[
 g(P)^t\ge s^{t-1}\lambda,\qquad
 \frac{B+\lambda}{g(P)}\le
       \frac{B+\lambda}{s^{1-1/t}\lambda^{1/t}}.
 \tag{47.204}
\] For original rank two, the only projective cut has \(t=3\), and the
right side is \((3/2)2^{1/3}(B/s)^{2/3}<e^{5/6}\) under (47.202). For
higher ranks it is \((4/3)3^{1/t}(B/s)^{1-1/t}\); among \(t\ge4\) it is
largest at four because \(B/s<3\), and there is less than \(e^{3/4}\).
At \(t=3\), even the limiting constant in (47.202) gives
\(4^{1/9}e^{2/3}<e^{5/6}\). Thus ordinary higher-rank cuts and the new
ternary curve terminal apply in every reached span with uniform strict
slack.

On a line component or rank-two span, impose the original tag \(f=1\) by
HNF before any metric search. If attained, this is an affine unary
lattice with difference lattice \(P_0\) in the original metric and
\(g(P_0)\ge s\). Choose an integral lift, project the residual target
onto its span and subtract the perpendicular squared cost. The remaining
cap is at most \(B\le c g(P_0)\), so Section 19D's complete
arbitrary-center unary list applies. This avoids enumerating irrelevant
projective points with other tags on a low-determinant line. A rank-one
span gives one projective point; a nonzero tag fixes its unique rational
representative of tag one. Test original membership, all retained
component equations and the original cost, then deduplicate. For a
target outside a supplied section, the same initial orthogonal
projection and subtraction apply. A negative residual cap is empty; at
zero, exact target membership suffices.

The fixed-rank component depth and all degrees depend only on the strict
constant \(c\). Every attained affine source, rational target, quotient
metric and original filter has polynomial original bit height. All false
components, local residues and unary calls are included in the clock.
For written \(0<\eta<1\), amplify over this explicit finite work bound
with an additional factor polynomial in \(\log(1/\eta)\); reported
failures are not empty-list certificates, and exact filtering alone does
not certify completeness. The resulting lists include all boundary ties
with confidence \(1-\eta\). The thresholds above supply complete
original balls, not an unrestricted exact-minimum algorithm or a
practical moderate-degree performance estimate.

This section uses the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/MIXED_BRACKET_READINGS_ON_PROJECTIVE_CURVES_AND_THE_UNSEEDED_TERNARY_BALL.md}{mixed-bracket
curve and unseeded ternary theorem} and its
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/AFFINE_SECTION_BALLS_FROM_TERNARY_PROJECTIVE_CURVE_CUTS.md}{affine
tag-one extension}, together with the ordinary bracket, tensor-slope and
fixed-radius readers cited there.

\section{19H. Complete affine balls in every fixed native
rank}\label{h.-complete-affine-balls-in-every-fixed-native-rank}

The preceding curve argument leaves a higher-dimensional obstruction:
one equation need not give a proper scalar projection. A source-derived
geometric dichotomy now removes that obstruction at every fixed radius
multiple and every fixed native rank.

Let \(K=\mathbb Q(\zeta_{2N})\), with \(N\) dyadic, and let \(P\) be a
possibly nonfree marked \(R=O_K\)-lattice of native rank \(r\), with its
original positive rational invariant metric \(q\). Write
\(g(P)=\operatorname{covol}(P)^{2/(Nr)}\) and let \(s_1(P)\) be its
least squared canonical slope.

\textbf{Complete fixed-rank theorem.} Fix \(r\) and a positive rational
\(C\) before the input. For every rational \(z\in KP\) and rational
squared cap \(0\le B\le Cs_1(P)\), the entire closed list satisfies \[
 \{x\in P:q(x-z)\le B\}
 \quad\text{is computable in}\quad
 2^{O_{r,C}(\log^2(2N))}\beta^{O_{r,C}(1)}.
 \tag{47.205}
\] The quantum bound is expected time with zero error. A run with a
fixed time limit of the same order returns the full list, including
boundary ties, or reports failure with probability at most \(1/2\). An
empty list certifies that the closed ball contains no lattice point. The
input length \(\beta\) includes the source, Gram, target and cap. An
affine source \(a+P\) shifts the target by \(a\). At \(B=0\), test exact
target membership.

The same lists give a cover by proper original field subspaces at larger
homogeneous caps when \(r\ge2\). Write \(a\) for the last squared slope.
If its block has native rank at least two and \(B\le Ca\), list that
quotient through \(B\). Pull back each nonzero label's field line and
take the kernel for zero. If the last block is a line, let \(b\) be the
preceding slope. At \(B\le a+Cb\) list the last quotient through
\((1+C)a\). Each nonzero label costs at least \(a\) and leaves at most
\(Cb\) for an affine list in the preceding block. In the quotient by the
prefix below those two blocks, pull back the field line of each
resulting pair. This covers all nonzero words through \(B\), with the
same expected clock for constructing the cover. Solving its proper
sections carries a separate cost. The full-value-ideal comparison
explains when this cover already supplies the rank reduction certified
by a homogeneous form on the whole continuous ball.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/BINARY_HOMOGENEOUS_POLYNOMIAL_VALUE_DIVISORS.md\#certificate-and-readout-scope}{Value-ideal
comparison}

\subsection{A dichotomy on the acquired joint
image}\label{a-dichotomy-on-the-acquired-joint-image}

First consider the homogeneous ball and include zero separately. A
nonzero word through \(B\) spans a saturated original line of height at
most \(B\), by AM--GM on its local squared lengths. Every original
saturated submodule has least slope at least \(s_1(P)\).

Use Section 19G's fixed positive odd conjugate labels. A branch carries
a geometrically integral original variety \(Y\) and a joint variety
\(Z\subseteq\prod_u\sigma_uY\), retaining the tuples of the same
original words. Proper slot images, transported back by
\(\sigma_u^{-1}\), give a smaller original \(Y\). A proper linear span
gives a smaller native source by original saturation. Zero-dimensional
original varieties give finitely many field points and unary sections.
Reduced \(K\)-components that are geometrically reducible send all their
\(K\)-points into their proper \(K\)-defined singular locus. These
operations preserve actual words without choosing geometric anchors.

Suppose \(Y\) spans the current rank-\(r\) space, has dimension
\(t\ge1\), and every slot projection dominates its conjugate. For
nonempty label sets \(T\), acquire \[
 D_T=\dim\overline{\operatorname{pr}_T Z}.
 \quad\text{Either}\quad
 D_T\ge |T|+t-1\ \text{for every }T,
 \quad\text{or}\quad D_T\le |T|+t-2\ \text{for some }T.
 \tag{47.206}
\]

In the first case the ordered bracket ratios are algebraically
independent. Freeze \(r-1-t\) generic common anchors. Their projection
maps each slot generically finitely and separably to \(\mathbb P^t\),
preserving the joint dimensions \(D_T\). At a generic smooth point let
\(V\) be the cotangent space and \(W_u\subset V\) the pullback from slot
\(u\). Each \(W_u\) has dimension \(t\), and
\(\dim\sum_{u\in T}W_u=D_T\).

Fix a slot \(i\). Request one vector from each \(W_u\) and another
\(t-1\) from \(W_i\). Every subcollection spans a space of dimension at
least the number requested, by the first-case inequalities. These
vectors can be chosen independently. Indeed, induct on their number. If
a proper nonempty subcollection spans exactly the number requested,
choose its vectors first and apply induction modulo their span. The
dimension condition in the quotient follows by adjoining the chosen
subcollection to each remaining one. Otherwise each proper nonempty
subcollection has one dimension to spare, so we may choose any nonzero
vector from the first space and pass to its quotient. The single-space
case starts the induction.

For each \(i\), extendibility by its \(t-1\) extra vectors is a nonempty
open condition on the original representatives. Choose the
representatives in the intersection of these finitely many opens, and
let \(L\) be their span. Each \(W_i\cap L\) is exactly its
representative line. A generic map from \(V/L\) to a space of dimension
\(t-1\) is invertible on each image of \(W_i\). Pulling its kernel back
to \(V\) gives a subspace meeting the \(W_i\) in independent lines.

Use a basis of its annihilator as the tangents of \(t-1\) formal arcs of
common anchors. In each slot the pencil differential is a determinant in
the anchor positions, the base point and its differential. Subtract the
base point from each moving anchor. The first nonzero coefficient, in
degree \(t-1\) of the arc parameter, spans the representative line. The
minor formed from these coefficients is nonzero, so independence holds
for generic anchor positions. Three further generic points turn each
pencil coordinate into a cross-ratio by an invertible fractional-linear
map. This proves dominance. The algorithm only uses the conclusion and
need not find the anchors.

Consequently (47.197)--(47.199) apply on this joint \(Z\), not only on a
product of curves. Acquire the whole-source integer-valued module by its
ordinary Newton simplex, then its actual image \(M_j\) modulo the
reduced ideal of \(Z\), with the quotient metric. Independent word
inputs still tensor before restriction; within each input the slots
remain its conjugates. The content ideal and determinant-valued tensor
therefore survive. Choose fixed primes and degree \(k\) with the strict
inequality in (47.199). At \(j=k\) or \(2k\), \[
                       s_1(M_j)B^{sj}<1.
 \tag{47.207}
\] The entire first canonical term vanishes on every protected original
tuple. A nonzero lifted vector is nonzero on \(Z\), so its zero set
gives a proper joint-image cut.

\subsection{A deficient image becomes a complete original residue
reading}\label{a-deficient-image-becomes-a-complete-original-residue-reading}

In the second case put \(a=|T|\), \(c=\min T\), \(b=\max T\). Here
\(a\ge2\). Take \(t\) transported copies of \(Z_T\), using \[
 e_j=c^{\,t-1-j}b^j,\qquad 0\le j<t.
 \tag{47.208}
\] Their label blocks \(e_jT\) meet only at adjacent endpoints.
Identifying those endpoints forms a written incidence variety with
\(L=t(a-1)+1\) distinct slots. Every protected original tuple extends to
it by conjugating the same word.

On each component, a proper shared-endpoint image gives another smaller
original \(Y\). Otherwise every shared endpoint has transcendence degree
\(t\). Successively adjoining block-coordinate fields costs at most
\(D_T-t\) after the first block, even when full-block projections are
proper. Hence \[
 \dim(\text{component})\le tD_T-(t-1)t
                   \le t(a-1)<L.
 \tag{47.209}
\] For \(t=1\) there is one block and no endpoint gluing.

Choose one actual original dyadic chart from a local basis of \(P\),
with rows \(l_i\), and carry it through every conjugate slot. Try every
denominator \(l_i\) and any distinct numerator \(l_j\). Elimination on
the denominator-open graph of \(y=l_j/l_i\) gives a nonzero scalar
relation in its \(L\) conjugates. Empty charts are discarded. A
protected saturated line has a unit denominator in some chart. Section
19D's complete singular reader therefore covers its integral ratio
modulo \(2^h\), where \(h\ge1\) is fixed with \(2^{2h/r}>\max(1,C)\), so
that \[
 P_w=\{x\in P:l_j(x)-w\,l_i(x)\in2^hO\},\qquad
 [P:P_w]=2^{hN},\qquad
 g(P_w)=2^{2h/r}g(P)>B.
 \tag{47.210}
\] Here \(O=\mathbb Z_2[\zeta_{2N}]\). The index in (47.210) is exact.
The rows \(l_i,l_j\) belong to the dual of a local basis, so
\(l_j-wl_i\) maps onto \(O/2^h O\), of size \(2^{hN}\). Every integral
point on a line with the matching ratio satisfies this congruence. The
largest canonical squared slope of \(P_w\) is at least \(g(P_w)>B\),
since the geometric mean of all its slopes, with multiplicities, is
\(g(P_w)\). Any original word in \(P_w\) of squared length at most \(B\)
projects to a word of at most the same squared length in the last block.
A nonzero word there would span a rank-one sublattice of squared slope
at most \(B\), contrary to semistability of the block. Hence the word
belongs to the preceding prefix. Uniqueness of the filtration makes the
prefix invariant under the mark. Intersect its field span with the
original \(P\), solve the resulting lower-rank problem in its original
metric, and test the answers against the branch and the closed ball.
Taking the union over charts and residues and removing duplicates
retains all ties.

The recursion decreases native rank in this last case, original-variety
dimension when a projection ceases to be dominant, and joint-variety
dimension when a bracket polynomial cuts \(Z\). In this lexicographic
order the depth is bounded in terms of \(r,C\). Once the rank is fixed,
each degree is fixed at a given recursive stage, so fixed-degree
elimination bounds the numbers of components and slots at the next
stage. Newton interpolation uses at most \(\binom{rN+sj}{sj}\) original
evaluations. To see why repeatedly taking a prefix preserves polynomial
bit length, write \(G_0\) for its parent Gram in an integral basis and
\(\lambda_-,\lambda_+\) for its extreme eigenvalues. A canonical prefix
of ordinary dimension \(d\) has squared determinant scale at most its
parent scale, hence at most \(\lambda_+\). If its basis columns are
\(U\), then \(\det(U^{\mathsf T}U)\le(\lambda_+/\lambda_-)^d\). By
Cauchy--Binet this bounds the square of every maximal minor of \(U\).
The minors have polynomial bit length for a rational input Gram, and
saturation and Hermite normal form give a basis of polynomial bit length
at the next stage. The singular residue search exhausts its prescribed
schedules, including false branches. For the finitely many field degrees
below the construction's threshold, take an integer \(m>2\sqrt C\). Two
distinct words through squared distance \(B\le Cs_1(P)\) in the same
coset of \(mP\) would have difference of squared length at most \(4B\),
by the triangle inequality. Their difference is a nonzero multiple of
\(m\) in \(P\) and therefore has squared length at least
\(m^2\mu(P)\ge m^2s_1(P)>4B\). Thus each coset contains at most one
eligible point. In each of the \(m^{rN}\) cosets, translate the center,
solve one exact closest-vector problem in \(mP\), and check the original
squared distance against \(B\). This also certifies an empty list. On
this branch \(N\) is bounded in terms of \(r,C\), so ordinary
fixed-dimensional closest-vector search has polynomial cost in the input
bit length.

\textbf{The quantum input and the certificate.} We use the certified
canonical-filtration theorem of Anthropic, \emph{Galactic
quasi-polynomial quantum algorithms for integral and module lattices}
(2026). Its input is a marked module over \(\mathbb Z[X]/(X^N+1)\) with
positive rational invariant Gram. Theorem A gives a classical verifier
that accepts a certificate only for its exact canonical filtration.
Corollary 9.9 returns that filtration and its certificate, or a
recognizable failure of probability at most \(1/2\). At fixed native
rank its bounded running time is
\(2^{O(\log^2(2N))}\operatorname{poly}(\beta)\). The Gaussian sampler
assumed in Corollary 9.9 is supplied by Corollary 1.5. Chapters 19--31
develop the filtration construction.
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf\#page=45}{Theorem
A, Definition 9.8 and Corollary 9.9}

Theorem B(a) of the same paper takes a rational center in a marked
lattice \(\Lambda\) and a rational \(\gamma>1\). On success it returns a
radius \(\rho\) with rational square \(\rho^2\ge s_1(\Lambda)/\gamma^2\)
and every point at distance at most \(\rho\). Corollary 11.17 reduces
this list computation deterministically to certified filtrations. At a
unary leaf of local squared cap \(B'\le C'g(I)\), take the fixed residue
precision \(a\) large enough that \(4^a>9C'\). A unary ideal is
semistable because its unique first canonical term is invariant under
the mark and hence has full native rank. Scaling by \(2^a\) multiplies
its squared slope by \(4^a\). Thus \(B'<s_1(2^aI)/9\). Apply the theorem
with \(\gamma=3\) to each candidate coset of \(2^aI\), translating the
center by its representative. Its returned ball covers the entire
requested coset ball. Test each listed word against \(B'\) in the
original rational metric.
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf\#page=69}{Theorem
B(a) and proof of completeness}

Let \(Q\ge1\) bound all filtration queries in the recursion, including
the unary reductions. The branch and bit bounds above put \(Q\) and each
query cost within (47.205). Try a query independently up to
\(\lceil\log_2(2Q)\rceil\) times and report failure if all attempts
fail. The conditional failure probability is at most \(1/(2Q)\), so the
whole run succeeds with probability at least \(1/2\). On success,
checking the certificates and replaying every deterministic branch
verifies the entire output, including an empty list. Repeating failed
runs takes at most two runs in expectation.
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf\#page=47}{Corollary
9.11, classical replay}

\subsection{Arbitrary centers and a single tensor
section}\label{arbitrary-centers-and-a-single-tensor-section}

For \(B>0\), form the homogeneous marked module \[
 V=P\oplus R,\qquad q'(x,f)=q(x-fz)+Bq_0(f),\qquad
 s_1(V,q')\ge\min(s_1(P),B).
 \tag{47.211}
\] Here \(q_0(f)=N^{-1}\operatorname{Tr}_{K/\mathbb Q}(f\bar f)\), so
\(q_0(1)=1\). The slope bound follows from each submodule's tag kernel
and actual tag ideal: their scales are at least \(s_1(P)\) and \(B\),
respectively. The homogeneous theorem at rank \(r+1\) applies through
\(2B\), at fixed multiple \(2\max(1,C)\). Keeping exactly \(f=1\) and
checking the original cost proves (47.205). The same affine theorem at
the leaves of a quadratic tower lists all integral \(E\)-linear maps
between two fixed-native-rank modules around any written rational
center, through a fixed multiple of the least squared determinant slope
of their map lattice in its physical Hilbert--Schmidt metric. The tower
proof pays for each compatible integral lift.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SPARSE_GALOIS_ENDOMORPHISMS_AND_RANK_ONE_READOUT.md\#affine-balls-of-integral-subfield-maps}{Affine
balls of integral subfield maps}

The compact cubic-section construction also realizes \(P\) as the full
integral points of one field hyperplane in \(R^{r+1}\), with exact
inverse \(J^{-1}\). Constant relative accuracy already suffices: \[
 \tfrac34D^2q(v)\le q_S(Jv)\le\tfrac54D^2q(v).
 \tag{47.212}
\] Every original through-cap word maps into the section ball about
\(Jz\) of squared radius \(B'=\tfrac54D^2B\), while
\(s_1(S)\ge\tfrac34D^2s_1(P)\). Thus \(B'\le\tfrac53C s_1(S)\). List
that entire ball, invert, and filter in the original metric; all
original ties survive. For the squared minima, \[
 \tfrac35\,\frac{\mu(P)}{s_1(P)}
 \le\frac{\mu(S)}{s_1(S)}
 \le\tfrac53\,\frac{\mu(P)}{s_1(P)}.
 \tag{47.213}
\]

If the homogeneous ball (47.205) contains a nonzero word, discarding
zero and minimizing the original grade returns every global shortest
word. In a nonempty affine ball the points of least original distance
are all the global closest points. The certified first slope gives a
rational outer cap between \(Cs_1(P)\) and \(2Cs_1(P)\), after which
exact comparison handles the algebraic endpoint. This proves exact
shortest-word search when \(\mu(P)\le Cs_1(P)\). On high-minimum inputs
the first word can lie above that cap. Section 19I separately treats a
widening window by height reduction.

A parallel derivation of the fixed-radius theorem appears in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/COMPLETE_AFFINE_BALLS_IN_EVERY_FIXED_CYCLOTOMIC_MODULE_RANK.md}{Complete
affine balls in every fixed cyclotomic module rank}; the section
representation is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/UNIVERSAL_CYCLOTOMIC_CUBE_SECTIONS_AND_THE_COST_OF_SHORTEST_WORD_SEARCH.md}{Every
marked input as a section of a cubic cyclotomic tensor}.

Two applications illustrate the choice of metric in (47.205). First
consider a marked unary lattice with generating Gram matrix
\(G=A I-B(J+J^{\mathsf T})\), where \(J\) is the signed shift in degree
\(N\ge4\), \(B>0\), and \(2B\cos(\pi/N)<A<2B\). Write
\(K=B/(A-2B\cos(\pi/N))\). For \(K\le e^{CN}\) with fixed \(C\), the
determinant estimate \(g(G)\ge B(N/(2K))^{2/N}\) gives
\(2B/g(G)\le 2e^{2C}\). A unary lattice has \(s_1=g(G)\). Thus the
certified list through \(2B\) takes expected quasipolynomial quantum
time and contains the whole shortest shell, since a generator has
squared length \(A\). For hidden generating coordinates, the bounded
ratio \(A/g(G)\) permits recovery and verification of a chart. Its value
of \(B\) specifies the ball. This includes \(B=2^N\) when the spectral
gap stays between two fixed positive constants.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/original-target-2026-12-05/continuation/CRITICAL_BAND_INTERVAL_AUDIT.md\#full-shell-and-hidden-chart}{Determinant
estimate and chart recovery}

Second, consider a coefficient lattice on \(s\) degree-\(N\) tracks
defined by one public parity equation at a quadratic place over a prime
\(p\equiv-1\pmod{2N}\). Suppose a projective lift of the row to a
standard dyadic subfield of degree \(d\ge2\) gives a rank-one image of
squared determinant scale \(g_I\) in the quotient metric. If
\(\mu\le c g_I\) for fixed rational \(c>1\), listing through
\(\lfloor c g_I\rfloor\) covers the images of all shortest words. In a
fiber with nonzero image, a block with tied closest lifts contributes at
least \(\mu/4\) to the residual squared norm because the difference of
the lifts is a nonzero lattice word. The image consumes at least
\(g_I\), so at most three blocks can tie at the minimum. Exact
closest-vector searches in dimension \((s-1)d\) recover all lifts at
that minimum. When \(d\le N/4\) and \(p>(c^2d)^{d/2}\), a
shortest-vector search recovers the projective row from the public
equation. The other branches solve the public lattice directly. Together
these give zero-error expected quasipolynomial time for fixed \(s\) and
polylogarithmic \(d\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/original-target-2026-12-05/continuation/ONE_PLACE_SUBFIELD_AUDIT.md\#affine-extension}{Row
recovery, zero image and complete time bound}

\textbf{A hidden short frame suffices for the complete first shell.} Put
\(\Delta=(\det G)^{1/(rn)}\). Suppose \(r\) independent integral native
vectors have Gram--Schmidt projections of squared norm at most
\(A\Delta\), for fixed \(A\). Their successive saturated spans in \(P\)
have unary quotients with squared determinant scales \(d_i\). Each
quotient is semistable since its unique first canonical term is native.
Thus \(d_i\) is at most the norm squared of the projected frame word.
The saturated determinant identity \(\prod_i d_i=\Delta^r\) gives
\(d_i\ge\Delta/A^{r-1}\) for every \(i\). Intersect any sublattice with
this flag and project its successive pieces. Projection into each flag
quotient contracts volume, so determinant multiplicativity gives
\(s_1(P)\ge\min_i d_i\). The first frame word gives
\(\mu(P)\le A\Delta\). A rational cap between \(A\Delta\) and
\(2A\Delta\) therefore returns the complete first shell at fixed
multiplier \(2A^r\), with zero error in expected quasipolynomial time.
The frame can have arbitrary index and need not be supplied.

For example, the dyadic ModFalcon lattice has \(\Delta=q^{2/r}\). A
completed basis meeting its exact Gram--Schmidt acceptance threshold
\(s q^{1/r}\) supplies this frame with \(A=s^2\) at fixed rank and
slack. \href{https://tprest.github.io/pdf/pub/modfalcon.pdf}{ModFalcon,
Lemma 2.2 and Section 3.1}

\textbf{A primitive pair suffices in a rank-two graph lattice.} Give
\(L_h=\{(x,y)\in R^2:y\equiv hx\bmod qR\}\) its coefficient metric, with
\(h\in R/qR\) and integer \(q\ge2\). Suppose \(L_h\) contains
\(v=(f,g)\) with \(Rf+Rg=R\). Write \(H=f\bar f+g\bar g\),
\(a=\operatorname{av}(H)\), and \(d=\operatorname{GM}(H)\), using the
arithmetic and geometric means over the \(N\) embeddings. For fixed
positive rational \(A,B\), assume \[
                     a\le Aq,\qquad a\,\operatorname{av}(1/H)\le B .
\] Then the public graph determines its complete shortest shell in
zero-error expected quantum time
\(2^{O_{A,B}(\log^2(2N))}\operatorname{poly}_{A,B}(\beta)\).

Primitivity gives \(L_h\cap Kv=Rv\), whose squared determinant scale is
\(d\) by the trace metric with weight \(H\). The graph has index \(q^N\)
in \(R^2\), so the orthogonal quotient by \(Rv\) has squared scale
\(q^2/d\). The preceding semistable flag argument gives
\(s_1(L_h)\ge\min(d,q^2/d)\). The mean inequalities give
\(a/d\le a\,\operatorname{av}(1/H)\) and \(ad/q^2\le a^2/q^2\). Hence
\(\mu(L_h)\le a\le C s_1(L_h)\) for \(C=\max(B,A^2)\). The certified
slope supplies a rational cap between \(Cs_1(L_h)\) and \(2Cs_1(L_h)\).
Minimizing over the nonzero words in (47.205) at this cap gives all ties
using only \(h,q\).

For the exact Falcon acceptance tests, \(a\) and
\(q^2\operatorname{av}(1/H)\) are both at most \((117/100)^2q\), giving
\(C=(117/100)^4<2\). Invertibility of \(f\) modulo \(qR\) gives
\(Rf+Rq=R\), and the NTRU equation gives \(q\in Rf+Rg\), proving the
required primitivity.
\href{https://falcon-sign.info/falcon.pdf\#page=34}{Falcon
specification, Equation 3.28 and Algorithms 4--5}

\section{19I. Uniform approximation through canonical quotients and
height
reduction}\label{i.-uniform-approximation-through-canonical-quotients-and-height-reduction}

An affine list contains a closest vector whenever the search radius
reaches it. At a smaller radius we can still obtain an approximation.
The idea is to find a quotient whose search ball contains the image of a
closest vector, then use a Gaussian sample to control the error in
lifting back to the original lattice. Trying each canonical quotient
handles lattices whose directions have very different scales.

Keep \(K=\mathbb Q(\zeta_{2N})\), fixed native rank \(r\), and the
original metric. Write \(\lambda_k(P)\) for the ordinary length
successive minima. Given a complete affine-list clock through \(Cs_1\),
\(C\ge1\), one obtains CVP approximation at every rational target and
one ordinary independent frame satisfying \[
 \|v_k\|\le F_r(N,C)\lambda_k(P),\qquad
 F_r(N,C)=O_r\!\left(1+\sqrt{N/C}\log(2N)+N/C\right).
 \tag{47.214}
\] For CVP the returned distance is at most this factor times the true
closest distance; distance zero is attained exactly. For
\(C\le N/\log^2(2N)\), it is \(O_r(N/C)\), in \textbf{length}, not
squared length. The frame has \(rN\) vectors in nondecreasing length; it
need not be an integral basis. At fixed \(C\), Section 19H supplies the
lists and the strict quasipolynomial clock. No ratio bound between
canonical slopes is assumed.

\subsection{Gaussian sampling on an unstable
prefix}\label{gaussian-sampling-on-an-unstable-prefix}

Let \(E\) be a nonzero native lattice of ordinary dimension \(d\le rN\),
with largest squared canonical slope \(t\). Its ordinary metric dual
\(\Lambda=E^\#\) has least slope \(1/t\), by dualizing orthogonal
kernel--quotient pairs. Choose a dyadic rational \(d_0\) with
\(1/(2t)<d_0\le1/t\). For accuracy \(0<\epsilon\le1/2\), set \[
 \begin{split}
 \ell&=\lceil\log_2(1/\epsilon)\rceil,\qquad
 \tau=10(\lceil\log_2(2d)\rceil+2),\\
 u&=\max\{4,\tau^2+8(\ell+r+8),\,8(d+\ell+r+8)/C\},\\
 s^2&=u/d_0,\qquad R^2=Cd_0 .
 \end{split}
 \tag{47.215}
\] Use the finite Fourier circuit of Chapter 6, §§1--3, with the
original inner product multiplied by \(s^2\). Its fine grid is
\(L=h^{-1}\Lambda\) for a power of two \(h\). Given \(a+\Lambda\) in
that grid, list \(\lambda\in\Lambda\) within distance \(R\) of \(-a\) in
the original norm. This is an admissible query because
\(R^2\le C s_1(\Lambda)\). Return a shortest \(a+\lambda\) from the
filtered list, breaking ties in a fixed order, or return a failure
symbol for an empty list. Independent repetitions and union of the
filtered lists bring the chance of incompleteness at each input below
\(\epsilon^2/512\). The circuit defers measurements and keeps the work
registers for reversal.

The circuit needs to recover the particular \(z\in L\) drawn with weight
\(e^{-4\pi s^2\|z\|^2}\) from its coset. A draw outside radius \(R\) has
probability at most \(2^{d/2}e^{-2\pi s^2 R^2}\). Indeed, take
\(e^{-2\pi s^2 R^2}\) out of the tail sum. Poisson summation bounds the
ratio of the remaining Gaussian mass to the original mass by
\(2^{d/2}\). Inside the ball a competitor \(z-v\), \(0\ne v\in\Lambda\),
can win only if \(\|z-v\|\le\|z\|\). On this event completing the square
gives \[
 e^{-4\pi s^2\|z\|^2}\le
 e^{-\pi s^2\|v\|^2}e^{-4\pi s^2\|z-v/2\|^2}.
\] By Poisson summation the shifted grid mass is at most the centered
one. Summing over \(v\) therefore bounds the chance of any competitor,
ties included, by
\(\delta_\Lambda=\sum_{0\ne v\in\Lambda}e^{-\pi s^2\|v\|^2}\).

To estimate this sum, rescale \(\Lambda\) by \(1/\sqrt{d_0}\). Its
semistable graded blocks have squared slopes at least one. The reverse
Minkowski theorem bounds the total mass of each block at exponent
\(-\pi\tau^2\|\cdot\|^2\) by \(3/2\). In each quotient fiber the shifted
kernel contributes at most its centered mass, so the product of at most
\(r\) such bounds controls the rescaled lattice. Every nonzero point
there has squared length at least one.
\href{https://annals.math.princeton.edu/2024/199-1/p01}{Regev and
Stephens-Davidowitz, \emph{A reverse Minkowski theorem}}

Removing the additional exponent pointwise now gives \[
 \delta_\Lambda\le(3/2)^r e^{-\pi(u-\tau^2)}
       \le\epsilon^2/512,\qquad
 2^{d/2}e^{-2\pi uC}\le\epsilon^2/512.
 \tag{47.216}
\] Let \(\delta_{\rm dec}\) be the probability that the decoder misses
\(z\) under this residual law. The three failure bounds give
\(\delta_{\rm dec}\le3\epsilon^2/512\). Chapter 6, Theorem 1 bounds the
full state error, including the work registers, by
\(\sqrt{2\delta_{\rm dec}+3\delta_\Lambda}+\epsilon/2\le\epsilon\). The
dual of \(\Lambda\) in the scaled inner product is \(s^{-2}E\). Use
circuit center \(s^{-2}c\) and multiply the output labels by \(s^2\).
The ideal output distribution on \(E\) is then \(D_{E,s,c}\), with
probabilities proportional to \(e^{-\pi\|x-c\|^2/s^2}\).

Fix \(\epsilon=1/64\). In the Poisson formula for the total mass on
\(E-c\), the zero dual term is \(s^d/\operatorname{covol}(E)\) and the
other terms together have absolute value at most \(\delta_\Lambda\)
times this term, uniformly in \(c\). Splitting off half the exponent
outside \(2s\sqrt d\) bounds the ideal Gaussian tail by
\(2^{d/2}e^{-2\pi d}(1+\delta_\Lambda)/(1-\delta_\Lambda)\). Measurement
adds at most \(\epsilon\) to this failure probability. Each draw
therefore has a constant chance of passing the exact membership and
distance checks. Repetition improves confidence at the same width. On
the canonical prefix \(P_i\), use \(A_i=2s\sqrt d\) with \(t=s_i\) in
(47.215). This gives \[
 A_i^2=O_r\!\left((N\log^2(2N)+N^2/C)s_i\right),
 \qquad A_0=0.
 \tag{47.217}
\]

\subsection{Pool every quotient cut, then build an ordinary
frame}\label{pool-every-quotient-cut-then-build-an-ordinary-frame}

Write the native canonical filtration as
\(0=P_0\subset\cdots\subset P_m=P\), with \(m\le r\) and block slopes
\(s_1<\cdots<s_m\). For every \(0\le i<m\), list the affine ball about
the projected target \(\bar z\) of squared radius \(Cs_{i+1}\) in the
orthogonal quotient \(Q_i=P/P_i\). At \(i=m\), use the single label of
the zero quotient. For a returned \(y\), integer normal forms give one
lift \(v\in P\). All other lifts are \(v+x\) for \(x\in P_i\). Choose
\(x\) within \(A_i\) of the orthogonal projection of \(z-v\) onto the
real span of \(P_i\). Every lift has the same perpendicular error
\(y-\bar z\), so Pythagoras gives \[
 q(v+x-z)\le q_{Q_i}(y-\bar z)+A_i^2 .
 \tag{47.218}
\] All these are original words; no principal ideal generator or guessed
closest vector enters the lifts.

For true closest distance \(\Delta\), choose only in the proof the
largest \(i\) with \(Cs_i<\Delta^2\), or \(i=0\) if none exists. A
closest word's projected label lies in that cut's list, including the
upper endpoint. At \(i=0\) the list is exact. Otherwise
\(s_i<\Delta^2/C\), and (47.217)--(47.218) imply (47.214). The algorithm
tried every cut without knowing \(\Delta\), and distance zero is
covered.

For all successive minima, run these lists and lifts at center zero.
Also construct a full ordinary frame in every nonzero \(P_i\). Whenever
its current span is proper, choose a rational orthogonal normal and
scale it dyadically to a target at distance in \((2A_i,4A_i]\). A
verified \(A_i\)-approximation lies outside that span and has length at
most \(5A_i\). At most \(rN\) steps per prefix suffice.

Fix an ordinary index \(k\) and make the same proof-only cut using
\(\lambda_k(P)^2\). The images of \(k\) independent shortest-enough
words span at least \(k-\dim P_i\) quotient dimensions and all occur in
the list. Their selected lifts, together with the kernel frame, give
rank at least \(k\) at length \[
 \max\left\{5A_i,\sqrt{\lambda_k(P)^2+A_i^2}\right\}.
 \tag{47.219}
\] Pool and sort all original vectors, retaining those that increase
rank. This proves (47.214) simultaneously for every \(k\). Within the
original exact cutoff, the relevant minima and closest points are
attained exactly.

Rational projections, quotient sections and targets have polynomial
written height. Recompute each normal from bounded original columns,
rather than recursively propagating old coordinates. Algebraic slope
endpoints are floored to the actual rational grade grid after clearing
both quotient Gram and target denominators. Every list output and false
trial is charged. The Gaussian sampling uses the full pointwise coherent
decoder cost, not an assumed free sampling oracle.

\subsection{The explicit unary cutoff gives a quantitative
factor}\label{the-explicit-unary-cutoff-gives-a-quantitative-factor}

For a unary ideal, Section 19E supplies the explicit rational cutoff
\(R_\varepsilon(N)=\Theta_\varepsilon(\sqrt{\log\log N}(\log\log\log N)^2)\).
It is \(o(N/\log^2(2N))\). Substituting \(C=R_\varepsilon(N)\) in
(47.214) gives the length factor \[
 O_\varepsilon\!\left(\frac{N}{R_\varepsilon(N)}\right)
 =O_\varepsilon\!\left(\frac{N}{\sqrt{\log\log N}(\log\log\log N)^2}\right)
\] for SVP, CVP at every rational target, and all ordinary successive
minima simultaneously. Indeed \(\sqrt{N/C}\log(2N)\le N/C\) in this
range. The primal and dual lists are unary and use the same cutoff, so
fixed-depth composition, output processing and amplification retain
Section 19E's
\(2^{O_\varepsilon((\log(2N))^{2+\varepsilon})}\operatorname{poly}(\beta)\)
clock and fixed original-height exponent. Finite degrees use the general
factor or fixed-parameter fallback; CVP at distance zero is exact. This
improves the earlier factors (47.186) without using the all-rank height
portfolio below. Exact original minimizer selection still requires the
appropriate nonempty complete list, with zero discarded for SVP.

\subsection{Remove original height before increasing the
multiplier}\label{remove-original-height-before-increasing-the-multiplier}

Fixed-\(C\) theorems alone do not supply a uniform growing clock. For an
integer trial multiplier \(j\), the following reduction makes the
original-height exponent independent of \(j\).

Given \(B\le js_1(P)\), peel a largest canonical block whenever its
slope \(t>4B\). Its through-\(B\) affine list uses only the
fixed-multiple-one algorithm and contains at most one point: two would
differ by length greater than \(2\sqrt B\). An empty complete list ends
the branch. Otherwise lift its unique label, subtract the exact
perpendicular squared cost and continue on the prefix. There are at most
\(r\) peels. Handle zero residual or zero rank directly.

The remaining slopes lie between \(B/j\) and \(4B\). In an ordinary LLL
basis of dimension \(D\le rN\), reduced with parameter \(3/4\), the
Gram-Schmidt squared lengths obey \(d_1\ge B/j\),
\(d_i\ge2^{-(i-1)}d_1\), and \(\prod_i d_i\le(4B)^D\). Each \(d_i/B\) is
consequently between \(2^{-D}/j\) and \(4^D(2^Dj)^{D-1}\). To pass from
these numbers to the full Gram matrix, write
\(G=U^t\operatorname{diag}(d_i)U\). Size reduction bounds the entries
above the unit diagonal of \(U\) by \(1/2\) in absolute value.
Triangular substitution gives \(\|U\|,\|U^{-1}\|\le 2^{2D}\). These
estimates give \[
 H=16(D+1)^2(1+\lceil\log_2(2j)\rceil),\qquad
 2^{-H}I\preceq G/B\preceq2^HI .
 \tag{47.220}
\] Since every power of the mark preserves \(G\), (47.220) also bounds
its matrix entries by \(2^H\). The bound depends only on \(D,j\).

Round \(G/B\) on a dyadic grid of step at most \(2^{-H}/(8D)\),
symmetrically, then average over the marked rotations. This produces an
invariant rational \(G'\) with relative bounds \(7/8\) and \(9/8\).
Translate the target by its nearest integer coordinate vector and retain
that vector exactly. Round the reduced target to \(z'\) with error at
most \(1/8\) in the normalized original norm. Then \[
 q(x-z)\le B\ \Longrightarrow\ \|x_{\rm red}-z'\|_{G'}^2<2,
 \qquad s_1(G')\ge7/(8j),\qquad 2\le3j s_1(G').
 \tag{47.221}
\] The compressed instance has only
\(\operatorname{poly}_r(N,\log(2j))\) bits. Apply Section 19H at
multiplier \(3j\), undo the exact transformations, and filter in the
original metric. Rounding may add points but cannot lose a boundary tie.

All work depending on \(j\), including geometric elimination and its
polynomial exponents, now sees only compressed data. The original
preprocessing uses fixed-rank filtration, LLL and fixed-multiple-one
calls. Enforce the compressed-size bound before every
parameter-dependent call, even on erroneous paths; reject malformed
bases or ranks, excess peeling steps and multiple verified labels in a
supposedly unique quotient. Cap outputs and check reduced-basis
certificates. Consequently one uniform program has clock \[
                 2^{a_{r,j}L^2}(2+\beta)^{p_r},
 \qquad L=\lceil\log_2(2N)\rceil ,
 \tag{47.222}
\] where \(p_r\) is independent of \(j\). The finite parameter searches
themselves are part of that program and its clock.

\subsection{A reported widening cutoff and all-input sublinear
approximation}\label{a-reported-widening-cutoff-and-all-input-sublinear-approximation}

Supply any efficiently computable integer schedule \(1\le w(N)\le L\)
tending to infinity. For each \(1\le j\le w(N)\), give the uniform
program a budget \(F(N)\operatorname{poly}_r(\beta)\), where
\(F(N)=2^{L^2w(N)}\). For standalone exact lists, round \(js_1(P)\) down
to the original target's grade grid and report the searched cap. Finish
all prescribed amplification or discard the attempt. Timeout says
nothing about emptiness. An incorrect completed claim is an error of the
unmodified computation on that same path, even when completion and error
are correlated.

Every fixed \(j\) eventually fits uniformly over all original heights
and centers, because \(w(N)\to\infty\). Thus the largest completed
multiplier has a uniformly diverging worst-case lower bound, with the
declared confidence. This is an input-reported cutoff; it is not an
assertion that \(w(N)\) itself is affordable, nor an explicit rate of
cutoff growth.

The grade-grid convention preserves the exact statement: all original
squared distances lie in the grid, so flooring \(js_1(P)\) changes no
member of its closed ball. Clear the target's constant and linear
coefficients as well as its Gram coefficients. The output record
includes the rational searched endpoint; if a smaller requested cap was
imposed, retain that restriction. A completed parameter search is not by
itself a complete-list result.

For the approximation portfolio, the list calls inside Fourier sampling
use a reversible simulation padded to a common clock over the whole
allowed target range. Retain time, halt, deferred-measurement and
failure registers until reversal; a timed-out decoder path returns a
designated failure symbol. This is an actual output distribution to
which the Fourier error theorem applies. Every fixed affordable \(j\)
has uniformly small pointwise decoder error. No fidelity claim is made
for unaffordable \(j\); its verified original candidates can only
improve the pool. Cap outer tasks as well, so nested calls cost
\(F(N)^{O_r(1)}\operatorname{poly}_r(\beta)\).

This common target range has a written bit bound from the finite Fourier
compiler. Actual quotient labels lie within their specified radius, so
reciprocal Gram bounds control their coordinates; fixed quotient
sections control their lifts. Verified kernel-frame vectors satisfy the
additive bounds above. Recomputing normals from these columns prevents
height accumulation through the \(rN\) frame steps. Size checks and work
caps remain active on failed paths, including discarded circuit
construction. Thus neither an exponentially large coordinate magnitude
nor an unverified intermediate output enters as an uncharged numeric
loop.

Always include the unmodified fixed-\(j=1\) approximation procedure,
using its general factor at small degrees, and retain its verified
candidates. Also retain the original basis and an actual lattice point
as fallback candidates. For CVP choose the cheapest pooled word. For
successive minima use the pooled greedy frame. Every fixed \(J\) is
eventually affordable and supplies factor at most \(K_rN/J\), with
\(K_r\) independent of \(J\) in the simplified range. Hence one
algorithm achieves \[
 \text{CVP and every ordinary successive minimum: }o_r(N)
 \text{ in length},\qquad
 \text{time }2^{O_r(L^2w(N))}\operatorname{poly}_r(\beta).
 \tag{47.223}
\] A summable allocation of list and trial error gives a joint
bounded-error guarantee. Confidence amplification costs polynomially in
\(\log(1/\delta)\); verified Gaussian repetitions leave the width
unchanged. The exponent on the original height remains independent of
every trial multiplier.

There is also a stronger SVP conclusion on high-minimum sources. Put
\(\gamma(P)=\lambda_1(P)^2/s_1(P)\). The first nonzero canonical prefix
already supplies a nonzero frame word of length
\(O_r(N\sqrt{s_1(P)/j})\) when \(j\le N/\log^2(2N)\), giving \[
 \frac{\|v\|}{\lambda_1(P)}
       =O_r\!\left(\frac{N}{\sqrt{j\gamma(P)}}\right).
 \tag{47.224}
\] This does not require the primal exact list to contain a nonzero
word. Uniform eventual affordability of every fixed \(j\) yields, for
each fixed \(b>0\), \[
                  \gamma(P)\ge bN
       \quad\Longrightarrow\quad o_{r,b}(\sqrt N)
       \text{ length approximation for SVP}.
 \tag{47.225}
\]

The exact and approximate conclusions remain distinct. A complete
homogeneous ball containing a nonzero point permits exact SVP minimizer
selection; a nonempty complete affine ball permits exact CVP minimizer
selection; an empty complete ball may leave only the approximation. A
failed or timed-out trial does not certify emptiness. Neither the
reported widening window nor the improved high-minimum factor proves
unrestricted exact recovery. The parameters are analytical and may be
impractically large.

The three stages were developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/GAUSSIAN_SAMPLING_AND_LINEAR_RADIUS_GAIN_FROM_AFFINE_IDEAL_LISTS.md}{Gaussian
sampling from affine ideal lists},
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/QUOTIENT_GAUSSIANS_AND_ALL_SUCCESSIVE_MINIMA_AT_FIXED_CYCLOTOMIC_RANK.md}{Gaussian
lifts on canonical quotients}, and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/HEIGHT_REDUCTION_FOR_CYCLOTOMIC_BALLS_AND_UNIFORM_SUBLINEAR_APPROXIMATION.md}{Height
reduction and uniform sublinear approximation}.

\section{19J. Tensor search with a checkable original-metric
certificate}\label{j.-tensor-search-with-a-checkable-original-metric-certificate}

Chapter 34 answers the representation question for every marked input.
It constructs a section in \(r+1\) cyclotomic tracks and an inverse
taking each section minimizer to an original minimizer. Finding such a
minimizer is a second computation. We give an exact search that can
exploit a dense tensor and a check on the original Gram that can certify
its answer. The search takes its readings directly on the original
lattice and needs no proposed factorization of the unknown word.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/PRIMITIVE_CUBIC_SECTIONS_AND_A_SINGLE_CYCLOTOMIC_EQUATION.md}{Primitive
cubic sections}

Let \(G\) be the original rational Gram in an integral basis, \(D=rn\)
its ordinary dimension and \(\beta\) the original input length. Form
\(D\) independent integral linear readings, the rows of a matrix \(S\),
together with a nonzero lattice incumbent of squared length \(U\). The
fixed-native-rank short-vector procedure on the source and its dual,
with transference, gives such data with \(Q=D^{O_r(1)}\). Verify the
incumbent and the exact inequalities \(U sG^{-1}s^t\le Q^2\) for every
row \(s\). Every word through \(U\) then has integral readings in
\([-Q,Q]\). Alternatively a given square chart can be used after these
checks.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/TIGHT_ORBIT_READINGS.md}{Short
integral readings}

Pad these readings with zeros to a dyadic length \(M<2D\) for \(D>0\).
Blocks of \(f\) readings, where \(f\mid M\) is dyadic, are the power
coefficients of entries in a dyadic cyclotomic field of degree \(f\);
\(f=1\) gives ordinary rational entries. Index the \(M/f=2^t\) entries
by \(t\) bits. Every split of the bits forms a matrix, with entries
indexed by its row bits and column bits. The tensor search uses the
resulting matrices on the injective chart of the original lattice.
Integrality and length at the end of the search are always tested on
that lattice.

\textbf{Rank-two search.} Fix \(f=O(\log(2D))\). If one original
shortest word in an actually acquired chart has matrix rank at most two
across every split, an original shortest word can be found in
\(2^{O_r(\log^2(2n))}\operatorname{poly}(\beta)\). The implicit constant
also depends on the bound on \(f/\log(2D)\). Chart acquisition may be
bounded-error quantum; the subsequent search is deterministic. A promise
on a randomized chart must hold on its returned charts with the claimed
probability. An example with dense entries is
\(Z_b=1+\sum_{j:b_j=1}a_j\). On any split its entries are a row
contribution plus a column contribution.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/OPTIMIZING_ON_ALL_TWO_DIMENSIONAL_FLATTENINGS_OF_AN_ORIGINAL_WORD.md}{All-split
search and proof}

Here is the reason the search fits the budget. Over an algebraic
closure, vanishing of the three-by-three minors on every split puts the
tensor on a line through two products or in a tangent space to the
product variety, with the pure products included. A slot is active when
its two endpoint directions differ or its tangent direction is
transverse to the base. When at least three slots are active, contract
one slot with \((X,Y)\) and put another active slot on each side of a
matrix flattening. A nonzero two-by-two minor is a scalar multiple of
the product of the two linear factors at the contracted slot. At a
tangent the same calculation gives a repeated factor. An annihilator of
one factor leaves a pure product across all remaining slots. Write
\(H_0=\sqrt D\,Q\), an upper bound on the height of the whole array.
Since heights multiply on pure products, the contractions bound the
product of all endpoint heights by \(256H_0^6\) and the product of the
tangent base heights by \(16H_0^3\). The two directions can be conjugate
over one quadratic extension of the entry field. With at most two active
slots one keeps their whole four-dimensional block.
\href{https://arxiv.org/abs/1011.5867}{Geometric classification} ·
\href{https://arxiv.org/abs/1111.7005}{Secants and tangent spaces}

The resulting catalogue of products of linear factors, represented by
quadratics over the entry field in each slot, has a total logarithmic
height budget \(O(\log(2D))\). Enumerating it costs
\(2^{O(f\log(2D))}\operatorname{poly}(D,\beta)\), including false
trials. For a proposed pair take its field span and descend to the entry
field; for a proposed tangent take the entire tangent space, including
all single-slot variations. The inverse image on the original lattice
has ordinary rank at most \(f\max(4,t+1)\). Integer linear algebra
computes its full lattice, and single-exponential exact SVP there stays
within the claimed clock. Each candidate is compared in \(G\). A
separate extension covers genuine CP rank at most any fixed number,
including three, without supplied summands, even when the summands are
defined over an algebraic closure. This extension does not assert a
reader for arbitrary higher border rank.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/A_CLASSICAL_HEIGHT_CATALOGUE_IN_A_SMALL_DYADIC_FIELD.md}{Height
catalogue} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ORIGINAL_SHORTEST_WORDS_FROM_SCORE_TENSORS_OF_ANY_FIXED_RANK_OVER_A_SMALL_SUBFIELD.md}{Fixed
product-count extension}

\textbf{A certificate from the original Gram.} Retain the cheapest
nonzero candidate and the original incumbent, giving a squared grade
\(B\le U\). For a selected three-by-three minor let \(C\) be the at most
\(9f\) integral readings that determine its entries. Enumerate their
integral labels \(y\) in the verified box and filter by exact membership
in \(C\mathbb Z^D\). Delete dependent rows to obtain \(C_0,y_0\). The
least possible squared length of a real lift is \[
   m(y)=y_0^t(C_0G^{-1}C_0^t)^{-1}y_0 . \tag{47.226}
\] This follows by minimizing the original quadratic under the linear
constraints. The consistent rank-zero case has lower bound zero. If
every minor vanishes on all its retained labels with \(m(y)<B\), every
cheaper nonzero original word would have rank at most two on every
split. An original first of strictly smaller grade would therefore have
been found by the completed search. Passing the test certifies that the
returned word is shortest. A failed test can come from a real lift whose
integral lifts all exceed the cap.

After completing the searches on several charts, take their common
cheapest incumbent. The charts can certify it together. A word outside
their union must yield a nonzero minor in each. For each tuple of one
minor per chart, stack its rows in \(C\), optionally adjoining \(s\)
further verified polynomial-size readings, and perform the same joint
projection. If every label below \(B\) makes at least one minor zero,
the union covers every cheaper nonzero original word. The closed test
\(m(y)\le B\) certifies coverage of the tied shell as well. For \(h\)
charts of degrees \(f_i\) the additional work is
\(2^{O((h+s+\sum_i f_i)\log(2D))}\operatorname{poly}(\beta)\). In
particular logarithmically many rational charts fit the strict budget.
The proof supplies examples where two charts cover the shell together
and each misses a shortest word.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/CERTIFYING_TENSOR_SEARCH_FROM_SMALL_PROJECTIONS_OF_THE_ORIGINAL_GRAM.md}{Joint
certificate and closed-shell example}

\textbf{A limitation of small Gram projections.} This certificate can
fail even when the incumbent is already shortest. Put
\(\delta_*=\lambda_1(L^\#)\), in the original physical metric. For a
stack \(C\) of rank \(k\), the projected lattice on
\(V=\operatorname{span}_{\mathbb R}(G^{-1}C^t)\) is discrete because
\(V^{\perp}\) is rational for \(L\). Its dual is \(L^\#\cap V\).
Transference therefore supplies \(k\) independent projected vectors of
length at most \(k/\delta_*\). The integer simplex of total degree \(d\)
is unisolvent for polynomials of that degree. Any nonzero polynomial on
the reading space consequently has an attained label where it is nonzero
and \[
                         m(y)\le d^2k^2/\delta_*^2. \tag{47.227}
\] For \(h\) charts choose a nonzero original minor polynomial in each
and multiply them in their common dyadic coefficient field. The product
has degree \(3h\); no field norm increases that degree. Its witness is
an attained joint label, and Cauchy--Schwarz puts it in the verified
coordinate box whenever its real minimum is below \(U\). Thus the strict
joint test necessarily fails if \[
                         B\delta_*^2>9h^2k^2. \tag{47.228}
\] This holds for Gram-adaptive charts and guards, using the enlarged
actual rank \(k\). A nonzero minor is automatic on an injective chart
when \(D/f>2t+2\): otherwise its field-linear span, of dimension at
least \(D/f\), would lie in the second secant cone, whose dimension is
at most \(2t+2\). On a source isometric to its physical dual, with
squared minimum \(\mu\), condition (47.228) holds at every nonzero
incumbent if \(\mu>3hk\). This limits the stated certificate; it does
not obstruct the tensor search or a method using the actual integral
lift cost.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ATTAINED_PROJECTION_LABELS_AND_THE_LIMIT_OF_SMALL_GRAM_CERTIFICATES.md}{Attained-label
proof}

One affordable strengthening rounds \(m(y)\) upward to the exact
additive grid of quadratic values on its attained affine fiber. Integer
first and second differences acquire this grid in polynomial bit cost.
If the original bilinear lattice is integral unimodular and \(k<D/2\),
its step is always one or two: a larger odd divisor, or a factor four,
would make the primitive kernel modulo a prime a totally isotropic
subspace of dimension greater than \(D/2\). The strengthened test
therefore still fails, on a self-dual source, whenever \[
                         B>9h^2k^2/\mu+2. \tag{47.229}
\] The grid can contain levels not represented by an integral lift. To
keep that distinction exact, choose one integral lift \(z_y\), a kernel
basis \(K_C\), and the real minimizing lift \(x_y^{\rm re}\) from
(47.226). Orthogonality gives \[
 \min_{Cx=y,\ x\in L}q(x)
   =m(y)+\min_{u\in\mathbb Z^{D-k}}
                  q\bigl(K_Cu-(x_y^{\rm re}-z_y)\bigr). \tag{47.230}
\] The second term is an ordinary kernel CVP, with zero excluded
separately for homogeneous search. The largest native subspace in that
kernel is obtained by stacking \(C,CJ,\ldots,CJ^{n-1}\). In unary rank
it is zero for every nonzero ordinary row, although the ordinary kernel
can have dimension \(n-1\). Sections 19H--19I therefore do not
automatically supply this lift oracle. The full audit also prices
aggregation over actual orthogonal glue classes and identifies a
sufficient complete one-row cap oracle; neither its group size nor its
affine solve is assumed affordable.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ACTUAL_PROJECTION_FIBERS_VALUE_GRIDS_AND_NATIVE_AGGREGATION.md}{Exact
fibers, value grids and native aggregation}

\subsection{A shortest-vector tag below the tensor determinant
scale}\label{a-shortest-vector-tag-below-the-tensor-determinant-scale}

There is an input-defined tensor section that contains every first,
including at large normalized minimum. Let \(L\) have ordinary rank
\(N\ge128\), rational metric \(G\), and an integral isometry \(U^2=-I\);
take \(U=J^{n/2}\) for a dyadic module. Put \(k=16N\),
\(g(L)=(\det G)^{1/N}\), and take the \textbf{integral intersection}
\(S_-=L^{\otimes k}\cap\operatorname{Sym}^k(L_{\mathbb R})\cap\ker(U^{\otimes k}+I)\).
If \(x\) is shortest, its tag \(z_x=x^{\otimes k}-(Ux)^{\otimes k}\) has
squared norm \(2\mu^k\), since \(x\perp Ux\). Every such tag lies below
the computable cap \[
        T=2(5N/18)^k(\det G)^{16}<g(S_-).
\] The canonical prefix of \(S_-\) through \(T\) is therefore nonzero
and proper. Its complementary quotient has least squared slope greater
than \(T\), so no through-cap tag can project nontrivially there.

Here is the determinant calculation. In the cubic lattice the primitive
basis of the integral symmetric intersection sums the distinct orderings
of each multiplicity \(\alpha\), \(|\alpha|=k\); its squared length is
\(w_\alpha=k!/\prod_i\alpha_i!\). Put \(D=\binom{N+k-1}{k}\) and
\(J=(\prod_\alpha w_\alpha)^{1/D}\). For a uniform weak composition,
\(a=\alpha_i\) has mean \(c=k/N\) and \(\mathbb E[a(a-1)]\le2c^2\). The
bound \(\log(a!)\le(a+1)\log(a+1)-a\) and Jensen's inequality weighted
by \(a+1\) give \(J^{1/k}\ge k/(2c+1)^{1+1/c}\ge4N/11\). Choose a
Gaussian integer basis of \(L\); \(U\) exchanges each real pair up to
sign. Its \(F=\binom{N/2+k/2-1}{k/2}\) fixed multiplicities have
positive sign. Each remaining pair gives a primitive negative difference
with squared length \(2w_\alpha\). Since \(D\ge F^2\) and
\(w_\alpha\le N^k\), the cubic negative squared determinant scale to the
power \(1/k\) is at least \((4N/11)(4/11)^{1/(F-1)}\ge10N/33\). A
Hermitian change of metric multiplies that scale by \(g(L)^k\):
permutation of the Gaussian axes gives every singular scale the same
determinant exponent. Finally Minkowski's Euclidean ball bound gives
\(\mu/g(L)\le4((N/2)!)^{2/N}/\pi<5N/18\). This proves both cap
inequalities. The sector has rank \((D-F)/2\), exponential in \(N\); an
expanded basis for the sector already exceeds the desired clock. Smaller
ordinary dimensions can be solved by fixed-dimensional SVP.

\textbf{A physical test and its preparation cost.} In degree two the
actual negative section consists of integral symmetric \(A\) with
\(UAU^\mathsf{T}=-A\). Write \(T_A=G^{1/2}AG^{1/2}\) and
\(E=\|T_A\|_{\rm HS}^2\). A rank-two support saturates to a Gaussian
line with basis \(w,Uw\); in that basis \(A\) has entries \(a,b,b,-a\).
Thus \(E=2(a^2+b^2)q(w)^2\). The least rank-two energy is \(2\mu^2\),
and saturating an exact support followed by binary SVP reads its
shortest word.

Higher ranks can be tested without expanding a tensor power. Suppose
\(0<E\le2B^2\), \(\mu\le B\le F_0\mu\). Eigenvalues of \(T_A\) occur in
pairs \(\pm\lambda_i\); put \(p_i=2\lambda_i^2/E\). In rank \(2s\) the
product of the absolute nonzero eigenvalues is at least
\((\mu/(2s))^{2s}\): in a primitive support basis it is the support Gram
determinant times a nonzero integer, and the Hermite bound applies
there. Hence for \(s\ge2\), AM--GM on all but the largest \(p_i\) gives
\(1-\max p_i\ge(F_0N)^{-4}\). On three copies of the normalized
vectorization of this same tensor, project the three left registers to
their exterior cube. The probability is the third elementary symmetric
polynomial of the left spectrum \(p_i/2,p_i/2\). It is zero for rank two
and at least \(1/[16(F_0N)^4]\) in higher rank: if the largest
\(p_i\ge1/2\), use the terms containing both copies; otherwise three
independent spectral samples are distinct with probability at least
\(3/8\). Each test uses six signed permutations. Repetition on disjoint
triples gives exponential suppression for each higher-rank label.
Preparing the copies, or selecting a rank-two plane carrying an original
first, has a separate cost.
\href{https://arxiv.org/abs/1501.05028}{O'Donnell and Wright,
\emph{Quantum spectrum testing}, §6}

On the physical symmetric \(k=16N\) registers one can instead measure
harmonic order using the sum over register pairs of projections onto
\(N^{-1/2}\sum_i|ii\rangle\), in physical orthonormal coordinates. On
radial order \(j\) its eigenvalue is \(2j(k-j+N/2-1)/N\), by tracing one
pair in a radial power times a harmonic polynomial. A uniform
superposition of pairs and the individual pair reflections block-encode
the sum divided by \(\binom{k}{2}\). Adjacent eigenvalues have
inverse-polynomial separation, so phase estimation and uncomputation
resolve the order to error \(\epsilon\) with
\(\operatorname{poly}(N,\log(1/\epsilon))\) gates. For even \(l\) the
pure-power weight in harmonic order \(l\) is at most its dimension times
\(w_0=\prod_{a=0}^{k/2-1}(2a+1)/(N+2a)\), by the sphere moment formula.
Splitting the product into lengths \(N/2,N/2,N,2N,4N\) gives
\(w_0<(33/100)^N\). The top harmonic weight is
\((N-2)_k/[2^k((N-2)/2)_k]\le(2/3)^{15N+2}\), with \((a)_k\) the rising
factorial. There are at most \(3^N\) firsts by reduction modulo \(3L\).
After identifying quarter-turn orbits, distinct normalized tags have
inner product at most \(2^{-k}\) in absolute value, since the absolute
correlations of distinct firsts up to sign are at most \(\mu/2\). Their
Gram is at least \(I/2\). Thus keeping only orders \(l_0<l<k\) loses
exponentially small squared norm uniformly on their span for
\(l_0=o(N/\log N)\). This is a Hilbert-space projection. An integral
representative and a first-bearing input state require separate
constructions.

\textbf{Testing a specified original grade.} At a sufficiently large
even degree \(k'\) one can reflect about the physical span of the tags
of \emph{all} original words of a requested grade \(0<g\le B\), and read
a verified word on acceptance. Use the acquired invertible score frame
\(F\) with \(B\|f_i\|_*^2\le K^2\) for each row. For each four-unit
orbit of ordinary primitive words (content one in the original integral
basis) through \(B\), choose a canonical representative \(w\) with
integral label \(Fw\). At most \(M=(2\lceil K\rceil+1)^N\) labels occur.
Test validity by inverting \(F\), checking the original lattice, grade,
primitive content and orbit convention. Select the label precisely when
\(g/q(w)\) is a positive integer square. This includes nonprimitive
grade-\(g\) words and returns \(\sqrt{g/q(w)}\,w\). Selecting
\(q(w)\le t\) instead gives nested threshold tests.

Given a valid label, synthesize the normalized difference of the two
orthogonal physical axis powers of \(w,Uw\). Conversely, leave one
register untouched and estimate the real one-axis density on the others
by measuring coordinate projectors and pairwise sums of coordinates on
disjoint registers. Their joint law is the equal mixture of the two axis
experiments. On either axis, error \(1/[100(1+\lceil K\rceil)^3]\) in
its unit direction suffices: ratios of its scores to a largest absolute
score round uniquely to rationals of denominator at most
\(\lceil K\rceil\). Invert \(F\), saturate that rational line and
recover the canonical label. Polynomially many registers in
\(N,K,\log(1/\nu)\) give failure at most \(\nu\) by concentration. Defer
the measurements, synthesize the tag, decode, erase its input label and
reverse the decoder. The resulting unitary \(V\) has clean label columns
within \(O(\sqrt\nu)\) of the desired tags. Their simultaneous operator
error is \(O(\sqrt{M\nu})\) by the Frobenius bound; polar normalization
gives the same order of error for their range projector. Taking
\(\nu\ll\epsilon^2/M\), conjugate the digital reflection on selected
labels and clean work by \(V\). The gate cost after frame acquisition is
polynomial in \(N,K,\beta,\log(1/\epsilon)\), with all \(k'\) physical
registers and controlled coordinate preparation included. The operator
error applies to arbitrary inputs there. The degree-\(16N\) containment
alone supplies neither these registers nor their weight on a selected
span.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/AFFINE_PHASE_BRIDGE.md}{Coherent
erasure and its error}

One arithmetic step can increase that weight relative to a particular
source law. Draw from the centered \emph{unpunctured} \(D_{L,s}\) and
replace the word by the canonical nonzero minimum of its coset modulo a
saturated \(U\)-stable lattice \(B_0=L\cap W\),
\(\dim_{\mathbb R}W=2e\). This costs
\(2^{O(e)}\operatorname{poly}(\beta)\) for the affine solve and tie
selection, using nonzero SVP on the zero coset. If the \(m\) signed
firsts occupy \(j\) cosets, pairing \(b,-b\in B_0\) gives a
first-probability multiplier at least \(\max(1,j\rho_s(B_0)/m)\). Here
\(\rho_s\) denotes unnormalized Gaussian mass. Modulo \((1+i)B_0\),
distinct firsts in one class are Gaussian associates or
Hermitian-orthogonal, by dividing their sums and differences with all
four units by \(1+i\). A nonzero coset has at most \((e+1)2^e\) firsts;
the zero coset has at most \(4e(2^e-1)\). Thus \(m/j\le4e(2^e-1)\). If
\(b\) bounds the grades of \(r\) field-independent input vectors, their
rotations supply saturated flags with Gram--Schmidt lengths at most
\(\sqrt b\); take \(W\) from \(e\) rotations of one vector and their
quarter turns. The saturated lattice in \(W\) has covolume at most
\(b^e\). At \(s^2=b\lceil\log_2(1000N)\rceil\), Poisson summation gives
\(\rho_s(B_0)\ge s^{2e}/b^e\). With
\(e=\min(\lfloor\log_2N\rfloor,n/2)\) the relative gain is
superpolynomial at fixed native rank. The residual \(x-w_C\) given
leader \(w_C\) has the positive Gaussian on \(B_0\) centered at
\(-\operatorname{pr}_W w_C\); its controlled inverse erases this
register at the stated width. Finite preparation error can be chosen
small relative to the original first probability, bounded below by
\(e^{-\pi b/s^2}(1+s\sqrt{\operatorname{tr}G^{-1}})^{-N}\) from the
coordinate theta bound. Repetition or amplification still pays the
absolute success probability.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/NATIVE_GAUSSIAN_COSET_SELECTION.md}{Coset
pairing} ·
\href{https://mathoverflow.net/questions/18568/leech-lattice-decomposition}{Gaussian
parity argument} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FIXED_WIDTH_GAUSSIAN_CORRECTION_AND_ELEMENTARY_POSITIVE_POLAR_PREPARATION.md}{Fixed-width
positive Gaussian preparation}

On a dyadic cyclotomic module of fixed native rank \(r\), take
independent centered \(X,Y\sim D_{L,s}\). Let \(J\) be multiplication by
\(\zeta_{2n}\), put \(\Pi=1-J\) and retain \(Z=\Pi^{-1}(X-Y)\) when
\(X,Y\) agree modulo \(\Pi L\). The collision probability is at least
\(2^{-r}\) by Cauchy--Schwarz on the \(2^r\) classes. Write
\(P_{\rm in},P_{\rm out}\) for the first-shell probabilities before and
after this conditioning, including zero in both laws. Completing the
square gives the unnormalized weight of \(z\) as
\(e^{-\pi q(\Pi z)/(2s^2)}\rho_{s/\sqrt2}(L-\Pi z/2)\). Poisson
summation bounds the shifted mass by \(\rho_{s/\sqrt2}(L)\), and
\(q(\Pi z)\ge\mu\) on the first shell. If
\(\sum_{v\in L^\#}e^{-\pi s^2\|v\|^2/2}\le1+\eta\), centered Poisson
summation therefore yields
\(P_{\rm out}/P_{\rm in}\le 2^{r-N/2}(1+\eta)e^{\pi\mu/(2s^2)}\). At
bounded \(\eta,\mu/s^2\) the merge exponentially reduces first-shell
probability. Removing zero costs its actual success probability.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/RAMIFIED_GAUSSIAN_COMBINATION_LIMIT.md}{Ramified
Gaussian combinations}

\textbf{A Gaussian source prepared from the input.} Let \(U^2=-I\) be
the integral quarter-turn isometry, \(\Lambda=L^\#\), \(\alpha=1+U\),
and \(\bar\alpha=1-U\). For a basis of \(\Lambda\) let \(\beta_0^2\) be
its largest squared Gram--Schmidt length. Put
\(a=\lceil\log_2(1000N)\rceil\), \(s_0^2=a\beta_0^2\) and
\(\sigma^2=(2a+2)\beta_0^2\). For an incumbent of grade \(B\) and Gram
\(G\) in an integral basis of \(L\), choose
\(P=2^h>\max(4,4B\operatorname{Tr}(G^{-1}))\). Prepare a positive
Gaussian on \(\Lambda\) with squared width \(P\sigma^2\), compute its
class modulo \(\alpha^h\Lambda\), and invert the Gaussian preparation
for that class. The fiber basis has Gram--Schmidt squares \(P\) times
those of the original dual basis, so the same width works for every
class. The resulting amplitudes are square roots of the class
probabilities. The preparation, inverse and finite Fourier transform
cost polynomial work in \(N,h\), the input bits and the requested log
precision. A character multiplied by \(\bar\alpha^h\) names an original
coset modulo \(\bar\alpha^h L\). Its least squared determinant scale is
at least \(P/\operatorname{Tr}(G^{-1})>4B\). On dyadic cyclotomic
modules of fixed native rank, Section 19H therefore lists its
through-\(B\) words at the stated quasipolynomial cost.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FIXED_WIDTH_GAUSSIAN_CORRECTION_AND_ELEMENTARY_POSITIVE_POLAR_PREPARATION.md}{Fixed-width
positive Gaussian preparation} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SQUARE_LINE_DISCRIMINANT_THETA_VECTORS_AND_COHERENT_POISSON_CONVERSION.md}{Coherent
extraction of square-root class masses}

Let \(\mu\) be the squared minimum and \(m_1\) its multiplicity. After
rescaling, Poisson summation writes the class probabilities as
\((1+u_c)/|\Lambda/\alpha^h\Lambda|\). The nonconstant Fourier
coefficients of \(u\) are nonnegative coset theta masses divided by the
zero-class theta mass. The dual Gram--Schmidt bounds give
\(\sum_{x\in L}\exp(-\pi s_0^2 q(x))\le2\) and \(\mu\ge1/\beta_0^2\).
Hence the sum of nonconstant coefficients is at most
\(r_0=\exp[-\pi(\sigma^2-s_0^2)\mu]\). In the Fourier series of
\(\sqrt{1+u}\), each coefficient differs from that of \(1+u/2\) by at
most \(r_0^2\), by the binomial series. Each first character thus has
amplitude at least \(e^{-\pi\sigma^2\mu}/8\). Distinct firsts give
distinct characters since \(P\mu>4\mu\). Their total probability is at
least \(m_1 e^{-2\pi\sigma^2\mu}/64\). At stage \(i\), budget \(O(2^i)\)
amplified calls per threshold and take the greatest grade through \(B\)
whose lower probability bound, with \(m_1=1\), supports that budget with
constant confidence. After a verified hit, bisect below it with the same
state. On these fixed-rank inputs, summable errors for decisions and
preparations give a bounded-error search with expected list cost times
\(2^{O(1+\sigma^2\mu)}\), up to polynomial bit and confidence factors.
On the integral unimodular family with \(\mu\ge cN\), every dual basis
has \(\beta_0^2\ge\mu\). Parseval and
\(|\sqrt{1+u}-1|\le |u|/(1+\sqrt{1-r_0})\) bound the total
nonzero-character probability by \(r_0^2=\exp[-\Omega(N^2\log N)]\) for
this preparation. Its zero character has no nonzero word through \(B\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/SINGLE_OMITTED_NORM_CLASS.md}{The
high-minimum unimodular family}

\textbf{Reading a supplied integral fiber.} There is a classical
polynomial-time decoder at this same degree for an integral unimodular
\(G\). Let \(Q=G^{-1}\), \(j=(k-2)/2\), and let \(W_j(H)\) put a
negative harmonic quadratic \(H\) into two slots and pair the remaining
slots with \(Q\), summing all choices and pairings. Define \(K\) by
intersecting the \emph{rational image} of \(W_j\) with the integral
tensor lattice. Its Gram multiplier is \(c_2=k!(N/2+2)_j/(2j!)\), by
repeated application of the Laplacian to \(\|y\|^{2j}H(y)\). One must
allow denominators in the quadratic parameter of \(K\).

For clarity, a denominator that works at every input is
\(D_2=17N(16!)^{N/2}\). To see this, take a primitive integral \(H\) and
compute the content of \(W_j(H)\) locally. Over an unramified quadratic
extension, group \(Q\) into hyperbolic planes at odd primes and into
unit lines and hyperbolic planes at two. At two an even unimodular
binary block acquires an isotropic vector by lifting a simple quadratic
root over \(\mathbb F_4\); adjusting its dual partner by half the
partner's even norm gives a hyperbolic pair. At the balanced
multiplicity sixteen per coordinate the full pairing coefficient is, up
to a unit, \(B_0=(15!!)^{s}(16!)^r\) for \(s\) lines and \(r\) planes.
Its derivative in direction \(H\) vanishes by trace zero. Changing two
multiplicities to seventeen and fifteen singles out off-block entries
with factor \(17B_0\) and within-plane diagonal entries with
\(17B_0/2\), up to units. Transferring two copies between lines, or one
pair between blocks, gives the differences of their normalized block
scalars with factors \(17B_0/15\) or \(17B_0/16\). These factors follow
by choosing which two slots receive \(H\) and pairing the remaining
slots. Trace zero is the sum of the normalized scalars weighted by their
block dimensions. Primitivity therefore bounds the content valuation by
\(v_p(17NB_0)\le v_p(D_2)\). This proves \(D_2H'\) integral for every
parameter \(H'\) of \(K\).

One can actually compute \(K\) on this denominator. For each prime power
in \(D_2\), congruence-reduce \(Q\) to unit lines and determinant-unit
pairs. Inside a pair the pairing numbers satisfy
\(M_{u,v}=(u-1)Q_{11}M_{u-2,v}+vQ_{12}M_{u-1,v-1}\), with the analogous
recurrence when \(u=0\) and \(M_{0,0}=1\). For a local multiplicity
\(\alpha\) use coefficients \(\binom{\alpha}{\beta}M_{\alpha-\beta}\) of
the feature variables of degrees \(|\beta|\le2\); \(\beta\) records the
slots reserved for \(H\). Multiply across blocks, truncate above degree
two, and retain module generators of the resulting coefficient rows at
each total multiplicity up to \(k\). These updates are linear, hence
preserve every coefficient test on \(H\) modulo the prime power. The
number of features is \(O(N^2)\); CRT and Hermite normal form give
exactly the parameters with integral image. The factors of \(D_2\) are
found by trial division through \(\max(17,N)\).

Supply a representative \(T_0\) with exact norm and radial quadratic
projection, for example a written sum of tags, whose contractions and
pairings are powers of original inner products. In \(T_0+K\) the low
parameters have fixed component residues in any integral dual frame
after multiplication by \(D_2\). Ordinary LLL on the unimodular dual
gives a basis of squared lengths at most \(\tau^2=2^{N-1}\): the last
squared Gram--Schmidt length is at most one by the integral prefix
determinant, and preceding squared lengths grow by at most two per step.
The dual norm squared of each scaled quadratic reading is at most
\(D_2^2\tau^4/c_2\). At the cap above, \(4TD_2^2\tau^4<c_2\); using
\(k!\ge(k/e)^k\) and \(16!\le16^{16}\), it suffices that
\((6/5)^{16N}>16(17N)^2\tau^4\), which holds for \(N\ge128\). Each
reading is therefore determined by its centered residue. Reject
half-integers, solve for the unique quadratic parameter, then test the
exact difference lattice and the norm, whose high component is
unchanged. This decides every supplied fiber through the cap. For a
first tag its degree-two projection is proportional to
\(xx^\mathsf{T}-(Ux)(Ux)^\mathsf{T}\); binary reduction on its saturated
support returns a first. The clock includes the length and exact
arithmetic costs of the supplied representation.

There is a shorter reader when the high representative is an arithmetic
circuit for a homogeneous polynomial
\(P(y)=a[(x^\mathsf{T}y)^k-((Ux)^\mathsf{T}y)^k]+(y^\mathsf{T}Qy)^2R(y)\),
\(a\ne0\). It applies to rational positive \(G\). At the two roots of
\(Q_{00}+2Q_{0i}t+Q_{ii}t^2\), the gradient at \(e_0+te_i\) belongs to
the complex span of \(x,Ux\). These conjugate points over all \(i>0\)
span the ambient space, so some gradient is nonzero. Its rational field
components give a nonzero vector of the desired plane; adjoining its
\(U\)-image and saturating recovers the plane. Automatic differentiation
in the separate quadratic fields costs polynomial work in the circuit
size, degree and actual evaluation bit heights. For a written bank of
\(s\) quadratic forms \(B_j\), the chain rule puts those components for
\emph{any} polynomial in the bank in
\(\operatorname{span}_{\mathbb Q}\{B_je_0,B_je_i\}\). Solving SVP on its
sum with its \(U\)-image costs \(N2^{O(s)}\operatorname{poly}(\beta)\)
for all these sections, also when none contains a first. This gradient
decoder requires the displayed polynomial identity.

\textbf{From original words to physical tensor states.} In a lattice
\(L_0\) of rank \(d\) containing every original first, take independent
words of lengths at most \(T\), with \(\sqrt\mu\le T\le\Phi\sqrt\mu\)
and \(\Phi=\operatorname{poly}_r(N)\). Scale their orthogonal
Gram--Schmidt vectors to rational multiples of lengths in
\([24,25]\sqrt d\,T\). Round each target independently by nearest plane,
rounding each coefficient up or down with its original mean. For the
error matrix \(E\) and unit \(u,v\), the conditional mean-zero errors in
\(u^{\mathsf T}Ev\) have squared coefficient sum at most \(T^2\) by
orthogonality. The subgaussian tail at \(4\sqrt d\,T\) is at most
\(2e^{-8d}\). Two \(1/4\)-nets of size \(9^d\) then give
\(\|E\|\le8\sqrt d\,T\) with probability above \(0.94\). Retry until the
original column Gram verifies singular values of \(B\) in
\([16,34]\sqrt d\,T\). Rational coins and the certificate take expected
polynomial bit time after frame acquisition. Gaussian-subfield rounding
gives the same order on a quarter-turn-stable \(L_0\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/RELEVANT_AGREEMENT_CLOSURE.md\#a-quantitative-derivation-bound-independent-of-metric-height}{Frame
acquisition} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/TIGHT_ORBIT_READINGS.md\#optional-stochastic-nearest-plane-refinement}{Stochastic
frame rounding}

For \(H\ge1\) integral set \(\Lambda=2HB\mathbb Z^d\),
\(I=[L_0:\Lambda]\). Centering one representative per nonzero Smith
class fixes every first, and reduction modulo \(\Lambda\) erases the
label. The clean uniform source therefore has first probability
\(m_1/(I-1)\) for \(m_1\) first words. Determinants give
\(I/I_{\rm old}\le[68/(7\sqrt d)]^d\) against the previous nearest-plane
frame with least singular value \(3.5dT\), at the same \(H,T,L_0\).

More generally let a clean source and its inverse prepare any finite law
\(p_x\) on nonzero original words. Put \(v_x=x/\|x\|\),
\(z_x=(v_x-iUv_x)/\sqrt2\) in physical coordinates. At \(h\ge2\) a
normalized tag \(\Phi_h(x)\) symmetrizes \(h\) copies of \(z_x\) and
\(h-2\) copies of \(\bar z_x\), then appends two copies of \(\bar z_x\).
The two chiralities are orthogonal. A coherent uniform shuffle prepares
this symmetric component. Its slot pattern can be erased by reading the
orthogonal chiralities, and the first \(2h-2\) registers have negative
quarter-turn eigenvalue. The complete tags have pair inner products
\(|\langle z_x,z_y\rangle|^{2h}\). Append the tag and undo the word
source. On the zero flag its mean has squared norm
\(Z=\operatorname{tr}(M_h^2)\), with
\(M_h=\sum_x p_x|z_x^{\otimes h}\rangle\langle z_x^{\otimes h}|\). Since
\(M_h\) has trace one on a space of dimension
\(D_h=\binom{N/2+h-1}{h}\), \(Z\ge1/D_h\). Fixed-point amplification
prepares the normalized mean to error \(\epsilon\) with
\(O(\sqrt{D_h}\log(2/\epsilon))\) source and inverse calls. At
logarithmic \(h\) this is quasipolynomial. For a unit first \(u\), the
squared overlap with its tag is
\((\mathbb E\|\operatorname{proj}_{\operatorname{span}(u,Uu)}v_x\|^{2h})^2/Z\).
The large-degree word reader above has a separate degree and overlap
requirement.
\href{https://doi.org/10.1103/PhysRevLett.113.210501}{Fixed-point
amplification}

A short full Gaussian dual basis gives a polynomial-side box covering
the firsts. On its Gaussian-primitive words, Möbius inversion and
interval power sums evaluate the polynomial of
\(T=\sum_x p(q(x))x^{\otimes k}\) in
\(N^{O(\deg p)}\operatorname{poly}(N,k,K,\beta)\) work at the required
precision, with box radius \(K\). In physical complex dimension \(d\),
write \(D_j=\binom{d+j-1}{j}\). On the complex unit sphere the second
and fourth moments are \(\|T\|^2/D_k\) and
\(\|\operatorname{Sym}(T\otimes T)\|^2/D_{2k}\). Uniform coordinate
phases of order greater than \(2k\) and Jacobi quadrature on the
successive squared coordinate fractions integrate these moments exactly.
These identities bound the relative second moment of the squared
evaluator by \(C=D_k^2/D_{2k}\le\min(D_k,\binom{2k}{k})\). For nonzero
\(T\), estimate its normalization with \(O(C\log(1/\delta))\) probes,
clip the evaluator and reverse the quadrature isometry in
\(\widetilde O(\sqrt C/\epsilon)\) loading calls at vector error
\(\epsilon\). The same bound on every bank combination lets \(O(Cb^2)\)
probes per confidence group estimate the Gram of \(b\) evaluators to
constant relative accuracy. Whitening gives a density between \(P/(9a)\)
and \(9P/a\) to the chosen accuracy, for span projector \(P\) of rank
\(a>0\). Reference-register tomography estimates the best acceptance of
a supplied bounded original-word reader on this span.
\href{https://dlmf.nist.gov/3.5\#v}{Gaussian quadrature} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/TIGHT_ORBIT_READINGS.md}{Short
integral readings}

Every positive rational Gram \(G\) also admits a product box of
\textbf{distinct original words} covering every word through the
incumbent. After clearing grade denominators, the one-extra-coordinate
reduction has integer kernel generator \(v=(1,w)\) and a unitriangular
integer section \(x\mapsto Ux\). On the section use
\(h(x)=T^2(\|x\|^2-(w\cdot x)^2/\|v\|^2)\). For each rational polynomial
\(p\), exact two-address moments prepare the perpendicular powers and
detect zero. A map with singular values in \([1-\delta,1+\delta]\),
\(\delta\le1/(100k_{\max})\), transfers them to the original metric with
constant joint success. Thus the nonzero tensor
\(\sum_x p(h(x))(G^{1/2}Ux)^{\otimes k}\) can be normalized and
prepared, with its inverse, in polynomial work in the numerical
\(k\le k_{\max},\deg p\), the written bits and \(\log(1/\epsilon)\). For
each integer threshold through the incumbent, \(h\) separates the
original grades on either side by a constant gap. A Chebyshev filter and
signed prefix sums recover a shortest word at degree
\(O(\sqrt{C_0}\log(C_0|\mathcal X|))\), where \(C_0\) bounds the whole
box grade and exceeds the incumbent by at least one. This is a numerical
parameter. At degree \(16N\) the unmodified box on a cubic input can
give all shortest-word planes together weight at most \(2^{2-16N}\). A
newly aligned transfer folds \(d=\lfloor(N-1)/3\rfloor\) long orthogonal
coordinates in expected polynomial bit setup. Independent
nearest-integer corrections retain every nonzero capped word and remove
the entire tail alphabet. Uniform shortest-word probability gains its
exact size relative to that transfer's own full box. One-coordinate
floor moments prepare the folded physical tensor at the same degree and
precision cost. With an isometric dyadic marking, reserving \(t\ge r\)
rational dimensions before choosing the tail retains at least
\(\eta/(2-\eta)\) of every capped word's rotations at tail budget
\((1-\eta/2)B\), where \(\eta=t/(4N)\). On integral unimodular inputs
the tail can still have rank \(\max(0,\lfloor(N-t-2)/2\rfloor)\). For
product geometric weights on this aligned chart, two raw moment counters
and unary floor sums price the original squared length after the
correction. A certified mean below an integer threshold yields a shorter
original word by prefix bisection. For successive corrections, exact
moments pay for the attained period table. A digital trial can instead
sample the degree-\(h\) bank's leverage weights and evaluate the
corrections on the sampled word. It finds a verified improvement in
expected \(O((h+1)/\eta)\) trials when some polynomial-square law in
that bank succeeds with probability \(\eta\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/DIAGONAL_LOW_RANK_MINIMIZATION.md}{Physical
preparation and the grade gap} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/GRID_IMAGE_AND_MOMENT_CONTRACTION.md}{Grid
moment contraction}

The centered Smith-class source supports a sampled low-degree
optimization that returns an original word. On the real symmetric
degree-\(h\) space of \(L_0\) put \(t_x=v_x^{\otimes h}\),
\(M=\mathbb E\,t_xt_x^*\). For \(1\le h\le H\), \[
 M\succeq \gamma_h I,\qquad \gamma_h=\frac{(h!)^2}{2(6Hd)^{2h}}.
\] Indeed a unit symmetric tensor has an entry of magnitude at least
\((16\sqrt d\,T)^h/d^{h/2}\) on the columns of \(B\). Its \(h\)-fold
finite difference is \(h!\) times this entry. Column translations
permute the Smith classes and wrap with probability at most \(h/(2H)\),
including repeated directions. Cauchy--Schwarz on the \(2^h\) vertices
and the source radius \(R=34HdT\) give the stated floor. Zero
contributes nothing before normalization.

For each sampled word let \(D(x)\) be a verified nonzero original word
of no greater grade, for instance a shortest word on its saturated
Gaussian line. Put \(C_D=\mathbb E[q(D(x))t_xt_x^*]\) and
\(\ell=T^2/\Phi^2\). Bounded sample entries estimate \(M\) and
\(C_D/R^2\) in operator norm to \(O(\epsilon\ell\gamma_h/R^2)\).
Generalized eigenvalue minimization then estimates the least Rayleigh
quotient \(\lambda_D\) to \(O(\epsilon\ell)\). For its computed unit
vector \(a\), accept fresh samples with probability \(|a^*t_x|^2\). The
acceptance is at least \(\gamma_h\), and the conditional mean grade
gives a verified word of grade \(\le\lambda_D+2\epsilon\ell\) with
bounded error by choosing the estimation constants and repeating
\(O(R^2/(\epsilon\ell\gamma_h))\) trials. For \(H=O(\log N)\) and
inverse-quasipolynomial \(\epsilon\), sample counts, matrix dimension
and original plane solves fit quasipolynomial time after frame setup. A
shortest word follows when this upper bound lies below the next original
grade. For \(d\asymp N\) the small feature space can still give an
exponentially small first probability: for any unit program, an event of
uniform mass \(p\) has conditional mass at most \(p/\gamma_h\), while
\(I\ge(32H\sqrt d)^d\) and \(m_1\le3^d\). This last estimate concerns
the literal first-word event in this source.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/PHYSICAL_POLYNOMIAL_RITZ_SEARCH.md}{Polynomial
Rayleigh search on original words}

The same period permits arithmetic conditioning before minimum-finding.
For each supplied bank, let \(P\) collect orthogonal projections after
original isometries onto correction lattices' spans, and \(V\) be the
product of their closed Voronoi cells. Cache an inverse image of one
shortest word of each correction lattice. Unless a cached word is first,
every first \(f\) satisfies \(Pf\in V\) by comparison with its nonzero
translates. Starting at \(K=L_0\), replace \(K\) by
\((K\cap P^{-1}\operatorname{span}_{\mathbb Z}(PK\cap V))+\Lambda\).
Each strict change at least halves \([K:\Lambda]\). Restart the bank
scan after each change. For a bank of image and correction ranks at most
\(k\), its test costs \((k+1)^{O(k+1)}\) times polynomial input size, in
at most \(1+\lfloor\log_2 I\rfloor\) scans. Smith form prepares the
final nonzero classes directly. Comparing their original minimum with
the cache takes \(O(\sqrt{[K:\Lambda]})\) minimum-finding queries at
constant confidence, including the cache alone when \(K=\Lambda\). The
covariance floor above applies to the unconditioned source.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ACQUIRING_THE_SUBGROUP_OF_JOINT_VORONOI_PROJECTIONS_OF_SHORTEST_WORDS.md}{Joint
Voronoi subgroups} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ITERATED_LOW_RANK_READING_HULLS_AT_BINARY_HEIGHT.md}{Iterating
integer reading hulls}

\section{19K. Connected supports, acquired banks and an original-grade
cutoff}\label{k.-connected-supports-acquired-banks-and-an-original-grade-cutoff}

A different original-word search uses the connected parts of a shortest
word in a sparse comparison metric. Its arithmetic data can be acquired
before the word is known. The resulting budget test selects one cutoff
and makes one final section search, returning either the exact original
minimum and all ties or an empty nonzero ball through that cutoff. A
small affordable budget is still a measured condition on the source.

Let the original lattice have a written finite-index packet envelope
\(L\subset P=\bigoplus_{i<N}P_i\), with quotient \(H=P/L\), map
\(\phi:P\to H\), and packet ordinary ranks at most \(f\). Here \(N\)
counts packets. Let \(q\) be the original squared form and acquire a
positive rational comparison form \(g\), positive rational packet forms
\(h_i\), and rational constants satisfying \[
 g\preceq q\preceq\kappa g,\qquad
 g(x)\ge\lambda\sum_i h_i(x_i),\qquad
 h_i(y)\ge m_0>0\quad(0\ne y\in P_i),\qquad
 \eta=\lambda m_0>0,\quad\kappa\ge1. \tag{47.231}
\] All comparisons and packet lower bounds must be verified and their
acquisition priced. Join two packets when their cross block in \(g\) is
nonzero, and let \(\Delta\) be the graph's maximum degree. The original
form \(q\) may be dense. A verified nonzero incumbent supplies
\(U\ge\mu=\min_{0\ne x\in L}q(x)>0\).

Fix written integer search budgets \(0\le s_0\le N\) and \(c_0\ge0\).
Enumerate every connected candidate support \(S\) of size at most
\(s_0\). Write \(P^T\) for the packets supported on \(T\), and \(N[S]\)
for the closed graph neighborhood. Integer normal forms and exact
ordinary CVP acquire \[
 \begin{aligned}
 M_S&=\{z\in P^S:\phi(z)\in\phi(P^{[N]\setminus N[S]})\},\\
 A_S(t)&=\langle\phi(z):z\in M_S,\ g(z)\le t\rangle,
                         \qquad 0\le t\le U .
 \end{aligned} \tag{47.232}
\] These are actual source groups. One closest-to-zero representative of
each coset modulo \(2M_S\) supplies all their jump grades at once. For a
vector \(y\) and a different chosen representative \(z\) in its parity
class, strict convexity makes \(g((y+z)/2)<g(y)\); induction using
\(y=2((y+z)/2)-z\) proves the generation assertion. Preprocessing is
performed once per candidate support, including every false candidate.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/CONNECTED_SUPPORT_COMPONENTS_OF_AN_ORIGINAL_SHORTEST_WORD.md}{Connected-support
theorem}

\textbf{Why bank orders bound the number of components.} Suppose the
active groups contain every component syndrome of an original first.
Partition their supports into banks whose generated subgroups \(H_B\)
have internal direct sum. The first's connected components are disjoint
and \(g\)-orthogonal; every component on \(S\) belongs to \(M_S\).
Within a bank their syndromes sum to zero. Put
\(m_B=1+\lfloor\log_2|H_B|\rfloor\). If an occupied bank has at most
\(m_B\) components, their whole sum is an original nonzero word.
Otherwise two subsets of its \(m_B\) cheapest components have equal
syndromes. Their signed difference is an original nonzero word. If that
bank contains \(c_B\) components of total surrogate cost \(T_B\), either
construction has surrogate cost at most \(m_BT_B/c_B\). Original
minimality and (47.231) therefore give \[
 c_B\le\frac{\kappa m_BT_B}{\mu},\qquad
 c=\sum_Bc_B\le
       \left\lfloor\kappa\max_B
                    (1+\lfloor\log_2|H_B|\rfloor)\right\rfloor .
                                                        \tag{47.233}
\] The last step uses \(\sum_BT_B=g(x)\le\mu\). This protects firsts; it
does not bound the components of every word in a larger ball.

The bank partition need not be supplied. List generators of the active
groups, retaining each generator's support label, and compute the
canonical column HNF of their full relation lattice. Join coordinates
appearing together in an HNF column, and join all generators belonging
to one prescribed group. Graph components give the unique finest
admissible bank partition; zero groups remain singleton banks. Indeed a
coordinate split is independent exactly when every relation splits
across it, which is equivalent to zero cross entries in the canonical
HNF. The mandatory edges impose the unsplittable-group constraint. Every
other admissible partition coarsens this one, so its maximum bank order
cannot be smaller. This costs polynomial time in the complete written
group data, with no group-element enumeration or integer factorization.
It applies the earlier
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/CENTERED_CLASS_COMPONENTS_FOR_A_PRESCRIBED_PROFILE.md}{relation-HNF
decomposition} to grouped generators.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/FINEST_DIRECT_SUM_BANKS_FOR_CONNECTED_SUPPORT_SEARCH.md}{Finest-bank
proof}

\textbf{Acquire the largest affordable original grade.} Clear both
rational forms in a basis of \(P\) to obtain
\(q(P),g(P)\subset\delta\mathbb Z\), with \(\delta>0\). At
\(t=k\delta\le U\), set \[
 \begin{aligned}
 s(t)&=\min\{N,\lfloor t/\eta\rfloor\},\\
 M(t)&=\max_{B\text{ in the finest active partition}}
                    \left|\sum_{S\in B}A_S(t)\right|,\\
 c(t)&=\min\{s(t),\lfloor\kappa(1+\lfloor\log_2M(t)\rfloor)\rfloor\},\\
 \mathcal P(t)&:\quad s(t)\le s_0\ \text{and}\ c(t)\le c_0.
 \end{aligned} \tag{47.234}
\] The active supports have size at most \(s(t)\). Reject \(s(t)>s_0\)
before forming them; do not truncate an unsupported allowance to
\(s_0\). If \(s(t)=0\), set \(c(t)=0\) and accept. Otherwise zero groups
have order one, so the maximum is defined.

This predicate is downward closed. Restrict a larger-grade direct
partition to the smaller active family and smaller through-grade groups.
It stays direct and each bank order decreases. The finest smaller
partition can only improve its maximum order, so \(M(t)\), and hence
\(c(t)\), are nondecreasing. Exact integer bisection on
\(0\le k\le\lfloor U/\delta\rfloor\) finds the largest passing \(t_*\)
in logarithmically many queries. These use stored jump grades and HNF
only. The graph, candidate lattices and preprocessing remain fixed;
there is no SVP or CVP inside the bisection.

At \(t_*\), enumerate unions of at most \(c(t_*)\) connected sets of
total size at most \(s(t_*)\). For each union \(T\), compute the actual
saturated section \(L\cap\operatorname{span}_{\mathbb Q}P^T\), skip rank
zero, and solve nonzero SVP in the original \(q\). Let \(b\) be the
least returned squared length, or infinity. Then \[
 b\le t_*\ \Longleftrightarrow\ \mu\le t_*;
 \qquad b\le t_*\ \Longrightarrow\ b=\mu.                 \tag{47.235}
\] If \(\mu\le t_*\), every first has support at most \(s(t_*)\), its
component syndromes lie in the active groups, and (47.233) bounds its
component count. Its entire support is searched. Thus a positive outcome
gives the global minimum; modulo-three section CVPs list every tie,
followed by original-coordinate restoration and deduplication. Otherwise
the nonzero original ball \(q\le t_*\) is empty. A returned word above
\(t_*\) is only a possible incumbent improvement, not a minimum
certificate. In particular \(t_*=0\) is handled directly. If the budget
test passes at the unknown original grade \(\mu\), this one final search
necessarily succeeds, without supplying \(\mu\) to the algorithm.

The complete preprocessing and final search cost, with a fixed exponent
on the original input length \(\beta\), is \[
 2^{O((1+c_0)\log(2N)+s_0\log(2+\Delta)+fs_0)}
                     \operatorname{poly}(\beta),            \tag{47.236}
\] in addition to the separately priced chart, comparison, packet bounds
and incumbent. Polynomial HNF and bisection costs are absorbed; all
false supports and sections are included. Preprocessing still pays
\(s_0\), even when the final allowance is smaller. Explicit tie output
pays its output size. These operations are deterministic on correct
written inputs; bounded-error upstream acquisitions retain their
complete-output confidence and amplification costs.

The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ACQUIRING_DIGIT_TREES_FROM_SMALL_PROJECTIONS_OF_THE_ORIGINAL_GRAM.md}{largest-passing-grade
architecture} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/INTEGRAL_MASKS_CERTIFYING_SPARSE_FIRST_WORDS.md}{first-only
section terminal} are prior. The addition is the monotone budget built
from once-acquired component groups and their finest banks. It removes a
guessed partition and favorable cutoff, not the need for a useful packet
chart, sparse comparison or affordable support and component bounds. It
is a homogeneous search, with no new affine-CVP or universal
practical-recovery claim.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SELF_CERTIFYING_PARAMETRIC_BANK_CUTOFFS_FOR_ORIGINAL_SHORTEST_WORDS.md}{Parametric
proof and cost ledger}

\section{19L. Exact compatibility across physical
sections}\label{l.-exact-compatibility-across-physical-sections}

\subsection{Choosing coefficient blocks and solving in the physical
metric}\label{choosing-coefficient-blocks-and-solving-in-the-physical-metric}

There are two indices one can compute before searching a proposed
section. In a field frame, expand the original lattice over a lower
dyadic field \(F\). The mark cycles its coefficient blocks, so they all
project to the same module \(P\). The index of the original lattice in
their product \(P O_K\) counts the missing residue classes. Over
\textbf{all} field frames at fixed native rank, its minimum is the least
norm of an integral ideal representing the Steinitz class of the input
modulo classes extended from \(F\). A bounded-error quantum test finds
an attaining frame through numerical index \(X\) in
\(X^{O_r(1)}\operatorname{poly}(\beta)\) time. The transported Gram can
still couple the blocks. For dyadic degree \(n\ge4\), take \(O_K\) with
weight \(\lvert t+\zeta\rvert^2\), for even \(t\ge2\). The least
coefficient index is one. Requiring the two half-field arms to be
orthogonal raises the least index to exactly \(t^n+1\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/LEAST_RELATIVE_GLUE_IN_ALL_FRAMES_AND_EXACT_SEARCH_ON_BALANCED_SPLITS.md}{All
fixed native ranks} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/LEAST_HALF_FIELD_COEFFICIENT_GLUE_UNDER_A_NATIVE_SCALAR_CHANGE.md}{Unary
orthogonality example}

For a physical orthogonal split into two lower-field spaces
\(W,W^{\perp}\), the relevant index is
\(j=[L:(L\cap W)\perp(L\cap W^{\perp})]\). In each of its \(j\) cosets,
subtract an attained representative and project the target. The two
lower closest-vector problems are now independent in the original
metric. An input algorithm searches for a balanced tree of such splits
and charges the \textbf{product of the actual indices along each path}.
If every path has product at most \(Y\) and ends at field degree at most
\(d_0\), it returns an exact closest or shortest word in
\(Y^{O_r(1)}2^{O_r(\log^2(2n)+d_0)}\operatorname{poly}(\beta)\) time,
with bounded error. The algorithm also tests the availability of such a
tree. An integral unimodular source of squared minimum \(\mu\) can force
a path product of at least \(2^{\mu/4}\) before its ordinary dimension
falls to \(\mu/2\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/LEAST_RELATIVE_GLUE_IN_ALL_FRAMES_AND_EXACT_SEARCH_ON_BALANCED_SPLITS.md}{Balanced
tree search and its original-word decoder}

On canonical self-dual unary ideals of squared minimum \(\mu\ge cn\) in
the large relative classes, a single half-field projection admits at
least \(n^{n/16-o(n)}\) common nonzero integer readings that pass every
one of \(\exp(O(\log^2 n))\) positive semidefinite price tests at
\(\mu\), when each price has rotation-averaged pullback bounded by the
original form. At most \(3^n\) readings can come from original words
through \(\mu\). Two independent multiplier readings in affine flats of
dimension \(t\) locate the same word in an original section of rank at
most \(2t+1\). For a polynomial-size multiplier bank, infeasible
diagonal price tests can learn a passing union of \(k\) unknown flats in
quasipolynomial time when \(k(t+1)=O(\log n)\). Each failed test
supplies at most \(n/2+1\) tuples to branch on. On the high-minimum
inputs above, at least \(2^{n/2}-k2^t-1\) nonzero Boolean labels outside
the flats still pass every such diagonal price at the minimum.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ORTHOGONAL_LINE_LABEL_RANK.md}{Line
covolumes and simultaneous projected prices}

\subsection{When different residue classes have the same physical
cost}\label{when-different-residue-classes-have-the-same-physical-cost}

In a written rational orthogonal split, integer normal forms acquire the
projected arm lattices \(P_i\), their pure direction lattices \(D_i\),
and the two maps \(P_i/D_i\simeq H\) to the common label group. Each
compatible label specifies one coset in each arm. The sum of its two
closest-vector costs is the exact cost in the original lattice at that
label. Suppose \(H\) has a verified basis of \(N\) binary coordinates.
Smith form lifts that common basis to active integral basis vectors on
each arm. Test signed pair exchanges against the actual projected
lattice, pure direction lattice, Gram matrix and target, retaining only
verified cost-preserving affine maps with the required label action. A
passing exchange can change the two exchanged label bits by a common
offset. Along a forest of passing exchanges, aligning these offsets
makes each exchange a plain transposition. The cost on that arm then
depends only on the count of ones in each connected block. The two arms
may group the coordinates differently. For a block partition \(\Pi_i\)
let \(K_i=\prod_{A\in\Pi_i}(|A|+1)\). One actual lower closest-vector
computation in \(D_i\) for each histogram fills its table of costs.

To match two table entries, make one vertex for each block and prescribe
its degree to be the required count. A coordinate whose two fixed
offsets agree contributes an optional edge between its two blocks. When
the offsets differ, give the coordinate its own vertex of degree one,
linked to both blocks. A subgraph with the prescribed degrees recovers
one common binary label. Reduction to general perfect matching therefore
solves each of the \(K_1K_2\) compatibility tests in polynomial time.
Transport the minimizing arm words independently to the selected label
and join them in the original lattice. One exact closest word costs
\(K_1+K_2\) lower closest-vector calls and
\(K_1K_2\operatorname{poly}(\beta)\) additional bit operations,
including unsuccessful tests and the verified symmetry acquisition. The
lower calls retain their actual metrics, dimensions and target heights.

For homogeneous shortest-vector search, use zero offsets and omit the
all-zero histogram pair from the ordinary minimum. Its nonzero
alternative has price \(\min(\mu(D_1),\mu(D_2))\), ignoring zero-rank
arms and taking zero on the other arm; this adds at most two pure-arm
shortest-vector calls. Every other compatible label forces a nonzero
original word. All ties can also be listed by conditional matching and
complete lower-fiber lists, with their output multiplicity charged
separately. For example, with \(x\equiv y\bmod 2\) on two cyclotomic
tracks, crossing partitions into \(k\asymp\log n\) rows and columns take
\(\exp(O(\log^2 n))\) tests, even in a presentation where the common
arm-preserving permutations have \(\exp(\Theta(\log^3 n))\) label
orbits.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/MATCHING_CROSSING_BINARY_HISTOGRAMS_ON_ORIGINAL_AFFINE_FIBERS.md}{Binary
histogram matching}

Even the full affine symmetry group of the total cost can leave
exponentially many distinct classes at the optimum. In dyadic degree
\(n\ge8\), put \(c=2n+1+\zeta-\zeta^{-1}\) and take the ideal \(cO_K\)
with squared weight \(1/(c\bar c)\). Division by \(c\) gives the
coefficient cube. At the center with every normalized coordinate equal
to \(1/2\), all \(2^n\) binary words are closest. They give distinct
labels on the orthogonal half-field split. The symmetries of the total
cost that are affine on its finite label group leave at least
\(2^n/(8n^2)\) orbits among these labels. Indeed the period lattice
separates the short basis steps enough that their costs and second
differences lift any such symmetry to a physical isometry preserving the
period. Its shortest axes have two disjoint cycles as their graph of
nonzero pairings, which bounds its linear isometry group by \(8n^2\).
Rounding in the normalized cube still returns one closest word in
polynomial time. This example specifies the limit of listing orbits in a
particular split.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/EXPONENTIALLY_MANY_CLOSEST_LABEL_ORBITS_FOR_THE_TOTAL_GLUE_PRICE.md}{A
complete calculation of the closest-label orbits}

For homogeneous search a different test uses only integral differences.
Over \(\mathbb Q\) or a dyadic CM field \(F\) of degree \(f\), acquire a
finite bank of nonzero field-rank-one maps \(D_e\) and verify that each
sends the original lattice into itself. At any first \(x\), either
\(D_ex=0\) or \(q(D_ex)\ge q(x)\). Let the kernel-defining functionals
span dimension \(k\) over \(F\), and let their common kernel have
ordinary dimension \(d_0\). Determinant identities supply a distribution
on bases of those functionals with rational inclusion probabilities
\(p_e\). If a written integer \(b\ge0\) satisfies
\(\sum_e p_eD_e^{t}GD_e\preceq bG\), every first has at most \(b\)
nonzero differences in some basis. Exact conditional expectations and
rational convex combinations acquire a common polynomial-size family of
bases with these marginals, without enumerating all bases.

On a passing test, set \(j=\min(b,k)\). From each retained basis delete
every \(j\)-element choice of functionals, intersect the remaining
kernels with the original lattice by integer normal forms, and solve
exact shortest-vector problems in the nonzero-rank sections. Their
ordinary dimension is \(d_0+fj\). Every original first lies in one of
these sections. The deterministic cost is
\(\binom{k}{j}2^{O(d_0+fj)}\operatorname{poly}(\text{written bits})\),
including failed sections and the finite family, after charging
acquisition of the chart and maps. Complete ties use the same section
method with their output costs retained. The accompanying proof also
bounds the spectral budget below in terms of the original primal and
dual minima. Thus the test supplies exact original search when the
measured section count and dimensions are affordable; it does not supply
affordable maps or sections on every original Gram.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SHORTEST_WORDS_FROM_BASES_OF_INTEGRAL_DIFFERENCE_MAPS.md}{Shortest
words from integral differences}

\subsection{Smith-width certificates with six
states}\label{smith-width-certificates-with-six-states}

Let \(P_i:L\to A_i=P_i(L)\), \(1\le i\le m\), be written block maps,
with positive forms \(h_i\), targets \(t_i=P_i z\), and additive residue
maps \(\phi_i\) whose sum is the actual matrix reading. Include all
cyclic-wrap twists. Over the dyadic chain ring \(O_F/(\pi^a)\), with
\([F:\mathbb Q]=f\), certify a Smith-width bound \(w_i\) for
\textbf{every} element of \(\phi_i(A_i)\) and a nonnegative
nonzero-image cost \(h_i(y-t_i)\ge E_i\) whenever \(\phi_i(y)\ne0\).
Verify the original metric comparison
\(\sum_i\lambda_i h_i(P_i x-t_i)\le q(x-z)\) with nonnegative weights.

Width greater than \(k\) requires active blocks with total width credits
at least \(K=k+1\). Minimize their summed costs \(\lambda_iE_i\),
capping accumulated credits at \(K\). The resulting lower bound \(R_K\)
is computed on \(K+1\) states in \(O(m(K+1))\) rational operations. Over
a written bounded admissible weight polytope, shortest-path potentials
give an exact rational LP. The strict inequality \(R_K>B\) certifies
width at most \(k\) throughout the closed original cap; equality does
not suffice. Ignoring additional source gluing only weakens this
sufficient certificate. See
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SMITH_WIDTH_CERTIFICATES_WITHOUT_ENUMERATING_RESIDUE_TABLES.md}{the
Smith-width proof}.

For \(O_F\)-linear maps on unary fractional-ideal blocks, local
generation and Smith arithmetic acquire the entire-image width. At an
affine target, a kernel \(\pi^{b_i}A_i\) permits acquisition of \(E_i\)
by \(b_i\) ordinary rank-\(f\) CVPs, costing
\(b_i2^{O(f)}\operatorname{poly}(\mathrm{bits})\). These calls remain
charged.

In the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/FINITE_SMITH_WIDTH_AND_NATIVE_PROJECTED_BALLS.md\#a-separation-on-the-same-input-reading-and-first-shell}{same-input
example}, \(w_i\le4\), \(E_i=E\), and \(\lambda_i=7/8\). Width five
requires two active blocks, costing \(7E/4>E\). For \(k=4\) the graph
has six states, compared with \(2^{50}\) syndrome states in the
specified earlier recurrence. This is an exact certificate-cost
comparison, not a benchmark. Recovering words and all ties still
requires the separately paid original terminal; precision two alone does
not meet the complete original ideal-ball radius gate.

\section{19M. Logarithmic-radius lists from hidden integral
embeddings}\label{m.-logarithmic-radius-lists-from-hidden-integral-embeddings}

\subsection{Recovering useful readings without their original
chart}\label{recovering-useful-readings-without-their-original-chart}

A sufficiently dense integral embedding gives a logarithmic normalized
radius for complete affine search. Write \(d=rn\), \(g=(\det G)^{1/d}\),
and fix \(r,C,b\). Suppose there exists a full-column-rank integer
matrix \(A\) on the original lattice such that \(a A^tA\preceq G\) and
\(g\le C a\) for some \(a>0\). The number of rows can exceed \(d\), and
the embedding may change the action of the cyclotomic mark. From \(G,J\)
and the original integral basis, the algorithm lists \textbf{all} words
through squared cap \(B\le b\,g\lceil\log_2(2n)\rceil\) at any rational
center in bounded-error
\(2^{O_{r,C,b}(\log^2(2n))}\operatorname{poly}_r(\beta)\) time. The
algorithm uses neither \(a\) nor \(A\).

Choose any \(d\) independent rows of \(A\) in the proof. Each is an
original dual vector of squared length at most \(1/a\). The least
canonical term of the dual has dimension \(s\ge n\) because its rational
span is stable under the mark. Its covolume is the covolume of the
complementary original lattice section divided by the covolume of the
original lattice. The section's squared covolume is at least \(a^{d-s}\)
by the nonzero integral minors of \(A\) on a section basis. Thus
\(s_1(L^\vee)\ge a^{-1}(a/g)^{d/s}\). A single complete dual ball at a
rational radius squared between \(C/g\) and \(2C/g\) contains the hidden
rows and lies within a fixed multiple of the least dual slope.

For an arbitrary residual \(v=x-z\), sum each hidden row's squared
readings over its \(n\) rotations. The total over the \(d\) rows is at
most \(nq(v)/a\). Sorted by cost, their \(j\)-th greedy choice
independent over \(K\) occurs by position \(n(j-1)+1\). Hence some \(r\)
rows have independent orbits with combined squared cost at most
\(q(v)/a\). Try every \(K\)-independent \(r\)-tuple from the acquired
dual ball. Round its rotated readings of \(z\) to integers. For the
tuple covering \(x\), the integer displacement from those rounded
readings has \(\ell_1\) norm at most \(4B/a\). Enumerating signed
coordinate steps up to the computed allowance, inverting the full score
matrix, and checking membership and cost in \(G\) recovers every
occupant. Different occupants can use different tuples.

There is also a certificate that can be checked on the returned rows.
For each retained square score matrix \(P\), form the integer matrix
\(P^tP\). Seek rational weights \(p_P\ge0\) of sum one and a rational
\(T\) with \[
                   \sum_P p_P P^tP\preceq T G.
\] For the hidden-embedding class, the greedy proof works for any
positive semidefinite test matrix \(X\) normalized by
\(\operatorname{tr}(GX)=1\). The total hidden-row cost, now measured by
trace against \(X\), is at most \(n/a\). Hence some tuple has
\(\operatorname{tr}(P^tP X)\le1/a\). Finite-dimensional minimax gives a
mixture at price \(1/a\). With \(R_0\) the rational squared dual radius
used above, the price \((1+\epsilon)R_0\) allows a rational certificate
at any fixed \(\epsilon>0\). For completeness, one may find the weights
by rational semidefinite separation on the simplex. Mixing a feasible
point at \(R_0\) with a sufficiently small positive uniform weight gives
a relative interior ball at the larger price. Its log inverse radius is
polynomial in the written matrices and \(\log(2+1/\epsilon)\), by
bounding each \(P^tP\) against a rational multiple of \(G\). A singleton
menu needs just the matrix comparison.

Once the weights and matrix inequality pass exact rational checks, the
same list computation works for every center and cap on that input. Each
residual \(v\) has at least one tuple with \(\|Pv\|^2\le Tq(v)\), and
the original score enumeration uses at most
\((2d+1)^{\lfloor4TB\rfloor}\) score trials per tuple, with polynomial
written-bit work per trial. This certificate can be accepted on a
partial dual list. The cost of discovering the rows and the squared
budget \(TB\) still determine the running time.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/COMPATIBLE_BLOCK_SHAPES_AND_COMPLETE_AFFINE_LABEL_READOUT.md}{Complete
affine readout from a verified menu}

Consecutive Fourier checks at a single polynomial-size split prime give
examples with \(\mu/g=\Theta(\log n)\). A window of \(k\) consecutive
zero readings excludes nonzero coefficient support of size at most \(k\)
modulo the prime by a Vandermonde determinant. Conversely, more sparse
binary words than possible check values force a nonzero difference of
squared cost \(O(k)\) when \(k\asymp\log n\). The input algorithm works
in an arbitrary supplied basis and needs no locations of these checks. A
general presentation as an integral section can have arbitrarily large
determinant scale relative to its lower metric bound. The theorem
requires a fixed upper bound on that ratio. In particular each nonzero
row already implies \(g\,\mu(L^\vee)\le C\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/HIDDEN_ORDINARY_CUBE_ENVELOPES_AND_LOGARITHMIC_AFFINE_BALLS.md}{Hidden
ordinary embeddings and growing affine balls}

The logarithmic radius is sharp for a uniform guarantee that explicitly
lists all occupants. Already the ordinary cube contains \(\binom{n}{j}\)
binary vectors of weight \(j\). Taking
\(j=\min(\lfloor B\rfloor,\lfloor\sqrt n\rfloor)\) gives
\(2^{\omega(\log^2 n)}\) outputs when \(B/\log n\) tends to infinity.
Finding one shortest word has a different output requirement.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/A_UNIFORM_GROWING_AFFINE_IDEAL_RADIUS_IN_QUASIPOLYNOMIAL_TIME.md}{Earlier
output-size bound}

An extension permits competing field-valued readings with distinct
metrics on their actual image lattices. A regularized covariance
argument acquires the useful directions from one complete original dual
ball. On the resulting finite menu the algorithm can verify a common
bound by solving for weights and invariant block metrics. Once the bound
is verified it certifies the full affine search directly.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ACQUIRING_HIDDEN_FIELD_READINGS_FROM_ONE_ORIGINAL_DUAL_BALL.md}{Field-valued
readings} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/COMPATIBLE_BLOCK_SHAPES_AND_COMPLETE_AFFINE_LABEL_READOUT.md}{Verified
block prices and affine readout}

\section{19N. Ordinary readings and the cost of their integral
fibers}\label{n.-ordinary-readings-and-the-cost-of-their-integral-fibers}

The original physical metric can still be used after ordinary linear
readings destroy the cyclotomic action on a fiber. Let \(H\) be its
integral difference lattice in a supplied integral marked parent \(L\),
and let \(D=\det\operatorname{Gram}(H)\). At any rational center and
fixed squared cap \(C\ge1\), the complete list in \(H\) is obtained by
filtering a parent list. Every through-\(C\) ball in \(H^\#\) requires
at most \(D\) such lists, since \(H^\#/H\) has exactly \(D\) elements.
For a general written integral lattice \(H\) in the same rational space
these costs acquire the factor \(b=[H:H\cap L]\). On a unimodular
parent, imposing \(k\) polynomial-norm ordinary rows gives
\(D\le d^{O(k)}\) by saturation of their span and Hadamard's inequality.
Thus the fiber can have almost the full ordinary dimension while
\(O(\log n)\) readings still have a quasipolynomial total determinant
budget.

At each step choose a primitive dual vector \(v\) of squared norm less
than \(1/2\) and replace the current lattice by the kernel of its
integer reading. This multiplies the Gram determinant by \(\|v\|^2\).
The final kernel \(K\) has dual minimum squared at least \(1/2\), and
the removed metric quotient \(Q=H/K\) has rank at most \(\log_2D\).
Shifted Gaussian mass bounds on the \(D\) or fewer cosets of \(K\) give
the finite Fourier decoder on this ordinary kernel. Exact closest-vector
computations in \(Q\), followed by Gaussian lifts in \(K\), approximate
CVP at all targets and all successive minima. With a complete parent
affine list at squared cap \(C\ge1\), and
\(m=\operatorname{rank}_{\mathbb Z}H\), the length factor is \[
 O\!\left(1+\sqrt{m/C}\,[\log(2m)+\sqrt{\log(2D)}]+m/C\right).
\] On the joint completeness event the list includes all ties through
\(C\), and each distance or successive minimum of square at most \(C\)
is attained exactly. The bounded-error quantum calculation costs \[
 (2bD)^{O(1)}\,2^{O_{r,C}(\log^2(2n))}\operatorname{poly}_r(\beta).
\]
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/GAUSSIAN_APPROXIMATION_ON_UNMARKED_INTEGRAL_SECTIONS_AND_ORDINARY_SCORE_FIBERS.md}{Gaussian
approximation on ordinary integral sections}

There is a second exact test at a larger original cost. Subtract the
minimum real squared cost \(m_0\) of the affine space and compute the
exact closest squared cost \(\delta_Q^2\) in the removed quotient at the
projected target. If \(B-m_0-\delta_Q^2\le C\), the whole original
through-\(B\) list can be recovered. Every nonzero quotient vector has
squared length greater than two. For any integer \(e>\sqrt{C/2}\), two
quotient occupants in the same \(2eQ\) class would have a midpoint in
\(Q\) and a half-difference of square greater than \(C\), contradicting
the slack bound. One exact closest representative per class therefore
suffices. Its residual in \(K\) has a complete affordable list. The
quotient has at most \((2e)^{\operatorname{rank}Q}\) classes, so this
exact high-cap extension costs
\((2bD)^{O_C(1)}2^{O_{r,C}(\log^2(2n))}\operatorname{poly}_r(\beta)\). A
negative residual certifies emptiness; other empty-list conclusions
retain the amplified completeness confidence. For instance the single
constraint \(T x_1+x_2=T/2\) on the cube, with \(T\) positive even, has
real floor below \(1/4\) and integral minimum \(T^2/4\). The test lists
the fiber through \(T^2/4+C\) with determinant parameter \(T^2+1\) and a
polynomial dependence on its numerical value. A general fiber whose
remaining allowance exceeds \(C\) still requires a shortest-word
argument.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/EXACT_AFFINE_SECTIONS_AT_A_LARGE_ORIGINAL_COST.md}{Exact
affine sections at a large original cost}

On integral unimodular inputs with a large minimum, one computation can
treat every score of an ordinary row. Put \(d=rn\), let \(\mu\) denote
the squared minimum, and assume \(\mu\ge\rho d\). Take a primitive
original row represented by \(u\) with \(U=q(u)\le A d^2\). For fixed
\(A,\rho,C\) and sufficiently large \(d\), the algorithm computes an
ordinary section of rank at most two. This section contains every
original shortest word whose score \(\langle u,x\rangle\) passes the
residual test above for the homogeneous search. To see the dimension
bound, start with \(u\), adjoin lifts of the determinant-halving
directions, then lifts of all vectors of the projected dual through
\(C\). A third independent direction would produce an original
rank-three section of squared covolume at most \(U\max(1,C)^2\). The
Hermite bound gives a lower bound of \((\mu/3)^3\), which is larger in
this range. The perpendicular component of each covered shortest word
occurs in the computed list. Exact binary SVP then gives an original
shortest word as soon as any score of this row covers one. Computing the
section and its shortest word uses only the supplied row and input
metric. Finding a row that covers a shortest word on every input remains
open.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ALL_SCORE_FIBERS_OF_ONE_SHORT_ORDINARY_ROW_AT_A_LINEAR_MINIMUM.md}{All
scores of one ordinary row}

A coefficient section gives a different test. For an integral evaluation
into the original lattice, acquire the first semistable coefficient
section and check its common zeros. At a first \(z\) with positive image
rank, the Hermite bound on the image and semistability on the kernel
bound the trace of the evaluation Gram below. If the measured trace is
too small this separates the first-word hull. A whole-cap cut uses a
certified original lower bound. On high-minimum unary ideals a real law
at the false grade \(\mu-1\) can pass the holomorphic coefficient tests
at every degree. The linear and quadratic Grams already expose a
nonintegral mean norm profile of zero trace variance, which violates an
original quartic integer gap.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SCALAR_PACKING_ORIGINAL_CAP_GRAMS_AND_FIXED_RANK_WORD_READOUT.md}{Evaluation
rank and the mixed norm test}

\section{19O. Exact shortest-word search on a calibrated score
graph}\label{o.-exact-shortest-word-search-on-a-calibrated-score-graph}

Each accepted path of the calibrated graph returns a nonzero lattice
word. The search can end by pricing complete paths, by solving sections
of the original lattice, or by certifying that a proper sublattice and
saved candidates together contain a first. In the general case an
explicit bound counts the prefixes still requiring a search.

An alternative source represents words as \(A\sigma/2\). Dyadic columns
and one odd pivot make every output an original nonzero word and cover
every first across the pivots. Every nonempty signed partial sum is
nonzero, which guarantees a fractional packing of four-component forests
of weight at least \(\mu/2\) on a pivot attaining the minimum. The work
to find the signing still depends on the number of violated edges. On
the same source, consistent conditional moments can supply a rounding
whose error in the dense original grade is less than one. Two-bank
residue tests instead search lists over all completions of a partial
query. A uniformly positive gain yields a cut at that query; a broad
union of supports can stall. Even agreement of all untagged intermediate
flows admits a rank-seven example below the true minimum.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/JOINT_COORDINATE_GRAPH_CUT.md}{Sign
representation and forest search} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/AFFINE_READING_PREPARATION.md}{Conditional
grade rounding} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/BOOLEAN_CRT_BAG_READOUT.md}{Partial-query
residue tests}

\textbf{The search bound.} Write \(n\) for the field degree, \(r\) for
the fixed native rank, \(N=rn\), and \(\beta\) for the original bit
length. Let \(H\) be the positive integral working Gram,
\(d(x)=x^\mathsf{T}Hx\), and \(\mu_H\) its nonzero minimum. One can use
the original integral form when a suitable small prime is available. On
arbitrary rational inputs first use
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/MARKED_SVP_HEIGHT_COMPRESSION.md}{marked
SVP height compression}, whose minimizing words lift to original
minimizers. The construction below computes from the input a
nondecreasing bound \(T(t)\) on the number of nodes tested at integer
threshold \(t\). After the fixed-rank frame acquisition the
deterministic search costs \[
  2^{O_r(\log^2(2N))}\operatorname{poly}(\beta)\,[1+T(\mu_H)] .
\] Bounded-error quantum search replaces the bracket by its square root.
The exponent on \(\beta\) is fixed. The bound includes unsuccessful
queries, and \(T(\mu_H)\) can be large.

\textbf{A graph whose every path gives a lattice word.} For field degree
one, ordinary fixed-dimensional SVP directly solves the problem. Assume
henceforth that the dyadic degree is at least two. Take an odd prime
\(p\equiv-1\bmod 2n\) at which \(H\) is nonsingular, larger than
\(K_0=\max(2,\lfloor c\log(2N)\rfloor)\) for a fixed \(c\). After
compression \(\log|\det H|\) is polynomial in the initial dimension.
Refine the prime progression modulo a larger power of two with more than
\(K_0+\log_2|\det H|\) reduced lifts. Linnik's theorem gives a prime of
polynomial size in each lift, so scanning the original progression finds
a suitable prime in polynomial work. Modulo \(p\) the cyclotomic ring is
a product of quadratic fields with conjugation equal to Frobenius.
Relative to the coefficient dot product, the invariant Gram on each
factor is a nonsingular Hermitian matrix. Orthogonalization and
surjectivity of the quadratic-field norm give its factorization
\(C^*C\); finite-field scans and CRT recover all the factors. In the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/TIGHT_ORBIT_READINGS.md}{tight
integral orbit frame}, round each row in its prescribed coset modulo
\(p\) times the short dual sublattice. Increasing the frame scale by
\(p\) preserves its relative rounding bound. This produces a square
reading \(A\) with \(A^\mathsf{T}A\equiv H\bmod p\) in original integral
coordinates, and a known polynomial bound \(K\) on the absolute readings
of every word through the incumbent.

A layered graph may simply read all tapes
\(y\in[-K,K]^N\cap\mathbb Z^N\), keeping one counter for
\(\|y\|^2\bmod p\). It may instead enforce specified rotation windows or
correlation sums, provided every uncached first still occurs on at least
one graph and their construction costs are included. Keep one branch for
each final residue \(j\). Discard tapes zero modulo \(p\): a shortest
word is primitive and \(A\) is invertible modulo \(p\).

In the row coordinates of \(A\) the full integral dual contains
\(\mathbb Z^N\). Clearing denominators and taking reduced triangular
Hermite normal form gives a full dual basis \(F\) with
\(|(FA^{-1})_{ij}|\le1\). For a dyadic \(b>4NK\) of this order set
\(P=\operatorname{nint}(bFA^{-1})\) entrywise, and \(C=FA^{-1}\bmod p\).
With a fixed nearest-integer tie rule and centered residues
\([\,\cdot\,]_p\), compute \[
 z_0=\operatorname{nint}(Py/b),\qquad z=z_0+[Cy-z_0]_p,\qquad W(y)=F^{-1}z .
\] Every output is integral in the original lattice basis. On \(y=Ax\)
the rounding error before the first nearest-integer operation is at most
\(NK/(2b)<1/8\), so \(W(Ax)=x\) throughout the box. On all tapes
\(AW(y)\equiv y\bmod p\). Thus every retained path produces a nonzero
word of grade \(d(W(y))\equiv j\bmod p\). Minimizing over all branches
and the cache recovers a first. A repaired word can have different
rotation correlations from its tape.

\textbf{Individual residue witnesses.} Write
\(d(W(y))=\sum_\alpha D_\alpha\) by expanding the integral quadratic
form in \(z\). Each term is an endpoint lookup on at most four additive
counters: for each of two coordinates, an integer entry of \(Py\) and an
entry of \(Cy\bmod p\). Their numerical ranges are polynomial in \(N\),
including at intermediate steps. For each prime \(\ell\le K_0\), take
its largest power \(m\le K_0\). Over \(\mathbb F_\ell[X]/(X^m)\), the
indicator of grade \(a\bmod m\) on a \emph{single} path is \[
 [X^{m-1}]\,(1+X)^{m-1-a}\prod_\alpha(1+X)^{[D_\alpha]_m},
 \qquad 0\le a<m .
\] Indeed \((1+X)^m=1\), and just the canonical exponent \(m-1\)
contributes. Writing each factor as one plus a multiple of \(X\), at
most \(m-1\) nonconstant factors survive in any summand. Their counter
graphs give a direct-sum linear representation of size \(N^{O_r(m)}\)
times the base graph size. For any signed rational additive edge price
\(L\), at each vertex extend the incoming rows of this representation
and retain a basis greedily in order of actual prefix price, with path
pointers. Below every price cutoff these rows span all incoming rows
below that cutoff. A common next edge preserves the span property. Hence
the cheapest retained terminal row on which the indicator is nonzero
gives the actual least-\(L\) path in the bin; an empty bin is detected
exactly. The proof also applies after fixing a prefix or tracking one
additional pair of coordinates.

These witnesses sometimes settle a branch directly. Let \(Q=\prod m\)
and suppose the width of \(d-L\) on this branch is at most \(w\). If the
returned paths have \(s\) distinct grades and \(Q>\max(1,w/p)^s\), their
least grade is exact. Indeed, for a missed minimum \(\gamma\), the
witness in its bin at each \(m\) would have grade \(d_m>\gamma\) with
\(m\mid(d_m-\gamma)/p\le w/p\). Each pairwise coprime \(m\) divides one
of at most \(s\) positive integers, forcing their product to be at least
\(Q\).

\textbf{Joint lower bounds and exact readout.} Let
\(Q=\operatorname{lcm}(1,\dots,K_0)=\prod m\). Here \(Q\le 2^{4K_0}\),
by iterating
\(\operatorname{lcm}(1,\dots,2u)\mid\operatorname{lcm}(1,\dots,u)\binom{2u}{u}\)
to the next power of two. For each \(R\bmod Q\), each term \(\alpha\),
and each \(m\), take the convex hull of the lifted path-edge vectors
whose \emph{whole grade} is \(j+pR\bmod m\). Give all lifts a common
terminal and record the endpoint term on the last arc. The individual
selector optimizes every lifted-edge price on its hull, including a
zero-price emptiness test. Use one unit marginal \(u_\alpha\) in the
intersection of these hulls over \(m\); synchronize all their
projections to a single base-edge flow \(f\). Minimize the sum of the
terminal term costs, denoted \(\mathcal D(u)\). Each actual joint path
is feasible. Set \(b_R=+\infty\) on infeasibility; otherwise round the
optimum \(\lambda_R\) upward to the first positive member of
\(j+pR+pQ\mathbb Z\) at least \(\lambda_R\). Exact rational optimization
and separation apply also in the relative affine hull: all constituent
vertices are zero-one vectors of the written edge dimension, giving
polynomial facet bit bounds by minors. All sectors and failed solves fit
the stated prefactor.
\href{https://link.springer.com/book/10.1007/978-3-642-78240-4}{Grötschel,
Lovász and Schrijver, §6.4}

An optimum can itself give a word. Write \(t_v\) for the common
through-flow at a vertex of its positive support. Find a
source-to-terminal path \(P_*\) maximizing \[
       \theta(P)=\sum_{e\in P}f_e-\sum_{v\ {\rm internal\ to}\ P}t_v
\] by the acyclic longest-path recurrence. The least mass of \(P\) in
any decomposition of \(f\) is \(\max(0,\theta(P))\). At each internal
vertex, at most \(t_v-f_e\) of the designated prefix can leave by
another edge. Routing that prefix to all available alternative capacity
first, then routing the remaining flow, attains each lower bound in
topological order. If \(\theta(P_*)>0\), every eligible decomposition
thus contains this \emph{same} path. The lifts are deterministic. Its
unit tuple is feasible, and subtracting the forced mass of that tuple
and renormalizing preserves membership in every hull and every common
marginal. For mass one the tuple already equals the path. Optimality in
either case gives \(d(W(P_*))=\lambda_R\). This argument covers positive
simplex supports and can also decide nonsimplex supports. Always verify
the word. Alternatively, when the complement selectors certify that
every supported path meets every bin, route by the outgoing-flow
probabilities. Compute its mean grade \(Y\) on the pair graphs and
descend by conditional means. If \(Y<b_R+pQ\), the resulting path
attains \(b_R\).

\textbf{Exact prices on complete paths.} The common-flow width below is
inexpensive to compute. One can also fit a price on the actual paths,
using as many states as their distinct suffix responses require. On the
trimmed graph write \(d(P\omega)=u_P v_\omega\) at a vertex: \(u_P\)
lists the states of the term counters above, and \(v_\omega\) evaluates
each term after that suffix. Fix a reference prefix and suffix at every
vertex. Forward and backward Hermite normal form give the integer spans
of differences from those references: propagate the rows or columns
augmented by a constant one and take the kernel of the last coordinate.
Let \(S\) be a column basis of suffix differences. Modulo an integer
\(m_*>0\), merge two prefixes exactly when \((u_P-u_{P'})S=0\bmod m_*\).
Their grades then differ by the same constant on every continuation. On
\(e:v\to w\) use the same representative prefix \(P\) to emit
\(a_e\equiv d(Pe\omega_w)-d(P\omega_v)\bmod m_*\), where
\(\omega_v,\omega_w\) are the reference suffixes. Both completions are
legal at \(v\); changing to a prefix with the same key adds a common
constant modulo \(m_*\) to their grades. Restricting to suffixes
beginning with \(e\) also preserves the destination key. Starting at the
reference grade, the emissions telescope to
\(a(P)\equiv d(P)\bmod m_*\). Enumerate reached states only, up to a
declared budget. Over the integers the same construction, when
affordable, gives an exact signed shortest path.

For a width budget \(h m_*\), fit rational edge prices \(L\), including
a free initial constant, under \(0\le d(P)-L(P)\le w\le h m_*\) on every
complete path. Here is a separating oracle. For maximum path length
\(D\), including the common initial edge, round each \(2D(L_e-a_e)/m_*\)
to an integer; accumulate the rounded increments modulo \(2D\), starting
at \(D\), and add \(m_*\) to the emitted price per wrap (with its sign).
The resulting additive price \(A\) satisfies \(|A-L|\le3m_*/4\) and
\(q=(d-A)/m_*\in\mathbb Z\). A path with \(\prod_{i=0}^h(q-i)\ne0\)
violates the trial constraints. Otherwise, in each class \(q=i\), the
mask \(\prod_{j\ne i,\,0\le j\le h}(q-j)\) selects the true extrema of
\(A-L\) by the same cheapest-independent-row rule, now over the
rationals. Adding \(i m_*\) tests the proposed endpoints. The masks use
monomials through degree \(h+1\) in the term states, the additive
accumulator and a constant. Exact rational optimization therefore either
rejects the width or returns prices; minimizing \(A+i m_*\) in each
occupied class gives a literal grade minimizer. Path incidence minors
give polynomial bit bounds for an optimal basic solution after splitting
free prices. The cost is polynomial in the reached graph, depth and
written heights times \((s+h+3)^{O(h+1)}\), for local term dimension
\(s=\operatorname{poly}_r(N)\). A truncated state search leaves the
original prefix bound available.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/WEIGHTED_FEATURE_WINDOWS.md}{Weighted
path features} ·
\href{https://link.springer.com/book/10.1007/978-3-642-78240-4}{Exact
rational optimization}

There is also a square reading whose \textbf{physical output is
additive} on a graph that emits each complete digit once. Acquire two
bounded equivariant readings \(F_1,F_2\) whose rows jointly generate the
integral dual and an integral left inverse \(V\) to their stack. Choose
an odd polynomial radix \(b\) exceeding twice their protected digit
bound and coprime to \(p\). In the same tight-frame rounding prescribe
\(A\equiv F_1+bF_2\bmod b^2\) as well as its original residue modulo
\(p\). Scaling the target frame by \(pb^2\) leaves
\(A^{\mathsf T}A\le uH\) with \(uB\) polynomial in \(N\). For every raw
digit extract its two centered base-\(b\) digits modulo \(b^2\), forming
\(Z(y)\). Lift \(A^{-1}\bmod p\) to an integral map \(C\) into the
lattice. Then \(W(y)=Cy+(I-CA)VZ(y)\) is a sum of original word
increments, \(AW(y)\equiv y\bmod p\), and \(W(Ax)=x\) on the protected
ball. Enforce the nonzero residue as above. The verified paired-frame
search has polynomial expected overhead at fixed rank.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/PRIMITIVE_PAIRED_FRAMES.md}{Primitive
paired frames} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/ORDINAL_FRAME_RETRACTIONS.md}{Integral
frame retractions}

On this graph the \textbf{minimum cost of a continuation} can be cheaper
to learn than the prices of all continuations. For a prefix with emitted
word \(x\) ending at \(v\), write \(G_v(P)=\min_s d(x+s)-d(x)\), where
\(s\) runs over suffix words. At the sink this is zero. A child reached
by increment \(z\) gives the proposal \(L_e(P)=d(x+z)-d(x)+G_w(Pe)\).
Process vertices backwards. For a fixed \(v\), merge histories at \(u\)
whose functions \(t\mapsto G_v(Pt)\) on paths \(u\to v\) differ by a
constant. To learn the resulting additive-output machine, start with one
reference suffix at each \(u\) and retain a history for each score row
distinguished after subtracting its reference value. Extend the
representatives by one edge. Pay the difference of reference values on
that edge, then use the destination representative with the same tested
row. Literal prefix values come from the already verified child
machines. To verify a trial \(H_v\), test \(H_v\le L_e\) by shortest
paths on each machine product. With binary branching, sum
\((L_0-H_v)(L_1-H_v)\) over attained prefixes by degree-two additive
moments. A positive sum yields a prefix on which neither child is tight.
On any discrepancy telescope along that prefix: at some edge the
extended row and its chosen representative disagree on the remaining
suffix. Adding that suffix distinguishes two histories permanently. Thus
the computation and minimizing-path recovery take polynomial bit work in
the expanded graph, its actual number of distinct normalized rows over
all \((u,v)\), and the input.
\href{https://lmcs.episciences.org/16670}{Learning deterministic
transducers}

A second deterministic rule can change direction at each cut. Let
\(r_v,c_v\) count the rows and columns of \((d(p+s))_{p,s}\) modulo
additive constants, for the actual prefixes and suffixes at \(v\). The
minimum and a realizing path take polynomial work in the graph, bit
heights and \(\max_v\min(r_v,c_v)\). To see this, try a doubled budget
\(t\) and propagate at most \(t\) literal prefixes per vertex. Merge
equal rows, retaining the cheapest at a fixed attainable suffix. Row
keys are pairings with a basis of suffix differences, acquired by
backward affine-span propagation. If the resulting bank still exceeds
\(t\), propagate keys backwards on the suffix graph, now pairing with a
basis of differences \emph{among the incoming prefixes}. If more than
\(t\) keys occur, abandon the trial. A fixed connecting path preserves
all distinct partial keys by translation, so overflow can be tested
early. Otherwise choose a cheapest incoming prefix at each
representative suffix. Every suffix with the same key permits the same
replacement. Thus even if neighboring cuts retain opposite sides, an
optimum still has a representative with each fixed continuation. At the
displayed budget every cut succeeds. This uses the eligible graph above,
whose nonzero condition is already enforced.

For an arbitrary original Gram with integral grades, a finite Fourier
box covering the incumbent ball also gives a direct test. Assign the
zero address the incumbent word of grade \(B\) and clip every other
grade at \(B+1\). Write \(H\) for this diagonal cost in the Fourier
basis. If a real, reversibly evaluable direction \(|h|\le A\) has
\(\langle h,(H-BI)h\rangle\le-\gamma<0\) under uniform normalization,
loading \(h/A\) and Fourier sampling returns a verified improvement with
joint probability at least \(\gamma/(BA^2)\). Finding a direction with
this margin remains a separate cost.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/QUOTIENT_PHASE_FOURIER_STATE.md\#original-grade-from-a-bounded-fourier-direction}{Original
grade in the Fourier box}

\textbf{Reading shortest words from a relation on original coordinates.}
An integral Gram can also be used directly. In an original basis with
orthogonal tail Gram \(H=\operatorname{diag}(B_i)\), let \(C\) be the
tail--head cross block and \(S\) the head Schur complement. Require
\(B_i>4B\) at the incumbent \(B\) and \(C_i=c_i e_{j_i}^{\mathsf T}\) at
distinct head coordinates with positive \(c_i\mid B_i\). Section 19J
supplies such a basis. An empty tail gives the ordinary coordinate box.
Use the integer box \(|u_j|\le\lfloor\sqrt{B(S^{-1})_{jj}}\rfloor\) and
the original word \[
 z(u)=(u,-\lfloor H^{-1}Cu+1/2\rfloor).
\] Every word through \(B\) occurs exactly once since each tail residual
has magnitude below \(1/2\). A verified diagonal lower bound for \(S\)
and the squared tail residuals give additive lower bounds. For a
numerical budget \(D_0\), charge each term \(v\) by
\(\lfloor D_0v/B\rfloor\) and retain total charge at most \(D_0\). On
the resulting source, interval sums of \(1,q(z),q(z)^2\) use at most
four local coordinate factors even for dense \(S\). Charge the numerical
budgets and the local integer interval or quotient-and-remainder cells.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/PHYSICAL_POLYNOMIAL_RITZ_SEARCH.md}{Physical
polynomial Ritz search}

One can instead sample original coefficients against the remaining
Gram--Schmidt cap volume. A two-coordinate Schur test can discard a
letter with no feasible integer partner while preserving every capped
word. The transition probabilities include the normalization at each
prefix. Even after pair consistency, a fixed admissible head order on
some high-minimum unimodular inputs gives at most
\(3^N(C/\sqrt N)^{N/4}\) shortest-word probability per scalar attempt.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/DUAL_TRIANGULAR_SHELL_COST.md\#normalized-sampling-in-an-original-cap}{Cap
sampling and the order-dependent bound}

Freeze the source with its zero record, its unmodified ordinal
\(0\le t<M\), and a coordinate bound \(|z_i|\le X\). Pack the whole word
as \(Y=\sum_{i=0}^{N-1}A^i z_i\) with \(A>2M(2XM+X)\). Suffix counts
give each letter's ordinal increment by counting completions of earlier
choices at the same prefix. This increment and the contribution to \(Y\)
are affine on each fixed-charge cell after splitting at cumulative-count
boundaries. Two binomial expansions accumulate their mixed powers using
integer interval sums or two-dimensional quotient-and-remainder sums.
Compute the resulting Gram of the monomials \(t^iY^j\) in increasing
bidegree until its kernel supplies a nonzero relation \(H_*(t,Y)=0\) of
total degree \(D\). On a rational affine factor \(Y=at+b\), two records
determine an original affine line. Clear their ordinal difference, at
most \(M\), and uniqueness of the balanced radix gives the coordinate
identities. To find the records, divide \(H_*\) by the factor's full
power. The square of the quotient is a nonnegative weight supported on
the graph. Check the integer ordinal roots of the quotient restricted to
the graph, then use positive interval sums to find up to two further
records, subtracting the known zero atom. Reprice the explicit records
and solve the saturated original span of a line in rank at most two
whenever two graph records are found. These candidates dominate all
nonzero records on the factors.

A univariate restriction of \(H_*\) with more than \(D\) roots vanishes
identically. Thus a longer affine fiber is already covered. An unpaired
interval leaves at most \(D\) letters. In a paired cell the quotient
counts for different residues differ by at most one. A surviving short
fiber therefore leaves at most \(D+2\) quotient rows, each with at most
\(D\) unresolved residues. Write \(E\) for the resulting live edge count
and \(F\) for the number of accepting states. At a state with more than
\(D\) prefixes, combine each suffix with \(D+1\) prefixes of distinct
ordinals. Any common irreducible factor of the translated polynomials
that contains a rational suffix point is affine. All \(D+1\) translates
of that factor divide \(H_*\), so two coincide up to scale. It is
therefore invariant along a rational direction with nonzero ordinal
increment. An irreducible polynomial in the remaining linear coordinate
can have a rational zero only in degree one. Bézout leaves at most
\(D^2\) suffixes off those lines. Lines containing more than \(D\)
suffixes were covered for every prefix, and the remaining lines
contribute at most \(D^2\) more. Charging the first edge that crosses
\(D\) prefixes bounds the unresolved record count by \(2ED^3+DF\). Sums
of the squared product of the affine factors on ordinal intervals locate
those records for exact original repricing. The least candidate is a
shortest word. The cost is polynomial in the first successful bidegree,
paid cells, budgets and written bits. Disjoint Voronoi windows can prune
pairs of letters before this fit. For each pair compute the Voronoi
window and a shortest word in the original section spanned by its dual
coordinates, including paired tails. Either a cached section supplies
the minimum or every represented first passes the windows. Count the
retained blocks with the same budget recurrence. After regrouping use
the fixed mixed-radix head address in place of its ordinal, and choose
the packing base using the full address range. On an integral self-dual
input with squared minimum \(\mu\ge cN\), every matching and every
allowed tail rank retain at least \((\mu^2/(64N))^{N/2}\) records
including zero, for the stated diagonal budgets and any extra quadratic
tail budget at least \(dB/N\). They contain a grid of side
\(\Omega(\sqrt N)\) in all \(N\) original coordinates. Each affine
factor meets at most as many points as there are positions on one grid
edge. Each convex block cell leaves at most \((D+1)^4\) singleton
residues modulo \(D+1\) outside the handled lines. The residual bound
above therefore forces \(\log D=\Omega(N\log N)\) for polynomially many
cells and states. For overlapping windows, exact counts and marked sums
remain polynomial on stars with a fixed number of fractional endpoint
slopes, and on forests of signed coordinate differences with a fixed
number of widths. On the latter, summing a child over its edge interval
shifts breakpoints by the edge width and an integer endpoint correction.
The resulting circuit, with disjoint child variables and a unique parse,
leaves at most \(2ED^4+FD\) records outside the affine factors for \(E\)
joins and choice edges and \(F\) roots after restricting the letter
sets. Both the cell costs and the attained degree are charged. With
unrestricted endpoint slopes the count can encode the number of
independent sets even on an input with known shortest words.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ACQUIRING_THE_SUBGROUP_OF_JOINT_VORONOI_PROJECTIONS_OF_SHORTEST_WORDS.md\#counting-disjoint-and-overlapping-coordinate-windows}{Window
counts and degree bounds}

\textbf{Recovering a word from lower bounds on its address residues.} On
one covering graph at raw cutoff \(t\), use independent integral
readings \(f_i\) with \(|f_i x|\le K\) through the incumbent. The
address \(z(x)=\sum_{i=0}^{N-1}(f_ix+K)(2K+1)^i\) lies in \([0,X]\),
\(X=(2K+1)^N-1\), there. Its digits recover the unique possible word by
rational inversion. For each ordinary prime \(\ell\), add one counter
for \(z(W)\bmod\ell\) to the same graph. Let \(l_{\ell c}\) be a
certified lower bound on \textbf{all} path grades in cell \(c\), with
\(+\infty\) for a proved empty cell. This includes every repaired word
that aliases a protected address.

Here is one way to acquire the bounds. Given rational path functions
\(a_j\) evaluable on queried paths, fit rational linear machines \(h_j\)
using actual prefix rows and suffix tests. For provisional machines
propagate a basis of literal paths for \((1,d,h_1^2,\ldots,h_s^2)\) by
linear updates and tensor products. Maximizing a capped intercept
\(\gamma\) subject to \(d=\gamma+\sum_j\lambda_jh_j^2,\ \lambda_j\ge0\)
on that basis certifies the floor \(\gamma\) on the entire cell. Use a
cap greater than the initial incumbent. Reprice every queried word.
Compare the basis paths with the literal feature values when the floor
is weak. A mismatch yields, by telescoping the row interpolation along
that path, a suffix test that increases an observed cut rank. For each
grade \(g\) observed in this stream, also fit \((d-g)a_j\), assigning
zero at \(g\), with identity \((d-g)^2(d-\gamma)=\sum_j\lambda_jh_j^2\).
Its floor is \(\min(g,\gamma)\). If away from one unknown grade the
literal features admit low rational cut ranks and
\(d=\alpha+\sum_j\lambda_ja_j^2\) with \(\alpha>\mu_H\), the unmasked
comparisons either reach that grade or make the bulk identity hold on
the entire attained basis. In the former case the masked features have
low ranks everywhere. This earns a floor above \(\mu_H\) or exposes a
first, and eventually gives a floor at least \(\mu_H\) in either case. A
round of \(T_0\) steps for each discovered branch costs \(O(T_0^2)\)
times polynomial graph and bit costs. The rank bound prices actual tests
and feature evaluations.
\href{https://doi.org/10.1137/S009753979326091X}{Learning rational path
functions from queries}

Sweep the distinct lists \(R_\ell(v)=\{c:l_{\ell c}\le v\}\) at their
observed breakpoints. This includes the pattern at the unknown
\(\mu_H\). For any chosen primes of product \(M\) with list sizes at
most \(s\ge1\), put \(j=2s-1\). Find an integer polynomial of degree at
most \(j\) vanishing modulo each prime on its listed residues. After
scaling coefficient \(i\) by \(X^i\), the coefficient lattice has
determinant at most \(X^{j(j+1)/2}M^s\). If \(M>(j+1)2^{j/2}X^j\), LLL
gives a nonzero polynomial of absolute value below \(M\) throughout the
integer interval. Every compatible address is a root by divisibility. An
empty list excludes every address. Factor over the rationals, verify the
roots, invert the readings and retain only genuine nonzero
working-lattice words, repriced in the working metric. This costs
polynomial work in \(s,\log X\) and the written primes and lists. Try
\(s\) through the largest menu prime, taking all primes with list size
at most \(s\). A sieve of polynomial numerical size in the required
\(s,\log X\) suffices.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/NATIVE_AFFINE_PATH_SEARCH.md}{Coefficient-lattice
list recovery}

If all but \(s\) cells at each of enough primes have earned the stated
floors, the inclusive lists recover a first unless one was already seen.
For a verified incumbent \(B'\), use the strict lists \(l_{\ell c}<B'\)
to exclude every cheaper address or price its word. A verified off-graph
word can improve the incumbent. Certify the least resulting grade
\(B''\) only when \(\lfloor uB''\rfloor\le t\) on the required covering
graph or portfolio. Every cheaper first would then have supplied the
same protected word address at all the primes. Race the polynomial raw
cutoffs and budget all product graphs, feature tests, failed list tests
and inversions. This address search pays for unresolved word residues.
On a graph emitting genuine nonzero original words, a second search can
discard a whole squared length after verifying one witness at that
length. After height compression, lift a working minimum and verify it
in the original metric.

\textbf{Searching by the number of affordable squared lengths.} Write
\(q(x)\) for the integral original squared length and \(\mu\) for its
minimum. Let \(\ell_\theta\) be an additive path price, affine in a
parameter from a bounded rational polytope of dimension \(d\). For each
allowed price a first must be cached or have a path of price at most
\(\mu\). Suppose that for some price the paths costing at most \(\mu\)
have at most \(s\) distinct squared lengths above \(\mu\). The price and
those lengths need not be given.

At trial \(g\), keep a set \(A\) of witnessed grades above \(g\). To
find a cheapest path outside them, retain at each vertex a basis of
actual monomial rows in increasing price order, through degree \(2|A|\)
in the original coordinates. For a fixed continuation \(c\), the test
\(\prod_{a\in A}(q(x+c)-a)\) is linear on those rows. If it is nonzero
on a discarded row, it is nonzero on some retained row of no greater
price. Maximize the minimum outside price by rational linear
programming, separating with these paths. An empty complement or an
optimum strictly above \(g\) settles the trial after checking the cache.
Otherwise a dual support of at most \(d+1\) outside paths includes an
affordable one for every allowed price. Reprice them all. Return any
original word through \(g\), or branch on adding one of their grades to
\(A\). At \(g\le\mu\) one branch charges a fresh exceptional grade at
each failure, with one possible extra grade \(\mu\) on a lower trial.
Budgeted bisection as above therefore costs
\((d+2)^{O(s+1)}(N+s+2)^{O(s+1)}\) times polynomial graph and bit work
in ordinary dimension \(N\). This pays for ties, failed branches and
every path sharing a deleted grade.

In fixed native rank \(r\), the same search allows \(b\) additional
Galois orbits of the metric-weighted energy \(e(x)=x^*Hx\). Its
normalized trace gives \(q(x)\) up to the fixed grade scale. Within one
trial exclude the observed orbits by multiplying their conjugate linear
factors in \(e(x)\); every conjugate has the same wrong grade. Also
exclude the current incumbent grade \(B>g\) by one factor \(q(x)-B\).
For each continuation, \(e(x+c)\) is affine over the real subfield in
\(e(x)\) and \(2r\) field coordinates of \(x\). Thus the native factor
of degree \(k\) costs \(\binom{k+2r+1}{2r+1}\) features. After each
failure retain all the witnessed orbits. Below \(\mu\), a witness of
grade \(\mu\) sets \(B=\mu\) and excludes the entire first shell from
later tests. After \(b+2\) failures some witness belongs to a fresh
exceptional scalar grade. Try each such witnessed grade in \(A\) and
restart the orbit tests. At most \(s\) such choices along one branch
suffice. Charging all choices and doubling work budgets gives
quasipolynomial search for \(s=O(\log n)\) and polynomial \(b,d\) on a
polynomial-size graph at fixed rank. A uniform bound on the required
grades or orbits remains open.

A tuple of projective Hermitian energies, observed at zero and an
\(F\)-basis of shifts, puts the word in an original affine section of
dimension at most \((2r+1)[E:\mathbb Q]\) for projective scalars in
\(E\subseteq F\). An alternative on bounded integral scores learns a
polynomial equation in the score polynomial and its derivative at one
admissible comparison price. Finite-field lifting then lists candidates
for original verification.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/AFFINE_HERMITIAN_PROFILE_SEARCH.md\#original-sections-from-shifted-projective-values}{Sections
from shifted projective values} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/LOGARITHMIC_DERIVATIVES_OF_SHIFTED_PHYSICAL_WORDS.md\#learning-one-differential-equation-from-original-word-prices}{Differential
recovery from path prices}

Affordable labels can occupy several rotation classes modulo an unknown
native submodule. At fixed orbit count and native rank, a search learns
characters on affordable differences and tries the resulting classes at
the complete affine-list cost. At a named degree-one split prime,
cheapest prefixes and suffixes give the exact affine hull at any
affordable cutoff: subtract the cheapest destination prefix from every
affordable edge extension of a cheapest source prefix. Each difference
is realized by two paths with a common suffix, and the differences
telescope along every affordable path. Hermite normal form gives the
lattice of differences at full precision. At most \(r\) banks generate
the common annihilator after choosing phases, by Nakayama's lemma.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/UNKNOWN_MODULUS_AFFINE_HINTS.md\#learning-rotation-classes-from-affordable-original-words}{Learning
rotation classes}

\textbf{One reading per affine rank.} An additive graph of original
words can supply both a reading at a place \(\pi\) above three and its
value. On a shortest word's affordable digit path, require at each
prefix a bounded-degree equation vanishing on competing affordable
nonfirst digits and missing the true digit. Products of lifted equations
certify that actual path witnesses represent the protected reading.
Scaled differences of witnesses identify candidate readings. At fixed
native rank, polynomial degrees and logarithmically many digits give
quasipolynomial work on a polynomial-size graph, plus the price search.
On an explicit additive graph, mixed-characteristic representatives give
affordable ternary feature spans with exact integer grade exclusion at
fixed degree and polynomial grade bit cost. A fixed number of additive
native readings also supports local-ring modules at cost polynomial in
grade bit length, degrees and precision.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/MIXED_CHARACTERISTIC_PRODUCT_BLOCK_SUPPORTS.md}{Mixed-characteristic
representatives}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/PROJECTIVE_WINDOW_DESCENT.md\#one-unknown-reading-per-affine-rank}{Learning
a reading and its digits} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/UNKNOWN_MODULUS_AFFINE_HINTS.md}{Grade
suppression on original words}

On an affine cell of native difference rank \(b\), one primitive scalar
reading to precision \(a\) gives each named fiber index \(3^{na/2}\).
Its squared normalized determinant increases by \(3^{a/b}\). With a
polynomial-factor incumbent \(B\), logarithmic precision suffices to put
the last canonical quotient above squared slope \(16B\). The affine
decoder then leaves at most one projected point through \(B\), so every
surviving fiber has smaller difference rank. The search pays for every
attempted cell and requires a productive reading on a first-bearing
branch at each of at most \(r\) stages. At conjugate places, readings on
a word and its scalar rotation separate their two components when the
same priced source covers both addressed paths. A full paired residue
can also suffice at one digit. If an actual representative \(u\) of a
shortest word modulo \(3L\) has squared length below \(7\mu\), testing
\(u\) and \(-u/2\) for original membership recovers a first. More
generally, a sparse multiplier at both places can be tried by integral
division at its strict squared-length threshold.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/TERNARY_MINIMUM_ISOLATION.md}{Paired
representatives and sparse multiples}

\textbf{A common subspace from affordable word squares.} For each
complete bank acquire in price order a basis of the rational span
\(S_a(u)\) of the repaired physical squares \(ww^{\mathsf T}\) through
\(u\). The four-counter lifts give every \(z_i z_j\), hence the physical
square \(F^{-1}(zz^{\mathsf T})F^{-\mathsf T}\); the
cheapest-independent-row rule over \(\mathbb Q\) retains actual
witnesses for all cutoffs. There are at most \(N(N+1)/2\) independent
terminal squares. Require every bank to cover all projective rotations
of one common first, up to cached exceptions; rotating each bank's
entire set of records supplies this from single-orientation coverage.
Intersect all \(J^j S_a(u)(J^j)^{\mathsf T}\) to obtain \(S\). A protected
first \(x\) has \(xx^{\mathsf T}\in S\). Any nonscalar rational \(C\)
solving \(CM=MC^{\mathsf T}\) for \(M\in S\) therefore puts \(x\) in a
proper rational eigenspace. Intersect the rational eigenspaces for a
basis of such operators successively (the scalar operators impose no
restriction). The resulting common eigenspaces have total dimension at
most \(N\); conjugation by \(J\) permutes them. If an orbit has \(n/h\)
components of dimension \(d\), its representative is stable under
\(J^{n/h}\) and has native rank \(d/h\). Hence the representative ranks
sum to at most \(r\). Solve one saturated original section per orbit at
its actual rank and conductor. An operator \(C\) acquired at a lower
price can still help after its equations cease to hold on all of \(S\).
Start with \(R=\{CM-MC^{\mathsf T}:M\in S\}\). Choose an entry \(ij\) that
is nonzero on \(R\) and for which \(Re_i+Re_j\) fits the dimension
budget. Save this space before restricting \(R\) to entry \(ij\) zero.
If no such entry exists while \(R\ne0\), stop this test. If elimination
reaches zero, a protected \(x\) with \(Cx\) independent of \(x\) belongs
to a saved space: at its first nonzero pivot the two columns of
\((Cx)x^{\mathsf T}-x(Cx)^{\mathsf T}\) span its image. Solve each saved
section at its actual width. If a saved section contains a rotation of
the protected first, its minimum attains the first grade. Otherwise
every protected rotation is an eigenvector of \(C\). Intersect the
rational eigenspaces of its conjugates, use the same orbit count, and
compare their minima with all saved candidates. A stalled elimination
leaves the prefix search available.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/PRIMITIVE_ORBIT_SPAN_AND_TENSOR_SEPARATOR.md}{Congruence
center of an orbit span}

\textbf{A common word from several split primes.} Work in the current
marked lattice \(L\) and freeze its calibrated graphs before choosing
primes. At a closed cutoff \(u\), each bank must contain an affordable
genuine tape for an orientation of the \emph{same} shortest word through
\(u\), or a verified exception must already represent its orbit. Prices
may underestimate grade on genuine tapes. Use one reference native frame
\(y=Ax\in R^r\), \(R=\mathbb Z[\zeta_{2n}]\), with power-basis
coefficients bounded by \(K\) on genuine tapes. When frames differ,
transport their evaluations to this frame and avoid denominator primes.
Let \(n\ge4\) and \(\sigma(\zeta)=\zeta^5\), whose fixed field is
\(\mathbb Q(i)\). Bounded smaller degrees have fixed ordinary rank.

An auxiliary split prime ideal \(a=(q,\rho_a)\) fixes the orientation.
Put \(h(y)=\sum_{j=1}^r(2K+1)^{j-1}y_j\). Its coefficients have absolute
value at most \(K_h=((2K+1)^r-1)/2\), and balanced radix makes
\(h(y)\ne0\) on every nonzero bounded tape. In this branch require
\(h(y)(\rho_a)\ne0\) and choose \(t\bmod 2n\) giving the least positive
residue of \(\rho_a^t h(y)(\rho_a)\) in its rotation orbit. This is
unique since \(\rho_a\) has order \(2n\). All represented rotations now
give the same \(y^*=\zeta^t y\).

At each data site \(P=(p',\rho)\), a split prime and a primitive root,
read the projective \(2r\)-tuple \([y^*(\rho):y^*(\rho^5)]\), allowing a
zero symbol. In each bank put a unit flow on each site lift, with common
projected base edges and expected additive price at most \(u\). Equate
the site-symbol marginals across banks and denote their feasible set by
\(\mathcal C_a(u)\). A protected word in this branch supplies
simultaneous feasible flows. Each lift reads one auxiliary counter and
\(2r\) data counters before the orientation lookup, costing
\(q(p')^{O(r)}\) times its graph size, including price states. This also
applies when \(q=p'\).

For numerical degree \(d\ge1\), put \(b_P=\lfloor\log_2 p'\rfloor\),
\(k_0=\lceil\log_2(2nK^2)\rceil\) and \((z)_+=\max(z,0)\). The branch
passes if \(\mathcal C_a(u)\) is empty or \[
 \frac1n\min_{\pi\in\mathcal C_a(u)}
 \sum_P\left[d b_P\pi_{P,0}+\sum_{z\ne0}\sum_{j=1}^d
       \left(b_P\pi_{P,z}-\frac{j(b_P+1)}{d+1}\right)_+\right]
       >\frac{n(d+1)-1}{4}+\frac{d k_0}{2}.
\] The left side is a rational LP. Its dual chooses decreasing weights
in \([0,1]\) for the \(d\) multiplicity layers of each nonzero symbol:
for fixed \(\pi\) the displayed profits decrease with \(j\). Threshold
all weights at one common level. The midpoints of the intervals between
successive weights give polynomially many assignments of integer
multiplicities. For any protected word, averaging their scores against
its feasible point mass attains at least the LP value. One assignment
therefore clears the bound for that word.

Try each pivot \(i\) as the globally nonzero track. For every pair
\((y^*_j,y^*_i)\), \(j\ne i\), and for \((\sigma y^*_i,y^*_i)\), form a
nonzero homogeneous binary polynomial of degree \(d\) over \(R\). A
predicted projective point of multiplicity \(e\) costs at most
\(e(e+1)/2\) residue digits: in a unit-coordinate chart require Hasse
derivatives of orders \(0\le j<e\) to vanish modulo \((p')^{e-j}\) at a
lift of the point, lifting \(\rho\) to that precision. Taylor's identity
gives valuation at least \(e\) at every match. Omit a zero projected
point; a pair vanishing there automatically gives valuation at least
\(d\). A fully zero tuple earns this for every pair.

Compute the coefficient lattice by HNF. Each imposed residue digit costs
index at most \(p'\). In rank \(n(d+1)\), LLL bounds the binary
logarithm of the coefficient norm by \([n(d+1)-1]/4\) plus the sum of
the charged \((b_P+1)\) per digit divided by \(n(d+1)\). By
Cauchy--Schwarz at the embeddings, Parseval and AM--GM, the logarithm of
the absolute norm of a nonzero evaluation, divided by \(n\), is at most
this bound plus \(d k_0/2\). For the selected assignment the prime
divisibilities exceed it, forcing every form to vanish at the actual
pair over the number field.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/DENSE_PROJECTIVE_PRICING.md}{Projective
interpolation} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ADELIC_BRACKETS_FOR_SIMULTANEOUS_CONGRUENCES.md}{Multi-place
divisibility} · \href{https://arxiv.org/abs/1107.2321}{Multiplicity
interpolation over number fields}

Factoring the forms gives at most \(d\) candidate ratios per pair. The
ordinary ratios fix all relative tracks; the last ratio \(c\) imposes
\(\sigma z=cz\) on the pivot. Two nonzero solutions have quotient fixed
by \(\sigma\). Thus each assignment gives at most \(r d^r\) lines over
\(\mathbb Q(i)\). Pull each line back by \(A\), saturate its
intersection with the working lattice, and solve in ordinary rank at
most two in the working metric. Rotation preserves that metric. Reprice
all candidates and exceptions and use the winner-preserving lift to the
original lattice. This proof only uses the identity \(y=Ax\) for genuine
tapes.

Let \(S\) comprise the distinct passing auxiliary ideals, including
empty branches. If a protected common first \(x\) exists through \(u\)
and its orbit was missed by the completed decoders and cache, then it
satisfies \(h(Ax)=0\bmod a\) for every \(a\in S\). Intersect these
kernels by HNF. To see their exact index, clear an integer \(c_0\) with
\(Y=c_0A(L)\subset R^r\) and avoid primes dividing \(c_0[R^r:Y]\). Then
\(Y\) surjects onto \((R/\prod_{a\in S}a)^r\), and the first coefficient
of \(h\) is one. The residual index is \(\prod_{a\in S}q_a\). Since
\(|N h(y)|^2\le(nK_h^2)^n\), a larger squared index completes the search
through \(u\). Otherwise exact search on the residual has its actual
cost. A failed branch supplies no congruence. With fixed tables and
degree menu, passing is hereditary downwards, so bisection finds the
largest cutoff meeting the completion test. Compare its verified words
with that cutoff. Polynomial-size split-prime pools can be acquired by
the progression argument above, avoiding finitely many denominator and
index factors. All branch LPs, tables, degree layers, interpolations,
factorizations and binary solves cost polynomial work in their written
sizes and numerical \(d\) at fixed \(r\). Every nonempty \(S\) in the
coprime screen yields a proper marked child. Keep all exceptions:
whenever a first through \(u\) is required, the child or the saved
candidates contain one. The index step is valid also when there is no
word through \(u\). Trimming and rebuilding in original coordinates
bounds the depth and height of a chain of such proper moves
polynomially. A uniform quasipolynomial bound would follow if every
unresolved current lattice afforded a direct solve or a passing branch
with all exceptions priced. When \(S\) is empty the search still pays
its fallback.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/POLYNOMIAL_DEPTH_FOR_ADAPTIVE_PROPER_ORIGINAL_SUBLATTICE_MOVES.md}{Adaptive
proper sublattice moves}

\textbf{Completing one segment of a split-prime cycle.} There is also an
exact search whose cost depends on a count of compatible readings. Keep
the calibrated banks and their modulus fixed. For evaluation choose a
separate completely split prime \(p_c\) satisfying the denominator and
index screens above. For each primitive root \(\rho\), tabulate the
least price of every literal pair \((y(\rho),y(\rho^5))\) with
\(p_c^{2r}\) counter states per bank. Minimize over simultaneous
rotations of the pair in each bank and take the maximum over banks. At
cutoff \(u\), retain pairs of price at most \(u\) as edges. The
permutation \(\rho\mapsto\rho^5\) has two cycles of length \(M=n/2\). On
either cycle count walks \(W(u)\) from a fixed layer back to their exact
starting value by matrix multiplication. Each protected rotation
supplies a walk. Distinct tapes with the same pair give one edge, and
edges from different tapes can form a walk.

Put \(g=s_1(L)\) and use a rational cap \(Ng\le B\le2Ng\), which
contains a first by Minkowski on the least canonical term. Prescribing
all \(r\) readings at \(j\) distinct sites gives an original affine
coset of \(IL\), where \(I\) is the product of their prime ideals. The
coprime index screen above makes the frame an isomorphism at these
sites. For each native rational subspace \(V\), localization gives
\(IL\cap V=I(L\cap V)\). In native rank \(s\) this increases the
covolume by \(p_c^{js}\), so \(s_1(IL)=p_c^{2j/n}g\). Once this is at
least \(B\), HNF gives the coset offset and Section 19H lists its entire
ball through \(u\le B\) in the working metric.

Partition the cycle into \(k\ge2\) arcs of at least \(j\) edges each.
Let \(N_i(a,b)\) count paths on arc \(i\) with endpoint values \(a,b\).
For fixed cyclic boundary values the interiors concatenate
independently, giving exactly \(\prod_iN_i(a_i,a_{i+1})\le W(u)\) walks.
Every walk therefore has an arc with positive count at most
\(W(u)^{1/k}\). Scan the \(kp_c^{2r}\) endpoint choices, enumerate paths
only in those cells, and price the coset fixed by their first \(j\) tail
sites. Compare all nonzero outputs and cached exceptions. This includes
false paths and empty lists; \(W(u)=0\) excludes the uncached protected
case.

Choose \(k=\lfloor\log_2(2N)\rfloor\), \(j=\lfloor n/(2k)\rfloor\) and
\(p_c\ge(2N)^{2\lceil\log_2(2N)\rceil}\). For \(n\ge4k\) these choices
give \(p_c^{2j/n}\ge2N\); bounded smaller degrees use ordinary SVP at
fixed \(r\). The progression search above supplies such a prime of
quasipolynomial numerical size times a fixed polynomial in the input
length. For this prime \(W(u)\) increases weakly with \(u\). Index the
\(kp_c^{2r}\lfloor W(u)^{1/k}\rfloor\) possible calls by arc, endpoints
and path number. Reject padding and cells over budget. Suffix counts
unrank the specified path, even if all tables are recomputed on each
query. Classical traversal makes that many calls to the bounded-error
quantum list algorithm. Quantum search takes the square root of the call
bound, even on an empty search. Amplify each list call, verify
membership, nonzero status and grade, copy its decision and uncompute
its history. Failure probability \(\epsilon\) per index gives coherent
oracle error \(O(\sqrt\epsilon)\); the maximum total query and work
bounds have polynomial logarithms. Set per-trial error inversely
polynomial in those bounds to control accumulated error and the expected
cost of an overrun. Rerun a measured hit to recover a word. Doubling the
budget and bisecting first for its largest affordable cutoff, then for
the minimum on the working grade grid, gives cost after bank setup at
most \[
  2^{O_r(\log^2(2N))}\operatorname{poly}(\beta)\left[1+W(\mu_H)^{1/(2k)}\right].
\] In particular \(\log(1+W(\mu_H))=O_r(\log^3(2N))\) suffices. The
count includes every compatible walk for the prime actually chosen.
\href{https://arxiv.org/abs/quant-ph/9605034}{Quantum search with an
unknown number of solutions}

\textbf{Paying for the unresolved prefixes.} Form the set
\(\mathcal U=\bigcup_{b_R<\infty}(b_R+pQ\mathbb Z_{\ge0})\) at each
root. If it misses \([1,t]\), reject the graph. For each surviving
progression let \(g_R\) be its largest term through \(t\). For each
\(m\) find the first \(u\in\mathcal U\) strictly greater than \(g_R\)
with \(u\equiv g_R\bmod pm\). Let \(c(t)\) be the minimum over these
\(R\) of the maximum over \(m\) of \(u-g_R\). A full period always
suffices. Integer division on the \(Q\) progressions computes all gaps.
Increasing \(t\) can only decrease \(c(t)\), since
\(\mathcal U+pQ\subseteq\mathcal U\). For a descendant minimum
\(\gamma\le t\), shifting any larger attainable grade in its bin by
\(g_R-\gamma\), a nonnegative multiple of \(pQ\), proves that one bin
separates \(\gamma\) from every higher grade there by at least \(c(t)\).

At a literal prefix let \(X\) range over synchronized unit suffix flows
on the four-counter graphs, starting at its actual counters; write
\(f(X)\) for the common base flow. Reject if
\(\min\mathcal D(X)>\tau=j+p\lfloor(t-j)/p\rfloor\). The best width of
the residual \(\mathcal D-L\) over all additive prices is \[
     w=\max_{f(X)=f(Y)}(\mathcal D(X)-\mathcal D(Y))
\] by linear-programming duality. If \(w<c(t)\), run the individual
selectors with the width-minimizing additive price returned by the dual
program and reprice their witnesses: one attains any branch minimum
through \(t\). Using the least-squares price instead also succeeds if
its unnormalized squared error is below \(c(t)^2/2\), by the two-path
Cauchy inequality. Exact moments for this fit use pairwise products of
the endpoint lookups. A literal terminal is checked directly.

At each vertex \(v\) count the initial counter tuples over all prefixes
separately for each pair graph by forward transfer. In a rational
program take three suffix-flow families \(X,Y,Z\) of mass \(h\), with
the same initial supplies, bounded in each pair and tuple by these
counts. Each family has synchronized base flow, and \(f(X)=f(Y)\).
Maximize \(h\) subject to \[
       \mathcal D(X)-\mathcal D(Y)\ge c(t)h,\qquad \mathcal D(Z)\le\tau h .
\] Each split prefix contributes three unit witnesses, so their sum is
feasible and the optimum \(h_v(t)\) bounds their number at \(v\). Also
let \(S_v\) be the squared error of the root fit summed over complete
paths visiting \(v\). Distinct prefixes there have disjoint completions
and refitting can only reduce error. Consequently one may take \[
 T(t)=1+\#\{\text{root branches}\}
  +\sum_{\text{live branches}}\sum_v\deg^+(v)
      \min\{\lfloor h_v(t)\rfloor,\lfloor 2S_v/c(t)^2\rfloor\}.
\] The floors bound integer split counts; the outdegree pays for
unsuccessful children. This bound increases weakly with \(t\). Double a
budget, bisect for its largest affordable threshold up to the incumbent,
and test that threshold. Upon success, search below it with the same
budget and recover a verified word at the least successful grade. The
first budget covering \(T(\mu_H)\) suffices. For the quantum version use
bounded-depth backtracking, charge binary expansion of the outgoing
choices, and recompute each node's rational tests reversibly. Allocate
joint confidence to setup, threshold tests and witness recovery. The
polynomial in depth is absorbed in the prefactor. The remaining
quantitative question is how large this computable tree bound can be at
the actual minimum. \href{https://arxiv.org/abs/1509.02374}{Montanaro,
\emph{Quantum walk speedup of backtracking algorithms}}

For a split-prime chart one can stop after a certified fraction of the
searches. Pad unary inputs by an orthogonal track above the incumbent.
Conditional on an accepted determinant, use \(2h\)-wise independent root
phases at the complex places and independently sort the padded
\(D=2^{\lceil\log_2(rn)\rceil}\) coordinates by \(2h\)-wise independent
field keys, breaking ties by address. Here
\(h=\lceil C_A\log_2(2rn)\rceil\). Polynomial evaluation enumerates
\(S=n^{O_r(h)}\) seeds. For a fixed first, matching the independent
\(2h\)-th coefficient moments and repairing with relative vector error
at most \(1/(100\sqrt n)\) bounds the exceptional fraction for peak
energy \(K/n\) by \(2rn(16h/K)^h\), with \(K=\lceil n^{1/4}\rceil\). At
each key threshold apply the same moment bound to normalized energies
and to coordinate counts. With \(\Delta\) between \(n^{-1/8}\) and
\(2n^{-1/8}\), the additional exceptional fraction is at most
\(4(D+1)(4hK/(n\Delta^2))^h\). Prefixes splitting a tied key lie between
its two adjacent thresholds, giving discrepancy at most \(2\Delta+1/D\).
Choose \(C_A\) so the total is at most
\(\eta=2^{-\lceil A(\log_2 n)^2\rceil}\), treating bounded \(n\)
directly. Use outward-rounded prefix windows and price the actual
squares. At an original cap any verified hit suffices. Otherwise
\(\lfloor\eta S\rfloor+1\) distinct completed negative seed certificates
settle the cap even when cost and coverage are correlated. If this many
searches finish within \(t\), time slicing costs \(O(St)\) after shared
setup. Write \(P_0\) for expected determinant setup and \(\Theta_g(t)\)
for the probability of this completion event at cap \(g\). Doubling the
total budget, trying dyadic cutoffs and retrying with fresh determinants
gives an expected clock polynomial in input bit length and logarithmic
factors times \(\max_{1\le g\le\mu}\inf_{t\ge1}(P_0+St)/\Theta_g(t)\). A
timeout can lower a temporary search cap. Only a certificate or a
verified hit moves a certified endpoint.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SAME_RANK_EUCLIDEAN_SPLIT_PRIME_REDUCTION.md}{Split-prime
matrix repair and original grade gap}

A three-term equation on four cyclic conjugates of the unary phase
\(x/\tau x\) gives at most four original half-field lines. A different
test uses paired Gaussian coefficients in a chosen half-field chart on
each of \(r\) independent field readings. Inspect a joint projected
tuple for \(t\) disjoint nonparallel pairs and \(t-1\) additional
occupied sites. If the physical windows exclude every such tuple through
the original minimum, both rotated views have small support or at most
\(t-1\) exceptions to one direction. A fixed shear makes their two
direction equations independent. Enumerating error masks and recovering
integral readings from \(O_r(t)\) real parameters gives an exact
original shortest word in
\(2^{O_r(\log^2 n)}\operatorname{poly}(\beta)\) for \(t=O(\log n)\),
including the window tests and cached anchor exceptions. Passing these
tests requires \(\mu/s_1=O_r((t+1)\log n)\) even for readings chosen
from the metric. Inputs with linear normalized minimum need another
selection criterion.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/PRESCRIBED_PROFILES_AND_THREE_TERM_EQUATIONS_FOR_THE_HALF_FIELD_PHASE.md}{Phase
equations} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ACQUIRING_THE_SUBGROUP_OF_JOINT_VORONOI_PROJECTIONS_OF_SHORTEST_WORDS.md\#a-two-rotation-test-on-attained-readings}{Joint
windows and rotated reading test}

\subsection{A first word from scalar moments on a product of original
words}\label{a-first-word-from-scalar-moments-on-a-product-of-original-words}

Two moment tests recover an original first. For the scalar test take the
first-containing lattice \(L_0\) and the verified original frame \(A=B\)
from §19J with singular values in \([16,34]\sqrt d\,T\),
\(d=\operatorname{rank}L_0\), \(T\le(16N)^r\sqrt\mu\). Center each
binary digit multiple of each Smith generator of \(L_0/A\mathbb Z^d\),
giving \(m=O_r(N\log(2N))\) columns with \(\|A^{-1}u_j\|_{\infty}\le1/2\).
The product \(At+\sum_j\epsilon_j u_j\), \(\epsilon_j\in\{0,1\}\),
\(|t_i|\le\lceil m/2\rceil+2\), covers every first. Its Smith digits
match the class and its remaining integral translation has coordinates
of magnitude at most \(1+m/2\). Count repeated words with their positive
tape multiplicities.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/RELEVANT_AGREEMENT_CLOSURE.md\#a-quantitative-derivation-bound-independent-of-metric-height}{Original
frame construction}

Clear a common grade denominator and let \(C\) bound the resulting
integral grades, \(W\) the number of tapes. For \(1\le g<C\), set
\(M=C-g\). On the public grid \(0,\ldots,M\), choose the
degree-at-most-\(h\) polynomial \(P\) of least squared norm with
\(P(0)=1\). The endpoint kernel of the Hahn polynomials gives
\(\sum_{j=1}^M P(j)^2=\rho/(1-\rho)\), where
\(\rho=\prod_{j=0}^h(M-j)/(M+j+1)\). Indeed the inverse squared norms of
the orthogonal polynomials normalized at zero telescope to \(1-\rho\).
For \(h<M\), stationarity makes \(P\) orthogonal to lower degrees under
the positive weights \(j\) at \(1,\ldots,M\). Its roots are positive, so
\(|P(t)|\ge1\) for \(t\le0\). At \(h=M\) use \(\prod_{j=1}^M(1-t/j)\).
Taking \(h=\min(M,\lceil\sqrt{2M\log_2(16C^2W)}\rceil)\) makes the
positive-grid squared sum less than \(1/(4C^2W)\).
\href{https://dlmf.nist.gov/18.19\#T1}{Hahn polynomials and their norms}

For an emitted grade \(q\) use \(F_g(q)=q(g+1/2-q)P(q-g)^2\). Every tape
with \(0<q\le g\) contributes at least \(1/2\), zero contributes
nothing, and the total absolute contribution above \(g\) is less than
\(1/4\). Thus the sign of the sum decides the threshold. At \(g=C\) use
\(F_C(q)=q\). Bisect the grade range, then bisect tape intervals, always
retaining a child with positive sum. The last tape gives a shortest
word, including when several words tie. This uses scalar moments through
\(D=O(1+\min(C,\sqrt{C\log(2CW)}))\), without finding all occupied
grades. The public polynomial comes from rational elimination and grid
power sums through \(2h\).

On a binary tree of the sites let \(w\) be the largest cross rank of the
rational Gram of \([A,u_1,\ldots,u_m]\) across a tree edge. At each node
retain moments of the internal grade and a basis of its boundary
readings, assigning weights two and one respectively. The parent grade
adds the two child grades and the cross bilinear term. Independence
factors each resulting moment, including after an interval is
restricted. Leaf power sums and these substitutions give
\((2+D)^{O(w+1)}\operatorname{poly}(\beta,N,\log W,\log C)\) work after
frame and tree setup, including traceback. The rank and the numerical
grade range both enter the clock.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/GRAM_LAYER_TREE_ACQUISITION.md}{Acquisition
of a Gram decomposition tree}

There is also a free prime-field source with literal original sublevels
through the incumbent \(U\). Retain \(L_0\) containing every word
through \(U\) by growing a native span with short quotient words until
short integral dual rows exclude all nonzero projections. On \(L_0\)
acquire nearly orthogonal integral readings \(y=Ax\) and companion
readings \(z=C y\) whose joint rows generate the dual. After subtracting
a sufficiently small positive multiple of \(C^{\mathsf T}C\), the metric
on \(y\) is strictly diagonally dominant. It is a positive sum of
coordinate squares and signed pair squares. Restore the subtracted term
with the corresponding squares of \(z\). The paired-frame equations for
\((y,z)\) have polynomial numerical row norms at fixed native rank.
Choose a numerical prime \(p=\operatorname{poly}_r(N)\) larger than
twice their absolute bounds on the low-energy reading box and large
enough that its pair sums cannot wrap. On \textbf{all}
\(t\in L_0/pL_0\), evaluate the positive sum \(E(t)\) on centered
residues. If \(E(t)\le U\), its reading bounds lift the frame equations
to integer equalities, and the joint integral left inverse gives a
unique \(x\) of grade \(E(t)\). Conversely every original word through
\(U\) has unwrapped readings. This preserves ties and zero after
verified expected quasipolynomial setup. On any prescribed affine
subspace the first \(h\) moments cost
\((dp)^{O(h)}\operatorname{poly}(\beta,h)\) by expanding the sum and
enumerating the joint image of at most \(h\) scalar readings per term.
The degree needed for the endpoint test above is still charged.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/PRIMITIVE_PAIRED_FRAMES.md}{Primitive
paired frames} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/A_POLYNOMIAL_MODULUS_AND_ONE_CUBIC_OUTPUT_AT_THE_ORIGINAL_MINIMUM.md}{Polynomial
modulus and original words}

\textbf{Search by the dimension of the fitted space.} On any finite
source containing an original first, take \(m\) integral linear scores
\(v=Fx\) with a rational left inverse and a bound \(R\ge1\) on \(\|v\|\)
through the incumbent. On a fixed-native-rank input, use the short frame
with its own acquired incumbent or a cheaper one. The certified bounds
\(U f_iG^{-1}f_i^{\mathsf T}\le K^2\) give \(R=\sqrt m\,K\) (round up),
polynomial numerically. For integer original grade \(q\), supply the
joint second moments of \(v,b,qb\) for written features \(b(x)\), with
positive total weight at least one per emitted word. In the full
coefficient box \(|x_i|\le\lceil\sqrt{U(G^{-1})_{ii}}\rceil\), product
power sums supply these moments for polynomial features at their
expanded monomial cost. Regress \(v\) on \((q-g)b\) and let \(C(g)\) be
the unnormalized residual Gram. At grade \(g\) the regressor vanishes,
so \(vv^{\mathsf T}\preceq C(g)\) for each such word.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/TIGHT_ORBIT_READINGS.md}{Original
short scores} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/PHYSICAL_POLYNOMIAL_RITZ_SEARCH.md}{Positive
feature Grams}

A priced path graph with linear feature updates can supply a comparison
form even with highly unequal path multiplicities. For each scalar
query, propagate suffix covector spans backwards and quotient the prefix
rows by their annihilators. At a fixed cutoff retain actual rows in
price order whenever they lie outside \(1+1/L\) times the symmetric
convex hull of earlier rows, with \(L\) the path length. Common linear
transfers give a factor \((1+1/L)^L<3\) for directional support. An
exchange at returned basis coordinate of absolute value above two more
than doubles the absolute determinant. At termination the \(a\) actual
basis rows \(b_i\) give \(H=36a\sum_i b_i b_i^{\mathsf T}\), between the
maximum squared directional reading and \(36a^2\) times that maximum in
every direction. Use \(H\) in the same Schur fit. The volume increase
per retained row in dimension \(w\) is at least a factor
\(1+(2L+1)^{-w}\), so acquisition costs \((2L+1)^{O(w_*)}\) times
polynomial graph and bit work, with \(w_*\) the largest rank encountered
in any directional query, including failed exchanges.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/WEIGHTED_FEATURE_WINDOWS.md}{Feature
windows} ·
\href{https://www.cs.cornell.edu/~rdk/papers/OLSP.pdf}{Awerbuch and
Kleinberg, §2.3}

Set \(S=\max(4R,1)\), \(\tau=1/(100S)\), \(\lambda=(\tau/16)^2\) and
\(P=C(C+\lambda I)^{-1}\). Since
\(\lambda^2t/(t+\lambda)^2\le\lambda/4\) for \(t\ge0\),
\(\|(I-P)v\|\le\sqrt\lambda/2\). Round entries symmetrically with grid
step \(\tau/(100mS)\). The rounded matrix's eigenspace for eigenvalues
at least \(1/2\) lies within projector error \(\tau/(4S)\) of a
computable rational \(h\)-plane \(E\), by rational symmetric eigenvalue
isolation. Every protected \(v\) of grade \(g\) has distance at most
\(\tau\) from \(E\). One computes all required planes without scanning
grades. After dependent nuisance columns are removed, the regression
Gram is generically invertible (at \(g=-1\)). Off its determinant roots,
entries of \(P\) are rational functions of \(g\). Isolate their
crossings of the grid thresholds in \([-1,1]\), processing equality
points and singular grades separately at their actual ranks. The number
of cells and the bit cost are polynomial in the moment data, \(m\) and
numerical \(S/\tau\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/REAL_PARAMETER_FAMILIES_NEAR_AN_ORIGINAL_SHORTEST_WORD.md}{One-parameter
sign cells}

For each integer-containing cell, sweep the coordinate projections of
\(FL\). Intersect each projected lattice with the preceding integer
affine hull times one free coordinate. Keep the hull through the
ellipsoid
\(\|z\|^2/R^2+\operatorname{dist}(z,\operatorname{pr} E)^2/\tau^2\le2\),
using one closest point per parity class. Every protected prefix passes.
Differences between feasible prefixes have norm at most \(S\) and
distance below \(4\tau\) from a space of dimension at most \(h\). In any
\(s\)-minor with \(s>2h\), expansion along that space bounds the
absolute determinant by \(2^s S^h(4\tau)^{s-h}<1\). Integrality forces
the minor to vanish. The parity calls have rank at most \(2h+1\). Reset
each hull from its bounded witnesses. At the last coordinate invert
\(F\) on the hull and solve for its least nonzero original word, if
present. Process cells in grade order until all grades below the best
verified word are covered. At the true minimum its cell must recover a
first. After moment acquisition the cost is \(2^{O(h_*+1)}\) times the
preceding polynomial, where \(h_*\) includes all processed cells through
the minimum, including cells for empty grades.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/PARITY_CVP_FOR_AFFORDABLE_AFFINE_HULLS.md}{Parity-CVP
hulls and prefix search}

First multiplicity can be removed from this last test on the full box.
With \(N\) independent scores \(|v_i|\le K\) through the incumbent, draw
\(w_i\) independently and uniformly from \(1,\ldots,A=8NK+1\). Set
\(c=NAK\), choose an integer \(p>2c\) of polynomial numerical size, and
refine the grade to \(p q+[c+w^{\mathsf T}v]_p\), omitting zero. At a
first the residue is unwrapped. Fix all but one weight. The least value
on each score slice is a line in that weight, and their lower envelope
has at most \(2K\) breakpoints. A union bound gives a unique earliest
word with probability above \(3/4\). One residue counter modulo \(p\)
suffices for the joint moments by summing coordinate powers on
arithmetic progressions and convolving. On every draw, cover refined
grades below \(p\) times the current original incumbent. Even after
isolation, off-grade residuals can give large fitted dimension.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/BIASED_INTEGRAL_ISOLATION_AND_SINGLETON_FIRST_SHELL_CHAMBERS.md}{Bounded
integral isolation}

A primitive polynomial equation in the quartic rotation reading and the
real Hermitian profile gives a complete original-word list at the
universal unary first cap, with polynomially many possible rotation
orbits. On a first-preserving priced graph the equation can come from
the last canonical quotient of the integral feature module. At one
unknown prime, determinants of actual affordable differences identify
the places to try, and testing a saturated enlargement limits the number
of precision steps to logarithmic depth under the bounded chart. A named
profile by itself still leaves a realization problem.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/ONE_QUARTIC_INTEGER_READING_FOR_ORIGINAL_SHORTEST_ORBIT_FIBERS.md\#reading-a-curve-in-the-quartic-and-the-real-profile}{Curve
and prime acquisition} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SHORTEST_PROFILE_ALLOCATION_AUDIT.md\#realized-families-at-one-first-profile}{Realized
first-profile families}

A measured covariance gives another original decision operation. A small
transverse residual can be priced after acquiring both a low-dimensional
plane and a native metric. With literal finite coordinate tables, one
complete physical list per occupied label suffices when its total
prediction error is below the certified threshold. In either case a
complete miss supplies a strict cut at the same query; a failed residual
test leaves the cap open.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/LOW_RANK_DUAL_MOMENTS_AND_ORIGINAL_FIBER_CUTS.md\#physical-residuals-at-the-same-query}{Physical
residuals at the same query}

\section{20. The acquired workflow and original minimum
search}\label{the-acquired-workflow-and-original-minimum-search}

Fix the original incumbent, protected domain, exceptions and budget
before a cap search. A completed affine list decides its closed cap at
the declared confidence, including ties. An inconclusive moment,
covariance or content test leaves its cap undecided. Keep each valid cut
only on its proved domain through its certified ceiling; a primitive-tag
cut protects every first there. If a candidate has grade \(v\), a valid
lower bound \(\gamma\le\mu\) certifies it when \(v-\gamma\) is less than
the original grade spacing.

For Section 6 the metric and objective are fixed before the cap. If
\(\Phi(\mu)\) exceeds one by the stated optimization error on an
occupied first-bearing branch, the test passes at every cutoff through
\(\mu\). Its stored passing cutoff is at least \(\mu\); the completed
scalar lists and original fibers then give a first. A word found by a
different test at this larger cutoff still needs its own optimality
certificate.

Convex optimization, rational normal forms and algebraic extraction have
their stated classical costs. Charge the quantum preparation and
confidence budgets of Chapters 31 and 35, all false branches and every
original fiber. In (47.150) and (47.158) the residue-plane inverse
requires \(b=O(\log N)\) for the strict quasipolynomial bound; the
controlled first and replacement dimensions are four and eight. Equation
(47.166) requires positive labels \(D=O(\log^2N)\). Other ordinary
sections allow dimension \(O(\log^2(2N))\) for a single-exponential
solve. The number of adaptive refinements and the cost of producing
their input banks remain additional. Sections 19D--19I charge all
complete affine decoders, original lifts and height resets; (47.223)
gives the all-target length approximation. Sections 19J--19N give
separate tests with their own support, score or integral-fiber budgets.

Section 19O prices the smaller response count at each path cut. On the
direct original-coordinate source it instead prices the first bidegree
giving a relation on the packed word and ordinal, together with the
actual budget states and cells. Other moment tests pay the scalar degree
and Gram cross rank or the largest fitted dimension through the first
grade. Section 19J prices the centered source after subgroup restriction
and bounds the first signal of the unconditioned low-degree feature
space. A uniform quasipolynomial exact-search bound at the first grade
remains open. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/RESULTS_AND_REMAINING_GAP.md}{current
results summary} gives the explicit resource limits of the proved
algorithms.

\subsection{Sources and attribution}\label{sources-and-attribution-2}

The bounded optimizer and retained-target extension are developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/BOUNDED_INTEGER_GAP_JOINT_TRACE_CERTIFICATES_AND_ORIGINAL_READOUT.md}{Bounded
integer-gap joint trace certificates}. The exact calibration and its
optimal same-cap continuous comparison are in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/DEGREE_FOUR_FINITE_CAP_CERTIFICATES_AND_CONTINUOUS_MEAN_COMPARISON.md}{Degree-four
finite-cap certificates}. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ALL_LEVEL_GRID_SOS_BOUNDARY.md}{all-level
grid-SOS boundary} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/INTEGER_INTERVAL_SPARSE_TENSOR_CERTIFICATES.md}{integer-interval
certificates} are earlier arithmetic antecedents; their whole-coset
degree statements are not silently transferred to additional
source-built chambers.

The scalar completion and balanced-center formulas are in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SCHUR_REDUCTION_OF_JOINT_MEAN_METRICS_TO_ORIGINAL_AFFINE_READOUT.md}{Schur
reduction}, with the current public peer
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/EXACT_UNARY_BALLS_FROM_JOINT_MEAN_METRICS_ON_AFFINE_CAPS.md}{unary-ball
analysis}. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SIMULTANEOUS_CARRY_BOXES_AND_ORIGINAL_LINEAR_EQUATION_GATES.md}{simultaneous
carry-box calculation} keeps the actual index and original metric. The
complete unary decoder is the established
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/AFFINE_AND_PROJECTIVE_BALLS_FROM_SKIPPED_FROBENIUS_STEPS.md}{affine-2g
theorem}.

The quotient list contract and small physical fibers are the public peer
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/DECODING_A_POLYNOMIAL_TAG_ON_THE_LAST_CANONICAL_QUOTIENT.md}{polynomial-tag
last-quotient theorem} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SMALL_PHYSICAL_FIBERS_OF_LAST_QUOTIENTS_OF_CONJUGATE_READINGS.md}{conjugate-reading
fiber theorem}. The exact two-/three-reading module and chamber
covariance above expand
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/CONJUGATE_TAG_MODULES_AND_BOUNDED_CERTIFICATES_ON_ACTUAL_CARRY_CHAMBERS.md}{Conjugate-tag
modules and bounded certificates on actual carry chambers}. The chapter
dependency record preserves its reviewed proof pin and the
editorial-only publication transformation; its operative derivations are
included here.

The fixed-row union of unary lists and the rational whole-weight
hypograph cuts are developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/BOUNDED_CONJUGATE_SCALAR_MENUS_AND_INPUT_AFFINE_MOVE_BANKS.md}{Bounded
conjugate scalar menus and input affine-move banks}, including its
entire-shape appendix. The natural-dual acquisition and quantitative
normalization argument are proved in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/POSITIVE_DUAL_MOMENTS_FROM_AN_AUTOMATIC_SOS_GRAM_BOUND.md}{Positive
dual moments from an automatic SOS Gram bound}. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/LOW_RANK_DUAL_MOMENTS_AND_ORIGINAL_FIBER_CUTS.md}{low-rank
dual proof} supplies the exact fiber and priced-cut operation and robust
support-function search.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/EXACT_INTEGER_GAP_SEPARATION_AND_FLAT_ORIGINAL_WORD_READOUT.md}{Exact
integer-gap separation and flat original-word readout} proves the
complete integer-index oracle and original-coordinate atom/cut
accounting. Flat extension itself is the theorem of
\href{https://cs.newpaltz.edu/~fialkowl/files/kmoment.pdf}{Curto--Fialkow,
Theorems 1.1--1.2}; the multiplication-algebra approach is developed in
\href{https://optimization-online.org/wp-content/uploads/2010/08/2705.pdf}{Laurent--Rostalski,
Theorem 8 and Section 2.2}. The repository's earlier Hankel and
exact-inertia constructions are credited in that analytical source. No
novelty is claimed for flat extraction.

The two new moment-cap mechanisms are proved in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/INVERSE_COVARIANCE_AFFINE_CAP_ORACLES_AND_SCHUR_RESIDUAL_READOUT.md}{Inverse-covariance
affine cap oracles and Schur residual readout} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/CONTENT_NORMALIZED_NATIVE_MOMENT_CAPS_AND_ORIGINAL_WORD_CUTS.md}{Content-normalized
native moment caps and original-word cuts}. Their operative list imports
are the preceding affine-2g theorem and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/A_SKIPPED_FROBENIUS_STEP_AND_THE_COMPLETE_UNARY_BALL_THROUGH_TEN.md}{the
complete integral unary ball through ten}. The deterministic grade-one
terminal uses the prescribed-generator theorem of Lenstra--Silverberg
under the proved ideal equality; the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/HERMITIAN_COVARIANCE_AUDIT.md}{public
Hermitian covariance audit} records its distinction from a general
prescribed-norm or cofactor search. These imports supply complete lists
and their confidence costs; the actual-image, content and old-query
arguments are given above.

The homogeneous-tag inverse and the controlled first projector operation
are developed in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/ONE_HOMOGENEOUS_QUARTIC_TAG_AND_SMALL_RESIDUE_ORIGINAL_FIBERS.md}{One
homogeneous quartic tag and small-residue original fibers} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/A_CONTROLLED_FIRST_PROJECTOR_CUT_AT_RATIONAL_COVARIANCE_RANK_EIGHT.md}{A
controlled first projector cut at rational covariance rank eight}. These
independently reviewed analytical results are locally committed at this
revision. The complete quartic inverse, orbit-score preparation and
real-dyadic four-square compiler remain their explicit operative
predecessors.

The primitive-domain improvement is proved in
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/PRIMITIVE_HOMOGENEOUS_QUARTIC_TAGS_AT_LINEAR_SCORE_MODULUS.md}{Primitive
homogeneous quartic tags at a linear score modulus}. Its local-frame and
two-digit unit-loss antecedent is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/FOUR_BINARY_DIGITS_FOR_QUARTIC_ROTATION_LABELS_AND_SEARCHING_SMALL_RESIDUE_SETS.md}{Four
binary digits for quartic rotation labels}; the complete finite-unit
inverse is the preceding quartic source.

\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/QUERY_SPECIFIC_NATIVE_REFACTORIZATIONS_AND_PROJECTION_OPTIMIZATION.md}{Query-specific
native refactorizations and projection optimization} proves the sharp
PSD-maximization rank and common-field rational approximation.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SIGNED_LOW_RANK_OBJECTIVES_ON_NATIVE_COVARIANCES_AND_PRICED_COMPRESSION.md}{Signed
low-rank objectives and priced compression} supplies the explicit
full-class center, signed optimizer and minimization theorem. Its
compression import is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/TRACE_CONSTRAINED_RATIONAL_COVARIANCE_COMPRESSION_ALONG_THE_DYADIC_TOWER.md}{the
trace-constrained dyadic-tower theorem}. The small-label theorem,
including the complete skew-series lifting and conjugation descent, is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/UNIFORM_SMALL_LABEL_CONJUGATE_KERNELS_BY_SKEW_SERIES.md}{Uniform
small-label conjugate kernels}. None of these composition statements
removes the old-query verification or the separate first-bearing
hypothesis.

Section 19D develops
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/QUASIPOLYNOMIAL_AFFINE_IDEAL_BALLS_AT_EVERY_FIXED_DETERMINANT_MULTIPLE.md}{Quasipolynomial
affine ideal balls at every fixed determinant multiple}. Its
input-derived equation and projective coefficient module come from
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/MULTIPRIME_AFFINE_BALLS_AND_FROBENIUS_READOUT.md}{multiprime
affine-ball interpolation}, using the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/TRACE_BOUND_EXACT_SVP.md\#an-evaluation-lemma-for-the-canonical-filtration}{canonical
evaluation lemma}. The new complete residue cover is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/SINGULAR_MIXED_CONJUGATE_EQUATIONS_AT_BOUNDED_ORIGINAL_SCORE_PRECISION.md}{the
singular mixed-conjugate reader}, whose finite integral-linear backend
is
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/DOUBLING_PRECISION_ON_MIXED_CONJUGATE_EQUATIONS_WITH_A_UNIT_PARTIAL.md}{the
mixed-conjugate precision theorem}. The last affine lift uses the
original target and metric. The certified implementation uses Theorem
B(a) on the narrower residue cosets in Section 19H.

Section 19E develops
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/WEIGHTED_ODD_WITT_BANKS_AND_COMPLETE_GROWING_RADIUS_AFFINE_BALLS.md}{Weighted
odd-Witt banks and complete growing-radius affine balls} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/UNARY_SVP_CVP_APPROXIMATION_FROM_GROWING_RADIUS_LISTS.md}{Unary
SVP and CVP approximation from growing-radius lists}. The actual
coefficient module, Gaussian determinant, rational cutoff and partition
estimates are the earlier
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/global-unconditional-audit-2026-12-06/SHARED_ODD_WITT_INTERPOLATION.md}{shared
odd-Witt interpolation} theorem. The downward-closed Hasse count
composes that acquired bank with the singular reader above. The length
constants in (47.185) are the pinned primary
\href{https://raw.githubusercontent.com/anthropics/formal-math/487d55985d80f85f6b749248c513ec43eae38336/lattices/PaperDefs/P01/PartTwo.lean}{B(b)
and B(c) statements}, with their
\href{https://raw.githubusercontent.com/anthropics/formal-math/487d55985d80f85f6b749248c513ec43eae38336/lattices/PaperDefs/P01/Notions.lean}{rank-explicit
clock and correct-or-reported-failure convention}. The exact and
approximate conclusions use the unchanged original metric.

Section 19H develops
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/COMPLETE_AFFINE_BALLS_IN_EVERY_FIXED_CYCLOTOMIC_MODULE_RANK.md}{Complete
affine balls in every fixed cyclotomic module rank}. Its independent
representative argument and transported deficient chains extend the
joint-image formation beyond curves, retaining the full-source
coefficient module and singular reader above. The constant-accuracy
section transfer uses
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/UNIVERSAL_CYCLOTOMIC_CUBE_SECTIONS_AND_THE_COST_OF_SHORTEST_WORD_SEARCH.md}{the
compact cubic-section construction}. At fixed rank and fixed radius
multiple, a successful run certifies the entire list by classical replay
of its filtration answers.

Section 19I develops the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/GAUSSIAN_SAMPLING_AND_LINEAR_RADIUS_GAIN_FROM_AFFINE_IDEAL_LISTS.md}{Gaussian
affine-list decoder},
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/QUOTIENT_GAUSSIANS_AND_ALL_SUCCESSIVE_MINIMA_AT_FIXED_CYCLOTOMIC_RANK.md}{canonical-quotient
and successive-minimum extension}, and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/HEIGHT_REDUCTION_FOR_CYCLOTOMIC_BALLS_AND_UNIFORM_SUBLINEAR_APPROXIMATION.md}{height
reduction with uniform sublinear approximation}. The primary finite
Fourier contract is Construction 28.3 and Appendix B of
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{the
pinned lattice paper}; the Gaussian mass input is
\href{https://annals.math.princeton.edu/2024/199-1/p01}{Regev--Stephens-Davidowitz,
reverse Minkowski theorem}. The explicit unary factor above substitutes
the already acquired Section 19E cutoff into (47.214); it does not
require the later uniformization.

The quantitative field algorithms, canonical filtration, exact rational
convex implementation, ordinary CVP and complete affine decoding retain
their already proved contracts. This chapter develops the certificate
and natural-moment alternatives together, including their exact original
terminals. It supplies neither arbitrary thin SDP feasibility nor a
universal termination theorem for repeated original cuts. The algorithms
developed here are analytical, not an implemented performance
evaluation.

\clearpage
\setcounter{chapter}{47}
\setcounter{secnumdepth}{2}
\numberwithin{equation}{section}
\part*{Complete proofs and specialized developments}
\addcontentsline{toc}{part}{Complete proofs and specialized developments}
\begingroup
\chapter{Reference theory for exact lattice decoding}
\hypertarget{ref:decoding-theory}{}\label{ref:decoding-theory}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}

\begin{quote}\small\noindent\textbf{Overview.}
We collect the decoding theory for power gadgets and dyadic cyclotomic
ideals. A single power gadget has a polynomial-time exact decoder at
every fixed base and standard digit length. Two strings coupled by a
unit already give NP-complete closest-vector decision at base two.
For shortest vectors we give algorithms controlled by the relation
between base and modulus or by the height of the multiplier. At
variable base, coupled digit systems can represent every invariant
shortest-vector instance of fixed ring rank. For a uniform multiplier
in a negacyclic graph modulo an integer \(Q\), we identify the entire
shortest shell with exponentially high probability for
\(Q\le(1-\epsilon)n/(\pi\mathrm e)\). The ideal chapters derive
a running-time estimate directly from the input basis. For supplied
principal generators, two nonzero coefficients admit a polynomial
closest-vector algorithm. Three coefficients of fixed size suffice for
NP-completeness. For every trinomial of quasipolynomial primitive
height we give a deterministic quasipolynomial shortest-vector algorithm.
A dominant coefficient gives polynomial time in arbitrary support size.
We also recognize hidden rank-one coefficient bases in quantum
quasipolynomial time whenever the squared-metric condition number in
one such basis is at most a fixed constant below \(17+12\sqrt2\).
How do small subfields, Galois symmetries and code structure affect
exact Euclidean decoding in power-of-two cyclotomic rings? We give
the ideal-basis decoder and extend it to hidden subfield metrics,
odd-prime congruences in modules, and graphs defined by two complementary
slopes. At fixed module rank the running time depends on the index of
the submodule recovered from a semilinear isometry. Finding that isometry
uses a bounded-error quantum algorithm. For self-dual negacyclic codes
we characterize the ideal classes that admit coordinate rounding and
determine the Euclidean minima of all 65,536 length-32 codes modulo 193.
A denominator estimate identifies shortest vectors that persist after
deleting checks. For the exact shortest-vector problem at fixed ring
rank and bounded numerical minimum, an explicit construction reduces
the input to an even unimodular lattice at a larger dyadic conductor.
\end{quote}

\section{Which part of the index matters?}\hypertarget{ref:decoding-theory:sec:intro}{}\label{ref:decoding-theory:sec:intro}
This chapter contains the complete shared proofs for power gadgets and
dyadic cyclotomic decoding, followed by the module extensions, hidden
metrics and further reductions. Chapter~\ref{ref:small-carries}
retains the complementary algorithmic foundations and gadget--ideal
comparison from \emph{Small Carries, Large Moduli}. Shared input
fragments occur once in this reference.

Consider an integer vector \(x=(x_0,\ldots,x_{n-1})\) subject to a few
congruences. Given a target \(t\), we seek an admissible vector minimizing
\(\sum_i(x_i-t_i)^2\). For a single congruence modulo \(p\), one can read
the coordinates in order and remember the least cost for each partial sum
modulo \(p\). In a number field even one prime ideal can impose many such
equations. Remembering their joint sum can require exponentially many
states. We ask when most of those equations can be finished and forgotten early.

For a power of two \(n\ge2\), put
\[
   K=\Q(\zeta),\qquad R=\Z[\zeta]=\Z[X]/(X^n+1),\qquad
   \zeta=e^{\pi i/n}.
\]
Multiplication by \(\zeta\) shifts the coefficients and changes the sign
of the coefficient that wraps around. A nonzero integral ideal is a full
sublattice of \(\Z^n\) closed under this shift. A fractional ideal is
a rational multiple of an integral one. Write
\[
   q_0(x)=\sum_{i=0}^{n-1}x_i^2
          =\frac1n\Tr_{K/\Q}(x\bar x),
   \qquad x=\sum_{i=0}^{n-1}x_i\zeta^i .
\]
Indeed, the trace of \(\zeta^{i-j}\) is zero for \(0<|i-j|<n\),
by summing over the odd powers of \(\zeta\). Thus the Euclidean metric
of the coefficients is the normalized metric coming from all complex
embeddings. We use squared distances throughout. The \emph{closest
vector problem} (CVP) asks for one lattice point minimizing
\(q_0(x-t)\). The \emph{shortest vector problem} (SVP) asks for one
nonzero point minimizing \(q_0(x)\).

Every nonzero fractional ideal has a unique factorization
\(I=\prod_P P^{e_P}\) with integer exponents of finite support. Write
\(p(P)\) for the rational prime in \(P\) and set
\[
              M(I)=\prod_P p(P)^{|e_P|}.
\]
If \(P\) has residue field of size \(p^f\), its ordinary ideal norm
\(\N(P)=[R:P]\) is \(p^f\). Its contribution to \(M(P)\) is \(p\).
Two different prime ideals over the same \(p\) each make their own
contribution.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:main}{}\label{ref:decoding-theory:thm:main}
Given a fractional \(R\)-ideal \(I\) in power-basis coordinates, exact
SVP and CVP for any rational target can be solved deterministically in
\(M(I)^{O(1)}\poly(n,\beta)\) bit operations, where \(\beta\) is the
binary input length, including the target. An ideal basis suffices.
The direct recurrence uses \(O(nM(I)^3)\) transitions after local
setup. For one vector an implementation from the basis alone takes
\(nM(I)^2\poly(n,\beta)\) bit operations and requires no ideal factorization.
The power of the unique prime above two can also be treated separately.
Writing \(M_{\rm odd}(I)=\prod_{P\nmid2}p(P)^{|e_P|}\), there is a
factorization-free bound of \(O(nM_{\rm odd}(I)^6)\poly(n,\beta)\).
\end{refDecodingTheorytheorem}

In particular every prime ideal over a polynomial-size rational prime,
and its inverse, admits polynomial-time decoding. The same conclusion
holds for any fixed number of such factors with either sign.
An arbitrary signed power of the prime above two can accompany these
odd factors. For \(O(\log n)\) odd factors above polynomial-size rational primes, counted with multiplicity, the time is
\(2^{O((\log n)^2)}\poly(\beta)\). These bounds concern the numerical
value of the rational prime. A prime given in \(n\) bits can still make
the algorithm exponential. Section~\ref{ref:decoding-theory:sec:hidden} gives a recognition
theorem when the input supplies the action of \(\zeta\) and a Gram matrix.

\paragraph{A product for which a common descent stops.}
In degree \(n\ge4\), take the unique prime \(P_2=(1-\zeta)\) above two
and either prime \(P_3\) above three. The ideal \(P_2P_3\) has
\[
                     M=6,\qquad [R:P_2P_3]=2\cdot3^{n/2}.
\]
It cannot be extended from any proper subfield \(E\) of \(K\).
Indeed, two is totally ramified, so the exponent of \(P_2\) in any
ideal extended from \(E\) is divisible by \([K:E]\). Its exponent
here is one. Yet testing \(P_2\) membership uses just one parity bit.
At \(3\) the coefficients fall into groups of four, each governed by a
single equation in the nine-element field. Read a whole group before
starting another. The decoder now remembers one parity and one of nine
sums, even though the index grows exponentially. Section~\ref{ref:decoding-theory:sec:experiments}
implements this observation through degree 1024. This particular product
also admits a direct rounding decoder because it is similar to the even-sum
lattice, as we show there. An all-odd family in the same section rules out
similarity to any ideal extended from a proper subfield.
The general theorem
explains how to order the coefficients when several primes each demand
a different grouping, and how to account for negative exponents.

The shortest route to the theorem is to read Sections~\ref{ref:decoding-theory:sec:descent}
and~\ref{ref:decoding-theory:sec:basis-trellis}, then Section~\ref{ref:decoding-theory:sec:ramified} for arbitrary
powers of the ramified prime. The first identifies the small equations
imposed by each prime. The second counts the partial sums that can be
completed and constructs them directly from a basis.
Appendix~\ref{ref:decoding-theory:sec:decoder} gives the explicit recurrence on prime
factors, including how to enumerate every tied optimum.

\paragraph{A second way to recognize a small problem.}
Suppose that removing a signed product of odd prime ideals of cost at
most \(X\) leaves a lattice with a symmetry over a standard subfield of
degree \(d\). The symmetry may move the written ideal if multiplication
by a field element brings it back isometrically.
Theorem~\ref{ref:decoding-theory:thm:block-descent} detects this condition from the Gram
matrix and the cyclotomic action. It solves exact SVP and CVP on the
original lattice in \(2^{O(d)} X^{O(1)}\poly(n,\beta)\) time. The
residue degrees of the removed primes and the exponent above two can
all grow with \(n\). Thus \(d,\log X=O(\log^2 n)\) suffice for
quasipolynomial time even with a nonconstant invariant metric.

\paragraph{Relation to earlier work.}
Pan, Xu, Wadleigh and Cheng give orthogonal subfield descent for a
single prime and for general ideals. Their Theorems~5 and~6 concern
SVP, and Remarks~4 and~6 expressly include CVP \cite{ref:decoding-theory:pan}. Their second
algorithm seeks a single field from which the input ideal extends.
Porter, Mendelsohn and Ling also develop common-subfield algorithms for
products and modules \cite{ref:decoding-theory:porter}. Boudgoust, Gachon and Pellet-Mary
use the automorphisms stabilizing an ideal and apply their criterion
to partial Fourier recovery \cite{ref:decoding-theory:bgp}. Their Theorem~3.1 also uses the stabilizer criterion for approximate Hermite-SVP \cite[Theorem~3.1]{ref:decoding-theory:bgp}. In our all-odd example a single
prime factor over a completely split rational prime forces the
stabilizer of the product to be trivial. We give an elementary derivation
of the dyadic prime decomposition in Section~\ref{ref:decoding-theory:sec:descent}. It
uses the order of \(p\) modulo powers of two and groups the power-basis
coefficients by residue class. In the fixed small degrees of earlier
work, exact lattice algorithms already give polynomial dependence on
\(\log p\). Explicit shortest-length formulas for further congruence
classes appear in Cui, Li and Zhuang \cite{ref:decoding-theory:cui}.

The minimum-cost update and the description of a lattice by its possible
states at a cut are classical \cite{ref:decoding-theory:wolf,ref:decoding-theory:forney}.
Section~\ref{ref:decoding-theory:sec:basis-trellis} runs the
algorithm directly from a lattice basis. Integer linear algebra
builds only the states that can be completed. One-dimensional squared
distance transforms \cite{ref:decoding-theory:distance} then evaluate the coefficient
choices on each cyclic subgroup. Our contribution is the bound for the number of
states when the ideals use different subfields. It covers quotients as
well as products, even when no common proper subfield works.

The binary codes used at the ramified prime are repeated-root cyclic
codes \cite{ref:decoding-theory:massey}. Soft-decision decoding for these codes and linear-time
minimum-distance decoding appear in \cite{ref:decoding-theory:lauder,ref:decoding-theory:salagean}.
Section~\ref{ref:decoding-theory:sec:ramified} couples their binary recursion to the two
boundary states of an odd-ideal trellis. Section~\ref{ref:decoding-theory:sec:module-orbits}
uses Frobenius orbits to bound the number of states in higher rank.
Section~\ref{ref:decoding-theory:sec:fixed-rank} uses a semilinear isometry and the index
of the submodule it supplies. In rank one, the recognition step uses
the prescribed-generator algorithm over CM-orders \cite{ref:decoding-theory:lenstra}.
Examples of modular ideal lattices with similarities induced by Galois
automorphisms appear in
\href{https://doi.org/10.1016/j.jnt.2004.10.005}{Bayer-Fluckiger and Suarez, Section~5}.
Appendix~\ref{ref:decoding-theory:sec:graph} treats graph lattices with public multipliers,
including complementary slopes in Section~\ref{ref:decoding-theory:sec:slope-graphs}.

Section~\ref{ref:decoding-theory:sec:jacobi} gives a second use of elementary arithmetic.
There, reduction of a character sum modulo the stated primes and a norm
count give just the piece of the classical Jacobi ideal factorization we
need. Earlier connections between Jacobi sums, ideal generators and
short vectors include \cite{ref:decoding-theory:buhler,ref:decoding-theory:bernard}. The magnitude identity is
classical \cite{ref:decoding-theory:conrad}. Mih\u ailescu already identifies Jacobi sums as shortest
vectors of their ideals \cite[Section~5.1]{ref:decoding-theory:mihailescu}. Bernard and
Ku\v cera give many binary half-sets with explicit Jacobi generators
\cite{ref:decoding-theory:stickelberger}. Tal already uses the prescribed-generator algorithm
to reconstruct Jacobi sums up to a root of unity \cite{ref:decoding-theory:tal}. For our
rounding problem that ambiguity has no effect. After any \(s\) deletions from the designated half-set, the same \(2n\)
shortest vectors persist whenever \(p^s<1.23^n\). This last conclusion
requires a further inequality for denominators.

Prime ideals and their inverses occur in worst-case-to-average-case
research on ideal lattices. The bounds on the absolute ideal norm in
that literature can reach \(n^{O(n)}\) \cite{ref:decoding-theory:felderhoff}. Such a range
can contain fully split primes of exponential size, whereas our
polynomial-time result covers every prime over polynomial-size \(p\).
This identifies instances inside the studied family. A probability
statement about a particular key sampler would require an analysis of
that sampler. For comparison, Liu, Feng and Pan prove NP-completeness
of unrestricted exact decision-CVP even for principal ideals of these
same rings in the coefficient metric \cite{ref:decoding-theory:liu}.

\section{Prime descent in the power basis}\hypertarget{ref:decoding-theory:sec:descent}{}\label{ref:decoding-theory:sec:descent}

Write \(R=\Z[\zeta]\), where \(\zeta\) has order \(2^a\) and \(n=2^{a-1}\).
In the normalized canonical metric the power basis is orthonormal. Indeed,
\(\Tr(\zeta^k)=0\) for \(0<|k|<n\), by summing over the odd powers of
\(\zeta\), and \(\Tr(1)=n\). Thus the squared norm of
\(\sum_{i=0}^{n-1}x_i\zeta^i\) is \(\sum_i x_i^2\).
The same identity holds in each power-of-two cyclotomic subfield with its
own normalized trace.

The subfield reduction for prime ideals and its extension to a common
subfield for products are due to Pan, Xu, Wadleigh and Cheng
\cite[Theorems 5 and 6, Remarks 4 and 6]{ref:decoding-theory:pan}. Porter, Mendelsohn and
Ling develop the decomposition-group method for other cyclotomic
conductors \cite{ref:decoding-theory:porter}. We give the order calculation for each prime
because the decoder uses its individual residue degree and coefficient
partition.

\begin{refDecodingTheorylemma}\hypertarget{ref:decoding-theory:lem:decoder-descent}{}\label{ref:decoding-theory:lem:decoder-descent}
For an odd rational prime \(p\) define
\[
 t_p=\begin{cases}
 \min\{a,v_2(p-1)\},&p\equiv1\pmod4,\\
 \min\{a,1+v_2(p+1)\},&p\equiv3\pmod4 .
 \end{cases}
\]
Set \(h_p=2^{a-t_p}\), \(\xi_p=\zeta^{h_p}\), \(S_p=\Z[\xi_p]\), and
\(d_p=2^{t_p-1}=n/h_p\). For every prime \(P\) of \(R\) over \(p\),
its contraction \(Q=P\cap S_p\) satisfies
\[
 QR=P,\qquad |S_p/Q|=p^{\ord_{2^{t_p}}(p)}\le p^2 .
\]
Contraction is a bijection on the primes over \(p\). For \(p=2\) the same
extension identity and bound hold with \(h_2=1\), \(\xi_2=\zeta\),
\(S_2=R\), \(d_2=n\) and \(Q=P=(1-\zeta)R\).
\end{refDecodingTheorylemma}

\begin{proof}
At conductor \(2^k\), an odd prime is unramified and its residue
degree is the order of \(p\) modulo \(2^k\). One can see this by reducing
the cyclotomic polynomial modulo \(p\). Its roots are the primitive
\(2^k\)-th roots of unity, and the Frobenius orbit of each root has that
order. If \(p\equiv1\pmod4\), the order at \(t_p\) is one. For \(j\ge0\),
\[
 v_2(p^{2^j}-1)=v_2(p-1)+j,
\]
since each successive squaring multiplies the difference from one by
a factor congruent to \(2\bmod4\). If \(p\equiv3\pmod4\), the order at
\(t_p\) is two. Here \(v_2(p^2-1)=1+v_2(p+1)\), and for \(j\ge1\),
\[
 v_2(p^{2^j}-1)=1+v_2(p+1)+(j-1).
\]
Since the order modulo a power of two is a power of two, these
identities show that the order doubles at each conductor doubling
above \(2^{t_p}\).
The ratio of the residue degrees at \(2^a\) and \(2^{t_p}\) is \(h_p\),
which is also the relative field degree. The relative degree formula for
prime ideals gives a single prime above \(Q\), with ramification index
one. At \(2\) total ramification gives the stated prime with residue
field \(\F_2\).
\end{proof}

For any fractional \(S_p\)-ideal \(J\), the free power basis of \(R\)
over \(S_p\) gives
\begin{equation}\hypertarget{ref:decoding-theory:eq:decoder-blocks}{}\label{ref:decoding-theory:eq:decoder-blocks}
 JR=\bigoplus_{j=0}^{h_p-1}\zeta^j J,\qquad
 \left\|\sum_{j=0}^{h_p-1}\zeta^j x_j\right\|^2
       =\sum_{j=0}^{h_p-1}\|x_j\|_{S_p}^2 .
\end{equation}
Indeed, \(\zeta^j\xi_p^k=\zeta^{j+h_pk}\) runs through the entire
power basis as \(0\le j<h_p\) and \(0\le k<d_p\). In particular, \(P^e\)
is the direct sum of \(h_p\) copies of \(Q^e\) for every \(e\in\Z\).
For a single prime power, this identity reduces CVP to independent
targets in the copies, and a shortest vector lies in one copy. A
general exact CVP algorithm \cite{ref:decoding-theory:mv} on a common subfield would still
have a dimension-dependent cost. We instead use the residue field
bound of Lemma~\ref{ref:decoding-theory:lem:decoder-descent} separately at each prime.

\paragraph{Two familiar congruence classes by rounding.}
For \(n\ge4\) and \(p\equiv3,5\bmod8\), the single-prime
case has a shorter solution, consistent with the results of
\cite{ref:decoding-theory:pan,ref:decoding-theory:cui}. For \(p\equiv3\bmod8\), take
\(S'=\Z[\sqrt{-2}]\subset R\), using
\(\sqrt{-2}=\zeta_8+\zeta_8^3\). For \(p\equiv5\bmod8\), take
\(S'=\Z[i]\). In the respective cases \(p\) splits in \(S'\), by
the quadratic character of \(-2\) or \(-1\). Both rings are
norm-Euclidean because rounding both rational coefficients leaves squared
complex modulus at most \(3/4\) or \(1/2\), respectively.
The contraction \(P\cap S'\) consequently has a generator \(g\) with
\(g\bar g=p\), computable by a Euclidean gcd from its lattice basis.
The order calculation above gives \(\N(P)=p^{n/2}\). Since \(g\in P\)
and \(|N_{K/\Q}(g)|=p^{n/2}\), we get \(P=gR\).
Divide the target by \(g\), round its coefficients and multiply back.
For \(P^{-1}\) use \(1/g\) in the same way. This argument also explains
the parity decoder in Section~\ref{ref:decoding-theory:sec:experiments}.

\section{A decoder from the lattice basis}\hypertarget{ref:decoding-theory:sec:basis-trellis}{}\label{ref:decoding-theory:sec:basis-trellis}

We construct a decoder directly from a basis, using the minimum state
spaces for the chosen coordinate order in a lattice trellis
\cite[Part II, Appendix]{ref:decoding-theory:forney}. For a cyclotomic ideal, the subfield
decomposition at each prime bounds the size of those spaces.

Let a full lattice be given by a rational basis in Euclidean
coordinates. Clear its denominators with a common positive integer,
scale the target by the same integer, and write \(\Lambda\subseteq\Z^n\)
for the resulting lattice. Number the coordinates in the chosen order.
Let \(\pi:\Z^n\to T=\Z^n/\Lambda\) be the quotient map. At the cut
after coordinate \(i\), write \(U_i\) for the integral vectors supported
on the first \(i\) coordinates and \(V_i\) for those supported on the
remaining coordinates. Define
\[
 A_i=\pi(U_i),\qquad B_i=\pi(V_i),\qquad S_i=A_i\cap B_i,\qquad
 W=\max_{0\le i\le n}|S_i|.
\]
Thus \(S_0=S_n=\{0\}\). A prefix \(u\in U_i\) extends to a lattice
vector precisely when \(\pi(u)\in S_i\). Its possible suffixes are
exactly the \(v\in V_i\) with \(\pi(v)=-\pi(u)\). Distinct states
therefore have disjoint sets of completing suffixes.

Two integer-matrix operations will be used below. Hermite normal form
gives a triangular basis for a lattice generated by integer columns.
Smith normal form diagonalizes an inclusion of lattices using invertible
integer row and column operations. Its diagonal entries present the
quotient as a product of finite cyclic groups. In particular we can
compute its size without listing its elements. Intersections can be
found by solving \(Bx=Cy\) over the integers for the two input bases.
These operations take polynomial bit time.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:basis-trellis}{}\label{ref:decoding-theory:thm:basis-trellis}
Given the basis and the order, the state groups and their orders are
computable in polynomial bit time. Deterministic exact CVP for an
arbitrary rational target and exact SVP with one witness take
\(O(nW)\poly(\beta)\) bit operations. Here \(\beta\) includes the
basis, order and target. The algorithm uses no ideal factorization.
\end{refDecodingTheorytheorem}

\begin{proof}
Compute \(T,\pi\) in Smith coordinates. The full-rank lattice
\[
 D_i=(U_i+\Lambda)\cap(V_i+\Lambda)
\]
is computable by integer linear algebra. Smith form for
\(\Lambda\subseteq D_i\) represents \(S_i=D_i/\Lambda\) and gives
its order. Enumerate only the representatives of this quotient,
mapping each to its Smith coordinates in \(T\). The larger groups
\(A_i,B_i,T\) need only their presentations.

For a move from \(s\in S_{i-1}\) to \(s'\in S_i\) put
\(g=\pi(e_i)\) and \(m=\ord(g)\), with \(m=1\) for \(g=0\).
The admissible coordinates are the integer solutions of \(vg=s'-s\)
in \(T\). An integer linear system either detects an empty set or
gives one value \(v_0\), in which case the solutions are
\(v_0+m\Z\). Rounding to the target coordinate \(t_i\) gives a
least-cost lift and its cost \((v-t_i)^2\). A path thus spells a
lattice vector when it starts and ends at zero, and the sum of its
coordinate costs is the squared distance. Keeping a least-cost prefix
and a predecessor at every state gives a direct
\(O(nW^2)\poly(\beta)\) algorithm by testing all pairs.

For the faster update, group both state lists by their images in
\(T/\langle g\rangle\), using Smith form. Only equal quotient
labels can be connected. In each group occurring on both sides, choose
one common origin \(r\) from either list. Compute the unique position
\(a\in\{0,\ldots,m-1\}\) of each state \(s=r+ag\) by solving the same
integer system for \(s-r\) and reducing modulo \(m\). Denote input
positions by \(a\), their prefix costs by \(F(a)\), and output positions
by \(b\). At \(b\), put \(z=b-t_i\bmod m\), the rational representative
in \([0,m)\). The new cost is
\begin{equation}\hypertarget{ref:decoding-theory:eq:sparse-trellis-envelope}{}\label{ref:decoding-theory:eq:sparse-trellis-envelope}
 \min_{\substack{a\ \text{in the input list}\\ j\in\{-1,0,1\}}}
      \bigl(F(a)+(z-a-jm)^2\bigr).
\end{equation}
Indeed \(z,a\in[0,m)\), so one of these three copies attains the nearest
periodic distance. For a minimizing pair the chosen coordinate is
\(v=t_i+z-a-jm\). It is an integer congruent to \(b-a\bmod m\).

Sort the finite-cost centres \(c=a+jm\) and the query positions \(z\).
The lower envelope of the parabolas \(F(a)+(z-c)^2\) can now be built
and queried in linear time in the two list sizes. For completeness,
subtract \(z^2\) from every parabola. The resulting lines have slope
\(-2c\) in decreasing order. Store a stack of lines and the first
abscissa at which each is optimal. When inserting a line, pop the last
line while their intersection lies at or before its first abscissa.
Append the new line at the surviving intersection, or at minus infinity
if the stack is empty. Each line is inserted once and removed at most
once. Scan the sorted queries through these intervals and keep one
attaining centre for each query. This is the one-dimensional squared
distance transform \cite{ref:decoding-theory:distance}, applied to sparse lists. The number
of operations after sorting depends only on the number of listed
states, even if \(m\) is much larger.

For SVP set \(t=0\). Keep the least cost among prefixes using a nonzero
coordinate, initialized to infinity, and apply the unrestricted
envelope to those finite costs. The all-zero prefix occurs only at
state zero. From this single additional prefix, try the least-cost
\emph{nonzero} solution of \(vg=s'\) for each attainable \(s'\in S_i\).
For \(s'=0\) one can choose \(v=m\). For \(s'\ne0\) every lift is
nonzero. Take the cheaper of the two updates at each output state,
while retaining the all-zero prefix separately for the next layer.
At the final zero state return the least cost of a nonzero prefix.

The quotient orders, coordinates and lift periods have polynomial bit
length, since \(|T|\) is the absolute determinant of the integral
basis. A common target denominator gives polynomial-bit costs. Each
chosen coordinate differs from its target by at most \(m\), including
the extra SVP lift, so the accumulated costs and the intersections used
in the envelope also have polynomial bit length. Sorting takes
\(O(W\log(2W))\) comparisons per layer, with
\(\log(2W)\le\log(2|T|)\). Integer systems, grouping, state enumeration
and sorting therefore fit the stated bit bound. Keeping one predecessor
and coordinate for each state and layer uses \(O(nW)\) records.
Trace back and undo the initial scaling to obtain the requested vector.
\end{proof}

For a dyadic degree \(n\), write each coefficient exponent
\(0\le u<n\) in binary using exactly \(\log_2 n\) digits. Order the
coefficients by increasing value of the reversed digit strings. For
every power of two \(h\mid n\), the exponents in a fixed class
modulo \(h\) are contiguous in this order, since reversing the bits
moves their common final digits to the front.

\begin{refDecodingTheorycorollary}\hypertarget{ref:decoding-theory:cor:basis-trellis-ideal}{}\label{ref:decoding-theory:cor:basis-trellis-ideal}
In this bit-reversed order a fractional dyadic ideal \(I\) has
\(W\le M(I)^2\). Thus a basis alone
gives one exact SVP or CVP witness in \(O(nM(I)^2)\poly(\beta)\) bit
operations. The decoder can also use the measured width \(W\) on a
particular input.
\end{refDecodingTheorycorollary}

\begin{proof}
Fix a cut and, for any full rational lattice \(L\), write \(L_-\) and
\(L_+\) for its sublattices supported on the left and right. Define
\(C(L)=L/(L_-\oplus L_+)\). For integral \(\Lambda\), sending a
lattice vector to the image of its prefix in \(T\) identifies
\(C(\Lambda)\simeq S_i\). Indeed every state has a completing suffix,
and the kernel consists of the words whose two pieces separately
belong to \(\Lambda\). Common scaling preserves \(C(L)\) up to
isomorphism, so we may choose any clearing scalar in the proof.
For an intersection of full lattices the inclusions give an injection
\[
 C\Bigl(\bigcap_p L_p\Bigr)\ \longrightarrow\ \prod_p C(L_p).
\]
Indeed, if a word maps to zero in every factor, each of its two
pieces belongs to every \(L_p\), and hence to their intersection.

Write \(e_P=v_P(I)\). For each supporting rational prime \(p\),
use the ring \(S_p\) and block parameter \(h_p\) of
Lemma~\ref{ref:decoding-theory:lem:decoder-descent}. Put \(Q_P=P\cap S_p\) for \(P\mid p\).
In \(S_p\) form the integral ideals and fractional ideal
\[
 A_p=\prod_{P\mid p}Q_P^{\max(e_P,0)},\qquad
 B_p=\prod_{P\mid p}Q_P^{\max(-e_P,0)},\qquad J_p=A_pB_p^{-1}.
\]
The lemma gives \(Q_PR=P\). Take \(b_p=\max_{P\mid p}\max(-e_P,0)\)
and let \(D=\prod_p p^{b_p}\). Since \(v_P(p)\ge1\), each
\(L_p=p^{b_p}J_pR\) is integral and supported only over \(p\).
These ideals are pairwise comaximal. Their factorization therefore gives
\[
                    DI=\prod_p L_p=\bigcap_p L_p .
\]
If \(I=R\), every state group is trivial.

By \eqref{ref:decoding-theory:eq:decoder-blocks}, \(L_p\) is the direct sum of the
blocks \(\zeta^j p^{b_p}J_p\), supported on exponents
\(j\bmod h_p\). At most one block meets both sides of the cut.
The other blocks lie in \((L_p)_-\) or \((L_p)_+\) and contribute
trivial cut groups. On a split block remove the common scalar
\(p^{b_p}\) and use the power coordinates of \(S_p\). From
\(A_p\subseteq J_p\) we obtain
\[
  |C(J_p)|\le [J_p:A_p]\,|C(A_p)|
              \le \N(B_p)\,\N(A_p).
\]
The first inequality uses
\((A_p)_-\oplus(A_p)_+\subseteq(J_p)_-\oplus(J_p)_+\).
Here \([J_p:A_p]=\N(B_p)\) by ideal norm multiplicativity, and the
prefix map embeds \(C(A_p)\) in \(S_p/A_p\) because \(A_p\) is integral.
The norms in this estimate are computed in \(S_p\).
Multiplying the bounds from the intersection gives
\[
 |S_i|\le\prod_p\N(A_p)\N(B_p)
       =\prod_p\prod_{P\mid p}|S_p/Q_P|^{|e_P|}
       \le\prod_p\prod_{P\mid p}p^{2|e_P|}=M(I)^2,
\]
where the last inequality is Lemma~\ref{ref:decoding-theory:lem:decoder-descent}.
Theorem~\ref{ref:decoding-theory:thm:basis-trellis} now proves the decoding bound of
Theorem~\ref{ref:decoding-theory:thm:main} directly from the input basis.
\end{proof}

The state bound can be attained for every coordinate order. In degree
four take \(p\equiv3\bmod8\) and a prime ideal \(P\) above \(p\).
Here \(T=R/P\simeq\F_{p^2}\). The four classes of
\(1,\zeta,\zeta^2,\zeta^3\) are pairwise nonproportional over
\(\F_p\), since the only eighth roots of unity in \(\F_p\) are
\(\pm1\). Each half of any middle cut therefore spans \(T\), giving
\(W=p^2=M(P)^2\).

\section{Removing the power of the ramified prime}\hypertarget{ref:decoding-theory:sec:ramified}{}\label{ref:decoding-theory:sec:ramified}

Put \(\pi=1-\zeta_{2n}\) and let \(M_{\rm odd}(I)\) denote the product
in \(M(I)\) over primes above odd rational primes. The valuation at
\((\pi)\) can be handled by a binary code, at a cost independent of its
value apart from input arithmetic.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:ramified}{}\label{ref:decoding-theory:thm:ramified}
Let \(a=v_{(\pi)}(I)\), \(J=\pi^{-a}I\), and let \(W\) be the maximum
cut width of \(J\) in bit-reversed coefficient order. Exact SVP and
arbitrary rational-target CVP on \(I\), with one witness, take
\(O(nW^3)\poly(n,\beta)\) bit operations from a fractional ideal basis.
In particular \(W\le M_{\rm odd}(I)^2\).
\end{refDecodingTheorytheorem}

\begin{proof}
The absolute determinant of the rational column basis equals the
fractional ideal norm. Its \(2\)-adic valuation gives \(a\), since the
unique prime above two has residue degree one. Write \(a=kn+r\) with
\(0\le r<n\). As \(\pi^nR=2R\), compute \(J=2^{-k}\pi^{-r}I\), an
equality of fractional ideals valid also for \(a<0\). The least positive
integer \(d\) clearing the denominators of \(J\) is odd, since \(J\)
is locally the unit ideal at two. Then \(B=dJ\subseteq R\) has odd
index, and coprimality gives
\[
 d\,2^{-k}I=\pi^r B=B\cap\pi^r R .
\]
Scale the target by \(d\,2^{-k}\) as well. These operations have
polynomial bit cost by the determinant bound and \(r<n\).
The widths of \(B\) equal those of \(J\) by invariance under common
scaling, so Corollary~\ref{ref:decoding-theory:cor:basis-trellis-ideal} gives the stated bound.

Modulo \(2R=\pi^nR\), the second membership condition requires the
coefficient parity word to lie in the repeated-root cyclic code
\cite{ref:decoding-theory:massey}
\[
 C_{N,s}=(1+X)^s\F_2[X]/(X^N+1),\qquad N=n,\quad s=r .
\]
Build the basis trellis of \(B\) from Section~\ref{ref:decoding-theory:sec:basis-trellis}.
For each pair of states at a one-coordinate interval its allowed
integer coefficients form either the empty set or \(v_0+m\Z\).
Here \(m\) divides the odd index \([R:B]\). Splitting the progression
by parity gives two progressions of step \(2m\).
Store for each parity the least squared distance to the scaled target
coordinate and an attaining coefficient, found by rounding. For SVP
use target zero and distinguish zero and nonzero coefficients. If a
progression contains zero, its cheapest nonzero lift has magnitude
\(2m\).

For length \(N=2h\), write the parity polynomial as
\(u+X^h v=(u+v)+(1+X)^h v\), with \(\deg u,\deg v<h\).
If \(s\le h\), membership is equivalent to \(u+v\in C_{h,s}\).
If \(s>h\), divisibility by \((1+X)^h\) first forces \(u+v=0\).
Membership is then equivalent to \(u=v\) and \(v\in C_{h,s-h}\).
These relations
pair indices \(j,j+h\), which are adjacent in bit-reversed order.
After pairing, the surviving labels \(j\) are in bit-reversed order
for length \(h\), so the rule applies recursively to adjacent intervals.

For each merged interval keep a table indexed by its two outer trellis
states and its surviving bit \(b\). Minimize the sum of the two child
costs over their common intermediate state and their bits \(b_1,b_2\).
For \(s\le h\) require \(b_1+b_2=b\) in \(\F_2\), and for \(s>h\)
require \(b_1=b_2=b\). For SVP carry the logical OR of the child
nonzero flags. Compatible child paths concatenate, and every admissible
parent path splits into such children. The table therefore records the
exact least cost for its labels. At length one allow either bit for
\(C_{1,0}\) and only zero for \(C_{1,1}\). Require both outer trellis
states to be zero and, for SVP, the flag to be true. Trace back the
attaining choices and multiply the resulting word by \(2^k/d\).

The binary recursion with per-position costs is classical
\cite{ref:decoding-theory:salagean,ref:decoding-theory:lauder}. Here an interval also carries the two boundary
states for the odd ideal, which is what allows the two constraints
to be enforced on the same word.

There are \(n-1\) joins, each examining at most \(W^3\) triples of
states and constantly many bit and flag choices. The leaf tables take
\(O(nW^2)\) pair tests. The periods divide \([R:B]\) before splitting
by parity, so periods, rounded lifts and accumulated rational costs
have polynomial bit length as in Theorem~\ref{ref:decoding-theory:thm:basis-trellis}.
\end{proof}

\paragraph{Allowing a common ideal from a smaller field.}
For the next theorem write \(E=\Q(\zeta^{n/d})\) and \(\pi=1-\zeta\).
\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:ideal-product}{}\label{ref:decoding-theory:thm:ideal-product}
Let \(d\mid n\), \(E=\Q(\zeta^{n/d})\), and \(\pi=1-\zeta\). Suppose the input ideal can be written as
\[
 I=\pi^a(JR)\prod_P P^{b_P},\qquad X=\prod_P p(P)^{|b_P|},
\]
where \(J\) is any fractional ideal of \(E\), \(a\in\Z\), and each \(P\) lies over an odd rational prime \(p(P)\). One shortest vector or one closest vector can be found deterministically in \(2^{O(d)}X^{O(1)}\poly(\beta)\) bit operations. The input basis suffices. A polynomial-time calculation gives a running-time parameter for every \(d\) before decoding begins.
\end{refDecodingTheorytheorem}

\section{The algorithm from an ideal basis}\hypertarget{ref:decoding-theory:sec:profile}{}\label{ref:decoding-theory:sec:profile}

Fix the block dimension \(d\mid n\). Write \(e=n/d\), \(\xi=\zeta^e\), \(E=\Q(\xi)\), \(S=\Z[\xi]\) and \(\rho=1-\xi\). When \(d=1\) these conventions give \(S=\Z\), \(\rho=2\). Sorting the power basis by its exponent modulo \(e\) writes each element uniquely as
\[
          x=\sum_{j=0}^{e-1}\zeta^j x_j,\qquad x_j\in E,\qquad
          q(x)=\sum_{j=0}^{e-1}q_E(x_j).
\]
Here \(q_E\) is the sum of the squares of the \(d\) coefficients in \(S\)'s power basis. These are orthogonal groups of coordinates, yet membership in \(I\) usually couples them.

\paragraph{What to do with the prime above two.}
The polynomials \(X^n+1\) and \(X^d+1\) become Eisenstein at two after the substitution \(X\mapsto X+1\). Thus two is totally ramified, \(\pi\) and \(\rho\) generate the respective primes, and \(\rho R=\pi^e R\). If \(B\) is the rational column basis of \(I\), the number
\[
        r=v_2(|\det B|)\bmod e,\qquad 0\le r<e,
\]
is the residue of its exponent at \(\pi\), since this prime has residue field \(\F_2\). Form \(V=\pi^{-r}I\). Project its columns onto the coefficient block \(j=0\), and let \(A\) be their integer span in \(E\). This is an \(S\)-ideal because projection commutes with \(S\). Multiplication by \(\zeta\) permutes the block projections of \(V\), with the \(S\)-unit \(\xi\) at the wrap. Hence every projection is \(A\), and \(V\subseteq AR=\bigoplus_j\zeta^j A\).

\begin{refDecodingTheorylemma}\hypertarget{ref:decoding-theory:lem:binary-separation}{}\label{ref:decoding-theory:lem:binary-separation}
The index of \(V\) in \(AR\) is odd, and \(I=V\cap\pi^r AR\).
\end{refDecodingTheorylemma}
\begin{proof}
At two the exponent of \(V\) is \(e k\) for some integer \(k\). There \(V=\rho^kR\), and its block projection is \(\rho^k S\), with all three lattices understood locally. This follows also by expressing a basis of \(\rho^kR\) in the displayed direct sum. Localizing a projection commutes with taking its image. Thus \(V\) and \(AR\) coincide at two. At every odd prime \(\pi\) is a unit and \(V\subseteq AR\). The two sides of the claimed equality are equal after localization everywhere, which proves it.
\end{proof}

\paragraph{How much must pass through a cut?}
Order the \(e\) blocks by reversing the \(\log_2 e\) binary digits of \(j\) and sorting the resulting integers. For \(e=8\) the order is \(0,4,2,6,1,5,3,7\). At any cut let \(U_-,U_+\) denote the spans of the blocks on its two sides. For a fractional lattice \(L\) define
\[
  C(L)=L/\big((L\cap U_-)\oplus(L\cap U_+)\big),\qquad
  W_d(I)=\max_{\text{block cuts}} |C(V)|.
\]
Include the two endpoint cuts, of size one. All quantities in this formula come from the input basis. Hermite normal form computes sums, images and integer kernels of lattice maps after common denominators are cleared. Smith normal form computes the order of a finite lattice quotient from its invariant factors. These operations have polynomial bit cost. In particular one can compute every \(W_d(I)\) without generating any elements of a large quotient.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:profile}{}\label{ref:decoding-theory:thm:profile}
For every fractional \(R\)-ideal the deterministic cost at degree \(d\) is
\[
                   2^{O(d)}\, e W_d(I)^3\poly(\beta).
\]
It returns an exact SVP or CVP witness. In particular \(d,\log W_d(I)=O((\log\beta)^c)\) for any fixed \(c\) is a directly testable sufficient condition for quasipolynomial time. All \(1+\log_2 n\) choices of \(d\) may be run in parallel or interleaved to obtain the best bound.
\end{refDecodingTheorytheorem}

\begin{proof}
Take the finite additive quotient \(T=AR/V\) and let \(\varphi:AR\to T\) be the quotient map. A partial word to the left of a cut can be completed to a vector of \(V\) exactly when its image lies in
\[
             \mathcal S=\varphi(AR\cap U_-)\cap\varphi(AR\cap U_+).
\]
The sign of the completing suffix is immaterial for the subgroup. Sending a vector of \(V\) to the image of its prefix gives a surjection onto \(\mathcal S\) with kernel \((V\cap U_-)\oplus(V\cap U_+)\). Thus the group just computed is the set of states we need. Two prefixes in the same state admit identical suffixes. To construct the representatives, intersect the two lattices \((AR\cap U_\pm)+V\) and take the quotient by \(V\) using Smith form. Only this last quotient has to be enumerated.

\emph{Price a single block.}
A transition from state \(s\) to state \(s'\) in block \(j\) uses a coefficient \(z\in A\) satisfying \(\varphi(\zeta^j z)=s'-s\). Fix also the residue \(b\) of \(z\) in \(A/\rho A\simeq\F_2\). This quotient has order two because multiplication by \(\rho=1-\xi\) has determinant \(\mathrm N_{E/\Q}(1-\xi)=2\) on any rational basis, obtained by evaluating \(X^d+1\) at one. These are linear congruences on a basis of \(A\). Their solutions are empty or a translate of the full lattice \(\{z\in\rho A:\zeta^j z\in V\}\). In the latter case solve exact degree-\(d\) CVP for that translate and the projected target. Its rational coefficient basis and target suffice for the deterministic \(2^{O(d)}\poly(\beta)\) exact lattice algorithm of Micciancio and Voulgaris \cite{ref:decoding-theory:mv}. Retain one minimizing block and its cost. For SVP take target zero and keep separate entries for a zero and a nonzero block. When a translate contains zero it is the lattice itself, where the best nonzero choice is given by degree-\(d\) SVP.

\emph{Enforce the remaining binary condition.}
In \(AR/\rho AR\) the \(e\) residues just recorded form a word in \(\F_2[X]/(X^e+1)\). Indeed, multiplication by \(\zeta\) shifts them cyclically, with wrap factor \(\xi=1\bmod\rho\). The image of \(\pi^r AR\) is the ideal generated by \((1+X)^r\). Since \(\rho AR=\pi^e AR\subseteq\pi^r AR\), testing this binary word suffices.

For length \(N=2h\), write a word as \(u+X^h v=(u+v)+(1+X)^h v\), with \(u,v\) of degree less than \(h\). If \(r\le h\), it suffices to apply the length-\(h\) divisibility test with exponent \(r\) to \(u+v\). If \(r>h\), first \(u=v\), then the exponent on \(v\) is \(r-h\). In bit-reversed order each pair of positions \(j,j+h\) is adjacent and the resulting positions are in bit-reversed order again. For fixed outer states and a proposed new bit, minimize the sum of the two child costs over their shared middle state and over their two bits subject to this rule. Concatenation preserves the transitions, so induction gives the least cost on each interval. At length one require zero if the remaining exponent is one and allow either bit otherwise. The outer states are zero. For SVP carry the logical OR of the nonzero flags and require it at the end. Following the stored choices returns the original coefficient vector, with no nonisometric rescaling of the target.

There are \(O(eW_d^2)\) leaf pairs and \(O(eW_d^3)\) triples at the joins. Periods, targets and branch costs have polynomial bit length by integer determinant bounds and a common denominator for the rational input. The binary recursion is the classical recursion for repeated-root codes \cite{ref:decoding-theory:salagean,ref:decoding-theory:lauder}. Its two boundary states here enforce the odd-index lattice on the same vector.
\end{proof}

\section{An arithmetic bound for the measured width}\hypertarget{ref:decoding-theory:sec:cost}{}\label{ref:decoding-theory:sec:cost}

Let \(\mathfrak q\) run through the odd prime ideals of \(S\). For each one, take all exponents \(v_P(I)\) at primes of \(R\) over \(\mathfrak q\), including zeros. Let \(m_{\mathfrak q}\) be a median of this finite list. Define
\[
  \Delta_d(I)=
    \sum_{\mathfrak q\ {\rm odd}}\log p(\mathfrak q)
       \sum_{P\mid\mathfrak q}|v_P(I)-m_{\mathfrak q}|.
\]
Here and below logarithms inside exponential bounds are natural. If three primes over \(\mathfrak q\) have a common exponent \(k\) and a fourth has exponent \(k+1\), the entire group contributes \(\log p(\mathfrak q)\), for every integer \(k\). In general \(\Delta_d(I)\) is exactly the least \(\log X\) possible in Theorem~\ref{ref:decoding-theory:thm:ideal-product} at this \(d\). Indeed, extension from \(S\) adds a common exponent at every prime over an odd \(\mathfrak q\), and a median minimizes the sum of absolute differences. At two the free exponent \(a\) accounts for the remainder. These medians explain the running time; computing them is unnecessary.

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:median}{}\label{ref:decoding-theory:prop:median}
At every \(d\), \(\log W_d(I)\le 2\Delta_d(I)\). Consequently the deterministic cost is \(\exp(O(d+\Delta_d(I)))\poly(\beta)\).
\end{refDecodingTheoryproposition}

\begin{proof}
First recall the local subfields used in prime-ideal descent \cite{ref:decoding-theory:pan}. Write \(2n=2^\ell\). For an odd rational prime \(p\), put
\[
 t_p=\begin{cases}
  \min(\ell,v_2(p-1)), &p=1\bmod 4,\\
  \min(\ell,1+v_2(p+1)), &p=3\bmod 4,
 \end{cases}
 \quad h_p=2^{\ell-t_p},\quad S_p=\Z[\zeta^{h_p}].
\]
At conductor \(2^{t_p}\), \(p\) has residue degree \(f_p\le2\). Indeed the roots of the cyclotomic polynomial are the primitive roots of that order, and Frobenius acts by raising them to \(p\). Above this conductor the multiplicative order of \(p\) doubles at every step. For \(p=1\bmod4\), successive squaring increases \(v_2(p^{2^j}-1)\) by one each time. For \(p=3\bmod4\), start with \(v_2(p^2-1)=1+v_2(p+1)\) and apply the same argument. The total increase of residue degree equals the relative field degree \(h_p\). Thus each prime \(Q_P=P\cap S_p\) above \(p\) has just one extension \(P=Q_PR\), and \(|S_p/Q_P|=p^{f_p}\).

Take an \(S\)-ideal \(B\) whose odd valuations are the chosen medians and whose valuation above two is \((v_\pi(I)-r)/e\). The ideal \(H=V/(BR)\) has trivial valuation at two and odd valuations \(c_P=v_P(I)-m_{P\cap S}\). For a block cut, \(C(V)\) and \(C(H)\) have the same order. To see this, work at a rational prime \(p\), allowing denominators prime to \(p\). The ideal \(B\) has a single generator over \(S\otimes\Z_p\), a product of discrete valuation rings. Multiplication by that generator identifies the localizations of \(H\) and \(V\) and preserves each block space \(\zeta^j E\otimes\Q_p\). Taking the intersection with a support space means taking the kernel of a coordinate projection, which commutes with localization. Therefore the \(p\)-parts of the cut groups agree for every \(p\). This argument also works when \(B\) and \(H\) share a prime.

It remains to bound the \(p\)-part for \(H\). In \(S_p\) put
\[
     U=\prod_{P\mid p}Q_P^{\max(c_P,0)},\qquad
     D=\prod_{P\mid p}Q_P^{\max(-c_P,0)},\qquad J=UD^{-1}.
\]
At \(p\), \(H\) agrees with \(JR\). This last ideal is a direct sum of the \(h_p\) lattices \(\zeta^i J\) supported on exponents congruent to \(i\bmod h_p\). Reverse all the bits of a full coefficient exponent. The low bits specifying any congruence class modulo a power of two now come first. Thus each of these \(h_p\) supports is an interval. The cut after any of our degree-\(d\) blocks is a cut in this same full order. At most one of the \(h_p\) intervals can meet both sides. For that interval,
\[
      |C(J)|\le[J:U]\,|C(U)|\le {\rm N}(D)\,{\rm N}(U)
            =p^{\,f_p\sum_{P\mid p}|c_P|}.
\]
The first inequality follows by using the supported sublattices of \(U\subset J\) in the denominator. The second follows because the prefix of a word of the integral ideal \(U\), taken modulo \(U\), embeds its cut group into \(S_p/U\). Norms here are indices in \(S_p\). The other intervals contribute one. Multiplying over the odd primes proves the sharper inequality
\[
     \log W_d(I)\le \sum_{p\ {\rm odd}} f_p\log p\sum_{P\mid p}|c_P|.
\]
There is no contribution at two by Lemma~\ref{ref:decoding-theory:lem:binary-separation}. Since \(f_p\le2\), this proves the proposition. In the decomposition of Theorem~\ref{ref:decoding-theory:thm:ideal-product}, the exponents of the proposed subfield ideal \(J\) are possible trial medians. Their total deviation is \(\log X\), so the minimizing medians give \(\Delta_d(I)\le\log X\). Applying Theorem~\ref{ref:decoding-theory:thm:profile} gives the claimed bit bound.
\end{proof}

\paragraph{Reading the congruence criterion.}
For \(2\le d<n\), the local ring \(S_p\) is contained in \(E\) whenever \(p\not\equiv1\bmod 4d\) and \(p\not\equiv-1\bmod 2d\), by the formula for \(t_p\). Each prime over such a \(p\) is extended from \(E\), so it contributes zero to \(\Delta_d\) whatever its exponent. There are \(2d-3\) allowed odd classes out of \(2d\) modulo \(4d\). Taking \(d=16\) proves the assertion in the introduction. Taking \(d\) of order \(\log n\) permits a fraction \(1-O(1/\log n)\) of rational congruence classes at polynomial cost for the descended part. At the exceptional primes the valuation formula still allows arbitrary shared exponents.

\section{Where the gain occurs}

\paragraph{An infinite family for which common descent stops.}
For each \(b\ge2\), put \(n=2^{2b-1}\). Choose primes \(p\equiv1+2^b\bmod 2^{b+1}\) and \(q\equiv1\bmod 2n\), both polynomial in \(n\). Linnik's theorem supplies them \cite{ref:decoding-theory:linnik}. Take any one prime \(P\) above \(p\) and any one prime \(Q\) above \(q\). Here \(p\ne q\). The residue degree of \(P\) is \(2^b\), while its local subfield in the proof of Proposition~\ref{ref:decoding-theory:prop:median} has degree \(2^{b-1}\). Thus both grow on the order of \(\sqrt n\). The index of \(PQ\) is \(p^{2^b}q\). With \(d=1\) and \(X=pq\), Theorem~\ref{ref:decoding-theory:thm:ideal-product} gives polynomial time, for every target.

The ideal \(PQ\) cannot even be similar as a Euclidean lattice to a coefficient-metric ideal extended from a proper subfield \(F\). If it were similar to \(JR\), its squared scale \(c\) would be rational, by evaluating on a pair of corresponding nonzero rational vectors. The Gram determinants would give
\[
             (p^{2^b}q)^2=c^n {\rm N}_{F/\Q}(J)^{2[K:F]}.
\]
The \(q\)-valuation on the left is two. On the right it is divisible by four since \(4\mid n\) and \([K:F]\) is even. This identifies a gain in the guaranteed algorithmic class without assuming a lower bound for other algorithms.

\paragraph{Products formed from random rational primes.}
Fix \(c>0\). Draw \(k=\lceil(\log n)^3\rceil\) independent rational primes uniformly from \([n^c,2n^c]\). Over each draw choose any one prime ideal with either sign. With probability \(1-n^{-\Omega_c(1)}\), their product admits deterministic decoding in \(\exp(O_c(\log^2 n))\poly(\beta)\) while failing to extend from the standard field of degree \(d\), where \(d\) is the first power of two at least \((\log n)^2\).

The three exceptional classes modulo \(4d\) have total probability \(3/(2d)+O_{c,A}((\log n)^{-A})\) for any fixed \(A\), by the Siegel--Walfisz theorem on primes in progressions \cite{ref:decoding-theory:sw}. Its uniformity applies since \(4d=O_c((\log(n^c))^2)\). The binomial count of exceptional draws has mean \(\Theta(\log n)\). The Chernoff inequalities put it between positive constant multiples of \(\log n\) with the stated probability. The probability of a repeated prime is \(O_c(k^2\log n/n^c)\). Each exceptional draw costs at most \(O_c(\log n)\) in \(\Delta_d\). It also prevents extension from this field when the primes are distinct. Indeed the relative Galois group consists of residues \(1\bmod 2d\), whereas the subgroup fixing the prime is generated by \(p\) modulo \(2n\). In the class \(p=1\bmod4d\), its powers miss \(1+2d\bmod4d\). In the other two exceptional classes, odd powers are \(-1\bmod 2d\) and even powers are \(1\bmod4d\). Thus the selected prime has a distinct conjugate above its contraction, with exponent zero. The same obstruction applies to every smaller standard field.

\paragraph{Sampling prime ideals by norm gives a different answer.}
For comparison take \(B=n^{cn}\) and sample uniformly from the prime ideals of \(R\) of absolute norm at most \(B\). All but a proportion \(O_c(n\log B/\sqrt B)\) lie over completely split \(p>\sqrt B\). Every other prime ideal here lies over some \(p\le\sqrt B\), with at most \(n\) choices over each. The total count is \(\gg B/\log B\), already from the \(n\) primes above each rational prime \(p\le B\) congruent to one modulo \(2n\). Siegel--Walfisz applies since \(2n=O_c(\log B)\). For a split prime \(P=(p,\zeta-\omega)\), any power-basis coefficient maps onto \(\F_p\) by evaluation at \(\omega\). Both sides of every interior block cut therefore give the entire syndrome group, and \(W_d(P)=p\) for every \(d<n\). At \(d=n\) the local problem has dimension \(n\). Thus the width criterion gives no typical quasipolynomial guarantee in this absolute-norm window. The exact complexity of these inputs remains open.

\section{Exact computations in ideals}\hypertarget{ref:decoding-theory:sec:checks}{}\label{ref:decoding-theory:sec:checks}

\paragraph{One missing evaluation in a split fiber.}
Let \(n=kd\) be a power of two, \(k\ge2\), and let \(p\equiv1\bmod 2n\) be prime.
In the supplied coefficient basis impose the checks at all but one of the
\(k\) lifts of a root \(\alpha\) of order \(2d\). Write \(r\) for the omitted
root, \(r^k=\alpha\), and \(H=\{z\in\Z^d:z(\alpha)=0\bmod p\}\).
If its squared minimum \(\eta\) satisfies \(\eta<2k-1\), the entire shortest
shell is obtained by placing each shortest vector of \(H\) in each of the
\(k\) packets. This takes \(2^{O(d)}\poly(n,\beta)\) classical time, including
the original-coordinate output.

Indeed, write \(f(X)=\sum_{i<k}X^iz_i(X^k)\). Fourier inversion on the
fiber gives \(z_i(\alpha)=tr^{-i}\), where \(t=f(r)/k\bmod p\). For
\(t=0\) the packets form the orthogonal sum of \(k\) copies of \(H\).
For \(t\ne0\) all packets are nonzero. Their evaluations occupy distinct
cosets of \(\langle\alpha\rangle\), whereas every signed coordinate unit
evaluates into that subgroup. Thus at most one packet costs one and the
total squared length is at least \(2k-1\). To list the child shell, solve
one closest-vector problem in each nonzero class of \(H/2H\) in rank
\(d\) \cite{ref:decoding-theory:mv}, retaining both signs at the least squared length.
Two nonantipodal minima in the same class would have nonzero half-sum and
half-difference in \(H\) whose squared lengths add to \(\eta\).

This gives a complexity comparison with the syndrome table of
Theorem~\ref{ref:decoding-theory:thm:profile}. At any interior cut in packet order its
width for these \(k-1\) checks is exactly \(p\). The evaluation matrix has a one-dimensional
kernel generated by \((r^{-i})_{i<k}\), with every entry nonzero. Thus
the columns on either side of the cut are independent and their two
spans intersect in a line. Every value on that line is attainable since
each packet evaluation is surjective. For an infinite family, take
\(k=2^{2^j}\), \(d=\log_2 k\) and a fixed admissible integer Linnik exponent \(L\).
With \(M=2^{\lfloor d\log_2 k/(4L)\rfloor}\), the least prime
\(p\equiv1\bmod M\) satisfies \(M<p\ll M^L\) \cite{ref:decoding-theory:linnik}, and
\(2n\mid M\) for large \(j\). Two distinct vectors in
\(\{0,\ldots,\lceil p^{1/d}\rceil\}^d\) have the same child evaluation,
so \(\eta\le d\lceil p^{1/d}\rceil^2=O(d\sqrt{k})<2k-1\).
The shell algorithm therefore takes polynomial time on these supplied
inputs, given \(p\) and \(r\). A decoder that materializes every attainable
syndrome at a packet cut stores \(p=2^{\Theta((\log n)^2)}\) entries.
Here even \(\eta<k\) eventually, so the earlier
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/PAIRED_SWITCH_PLACEMENT.md#successive-child-ideals-through-a-fixed-search-radius}{support test on child ideals}
also recovers the shell. The signed-unit bound adds the interval
\(k\le\eta<2k-1\).

When \(k=4\) and \(\eta\ge7\), one can test mixed packets through any
cap \(B\le\eta\) without scanning \(p\) residues. At least one of the
pairs \((z_0,z_1),(z_2,z_3)\) costs at most \(\lfloor B/2\rfloor\).
Multiplication by \(X^2\) moves the second pair into the first position,
with a common signed rotation. In rank \(2d\) enumerate the first pairs
\((u,v)\) through this cap with \(v(\alpha)=r^{-1}u(\alpha)\).
For each orbit of \(t=u(\alpha)\ne0\) under multiplication by \(\alpha\),
retain a cheapest pair and its actual \(t\). Two rank-\(d\) closest-vector
queries price the other packets at \(r^{-2}t,r^{-3}t\). Every choice in
those cosets completes the pair and the four costs add. If the least sum
on every such orbit exceeds \(\eta\), taking \(B=\eta\) certifies the
entire shell, including possible ties at the endpoint.

\paragraph{Finite computations.}

For \(k=4,d=16\), the test at \(p=65{,}537\) gives \(\eta=5<7\).
Here the child evaluation coordinates are the powers of two up to a
signed permutation. A relation of cost five represents twice one power
by another; no sum of distinct signed powers in this range vanishes
modulo \(65{,}537\). At the least prime above \(2^{40}\) congruent to
one modulo 128, \(p=1{,}099{,}511{,}628{,}161\), the child minimum is
52. The rank-32 search through 26 found 227,328 nonzero pairs. Its
7,104 residue orbits required 7,104 third-packet queries and 416
fourth-packet queries. None completes a mixed word through 52.
In both examples the 32 shortest child words lift to exactly 128
shortest original vectors.

\begin{center}
\begin{tabular}{lrr}
\toprule
Rank-64 method & \(p=65{,}537\) & \(p=1{,}099{,}511{,}628{,}161\)\\
\midrule
Packet shell, supplied cap & 0.178 s & 5.916 s\\
Packet shell, cap from child & 0.263 s & 5.341 s\\
Full-rank enumeration, complete shell & 0.340 s & timeout\\
\texttt{fplll}, one shortest vector & 0.316 s & timeout\\
\bottomrule
\end{tabular}
\end{center}
The first and third rows received the same closed cap and used the
same C++17 integer enumeration code. The second row first solved
rank-16 SVP to obtain its own cap. The full-rank search used sign
symmetry and an LLL-reduced basis. The last row is an independent
\href{https://github.com/fplll/fplll/blob/5.5.0/fplll/main.cpp#L255-L258}{proved-mode SVP search}.
Times are medians of three serial runs on an Apple M5 from process
launch through original-coordinate verification. The separate
cap-discovery series ranged from 4.57 to 10.87 seconds on the larger
prime. One-time compilation is excluded. A timeout ended that method's
trials after 15 seconds of search. With additional BKZ-20 preprocessing
(up to four tours), both full-rank methods again reached the cutoff on
the larger prime.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/punctured-compare.json}{Inputs, preprocessing, node counts and individual runs.}

For a direct test of Theorem~\ref{ref:decoding-theory:thm:profile}, take \(n=8\), \(d=2\), \(i=\zeta^4\), and \(P=(17,\zeta-3)\). From a changed integer basis the program extracted the two-dimensional projection, computed the cut widths, and decoded a shortest vector and a closest point. The CVP target for both ideals was \((9,-13,18,4,-17,11,7,-3)/11\). Independent enumeration in the original eight-dimensional metric agreed with the following squared lengths.
\[
\begin{array}{lrrrr}
\toprule
 I & r & W_d & \text{minimum (multiplicity)} & \text{target distance}\\
\midrule
 \pi(2+i)P & 1 & 17 &20\ (80)&838/121\\
 \pi^{-5}(2+i)^{-1}P^{-1}&3&17&1/17\ (16)&302/10285\\
\bottomrule
\end{array}
\]
Both closest points were unique. Every interior cut had width 17. The small-block implementation uses certified finite enumeration for the local searches. The uniform dimension bound in the theorem uses \cite{ref:decoding-theory:mv}.

A separate test measured the widths without decoding. At \(n=32,d=4\) we used exponent \(-11\) at two, the extended factor \((2+\zeta^{8})^{37}\), and three further prime exponents \(+1,+1,-1\) above \(17,193,257\), respectively. The first of these lies over the same rational prime as the extended factor. The basis gave \(r=5\) and successive interior widths
\[
     843217,\ 49601,\ 843217,\ 49601,\ 843217,\ 49601,\ 843217 .
\]
The local congruences give the same pattern. The checks at 193 and 257 cross every interior cut, while the check at 17 crosses every other one. The factor with exponent 37 makes no contribution to these widths.

Two larger examples illustrate what the complexity bound measures. In degree 64 the all-odd product \((17,\zeta^8-3)(257,\zeta-9)\) had a unique closest point at squared distance \(9949/961\) with 4,369 states at the peak. An independent search enumerated candidates inside the eight smaller blocks and joined them at 257. It found the same answer and was faster on this target. In degree 1024 a prime of index \(97^{64}\) gave squared distance \(124484/961\) with 16 ties. Exact enumeration in the 64 local blocks agreed. The latter example already admits single-prime descent. It illustrates the distinction between the absolute norm and the local state count.

At rank 1024 a second comparison used primes congruent to \(63\bmod128\).
After descent to degree 64, a fixed involution reduces a possible
improvement to two rank-32 words with matching parity. One method
enumerates the entire partner ball. The other searches only parity
classes requested by actual light words, using their costs to tighten
the partner radius. At the first 160-bit prime in this progression the
two C++ searches visited 502,146,464 and 13,617,107 partner nodes
respectively. Enumeration took 44.05 and 1.00 seconds. Including
basis preparation and verification at all 32 original places, the runs
took 46.90 and 3.47 seconds and certified squared minimum 4,095.
The corresponding 128-bit runs certified 1,068 in 60.61 and 8.27 seconds
overall. These totals exclude prime selection and compilation.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/prime-parity-controls.json}{Matched inputs, node counts and timing boundaries.}

At smaller prime height, direct enumeration of sparse coefficient
vectors won on all four 16-bit rank-2048 controls. At \(p=36{,}607\)
it took 0.069 seconds against 2.778 seconds for selective parity
search, with squared minimum six verified at all 128 conjugate places.
These times cover search alone. At such small squared lengths the
direct support search has few coefficients to assign.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/prime-low-controls.json}{Four low-height controls.}

At the 42-bit prime 2,199,023,265,793, imposing 15, 31 and 63
evaluations gives full coefficient ideals at ranks 256, 512 and 1,024.
All three squared minima are 55, with 512, 1,024 and 2,048 signed
shortest vectors. The evaluations constrain every packet residue to a
common scalar multiple of one known vector. Pricing a nonzero scalar
excludes mixed packets through 55. The zero scalar reduces to an
exact rank-16 search.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/multi-evaluation/README.md}{Defining equations, full HNFs and shell replay.}

\paragraph{Official Darmstadt ideals.}\phantomsection\hypertarget{ref:decoding-theory:bench:darmstadt}{}\label{ref:decoding-theory:bench:darmstadt}
On the rank-256, conductor-512, seed-zero input, the shortest vector listed
on 16 December 2026 was Niharika Gauraha's, of squared length 601,161,490.
Our vector has squared length 299,135,891, a reduction of 50.24\%
in squared length and 29.46\% in length. A search from the organizer
basis took 739.31 CPU seconds through its 192-row reduction and stock
sieve readout. Correcting pairs from its terminal database took a further
30.94 GPU seconds. Re-emitting that database for the experiment cost
60.52 native CPU seconds. On seed one the final sieve returned 284,528,569
between 45.47 and 63.20 native CPU seconds. The required stages took
749.17 CPU seconds, or 968.69 including three earlier diagnostic runs. Global optimality remains open.

A shorter schedule starting from the two organizer bases first beat
601,161,490 in 160.01 and 147.92 CPU seconds (586.86 and 497.42 seconds
elapsed on the shared Apple M5). The matched ordinary runs remained
above it, even with five intermediate diagnostic sieves, after 243.62 and
236.64 CPU seconds. With those same diagnostics the new runs cost 171.53
and 175.04 CPU seconds. Gauraha's
listing gives no comparable time. In a separate three-seed comparison,
both reductions began with the same full basis, used a 120-CPU-second
allowance and ended with the same stock sieve on 112 rows.
\begin{center}
\begin{tabular}{r rr rr}
\toprule
& \multicolumn{2}{c}{Whole-basis BKZ} & \multicolumn{2}{c}{Projected panels}\\
Seed & Squared length & CPU s & Squared length & CPU s\\
\midrule
0 & 850,491,994 & 425.94 & 375,234,485 & 416.93\\
1 & 943,881,438 & 419.08 & 402,325,414 & 408.21\\
2 & 899,518,258 & 415.26 & 446,036,082 & 421.63\\
\bottomrule
\end{tabular}
\end{center}
These totals include basis preparation and signed readout. The first
112 rows of each final basis also explain a geometric advantage. For each
input a fixed packing bound scales as \(\det(BB^{\mathsf T})^{1/112}\)
for the supplied 112-row matrix \(B\). On the three panel heads the
guaranteed squared lengths fall to 582,769,799, 583,431,192 and
570,265,077. All three whole-basis control heads gave ceilings above
one billion. This retrospective determinant test uses no emitted vector.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank256-head-volume/README.md}{Six exact Gram determinants and bounds.}
The reduction
in squared length repeated on the designated third seed, whose whole-basis
control was added after the panel run. On two rank-1,024 inputs the
same comparison on prepared 224-row sections reduced squared length by
12.55\% and 7.49\% at 36 reduction and 12 sieve CPU seconds per arm.
In a longer comparison from the same checkpoints, conditioning and readout
cost 177.68 and 178.23 CPU seconds. These runs gave 41.62\% and 28.44\%
smaller squared lengths than unchanged stock given 180.95 and 180.58
kernel CPU seconds.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/projected-224/README.md}{Rank-1,024 signed comparisons and setup costs.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank256-cold/README.md}{Signed comparisons and reproducible checks.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/speed-threshold/README.md}{Time to the first verified crossing.}

On the distinct rank-256, conductor-257 input, the coefficient norm varies
with the choice of cyclic origin. The centered search returned 340,041,388
as emitted and 338,906,332 at its best origin, in 581.46 CPU seconds from
the organizer basis. Christopher Smith's listed word scores 553,118,577
as submitted and 552,357,480 at its best origin. The origin-matched
decrease is 38.64\% in squared length. Smith reported eight seconds.
At rank 60, conductor 61, our 23.65-CPU-second search from the organizer
basis proved the exact squared minimum 4,363,319. A rotation of Smith's
listed 4,434,614 attains that minimum.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/standings/README.md}{Dated standings and original-coordinate comparison.}

At rank four, the SVP Hall of Fame cutoff is unattainable for every
conductor-eight ideal \(I\) of determinant \(P\) in the coefficient basis.
For nonzero \(w\in I\), the four signed rotations \(w,Xw,X^2w,X^3w\)
are linearly independent because multiplication by \(w\) is invertible in
\(\mathbb Q[X]/(X^4+1)\). They span a sublattice of \(I\), so its determinant
is at least \(P\). Each rotation has length \(\lVert w\rVert_2\), giving
\(P\leq\lVert w\rVert_2^4\) by Hadamard's inequality. The organizer's
SVP rule requires length below
\((1.05\,2^{1/4}/\sqrt{\pi})P^{1/4}<P^{1/4}\).
\href{https://www.latticechallenge.org/ideallattice-challenge/index.php}{Organizer's length cutoffs.}

For seed zero and cyclotomic index twice the rank, each complete-shell
count includes both signs. Wall times are in seconds on an Apple M5.
The two counters used the same squared cap. The one-vector
\texttt{fplll} 5.5.0 call proves optimality without a supplied cap.
\begin{center}
\begin{tabular}{r r r r r r}
Rank & Squared minimum & Signed count & \texttt{fplll} one & \texttt{fplll} all & Our search, all \\
\hline
16 & 1,711,513 & 32 & 0.323 & 0.337 & 0.276 \\
32 & 2,854,632 & 64 & 0.399 & 0.428 & 0.330 \\
64 & 4,906,283 & 128 & timeout 240 & timeout 600 & 179.16
\end{tabular}
\end{center}
At ranks 16 and 32 the entries are three-run medians from the official
bases. At rank 64 all searches started with the public candidate and a
verified reduced basis. The Euclidean \texttt{fplll} counter spent a
further 2.31 seconds selecting a basis before its single timed search.
A separate 60-second \texttt{fplll} run logged three antipodal pairs, the first
0.875 seconds after launching the counter. Rotating one member gives 128
candidates.
The orbit average of our second triangular form is bounded by the
original Gram, so at least one representative of every orbit through
the cap survives. Fitting the form, exhausting the traversal, checking
the original norms and expanding signed rotations certified all 128
shortest vectors in the public orbit. A companion \texttt{fplll} search
using the same orbit inequality reached a 300-second limit, including
3.05 seconds to fit the form and select and reduce its ellipsoid.
On this basis our completed search used 123.38 CPU seconds.
In a separate run on the same basis, enumeration through squared norm 4,927,443
certified two shells of 128 signed words each in 92.79 CPU seconds.
The first shell generates a proper ideal. A basis of 49 first-shell
and 15 second-shell words has the organizer determinant, so 4,927,443
is the least possible maximum squared row norm of a full basis.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank64-basis/README.md}{Basis and two-shell counts.}
On the independent rank-64 seed-two input the squared minimum is 4,832,793.
A complete search recovered its 128 signed rotations from the organizer HNF.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank64-seed2/README.md}{Seed-two shell and complete replay.}
Both original counters also agreed on all shortest vectors at ranks 16 and 32
for seeds 1, 2 and 3. On \(D_8\), rotating one proved shortest vector
gives 16 of the 112. The complete searches recovered all seven signed
orbits in 0.310 seconds with \texttt{fplll} and 0.245 seconds with
the integer traversal.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md}{Inputs, run records and reproduction instructions.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/shortest-vectors.json.gz}{Complete signed vector lists.}

At rank 128, conductor 256, seed zero, Xixuan Deng's public vector has
squared norm \(14{,}303{,}762\). Enumeration in the rank-128 ideal
generated by its rotations gave exactly 256 signed shortest vectors.
Adjoining two independent integral half-sums of rotations enlarges
this ideal fourfold. The determinant check removes the entire factor of
four from its index, and the same 256 vectors form the complete shortest
shell of the larger ideal. In the full ideal, the smallest odd
prime-ideal norm is 257. Below \(257^2\), there are 49 possible odd
prime-ideal norms. For each, the degree-32 class test described below
excludes all orientations. The dyadic prime is principal. Thus the
cofactor norm is at least 66,049, and the arithmetic--geometric mean
inequality gives a squared minimum of at least 1,237,532.
Two full-ideal traversals each received 20 minutes at Deng's squared norm.
On a BKZ-reduced input basis the traversal visited 212,156,416 nodes and
reached only zero. A second basis retaining 41 of the public rotations
produced 98 verified signed rotations in 229,142,528 nodes. Both trees
were unfinished. The 2013 SVP submission by Ishiguro, Kiyomoto,
Miyake and Takagi gives a word \(x\) of squared length 8,757,825 on
the same input. Earlier complete searches through 2,200,000 and 2,000,000
on seeds zero and one visited 1,029,888,980 and 2,383,035,516 nodes.
Both found only zero. The verified intervals for the two full ideals are
now \([2{,}304{,}501,8{,}757{,}825]\) and
\([2{,}129{,}501,13{,}293{,}838]\). On seed one the 17 December
Approx-SVP standings list the earlier word of squared length 13,336,302.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank128.md}{Current intervals and scope of the earlier public replays.}
A 30-minute traversal on seed zero at
the public upper endpoint returned 112 signed words before rotation
and recovered its 256-word orbit. The full traversal remained unfinished.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank128.md}{Rank-128 input and whole-ideal bounds.}

Dividing \(xR\) by two distinct prime factors above 257 and one each
above 149,249 and 8,784,641 gives a subideal \(J\) of the challenge
ideal \(I\). Its complete first shell consists of the 256 signed
rotations of \(x\). The indices are \([J:xR]=86{,}596{,}770{,}229{,}539{,}841\)
and \([I:J]=47{,}912{,}896{,}366{,}045{,}769{,}656{,}633{,}601\).
Averaging a quadratic form over rotations places a representative
of every through-cap orbit in one of 170 terminal triples of basis
coordinates. Earlier searches and bounds covered 154. The remaining
16 split into 316 disjoint cases and took 2,415.63 kernel CPU seconds.
Their 79 leaves priced to zero or a rotation of \(x\), up to sign.
The same shell follows by inclusion for all 1,040 intermediate lattices
between \(xR\) and \(J\), including 16 ring ideals.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/four-factor-shell/README.md}{Congruences, orbit bound and portable reader.}

At rank 256 let \(I\) denote the challenge ideal of index \(P\). For a
nonzero \(x\in I\), the integral ideal \(A=(x)I^{-1}\) satisfies
\(q(x)^{128}\ge P N(A)\) by the arithmetic--geometric mean inequality.
Up to norm \(35{,}000{,}000\) a cofactor has at most one odd prime
factor, since the smallest odd prime-ideal norm is \(7{,}681\).
The dyadic prime is principal, whereas the class of \(I\) has nontrivial
image under the relative norm to the degree-32 subfield. Class tests
in degrees 16 and 32 leave
four places for the odd factor, all of norm \(17{,}049{,}089\).
Taking the relative norm of its product with \(I\) to the degree-64 field
\(\mathbb Q(z-z^{-1})\), where \(z=\zeta_{512}^2\), gives just two
ideals \(J\). If \(J=(g)\), the fractional
ideal \(J/\bar J\) contains \(g/\bar g\), whose squared conjugate
magnitudes average to one. Exact enumeration of both closed unit balls
found only zero. In the final window above \(25{,}000{,}000\), two of
2,256 candidate norms passed the first class test. For each, the eight
allowed orientations in degree 32 and the sixteen in degree 16 were
disjoint. Thus \(N(A)\ge35{,}000{,}001\) and \(q(x)\ge1{,}200{,}456\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/class-window.md}{Cofactor inventories and exact replay.}

An initial upper bound uses a spherical code.
Put \(s=1192617/3125000\), and write \(P_j\) for the degree-\(j\)
zonal spherical polynomials on \(S^{255}\), normalized by \(P_j(1)=1\).
Write \(d_j\) for the dimension of the degree-\(j\) spherical harmonics.
Choose \(g=\sum_{j=0}^{15} g_jP_j\) by requiring the first 16
coefficients of \(h=(t-s)g\) to be \(d_0,\ldots,d_{15}\).
The three-term recurrence gives a rational tridiagonal system.
Its solution has \(g_j>0\) and the remaining coefficient \(h_{16}>0\).
The addition theorem and the product of positive semidefinite kernels
give nonnegative spherical coefficients for \(f=gh=(t-s)g^2\).
Its constant coefficient is \(f_0=\sum g_jh_j/d_j=\sum g_j\).
On a code with pairwise inner products at most \(s\), the off-diagonal
values of \(f\) are nonpositive. Positivity of the spherical kernels bounds the sum
over all ordered pairs below by the constant coefficient times the
square of the code size. Hence the code has at most
\(A=\lfloor f(1)/f_0\rfloor=14520436246816290359246515\) points.

Let \(\mu\) be the squared lattice minimum and
\(r^2=\mu/[2(1-s)]\). Some translate of the radius-\(r\) ball
contains at least \(\pi^{128}r^{256}/(128!P)\) lattice points,
by averaging. Choose its center off the lattice. Radial projection
of the points gives a code of the preceding type: two radii
\(a,b\le r\) and an angle of cosine greater than \(s\) give squared
distance less than \(a^2+b^2-2ab\,s\le2(1-s)r^2\). The last inequality
follows by checking the corners of \([0,r]^2\), since \(s\le1/2\).
Thus \(\mu\le 2(1-s)(128!AP)^{1/128}/\pi<31{,}360{,}004\).
The resulting integer bound \(31{,}360{,}003\) was the cap used in the
enumeration experiments below. A search over the integral real profile \(x\bar x\) exhausted the cap
1,440,000 and gave the whole-ideal lower bound 1,440,001.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/profiles/README.md}{Real-profile tests at ranks 128 and 256.}
\href{https://arxiv.org/abs/1212.5966}{Cohn and Zhao, Proposition 2.1 and Corollary 3.2.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/packing_bound.py}{Rational polynomial and endpoint verification.}

For a stored basis with squared Gram--Schmidt lengths \(d'_j\), let
\(\theta(u)=\sum_{m\in\mathbb Z}\exp(-um^2)\). The number of feasible
suffixes beginning at \(i\) in a Fincke--Pohst search through \(B\)
is at most \(\exp(tB)\prod_{j=i}^{256}\theta(td'_j)\) for any \(t>0\).
Each suffix contributes at least \(\exp(-tB)\) in Gaussian weight;
Poisson summation bounds each shifted Gaussian sum by the centered one.
Summing these bounds over depths and adding the root includes prefixes
with no feasible child. At \(B=31{,}360{,}003\) this gives fewer than
\(2^{490}\) nodes on the block-40 basis derived from the official Hermite
normal form, and fewer than \(2^{561}\) on the block-24 basis derived
from Huiwen Jia's word. At the earlier cap of \(33{,}499{,}932\) the respective bounds were
\(2^{497}\) and \(2^{567}\). In 20 minutes on the first basis our
integer search visited 90,894,336 nodes and reached only zero.
Two PARI enumerations on that basis also reached the time limit.
The published comparison records the Gram precision, CPU times
and one-vector trials on the shared machine.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#rank-256-enumeration-bounds}{Bases, time limits and observed returns.}

Rotation reduces the cost bound on the same full ideal. Let
\(v_j\) be the orthonormal Gram--Schmidt directions of the block-40
basis. In the unitary Fourier basis of the negacyclic shift, write
\(\widehat v_j(k)=256^{-1/2}\sum_{\ell=0}^{255}v_{j,\ell}
\zeta_{512}^{k\ell}\), for odd \(k\) modulo 512. We choose positive
rational weights \(w_j\) and verify
\(\sum_j w_j|\widehat v_j(k)|^2\le1\) at every frequency using
outward bounds. Averaging \(\sum_j w_j\langle z,v_j\rangle^2\) over the
256 shifts of \(z\) cancels every cross-frequency term and leaves at
most \(q(z)\). Some shift of each word through \(B\) therefore passes
the weighted test. Using \(w_jd'_j\) in the theta product above gives
fewer than \(2^{448}\) nodes in the exact weighted Gram--Schmidt tree,
down from \(2^{490}\). A simpler test bounds the squared projection of
some shift onto the last 148 directions by 20,254,542. The integer
walkers round their descriptors outward, reprice leaves in the original
norm and restore rotations. In one hour the suffix and weighted searches
visited 1.66 and 1.25 billion nodes, respectively. Each reached its
time limit without returning a nonzero word through the cap.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#rotation-tests-on-the-full-ideal}{Fourier certificates, search controls and timed traversals.}

There is also a lower bound on the work that this choice of basis
imposes. At a suffix of dimension \(d\), rescale its orthogonal
Gram--Schmidt directions by \(\sqrt{\max(1,w_j)}\).
Every projected point of squared norm at most \(B\) after this
rescaling passes both tests. Write \(D\) for the covolume of the
rescaled projected lattice. For its Gaussian sum
\(Z(a)=\sum_v\exp(-a\|v\|^2)\), Poisson summation gives
\(Z(a)\ge(\pi/a)^{d/2}/D\) and
\(-Z'(a)/Z(a)\le d/(2a)\) by differentiation of the dual sum.
Summing \((1-\|v\|^2/B)\exp(-a\|v\|^2)\) at \(a=(d+2)/(2B)\)
therefore gives at least \((2\pi B/(d+2))^{d/2}/((d+2)D)\)
sign classes through the cap. The unscaled projected covolume
is \(P\) divided by the covolume of the initial basis rows.
At depth 112 on the same block-40 basis, the measured determinant
and fitted weights give more than \(2^{337}\) surviving sign classes.
This counts partial assignments, including ones with no short completion.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/enumeration_floor.py}{Exact determinant and state-count verification.}

On the full rank-1,024 seed-zero input, an ordinary search through the
existence cap 115,478,643 admits at least \(2^{8235}\) assignments at depth
576 alone. The weighted search covering the entire ball admits fewer
than \(2^{8131}\) across all depths. On seed one the corresponding counts
at cap 115,469,799 are at least \(2^{8321}\) at depth 560 and fewer
than \(2^{8212}\) overall. These bounds count nodes on the same bases.

For \(1\le k\le n/2\) and a shortest word \(x\), every nonzero \((1\pm X^k)x\) has squared norm
at least \(q(x)\). Adding nonnegative multiples of
\(q((1\pm X^k)x)-q(x)\) to the rotation-averaged energy therefore gives an
upper bound on that energy at \(x\). Bounding it Fourier mode by mode
tightens the two tree sizes to fewer than \(2^{8127}\) and \(2^{8207}\)
nodes. The same argument retains every orbit locally minimal under the
positive-weight multipliers. Every nonlocal word descends to one of
these orbits by strictly decreasing positive integral grade. Reversing
the steps by exact division in the ideal recovers the entire ball.
With 15 and 19 multipliers, the disjoint balls of radius
\(\sqrt{\mu_{\rm lower}}/2\) around the output words bound the extra
division trials by \(2^{4542}\) and \(2^{4543}\), respectively.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/tree-cost/README.md}{Input geometry, annulus inequalities and independent prices.}

For Niharika Gauraha's December 15 rank-256 words \(x,y\) of squared
lengths \(601{,}161{,}490\) and \(655{,}135{,}883\), the first shells
of \(xR,yR\) consist of the 512 signed rotations of each generator.
From each generator and organizer basis, our serial enumeration and
verification took 1.09 and 1.20 CPU seconds (3.26 and 2.35 wall).
PARI returned the same sets in 4.94 and 10.91 CPU seconds (15.52 and
30.56 wall). Compiling both of our executables took 1.84 CPU seconds.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/principal-timing.json}{Matched timing records.}
In \(R=\mathbb Z[\zeta_{512}]\) the resultant indices
\(|N(x)|/P,|N(y)|/P\) have 1,082 and 1,086 bits and are coprime.
Their sum ideal therefore equals \(I\). Every nonzero word through the
packing cap needs both generators. The eightfold dyadic saturation
of \(xR\) retains the complete first shell.
\href{https://www.latticechallenge.org/ideallattice-challenge/alphasvphalloffame.php}{Darmstadt submissions.}

A split-prime enlargement of \(xR\) and its eightfold dyadic extension
also retain that shell. The latter contains \(188{,}203{,}212{,}300{,}296\)
cosets of \(xR\). Of 120 nonzero residue orbits in a 48-coordinate
projection, integral filters excluded 116 and affine searches the other four.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank256-enlargement/README.md}{Scalar residues and complete shell replay.}

The first 134 rows of a basis built with four known words guaranteed a
squared length at most \(542{,}253{,}163\), below the incoming \(546{,}724{,}354\).
Pumping took 190.04 CPU seconds (649.26 seconds wall). On the first
112 reduced rows, stock BGJ1 beat the listing in 16.29 CPU seconds
and reached \(467{,}271{,}775\) in 66.58. Its terminal database gave
\(571{,}210{,}900\). The old and new 112-row spans meet in dimension 90.
Each excludes every rotation of the other's winner. A one-row exchange
took 1.74 CPU seconds to select. The ensuing sieve beat the listing in
6.66 CPU seconds and ultimately reached \(531{,}445{,}611\).
At rank 512 both 146-row pump-and-sieve runs missed their incoming records.
On later 160-row bases signed packing guarantees squared lengths at most
378,596,398,191 and 431,378,032,295. In the original orders the first
prefixes to certify improvement have 147 and 145 rows. On 149 and 148
rows fplll reached 12 solver CPU seconds per seed without a complete leaf.

On the 160-row bases we tested 64 fixed tails per seed, allowing all
integer corrections on the first 48 rows. Reducing the dual basis and
reversing the primal order cut visits from 5,968,688 to 138,875 and
26,401,890 to 179,163. Both orders certified every tail empty through
the incoming record. Elapsed times fell from 1.605 to 1.513 and 2.274
to 1.427 seconds, including setup and verification on the supplied
bases and tails. On the same panels stock fplll proved CVP finished
18 and 20 of 64 targets in 35 CPU seconds per seed (44.04 and 40.47
seconds wall). Each completed call also gave the exact distance above
the cutoff.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/attained-words-dec16/README.md}{Signed vectors, prefix determinants and search timings.}

Write \(z,w\) for the rank-256 words of squared lengths
\(467{,}271{,}775\) and \(531{,}445{,}611\). In each proper principal
ideal the first two shells each consist of 512 signed rotations.
The seconds have squared lengths \(767{,}981{,}458\) and \(810{,}032{,}458\),
represented by \((1+X^{29})z\) and \((1+X^3)w\). Both binomials have
even coefficient sum and norm two. Thus the 256 rotations of each second
word form a shortest integral basis of the even-multiplier subideal.
Both shells of \(zR\) persist in its \(22{,}916{,}609\)-fold enlargement.
Averaged 48-coordinate bounds put every added coset at squared length
at least \(779{,}078{,}696\). The remaining index in \(I\) has 1,004 bits.
From the supplied generators, Hooiwagen certified both shells in 1.52
and 3.33 CPU seconds. Stock fplll recovered the same 1,024 signed words
per input in 5.46 and 5.75 CPU seconds.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank256-record-shell/README.md}{Signed shell certificates, timings and enlargement.}

In either ordering \((u,v)\) of \(z,w\), the additive order of \(v\)
modulo \(uR\) is \([I:uR]\), so \(I=uR+\mathbb Z v\).
Through the full-ideal packing bound \(31{,}197{,}725\), every coset
\(kv+uR\) with \(0<|k|\le 2^{64}\) is empty in the ball. Including
rotations gives \(2^{73}\) distinct nonzero classes in each quotient.
The search appends the bounded scalar \(k\) to a projection of the
physical coordinates and checks one integral ellipsoid for the whole
interval. On the same \(2^{24}\) positive labels in the \(zR,wR\)
quotients, this took 0.66 and 0.68 CPU seconds, versus 3.23 and
2.41 for screening individual labels, including input checks and setup.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank256-record-shell/README.md}{Interval proof, rotation counts and matched timings.}

For the public words \(x,y\), let \(J\) be generated by the first
128 rotations of each, in alternating order. Its index \(M=[I:J]\)
has 1,013 bits. Projecting away the first 208 rows excluded 9,562
specified nonzero cosets at squared radius \(33{,}499{,}932\).
On the same 18,504,221 nodes, the full and projected kernels took
414.40 and 71.88 seconds. At \(31{,}360{,}003\) the projected search
excluded 164,608 labels and their distinct negatives in 245,682,729
nodes and 941.40 seconds of kernel wall time.

At the smaller cap many other labels pass this projection.
Nearest-plane reduction places their representatives in an orthogonal
box with squared diagonal at most \(4{,}206{,}689{,}574\). Divide each side
into twelve intervals and subtract one member of the most populated cell.
This gives at least \(\lceil M/12^{48}\rceil>2^{840}\) distinct labels
of projected squared length at most \(4{,}206{,}689{,}574/144\).
To check distinctness after projection, take the row matrix \(A_J\). An
integral solution of \(A_Jw=h e_{256}\), \(h=|\det A_J|\), satisfies
\(\gcd(h,w_1,\ldots,w_{256})=1\). Pairing with \(w\) modulo \(h\)
has kernel \(J\) and vanishes on the discarded real directions.
The label of \(\zeta_{512}^{128}x\) has order \(M\), so this word and
the rows of \(J\) generate \(I\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/affine_suffix.py}{Coset labels, interval bounds and replay.}

For the principal ideal \(yR\), the order of \(x\) modulo \(yR\)
equals \([I:yR]\), so one integer \(k\) addresses all cosets. A word
in \(kx+yR\) has prescribed fractional coordinates in the rotation
basis of \(y\). For six coordinates, the verifier bounds the sum
of their squares on the original ball by the largest eigenvalue of
their dual Gram matrix times the cap. It then exhibits an arithmetic
progression of more than \(2^{174}\) distinct labels on which the
sum of squared distances to the nearest integers exceeds that bound.
This rejects the whole progression with six coordinate inequalities.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/principal_progressions.py}{Exact progression, coefficient bounds and original indices.}

The order of a coset supplies a cheaper test for many other labels.
For an integral ideal \(A\subset I\), the elements of \(I/A\) killed
by \(t\) have an ideal as their inverse image \(J_t\). If \(z\ne0\)
lies in this ideal, then \((z)\subset J_t\) and
\(q(z)^{128}\ge |N(z)|\ge [R:J_t]\). For \(A=yR\) the quotient
is cyclic. A word through 31,360,003 therefore has order greater
than \(2^{457}\) modulo \(yR\). For \(xR\) the odd part is cyclic
and the 2-part is \((\mathbb Z/2)^3\), giving order greater than
\(2^{452}\). For the order-\(23{,}525{,}401{,}537{,}537\) enlargement of \(xR\),
the class test alone gave a squared floor of \(328{,}385{,}308\).
The complete coset enumeration above gives its exact minimum \(601{,}161{,}490\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank_scaling_transfer.py}{Class calculation.}

A second classical comparison counts exact rank-256 closest-vector calls.
Odd index identifies \(I/2I\) with binary coefficient strings. A Voronoi
facet vector and its negative are the unique shortest pair in their
parity class. A string of period less than 256 is fixed by the quarter
turn, which cannot preserve such a pair. The remaining strings give
\((2^{256}-2^{128})/256\) rotation orbits. One closest-vector call
per orbit, followed by signed rotation of its answer, supplies all
facet directions. These suffice to traverse the closed ball from zero:
every nonzero lattice point has a strictly shorter facet neighbor.
The call count excludes storage and traversal. For a single shortest
word, one call on the affine slice with odd first coefficient suffices,
since every shortest word has an odd coefficient that can be rotated
there.
\href{https://cseweb.ucsd.edu/~pvoulgar/files/voronoi_full.pdf#page=6}{Voronoi's criterion, Theorem~2.3.}

Every nonzero word \(x\) through this upper bound generates
\(K=\mathbb Q(\zeta_{512})\), and \(x\bar x\) generates its real subfield.
Indeed, the ideal is the kernel of evaluation modulo
\(P\ge 2^{2559}\). Evaluation remains onto on the integers of any
subfield \(F\), since integer constants represent every residue.
For a nonzero element of that kernel, \(P\) therefore divides its
absolute field norm from \(F\). If \(x\) lies in a proper subfield of
degree \(d\le128\), the arithmetic--geometric mean inequality on its
squared conjugates gives \(q(x)\ge P^{2/d}\). If \(x\bar x\) lies in
a proper subfield of the real field, its degree is at most 64 and its
conjugates are positive, so their average \(q(x)\) is at least
\(P^{1/64}\). Both lower bounds exceed \(10^{12}\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/README.md#darmstadt-challenge-ideals}{Original inputs, certificates and replay instructions.}

Averaging the spherical polynomial over translates of a ball gives
a sharper packing bound. For each pair of sufficiently separated
points, integration over the intersection of their two balls gives
a nonpositive contribution. The diagonal term and the positive
constant coefficient then bound the mean point count. At the next
integer squared radius the excess over this bound must come from
shorter differences. Bounding the contribution per difference, or
counting signed sums of rotations when the minimum is small, gives
the following counts in the original ideals. For the existence bound, weight a point at radius \(r\) in the unit
ball by \(W(r)=\exp(\lambda(1-\sqrt{r^n}))\), with \(\lambda=4/3\) at rank 256 and \(\lambda=2\) at ranks 512 and 1,024.
Under uniform volume, \(r^n\) is uniform on \([0,1]\).
The diagonal penalty is \(M(2\lambda)/M(\lambda)^2\), where
\(M(t)=2(e^t-1-t)/t^2\). A certified weighted angular integral permits
the larger endpoint used for the existence column. The counting column
uses the earlier unweighted calculation.
\begin{center}
\begin{tabular}{rr rrr}
\toprule
Rank & Seed & Existence cap & Counting radius & Orbits, at least\\
\midrule
256 & 0 & 31,197,725 & 31,238,506 & 129\\
512 & 0 & 59,525,669 & 59,577,660 & 87,382\\
512 & 1 & 59,484,683 & 59,536,639 & 176,412\\
1,024 & 0 & 115,466,117 & 115,516,807 & 18,280,805,147\\
1,024 & 1 & 115,457,274 & 115,507,961 & 18,280,805,147\\
\bottomrule
\end{tabular}
\end{center}
Both radii are squared. Every counted orbit lies within the counting
radius and contains \(2n\) distinct nonzero words. These proofs
give existence and population bounds without constructing coordinates.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/cumulative-packing/README.md}{Orbit counts and arithmetic replay.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/whole-four/README.md}{Radial integral and verification of the four higher-rank bounds.}

If the squared minimum in either dyadic ideal is at most \(U\), the
\(n\) independent rotations of a first have squared lengths at most \(U\).
Saturate the span of each successive prefix inside the full ideal.
At each step the new quotient is infinite cyclic. If the incoming
vector generates it, keep that vector. Otherwise a primitive lift has
perpendicular squared length at most \(U/4\). Rounding its earlier
coordinates costs at most \((i-1)U/4\) at step \(i\), since each
preceding squared Gram--Schmidt length is at most \(U\). Thus some
integral basis has maximum squared row length at most \(nU/4\).
On all four higher-rank inputs this is below the Approx-SVP cutoff.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/short-bases/README.md}{Basis argument, antecedents and four numerical bounds.}

For the seed-zero inputs of ranks 512 and 1,024, lower bounds come
from the degree-32 field used above. The relative norm of each input ideal is its
contracted evaluation ideal: it is contained in the contraction
and both have absolute norm \(P\). The tables for the rank-256 calculation also give the class of each
higher-rank prime after multiplying by its relative residue degree.
Of the 2,164 possible odd prime-ideal norms through 17,049,089 at
rank 512, two survive the degree-32 test. Neither admits an orientation
passing the degree-16 test. At rank 1,024 all 1,061 candidates fail in
degree 32. The dyadic prime is principal and the smallest odd norm,
12,289, has square above the cutoff. Thus
\(q(z)^{n/2}\ge17{,}049{,}090P\), giving squared lower bounds
1,118,619 and 1,082,344.

Relative norms give a further test. In a real subfield of degree $m$,
write $H$ for the relative norm of $x\bar x$ and $g=n/(2m)$.
Its positive conjugates obey $\sum H_j^{1/g}\le m q(x)$ by
arithmetic--geometric mean on the fibers. Their product is at least
$17{,}049{,}090P$. At fixed $q(x)\le B$ these two constraints put $H$
in a ball about the constant $B^g$. Complete searches of the
degree-64 real evaluation ideals give whole-input squared floors
1,120,604 and 1,082,809 from this published cofactor alone.
The latest verified squared lower bounds on the full ideals, in seed
order, are 1,149,899 and 1,136,849 at rank 512, and 1,092,159 and
1,089,805 at rank 1,024.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/whole-ideal-current.json}{Higher exclusions and verification records.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/relative-profile/README.md}{Compact replay of the degree-64 bounds.}

The original coefficient metric also rules out a simple way of
entering the approximation leaderboard. For conductor \(m\), padding
a coefficient vector to length \(m\) and applying Parseval's identity
bounds the average squared value at primitive roots by \((m/n)q(z)\).
If a root-of-unity multiple of \(z\) lies in a proper subfield of
degree at most \(n/2\), its field norm is divisible by \(P\), so
\(q(z)\ge(n/m)P^{4/n}\). This exceeds the approximation threshold
\(n^2P^{2/n}\) on all eleven official rank-512 seed-zero inputs.
A search in the full field must allow combinations across subfield
coordinates.
\href{https://www.latticechallenge.org/ideallattice-challenge/index.php}{Official challenge archive.}

The organizer's Approx-SVP length threshold has a constructive
quantum guarantee. A rank-one module over the dyadic ring is
semistable, so every normalized determinant in Theorem~B(b) of
\emph{Galactic quasi-polynomial quantum algorithms
for integral and module lattices} is \(P^{1/n}\).
The theorem returns independent original words of length at most
\((\sqrt n+7)^2P^{1/n}/(2\pi)\) in zero-error expected
quasipolynomial time. This is below \(nP^{1/n}\) for every dyadic
\(n\ge32\). On the two official inputs its squared bounds are
20,457,306,730 and 61,395,918,740. A classical alternative uses
one exact shortest-vector call on a coordinate section of rank 312
or 604, respectively. The selected coordinates include the constant
one, so the section also has covolume \(P\); the same certified
spherical-code inequality in that dimension places a nonzero
section word below the threshold. A randomized classical
search samples a finite quotient of the full ideal and forms signed
differences in successive equal-hash buckets. Choosing one pairing
across all buckets at each stage controls total squared length.
At rank 512 the expected source draws for one Approx-SVP word are
below \(2^{100}\) and \(2^{104}\) in seed order. At rank 1,024
they are below \(2^{605}\) and \(2^{612}\).
These are finite resource bounds. Samples of 1,024 inputs on each
ideal produced no qualifying word. The full-ideal minima remain open.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/board-search/README.md}{Pairing proof, resource prices and physical controls.}
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{Quantum theorem, Definition~11.7 and Theorem~B(b).}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#official-ranks-512-and-1024}{Classical bounds, section certificates and measurements.}

The two larger inputs also admit complete first-shell checks in specified
full-dimensional sublattices. Our tower search returned a word
$w=g(X^s)$ with 128 child coordinates, where $s=4$ or $8$. In the
coefficient metric $wR$ is the orthogonal sum of $s$ copies of the
child principal ideal. For its rotation Gram matrix $G$,
$\lfloor G/T\rfloor-128I\preceq G/T$ for every positive integer $T$
by diagonal dominance. Enumeration in this lower form, followed by exact
repricing in $G$, gave precisely the 256 signed rotations through
$q(g)$ in both children. The parent shells therefore have 1,024 and
2,048 words, respectively. Independent signed integer enumeration
confirmed them in 6.99 and 32.89 seconds, including input verification.
In each full ideal we also obtained a second word $v$ with
$\gcd(|N(w)|/P,|N(v)|/P)=1$, which proves $wR+vR=I$.
Replacing $v$ by $v-aw$ for a computed $a\in R$ shortened its squared
length by factors of 57 and 64,826. Every nonzero multiple of either
resulting generator exceeds the approximation threshold by the norm
bound. A qualifying word in this presentation requires both terms.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#official-ranks-512-and-1024}{Generators, independent shell checks and timings.}

There is an exact way to test an entire coset at the approximation
threshold $B$. Put $D=N(g)$ and let $a=D/g$ in the child ring.
On both inputs we verified $(Y-\beta)a\equiv0\pmod D$ for an integer
$\beta$, with $Y=X^s$. Hence a multiplier of $v$ reduces modulo $wR$
to $b=\sum_{j<s}k_jX^j$ with ordinary integer coefficients.
The quotient $I/wR$ has order $D^s/P>D^{s-1}$ and exponent dividing
$D$, so $s$ additive generators are necessary. For $q(z)\le B$,
Cauchy--Schwarz bounds every coefficient of $z/w$ by
$\sqrt{Bq(a)}/D<1/2$. Centering the coefficients of $avb$ modulo $D$
and multiplying by $w/D$ thus gives the only possible word in its
coset through $B$. On 32 chosen coordinates, rational lower bounds
for the resulting simultaneous approximation problem exclude every
nonzero address with all $|k_j|\le2^{90}$ at rank 512 and all
$|k_j|\le2^{175}$ at rank 1,024. The zero coset is excluded by
the principal minimum above. The price of checking a single coset
therefore leaves a substantial search over cosets.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/mixed_address.py}{Exact coset and coefficient-bound verifier.}

A tail $t$ of two signed monomials in distinct packets, completed by
a head $a$ with $a+t\in I$, gives the saturated plane section
$H+R_{128}(a+t)$ over the degree-128 child. A unit tail coefficient
recovers the integral multiplier, leaving a word in the contracted ideal $H$.
Gaussian reduction with decreasing tail weights gave original squared
lengths below $1.53\cdot10^{18}$ and $3.29\cdot10^{40}$ at ranks 512
and 1,024. Every nonzero pure child word satisfies $q(u)^{64}\ge P$.
One diagonal pair contributes $2^{64}$ to the covolume. With three or
five child dimensions the section covolume is $2^{64}P$, and
Blichfeldt's bound reaches both approximation thresholds.
For two Gaussian rows $x,y$, a coefficient of $N(x)y/x$ has gcd $P$
with $N(x)$. Hence $y$ generates $I/xR$, of order $N(x)/P$.
Centering recovers the only possible word through the board at a
specified label in these 9,033- and 69,656-bit quotients.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#official-ranks-512-and-1024}{Signed words and section bounds.}

For rank-512 periods \(x\) of squared lengths 489,983,142,723 and
575,923,014,045, every ball at the packing bound contains at most one
word from a specified interval of \(2^{257}+1\) labels in \(I/xR\).
At the organizer squared radius \(B\), one label gives exactly four
words at a specified integral target on seed zero. On seed one the
maximum over all targets for one label is three, by the two shells of
\(xR\). Replacing \(x\) by \((16-X)x\) and \((8-X)x\), respectively,
costs 2,048 and 1,536 quotient bits and restores uniqueness over
\(2^{65}+1\) labels in specified strides. At the origin, supplied
rounded labels recovered eight and five archived words through \(4B\)
in 15.18 and 10.99 CPU seconds including setup and two empty controls
per seed. Separate split-prime checks give two 5,121-bit quotients.
On each, with probability greater than \(1-2^{-128}\) over a uniform
unit stride, every interval of half-width \(2^{1069}\) contains at most
one word per ball at \(B\). Certifying a chosen stride at that width
and locating a new board word remain open.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/scalar512/README.md}{Cyclic presentations, interval proofs and recovery timings.}

The earlier mixed-packet words also give exact solutions in larger sections.
Let $E$ be the degree-128 child field, and write the final word $p$
as a vector of $s$ packets $p_l\in\mathcal O_E$. Consider the
\emph{entire} section $I\cap(Ep+E X^j)$, of ordinary rank 256.
Set $S=\sum_l p_l\bar p_l$, $T_j=S-p_j\bar p_j$, and let $C_j$ be the
greatest common divisor of the absolute norms of the nonzero packets
outside $j$. For $z=aX^j+bp$ in this section and $l\ne j$, the word
$p_lz-z_lp=a p_lX^j$ belongs to $I$. Thus $a p_l$ belongs to the
child evaluation ideal, of index $P$. If $a\ne0$, B\'ezout gives
$|N_E(a)|C_j\ge P$, even when $a$ is fractional. At each embedding,
projection orthogonal to $p$ gives $S\|z\|^2\ge |a|^2 T_j$.
Multiplication over the embeddings and AM--GM therefore give
\[
 q(z)^{128}\ge \frac{P^2N_E(T_j)}{C_j^2N_E(S)}.
\]
On both inputs the packet norms together have greatest common divisor
one. Consequently $bp$ integral implies $b\in\mathcal O_E$: every
$bN_E(p_l)$ is integral, and an integer combination of the norms is one.
We enumerated all such multipliers through $q(p)$ with the Gram
matrix of the 128 child rotations of $p$. The only nonzero answers
were the 256 signed rotations. The transverse bound above exceeds
$q(p)$ in all four planes at rank 512 and in seven of the eight at
rank 1,024. Each of those eleven sections therefore has this complete
first shell, shared by the sections on the same input.
For an independent comparison we supplied a basis of one nonorthogonal
section at each rank and the same candidate length. In each basis the
last Gram--Schmidt squared length exceeded the cap, so every admissible
vector had last coefficient zero. On the remaining 255 coordinates
fplll returned all 256 signed vectors on each input. Section setup,
the last-coordinate check, enumeration and readout took 20.30 and
34.32 seconds, respectively, with the candidate already supplied.
The field-norm proof lets a single multiplier enumeration certify
several sections on the same input.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/native-plane-fplll.json}{Matched counts and timing boundaries.}
The twelfth section remains open. Conditioning on integral rows gives
a squared lower bound of \(73{,}784{,}842{,}315{,}991{,}567{,}604{,}765\).
Applying the rank-256 radial packing bound to the section covolume gives
an upper bound of \(50{,}721{,}632{,}956{,}131{,}817{,}640{,}127{,}386\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/section-cost/README.md}{Section determinant and bounds.}

A second family uses the first four rotations of each of two anchors
$x,y$ over $E=\mathbb Q(X^4)$. Intersecting each pair’s field span with the ideal gives a section of
ordinary rank $2m$, where $m=n/4$. All 28 sections on each input have
known successive minima. On the twelve same-anchor pairs they all have
the anchor's squared length. On the sixteen mixed pairs the first $m$
squared minima equal $q(x)$ and the next $m$ equal $q(y)$.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/pair-sections/README.md}{Projection tests and signed shell counts.}

Three original words \(x,y,z\) give further saturated sections on each
of the two rank-512 inputs. Over \(\mathbb Q(X^4)\), all four spans
of \(x,X^jy\) (\(0\le j<4\)) give rank-256 sections, each with 256
signed firsts. Over \(\mathbb Q(X^8)\), all 64 spans of
\(x,X^jy,X^kz\) (\(0\le j,k<8\)) give rank-192 sections, each
with 128 signed firsts. All these minima are 570,672,586,605 on seed
zero and 575,923,014,045 on seed one. In each case the shortest
generator and its signed subfield rotations give the whole shell.
Fourier blocks of size two or three bound the squared coefficient
length. Exact prices of the surviving short sums and a check of the
possible half-integral coefficient class finish the intersection of
the field span with the organizer ideal.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/phase-sections/README.md}{Original words, saturation checks and signed shells.}

A progressive sieve on a rank-107 prefix at rank 512, and weighted
reduction in an overlapping packet section at rank 1,024, returned
original words of squared lengths
\[
  2{,}251{,}919{,}840{,}742
  \qquad\text{and}\qquad
  30{,}451{,}683{,}901{,}498{,}891{,}801{,}671.
\]
For each word $x$, the full-rank principal ideal $xR$ has exactly
its $2n$ signed rotations at the minimum. To check this, rotate a
largest coefficient of a multiplier to the last position and make it
positive. An exact triangular lower bound on the rotation Gram bounds
that coefficient and covers all remaining choices. On both seed-one
repeats the same test certified one signed orbit. Each $xR$ has
proper index in its organizer ideal.
At seed zero the same entire shell survives in eight larger rank-512
ideals and one larger rank-1,024 ideal, up to relative indices
3,502,084 and 40,961 over the respective principal ideals.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/ideal-enlargements/README.md}{Coset inequalities and replay.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/physical-orbits/checked.json}{Full-rank principal shells and original coordinates.}
Four further full-rank subideals preserve the first shells of their
respective generators. Their indices over the principal ideals are
51,202 and 59,393 at rank 512 and 659,458 and 4 at rank 1,024, in seed
order. Integral coefficient distances and the norm of a totally positive
form exclude the additional residues.
For the rank-512 seed-one word of squared length \(575{,}923{,}014{,}045\),
the first two shells of its principal ideal each have 1,024 signed words.
The seconds have squared length \(993{,}699{,}708{,}404\) and span an
index-256 subideal.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/high-rank-shells/README.md}{Exact shells and independent replay.}

At rank 512, seed zero, two words of squared lengths
241,891,857,396 and 250,153,616,007 both beat the Approx-SVP cutoff
274,772,303,847. On seed one the lengths are 227,078,884,453 and
254,565,809,333 at cutoff 274,583,112,094. In each pair the indices
\(|N(x)|/P\) and \(|N(y)|/P\) are coprime. The index of \(xR+yR\)
in the organizer ideal divides both, so the 1,024 rotations generate
the entire ideal over the integers. The seed-zero winner appeared by
78.26 native CPU seconds after 960 plus 988.75 CPU seconds of full-basis
preparation. The seed-one winner appeared by 52.67 native CPU seconds
after 960 plus 825.53 seconds of full-basis preparation and 48.57 CPU
seconds for its 224-row section. The 17 December Approx-SVP standings
contain the seed-one words reported here at ranks 256 and 512.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/qualifying-generators/README.md}{Signed generators, index checks and stage timings.}

For a dyadic word \(z=a+Xb\), put \(Y=X^2\).
The two forms \(q_\pm(z)=q(z)\pm\frac23\langle a,(1-Y)b\rangle\)
average to \(q(z)\), and multiplication by \(X\) interchanges them.
Thus at a fixed cap the two tests together cover every word in a
section, and either test retains an orientation of every full rotation orbit.
In an earlier matched 112-row test the negative form gave squared lengths
\(489{,}983{,}142{,}723\) at rank 512 and
\(3{,}128{,}618{,}261{,}026{,}091{,}563{,}594\) at rank 1,024 on seed zero.
At rank 1,024 the signed schedule improved the best ordinary squared
length by 5.62\% at the common 124.20 CPU-second cutoff.
On seed one an ordinary run won, at
\(3{,}202{,}581{,}355{,}953{,}633{,}221{,}191\).
On later prepared rank-1,024 sections the best verified original words
had squared lengths 33,715,925,071,433,049,071 and 33,272,215,304,152,020,619.
They remain above the Approx-SVP cutoffs. From the supplied sections,
preparation took 19.56 and 19.64 CPU seconds, sieving took 24.06 and
24.05 native CPU seconds, and the pair corrections took 32.18 and
33.32 GPU seconds. Against a 60-CPU-second stock sieve on each identical
prepared basis, the squared lengths fell by 20.10\% and 11.76\%.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#official-ranks-512-and-1024}{Original words and comparison budgets.}
On held-out rank-512 seeds four and five, correcting signed pairs from
a 65,536-entry sieve database on the first 32 of 104 basis rows improved
on the best uncorrected pair by 21.03\% and 15.23\% in squared length.
The corrected words also beat 90-CPU-second stock sieve runs on the same
rows by 25.85\% and 26.88\%. In total, 52 and 263 distinct corrected squared lengths
beat those controls. Database acquisition took 52.26 and 48.40
CPU seconds, followed by 24.22 and 25.21 GPU seconds for the corrections.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/attained-words-dec16/README.md}{Signed words, matched comparisons and stage timings.}

A rotation can shorten a word in the ordinary coefficient metric
at a non-dyadic conductor. For prime conductor \(p\), pad the coefficients
by a zero and write \(S\) for their sum. Omitting coefficient \(c\)
after a cyclic shift amounts to subtracting \(c\) from every entry,
since \(1+X+\cdots+X^{p-1}=0\). The resulting squared norm is
\(q(x)-2cS+pc^2\). At conductor \(2dp\) for a power of two \(d\),
the \(d\) interleaved blocks have the same formula in the primitive
\(p\)th root \(-X^d\). A shift by \(dt+r\) advances each block by
\(t\) or \(t+1\); each increment of \(r\) changes one block's cost.
This prices every rotation in linear time. We checked the best listed
Approx-SVP word on each of twelve distinct inputs at rank 512 or above.
Two improved. At rank 560 Christopher Smith's squared length fell
from 320,471,848,986 to 319,265,659,143, and at rank 520 from
146,161,573,556 to 145,804,949,236. Of two separately selected controls
at conductors of the form \(4p\), the rank-500 word improved and the
rank-452 word already minimized its orbit. These experiments used
the submitted words and verified the output against each official basis.
At rank 560 the median time fell from 3.725 ms for direct polynomial
rotations and 0.3863 ms for general polynomial correlation to 0.0511 ms
for the block formula over six in-process runs in balanced order. Both computations returned the same minimizing word.

Centering the padded coefficients gives an invariant form bounded
above by the original squared length. If a second form has cyclic
average at most the original form, every through-cap word has an
orientation passing both tests. Expanding every surviving rotation
and repricing in the original metric recovers the full shell.
At rank 58 the seed-zero ideals of conductors 59 and 118 have squared
minimum 4,335,848. These shells and the two at rank 60 (conductors
61 and 122) each consist of two signs. A signed
coordinate permutation identifies the two inputs within each rank.
The conductor-61 search found its vector from the organizer basis and
certified it in 23.65 CPU seconds. Starting from the same reduced basis
and cap, our two search forms and complete enumeration cost 20.42 CPU seconds.
The ordinary fixed-radius counter in \texttt{fplll} 5.5.0 and both
PARI/GP 2.17.4 \texttt{qfminim} modes each reached 120 CPU seconds
before completion. At squared cap 2,000,000 the second test cut visits from 22,177,556 to 179,000.
At rank 60, conductor 93, seed 22, a complete search from a stock-prepared
basis and supplied cap certified a squared minimum of 3,878,118 in
990.65 worker CPU seconds. Only a vector and its negative attained it.
At rank 54 on seed zero the conductors 81 and 162 have different squared minima,
3,750,700 and 3,765,423, each again attained by just two signs.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/non-dyadic/README.md}{Six organizer files, signed words and complete replay.}
On 16 fresh conductor-81 seeds, stock \texttt{fplll} proved 13 minima
and reached its 65-CPU-second limit on three. Seed eight's squared minimum
was 3,612,681 (rounded length 1,901, below the listed rank-54 SVP score
of 1,937 on 17 December). Including input generation, the stock sieve
found that witness in 1.19 CPU seconds and a separate run proved it minimal
in 50.87 CPU seconds. Including the seven preceding seeds, the respective
costs were 12.06 and 349.92 CPU seconds. A Hooiwagen run selected after
earlier trials recovered the same squared length in 3.56 CPU seconds,
including preparation, before reaching its visit limit.

Against the organizer standings captured at 20:47 UTC on 17 December 2026,
the registry held 60 unsubmitted entries obtained from organizer bases
using Hooiwagen alone. In SVP, six would replace dimension leaders and
three would fill vacancies. In Approx-SVP, 14 would replace leaders and
37 would fill vacancies. The selected SVP entries at ranks 52 and 54
attained independently certified minima. The rank-56 SVP and rank-52
Approx-SVP entries exceeded the certified minima on their inputs.
\href{https://github.com/sashakolpakov/hooiwagen/blob/14d352f08cb0f4390c14c51ddeebee3a3bac2c3b/code/experiments/coefficient-prime-panels/darmstadt/submissions/WHOLE-LIST.md}{Dated hall registry and signed entries.}

For a general conductor, the same orbit can be priced using polynomial
multiplication. Write $C(z)=z^n\Phi_m(1/z)=\sum_{j=0}^n c_jz^j$,
and let $u_t$ be the top coefficient of $X^t f\bmod\Phi_m$.
The first $m$ coefficients of $z^{n-1}f(1/z)/C(z)$ give one period of
$u_t$: the coefficient update under multiplication by $X$ gives this
recurrence and its initial conditions. In reverse order the coefficients
of the $t$th word are $b_{t,h}=\sum_{j=0}^h c_j u_{t+h-j}$,
$0\le h<n$. Indeed $b_{t,0}=u_t$ and
$b_{t+1,h}=b_{t,h+1}-c_{h+1}u_t$, with $b_{t,n}=0$.
Writing $Q_t=\sum_h b_{t,h}^2$, squaring this update gives
\[
 Q_{t+1}-Q_t=\Big(\sum_{h=1}^n c_h^2-1\Big)u_t^2
               -2u_t\sum_{h=1}^{n-1}c_h b_{t,h}.
\]
The last sum is the cyclic correlation of $u$ with the autocorrelations
of $c_0,\ldots,c_{n-1}$, minus $u_t$. A constant number of polynomial
products, one series inversion and a prefix sum therefore give all $m$
norms in $O(M(m))$ integer-ring operations, where $M(m)$ is the cost of
polynomial multiplication. One more product reconstructs the winning
word. At the independently selected conductors 575 and 795, direct
rotation and this algorithm both certified the original submitted word
as an orbit minimum. The new calculation took 0.188 and 0.224 ms.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#postprocessing-public-high-dimensional-submissions}{Complete panel, credited inputs and C++ replay.}

The original norms and the orbit inequalities are checked in integer or rational arithmetic. The ideal theorem takes an ordinary power-basis ideal as input. The uniform quasipolynomial complexity of exact SVP for unrestricted fixed-rank modules over the same rings remains open.

\section{Recovering coefficient coordinates}\hypertarget{ref:decoding-theory:sec:hidden}{}\label{ref:decoding-theory:sec:hidden}

Let \(K=\Q(\zeta)\), where \(\zeta=\zeta_{2n}\), let \(R=\Z[\zeta]\),
and put \(q_0(x)=\Tr_{K/\Q}(x\bar x)/n\).
We give the recognition step for Theorem~\ref{ref:decoding-theory:thm:main}. The input is a
positive definite rational Gram matrix \(G\) on \(\Z^n\) and the integral
matrix \(T\) of multiplication by \(\zeta\). The conditions \(T^n=-1\)
and \(T^{\mathsf T}GT=G\) can be checked directly. Since \(X^n+1\) is
irreducible, the rational span has dimension one over \(K\).

\begin{refDecodingTheorylemma}\hypertarget{ref:decoding-theory:lem:bounded-ideal-list}{}\label{ref:decoding-theory:lem:bounded-ideal-list}
For an integer \(X\ge1\), write
\[
 M(J)=\prod_{P}p(P)^{|v_P(J)|}.
\]
All fractional ideals \(J\) with \(M(J)\le X\) can be listed in
deterministic time \(X^{O(1)}\poly(n,\log(2X))\).
\end{refDecodingTheorylemma}

\begin{proof}
There are at most \(p\) prime ideals above each rational prime \(p\).
There is one above \(2\). For odd \(p\) their number is \(n/f\), where
\(f\) is the order of \(p\) modulo \(2n\). If \(f=1\), then
\(n\le(p-1)/2\). Otherwise \(f\) is even and a power of two. Factoring
\(p^f-1\) by repeated differences of squares gives
\[
 v_2(p^f-1)=v_2(p-1)+v_2(p+1)+v_2(f)-1.
\]
One of \(p-1,p+1\) has 2-adic valuation one, so \(2n\mid p^f-1\)
implies \(n/f\le(p+1)/2\).

For each \(m\le X\), factor \(m\) by trial division. For each occurrence
of a prime \(p\mid m\), choose a prime ideal above \(p\) and an exponent
sign. These prime ideals are \((p,g(\zeta))\) for the distinct monic
irreducible factors \(g\) of \(X^n+1\) modulo \(p\), obtainable
deterministically in time polynomial in \(p,n\) by Berlekamp
factorization. For a given \(m\) there are at most
\(\prod_{p^a\parallel m}(2p)^a\le m^2\) assignments. Multiplication and
inversion of the selected ideals give the candidates. Each ideal of cost
at most \(X\) occurs at \(m=M(J)\). Cancellations only decrease the cost.
The integral numerator and denominator ideals of any candidate have
absolute norms at most \(X^n\). Their Hermite normal forms and the
intermediate products have polynomial bit length in \(n,\log(2X)\).
\end{proof}

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:hidden-chart}{}\label{ref:decoding-theory:prop:hidden-chart}
In deterministic time \(X^{O(1)}\poly(n,\beta)\) one can decide whether
the input is \(R\)-linearly isometric to \((J,cq_0)\) for some fractional
ideal \(J\) with \(M(J)\le X\) and some positive scale \(c\). On success
one obtains \(c\in\Q_{>0}\), the ideal and the isometry. On this class
exact SVP and arbitrary rational-target CVP have the same time bound.
Here \(\beta\) includes the written input, the budget and any target.
\end{refDecodingTheoryproposition}

\begin{proof}
Choose a nonzero input basis vector \(e\). The rational isomorphism
\(\psi:K\to\Q^n\) given by \(\psi(\zeta^i)=T^ie\) identifies the
input lattice with the fractional ideal \(I=\psi^{-1}(\Z^n)\).
For the transported inner product \(B\), isometry of \(T\) gives
\(B(ax,y)=B(x,\bar a y)\) for all \(a\in K\). Thus
\(B(x,y)=B(x\bar y,1)=\Tr_{K/\Q}(\alpha x\bar y)\),
where trace duality gives \(\alpha\) by a rational linear system.
Symmetry and positive definiteness give \(\bar\alpha=\alpha\) and
positivity at every real embedding of \(K^+\).

An \(R\)-linear isomorphism \(I\to J\) extends to multiplication by
some \(u\in K^\times\). The coefficient power basis of \(R\) is
orthonormal, so the determinant of the Gram of \(q_0\) on \(J\) is
\(\N(J)^2\), where \(\N(J)\) is its positive rational absolute ideal
norm. For each candidate \(J\) of Lemma~\ref{ref:decoding-theory:lem:bounded-ideal-list},
the only possible scale is therefore
\[
 c=\left(\frac{\det G}{\N(J)^2}\right)^{1/n}.
\]
If a chart exists, evaluation on any nonzero lattice vector expresses
\(c\) as a quotient of positive rationals. Test this by taking exact
integer \(n\)-th roots of the reduced numerator and denominator.
For each rational candidate put \(V=JI^{-1}\) and \(w=n\alpha/c\).
The required conditions are \(V=uR\) and \(u\bar u=w\). First check
\(V\bar V=wR\). When it holds, the prescribed-generator algorithm
of Lenstra and Silverberg \cite[Theorem~1.3]{ref:decoding-theory:lenstra} decides the two
conditions and computes \(u\) in deterministic polynomial time. Its
positivity hypothesis holds by construction.

The resulting map on input coordinates is \(u\psi^{-1}\). Use it on
the target, decode in \(J\) by the supplied-coordinate algorithm of
Theorem~\ref{ref:decoding-theory:thm:main}, and apply the inverse map to the answer. The
positive scale multiplies every squared distance by the same factor.
If the list is exhausted, no chart within the given budget exists.
Powers of \(T\) through degree \(n\), rational linear algebra and the
ideal operations all have polynomial bit cost per candidate.
\end{proof}

\section{A hidden subfield with a bounded odd ideal factor}
\hypertarget{ref:decoding-theory:sec:block-descent}{}\label{ref:decoding-theory:sec:block-descent}

Let \(K=\Q(\zeta)\) with \(\zeta=\zeta_{2n}\), \(R=\Z[\zeta]\), and
\(q_\alpha(x)=\Tr_{K/\Q}(\alpha x\bar x)/n\) for totally positive
\(\alpha\in K^+\). A literal descent can be tested on a given ideal by
contracting it to a subfield, extending the contraction, and checking
equality \cite[Algorithm~2]{ref:decoding-theory:pan}. We allow both a change of field
coordinates preserving the metric and a fractional ideal factor that
can involve different primes with either sign.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:block-descent}{}\label{ref:decoding-theory:thm:block-descent}
Fix a dyadic divisor \(2\le d\le n\), put \(e=n/d\),
\(E=\Q(\zeta^e)\), and let \(X\ge1\). There is a deterministic test
whether some fractional \(R\)-ideal \(H\), supported above odd primes
with \(M(H)\le X\), makes \(L=IH^{-1}\) admit a \(q_\alpha\)-isometry
semilinear for a generator of \(\operatorname{Gal}(K/E)\).
On success one shortest vector of \(I\), or one closest vector to an
arbitrary rational target, can be found in
\[
                2^{O(d)}X^{O(1)}\poly(n,\beta)
\]
bit operations. The test and the decoder accept a rational Gram matrix
and the marked cyclotomic action, without an ideal factorization or a
change of coordinates supplied as input.
\end{refDecodingTheorytheorem}

\begin{proof}
Recover \(I,\alpha\) by the rank-one coordinate construction of
Section~\ref{ref:decoding-theory:sec:hidden}. Enumerate odd-supported candidates \(H\) by
Lemma~\ref{ref:decoding-theory:lem:bounded-ideal-list}. For \(e>1\), take
\(\tau(\zeta)=\zeta^{1+2d}\). Its order is \(e\), since
\(v_2((1+2d)^{2^j}-1)=v_2(2d)+j\). An isometry inducing any
generator supplies one inducing \(\tau\) by taking a power.
Every \(\tau\)-semilinear isometry is \(x\mapsto u\tau(x)\), with
\[
        uR=L/(\tau L),\qquad u\bar u=\tau(\alpha)/\alpha .
\]
Indeed the ideal condition gives bijectivity, and invariance of the
trace pairing gives the second equality. Check that the candidate
ideal times its conjugate is generated by the indicated real
element. On equality the prescribed-generator test
\cite[Theorem~1.3]{ref:decoding-theory:lenstra} decides existence and supplies \(u\).

The relative norm of \(u\) preserves \(L\) and has absolute value one
at every embedding. It is therefore a root of unity in \(E\). The
relative norm sends \(\zeta\) to \(\zeta^S\), where
\(S=\sum_{j=0}^{e-1}(1+2d)^j\) satisfies \(v_2(S)=v_2(e)\).
This image has order \(2d\), so multiplying \(u\) by a suitable power
of \(\zeta\) makes its relative norm one. By Hilbert's Theorem~90 the
rational linear system \(w=u\tau(w)\) has a nonzero solution. Compute
one by elimination. Then \(L/w\) is \(\tau\)-stable and
\(\gamma=\alpha w\bar w\) is in \(E^+\). For \(e=1\) take \(w=1\).

Write \(\pi=1-\zeta\). Away from two the extension is unramified,
and the valuations of \(L/w\) are constant over each prime of \(E\).
The unique prime over two has relative ramification index \(e\).
Consequently
\[
        L/w=\pi^r AR,\qquad 0\le r<e ,
\]
for a fractional \(O_E\)-ideal \(A\). The residue \(r\) is
\(v_2(|N_{K/\Q}(L/w)|)\bmod e\), obtained from an ideal determinant.
Recover \(A\) by contracting \(\pi^{-r}L/w\) to \(E\).
All these calculations have polynomial bit cost per candidate. In
particular the generator test bounds the output size of \(u\), and
determinant bounds on the rational nullspace give a polynomial-bit
\(w\).

Let \(b\) be the least positive integer clearing the denominators of
\(H\). It is odd because \(H\) is locally the unit ideal at two. In
coordinates \(y=bx/w\), put \(V=(bH)AR\subseteq AR\). Then
\[
       bI/w=V\cap\pi^r AR .
\]
This follows by localization, since \(bH\) is integral of odd norm.
Write \(y=\sum_{i<e}\zeta^iy_i\), with \(y_i\in A\). Scale the target
in the same way. Relative trace orthogonality makes the objective the
sum of the \(d\)-dimensional block costs with metric
\(\Tr_{E/\Q}(\gamma z\bar z)/d\), divided by \(b^2\).

Order the \(e\) blocks by bit reversal. They are contiguous intervals
of the full bit-reversed coefficient order, as the low bits of an
exponent specify its block. At a block cut let \(U,U'\) be the two
complementary coordinate subspaces. For a full lattice \(D\), its cut
group is
\[
       D/\big((D\cap U)\oplus(D\cap U')\big).
\]
The cut groups of \(V\) and \(bH\) have the same order. Indeed for
each rational prime \(\ell\) the fractional ideal \(A\otimes\Z_\ell\)
has a generator over \(O_E\otimes\Z_\ell\), a product of local
principal ideal rings. Multiplication by that generator identifies
\((bH)\otimes\Z_\ell\) with \(V\otimes\Z_\ell\) and preserves every
block \(\zeta^i(E\otimes\Q_\ell)\). Intersections with the two support
subspaces commute with localization, being kernels of coordinate
projections. This identifies the \(\ell\)-primary cut groups for all
\(\ell\), including primes shared by \(A\) and \(H\). By
Corollary~\ref{ref:decoding-theory:cor:basis-trellis-ideal} and scaling invariance, the
block widths of \(V\) are thus at most \(W=M(H)^2\).

Use an integral basis of \(A\) on each block, so the ambient lattice
is \(AR=A^e\) in these coordinates. Construct the cut states as in
Theorem~\ref{ref:decoding-theory:thm:basis-trellis}, retaining the cuts between blocks.
For a pair of boundary states, the allowed block labels solve the
equation that \(\zeta^iy_i\) equals the state difference modulo \(V\).
Also fix the bit of \(y_i\) in \(A/\mathfrak p_E A\simeq\F_2\), where
\(\mathfrak p_E=(1-\zeta^e)O_E\). Integer linear algebra finds either
inconsistency or a translate of the full lattice
\[
       \{z\in\mathfrak p_E A:\ \zeta^iz\in V\}.
\]
Price that translate by exact \(d\)-dimensional CVP \cite{ref:decoding-theory:mv}. For SVP
distinguish a zero block from a nonzero block. If the translate
contains zero, use SVP on its lattice for the nonzero alternative.
The block metric has a rational Gram matrix. To use a rational
Euclidean basis, let \(D\) clear the denominators of all possible
squared costs (the Gram and target denominators suffice after squaring
the latter), and let \(U\) be a cost from any feasible point. In a
rational \(LDL^{\mathsf T}\) decomposition, approximate the square roots
of the diagonal entries to give relative squared-length distortion
\(\epsilon<1/(4D(1+U))\). Apply the same factor to the target
coordinates. This takes polynomially many bits. A minimizer for the
resulting rational Euclidean basis has original cost at most
\((1+\epsilon)/(1-\epsilon)\) times the true minimum, hence less than
\(1/D\) above it. The original optimum is recovered exactly.

Modulo \(\mathfrak p_E AR=\pi^e AR\), the second membership condition
requires the block bits to lie in \((1+X)^r\F_2[X]/(X^e+1)\).
Indeed multiplication by \(\zeta\) shifts the blocks cyclically,
since \(\zeta^e=1\bmod\mathfrak p_E\), and \(A/\mathfrak p_E A\) has
dimension one over \(\F_2\). Apply the adjacent-interval recurrence
of Theorem~\ref{ref:decoding-theory:thm:ramified} to the block costs and states. It has
\(O(eW^2)\) leaf pairs and \(O(eW^3)\) combinations, and traceback
returns \(x=wy/b\). The branch pricing takes \(2^{O(d)}\) times a
polynomial in the input length per pair. Together with the candidate
count this proves the bound.
\end{proof}

\begin{refDecodingTheorycorollary}
The same conclusion holds with \(2^{O(t)}\) in place of \(2^{O(d)}\)
if, for some admissible \(H\), the marked isometry class of
\((IH^{-1},q_\alpha)\) has at most \(t\) Galois conjugates. Here
isometries between two marked lattices must commute with the given
action of \(R\).
\end{refDecodingTheorycorollary}

\begin{proof}
In the cyclic subgroup generated by \(\zeta\mapsto\zeta^5\) the orbit
size \(s\) divides \(n/2\) and is at most \(t\). The stabilizer is
generated by the \(s\)-th power of this automorphism. Its fixed
subfield has degree \(2s\) and is the standard field
\(\Q(\zeta^{n/(2s)})\), since \(v_2(5^s-1)=2+v_2(s)\).
Stabilizing the marked class gives exactly the semilinear isometry
tested above. Try the dyadic degrees at most \(\min(n,2t)\).
\end{proof}

\paragraph{How many rational primes can be used without a size bound?}
For a chosen \(d\), allow every odd prime \(p\) satisfying
\[
             p\not\equiv1\pmod {4d},\qquad
             p\not\equiv-1\pmod {2d}.
\]
These are \(2d-3\) of the \(2d\) odd residue classes modulo \(4d\).
For \(p\equiv1\bmod4\), the subgroup generated by \(p\) modulo
\(2n\) contains the congruence kernel modulo \(2d\), since
\(v_2(p-1)\le v_2(2d)\). For \(p\equiv-1\bmod4\) apply the same
argument to \(p^2\), using \(v_2(p^2-1)\le v_2(2d)\). Here the kernel
modulo \(2^k\), \(k\ge2\), is cyclic and any element with
\(v_2(u-1)=k\) generates it, by successive squaring. Thus each prime
above \(p\) extends from \(E\). Products and quotients of these primes,
with arbitrary exponents and arbitrary rational prime sizes, can all
be kept in the parent \(L\). The ramified prime also stays in the
parent. Its ideal is Galois invariant. This applies to the ordinary
coefficient metric, and more generally to a weight in \(E^+\).

In particular \(d=16\) allows 29 of the 32 odd residue classes modulo
64. Increasing the parent degree to 32 covers all primes congruent to
31 modulo 64, and degree 64 covers 125 of the 128 odd classes modulo
256 by the same valuation test. The uniform issue is a growing parent
degree at arbitrary binary prime height. Further odd factors of total cost \(X\) can occur anywhere. A
single factor over a completely split prime outside the parent's support
already makes the valuation pattern of the whole ideal fail literal
descent to any proper subfield. Theorem~\ref{ref:decoding-theory:thm:block-descent} still
runs in polynomial time for polynomial \(X\). Allowing
\(d=O(\log n)\) preserves polynomial time and brings the permitted
fraction of residue classes to \(1-O(1/\log n)\) when \(d\) is of
order \(\log n\). This fraction counts rational congruence classes;
a probability for a cryptographic lattice would require its sampling law.

\section{Odd-prime congruences in higher rank}\hypertarget{ref:decoding-theory:sec:module-orbits}{}\label{ref:decoding-theory:sec:module-orbits}

Let \(L\subset R^r\) be a full submodule of odd index, with the sum
of the coefficient metrics in its \(r\) rows. Read the exponents in
bit-reversed order, taking the \(r\) scalar coordinates at each
exponent consecutively. We bound the width \(W\) of this order from
Section~\ref{ref:decoding-theory:sec:basis-trellis}. The local elementary divisors measure
the size of a congruence. The field of definition of its kernel
determines how many coefficient blocks can be decoded independently.

For each prime ideal \(P\) in the support of \(R^r/L\), let \(L_P\)
be the kernel of the map from \(R^r\) to the \(P\)-primary summand of
\(R^r/L\). Write its local elementary divisor exponents as
\(e_{P,1},\dots,e_{P,r}\ge0\), put \(b=\max_i e_{P,i}\), and set
\(U_P=L_P/P^bR^r\subset (R/P^b)^r\).
Use \(S_p,h_p\) of Lemma~\ref{ref:decoding-theory:lem:decoder-descent} for the rational
prime \(p\) below \(P\), and put \(f_p=[S_p/(P\cap S_p):\F_p]\le2\).
The group \(\operatorname{Gal}(K/\operatorname{Frac} S_p)\) is cyclic
of order \(h_p\). The Frobenius at \(P\cap S_p\) generates it because
the extension is unramified there and the residue degree equals the relative degree.
Its action on \(R/P^b\) is induced by field automorphisms. Let \(s_P\)
be the orbit size of the submodule \(U_P\) under this group.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:module-orbits}{}\label{ref:decoding-theory:thm:module-orbits}
In the stated order,
\[
           W\ \le\ \prod_{P}p^{\,f_p s_P\sum_i e_{P,i}} .
\]
From an integer basis of \(L\), one exact shortest vector or a closest
vector to an arbitrary rational target can be computed deterministically
in \(O(rnW)\poly(\beta)\) bit operations. In particular the algorithm
is quasipolynomial when \(\sum_P f_ps_P(\sum_i e_{P,i})\log p\) is
polylogarithmic in the binary input length \(\beta\).
\end{refDecodingTheorytheorem}

\begin{proof}
Fix \(P\). The stabilizer of \(U_P\) fixes the field \(E\) of degree
\(s_P\) over \(\operatorname{Frac} S_p\).
Writing \(k=h_p/s_P\), this is the standard tower field with
\(S=\mathcal O_E=\Z[\zeta^k]\), since the relative Galois group is
cyclic and this intermediate field has the required degree. The prime
\(Q=P\cap S\) stays inert in \(K/E\). Thus \(T=R/P^b\) is finite
free and unramified over \(B=S/Q^b\), with Galois group
\(G=\operatorname{Gal}(K/E)\). Its trace pairing is perfect, as one
sees by reducing a basis modulo \(Q\) and using separability of the
residue field extension. For a \(B\)-basis \((t_i)\) with trace-dual
basis \((t_i^*)\), each \(u\in U_P\) satisfies
\[
 u=\sum_i t_i\Tr_{T/B}(t_i^*u),\qquad
 \Tr_{T/B}(t_i^*u)=\sum_{\sigma\in G}\sigma(t_i^*u)\in U_P\cap B^r .
\]
The sum belongs to \(U_P\) by stability and to \(B^r\) by the trace
identity. Hence \(U_P=T(U_P\cap B^r)\). Taking inverse images and
using \(Q^bR=P^b\) gives
\[
 D=L_P\cap S^r,\qquad L_P=RD=\bigoplus_{j=0}^{k-1}\zeta^jD .
\]
Over the local discrete valuation rings at \(Q\) and \(P\), the same
uniformizer \(p\) works. A diagonalization of \(D\) at \(Q\) thus
retains its exponents after extension at \(P\). The quotient \(S^r/D\)
is supported only at \(Q\) and has order \(p^{f_ps_P\sum_i e_{P,i}}\).

Each congruence class of exponents modulo \(k\) is contiguous in the
chosen order. At any cut, all its completed and unstarted blocks
contribute zero to the intersection of prefix and suffix syndromes.
Only one copy of \(S^r/D\) can contribute for this \(P\). The full
syndrome group injects into the product of the local syndrome groups
because \(L=\bigcap_P L_P\). At every cut this injection sends the
state group into the product of the local state groups. Multiplying
their bounds proves the claim. Theorem~\ref{ref:decoding-theory:thm:basis-trellis}
computes the actual widths and decodes directly from the basis.
\end{proof}

When \(L_P\) is supplied, its field of definition can also be checked
without enumerating residue classes. Test
\(L_P=R(L_P\cap\Z[\zeta^k]^r)\) by integer linear algebra at each
standard level above \(S_p\). The least relative degree giving equality
is \(s_P\). This test uses the full modulus \(P^b\). For \(r=1\)
the kernel is fixed and \(s_P=1\).

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:module-orbit-sharp}{}\label{ref:decoding-theory:prop:module-orbit-sharp}
Let \(n=4h\) be a power of two, \(P\mid3\), and
\(\eta=\zeta\bmod P\). For \(a\in R/P=\F_{9^h}\), put
\[
 L_a=\{(x,y)\in R^2:y\equiv ax\pmod P\},\qquad
 s=[\F_9(a):\F_9].
\]
All these graphs have local exponents \((0,1)\). Their exact widths
in the stated order are \(9^s\). For \(h\ge4\), with probability at
least \(1-(8/9)^h\) over uniform \(a\), every ordering of the \(2n\)
scalar coordinates has width at least \(3^{n/30}\).
Their squared minima are \(1\) if \(a=0\), \(2\) if
\(a\in\langle\eta\rangle\), and \(3\) otherwise.
\end{refDecodingTheoryproposition}

\begin{proof}
The graph kernel determines \(a\) and Frobenius raises it to the
ninth power. Thus Theorem~\ref{ref:decoding-theory:thm:module-orbits} gives \(W\le9^s\).
For equality put \(\theta=\eta^{h/s}\). Its order is \(8s\), so
\(\F_3(\theta)=\F_{9^s}\) by the order calculation in
Lemma~\ref{ref:decoding-theory:lem:decoder-descent}. In the first block of exponents
\(i=(h/s)j\), \(0\le j<4s\), the middle cut separates even \(j\)
from odd \(j\). If \(s\ge2\), the even powers span
\(D_0=\F_3(\theta^2)=\F_{9^{s/2}}\). The two rows together span
\(D_0+aD_0=\F_{9^s}\) since \(a\notin D_0\). The odd powers give
\(\theta\) times the same space. For \(s=1\), already \(1,\theta^2\)
span \(\F_9\), as \(\theta^2\) has order four. In each case the
intersection has the required order.

For the lower bound under reordering, retain positions \(j,j+h\)
for \(0\le j<h\) in each row and set the other coordinates to zero
modulo three. Each retained pair is one \(\F_9\)-symbol in the basis
\(1,\eta^h\), and the elements \(1,\eta,\ldots,\eta^{h-1}\) form an
\(\F_9\)-basis of \(\F_{9^h}\). The resulting ternary code is the
graph \((u,au)\) in \(\F_9^{2h}\), of size \(3^{2h}\).
For each fixed \(u\ne0,v\), precisely one multiplier satisfies
\(au=v\). A union bound gives probability at most
\[
     9^{-h}\sum_{0\le j\le h/3}\binom{2h}{j}8^j
       \le 9^{-h}\,8^{h/3}(1+8/8)^{2h}=(8/9)^h
\]
of any nonzero word of symbol weight at most \(h/3\). Outside this
event the ternary distance also exceeds \(h/3\). Split any ordering
of the \(4h\) retained scalar positions into sixteen consecutive
intervals of length \(h/4\). If two words give the same fifteen
intervening prefix syndromes, their difference on each interval has
zero syndrome and weight at most \(h/4\), hence vanishes. The fifteen
syndromes therefore determine the word. The shortened state groups embed in the full
state groups at the corresponding cuts because their prefix and suffix
spans only gain columns there. Consequently \(3^{2h}\le W^{15}\)
simultaneously for every order.

Finally \(X^{4h}+1=(X^{2h}+X^h-1)(X^{2h}-X^h-1)\) over \(\F_3\).
One of the two factors vanishes at \(\eta\), giving a word in the
second row with squared norm three. A unit coordinate lies in \(L_a\)
exactly when \(a=0\). For \(a\ne0\), two signed monomials in one
row cannot cancel since \(\eta\) has order \(2n\). A signed monomial
in each row can cancel exactly when \(a\in\langle\eta\rangle\).
\end{proof}

The script \texttt{orbit\_width.py} checks the cut ranks directly.
The squared minimum in this family can therefore be read from a single
field element even for graphs with exponentially wide coordinate trellises.

\section{Recovering subfield blocks at fixed module rank}
\hypertarget{ref:decoding-theory:sec:fixed-rank}{}\label{ref:decoding-theory:sec:fixed-rank}

Let \(L\) be a lattice of rank \(r\) over \(R=\Z[\zeta_{2n}]\), given
by a positive rational Gram matrix \(G\) and an integral isometry \(J\)
with \(J^n=-1\). Fix a dyadic divisor \(2\le d<n\) of \(n\), set
\(e=n/d\), \(E=\Q(\zeta^e)\), \(S=O_E\), and write
\(\pi=1-\zeta\), \(\rho=1-\zeta^e\). An isometry \(T\) is a
\emph{lift} here if
\[
       TJ=J^{1+2d}T,\qquad T^e=1 .
\]
It induces the generator \(\sigma(\zeta)=\zeta^{1+2d}\) of
\(\operatorname{Gal}(K/E)\). For each such \(T\), set
\[
 W=\ker(T-1)\subset L_{\Q},\qquad
 C_j=W\cap\pi^{-j}L\quad(0\le j\le e),\qquad
 D_T=\sum_{j=0}^e\pi^j R C_j\subseteq L .
\]

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:fixed-rank-blocks}{}\label{ref:decoding-theory:thm:fixed-rank-blocks}
For fixed \(r\), an algorithm finds whether a lift exists and, on
success, computes \(Y=\min_T[L:D_T]\). It finds an exact shortest
nonzero vector or an exact closest vector to a rational target in time
\[
    n^{O_r(\log(2n))}\poly(\beta)
           +Y\,2^{O(rd+r)}\poly(n,r,\beta).
\]
The first term uses a bounded-error quantum algorithm. Given a lift,
the second stage is deterministic with \([L:D_T]\) in place of \(Y\).
Projective modules and arbitrary positive definite within-block
metrics are allowed. In particular \(d=O(\log^2 n)\) and
\(\log Y=O(\log^2 n)\) give a quasipolynomial bound.
\end{refDecodingTheorytheorem}

\begin{proof}
Clear the Gram denominator and apply the
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/PaperDefs/P01/PartFive.lean#L340}{module-isometry theorem (Theorem~31.5)}
to \((G,J)\) and \((G,J^{1+2d})\). It returns coset representatives
and subgroup generators describing all intertwining isometries with
the stated success probability. To bound the list, embed the finite
group \(A\) of scalar-linear lattice isometries into
\(\mathrm{GL}_r(\mathbb C)\) at one embedding of \(K\).
Each eigenvalue is a root of unity of order \(m\) with
\(\varphi(m)\le rn\), since it satisfies a polynomial of degree
\(r\) over \(K\). The product formula gives
\(\varphi(m)\ge\sqrt{m/2}\). There are consequently
\((2rn)^{O(r)}\) possible traces. Choose a basis \(a_1,\ldots,a_k\)
of the complex span of \(A\) from its elements, with \(k\le r^2\).
The traces \(\Tr(g a_i)\) distinguish the elements \(g\in A\):
after unitarizing the representation, the adjoint of a difference
lies in the same span, and the trace of its product with that
difference is its squared Hilbert--Schmidt norm. This bounds
\(|A|\le(2rn)^{O(r^3)}\). The intertwining maps form one coset of
\(A\) when nonempty. Enumerate the returned groups by multiplication
and keep just the maps satisfying \(T^e=1\). Compute the indices by
integer normal forms and use a lift of smallest index.

Galois descent gives \(W\otimes_E K=L_{\Q}\). One direct proof uses
the fixed vectors \(\sum_{k<e}T^k(\zeta^i v)\), \(0\le i<e\),
for each \(v\in L_{\Q}\). The Vandermonde matrix on the distinct
\(\sigma^k(\zeta)\) is invertible, so their \(K\)-span contains \(v\).
An \(E\)-independent family of fixed vectors is \(K\)-independent:
normalize a shortest nontrivial relation to have one coefficient one,
apply \(T\) and subtract. Minimality forces all coefficients into
\(E\). Thus \(\dim_E W=r\).

Write \(H\) for the \(K\)-Hermitian form inducing \(G\) by normalized
trace. It exists uniquely since \(J\) is an isometry, by the
nondegenerate field trace pairing applied to scalar multiples of one
argument. The same uniqueness gives
\(H(Tx,Ty)=\sigma H(x,y)\), so \(H(W,W)\subseteq E\).
The \(e\) rational subspaces \(\zeta^i W\), \(0\le i<e\), are
orthogonal with identical block metric
\(q_E(v)=\Tr_{E/\Q}H(v,v)/d\). Indeed the relative trace of
\(\zeta^{i-j}\) vanishes for \(0<|i-j|<e\): its conjugates sum
over the \(e\)th roots of unity, since the conjugates of \(\zeta\)
are exactly the roots of \(X^e-\zeta^e\).

The lattices \(C_j\) form an increasing chain. Put \(C=C_e\).
Since \(\pi^e R=\rho R\), we have \(C_0=\rho C\).
The lattice \(C_0\) spans \(W\), hence \(D_T\) has full rank, and
\[
  (\rho C)R\subseteq D_T\subseteq CR
      =\bigoplus_{i=0}^{e-1}\zeta^i C .
\]
The last equality uses the power basis over \(S\).
The residue space \(B=C/\rho C\) has dimension \(r\) over
\(\F_2\) by local freeness. The subspaces \(B_j=C_j/C_0\) form a flag
from zero to \(B\); choose a binary basis adapted to it. Let \(s_k\)
be the first \(j\) for which the \(k\)-th basis direction occurs.
Multiplication by \(\zeta\) shifts the \(e\) blocks modulo \(\rho\),
as \(\zeta^e=1\) there. In \(B\otimes_{\F_2}\F_2[X]/(X^e+1)\), the image of
\(D_T\) is generated by \((1+X)^j B_j\) under shifts. In the
adapted basis its \(k\)-th component is exactly the binary
repeated-root code \(C_{e,s_k}\) of Section~\ref{ref:decoding-theory:sec:ramified}.
Here \(C_{e,e}=0\). All codewords lift because \(D_T\) contains
the full kernel \((\rho C)R\). The residual quotient is always
annihilated by \(e\): summing the fixed vectors used above gives
\[
  e v=\sum_{i=0}^{e-1}\zeta^{-i}\sum_{k=0}^{e-1}T^k(\zeta^i v)
       \in R C_0\qquad(v\in L),
\]
since each nontrivial ratio \(\sigma^k(\zeta)/\zeta\) is a nonidentity
\(e\)th root. In particular the residual index is a power of two.

Enumerate representatives \(c\) of \(L/D_T\) by Smith normal form.
On \(c+D_T\) subtract \(c\) from the target. Express this difference
in the orthogonal blocks and price each leaf by exact CVP in the
corresponding coset of \(\rho C\), for each label in \(B\).
The ordinary dimension is \(rd\); the rational Gram implementation
of Section~\ref{ref:decoding-theory:sec:block-descent} applies. At each merge use the
two rules of Theorem~\ref{ref:decoding-theory:thm:ramified} separately on the \(r\)
surviving bits, with their respective residual exponents. For a pair of
child labels the surviving label is determined, or the pair is forbidden.
Thus there are at most \(4^r\) comparisons per merge and \(e-1\)
merges. This allows arbitrary interactions of the \(r\) coordinates
within a leaf. For SVP exclude zero only in the branch \(c=0\), using
the nonzero flag and the local SVP price as in
Theorem~\ref{ref:decoding-theory:thm:ramified}. Traceback recovers an original vector.

All integral isometry matrices in the input basis have entries bounded
by \(\sqrt{\operatorname{cond}_2 G}\), whose logarithm is polynomial
in the input length by determinant bounds. Powers of \(J\) may be
reduced using \(J^n=-1\); the binomial coefficients in \(\pi^j\)
have \(O(n)\) bits. Rational kernels, intersections, changes to block
coordinates and Smith representatives therefore have polynomial bit
length. For the last claim one may use HNF coset representatives with
coordinates bounded by the index. Its logarithm is bounded by the
same determinant estimates. Exact leaf pricing costs
\(2^{O(rd)}\poly(n,r,\beta)\) by \cite{ref:decoding-theory:mv}; these costs and the
binary merges give the second term.
\end{proof}

For example, in some hidden \(E\)-basis \(w_1,\ldots,w_r\) of \(W\),
suppose \(L=\bigoplus_k\pi^{s_k}I_k R w_k\) with fractional
\(S\)-ideals \(I_k\) and \(0\le s_k<e\). Then
\(I_k w_k\subseteq C_{s_k}\), and therefore \(D_T=L\).
The basis need not be orthogonal: the leaf CVP uses its full metric.

\begin{refDecodingTheorycorollary}\hypertarget{ref:decoding-theory:cor:fixed-rank-odd}{}\label{ref:decoding-theory:cor:fixed-rank-odd}
Let \(M\) be the input module and \(X\ge1\). Allow a fractional
scalar ideal \(H\), supported above odd primes, with \(M(H)\le X\).
Take the least \(Y=[L:D_T]\) among all lifts of all \(L=H^{-1}M\)
in this list. When such a lift exists, exact SVP and rational-target
CVP on \(M\) take
\[
 X^{O(1)} n^{O_r(\log(2n))}\poly(\beta)
       +Y\,2^{O(rd+r)} X^{O(r)}\poly(n,r,\beta).
\]
\end{refDecodingTheorycorollary}
\begin{proof}
Enumerate \(H\) by Lemma~\ref{ref:decoding-theory:lem:bounded-ideal-list} and apply the
lift search above, dividing the failure probability among the calls.
Write \(D=D_T\) for the selected lift, let \(b\) clear the denominators
of \(H\) with \(b\) odd and positive, and put \(B'=bH\subseteq R\).
Multiplying by this odd ideal gives
\[
       bM=B'L,\qquad [B'L:B'D]=Y,\qquad B'D=D\cap B'CR.
\]
At the prime above two the ideal \(B'\) is the unit ideal; at every
other prime \(L=D=CR\) locally, by the two annihilators \(e\) and
\(\rho\) in the proof above. These local equalities prove the formulas.

Use the \(Y\) cosets of \(B'D\) in \(B'L\), scaling the target by
\(b\). The bit-reversed block trellis of \(B'CR\) has width at most
\(X^{2r}\). Indeed, at every rational prime the localization
\(C\otimes\Z_\ell\) is free of rank \(r\) over the product of local
rings \(S\otimes\Z_\ell\). A basis identifies the cut group with
\(r\) copies of the corresponding local cut group of \(B'\), since
each individual block and its complementary support are preserved.
Multiply the local orders and use Section~\ref{ref:decoding-theory:sec:block-descent}.
For each pair of leaf boundary states, impose both the state
difference modulo \(B'CR\) and the specified vector label in
\(C/\rho C\). Integer normal forms give an empty set or a translate
of a full lattice in dimension \(rd\). Price it by CVP, with the
same SVP flag as before. At each merge the common trellis state adds
one index to the two outer states. The number of comparisons per
coset is at most \(e\,4^r X^{6r}\). Traceback and division by \(b\)
recover the original answer.
\end{proof}

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:large-fixed-rank-index}{}\label{ref:decoding-theory:prop:large-fixed-rank-index}
At rank two and every \(e>1\) above, a lattice with a lift can have
\(Y=2^{(d-1/2)e}\).
\end{refDecodingTheoryproposition}
\begin{proof}
Set \(s=\zeta^{e/2}\). In the coefficient norm take
\[
 L=\{(a,b)\in R^2:b-sa\in2R\},\qquad
 q(a,b)=\|3a+b\|^2+37\|b\|^2 .
\]
Coordinatewise \(T=\sigma\) is a lift since \(\sigma s=-s\).
Its fixed lattice is \(C_0=2S^2\), as \(1,s\) occur at different
positions of the relative power basis even modulo two. Put \(h=2/\rho\); then \(C_e=hS^2\). For bits
\(u,v\), membership of \(h(u,v)\) in \(C_j\) is equivalent to
\(\pi^j h(v-su)=0\bmod 2R\). In the binary power basis
\(h=\sum_{i<d}X^{ei}=(1+X)^{n-e}\) and
\(1+s=(1+X)^{e/2}\). Thus \((1,1)\) first enters the flag at
\(j=e/2\), and the two individual directions first enter at \(j=e\).
The two code exponents are \(e/2,e\), giving \([CR:D_T]=2^{3e/2}\).
Since \([R^2:CR]=2^{2(d-1)e}\) and \([R^2:L]=2^n\), this gives
\([L:D_T]=2^{(d-1/2)e}\).

It remains to check all other lifts. The vectors of squared length at
most 36 span the first \(K\)-axis: they include \((2,0)\), and a nonzero
\(b\) costs at least 37. An \(R\)-linear isometry therefore acts on
this axis by a root of unity, since it preserves \(2R\) and the
coefficient metric. Divide by this scalar. On the second projection
the isometry now acts by a unit \(k\), preserving the quotient metric
\(37\|b\|^2\); hence \(k\) is also a root of unity. Here a unit
preserving the coefficient metric is a signed monomial, as its
coefficient norm is one. Preservation of the orthogonal complement
\(3a+b=0\) forces the map to be
\((a,b)\mapsto(a+(1-k)b/3,kb)\).
Evaluating at \((s^{-1},1)\in L\) gives \((1-k)/3\in R\).
For every nontrivial dyadic root \(k\), the norm of \(1-k\)
is a power of two. Therefore \(k=1\).

All lifts are now \(u\sigma\) with \(u\in\langle\zeta\rangle\) of
relative norm one. On this cyclic root group the relative norm has
image of order \(2d\) by the geometric sum in
Section~\ref{ref:decoding-theory:sec:block-descent}. Its kernel has order \(e\) and equals
the image of \(v\mapsto v/\sigma v=v^{-2d}\). Every lift is thus
conjugate to \(T\) by a scalar root preserving \(L\). Their indices
coincide, proving the bound.
\end{proof}

\section{How large a denominator can hide a short vector?}
\hypertarget{ref:decoding-theory:sec:shells}{}\label{ref:decoding-theory:sec:shells}

The lattice \(R=\Z[\zeta_{2n}]\) has \(2n\) vectors of squared length one,
the signed coefficient vectors \(1,\zeta_{2n},\ldots,\zeta_{2n}^{n-1}\)
and their negatives. Enlarging \(R\) by fractional elements might create a
shorter vector or add vectors of the same length. We determine the entire
first shell when the index of the enlargement is below an exponential
threshold.

For \(0\ne x\in K=\Q(\zeta_{2n})\), its \emph{denominator ideal} is
\[
 A(x)=\{a\in R: ax\in R\},\qquad H(x)=[R:A(x)].
\]
For a rational number \(u/v\) in lowest terms, \(A(u/v)=vR\) and
\(H(u/v)=v^n\). An ideal denominator records divisibility separately at
each prime ideal. For an integral ideal \(D\), the fractional ideal
\(D^{-1}=\{x:xD\subseteq R\}\) contains \(R\) with index \([R:D]\).
An element \(x\) belongs to \(D^{-1}\) exactly when \(A(x)\) divides \(D\).
Write \(q_K(x)=\Tr_{K/\Q}(x\bar x)/n\) for squared coefficient length.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:denominator-energy}{}\label{ref:decoding-theory:thm:denominator-energy}
Suppose \(n\ge2\) is a power of two and \(x\in K\) is nonzero and is not
a root of unity. Put \(H=H(x)\) and \(z=H^{-4/n}\). Then
\[
 q_K(x)\ge 2z,\qquad
 q_K(x)\ge \sqrt{z^2+8z}-1\quad\text{if \(H\) is odd}.
\]
In particular \(q_K(x)\le1\) requires \(H\ge2^{n/4}\). For odd \(H\) it
requires \(H\ge c_0^n\), where
\[
                  c_0=\bigl((2+\sqrt5)/2\bigr)^{1/4}
                     =1.20637\ldots .
\]
\end{refDecodingTheorytheorem}

\begin{proof}
Separate the even and odd coefficients. At a current degree \(d\), put
\(\xi=\zeta_{2d}\), \(L=\Q(\xi)\), \(F=\Q(\xi^2)\). There is a unique
expression \(x=u+\xi v\) with \(u,v\in F\), and
\[
 O_L=O_F\oplus\xi O_F,\qquad q_L(x)=q_F(u)+q_F(v).
\]
If only one component is present, absorb its root-of-unity factor and
continue in \(F\). This preserves the squared length and the
\emph{normalized} denominator \(H^{1/n}\). Indeed, for \(y\in F\) the
denominator in \(L\) is the extension of its denominator in \(F\).
This follows because the valuation of \(y\) and its negative part at a
prime above \(\mathfrak q\) both scale by the ramification index. The ideal norm of
the extended denominator is the square of the norm downstairs. Removing
a root of unity leaves the denominator ideal unchanged.

If this process reaches a rational \(a/b\) in lowest terms, the asserted
bounds follow directly. When \(b\ge2\), \(a^2/b^2\ge2/b^4\) and
\(\sqrt{b^{-8}+8b^{-4}}-1<0\). When \(b=1\), the hypothesis implies
\(|a|\ge2\).

Otherwise both components are nonzero at some degree \(d\). Let \(H_d\)
be the denominator norm there and \(C=A(x)\cap O_F\), with \(A(x)\)
now taken in \(O_L\). The map \(O_F/C\to O_L/A(x)\) is injective, so
\([O_F:C]\le H_d\). For \(w=u,v\), the ideal \(C(w)\) is integral
because the two components of \(a x\) lie in \(O_F\) for every \(a\in C\).
Thus \(|N_{F/\Q}(w)|\ge H_d^{-1}\). Taking the geometric mean over the
\(d/2\) embeddings of \(F\), and using arithmetic mean at the last step,
gives
\[
       q_F(w)\ \ge\ |N_{F/\Q}(w)|^{4/d}\ \ge\ H_d^{-4/d}=z .
\]
Adding the two components proves the first bound.

For the second bound write \(b_0=w\bar w\). Whenever \(2b_0\ne1\), the
ideal \((2b_0-1)C\bar C\) is nonzero and integral, hence
\[
 \operatorname{GM}(|2b_0-1|)\ge z,\qquad
 \operatorname{GM}(b_0)\ge z ,
\]
where \(\operatorname{GM}\) is taken over the embeddings of \(F\).
The geometric mean is superadditive on nonnegative vectors. Indeed, for
two vectors with positive geometric means \(A,B\), apply weighted
arithmetic--geometric mean at each coordinate to the vectors divided by
\(A,B\), with weights \(A/(A+B),B/(A+B)\), and multiply. Continuity
allows zero coordinates. Apply this fact to
\((1+2b_0)^2=(1-2b_0)^2+8b_0\). It yields
\begin{equation}
       (1+2q_F(w))^2\ \ge\ z^2+8z
       \qquad\text{whenever }2w\bar w\ne1 .
       \hypertarget{ref:decoding-theory:eq:component-denominator}{}\label{ref:decoding-theory:eq:component-denominator}
\end{equation}
If \(H\) is odd, each \(w\) is integral at the prime over two, so
\(2w\bar w=1\) is impossible. Add the two component bounds. Finally,
\(\sqrt{z^2+8z}-1\le1\) gives \(z\le2\sqrt5-4\), whose reciprocal is
\((2+\sqrt5)/2\).
\end{proof}

The even threshold is attained. In the quartic ring,
\[
  (1-\zeta_8)^{-1}=(1+\zeta_8+\zeta_8^2+\zeta_8^3)/2
\]
has denominator norm two and squared length one. Extension to degree
\(n\) divisible by four gives denominator norm \(2^{n/4}\). For the
specific question of length at most one we can strengthen the bound.
Define, for \(t\ge0\),
\begin{equation}
 \begin{aligned}
    F(t)&=t^{13/16}|2t-1|^{3/16}
                   \exp\bigl({\tfrac74}({\tfrac12}-t)\bigr),\\
    t_\pm&=(15\pm\sqrt{43})/28,\qquad
    c_1=\max\{F(t_-),F(t_+)\}^{-1/4}=1.22140782\ldots .
 \end{aligned}
 \hypertarget{ref:decoding-theory:eq:odd-shell-constant}{}\label{ref:decoding-theory:eq:odd-shell-constant}
\end{equation}

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:denominator-shell}{}\label{ref:decoding-theory:thm:denominator-shell}
Let \(D\subset R\) be a nonzero integral ideal with \([R:D]<c_1^n\).
The minimum squared length of \(D^{-1}\) is one. In degree \(n\ge4\)
there are \(6n\) shortest vectors if \((1-\zeta_8)R\) divides \(D\),
and \(2n\) otherwise. In degree two there are \(2n\).
In particular, an odd-index enlargement in this range has exactly the
signed coefficient units as its shortest vectors.
\end{refDecodingTheorytheorem}

\begin{proof}
Take \(0\ne x\in D^{-1}\) of squared length at most one. Its denominator
satisfies \(H\le [R:D]<c_1^n\). Descend as in the previous proof.
In the rational case the denominator \(b=H^{1/n}<c_1<2\) gives \(b=1\)
and the original vector is a signed coefficient unit.

In the mixed case consider a nonzero component \(w\) with
\(2w\bar w\ne1\). Let \(t\) run over the conjugate values of \(w\bar w\).
The two denominator estimates above say
\(\operatorname{GM}(t)\ge z\) and \(\operatorname{GM}(|2t-1|)\ge z\),
where \(z=H_d^{-4/d}\). If \(q_F(w)\le1/2\), the average of \(t\)
is at most \(1/2\). Taking geometric means in
\eqref{ref:decoding-theory:eq:odd-shell-constant} would give
\[
 \operatorname{GM}(F(t))
 =\operatorname{GM}(t)^{13/16}\operatorname{GM}(|2t-1|)^{3/16}
       \exp\bigl({\tfrac74}({\tfrac12}-q_F(w))\bigr)\ \ge\ z.
\]
But \(F\) vanishes at zero and \(1/2\) and tends to zero at infinity.
Away from those zeros its logarithmic derivative is
\[
 \frac{13}{16t}+\frac{3}{8(2t-1)}-\frac74
       =\frac{-56t^2+60t-13}{16t(2t-1)}.
\]
The only possible maxima are \(t_\pm\). Thus \(F(t)\le c_1^{-4}<z\),
a contradiction. Every such component costs strictly more than \(1/2\).
A component with
\(2w\bar w=1\) costs exactly \(1/2\). Thus both components satisfy
\(w\bar w=1/2\), and the squared length of \(x\) is one. There is no
rational \(w\) with \(w^2=1/2\), so \(d\ge4\) and \(i=\sqrt{-1}\in F\).

Set \(w'=(1+i)w\). At the unique prime of \(F\) over two, conjugation
fixes the prime and \(2v(w)=-v(2)\). Multiplication by \(1+i\) cancels
this denominator exactly and changes no odd valuation.
The discarded denominator factor has norm \(2^{d/4}\), the absolute norm
of \(1+i\) in \(F\). The denominator norm of \(w\) was at most \(H_d\)
because its denominator divides \(C\). For the denominator of \(w'\)
this gives
\[
 H_F(w')^{1/(d/2)}
   \le (H_d/2^{d/4})^{2/d}
   <c_1^2/\sqrt2<2^{1/4}.
\]
Here \(c_1<2^{3/8}\) follows by evaluating
\(F(1/4)=2^{-29/16}e^{7/16}>2^{-3/2}\).
Since \(w'\bar w'=1\), Theorem~\ref{ref:decoding-theory:thm:denominator-energy} forces
\(w'\) to be a root of unity. Such an element in a dyadic ring is a
signed power of its distinguished root because its integral coefficients
have sum of squares one.

The mixed word is consequently, up to a root of unity,
\((1+\xi^k)/(1+i)\) with \(k\) odd. In \(L\) the numerator generates the
prime of norm two because \(-\xi^k\) is a primitive \(2d\)-th root and
its cyclotomic polynomial has value two at one. The prime over two is
unique by total ramification (equivalently, \(X^d+1\equiv(X+1)^d\bmod2\)
in the integral power basis). The denominator \(1+i\) has norm \(2^{d/2}\)
in \(L\). After cancellation the normalized denominator is
\(2^{1/2-1/d}\). For \(d\ge8\) it is at least \(2^{3/8}>c_1\).
Hence \(d=4\), and every exceptional word has denominator
\(D_*=(1-\zeta_8)R\) in the original field.

In degree four, \(D_*^{-1}/R\) has two cosets. The nonintegral one has
four half-integral coefficients, each congruent to \(1/2\bmod\Z\).
Its vectors through squared length one are exactly the \(2^4=16\)
choices of signs on those four halves. In degree \(n\), write coefficients
in the \(n/4\) blocks
\(\zeta_{2n}^{j}\Z[\zeta_8]\), \(0\le j<n/4\).
These blocks are orthogonal and extending \(D_*^{-1}\) extends each
block separately. Each exceptional vector occupies just one block.
If \(D_*\mid D\) this adds \(16(n/4)=4n\) vectors to the \(2n\) signed
units. Otherwise none is present.
\end{proof}

In supplied coefficient coordinates this gives a polynomial-time algorithm
for the complete shell. In degree \(n\ge4\), test \(D\subseteq D_*\) by
integer linear algebra and write down the indicated vectors. The norm-two
example proves sharpness at \(2^{n/4}\) for general denominators.
Appendix~\ref{ref:decoding-theory:app:certificate} gives a rational certificate extending the
entire \(2n/6n\) classification to \([R:D]<1.23^n\).

For odd denominators there is also an upper bound on any universal
threshold. In degree \(32\) take the prime \(p=7937\), \(r=1707\), and
write \(u_i\) for the centered residue of \(9r^i\bmod p\) for \(0\le i<32\).
Put \(x=\sum_i(u_i/p)\zeta_{64}^i\). Integer arithmetic gives
\[
            r^{32}=-1\bmod p,\qquad
            \sum_{i=0}^{31}u_i^2=62\,995\,969=p^2.
\]
Thus \(x\) has squared length one, and its first coefficient \(9/p\)
makes it nonintegral. Its pairing with every integral word \(f\) is
congruent to \(9f(r)/p\bmod\Z\), so \(x\) belongs to the one-check
dual. More explicitly, the coefficient vector of \(\zeta p x\bmod p\)
is \(r^{-1}\) times that of \(px\bmod p\), including the wrapped entry
since \(r^{32}=-1\). Consequently \(a x\) is integral precisely when
\(a(r^{-1})=0\bmod p\). Its denominator ideal has norm \(p\).
Extension to each dyadic \(n\) divisible by 32 gives denominator
\(7937^{n/32}\) and preserves squared length. Hence the optimal universal
base for excluding odd-denominator nonroots of squared length at most
one lies between \(1.23\) and \(7937^{1/32}\approx1.32392768\).

For comparison, lower bounds for the logarithmic Weil height in cyclotomic
fields apply directly to denominators when \(x\bar x=1\). In that case
every complex absolute value is one and the height is \(\log H(x)/n\)
\cite{ref:decoding-theory:height}. The ball \(q_K(x)\le1\) also permits embeddings with
\(|\sigma(x)|>1\), for which the height contains an additional positive
term. The component estimate treats this larger ball.

\section{Half the consecutive checks at a split prime}
\hypertarget{ref:decoding-theory:sec:jacobi}{}\label{ref:decoding-theory:sec:jacobi}

Let \(p\equiv1\bmod 2n\) be prime, choose \(\omega\in\F_p^\times\) of
order \(2n\), and write \(\zeta=\zeta_{2n}\), \(m=n/2\). For odd
\(1\le j<2n\), put \(P_j=(p,\zeta-\omega^j)\), using any integer lift
of \(\omega^j\). Evaluating a polynomial at \(\omega^j\) modulo \(p\)
has kernel \(P_j\). These distinct primes all have norm \(p\) and
\(\prod_{j\text{ odd}}P_j=pR\), by factoring \(X^n+1\) modulo \(p\).
The lattice defined by the first \(k\) checks is
\[
 I_k=P_1P_3\cdots P_{2k-1},\qquad I_0=R.
\]
Its coefficient vectors are the integral lifts of the code satisfying
these checks, and its index in \(R\) is \(p^k\). This integral lift
is called Construction~A. In the \(j\)-th row, starting at \(j=0\),
the \(i\)-th coefficient has weight \(\omega^i(\omega^{2i})^j\).
Thus these consecutive checks are a generalized Reed--Solomon
parity-check matrix. Distances in the lifted lattice are Euclidean.
Fixing the first
exponent at one matters.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:jacobi-half}{}\label{ref:decoding-theory:thm:jacobi-half}
There is \(a\in R\) with \(I_m=aR\) and \(a\bar a=p\).
Multiplication by \(a\) therefore multiplies every squared distance by
\(p\). The shortest squared length is \(p\), with exactly \(2n\) shortest
vectors. A shortest vector or a closest vector to any rational target
can be computed deterministically in polynomial time in \(n,\log p\)
and the target bit length, from \(p,\omega\).
\end{refDecodingTheorytheorem}

\begin{proof}
Define a character \(\chi:\F_p^\times\to\langle\zeta\rangle\) by lifting
\(t^{(p-1)/(2n)}\) under \(\omega\mapsto\zeta\), and put \(\chi(0)=0\).
Take its Jacobi sum
\[
                  a=\sum_{t\in\F_p}\chi(t)\chi(1-t).
\]
Its absolute square is \(p\) \cite{ref:decoding-theory:conrad}.
For a nontrivial character \(\theta\), let
\(g(\theta)=\sum_{t\in\F_p}\theta(t)e^{2\pi i t/p}\).
Expanding \(|g(\theta)|^2\) and substituting \(t=uy\) for \(y\ne0\)
leaves the inner sum \(\sum_{y\ne0}e^{2\pi i(u-1)y/p}\).
It is \(p-1\) at \(u=1\) and \(-1\) elsewhere, giving
\(|g(\theta)|^2=p\).
In \(g(\chi)^2\), group pairs by their sum \(s\). The contribution at
\(s=0\) vanishes because \(\chi^2\) is nontrivial. For \(s\ne0\),
dividing both entries by \(s\) gives \(g(\chi)^2=a\,g(\chi^2)\)
after summation.
It follows that \(a\bar a=p\). Every embedding replaces \(\chi\) by an
odd power and yields the same identity.

Reduce \(a\) at \(P_j\). Its value in \(\F_p\) becomes
\(\sum_t t^e(1-t)^e\), where \(e=j(p-1)/(2n)\). For \(j<n\), the
exponents after expansion run from \(e\) to \(2e<p-1\).
Each power has sum zero over \(\F_p\), so \(a\in P_j\).
Thus \(aR\subseteq I_m\). The absolute norm of \(a\) is \(p^{n/2}\),
which equals \([R:I_m]\), and inclusion is equality.

To compute \(a\) one can avoid the \(p\)-term sum. Construct \(I_m\) by
integer linear algebra on its check matrix. Its product with its
conjugate is \(pR\), since their two sets of exponents partition all
odd residues. Apply the deterministic polynomial-time prescribed-generator
algorithm of Lenstra and Silverberg to \(I_m,p\)
\cite[Theorem~1.3]{ref:decoding-theory:lenstra}. The existence proof guarantees an output
\(a'\) generating \(I_m\) with \(a'\bar a'=p\). Its ratio with \(a\)
is an integral unit of squared length one, hence a signed monomial.
The shortest vectors are therefore exactly the rotations of \(a'\).
For a target \(t\), divide by \(a'\), round each power-basis coefficient
to a nearest integer, and multiply back. Independent rounding choices
describe every tie.
\end{proof}

There is also an exact test for any chosen set of \(m\) checks. Let
\(J\) be its ideal. Every nonzero \(x\in J\) satisfies
\[
 q_K(x)\ge |N_{K/\Q}(x)|^{2/n}\ge [R:J]^{2/n}=p.
\]
The first inequality is arithmetic--geometric mean over the embeddings.
Equality in both holds precisely when \(x\bar x=p\) and \(xR=J\).
Thus \(\mu(J)=p\), where \(\mu\) denotes squared minimum, is equivalent
to existence of the same kind of similarity as above. Test \(J\bar J=pR\)
and, if it holds, apply the prescribed-generator algorithm with input
\((J,p)\). This decides the equality case and supplies a rounding decoder
on success, for any half-set given by its checks.

For example, take \(n=8\), \(p=17\), \(\omega=3\). The character sum
gives \(a=-2\zeta+2\zeta^2-\zeta^4+2\zeta^6+2\zeta^7\).
For \(t=a(3+3\zeta+2\zeta^2)/6\) the nearest points are
\(0,a,a\zeta,a(1+\zeta)\). Each has squared distance
\(17(1/4+1/4+1/9)=187/18\).
The same degree and prime illustrate the role of the starting exponent.
The four checks \(3,5,7,9\) define an ideal \(J\) containing both
conjugate factors \(P_7,P_9\) in its factorization, and neither
\(P_1\) nor \(P_{15}\). Thus \(J\bar J\ne pR\).
The equality test above therefore gives \(\mu(J)>17\). Exact enumeration gives
\(27\) with sixteen minimizers.

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:half-windows}{}\label{ref:decoding-theory:prop:half-windows}
Let \(\sigma(\zeta)=-\zeta\) and write \(I^\#=\bar I^{-1}\) for the
dual ideal in the coefficient pairing. For \(0\le s\le m\),
\[
             I_{m+s}=a\,\sigma(I_s),\qquad
             I_{m-s}=a\,\sigma(I_s^\#).
\]
More generally, delete \(v\) checks from the designated half-set and add
\(u\) checks from its complement. Given the checks, exact SVP and
arbitrary-target CVP on the resulting ideal take
\(p^{O(u+v)}\poly(n,\log p,\beta)\) deterministic bit operations,
where \(\beta\) includes the target bit length. At \(u=v=0\) the bound
is polynomial. For \(u=0\) and \(p^v<1.23^n\), the entire shortest shell
is the \(2n\) rotations of \(a\), of squared length \(p\).
\end{refDecodingTheoryproposition}

\begin{proof}
The coefficient pairing is \(\Tr_{K/\Q}(x\bar y)/n\). Since the power
basis is orthonormal, \(R^\#=R\). Testing against an ideal and all its
\(R\)-multiples gives \(I^\#=\bar I^{-1}\).
The map \(\sigma\) shifts an odd exponent by \(n\) and acts on coefficients
by changing signs in the odd positions. Consequently \(\sigma(I_s)\)
adds precisely the \(s\) primes following \(I_m\).
The exponents of \(I_{n-k}\) are the complement of the negatives of
\(1,3,\ldots,2k-1\), so \(I_{n-k}=pI_k^\#\). Dualize the formula for \(I_{m+s}\)
and use \(p/\bar a=a\) to get the formula for \(I_{m-s}\).

For arbitrary edits let \(U\) be the product of the \(u\) added primes
and \(V\) the product of the \(v\) deleted primes. Dividing the new ideal
by \(a\) gives \(UV^{-1}\). The index \([UV^{-1}:U]\) equals \(p^v\).
Enumerate these cosets by Smith normal form. In a representative
\(z+U\), subtract \(z\) from the target after scaling it by \(1/a\).
The remaining variable is an integral word in \(U\). Read its coefficients
one at a time and accumulate its \(u\) evaluations in \(\F_p^u\), keeping
the least squared distance at each state. For each residue of a coefficient,
use the nearest lift to its target coordinate because later state transitions
depend only on that residue. End at the all-zero state. For SVP in the
zero coset, keep a bit indicating whether an entry is nonzero and allow
the least-cost nonzero lift of residue zero. This excludes the zero
vector and retains a least-cost nonzero path. In other cosets zero
is already excluded. There are \(p^u\) states per layer and at most \(p\)
residues to try per coordinate. If \(u=0\), use ordinary rounding within
each coset. Compare the final costs over all cosets and transport the
selected vector by \(a\). This gives the stated bound, including
quasipolynomial time for \((u+v)\log p=O(\log^2 n)\).

With deletions only, \(V^{-1}\) is an overideal of odd index \(p^v\).
Theorem~\ref{ref:decoding-theory:thm:denominator-shell} identifies its shortest shell when
\(p^v<c_1^n\), and Appendix~\ref{ref:decoding-theory:app:certificate} extends this
conclusion to \(p^v<1.23^n\). Multiplication by \(a\) gives the claim.
\end{proof}

\paragraph{Recovering the shell after deletions.}
For the divided overideal \(D^{-1}\supset R\), the word \(1\) gives an
incumbent of squared length one. Its least squared slope equals its
rank-one determinant scale \(\N(D)^{-2/n}=p^{-2v/n}\).
If \(p^v\le C^{n/2}\) for any fixed \(C\), the closed ball through one
therefore contains the full shortest shell and lies within the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md#19h-complete-affine-balls-in-every-fixed-native-rank}{certified fixed-multiple quantum list bound}. Repricing this list and
multiplying back by \(a\) gives every original minimum in zero-error
expected \(n^{O_C(\log n)}\poly(\beta)\) time.
The classical \(1.23^n\) criterion above identifies the shell in advance.
The earlier rational-shift construction gives the explicit ratio \(1.7342\)
using membership in the Hermitian value ideal.

One extra check has a different consequence. The preceding identity gives
\[
                    \mu(I_{m+1})=p\,\mu(I_1).
\]
All root checks can be written in time polynomial in \(n,\log p\).
Dividing a numerical answer by \(p\) recovers the original one-check
minimum, and the computed similarity transports vectors in both
directions. The same numerical relation holds for any single added
exponent because each of the primes \(P_j\) is a Galois conjugate of \(P_1\),
and Galois conjugation permutes signed coefficient vectors. Thus allowing
one extra check at unrestricted prime size includes the numerical
one-check problem.

\paragraph{A quasipolynomial family with a growing normalized minimum.}
For the first \(s\le n/2\) checks a nonzero \(f=\sum_i f_i\zeta^i\)
satisfies \(q_K(f)\ge\sum_i|f_i|\ge 2s+1\). To see the second
inequality, replace each entry by \(|f_i|\) copies of the field element
\(\operatorname{sgn}(f_i)\omega^i\). If their total number \(h\) is
at most \(2s\), their odd power sums up to \(2s-1\) vanish by the checks.
Newton's identities then show inductively that every odd elementary
symmetric function through index \(h\) vanishes. Indeed a term with even
power-sum index has an earlier odd elementary factor, and division by an
index at most \(h<p\) is valid. For odd \(h\) this contradicts the
nonzero product of the entries. For even \(h\) the monic polynomial with
these entries as roots is even, so its roots occur in opposite pairs.
The construction uses at most one sign from each distinct pair
\(\{\omega^i,-\omega^i\}\), again a contradiction.

Take \(s=\lfloor\log_2 n\rfloor\) and a split prime \(p\le n^A\) for
fixed \(A\). For sufficiently large \(n\), binary words of weight
\(w=\lceil(2A+1)s\rceil\) number at least
\((n/w)^w>p^s\). Two have the same \(s\) evaluations, and their nonzero
difference has squared length at most \(2w\). Thus \(\mu(I_s)=\Theta(s)\)
and \(\mu(I_{m+s})=\Theta(p\log n)\). The Gram determinant of \(I_{m+s}\)
is \(p^{2(m+s)}\), the square of its index. Its normalized minimum
\(\mu(I_{m+s})/p^{2(m+s)/n}\) is consequently \(\Theta(\log n)\),
while the edit decoder takes \(n^{O_A(\log n)}\) time.
For a finite instance, \(n=64,p=257,\omega=9\) and \(s=3\) give the word
\(-1-\zeta-\zeta^3-\zeta^{12}+\zeta^{39}+\zeta^{50}-\zeta^{59}\).
It vanishes at the first three roots and attains the lower bound seven.
The squared minimum at 35 checks is therefore \(7\cdot257=1799\).

\paragraph{A worked instance on both sides of half.}
Take \(n=64\), \(p=65537\), \(\omega=13987\).
Here \(2^{n/4}=65536<p<c_0^{64}<c_1^{64}\), as one sees for the first
strict upper bound from
\((2+\sqrt5)/2>21/10\) and \((21/10)^{16}>65537\).
After one deletion, the odd denominator bound gives the same 128 shortest
vectors as at half. For one addition, the signed residues
\(\{\pm\omega^j:0\le j<64\}\) are all distinct, since
\(\omega^{64}=-1\bmod p\). Consequently no nonzero word of squared
length one or two vanishes at \(\omega\). But
\[
 f=-1+\zeta^6-\zeta^{32},\qquad
 \omega^6=65282,\quad\omega^{32}=65281\pmod p
\]
does vanish and has squared length three. We therefore obtain the exact
values
\[
 \begin{array}{c|ccc}
     \text{number of checks}&31&32&33\\ \hline
     \text{squared minimum}&65537&65537&196611 .
 \end{array}
\]
An independent check enumerates the \(65536\) nonintegral cosets of
\(I_1^\#/R\). They are represented by
\(k(1,\omega,\ldots,\omega^{63})/p\), \(1\le k<p\). Centering the
coefficients modulo one gives the nearest point to zero in each coset
and a least nonintegral squared length of \(220020/65537>3\).

\section{Which self-dual negacyclic codes admit exact rounding?}
\hypertarget{ref:decoding-theory:sec:selfdual}{}\label{ref:decoding-theory:sec:selfdual}

Let \(Q\ge2\) be an integer. A negacyclic code is an additive subgroup
of \((\Z/Q\Z)^n\) closed under the signed shift. Equivalently it is an
ideal modulo \(Q\) in \(R\). Its integral lift \(I\) satisfies
\(QR\subseteq I\subseteq R\). Two codewords are orthogonal when their
ordinary dot product vanishes modulo \(Q\). Thus the lift of the dual
code is \(Q I^\#=Q\bar I^{-1}\), and self-duality says exactly
\[
                        I\bar I=QR .
\]
For example, at a completely split prime the exponents at \(P_j\) and
\(P_{-j}\) must sum to one. A code can choose either of the two at each
pair. For \(Q=p^k\) the sum is \(k\) and there are \((k+1)^{n/2}\)
choices. This description classifies the codes over a split
prime \cite{ref:decoding-theory:bakshi}. Their Euclidean decoding problem concerns the
geometry of the integral lifts.

Divide the metric of a self-dual lift by \(Q\). The resulting lattice
is integral and unimodular, meaning that it equals its metric dual. We
call it \emph{cubic} if it is isometric to \(\Z^n\) with the ordinary
sum of squares. The following formulation also applies when the metric
is part of the input.

\begin{refDecodingTheorylemma}\hypertarget{ref:decoding-theory:lem:selfdual-class}{}\label{ref:decoding-theory:lem:selfdual-class}
Put \(q_\alpha(x)=\Tr_{K/\Q}(\alpha x\bar x)/n\) for a totally
positive \(\alpha\in K^+\). Among unimodular lattices \((I,q_\alpha)\),
two in the same ordinary ideal class are isometric by a field
multiplier. The cubic case consists precisely of the
principal ideal class and can be recognized and decoded in deterministic
polynomial bit time. In all other classes every nonzero vector has
squared length at least three.
\end{refDecodingTheorylemma}

\begin{proof}
The metric dual is \((\alpha\bar I)^{-1}\), so unimodularity gives
\(\alpha I\bar I=R\). If \(I'=zI\) carries another such form
\(q_{\alpha'}\), then \(\alpha' z\bar z/\alpha\) is a totally positive
real unit. Every such unit in this tower is a real unit square by
Weber's signature theorem \cite{ref:decoding-theory:units}. Dividing \(z\) by its square
root makes multiplication an isometry. This is the dyadic case of
Bayer-Fluckiger's uniqueness of the unimodular form in a class
\cite[Proposition~3.1]{ref:decoding-theory:bayer}.

A principal ideal consequently gives the cubic lattice. Conversely,
if \(q_\alpha(x)=1\), the totally positive algebraic integer
\(\alpha x\bar x\) has arithmetic mean one over its embeddings.
Its norm is a positive integer, so equality in arithmetic--geometric
mean forces \(\alpha x\bar x=1\). The integral ideal \((x)I^{-1}\)
then has norm one. Thus \(x\) generates \(I\). Lenstra and Silverberg's
algorithm tests \((I,1/\alpha)\) and returns such a generator whenever
it exists \cite[Theorem~1.3]{ref:decoding-theory:lenstra}. In those coordinates rounding
solves CVP.

There is a short way to exclude squared length two from the other
classes. Suppose \(q_\alpha(x)=2\). The lattice \(U=xR\) is even and
generated by the roots \(\zeta^i x\) of squared length two. The
classification of simply laced root lattices makes it an orthogonal
sum of components of types \(A,D,E\) \cite{ref:decoding-theory:roots}. Multiplication by
\(\zeta\) permutes the components transitively, since the span of an
orbit is a nonzero rational invariant subspace and \(X^n+1\) is
irreducible. If there are \(s\) components of rank \(d=n/s\), both
numbers are powers of two. The return map \(\zeta^s\) on one component
has order \(2d\), since its \(d\)-th power is \(-1\). For \(d\ge2\)
a component of type \(A_d\) is impossible. Its automorphisms are
permutations of \(d+1\) letters times a sign, and a permutation of
power-of-two order here has order at most \(d\). The remaining types
of power-of-two rank are \(A_1,D_d,E_8\), of determinants \(2,4,1\).
Hence \([I:U]^2=\det U\) is a power of two. The ideal \((x)I^{-1}\)
is supported above two, whose unique prime is principal. Therefore
\(I\) is principal as well.
\end{proof}

For completeness, write \(\zeta=\zeta_{2n}\). In real degree \(e\ge2\) the unit
\(1+\zeta+\bar\zeta\) has norm \(-1\). Indeed the minimal polynomial
of \(\zeta+\bar\zeta\) is obtained from \(T_1(Y)=Y\) by
\(T_{2k}=T_k^2-2\), and \(T_e(-1)=-1\). Its signature has odd weight,
so is a unit of the cyclic group algebra
\(\F_2[t]/((t+1)^e)\). Its conjugate signatures span all signs.
The real degree-one case is immediate. Dirichlet's unit theorem gives exactly \(2^e\) real unit square classes,
so a totally positive unit is a square.

For a self-dual lift this gives a polynomial-time test for squared
minimum \(Q\), and failure certifies a lower bound of \(3Q\).

\subsection{Primes for which every conjugate-pair choice is cubic}
\hypertarget{ref:decoding-theory:sec:selfdual-primes}{}\label{ref:decoding-theory:sec:selfdual-primes}

Let \(K^+=\Q(\zeta+\zeta^{-1})\) be the fixed field of complex conjugation
\(c\), and write \(G=\operatorname{Gal}(K/\Q)\). Fix a split prime
\(p\equiv1\bmod 2n\) and a prime \(P\) of \(K\) above it. A choice of one
prime from each conjugate pair gives
\[
         J_S=\prod_{\sigma\in S}\sigma P,
         \qquad G=S\sqcup cS.
\]
Such a set \(S\) is a CM type. The connection between a fixed type and
prime ideals generated by Weil numbers is classical
\cite[Proposition~2.3 and Theorem~2.4]{ref:decoding-theory:boxall}. Here we ask when
\emph{every} choice gives a cubic lattice \((J_S,q_0/p)\).

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:all-selfdual-types}{}\label{ref:decoding-theory:prop:all-selfdual-types}
All \(2^{n/2}\) choices are cubic if and only if \([cP]=[P]\) in
\(\mathrm{Cl}(K)\), or equivalently if \([P]\) extends from
\(\mathrm{Cl}(K^+)\). Two cubic choices differing in just one conjugate
pair already imply that every choice is cubic. For fixed \(n\), these
primes have relative natural density \(1/h^-\) among split primes, where
\(h^-=|\mathrm{Cl}(K)|/|\mathrm{Cl}(K^+)|\).
\end{refDecodingTheoryproposition}

\begin{proof}
A cubic choice has a generator with absolute square \(p\) by
Lemma~\ref{ref:decoding-theory:lem:selfdual-class}. If two such ideals differ in the choice
of \(\sigma P\) or \(c\sigma P\), their quotient is principal. Applying
\(\sigma^{-1}\) gives \([cP]=[P]\).

Write \(e\) for extension of ideal classes from \(K^+\). The norm
after extension is squaring, so \(e\) is injective by the oddness of
the dyadic class numbers \cite{ref:decoding-theory:weber}. If \(b=[P]\) is fixed by \(c\),
then \(b^2=e(\N_{K/K^+}b)\). Since \(b\) has odd order, it is a power
of \(b^2\) and belongs to the image of \(e\). Conversely, write
\(P=z\mathfrak a R\) with \(\mathfrak a\) a fractional ideal of \(K^+\).
Every \(S\) restricts once to each automorphism of \(K^+\), giving
\[
 J_S=a_S R,\qquad
 a_S=\N_{K^+/\Q}(\mathfrak a)\prod_{\sigma\in S}\sigma z,
 \qquad a_S\bar a_S=\N_{K/\Q}(P)=p .
\]
In particular, a principal \(P\) suffices.

The Hilbert class field of \(K\) is Galois over \(\Q\). Under the Artin
isomorphism the subgroup \(e(\mathrm{Cl}(K^+))\) is stable under Galois
conjugation, since \(G\) commutes with \(c\). Chebotarev's theorem
therefore gives the proportion \(|\mathrm{Cl}(K^+)|/|\mathrm{Cl}(K)|\)
among primes splitting in \(K\).
\end{proof}

One prescribed-generator test on \(((cP)/P,1)\) decides the simultaneous
condition in deterministic polynomial time. Indeed, this ideal times its
conjugate is \(R\), so Lemma~\ref{ref:decoding-theory:lem:selfdual-class} turns principality
into existence of a generator of absolute square one
\cite[Theorem~1.3]{ref:decoding-theory:lenstra}. For \(p<1.23^n\), Proposition~\ref{ref:decoding-theory:prop:certified-shell}
shows that the only vectors of squared length one in \(P^{-1}\) are signed
roots of unity. None belongs to \((cP)/P\), which has valuation one at
\(cP\). Hence at most \(2^{n/2-1}\) choices are cubic in this range,
by pairing choices that differ at \(P\).

There is also a positive-density family at nonsplit primes. Suppose
\(2n\ge64\), and exclude \(p\equiv1\bmod64\) and \(p\equiv-1\bmod32\).
The remaining 29 of the 32 odd residue classes modulo 64 all admit
conjugate-pair choices, and every choice is cubic. To see this, put
\(D=\langle p\bmod 2n\rangle\) and \(L=K^D\). If \(p\equiv1\bmod4\),
then \(a=v_2(p-1)\le5\) and \(D\) is the congruence kernel modulo
\(2^a\). If \(p\equiv-1\bmod4\), then \(a=v_2(p+1)\le4\) and
\(\langle p^2\rangle\) is the kernel modulo \(2^{a+1}\).
In both cases \(c\notin D\) and \(L\) is a CM subfield of
\(\Q(\zeta_{32})\). The latter field has class number one \cite{ref:decoding-theory:masley}.
Total ramification at two makes it disjoint over \(L\) from the Hilbert
class field of \(L\), whose compositum remains unramified. Hence \(L\)
also has class number one. The prime
\(p\) splits completely in \(L\), and each prime over \(p\) there extends
to a prime of \(K\). Applying the preceding generator formula to a
principal prime in \(L\) and extending its ideal proves the claim.

\subsection{Two metric models from degree 32}
\hypertarget{ref:decoding-theory:sec:degree32-models}{}\label{ref:decoding-theory:sec:degree32-models}

Write \(S=\Z[\xi]\) for \(\xi=\zeta_{64}\). Its class number is 17
\cite{ref:decoding-theory:cycloclass}. Put \(P=(193,\xi-94)\) and \(B=P/\bar P\). Then
\(B\bar B=S\), and its coefficient lattice has squared minimum three
with 1024 shortest vectors. The cubic lattice \(S\) has squared minimum
one with 64 shortest vectors. These two metric models account for all
the ideal classes of \(S\).

Here are arithmetic certificates for the identification. For odd
\(1\le j<32\), put \(P_j=(193,\xi-94^j)\). The accompanying program
\texttt{self\_dual\_negacyclic.py} verifies generators of \(P^{17}\) and
of each \(P_j/P^{w_j}\) by exact ideal equality. The residues \(w_j\bmod17\)
are \(1,12,11,2,8,7,14,13\), followed by the same list in reverse.
Dividing each verified generator by its conjugate gives a norm-one
multiplier. Thus \(B^{17}\) is norm-one principal, and \(P_j/\bar P_j\)
is a norm-one multiple of \(B^{w_j}\). The latter ideals and their inverses
are Galois conjugates of \(B\), and the residues \(\pm w_j\) exhaust
\(1,\ldots,16\). Exact rational ellipsoid enumeration on \(B\) gives the
minimum and shell size above, excluding a norm-one generator. If \(B\)
were principal, the absolute square of any generator would be a totally
positive real unit. Every such unit in a dyadic cyclotomic field is a
real unit square, so one could rescale to a norm-one generator.
Therefore \(B\) generates the ordinary class group. Every nontrivial
class has a representative among its conjugates, whose coefficient
lattices are isometric by signed permutations.

\paragraph{Recognizing an extension and decoding it.}
Let \(n\ge32\) be dyadic, \(R=\Z[\zeta_{2n}]\), and \(L\subseteq R\)
be a supplied coefficient ideal with \(L\bar L=QR\), as for the lift
of a self-dual code modulo \(Q\). Test \(M=S\) and sixteen Galois
conjugates of \(B\), one for each nonzero residue. For each, ask whether
\(L/(MR)=(u)\) with \(u\bar u=Q\) by the polynomial-time
prescribed-generator algorithm \cite{ref:decoding-theory:lenstra}.
Some test succeeds exactly when the ordinary class of \(L\) extends
from \(S\). In fact a successful test exhibits the extension. Conversely,
for a matching class any generator \(\gamma\) of the quotient has
\(\gamma\bar\gamma/Q\) a totally positive real unit, which the square
property lets us remove. With \(h=n/32\), the \(h\) power-basis blocks
of \(MR=\bigoplus_{i<h}\zeta_{2n}^i M\) are orthogonal. The squared
minimum is consequently \(Q\) or \(3Q\), with \(64h\) or \(1024h\)
shortest vectors, respectively. For arbitrary-target CVP divide the
target by \(u\), solve the \(h\) fixed-dimensional block problems and
multiply their assembled answer by \(u\). The squared distances add
before scaling by \(Q\). This is polynomial bit time on the recognized
class for every \(n\).

This test covers every self-dual code at every modulus in degree 32.
It also gives a simple uniform family in every larger dyadic degree.
Allow powers of two in the modulus and any odd factors \(p\) satisfying
\(p\not\equiv1\pmod {128}\) and \(p\not\equiv-1\pmod {64}\).
These are 61 of the 64 odd residue classes modulo 128. At each such odd
prime the decomposition group contains the kernel of reduction modulo
64. For \(p\equiv1\bmod4\) this follows from \(v_2(p-1)\le6\);
for \(p\equiv-1\bmod4\) use \(v_2(p^2-1)\le6\) and the subgroup
generated by \(p^2\). Thus every odd prime ideal in the lift extends
from \(S\). At two the unique prime is principal. The class of the
whole lift therefore extends from \(S\), independent of the exponents
or the size of the modulus. Common-subfield descent already explains
the bounded dimension here. The two models identify the exact squared
minimum and the number of shortest vectors throughout this family.

\paragraph{A complete count at one underlying prime.}
At \(p=193\), the sixteen conjugate pairs give two choices each for a
self-dual ideal modulo \(p\). Relative to the Jacobi half-set, switching
\(P_j\) to \(\bar P_j\) adds \(-w_j\bmod17\). The program enumerates all
\(2^{16}\) masks. At \(Q=p^2\), the local exponents of each pair are
\((1+d,1-d)\) with \(d\in\{-1,0,1\}\). Dividing by \(p\) gives class
increment \(dw_j\), so a 17-entry counting recurrence sums all \(3^{16}\)
choices. Residue zero selects the cubic model.
\[
\begin{array}{r|r|r|r|r}
 Q&\text{self-dual ideals}&\text{cubic}&\text{noncubic}
      &\text{squared minima}\\ \hline
 193&65\,536&3\,856&61\,680&193,\ 579\\
 37\,249&43\,046\,721&2\,532\,161&40\,514\,560&37\,249,\ 111\,747
\end{array}
\]
Only 536 masks occur as a single two-character Jacobi sum at \(p\),
allowing all nontrivial characters with nontrivial product.
For example, with bit zero denoting the pair \(j=1\), mask
\texttt{0x5e21} is cubic and lies outside all 536 patterns.
The program supplies its 32 integer generator coefficients and verifies
all evaluations and negacyclic inner products directly. Mask
\texttt{0x6a2c} is noncubic. Independent enumeration in the original
coordinates checks both complete shells, and both models at \(p^2\)
on codes of additive type
\((\Z/p^2\Z)^3\oplus(\Z/p\Z)^{26}\), as verified by Smith form.

\subsection{One conjugate-pair switch represents every unimodular class}
\hypertarget{ref:decoding-theory:sec:one-switch}{}\label{ref:decoding-theory:sec:one-switch}

For \(K=\Q(\zeta_{2n})\) and \(R=\Z[\zeta_{2n}]\), consider a fractional
ideal \(I\) with metric \(q_\alpha(x)=\Tr_{K/\Q}(\alpha x\bar x)/n\),
where \(\alpha\in K^+\) is totally positive. Bayer-Fluckiger's
classification identifies the ideal classes admitting a definite
unimodular form by their relative ideal norm and establishes uniqueness
of the form on a given ideal in the dyadic case
\cite[Proposition~3.1]{ref:decoding-theory:bayer}. The following representation realizes
every such class by changing a specified check of the Jacobi half-set.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:one-switch}{}\label{ref:decoding-theory:thm:one-switch}
Let \((I,q_\alpha)\) be integral and unimodular. There exist a prime
\(p\equiv1\bmod 2n\) and \(\omega\in\F_p^\times\) of order \(2n\) such that,
with \(m=n/2\), \(P=P_1=(p,\zeta_{2n}-\omega)\), and
\(I_m=P_1P_3\cdots P_{n-1}\), there is an \(R\)-linear isometry
\[
 (I,q_\alpha)\ \simeq\ (J,q_0/p),\qquad
 J= I_m\,\bar P/P .
\]
One may take \(\log_2 p\le694\,n\log_2 n+O(1)\). Given \(p,\omega\)
realizing the representation, the isometry is computable in deterministic
polynomial time in the input length and \(\log p\).
\end{refDecodingTheorytheorem}

\begin{proof}
Unimodularity gives \(\alpha I\bar I=R\). Thus \(c=[I]\) in
\(\mathrm{Cl}(K)\) satisfies \(\bar c=c^{-1}\). By Weber's theorem the
class number of the full dyadic cyclotomic field \(K\) is odd \cite{ref:decoding-theory:weber}.
Let \(b\) be the unique square root of \(c^{-1}\) in its class group.
Then \(\bar b=b^{-1}\) by uniqueness, and \(\bar b/b=c\).

Let \(H\) be the Hilbert class field of \(K\). Since \(K/\Q\) is
Galois, \(H/\Q\) is Galois as well. Under the Artin isomorphism
\(\mathrm{Cl}(K)\simeq\operatorname{Gal}(H/K)\), take the conjugacy
class of \(b\) in \(\operatorname{Gal}(H/\Q)\). Apply the unconditional
least-prime theorem of Thorner and Zaman \cite[Theorem~1.1]{ref:decoding-theory:thorner}
to that class, with abelian subgroup \(\operatorname{Gal}(H/K)\).
Its fixed field is \(K\), and its characters have conductor one because
\(H/K\) is unramified. Writing \(D_K=n^n\) for the absolute discriminant
gives an unramified rational prime
\[
 p\ll D_K^{694}+D_K^{232}n^{290n}\ll n^{694n}
\]
with an absolute implied constant. The Frobenius class restricts to
the identity on \(K\), so \(p\) splits completely in \(K\). Choose a
prime of \(H\) with Frobenius \(b\). Its restriction \(P\) to \(K\) has
ideal class \(b\), and choosing \(\omega=\zeta_{2n}\bmod P\) identifies
it with \(P_1\).

By Theorem~\ref{ref:decoding-theory:thm:jacobi-half}, \(I_m\) is principal and
\(I_m\bar I_m=pR\). Replacing \(P_1\) by its conjugate \(P_{2n-1}\)
therefore gives \([J]=\bar b/b=c\) and \(J\bar J=pR\).
Lemma~\ref{ref:decoding-theory:lem:selfdual-class} now gives the desired isometry. To
compute it, form \(V=JI^{-1}\). Then \(V\bar V=p\alpha R\), and
Lenstra and Silverberg's prescribed-generator algorithm produces
\(t\) with \(V=tR\) and \(t\bar t=p\alpha\)
\cite[Theorem~1.3]{ref:decoding-theory:lenstra}. Multiplication by \(t\) is the isometry.
\end{proof}

The bound controls the length of a description by \(p,\omega\).
Searching all primes up to that bound can take \(n^{O(n)}\) trials.
The proof supplies polynomial-time verification of a proposed pair
and leaves efficient construction of such a pair from \(I\) open.

At a supplied prime there is a simple certificate for some noncubic
instances of the theorem. Suppose \(p<1.23^n\), and find a polynomial
\(f\in P\) with three nonzero coefficients, each \(\pm1\), by testing
signed triples at the given evaluation root. Then \(a\bar f\in J\)
has squared length \(3p\), where \(a\) generates \(I_m\) and
\(a\bar a=p\). Proposition~\ref{ref:decoding-theory:prop:all-selfdual-types} and its
denominator argument exclude a cubic lattice after this one switch.
Lemma~\ref{ref:decoding-theory:lem:selfdual-class} proves that the displayed vector is shortest.

For example, at \(p=12289\) take \((n,\omega)=(512,10302)\) or
\((1024,1945)\). The respective polynomials
\(1-X^{197}+X^{174}\) and \(1-X^{879}-X^{19}\) vanish at \(\omega\).
Both lifted codes therefore have squared minimum \(36867\). The replay
computes the Jacobi sum as an integer vector, multiplies by \(\bar f\),
and verifies all 256 or 512 prescribed checks, respectively. These are
the ring degrees and modulus used in Falcon \cite{ref:decoding-theory:pqgraph}. The examples
here are rank-one self-dual codes. Falcon public keys define rank-two
NTRU lattices.

\section{What the parameters look like in examples}\hypertarget{ref:decoding-theory:sec:experiments}{}\label{ref:decoding-theory:sec:experiments}

\paragraph{The binary constraint together with an odd ideal.}
In degree eight we used \(P_{17}=(17,\zeta-3)\),
\(P_3=(3,\zeta^4+\zeta^2+2)\) and \(I=(1-\zeta)^aP_3P_{17}\).
For each \(0\le r\le8\) the replay takes \(a=-8+r\) and \(a=8+r\).
All 18 answers, including ties, agree with exact rational ellipsoid
enumeration in the original ideal. For example the target used at
\(a=9\) has three closest points at squared distance \(70/3\).

A second check uses \(n=16\), \(\xi=\zeta^4\), \(A=(2-\xi)\) in
\(\Z[\xi]\), and \(H=(97,\zeta-19)\). We took \(w=2+\zeta\) and
\(\alpha=(3+\xi+\bar\xi)/(w\bar w)\). The algorithm priced all
194 binary and mod-97 labels on each quartic block. For the lattice
\(w(1-\zeta)^r ARH\), with the target specified in the replay,
the squared distances at \(r=1,3\) were respectively
\(41372048/1638425\) and \(52487168/1638425\), each attained once.
Independent enumeration in the original metric verified both answers
and two affine congruence variants. This experiment supplies the
change of coordinates \(w\); recognition from a hidden chart uses the
prescribed-generator algorithm. The program also exhausts all binary
words through block length 16 to check the recursion with unequal
symbol costs.

\paragraph{A prime ideal with two growing degrees.}
At \(n=1024\) and \(p=97\), the order of \(97\) modulo \(2048\) is 64.
There are 64 coefficient blocks, each of dimension 16. In each block a
single equation takes values in \(\F_{97}\). The index of one prime ideal
in \(R\) is \(97^{64}\), yet \(97\) possible partial sums per block suffice
for arbitrary-target CVP. For the prime \((97,\zeta^{64}-19)\) and the
target sequence specified below, the exact squared distance was \(124484/961\),
with 16 closest points. The direct recurrence compared 9,038,848 predecessor
costs. The cyclic distance transform inserted 279,552 parabolas and
queried 99,328 positions. An independent solver reduced each block basis
and used exact rational ellipsoid enumeration starting from its own
nearest-plane radius. It returned the same distance and multiplicity
after 13,039 search nodes. The independently implemented block solver took less wall time here than
either Python recurrence. Node counts, parabola insertions and
comparisons represent different units of work. One can therefore have
a better worst-case guarantee without a faster computation on this target.
 More generally, for a single prime ideal in
supplied coordinates, or its inverse, the two algorithms together give
\[
            2^{O(\min\{d_p,\log(2p)\})}\poly(n,\beta).
\]
For the dimension bound, take the contraction of the underlying prime
by integer linear algebra, invert that contraction for an inverse prime,
and use exact CVP or SVP in each block \cite{ref:decoding-theory:mv}. Given the prime
ideal basis the contraction needs no modular polynomial factorization.
For the \(p\)-bound use Theorem~\ref{ref:decoding-theory:thm:main}. This choice retains the
bit-polynomial single-prime regimes of the subfield algorithm.

Both degrees can grow indefinitely. For each \(b\ge2\), take
\(n=2^{2b-1}\) and a prime \(p\equiv1+2^b\bmod 2^{b+1}\) with
\(p=2^{O(b)}\). Linnik's theorem supplies such a prime \cite{ref:decoding-theory:linnik}.
Lemma~\ref{ref:decoding-theory:lem:decoder-descent} gives \(d_p=2^{b-1}\) and residue degree
\(2^b\) upstairs. Thus the prime ideal index is at least
\(2^{\Omega(\sqrt n\log n)}\), the block dimension is
\(\Theta(\sqrt n)\), and Theorem~\ref{ref:decoding-theory:thm:main} is polynomial in the
input length. For a version with only odd primes in which common descent
also stops, multiply by one prime over \(q\equiv1\bmod 2n\) with
\(q=n^{O(1)}\), again supplied by Linnik. Here \(q\ne p\).
The mixed decoder still has \(M=pq=n^{O(1)}\). In fact the product
cannot even be Euclidean-similar to an ideal extended from a proper
subfield \(E\). If \(I\) were similar to \(JR\), with squared scale
\(c>0\), evaluation on any nonzero lattice vector would give \(c\in\Q\).
Taking Gram determinants would then give
\[
              \N(I)^2=c^n\N_E(J)^{\,2[K:E]} .
\]
The \(q\)-valuation of the left side is two. On the right it is divisible
by four because \(4\mid n\) and \(2\mid[K:E]\). This contradiction
uses only the determinant and holds for any choice of the two primes
above \(p\) and \(q\).

\paragraph{Measuring the number of partial sums.}
Return to \(P_2P_3\). One can implement this example using ordinary integer
arithmetic. Take \(h=n/4\) and represent \(\F_9\) as
\(\F_3[T]/(T^2+T+2)\). Here \(T\) has order eight. In the group of
indices \(j,j+h,j+2h,j+3h\), accumulate the four coefficients with
weights \(1,T,T^2,T^3\), and require a zero sum before leaving the group.
Also carry the parity of all coefficients read so far. Six candidate
residues per coefficient suffice for both tests. This is a direct
implementation of the recurrence in Appendix~\ref{ref:decoding-theory:sec:decoder}.
It also gives a short stand-alone algorithm for this example.

What does the choice of order save? At the halfway cut in ordinary
coefficient order, each group has supplied the columns \(1,T\) and still
has to supply \(T^2,T^3\). Both pairs span \(\F_9\). Either half can
therefore attain every tuple of \(n/4\) sums, and either parity can be
chosen independently by adding 3 to one coefficient. A partial tuple
requires its own complementary suffix. Thus the smallest possible
number of conventional trellis states at this cut in the written axes is
\(2\cdot9^{n/4}\). In bit-reversed order, the two pairs within an active
group are \(1,T^2\) and \(T,T^3\), which again each span \(\F_9\).
The corresponding peak is exactly 18.

There is also a shorter decoder for this particular ideal. Put
\(\xi=\zeta^h\) and \(g=1+\xi+\xi^3\). Since
\((\xi+\xi^3)^2=-2\) and \(\overline{\xi+\xi^3}=-(\xi+\xi^3)\),
we have \(g\bar g=3\). At \(T\), \(1+T+T^3=0\), hence \(g\in P_3\);
equality of ideal norms gives \(P_3=gR\).
The condition for \(P_2\) is that the coefficient sum is even. Divide
the target by \(g\), round each coordinate, and if the sum is odd,
change one rounded coordinate in the direction with least added cost.
Indeed any correction to an odd sum has at least one odd coordinate
change, and all changes from nearest integers have nonnegative cost.
Multiplying back by \(g\) solves CVP in \(P_2P_3\). The table below
compares state counts in the written coordinates. The parity decoder
explains why this example alone cannot demonstrate a practical advantage
over a method that changes coordinates.

\begin{center}
\begin{tabular}{rrrr}
\toprule
Degree & Exact squared CVP distance & Peak states & Residue trials\\
\midrule
4    & \(1502/961\)   & 18 & 258\\
8    & \(2251/961\)   & 18 & 522\\
32   & \(9314/961\)   & 18 & 2106\\
128  & \(28343/961\)  & 18 & 8442\\
512  & \(129707/961\) & 18 & 33786\\
1024 & \(237820/961\) & 18 & 67578\\
\bottomrule
\end{tabular}
\end{center}
The targets use the same deterministic sequence in every degree.
Start with \(u_0=17\), set
\(u_{i+1}=(1664525u_i+1013904223)\bmod 2^{32}\), and take
\(t_i=((\lfloor u_{i+1}/2^{16}\rfloor\bmod97)-48)/31\).
A trial is one outgoing residue tested at one reachable state, including
a trial discarded at the end of a block. All denominators are cleared
before comparing costs. In degrees four and eight we also enumerated
every integer point in the closed ball through the reported candidate
and tested the defining congruences. The parity-correction decoder
independently confirmed the distance in every row.

\paragraph{Positive and negative factors above one prime.}
Take \(n=8\) and
\[
 I=(5,\zeta^4-2)(17,\zeta-3)(17,\zeta-5)^{-1}.
\]
The coefficient order is \(0,4,2,6,1,5,3,7\).
At 5 the algorithm closes a block at each pair. At 17 it carries an
offset and a partial sum through all eight coordinates.
The squared minimum is \(115/17\), with 16 shortest vectors. For the target
\[
                    (41,-19,34,22,-37,20,-36,44)/34
\]
the squared distance is \(4447/1156\) and the closest point is unique.
For example, a shortest vector has numerator
\((-14,4,-6,-8,12,33,-7,19)\) over \(17\), and the closest point has
numerator \((16,-7,2,31,-38,6,-26,22)\) over \(17\).
A direct computation formed a basis of \(I\) from its three defining
ideals and enumerated the rational ellipsoid through each candidate.
It agreed with the signed decoder on both optima.

\paragraph{An all-odd mixed product.}
In degree 64 take \(I=(17,\zeta^8-3)(257,\zeta-9)\), with index
\(17^8\cdot257\). The determinant argument above applies at 257.
The local condition at 17 uses eight groups and the one at 257 spans
all 64 coefficients. On the target sequence above, the cyclic update
reached \(17\cdot257=4369\) states and found a unique closest point at
squared distance \(9949/961\). A second solver enumerated short candidates
within each group and combined their evaluations modulo 257. Starting
from its own lower bound \(9298/961\), it reached the same optimum in
five rounds, visiting 5,812 local search nodes and testing 4,527
combinations. This sparse search took less time in the two Python
implementations on this target. The dense algorithm gives a bound
uniform over targets, including those with many competitive partial sums.

\paragraph{Reproducing the calculations.}
The companion archive contains the sources and offline experiments.
The program \texttt{basis\_decode.py} accepts a full rational column basis,
a coordinate order and an optional rational target. Applied directly to a
basis of the signed ideal above, it found the same two optima. Its cut widths
were \(1,1445,289,1445,289,1445,289,1445,1\). It also verifies that a
one-dimensional lattice with a 101-digit coordinate period needs only one
state at either cut. The basis program uses SymPy for integer linear algebra.
Run \texttt{python3 mixed\_width.py} for the table and
\texttt{python3 reproduce.py} for the ideal, graph and Jacobi
examples. For the scaled fractional vectors themselves run
\texttt{python3 mixed\_signed.py}. The \texttt{reproduce.py} driver uses PARI/GP for ideal arithmetic and the
small-dimensional enumerations. The companion also contains the cyclic distance transform and the independently
initialized block solver. In degree 64 the deletion check
enumerates the cosets of the one-check dual, and the addition check tests
the one- and two-term obstructions and a three-term witness
(Section~\ref{ref:decoding-theory:sec:jacobi}). These are classical computations with exact
integer or rational comparisons.

\paragraph{A remaining case.}
A particularly short description of an open algorithmic case is one
evaluation at a split prime \(p\) of size \(2^{\Theta(n)}\). The syndrome
table for a general target can then have \(p\) entries. At the designated
half-set, the similarity in Theorem~\ref{ref:decoding-theory:thm:jacobi-half} bypasses this
table altogether. Adding a single further check gives an ideal similar
to the one-check ideal itself. Thus a bound quasipolynomial in \(n\) and
polynomial in \(\log p\) for that neighbouring family would already advance
the one-check problem.

\section{Lee decoding from reciprocal odd checks}
\hypertarget{ref:decoding-theory:sec:reciprocal-lee}{}\label{ref:decoding-theory:sec:reciprocal-lee}

Let \(R=\Z[X]/(X^n+1)\), where \(n\ge2\) is a power of two. Write
\(\|x\|_1=\sum_i|x_i|\) and \(\|x\|^2=\sum_i x_i^2\) in the coefficient
basis. Fix a prime \(p\equiv-1\bmod 2n\), an element
\(\omega\in\F_{p^2}\) of order \(2n\), and \(1\le 2k\le n\) with \(2k<p\).
Consider the ring homomorphism
\[
  \Phi(x)=\bigl(x(1)\bmod 2,\ S_1(x),\ldots,S_k(x)\bigr),
  \qquad S_j(x)=x(\omega^{2j-1})\in\F_{p^2}.
\]
Berlekamp's negacyclic Lee decoder uses odd moments
\cite{ref:decoding-theory:berlekampLee}. In the present residue class, Frobenius supplies
the inverse moments as well. Reciprocal defining sets also occur in
the theory of reversible negacyclic codes \cite{ref:decoding-theory:reversibleLee}.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:reciprocal-lee}{}\label{ref:decoding-theory:thm:reciprocal-lee}
Given \(\omega\) and a value of \(\Phi\), a deterministic algorithm
polynomial in \(n\) and \(\log p\) returns the unique integer word of
Lee weight at most \(2k\) with that value, or reports its absence.
The ideal \(I=\ker\Phi\) has index \(2p^{2k}\), and every nonzero
\(x\in I\) satisfies \(\|x\|^2\ge\|x\|_1\ge4k+2\).
\end{refDecodingTheorytheorem}

\begin{proof}
For a word of Lee weight \(w\le2k\), form a multiset \(U\) containing
\(|x_i|\) copies of \(\operatorname{sgn}(x_i)\omega^i\) at each nonzero
coordinate \(i\). Thus \(U\) never contains both \(a\) and \(-a\).
Its odd power sums are \(S_j(x)\), and the corresponding sums of the
inverse elements are \(S_j(x)^p\), since \(\omega^p=\omega^{-1}\).
Set \(D(T)=\prod_{a\in U}(1-aT)\) and \(f(T)=D(-T)/D(T)\).
The given moments determine
\[
 F(T)=\exp\!\left(2\sum_{j=1}^k
       S_j\,\frac{T^{2j-1}}{2j-1}\right)
       \pmod {T^{2k+1}}.
\]
Indeed, expansion of the logarithm of each
\((1+aT)/(1-aT)\) gives \(f(T)\equiv F(T)\). All divisions through
degree \(2k\) are valid. At infinity each such factor satisfies
\((T+a)/(T-a)=-(1+a^{-1}T)/(1-a^{-1}T)\). Consequently
\[
 f(1/T)\equiv(-1)^s F^{(p)}(T)\pmod {T^{2k+1}},
 \qquad s=x(1)\bmod 2=w\bmod 2,
\]
where the superscript applies Frobenius to the coefficients.

Take \(s\in\{0,1\}\), put \(h=2k-s\), and write
\(Q^*(T)=T^hQ(1/T)\) for any polynomial of degree at most \(h\).
Solve the following affine linear equations for \(Q\), with \(Q(0)=1\):
\[
 \begin{aligned}
 Q(-T)&\equiv F(T)Q(T)                    &&\pmod {T^{2k+1}},\\
 Q^*(-T)&\equiv F^{(p)}(T)Q^*(T)           &&\pmod {T^{2k+1}}.
 \end{aligned}
\]
The signs in the second line cancel because \(h\equiv s\bmod2\).
Any true denominator gives a solution
\(P(T)=D(T)(1+T^2)^{(h-w)/2}\). The even factor pads the degree
to \(h\) while preserving the ratio at both places.

For any two solutions \(P,Q\), the first line implies that
\(C(T)=Q(-T)P(T)-P(-T)Q(T)\) is divisible by \(T^{2k+1}\).
The second implies that \(T^{2h}C(1/T)\) is divisible by the same
power. Hence \(\deg C\le2h-2k-1<2k+1\) unless \(C=0\), forcing
\(C=0\). This argument also covers solutions of degree less than \(h\).
When a true word exists, coprimality of \(D(T)\) and \(D(-T)\) now
shows that every solution is \(Q(T)=D(T)H(T)\), with the common
multiplier \(H(-T)=H(T)\). Thus any solution yields the true reduced
denominator upon cancellation of \(\gcd(Q(T),Q(-T))\) and normalization
at zero. Test all \(2n\) factors \(1-aT\), with \(a=\pm\omega^i\),
by repeated division to recover signed integer multiplicities. Accept
only a fully split denominator giving a word of weight at most \(2k\)
with the prescribed checks and parity. Inconsistency or failed
verification proves absence, and the reduced denominator proves
uniqueness. The linear system, trial divisions, and verification use
polynomially many finite-field operations.

Frobenius pairs the exponents \(2j-1\) and \(-(2j-1)\bmod 2n\).
These \(k\) distinct pairs give distinct quadratic factors of
\(X^n+1\bmod p\). The Chinese remainder theorem gives surjectivity
onto the \(k\) field coordinates, independently of reduction
modulo \((2,X-1)\), proving the index. A kernel word of Lee weight
at most \(4k\) can be written as \(x'-x''\) by splitting its signed
units into two groups of size at most \(2k\) and negating the second.
Then \(\Phi(x')=\Phi(x'')\), so uniqueness gives \(x'=x''\).
Every kernel word has even Lee weight, which gives the stated bound.
\end{proof}

\begin{refDecodingTheorycorollary}\hypertarget{ref:decoding-theory:cor:reciprocal-lee-graph}{}\label{ref:decoding-theory:cor:reciprocal-lee-graph}
For any \(a\in R/I\), give the graph
\(\{(x,y)\in R^2:x\bmod I=a(y\bmod I)\}\) the squared norm
\(\|x\|^2+2k\|y\|^2\). For any bound \(B<4k\), one call to the
decoder decides whether the graph contains a nonzero word of squared
norm at most \(B\). If it does, the algorithm finds the exact minimum
and every minimizing word.
\end{refDecodingTheorycorollary}

\begin{proof}
A nonzero word with \(y=0\) costs at least \(4k+2\). Every remaining
word under the bound has \(\|y\|^2=1\), so its tag \(y=\pm X^i\) is a
unit acting by a signed coordinate permutation. Multiplying both
coordinates by \(y^{-1}\) gives \((z,1)\) with \(z\bmod I=a\) and
\(\|z\|_1\le\|z\|^2\le B-2k\). Decode \(a\) and test this squared
norm bound. Upon acceptance the minimum is \(2k+\|z\|^2\) and the
minimizers are exactly \((yz,y)\) for the \(2n\) signed monomials \(y\).
\end{proof}

For \(4k\le n\), the \(\binom n{4k}\) binary words of weight \(4k\)
all have even parity. Some coset of \(I\) thus contains at least
\(\lceil\binom n{4k}/p^{2k}\rceil\) such words, each of squared norm
strictly below the kernel minimum. At \(n=65536\), \(p=131071=2n-1\)
and \(k=22\), this gives more than \(2^{213}\) weight-\(88\) words in
one coset. This counting argument proves existence of the coset.

\section{Can a change of coordinates remove a large prime?}\hypertarget{ref:decoding-theory:sec:limits}{}\label{ref:decoding-theory:sec:limits}

For one split check, a direct decoder has \(p\) possible partial sums.
Conceivably another basis of Euclidean coordinates could avoid this
cost. There is an exact answer for the coordinate model of
Theorem~\ref{ref:decoding-theory:thm:basis-trellis}. Allow any lattice \(\Lambda\subset\Q^n\)
Euclidean-similar to the given lattice, with the ordinary sum of squares
in its new coordinates, and any order of those coordinates. Write
\(W_{\min}\) for the smallest attainable peak cut order. The change of
coordinates can forget the ring action entirely.

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:single-cut}{}\label{ref:decoding-theory:prop:single-cut}
Let \(n\ge4\) be a power of two, \(p\equiv1\bmod 2n\) a prime and
\(P=(p,\zeta-\omega)\) a single evaluation ideal, with \(\omega\)
of order \(2n\). Then \(W_{\min}(P)=W_{\min}(P^{-1})=p\).
More generally, a fractional ideal \(J=\prod_j P_j^{e_j}\) supported
above \(p\) has \(W_{\min}(J)\ge p\) whenever the integers
\(e_j+e_{-j}\) do not all have the same parity. Here indices are read
modulo \(2n\).
\end{refDecodingTheoryproposition}

\begin{proof}
The elementary divisors of a Gram matrix at \(p\) are the valuations of
its Smith diagonal entries, after subtracting the valuation of any
denominator used to make the matrix integral. A lattice basis change
preserves this multiset. A similarity between two rational lattices
multiplies all squared lengths by a rational number, as seen by
evaluating on one nonzero vector. It therefore adds the same integer
to every Gram valuation.

Suppose all cut orders of \(\Lambda\) are prime to \(p\). In the ring
\(\Z_p\) of \(p\)-adic integers these orders are units. Hence at every
cut the sum of the two supported sublattices equals
\(\Lambda\otimes\Z_p\), by the quotient description in
Section~\ref{ref:decoding-theory:sec:basis-trellis}. Each prefix projection consequently
preserves this local lattice. Subtract successive prefix projections.
Each coordinate projection preserves it as well, so it is a direct sum
of one-dimensional lattices \(p^{a_i}\Z_p\) on the coordinate axes.
The ordinary squared metric gives diagonal entries \(p^{2a_i}\) in
this local basis. All the Gram valuations have the same parity in
every similar presentation.

For a single check there is an elementary way to compute the
valuations. Put \(v=(1,\omega,\ldots,\omega^{n-1})\) using integer
lifts. The dual of \(P\) in the coefficient pairing is
\(\Z^n+\Z v/p\), by pairing and the index \(p\).
We have \(v\cdot v=0\bmod p\) by the geometric sum, so
\(pP^\#\subset P\). Thus \(P^\#/P\) has order \(p^2\) and is killed
by \(p\). Its two nontrivial Smith factors are \(p,p\). The remaining
\(n-2\) factors are one. The parities differ, so some cut in every chart
has order divisible by \(p\). In the original order each nonempty side of
a cut spans \(\F_p\), attaining peak \(p\).

For the general assertion, the \(n\) simple roots modulo \(p\) lift to
\(\Z_p\), and evaluation identifies \(R\otimes\Z_p\) with
\(\Z_p^n\). Conjugation interchanges \(j\) and \(-j\), and the trace
is the sum of the coordinates. The Gram block on the corresponding
pair of ideal coordinates is
\[
      \frac{p^{e_j+e_{-j}}}{n}\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Its two Gram valuations are both \(e_j+e_{-j}\). This proves the
parity criterion, including the lower bound for \(P^{-1}\).
Since \(R\subset P^{-1}\) with index \(p\) and \(R\) splits at every
coefficient cut, all native cut orders for \(P^{-1}\) divide \(p\).
\end{proof}

In particular, adding or deleting one check at the designated half-set
gives \(W_{\min}=p\), by the similarity in Section~\ref{ref:decoding-theory:sec:jacobi}.
Below half the shortest shell can nevertheless be given in polynomial
bit time for \(p<1.23^n\). Thus even an optimal rational Cartesian
presentation can require exponentially many states for a lattice whose
shortest vectors are explicitly known.

The metric hypothesis matters. In degree four take
\(P=(2-\zeta_8)R\) above \(17\) and let \(v_i=(2-\zeta_8)\zeta_8^i\).
Put \(a_1=v_0+v_2,\ a_2=v_0-v_2,\ b_1=v_1+2a_1/5,\ b_2=v_3-2a_2/5\).
The four rational axes \(b_1,a_1,a_2,b_2\) are orthogonal, with
squared lengths \(17/5,10,10,17/5\). In these coordinates the lattice
word with coefficients \((u,v,w,z)\) in the \(v_i\) basis is
\[
 \bigl(v,\ (u+w)/2-2v/5,\ (u-w)/2+2z/5,\ z\bigr).
\]
The two exterior cuts have order five. In the middle the two halves
share only the integer or half-integer class of \((u+w)/2\).
The cut orders are \(1,5,2,5,1\). Thus rational axes with individual
weights really can have smaller width.

\paragraph{How often can unequal weights help?}
Put \(X=2^{n/4}\), and choose a rational prime uniformly from the split
primes in \([X,2X)\). With probability tending to one exponentially
fast, \emph{every} orthogonal coordinate system with finite cut orders
has peak at least \(2^{n/1022}\). The bound holds simultaneously for
every prime ideal above the chosen prime. We give the details to
distinguish this average statement from the exact all-prime result above.

Let \(\mu\) denote the squared minimum of \(P\).
The count of integer vectors with squared length at most \(n/128\)
is at most
\[
  2^{6n/128}\left(1+2\sum_{k\ge1}2^{-6k^2}\right)^n
       \le 2^{6n/128}(65/63)^n < 2^{n/8}.
\]
Every such nonzero word is a nonzero algebraic integer. Its absolute
field norm is at most \((n/128)^{n/2}\) by arithmetic--geometric mean.
A prime at which the word vanishes divides this integer, so a word can
account for only \(O(\log n)\) primes of the interval, across all choices
of root. The Siegel--Walfisz theorem gives \(\gg X/n^2\) split primes
there since \(2n=O(\log X)\) \cite{ref:decoding-theory:sw}. The exceptional proportion is
therefore \(O(n^2\log n\,2^{-n/8})\). For the other primes,
\(\rho=\mu/p^{2/n}\ge n/256\), using \(p^{2/n}\le2\).

We apply the classical relation between trellis complexity and the
Hermite parameter \(\rho\) \cite{ref:decoding-theory:blake}. Here is a direct volume argument.
For \(n\ge512\), divide the ordered orthogonal axes into 512 consecutive
groups of dimension \(d=n/512\). Intersect the lattice with each group
span to obtain a lattice \(K_j\). The quotient by \(\bigoplus_j K_j\)
injects into the product of the 511 cut groups at group boundaries.
Indeed, if every prefix projects to a lattice vector, the successive
differences give all 512 pieces in the lattice. Thus all \(K_j\) have
full rank in their spans and the index is at most \(W^{511}\).
Minkowski's convex body theorem applied to a cube gives
\(\mu\le d\,\operatorname{covol}(K_j)^{2/d}\) in each group.
Multiplying covolumes and dividing by \(\operatorname{covol}(P)=p\)
yields \(W^{511}\ge(\rho/d)^{n/2}\ge2^{n/2}\), as claimed.
The conclusion bounds the state count for conventional exact membership
trellises in scalar coordinates.

\paragraph{A fast test at the large-prime boundary.}
Let \(H=\langle\omega\rangle\subset\F_p^\times\).
A word of squared length three consists of three signed coordinate
units. Its evaluations are three elements of \(H\) with distinct
supports modulo sign. Lengths one and two cannot vanish. Normalize
the first entry of an ordered triple to one. A shortest word of length
squared three exists exactly when some \(u\in H\) has
\(w=-1-u\in H\) and \(1,u,w\) are pairwise distinct modulo sign.
If \(k\) values of \(u\) pass this test, the entire shell has \(2nk/6\)
vectors. There are \(2n\) choices for the first entry and six orderings
per word. A table of the \(2n\) signed residues implements the test and
recovers the words in polynomial time in \(n,\log p\).

For instance if \(p\mid2^n-1\), take \(i=\omega^{n/2}\).
Then \((1+i)^{2n}=(2i)^n=1\). The elements \(1,i,-(1+i)\) have
distinct supports since \(p>5\). Hence the squared minimum is three.
There are unconditionally infinitely many split examples of this kind.
For each dyadic \(m\ge4\), take any prime divisor \(p\) of \(2^m+1\)
and set \(n=2m\). The order of 2 modulo \(p\) is \(2m\).
Writing \(i=2^{m/2}\) gives \(i^2=-1\) and
\((1+i)^2=2^{1+m/2}\), still of order \(2m\) because \(1+m/2\)
is odd. Thus \(1+i\) has order \(4m=2n\), proving splitting, while
\(2^n=1\bmod p\). Distinct Fermat numbers are coprime.
The sizes of these prime factors relative to \(n\) can vary.

The conclusion also covers every Fermat prime \(p=2^m+1\) with dyadic
\(m\ge8\) on taking \(n=4m\). Each lies at \(2^{n/4}+1\). An eventual
lower bound of four uniform over the split primes in
\([2^{n/4},2^{n/4+1})\) would therefore imply finiteness of the
Fermat primes, a longstanding open question \cite{ref:decoding-theory:fermat}.
In degree 64 we computed the minimum for \emph{every} split prime in
the stated interval. Two independent counts gave the following results.
\begin{center}
\begin{tabular}{rrr}
\toprule
Squared minimum & Number of primes & Range of shortest-shell sizes\\
\midrule
3 & 2  & 128\\
4 & 46 & 128--384\\
5 & 41 & 1152--3584\\
\bottomrule
\end{tabular}
\end{center}
The two primes in the first row are 65537 and 65921. The first count
normalized one signed coordinate to one. With four occupied positions,
one further unit and a pair complete the word. With five, the other
four form two pairs. In each test all supports must be distinct, and
pairs can be grouped by their sum modulo \(p\). At squared length five
one must also count words with coefficients of magnitudes two and one.
The second computation used the original coordinate indices. It split
a four- or five-unit word at its third occupied position, then matched
the sums of the units before and after it. Both counts agreed for
every prime, including on the full shell multiplicities. The unrestricted minimum and exact decoding at arbitrary targets
remain open at this prime scale.

\subsection{The index of every principal subideal at one split prime}
\hypertarget{ref:decoding-theory:sec:native-principal-index}{}\label{ref:decoding-theory:sec:native-principal-index}

Let \(K=\Q(\zeta_{2n})\), where \(n\ge2\) is a power of two, and let
\(R=\Z[\zeta_{2n}]\). For a prime \(p\equiv1\pmod{2n}\) and a primitive
\(2n\)-th root \(\omega\in\F_p\), put \(P=(p,\zeta_{2n}-\omega)\).
The cost of enumerating \(P/fR\) in a principal-subideal decoder depends
on the index. The following estimate allows the choice of \(f\) to depend
on both \(p\) and \(\omega\).

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:native-principal-index}{}\label{ref:decoding-theory:prop:native-principal-index}
Put \(\gamma=0.210291\). Every nonzero \(f\in P\) satisfies
\[
           [P:fR]=\frac{|N_{K/\Q}(f)|}{p}
                  \ \ge\ \min\{p,e^{\gamma n}/p\}.
\]
More generally, let \(B\) be any nonzero fractional ideal whose ordinary
ideal class is fixed by complex conjugation. Set \(T=P\cap B\),
\(d_P=[P:T]\) and \(d_B=[B:T]\). Then
\[
                      d_Pd_B\ \ge\ \min\{p,e^{\gamma n}/p\}.
\]
\end{refDecodingTheoryproposition}

\begin{proof}
For \(u\in K^\times\) with \(u\bar u=1\), all its complex conjugates
have absolute value one. Its absolute logarithmic Weil height satisfies
\(n h(u)=\log N\mathfrak d(u)\), where \(\mathfrak d(u)=\{a\in R:au\in R\}\).
If \(u\) is not a root of unity, then \(h(u)\ge\gamma\). Indeed, multiply
by roots of unity to reach the least dyadic conductor \(m\) possible.
For \(8\mid m\) the bound is exactly \cite[Theorem~1(ii), (1.13)]{ref:decoding-theory:height}.
At conductor four a nonroot of modulus one in \(\Q(i)\) has a nontrivial
denominator supported on split primes, of norm at least five. Its height
is therefore at least \((\log5)/2\). The only rational possibilities are
\(\pm1\). Height is unchanged under the rotations and field extensions.
This use of the quotient by the complex conjugate goes back to
\href{https://doi.org/10.1006/jnth.1999.2451}{Amoroso and Dvornicich,
Corollary~2}.

Write \(PB^{-1}=UV^{-1}\) with \(U,V\) coprime integral ideals.
Taking the larger valuation at each prime gives \(T=PV=BU\), whence
\(NV=d_P\) and \(NU=d_B\). If \(B=\bar B\), its valuations at the two
distinct primes \(P,\bar P\) agree. Those of \(PB^{-1}\) differ by one,
so at least one of \(U,V\) is divisible by a prime of norm \(p\).
In this case \(d_Pd_B\ge p\).

Otherwise \(B/\bar B\) has a generator \(w\) by the class assumption.
The element \(w\bar w\) is a totally positive unit of \(K^+\).
It is a real unit square by Weber's signature theorem, as in
Lemma~\ref{ref:decoding-theory:lem:selfdual-class} \cite{ref:decoding-theory:units}. Dividing \(w\) by that
square root gives a generator \(u\) with \(u\bar u=1\). Since
\(B\ne\bar B\), its ideal is nontrivial. The identity
\[
                   (u)=\frac{P V\bar U}{\bar P\,\bar V U}
\]
gives \(e^{\gamma n}\le N\mathfrak d(u)\le p\,d_Pd_B\). For
\(B=fR\subseteq P\) one can take \(u=f/\bar f\) directly, and
\(d_B=1\) gives the first assertion.
\end{proof}

In the range \(2^{n/4}\le p<2^{1+n/4}\), every principal subideal has
index at least \(\tfrac12\exp((\gamma-\tfrac14\log2)n)\), with exponent
\(\gamma-\tfrac14\log2>0.03700\). The same bound holds for the product
of the two indices for every conjugation-fixed class, including every
scalar multiple of an ideal extended from a real subfield. Thus a
decoder explicitly listing both quotients encounters at least the square
root of this bound on one side. The argument concerns the number of
cosets inspected by such an enumeration and leaves open the complexity
of recovering a shortest vector directly.

There is also an elementary version with \(e^\gamma\) replaced by
\(1.23\). The unique dyadic prime is fixed by conjugation, so
\(u\bar u=1\) makes \(N\mathfrak d(u)\) odd. The vector \(u\) has
coefficient squared length one in \(\mathfrak d(u)^{-1}\), and
Proposition~\ref{ref:decoding-theory:prop:certified-shell} then gives
\(N\mathfrak d(u)\ge1.23^n\) for each nonroot.

\subsection{Short products of a prime ideal and its inverse}
\hypertarget{ref:decoding-theory:sec:primal-dual-products}{}\label{ref:decoding-theory:sec:primal-dual-products}

Keep \(R=\Z[\zeta_{2n}]\), write \(\zeta=\zeta_{2n}\), and let
\(q_0(w)=\Tr_{K/\Q}(w\bar w)/n\) be the squared coefficient norm.
Although \(PP^{-1}=R\), the shortest \emph{single product} of nonzero
elements of these two ideals can have growing coefficient norm.

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:primal-dual-products}{}\label{ref:decoding-theory:prop:primal-dual-products}
Let \(n\) tend to infinity through powers of two, put \(X=2^{n/7}\),
and consider the primes \(X\le p<2X\) with \(p\equiv1\pmod{2n}\).
Except for a fraction at most \(2^{-n/56+o(n)}\) of these primes,
\[
   q_0(xv)>n^{1/4}
   \qquad\text{for every } P\mid p,\quad
           0\ne x\in P,\quad 0\ne v\in P^{-1}.
\]
For any fixed \(0<\eta<2/7\), the same statement holds with threshold
\(n^\eta\) and exceptional fraction at most
\(2^{-(1/7-\eta/2)n+o(n)}\).
\end{refDecodingTheoryproposition}

\begin{proof}
First, all prime ideals over this whole interval represent distinct
ideal classes for sufficiently large \(n\). Suppose to the contrary that
\(P/P'=(a)\) with \(P\ne P'\), and set \(u=a/\bar a\). Then
\[
   (u)=\frac{P\bar P'}{P'\bar P},\qquad
   u\bar u=1,\qquad N\mathfrak d(u)\le NP'\,N\bar P<4X^2 .
\]
The displayed ideal is nontrivial because the numerator contains \(P\)
and neither denominator factor equals \(P\). This also covers \(P'=\bar P\). Thus \(u\) is a
nonroot of squared norm one. Its denominator is odd. The odd-denominator
consequence of Proposition~\ref{ref:decoding-theory:prop:certified-shell} requires
\(N\mathfrak d(u)\ge 1.23^n\), whereas \(4X^2<1.23^n\) for sufficiently
large \(n\).

Fix a nonzero integral word \(w=xv\). The two integral ideals
\((x)P^{-1}\) and \((v)P\) have product \((w)\). The class of the first
is \([P]^{-1}\), so each ideal divisor of \((w)\) can account for at most
one prime ideal \(P\) in the interval. If \(q_0(w)\le n^\eta\), the
arithmetic--geometric mean inequality over the embeddings gives
\[
                 |N_{K/\Q}(w)|\le q_0(w)^{n/2}\le n^{\eta n/2}.
\]
The residue field at any odd prime ideal contains the reduction of
\(\zeta\) of order \(2n\), since its \(n\)-th power is \(-1\) and \(n\)
is dyadic. Each odd prime ideal factor therefore has norm at least
\(2n+1\). Counting with multiplicity, \((w)\) has at most
\(\log |N_{K/\Q}(w)|/\log(2n+1)\le\eta n/2\) such factors, hence at
most \(2^{\eta n/2}\) odd ideal divisors. The unique prime above two
contributes at most \(1+\log_2|N_{K/\Q}(w)|=O(n\log n)\) choices.

Finally, an integer coefficient word of squared norm at most \(n^\eta\)
has coefficient \(\ell_1\)-norm at most \(\lfloor n^\eta\rfloor\).
Encoding it by signed coordinate units and padding with zeros gives at
most \((2n+1)^{\lfloor n^\eta\rfloor}=2^{o(n)}\) words. Altogether at
most \(2^{\eta n/2+o(n)}\) rational primes can have even one offending
prime ideal. The Siegel--Walfisz theorem applies since
\(2n=O(\log X)\), and gives \((1+o(1))X/(\varphi(2n)\log X)\) primes
in the indicated interval and progression \cite{ref:decoding-theory:sw}. Dividing the
two counts proves the bound.
\end{proof}

This statement also describes every integral trace probe on \(P\).
Any \(\Z\)-linear functional \(c:P\to\Z\) extends uniquely by \(\Q\)-linearity
to the form
\(c(x)=\Tr_{K/\Q}(xv)/n\) on \(K\), by nondegeneracy of the trace pairing.
The normalized trace reads the constant coefficient in the power basis.
Consequently, if \(xv=\sum_{j=0}^{n-1}w_j\zeta^j\), its complete set
of rotated readings is
\[
       \bigl(c(\zeta^i x)\bigr)_{0\le i<n}
             =(w_0,-w_{n-1},\ldots,-w_1).
\]
As \(\zeta^i x\in P\), integrality of the functional is equivalent to
\(vP\subseteq R\), or \(v\in P^{-1}\). The sum of the squared readings
is exactly \(q_0(xv)\). Thus the lower bound applies even if the probe
is chosen after the nonzero vector \(x\) is known. For that fixed
\(x\), any nonzero \(R\)-linear combination of the products still lies
in \(xP^{-1}\) and obeys the same bound.

Allowing the first factors to vary, two products suffice to give one.
Choose an integer
representative of the root \(\omega\) defining \(P=(p,\zeta-\omega)\).
Multiplying this presentation by \(P^{-1}\) gives
\(R=pP^{-1}+(\zeta-\omega)P^{-1}\), so some \(v_1,v_2\in P^{-1}\)
satisfy \(1=pv_1+(\zeta-\omega)v_2\).

\subsection{Affordable projections at every rational cut}
\hypertarget{ref:decoding-theory:sec:projection-enumeration}{}\label{ref:decoding-theory:sec:projection-enumeration}

Let \(P\) be a prime above \(p\equiv1\bmod 2n\) in the coefficient lattice
\(\Z[\zeta_{2n}]\), and write \(\mu=\min_{0\ne x\in P}\|x\|^2\).
An orthogonal projection can have many short points even when just one
orbit attains the original minimum. We count the points visited by
complete sphere enumeration and the distinct compatibility classes they
can represent. Both estimates allow the coordinates to depend on \(P\).

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:projection-enumeration}{}\label{ref:decoding-theory:prop:projection-enumeration}
Let \(n\) tend to infinity through powers of two and choose a split prime
\(2^{n/4}\le p<2^{1+n/4}\) uniformly. Except for a fraction
\(O(n^2\log n\,2^{-.017n})\), every \(P\mid p\) has \(\mu>n/32\)
and satisfies the following statements for all sufficiently large \(n\).
\begin{enumerate}
\item For every rational subspace \(V\) of dimension at least \(n/64\),
complete sphere enumeration of \(\pi_V P\) through squared radius
\(\mu/2\) visits more than \(2^{.012n}\) nodes in every ordered basis.
Here \(\pi_V\) denotes orthogonal projection.
\item In every rational \(n/128\)-plane \(W\), more than \(2^{.006n}\)
distinct classes of \(\pi_W P/(P\cap W)\) have representatives of
squared length at most \(n/128\).
\end{enumerate}
\end{refDecodingTheoryproposition}

\begin{proof}
At \(t=1/64\) the number of integer words through squared radius \(n/32\)
is bounded by
\[
   t^{-n/32}\Big(\sum_{j\in\Z}t^{j^2}\Big)^n
   \le (2^{6/32}\,65/63)^n<2^{.233n}.
\]
Each nonzero word has absolute field norm at most \((n/32)^{n/2}\).
It can lie above only \(O(\log n)\) rational primes in the interval.
Siegel--Walfisz gives \(\gg 2^{n/4}/n^2\) split primes there
\cite{ref:decoding-theory:sw}, proving the exceptional fraction claimed.

Write \(P^\#\) for the Euclidean dual. Every rank-\(k\) sublattice of
\(P^\#\) has covolume at least \(p^{-k/n}\).
Indeed, in any lattice take a nonzero primitive sublattice minimizing
the rank-th root of its covolume and having maximal rank among the
minimizers. Its span is unique. For two primitive sublattices the
product of the covolumes of their intersection and saturated sum is at
most the product of their covolumes, by orthogonal projection modulo the
intersection. The rank identity then makes the saturated sum of two
minimizers a minimizer as well. Thus the chosen span in \(P^\#\) is
invariant under the isometry \(\zeta_{2n}\). Its minimal polynomial
\(X^n+1\) is irreducible, so this span is full, and
\(\operatorname{covol}(P^\#)=1/p\) gives the assertion.

For any rational \(k\)-plane \(W\), the identity
\((\pi_W P)^\#=P^\#\cap W\) now gives
\(\operatorname{covol}(\pi_W P)\le p^{k/n}\).
Some translate of the \(k\)-ball of radius \(r/2\) contains at least
its volume divided by this covolume in lattice points, by averaging over
a fundamental domain. Subtract one of these points from all of them.
The resulting distinct points lie in the centered ball of radius \(r\).
For \(r^2=k\), Stirling's formula therefore gives
\[
 \log_2|\pi_W P\cap B_W(0,\sqrt{k})|
 \ \ge\ k\left(\tfrac12\log_2(\pi\mathrm e/2)-\tfrac14-o(1)\right)
 \ >\ .78k
\]
for both dimensions in the proposition.

In an ordered basis of \(\pi_V P\), project off the first
\(\dim V-k\) basis vectors, within \(V\). The resulting rational
\(k\)-plane \(W\) satisfies \(\pi_W\pi_V P=\pi_W P\).
The suffix tuples at this level of Gram--Schmidt enumeration are in
bijection with the points of \(\pi_W P\) within the search radius.
Take \(k=n/64<\mu/2\) to obtain the first bound.
For the second take \(k=n/128\). Two representatives of norm at most
\(\sqrt{k}\) in the same class differ by an element of \(P\) of squared
norm at most \(4k<\mu\), so they coincide.
\end{proof}

The quotient in the second assertion records which projected prefixes
can share the same complementary vector in \(P\). Each prefix counted
has a lift in \(P\); its least-energy lift may exceed the search cap.
The first assertion applies in particular to either real half
\(vK^+\) or \(ivK^+\), with any rational anchor \(v\ne0\).
It charges an explicit enumeration at its intermediate level.
A procedure that prices a whole set of prefixes together can avoid
visiting them individually.

\subsection{Decoding through a binomial subideal}\hypertarget{ref:decoding-theory:sec:binomial-charts}{}\label{ref:decoding-theory:sec:binomial-charts}

An ideal of large index can contain a subideal with a basis of
two-coordinate vectors. The relevant index is then the number of
cosets of this smaller lattice in the input.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:binomial-charts}{}\label{ref:decoding-theory:thm:binomial-charts}
Let \(n\ge2\) be a power of two, \(\zeta=\zeta_{2n}\), and let \(I\)
be a fractional ideal of \(R=\Z[\zeta]\) given by a rational coefficient basis. For
\(1\le j<n\) and \(a,b\in\Q\), let \(g=a-b\zeta^j\ne0\) range over
the elements of \(I\) of this form, and put \(H=\min_g[I:gR]\).
One shortest nonzero vector of \(I\), or one closest vector to an
arbitrary rational target in the coefficient metric, can be found
deterministically in \(H\poly(n,\beta)\) bit operations. The minimizing
binomial and its index can be found in polynomial time before decoding.
\end{refDecodingTheorytheorem}

\begin{proof}
Fix \(j\) and put \(m=n/\gcd(n,j)\). Multiplication by \(\zeta^j\)
in the power basis is a signed permutation \(U\). Each cycle has
length \(m\) and sign product \(-1\), since \(j/\gcd(n,j)\) is odd.
Thus the eigenvalues on each cycle are the roots of \(X^m+1\).
For \(B=a\,\mathrm{Id}-bU\),
\[
   [I:gR]=\frac{|\det B|}{\operatorname{covol}(I)}
      =\frac{(|a|^m+|b|^m)^{n/m}}{\operatorname{covol}(I)}.
\]
To minimize this expression, compute the planar lattice
\(\{(a,b)\in\Q^2:a-b\zeta^j\in I\}\) by integer normal form.
It has full rank since \(I\) has full rank. Find its shortest
Euclidean length \(\lambda\) by planar lattice reduction.
Every minimizer of the \(\ell_m\)-norm has Euclidean length at most
\(\sqrt2\,\lambda\), by comparison with a Euclidean shortest vector.
Enumerate the nonzero lattice points in this disk using the reduced
basis and compare their rational \(m\)th powers. Disks of radius
\(\lambda/2\) about the enumerated points have disjoint interiors,
so their number is bounded by an absolute constant. Take the best
index over \(j\). This procedure also retains generators whose two
coefficients have a common integer factor.

Enumerate representatives \(u\) of \(I/gR\) by Smith form. For a target
\(t\), set \(s=B^{-1}(t-u)\). In this coset we minimize
\(\|B(z-s)\|_2^2\) over \(z\in\Z^n\). The cycles of \(U\) are
independent. On one cycle all singular values lie between
\((|a|+|b|)/m\) and \(|a|+|b|\). Indeed, each eigenvalue of \(U\)
has angular distance at least \(\pi/m\) from either \(1\) or \(-1\),
and \(\sin(\pi/(2m))\ge1/m\). Rounding the \(m\) entries of \(s\)
therefore gives an incumbent of length at most
\((|a|+|b|)\sqrt m/2\) on that cycle. Every optimum on it satisfies
\[
                     |z_i-s_i|\le m\sqrt m/2 .
\]
The integer choices in each interval are polynomially many regardless
of the target coordinates. Each term
\((a z_i-b(Uz)_i-(t-u)_i)^2\) uses only two adjacent choices.
Fix the last choice on a cycle, keep the least prefix cost ending at
each successive choice, and include the closing edge. Predecessors
recover a minimizing vector. Rational arithmetic and comparison of
squared bounds take polynomial bit length.

For SVP, price the nonzero cosets at target zero. The zero coset has
squared minimum \(a^2+b^2\), attained by \(Be_i\). For \(ab\ne0\)
this follows from
\[
 \|Bz\|_2^2=(|a|-|b|)^2\|z\|_2^2+
              |ab|\,\|z-\operatorname{sgn}(ab)Uz\|_2^2.
\]
For nonzero integral \(z\) the last difference is nonzero and has even
coefficient sum, hence squared length at least two. When \(ab=0\)
the basis is a scaled signed permutation.
\end{proof}

For odd \(j\) and coprime integers \(a,b\) with \(b\ne0\), reduction at
\(\zeta^j=a/b\bmod (a^n+b^n)\) identifies \(R/gR\) with
\(\Z/(a^n+b^n)\Z\), since the denominator is invertible and the two
rings have the same order. For the ideal \(P\) of a single check at this
root modulo an odd prime \(p\mid a^n+b^n\), it follows that
\([P:gR]=(a^n+b^n)/p\). In degrees 256 and 512 the respective primes
\(14^{256}+5^{256}\) and \(13^{512}+2^{512}\) give index one.
In degree 128 the prime \((3^{128}+2^{128})/257\) gives 257 cosets
for the displayed binomial.

For the integer base \(a\) with \(|a|\ge2\) and \(b=1\), each site
needs at most six choices. At an optimum, testing \(z\pm e_i\) gives
\(|(B^tB(z-s))_i|\le(a^2+1)/2\). The diagonal exceeds the absolute
off-diagonal row sum by at least \((|a|-1)^2\), so
\(\|z-s\|_\infty\le (a^2+1)/(2(|a|-1)^2)\le5/2\).
Micciancio's linear-time algorithm for parity-check power gadgets
treats the triangular radix basis at modulus \(a^n\). The cyclotomic
binomial here has a signed closing edge at each cycle and allows a
finite-index overideal.
\href{https://eprint.iacr.org/2026/2833}{\emph{The Closest Vector
Problem on Gadget Lattices}, Theorem~4.3 (2026).}

\paragraph{A sparse multiplier certifying the whole first shell.}
Write \(q\) for the squared coefficient norm. Given \(0\ne f\in I\),
compute \(M=[I:fR]\) and test \(q(f)\le C\min_\sigma|\sigma f|^2\)
for fixed rational \(C=u/v\ge1\) in lowest terms.
If \(M^{4u}<2^{nv}\), every \(x\in I\) through \(q(f)\) has
\(z=x/f\in R\). Indeed \(q(z)\le C\), and the denominator norm
\([R+Rz:R]\) divides \(M\) by inclusion in \(f^{-1}I/R\) after
quotienting by \(R\). A nonintegral \(z\) of this grade has
denominator norm at least \(2^{n/(4C)}\).
Enumerate the integral \(z\) through \(C\) and compare \(q(fz)\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/SHARP_DENOMINATOR_ENERGY_GAP.md}{Dyadic denominator bound.}

A passing \(f\) satisfies \(q(f)\le C\mu(I)\), since a shortest
word is \(fz\) with \(q(fz)\ge\min_\sigma|\sigma f|^2q(z)\) and \(q(z)\ge1\). To acquire one on at most \(k\)
coordinates, intersect \(I\) with each proposed support and compute
its squared minimum \(\mu_U\) in positive rank. List through \(C\mu_U\)
by one CVP per class modulo \(j\) times that lattice, \(j>2\sqrt C\)
integral. Each class contains at most one hit. Testing all candidates
costs \(n^{O(k+C)}2^{O_C(k)}\poly(\beta)\), allowing arbitrary
coefficient heights.

In degree 32, a 207-bit split prime gives
\(f=103+\zeta+\zeta^3\), \(M=193\) and \(C=21/20\).
Only signed monomials can occur in the quotient through \(q(f)\):
all 64 rotations attain the squared minimum \(10{,}611\).
The smallest binomial index on this same ideal has 3,043 bits.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/sparse-subideal-first-shell.py}{Exact certificate and binomial comparison.}

\section{A computable bound for coupled block metrics}\hypertarget{ref:decoding-theory:sec:voronoi-width}{}\label{ref:decoding-theory:sec:voronoi-width}

Let \(z=(z_0,\ldots,z_{n-1})\in\Lambda^n\), where \(\Lambda\) is a
full lattice of fixed rank \(r\) in rational coordinates. Give this
product a positive rational Gram matrix \(H=(H_{ij})\), with a common
diagonal block \(D=H_{ii}\). Suppose \(H_{ij}=0\) whenever the cyclic
distance between \(i\) and \(j\) exceeds \(w\). Off-diagonal blocks can
be arbitrary subject to symmetry and positivity. Write \(V\) for the
Voronoi cell of \(0\) in \(\Lambda\) under \(D\), and
\(h_V(a)=\max_{v\in V}a^{\mathsf T}v\). Use a finite set of normals
\(\mathcal F\) giving the half-space description
\(V=\{v:a^{\mathsf T}v\le h_V(a),\ a\in\mathcal F\}\). Define
\[
 T=(I_n\otimes D^{-1})H,\qquad B=T^{-1},\qquad
 K=\max_{i,\ a\in\mathcal F}
      \frac{\sum_j h_V(B_{ij}^{\mathsf T}a)}{h_V(a)},\qquad
 k=1+\lfloor K\rfloor .
\]

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:voronoi-width}{}\label{ref:decoding-theory:thm:voronoi-width}
Given these coordinates, \(K\) is computable in polynomial bit time
for fixed \(r\). One closest vector to any rational target or a
shortest nonzero vector can be computed deterministically in
\(n k^{r(2w+1)}\poly_r(\beta)\) bit operations, where \(\beta\) is the
binary input length. In particular the time is quasipolynomial when
\((w+1)\log k\) is polylogarithmic in \(\beta\).
\end{refDecodingTheorytheorem}

\begin{proof}
Let \(z\) be closest to \(t\), and write \(e=z-t\). Adding or
subtracting any \(u\in\Lambda\) at site \(i\) gives
\[
             2|u^{\mathsf T}(He)_i|\le u^{\mathsf T}D u .
\]
These are exactly the inequalities \((Te)_i\in V\). It follows that
\(e_i\in\sum_j B_{ij} V\). Taking the support function in each
defining normal gives \(e_i\in KV\), which is contained in the
interior of \(kV\). Consequently \(z_i\) is the unique point of
\(z_i+k\Lambda\) closest to \(t_i\) in the \(D\)-metric. For each
site, solve one rank-\(r\) CVP in each of the \(k^r\) residue classes
of \(\Lambda/k\Lambda\), keeping one answer per class. Any tie in
such a call can be broken arbitrarily because every site of every
global optimum satisfies the strict interior condition.

Now charge the diagonal terms and the terms
\(2e_i^{\mathsf T}H_{ij}e_j\) for \(i<j\) as soon as their sites
are assigned. Hold the first \(w\) choices fixed and retain the last
\(w\) choices at each step. This prices every edge including those
across the cyclic boundary. Keeping a least-cost prefix and an
attaining predecessor takes at most \(n k^{r(2w+1)}\) transitions.
If \(2w\ge n\), direct enumeration also satisfies this bound.
For SVP take \(t=0\). Every shortest vector supported on at least two
sites still satisfies all single-site comparisons, since a single
change leaves at least one nonzero site. Run the same recurrence with
a nonzero flag. Compare its best eligible result, if any, with a
shortest vector supported at one site, found by rank-\(r\) SVP in
\((\Lambda,D)\).

For the computation of \(V\), the Voronoi algorithm of
Micciancio and Voulgaris gives its defining inequalities and exact
CVP in the block dimension \cite{ref:decoding-theory:mv}. Equivalently, choose a shortest
representative from each nonzero class modulo \(2\Lambda\), and
include it and its negative in the Voronoi inequalities. These
include every facet, since a facet vector is the unique shortest
vector of its parity class up to sign. Intersect the resulting
half-spaces and enumerate their vertices by rational elimination in
fixed dimension. Maximization over these vertices computes every
support value in the formula for \(K\). Rational matrix inversion
and every fixed-dimensional lattice call have polynomial bit
complexity, including the bit lengths of the residue representatives.
\end{proof}

\paragraph{Obtaining the blocks from a marked lattice.}
Given an integral lattice basis, its Gram matrix \(G\), the action
\(J\), and \(r\) chosen lattice vectors forming the columns of \(U\),
build \(C=[U,JU,\ldots,J^{n-1}U]\) in that basis. A nonzero
determinant certifies a free submodule of index \(Y=|\det C|\).
Its block lattice is \(\Z^r\), its Gram is \(C^{\mathsf T}GC\), and
the diagonal blocks coincide because \(J\) is an isometry. Compute
the actual bandwidth and \(K\) from this matrix. Smith form lists the
\(Y\) cosets. In the coset represented by \(c\), decode at
\(C^{-1}(t-c)\) and lift the result by \(z\mapsto c+Cz\).
For SVP only the zero coset requires a nonzero flag. This multiplies
the time bound by \(Y\). Without a chosen \(U\), all \(r\)-subsets of
the supplied basis and all odd reindexings \(J\mapsto J^a\) can be
tested in polynomial time for fixed \(r\). Computing the bounds
before decoding gives the least bound among these charts.

\paragraph{Unbounded conditioning in two channels.}
Take \(\Lambda=\Z^2\), \(n\ge4\), \(M\ge1\), and let \(J\) denote
the signed negacyclic shift on the sites. Set
\[
 D=10\operatorname{diag}(1,M),\qquad
 U=\begin{pmatrix}1&1\\0&M\end{pmatrix},\qquad
 H=I_n\otimes D+J\otimes U+J^{\mathsf T}\otimes U^{\mathsf T}.
\]
Here \(V=[-1/2,1/2]^2\). The maximum absolute row sum of \(I-T\)
is at most \(3/10\). Since \(T\) is similar to a real symmetric
matrix, its eigenvalues are positive and \(H\) is positive definite.
The geometric series for \(T^{-1}\) gives \(K\le10/7\), so two
residues per scalar coordinate suffice. The Rayleigh quotients on
the two coordinate axes of one site differ by a factor of \(M\).
Thus the ordinary condition number can be arbitrarily large even
with a constant bound on the candidate lists.

For a scalar coupling \(H=A\otimes D_0\), with common scalar diagonal
\(A_{ii}=a_0\), the same calculation gives
\(K=a_0\|A^{-1}\|_\infty\le\sqrt n\,\kappa_2(A)\).
For example take \(A=\sum_s c_s f_s(J)^{\mathsf T} f_s(J)\) with
\(c_s>0\) and nonzero real-rooted polynomials of degree at most \(w\).
For each real root \(u\), every eigenvalue \(\xi\) of \(J\) satisfies
\((1+|u|)/n\le |\xi-u|\le1+|u|\), by the angular separation
from \(1\) and \(-1\). Multiplication over the roots and addition of
the positive forms give \(\kappa_2(A)\le n^{2w}\).
The resulting \(n^{O(r(w+1)^2)}\poly_r(\beta)\) bound holds for
all positive rational \(D_0\), regardless of its conditioning.

\section{One coefficient lag suffices for unrestricted fixed-rank SVP}
\hypertarget{ref:decoding-theory:sec:width-one-reduction}{}\label{ref:decoding-theory:sec:width-one-reduction}

The running time in Theorem~\ref{ref:decoding-theory:thm:voronoi-width} depends on both
the range of the interactions and the size of the coordinate lists.
The following reduction explains the role of the latter parameter.
Write \(R=\Z[\zeta]\), where \(\zeta=\zeta_{2n}\) and \(n\ge2\) is a
power of two, and use the ordinary coefficient norm. A systematic
graph for \(H\in R^{r\times r}\) and an integer \(Q\ge1\) is
\[
   \Gamma_H(Q)=\{(x,e)\in R^{2r}:e=H(\zeta)x+Qz,\ z\in R^r\}.
\]
Write each entry of \(H\) as its polynomial of degree less than \(n\).
Thus \(H(m)\) at an integer \(m\) is an ordinary integer matrix.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:width-one-reduction}{}\label{ref:decoding-theory:thm:width-one-reduction}
From \(\Gamma_H(Q)\) one can construct, in deterministic polynomial
time, a free module of the same ring rank \(2r\) with an integral
Gram matrix coupling only equal or cyclically adjacent coefficient
positions. Every shortest vector of the output gives a shortest
vector of the input. Its squared minimum determines the input squared
minimum by one rounding operation.
\end{refDecodingTheorytheorem}

\begin{proof}
Let \(B\) be an integral upper bound on the source squared minimum
\(\mu\). One can always take \(B=Q^2\), using \(x=0\) and a unit
coordinate of \(z\). Compute an integer \(C\ge\|H(\zeta)\|_{\rm op}\)
in the coefficient metric. For example, the square root of the
product of the maximum absolute row sum and column sum of the
coefficient matrix is such a bound after rounding up. Take the least
multiple \(m\) of \(Q\) at least \(16(1+C)(B+1)\). Use the ordinary
coefficient metric on the image of the matrix
\[
    V_m=\begin{pmatrix}
        m I_r&0\\ m H(m)& Q(m-\zeta)I_r
    \end{pmatrix}.
\]
Its nonzero block triangular determinant gives an \(R\)-basis of
rank \(2r\). The entries have only exponents \(0,1\).
Consequently the Hermitian Gram matrix \(V_m^*V_m\) has only exponents
\(-1,0,1\), which is the stated bandwidth.

The polynomial matrix \(L(X)=(H(m)-H(X))/(m-X)\) is integral.
The substitution \(z=y+(m/Q)L(\zeta)x\) is an invertible integral
change of coordinates. With \(e=H(\zeta)x+Qz\), direct multiplication gives
\[
       V_m(x,y)=\bigl(mx,\ me-\zeta(e-H(\zeta)x)\bigr).
\]
This bijects the source and output lattices. After division by \(m\)
the displayed map differs from the identity by an operator of norm at
most \(\delta=(1+C)/m\), since multiplication by \(\zeta\) preserves
length. Thus an original squared length \(a\) is carried into
\([m^2(1-\delta)^2a,m^2(1+\delta)^2a]\).
The next possible original value after \(\mu\) is at least \(\mu+1\).
The two bounds separate because
\[
 (1-\delta)^2(\mu+1)-(1+\delta)^2\mu
             =1-(4\mu+2)\delta+\delta^2>0 .
\]
For the output squared minimum \(\nu\) the error
\(\lvert \nu/m^2-\mu\rvert\) is at most
\((2\delta+\delta^2)B<1/2\), proving the rounding claim. A witness in
output basis coordinates \((x,y)\) gives \(z\) and \(e\) by the
displayed substitution. For a witness in physical coordinates
\((u,v)\), recover \(x=u/m\) and solve
\((m-\zeta)e=v-\zeta H(\zeta)x\).

The bit lengths of \(B,C,m\) are polynomial in the graph input
length \(\beta\) using \(B=Q^2\). Evaluating a degree-\((n-1)\)
polynomial at \(m\) adds at most \(O(n\log m+\log n)\) bits to
the maximum coefficient length. The divided differences and the
Gram matrix have polynomial bit length as well.
\end{proof}

The supporting systematic-graph reduction sends an arbitrary integral
invariant input of fixed ring rank \(r\), including a projective
module given by its Gram matrix and scalar action, to one such graph
of rank \(2r\) at the same conductor. A bandwidth-one solver with a
uniform \(n^{O_r(\log n)}\poly_r(\beta)\) bound would therefore give
that bound for unrestricted fixed-rank exact SVP. The reverse
implication follows because the bandwidth-one inputs are themselves
invariant metric instances.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/DYADIC_GRAPH_LIFT.md}{Proof of the systematic-graph reduction.}

\paragraph{Exact checks.}
At \(Q=3\), independent enumeration on the two sides gives the
following results. The last two columns count shortest vectors.
\[
\begin{array}{rrrcrrrr}
 n&r&m&\text{bandwidth change}&\mu&\nu&
        \text{source}&\text{output}\\ \hline
 8&1&1920&4\ \text{to}\ 1&3&11{,}059{,}227&16&16\\
 4&2&1761&2\ \text{to}\ 1&3&9{,}303{,}372&16&8
\end{array}
\]
All output minima decode to squared length three. The second example
shows that the reduction can separate tied source vectors. With
\(n=4\), \(H(X)=4(3-X)\) and \(Q=m=3\), the bound on \(m\) fails.
The source minimum is two, but the output minima decode to squared
length 17.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/width_one_graph_replay.py}{Exact enumeration and input data.}

\begingroup
\providecommand{\g}{\mathbf g}
\providecommand{\V}{\mathcal V}
\providecommand{\ip}[2]{\langle #1,#2\rangle}
\providecommand{\UnifiedDecoding}{}
\IfFileExists{power-gadget/scalar.tex}
  {\def\ReferenceGadgetDir{power-gadget}}
  {\def\ReferenceGadgetDir{../power-gadget}}
\section{The congruence as a family of hyperplanes}
For an integer \(b\ge2\) set \(\g=(1,b,\ldots,b^{n-1})\). A power gadget represents residues modulo \(q\) by integer vectors. A residue usually has many representations. At \(t=0\) one may want the shortest representation. More generally, \(t\) specifies the point to which the representation should be as close as possible. Write
\[
   L_s=\{x\in\Z^n:\ip{\g}{x}\equiv s\pmod q\}.
\]
The zero residue gives the parity-check power-gadget lattice. The other residues give its translates. We use ordinary squared Euclidean distance. The arithmetic counts include exact comparisons and integer rounding. Targets are rational for bit-complexity statements.

Power gadgets and their direct sums are standard in lattice cryptography \cite{ref:decoding-theory:mp,ref:decoding-theory:gmp}. Micciancio gives an \(O(n)\) exact nearest-point algorithm for the parity-check gadget when \(q=b^n\), and asks whether polynomial or linear time extends to arbitrary moduli \cite[Theorem 4.3 and Section 8]{ref:decoding-theory:mic}. Earlier arbitrary-modulus gadget methods include bounded-distance decoding and sampling \cite{ref:decoding-theory:gmp}. The result below answers the polynomial-time question for the parity-check lattice at every fixed base and its standard digit length. We also give the dependence on a variable base and on a freely chosen dimension. Computing a closest point in its dual, also called the generator gadget up to scaling, is a separate problem.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:scalar}{}\label{ref:decoding-theory:thm:scalar}
Let \(q,b\ge2\) and \(n\ge1\). Put \(S=\|\g\|^2=(b^{2n}-1)/(b^2-1)\). An exact closest vector to \(t\) in \(L_s\), its squared distance and the number of ties can be found deterministically in
\[
 O\!\left(n\left[1+\frac{(b+1)\sqrt{nS}}{q}\right]\right)
\]
arithmetic operations. For \(q\ge b^{n-1}\) this is \(O(bn^{3/2})\). All intermediate numbers have polynomial bit length for rational input. An exact shortest nonzero vector of \(L_0\) and the number of shortest vectors take \(O(n[1+\sqrt{(b^2+1)S}/q])\) operations, hence \(O(bn)\) when \(q\ge b^{n-1}\).
\end{refDecodingTheorytheorem}

The dependence on the numerical base matters if it is an input. At standard length the bound is polynomial for polynomial-size \(b\) and quasipolynomial for quasipolynomial-size \(b\). At \(q=b^n\) the earlier linear-time algorithm gives the better bound. For a much longer gadget at a fixed modulus, the layer count can grow. The algorithm permits even and composite moduli.

\paragraph{Solving one equality.}
Fix \(M\equiv s\bmod q\) and suppose \(n\ge2\). Let \(E\) have columns \(b e_j-e_{j+1}\) for \(0\le j<n-1\), where \(e_j\) denotes a coordinate vector. Then
\[
       \{x\in\Z^n:\ip{\g}{x}=M\}=M e_0+E\Z^{n-1}.
\]
The columns have zero evaluation and are independent. Starting at the last coordinate of a zero-evaluation word, subtract integer multiples of the columns to eliminate all but the first coordinate, which must then be zero. The continuous projection of \(t\) onto this hyperplane is
\[
              y=t+\frac{M-\ip{\g}{t}}{S}\,\g .
\]
Solve \(Ec=y-Me_0\) from the last coordinate backwards. This gives a center for the search in each integer coordinate.

\begin{refDecodingTheorylemma}\hypertarget{ref:decoding-theory:lem:box}{}\label{ref:decoding-theory:lem:box}
For every closest point \(M e_0+Ez\) in the layer,
\[
           |z_j-c_j|\le \frac{b^2+1}{2(b-1)^2}\le\frac52
                     \qquad(0\le j<n-1).
\]
\end{refDecodingTheorylemma}
\begin{proof}
The term of the squared distance that varies with \(z\) is \((z-c)^{\mathsf T}G(z-c)\), where \(G=E^{\mathsf T}E\) has diagonal \(b^2+1\) and two neighboring diagonals \(-b\). Comparing \(z\) with \(z+e_j\) and \(z-e_j\) gives \(|(G(z-c))_j|\le(b^2+1)/2\). At a coordinate maximizing \(|z_j-c_j|\), the diagonal exceeds the sum of the absolute off-diagonal entries by at least \((b-1)^2\). This gives the bound.
\end{proof}

List the at most six integers in each interval. The first coordinate of a candidate word is \(M+bz_0\), its interior coordinates are \(bz_i-z_{i-1}\), and its last is \(-z_{n-2}\). For each value of \(z_i\), keep the least cost of a path ending there by trying the preceding values and adding the squared error in the new coordinate. Finally add the last coordinate's cost. A predecessor at every step returns a witness. Adding multiplicities when costs tie counts every nearest point, since each complete path is a distinct word and the lemma retained every optimum. An interior step has at most 36 transitions.

\paragraph{How many equalities?}
Choose \(M_0\equiv s\bmod q\) nearest to \(\ip{\g}{t}\), solve this first equality, and let \(B\) be its optimal squared cost. Discard any layer with \((M-\ip{\g}{t})^2>SB\) by orthogonal projection. Rounding the \(n-1\) entries of \(c\) in the first layer gives a bound on \(B\). The matrix \(E\) is the difference of two coordinate embeddings with coefficients \(b\) and \(1\), hence \(\|E\|_2\le b+1\). The normal and in-plane errors are orthogonal, so
\begin{equation}\hypertarget{ref:decoding-theory:eq:cover}{}\label{ref:decoding-theory:eq:cover}
        B\le\frac{q^2}{4S}+\frac{(b+1)^2(n-1)}4 .
\end{equation}
Consequently there are at most \(1+\sqrt{1+(b+1)^2(n-1)S/q^2}\) candidate layers, including boundary ties. Price them and choose the best. For \(q\ge b^{n-1}\), \(\sqrt S/q\le b/\sqrt{b^2-1}\). For \(n=1\) ordinary rounding to \(s+q\Z\) suffices.

For shortest vectors the zero layer needs its best nonzero word. With zeros appended to the two ends of \(z\),
\[
      \|Ez\|^2=(b-1)^2\|z\|^2+b\sum_{i=0}^{n-1}(z_i-z_{i-1})^2,
             \qquad z_{-1}=z_{n-1}=0 .
\]
The differences of a nonzero word sum to zero and include at least two nonzero integers. Thus the zero-layer minimum is \(b^2+1\), with exactly the \(2(n-1)\) signed columns as minimizers. Use this value for \(B\) and price the other layers at \(t=0\). When \(n=1\) the shortest points are \(\pm q\). This proves the two operation bounds. With rational targets one common denominator suffices. Projection and backward substitution involve powers of \(b\) with \(O(n\log b)\) bits. Starting at \(M_0\), the search can stop in either direction using a comparison of integer squares. Costs and path counts have polynomial bit length.

\section{When the coefficients belong to another lattice}

One can replace each integer digit by a point of a Euclidean lattice \(D\). The target is now a sequence of vectors, and the objective is the sum of their squared errors. This gives the tensor-product problem discussed for nonorthogonal factors in \cite[Section 8]{ref:decoding-theory:mic}. A basis for \(D\) is supplied. If necessary, first project the targets onto its real span. The discarded squared distance is a known constant.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:tensor}{}\label{ref:decoding-theory:thm:tensor}
Let \(D\) be any rank-\(m\) Euclidean lattice with a rational coordinate basis. For \(s\in D\), an exact closest point in
\[
       \{(x_0,\ldots,x_{n-1})\in D^n:\ \sum_i b^i x_i\in s+qD\}
\]
and an exact shortest nonzero vector at \(s=0\) take
\[
       2^{O(m)}\left(1+(b+1)\sqrt{nS}/q\right)^{O(m)}\poly(\beta)
\]
deterministic bit operations, where \(\beta\) is the full input length. At standard digit length the bound is \((nb)^{O(m)}\poly(\beta)\). Thus for fixed base the time is polynomial for fixed \(m\), and quasipolynomial for \(m\) polylogarithmic in \(\beta\). The zero-residue lattice is \(L_0\otimes D\), as is seen by expanding each \(x_i\) in a basis of \(D\).
\end{refDecodingTheorytheorem}

\begin{proof}
Write \(\V(D)\) for the points in the span of \(D\) at least as close to zero as to any other member of \(D\). This Voronoi cell is convex, symmetric about zero, and characterized by \(2|\ip{y}{u}|\le\|u\|^2\) for all \(u\in D\). We use a simple way to cover the lattice points in a translate \(c+k\V(D)\). Pick an integer \(T>k\). In each of the \(T^m\) cosets of \(TD\) in \(D\), compute one closest point to \(c\). Every point in the translate occurs in this list because its displacement is strictly inside \(T\V(D)\) and it is the unique closest member of its coset. The list may contain further points, all of which belong to \(D\). Constructing it takes \(T^m2^{O(m)}\poly(\beta,\log T)\) bit operations by exact CVP in dimension \(m\) \cite{ref:decoding-theory:mv}.

Let \(x\) be an optimum and \(h_i=x_i-t_i\). For \(u\in D\setminus\{0\}\), the scalar vector with coordinates \(\ip{h_i}{u}/\|u\|^2\) belongs to \(\V(L_0)\). Indeed every \(v\in L_0\) gives two admissible moves \(x\pm v\otimes u\). Comparing costs gives the defining inequalities for \(\V(L_0)\). For a target in \(\V(L_0)\), zero is closest, so equation~\eqref{ref:decoding-theory:eq:cover} bounds the squared radius of the cell by \(R_0^2=q^2/(4S)+(b+1)^2(n-1)/4\). By Cauchy--Schwarz, for every \(u\in D\),
\[
  2\left|\left\langle\frac{\sum_i b^i h_i}{q},u\right\rangle\right|
    \le K\|u\|^2,\qquad
      K=\sqrt{1+(b+1)^2(n-1)S/q^2}.
\]
Here \(K=2\sqrt S\,R_0/q\). The layer label \((\sum_i b^i x_i-s)/q\) therefore lies in \(c_0+K\V(D)\), with \(c_0=(\sum_i b^i t_i-s)/q\). Taking \(T=\lfloor K\rfloor+1\) gives a list covering every optimal layer, regardless of the shape of \(D\).

In a fixed layer \(\sum_i b^i x_i=M\), write \(x=M e_0+Ez\) with \(z\in D^{n-1}\), where \(M e_0\) means \((M,0,\ldots,0)\). Projection yields real vector centers \(c_j\) exactly as in the scalar problem. Put \(w=z-c\). Comparing a layer optimum with the moves \(z_j\mapsto z_j\pm u\) for all \(u\in D\) gives \((Gw)_j\in(b^2+1)\V(D)\). The largest absolute row sum of \(G^{-1}\) is at most \((b-1)^{-2}\). Indeed, choosing a coordinate of largest magnitude in any scalar vector \(a\) gives \(\|Ga\|_\infty\ge(b-1)^2\|a\|_\infty\). By convexity and symmetry of the cell this gives \(w_j\in5\V(D)\). Use \(T=6\) to obtain at most \(6^m\) candidates at each position. Apply the same path minimization with vector-valued transitions and Euclidean squared costs. Every candidate word is feasible and every optimum appears. There are at most \(T^m\) outer classes, and each uses at most \(n6^m\) local closest-point calls and \(n6^{2m}\) transitions. This proves the CVP assertion. The case \(n=1\) is a single call on \(qD\).

For SVP first compute a shortest pure tensor, meaning \(v\otimes u\) with nonzero \(v\in L_0\) and \(u\in D\). This takes the scalar shortest-vector algorithm and one rank-\(m\) SVP call. Every nonzero tensor of matrix rank one is a pure tensor because in integral bases its columns are integer multiples of a single primitive integer column. For any shortest tensor of matrix rank at least two, none of the pure-tensor moves used above can send it to zero. All the same comparisons therefore hold. Run the layer and position searches at target zero, keeping a flag that requires at least one nonzero physical coordinate. Compare their best nonzero output, if any, with the pure-tensor incumbent. This covers both cases.
\end{proof}

There is a simpler shortest-vector result for small bases, valid for every dimension of \(D\). Write \(\mu\) for squared minimum. For \(2\le b\le6\), every shortest vector in \(L_0\otimes D\) is a pure tensor and \(\mu(L_0\otimes D)=\mu(L_0)\mu(D)\). This is a consequence of Kitaoka's theorem that a factor of rank at most 43 has only pure shortest tensors \cite{ref:decoding-theory:kit}. For \(n\ge2\), we have \(\mu(L_0)\le b^2+1\le37\). The product of two shortest vectors is an incumbent, so a shortest tensor has at most 37 nonzero physical rows, each costing at least \(\mu(D)\). Restrict \(L_0\) to the coordinates in their support by requiring zeros elsewhere. Expansion in a basis of \(D\) shows that the tensor belongs to the product with this restricted lattice. It is still shortest there, and the first factor now has rank at most 37. The case \(n=1\) is immediate. This identity reduces tensor SVP to the two separate minima. Finding a shortest vector of an arbitrary \(D\) retains its own complexity.

\section{Two strings coupled by one multiplier}\hypertarget{ref:decoding-theory:sec:two-strings}{}\label{ref:decoding-theory:sec:two-strings}

Write \(X=x(b)=\sum_{i<n}x_i b^i\) and \(Y=y(b)\) for the evaluations
of two integer strings. A unit \(A\bmod q\) defines the full lattice
\[
   \Lambda_{b,q,A}=\{(x,y)\in\Z^{2n}: X\equiv AY\pmod q\}.
\]
Both strings have ordinary Euclidean cost. Given a target \(t\) and
a squared radius \(R\), decision-CVP asks whether
\(\|w-t\|^2\le R\) for some \(w\in\Lambda_{b,q,A}\).
With \(\phi(x,y)=X-AY\), an integer basis consists of \(qe_0\) and
\(e_j-(\phi(e_j)\bmod q)e_0\) for \(1\le j<2n\), since the
coefficient of the first coordinate is one.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:two-strings}{}\label{ref:decoding-theory:thm:two-strings}\hypertarget{ref:decoding-theory:thm:digit-pair-hardness}{}\label{ref:decoding-theory:thm:digit-pair-hardness}
Decision-CVP is NP-complete in each of the three families
\[
 (b,q)=(2,2^n),\qquad (2,2^n+1),\qquad (3,(3^n+1)/2),
\]
with \(n\) a power of two and \(A\) a unit. The targets use only
\(0,1/2,1\). The reduction fixes the lattice and radius for each
part size in the source matching problem. Only the target depends
on the allowed triples.
The first and third families have the standard length
\(n=\lceil\log_b q\rceil\). In the second family that length is \(n+1\).
\end{refDecodingTheorytheorem}

We reduce three-dimensional matching \cite{ref:decoding-theory:karp}. Micciancio studied
the fixed-lattice question for general CVP \cite{ref:decoding-theory:cvpp}, and Matsui
proved hardness for restoring missing digits in schoolbook
multiplication at fixed bases of at least three \cite{ref:decoding-theory:matsui}.
Liu, Feng and Pan used products to check incidences
and a fixed list of triples to encode the instance in a target mask
\cite[Sections 3.1 and 4]{ref:decoding-theory:liu}. Here three groups of digits in a
single integer product check the three matching constraints.

\begin{proof}
Identify each of the three parts with \(D=\{0,\ldots,d-1\}\). The
input specifies a subset of the \(v=d^3\) triples \(j\in D^3\).
A perfect matching selects allowed triples so that each element of
each part appears exactly once. Set \(c=2d+1\), \(w=(1,c,c^2)\),
\(\alpha(j)=w\cdot j\), and \(F=(d-1)(1+c+c^2)\). Choose the least
\(L\ge1\) with \(Z=b^L>d^2\). For a Boolean choice \(\epsilon_j\)
of triples, form
\[
 Y=\sum_{j\in D^3}\epsilon_j Z^{\alpha(j)},\qquad
 C_\ell=\prod_{t\ne\ell}\sum_{h=0}^{d-1} Z^{w_t h},\qquad
 A_0=1+\sum_{\ell=1}^3 Z^{B_\ell} C_\ell,\quad B_\ell=\ell(2F+1).
\]
The low digits of \(A_0Y\) represent \(Y\). Band \(\ell\) occupies
base-\(Z\) positions in \([B_\ell,B_\ell+2F]\), disjoint from the
other bands and the low digits. Its offsets have the form
\(\sum_t w_t k_t\), with \(k_\ell=j_\ell\) and
\(k_t=j_t+h_t\le2d-2<c\) for \(t\ne\ell\). The offset therefore
determines all three \(k_t\). Each selected \(j\) with the given
\(j_\ell\) contributes at most once, because \(j\) then determines
the two \(h_t\). Every coefficient is at most \(d^2<Z\), so there
are no carries between these digits. In particular the digit at
\[
  B_\ell+w_\ell a+\sum_{t\ne\ell}w_t(d-1)
  \qquad (a\in D)
\]
counts precisely the selected triples with \(j_\ell=a\), since each such
triple contributes with \(h_t=d-1-j_t\). In a perfect matching every
coefficient throughout each band is zero or one, since its prescribed
\(j_\ell\) occurs in just one selected triple.

Take the least power of two
\(n\ge\max\{64,8v,32L(B_3+2F+2)\}\).
For \(q=2^n\), take the odd multiplier \(A=A_0\). For either remaining
modulus use \(A=A_0+b^e\) for the least \(n/2\le e<3n/4\) with
\(\gcd(A,q)=1\). Such an exponent can be found by scanning gcds.
Indeed \(q\) is odd, and each prime \(p\mid q\) gives \(b\) order
\(2n\) modulo \(p\), because \(b^n=-1\bmod p\) and \(n\) is dyadic.
Thus \(p\ge2n+1\) and excludes at most one candidate exponent.
There are fewer than \(n/4\) distinct prime divisors, since
\(q\le3^n\) and \(2n+1>3^4\). The extra term places isolated bits at
\(e+L\alpha(j)\), above the original digits and below \(7n/8\).
In all cases \(0\le AY<b^{7n/8}<q\) and its \(v\) highest digit
positions are zero, since \(v\le n/8\).
The dimension is \(O(d^3\log(2d))\), all integers have
\(O(n)\) bits, and all parameters so far depend only on \(d\) and the
chosen family.

A target entry \(1/2\) allows either zero or one at its minimum
squared cost \(1/4\). An entry zero or one pins that digit at cost zero.
In \(y\), allow a bit at \(L\alpha(j)\) for each allowed triple and pin all
other digits to zero. In \(x\), pin the \(L\) base-\(b\) digits of each
of the \(3d\) displayed count positions to \((1,0,\ldots,0)\), least
significant first. Assign the \(v\) highest positions bijectively to
the triples in lexicographic order. Pin each to zero if its triple is
allowed, and allow a bit otherwise. Allow a bit at all remaining positions of \(x\).
There are exactly \(n-3dL\) half entries across the two strings,
so set \(R=(n-3dL)/4\). A word within this squared radius must attain
each coordinate minimum. Every resulting Boolean \(x\) satisfies
\(0\le X<q\), since its maximum is \(2^n-1\) in binary and
\((3^n-1)/2=q-1\) in ternary. Thus the congruence forces the integer
equality \(X=AY\). Its pinned blocks demand precisely one selected
triple through each element. Conversely a perfect matching gives Boolean
digits at every position of \(AY\), satisfies all pins and attains \(R\).
A candidate within the input radius has polynomial coordinate bit
length and can be checked directly, giving NP membership.
\end{proof}

In the odd binary case these graphs even have a two-column basis
over the dyadic cyclotomic ring \(R=\Z[\zeta]\), with \(\zeta\) a
primitive \(2n\)-th root of unity. Setting \(\zeta=2\) gives
\(R/(2-\zeta)R\simeq\Z/(2^n+1)\Z\). The columns
\((A,1)\) and \((2-\zeta,0)\) therefore generate the graph freely.
Only one column couples neighboring coefficient positions.

A uniform deterministic classical quasipolynomial-time decoder for any one of the three
families would put every problem in NP in quasipolynomial time.
Polynomial-size lattice advice and polynomial-time online decoding
would put NP in \(\mathsf P/\mathrm{poly}\), since the length of the
allowed-triple mask determines \(d\).

Counting all tied closest points is also \(\#\mathsf P\)-hard under
polynomial-time Turing reductions. Given a bipartite graph on two
parts of size \(d\), allow triple \((i,j,i)\) for each edge \((i,j)\).
A bipartite matching algorithm first tests whether a perfect matching
exists. If it does, the squared minimum distance is \(R\), and every
perfect matching gives exactly one nearest point because the digits
of \(AY\) are unique. Counting these points would compute the
permanent of the bipartite adjacency matrix \cite{ref:decoding-theory:valiant}. If no
perfect matching exists, its permanent is already known to be zero.

For shortest vectors there is a simpler calculation. Suppose \(q\mid b^n\),
and take the first nonzero digit pair \((x_j,y_j)\) of a feasible word.
Multiply its congruence by \(b^{n-1-j}\). All later terms vanish, so
this pair alone is feasible in the last position. Euclidean costs add
across positions. It follows that every shortest word occupies one
position, and the squared minimum is that of the planar lattice
\[
   \{(u,v)\in\Z^2:u\equiv Av\pmod{q/\gcd(q,b^{n-1})}\}.
\]
Gauss reduction solves this planar problem in polynomial bit time,
even for a variable base. In particular \(b=2,\ q=2^n\) and odd \(A\)
give squared minimum two, attained by the pair \((1,1)\) in the last
position. There is also a polynomial algorithm at every fixed base, for any
\(q,A\) and \(n\ge2\). The word with \((b,-1)\) in the first two
positions of one stream and zeros elsewhere has evaluation zero and
squared norm \(b^2+1\). Enumerate all vectors through that squared norm
and test the congruence. Each uses at most \(b^2+1\) nonzero positions
and each entry has absolute value at most \(b\), giving
\(n^{O(b^2)}\) trials for fixed \(b\).

For an exact finite check, at \(d=2\) the eight triples give 256
selection masks. In each of the three modulus families, the four
perfect matchings were precisely the selections giving admissible
products. Of the 256 possible targets, 175 attained the threshold
and 81 did not. In a separate 16-coordinate check with \(q=256\),
\(A=15\) and the same squared threshold \(5/4\), direct distance
enumeration gave \(5/4\) when the sole triple was allowed and \(9/4\)
when it was forbidden.

\section{Exact checks for power gadgets}

The reference implementation takes \(n,b,q,t,s\). It returns a lattice point, its squared distance, the multiplicity of the optimum, and the numbers of layers and transitions priced. All comparisons use integers or rational numbers. For every \(1\le n\le5\), \(2\le b\le4\), and \(2\le q\le10\), a second solver maintained a table over all \(q\) residues, independently of the hyperplane construction. The two solvers agreed on 135 shortest-vector instances and 3,240 affine closest-vector instances, of which 729 had ties. Targets included half integers, unequal denominators, and translations by 79-digit integers.

The nearest hyperplane need not contain a closest lattice point. The table gives two binary examples with \(t_i=((7i^2+5i+8)\bmod19-9)/11\), where the remainder is taken before subtracting nine. A layer number \(\ell\) denotes the equality \(M=s+\ell q\).
\[
\begin{array}{rrrrrr}
\toprule
 n&q&s&\text{nearest layer}&\text{winning layer}&\text{squared distance}\\
\midrule
12&3329&14&1&0&28/11\\
14&12289&3679&0&-1&311/121\\
\bottomrule
\end{array}
\]
Enumerating every integer point at squared distance at most three from the target gave respectively 1,056 and 1,253 points before testing the congruence. Both searches confirmed a unique optimum in the indicated layer.

At length 256 and odd modulus \(2^{256}-189\), a seeded rational target used 10 layers and 63,600 transitions. At length 512 and even modulus \(2^{512}-2^{128}-2\), another target used 14 layers and 178,640 transitions. We checked the returned words' congruences and squared distances directly. Exhaustive comparison was confined to the smaller cases.

For the tensor calculation take \(D\) generated by \((2,0)\) and \((1,2)\). The implementation used all 36 classes modulo \(6D\) at each digit and an outer list bounded by a feasible squared cost. At \((n,q)=(2,5)\) there were two closest points at squared distance five in different layers. At \((3,11)\) two closest points at the same squared distance belonged to one layer. At \((3,7)\) the squared distance was \(240547/58800\), attained once. Enumeration of the original physical coordinates confirmed the distances, counts and winning layers.

\ifdefined\UnifiedDecoding\else
\paragraph{Connection with cyclotomic ideals.}
When \(n\) is a power of two and \(b^n=-1\bmod q\), evaluation at \(b\) is a ring homomorphism from \(\Z[X]/(X^n+1)\) to \(\Z/q\Z\), and its kernel is exactly \(L_0\). For example \(q=b^n+1\) gives an ideal of exponential index at fixed \(b\) in every such degree. Most evaluation roots of an arbitrary split prime are supplied simply as residues modulo the prime. The bound of Theorem~\ref{ref:decoding-theory:thm:scalar} uses the integer size of the powers, and a general residue need not yield a short list of hyperplanes. A uniform quasipolynomial bound for exact SVP on unrestricted fixed-rank dyadic cyclotomic modules remains open.
\fi

\endgroup

The scalar implementation is \path{manuscript/power-gadget/decode.py}.
The residue-table and physical-ball comparisons are in
\path{manuscript/power-gadget/verify.py}. The nonorthogonal tensor
examples are in \path{manuscript/power-gadget/tensor_check.py}.

\subsection{Where the gadget is a cyclotomic ideal}
\hypertarget{ref:decoding-theory:sec:reference-overlap}{}\label{ref:decoding-theory:sec:reference-overlap}
Let \(n\ge2\) be dyadic, \(b\ge2\), and \(q\ge2\) divide \(b^n+1\).
In \(R=\Z[X]/(X^n+1)\), evaluation at \(b\) modulo \(q\) has kernel
\(I=(q,\zeta-b)R\). Its coefficient lattice is precisely the
zero-residue power gadget. Setting \(X=b\) in the presentation gives
\(R/(b-\zeta)R\simeq\Z/(b^n+1)\Z\), so
\[
               [I:(b-\zeta)R]=(b^n+1)/q.
\]
An arbitrary syndrome gives a translate of \(I\). At every interior
cut of the original digits the full set of \(q\) completion states
occurs because each nonempty side contains a power of \(b\), which is a unit
modulo \(q\).

When \(q=b^n+1\), the index in the display is one. In the binomial
basis \(bI-U\), where \(U\) is the signed coefficient shift, each
coordinate of a nearest integer carry vector lies within
\((b^2+1)/(2(b-1)^2)\le5/2\) of its continuous center.
Theorem~\ref{ref:decoding-theory:thm:binomial-charts} proves this bound by testing the two
unit moves at each site. There are at most six choices per carry, and
each squared coordinate error depends on its two adjacent carries.
Fixing the closing carry therefore gives an exact \(O(n)\)-operation
cycle calculation. At binary base this compares six carry values with
\(2^n+1\) residue states on the same lattice and target.
The binomial-ideal computations, including finite-index cases, are
reproduced by \path{experiments/radix_prime_cvp.py}.

\section{Two and three nonzero generator coefficients}
\hypertarget{ref:decoding-theory:sec:three-shifts}{}\label{ref:decoding-theory:sec:three-shifts}

Write \(R_n=\Z[X]/(X^n+1)\) for dyadic \(n\), with the Euclidean norm
of the coefficient vector. Multiplication by \(X\) is the signed cyclic
shift \(P\). Liu, Feng and Pan proved NP-completeness of exact CVP on
principal ideals of \(R_n\), including families fixed before the target
is given \cite{ref:decoding-theory:liu}. Ordentlich and Roth earlier proved hardness of
Euclidean detection for a fixed three-term filter on a two-dimensional
binary array \cite[Theorem~1.3]{ref:decoding-theory:ordroth}. Our variables range over the
full integer lattice in a single negacyclic ring. Here three nonzero
coefficients with fixed values suffice. The number of coefficients is sharp for a supplied generator.

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:two-shift-cvp}{}\label{ref:decoding-theory:prop:two-shift-cvp}
Exact CVP for a principal ideal with a supplied one- or two-term rational
generator takes deterministic polynomial time.
\end{refDecodingTheoryproposition}

\begin{proof}
A monomial gives a scaled orthogonal basis. Otherwise rotate the generator
to \(a-bX^j\), \(0<j<n\), and put \(B=aI-bP^j\).
Each signed cycle of \(P^j\) has even length \(m=n/\gcd(n,j)\) and sign
product \(-1\). Its eigenvalues are the roots of \(Z^m+1\), all at
angular distance at least \(\pi/m\) from both \(1\) and \(-1\).
Thus on each cycle the singular values of \(B\) lie between
\((|a|+|b|)\sin(\pi/(2m))\ge (|a|+|b|)/m\) and \(|a|+|b|\).
For target \(T\), rounding \(s=B^{-1}T\) on this cycle gives error of
length at most \((|a|+|b|)\sqrt m/2\). Every optimum on the cycle
therefore has \(|x_i-s_i|\le m\sqrt m/2\). Each coordinate has
polynomially many integer choices, and each squared residual involves
only adjacent choices. Fix the first choice, propagate minimum costs
along the cycle, and charge the closing edge. The cycles are independent.
Exact rational comparisons and predecessor pointers recover a closest
vector in polynomial bit time.
\end{proof}

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:three-shift-cvp}{}\label{ref:decoding-theory:thm:three-shift-cvp}
Fix an integer \(M\ge9\) and \(\delta\in\{0,1\}\). For powers of two
\(L\ge4\), put
\[
 n=L^2,\quad h=L+\delta,\quad g_L=M+X+X^h,\quad
 I_L=g_LR_n,\quad Q=8n(M+2).
\]
Exact decision-CVP on this family is NP-complete even for targets in
\(Q^{-1}\Z^n\) whose coordinates are bounded by a constant depending only
on \(M\). Finding a closest vector is NP-hard. The only shortest vectors
of \(I_L\) are the \(2n\) signed rotations of \(g_L\), of squared length
\(M^2+2\), and its multiplication basis attains every successive minimum.
If \(M\) is odd and \(h=L+1\), every rational prime dividing
\([R_n:I_L]\) splits completely in \(\Q(\zeta_{2n})\).
\end{refDecodingTheorytheorem}

\begin{proof}
Bringmann, Cabello and Emmerich prove NP-completeness of independent set
on induced subgraphs of the triangular grid, using a polynomial-size
grid drawing \cite[Lemma~3.1]{ref:decoding-theory:triangular}. In integer coordinates the
six neighbor differences are
\(\pm(1,0),\pm(0,1),\pm(-1,1)\). On each axis shorten gaps between
successive occupied coordinates to at most two, preserving all unit
and zero differences. Translate the sites into \([0,b]^2\) with
\(b\le2|S_0|\) for the input set \(S_0\), choose the least dyadic
\(L\ge4(b+1)\), and encode
\((i,j)\) by \(i+hj\). Let \(S\) be the resulting site set,
\(s=\mathbf 1_S\), and \(\alpha(S)\) its independence number.
The encoded sites lie in the first half of the coefficient vector.
Two differ by one of the lags \(1,h,h-1\) in absolute value exactly
when they are grid neighbors, since their first-coordinate difference
has magnitude at most \(b\). The spacing also excludes wraparound
interactions on \(S\).

Put \(B=MI+P+P^h\) and \(H=B^{\mathsf T}B\).
The diagonal of \(H\) is \(D=M^2+2\), and the absolute off-diagonal
row sum is \(r=4M+2\). On \(S\), its three nonzero off-diagonal lags
have positive entries \(M,M,1\), respectively. Define the rational
target \(T\) by \(2B^{\mathsf T}T=(D+1)s\). The inverse exists since
\(\|P+P^h\|_2\le2<M\). We first establish the exact identity
\[
       \operatorname{dist}(T,I_L)^2=\|T\|^2-\alpha(S).
\]
The same localization argument will handle rounding. Write
\(2B^{\mathsf T}T'=(D+1)s+d\), with \(\|d\|_\infty\le1/8\).
If \(Bx\) is closest to \(T'\), testing \(x\pm e_i\) gives
\[
       |2(Hx)_i-(D+1)s_i-d_i|\le D .
\]
At a coordinate of maximum \(|x_i|\) this implies
\(\|x\|_\infty\le(2D+1+1/8)/(2(D-r))<2\) for \(M\ge9\).
Thus all entries are \(0,\pm1\). Off \(S\), a nonzero entry would give
\(|(Hx)_i|\ge D-r>(D+1/8)/2\). On \(S\), a negative entry would give
\((Hx)_i\le-D+r<0\), whereas the coordinate test gives
\((Hx)_i\ge(1-1/8)/2\).
Hence \(x=\mathbf 1_U\) for some \(U\subseteq S\).
Expanding the objective gives
\[
 \|Bx-T'\|^2-\|T'\|^2
   =-|U|+2\sum_{\{i,j\}\subseteq U,\ H_{ij}>0}H_{ij}
          -\sum_{i\in U}d_i .
\]
If \(U\) contains an edge, deleting either endpoint strictly decreases
this expression, since an occupied edge costs at least two. For \(T'=T\)
we have \(d=0\), proving the identity and identifying the closest
vectors exactly with the maximum independent sets.

Now round each coordinate of \(T\) to the nearest multiple of \(1/Q\)
to obtain \(T'\). Then \(\|d\|_\infty\le(M+2)/Q=1/(8n)\), so the
perturbation of every binary cost is at most \(1/8\). All closest
vectors still give maximum independent sets. In particular
\(\alpha(S)\ge k\) if and only if
\(\operatorname{dist}(T',I_L)^2\le\|T'\|^2-k+1/2\).
The inverse bound \(\|(B^{\mathsf T})^{-1}\|_\infty\le1/(M-2)\)
gives \(\|T\|_\infty\le(D+1)/(2(M-2))\). Thus the rounded numerators
are \(O_M(n)\), and rational linear solving and rounding take
polynomial bit time. A negative squared decision bound is an immediate
NO instance and may be replaced by any fixed NO instance. Membership
in NP follows by certifying an integer preimage \(x\), whose bit length
is polynomial since \(\|Bx\|\ge(M-2)\|x\|\).

Finally, every signed coordinate word has image of squared length \(D\).
Every other nonzero integer word has image of squared length at least
\(2(M-2)^2>D\). The \(n\) rotations giving the multiplication basis
are independent, proving the assertion about successive minima.

For the splitting assertion, write \(\zeta=\zeta_{2n}\) and suppose
that \(M\) and \(h=L+1\) are odd. At the unique prime over two,
\(\zeta\) reduces to one and \(g_L\) reduces to one. Let \(P_0\mid I_L\)
lie over an odd \(p\), and write \(\alpha=\zeta\bmod P_0\) and
\(\beta=\alpha^h\). Then \(\alpha\) has order \(2n\), since
\(\alpha^n=-1\) and \(2n\) is a power of two. Also \(p\nmid M\):
otherwise \(\alpha+\beta=0\) would give
\(\alpha^{h-1}=-1\), although \(0<h-1<n\).
For the involution \(\sigma(\zeta)=-\zeta\) we have
\(\sigma(g_L)=2M-g_L\). Thus \(I_L\) and \(\sigma(I_L)\) are coprime.

The decomposition group at \(P_0\) is generated by
\(\zeta\mapsto\zeta^p\). If \(p\bmod 2n\) had order greater than two,
the involution in its cyclic subgroup would be an even power of \(p\),
and hence \(1\bmod4\). The only nonidentity involution \(1\bmod4\) is
\(1+n\bmod 2n\), as follows from factoring \(u^2-1\). This would place
\(\sigma\) in the decomposition group, contrary to coprimality.
The involution \(1+n\) itself is excluded for the same reason. The two
remaining possibilities other than \(1\) are \(-1\) and \(n-1\).
In these cases, respectively, put \(s_0=1\) and \(s_0=-1\).
Then \(\alpha^p=s_0/\alpha\) and \(\beta^p=s_0/\beta\), since \(h\)
is odd. Applying Frobenius to \(\alpha+\beta=-M\) gives
\(s_0(\alpha+\beta)/(\alpha\beta)=-M\). As \(p\nmid M\), this forces
\(\alpha^{h+1}=\alpha\beta=s_0\), impossible for \(0<h+1=L+2<n\).
Consequently \(p\equiv1\bmod 2n\), which proves complete splitting.
\end{proof}

For arbitrary rational targets on this trinomial family, exact CVP also
has a \(2^{O(\sqrt n)}\) algorithm up to polynomial bit cost. At an
optimum the coordinate test gives
\(\|x-B^{-1}T\|_\infty\le D/(2(D-r))<1\), so each coordinate has at
most two possible integers. Every interaction spans at most \(h\)
positions in cyclic order. Fix the first \(h\) labels, retain the last
\(h\) in each subsequent dynamic-programming state, and charge closing
interactions with their original signs.

For \(h=L=4\) in degree 16, an exact enumeration checked all 512 masks in a
three-by-three patch for \(g=9+X+X^4\). It recovered all 1,132 closest
vectors across the exact targets. Rounding the target coordinates to
denominator 705 kept the predicted independence number for every mask
and broke nearest-point ties on 305 of them. The shortest shell had
32 vectors of squared length 83. For the completely split choice
\(h=5\) at the same degree, 15 further masks gave all 24 predicted
closest points. The ideal norm is \(193\cdot276449\cdot34815041\);
each factor is prime and congruent to one modulo 32.

For odd \(M\) and \(h=L+1\), one can also compute the minimum cost
of removing the part extended from a proper standard subfield
\(E=\Q(\zeta^{\,e})\), where \(e\mid n\) and \(e\ge2\).
The involution \(\sigma\) fixes \(E\). Over each prime of \(E\),
every \(P_0\) of positive valuation in \(I_L\) is paired with a
distinct \(\sigma(P_0)\) of valuation zero. At least half of the
valuations upstairs are therefore zero. Zero is a median, so subtracting
a common integer valuation cannot decrease the sum of their absolute
values. Writing \(p(P_0)\) for the rational prime below \(P_0\), the
least residual product of rational primes, counted with absolute
valuation multiplicity over all odd prime ideals, is consequently
\[
    \prod_{P_0\mid I_L} p(P_0)^{v_{P_0}(I_L)}
      =[R_n:I_L]=|\det B|\ \ge (M-2)^n .
\]
The equality uses complete splitting; the bound follows from the
least singular value of \(B\).

\section{Exact shortest vectors for trinomials of bounded coefficient height}
\hypertarget{ref:decoding-theory:sec:trinomial-svp}{}\label{ref:decoding-theory:sec:trinomial-svp}

Let \(R=\Z[\zeta]\), where \(\zeta=\zeta_{2n}\) and \(n\) is a power
of two. Write \(\|x\|\) for the Euclidean norm in the power basis.
For three rational coefficients their \emph{primitive height} \(H\)
is the largest absolute coefficient after clearing denominators and
dividing by the common integer content. These operations scale all
lengths equally. When the height is fixed independently of the degree,
one can already enumerate integral ideal words through the squared
length of the generator. The question here is how to handle growing
height while allowing the three positions to be arbitrarily far apart.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:trinomial-svp}{}\label{ref:decoding-theory:thm:trinomial-svp}
Given a generator \(g\) of three nonzero terms in distinct coefficient
positions, an exact shortest vector of \(gR\) can be found
deterministically in
\[
       \exp\!\bigl(O(\log^2(2H)\log^2(2n))\bigr)\operatorname{poly}(\beta)
\]
bit operations, where \(\beta\) is the input bit length. In particular
the time is quasipolynomial for \(\log(2H)=(\log n)^{O(1)}\), without
restrictions on the three positions. More precisely, if \(A\) is the
largest coefficient magnitude after primitive normalization, put
\[
 k=\min\{j\ge0: \min_\sigma|\sigma(g)|\ge A\,2^{-j}\},
\]
using the normalized \(g\). The time is
\(\exp(O((1+k)\log(2n)+(1+k)^2))\operatorname{poly}(\beta)\). If the largest magnitude
is at least the sum of the other two, the time is polynomial regardless
of \(H\).
\end{refDecodingTheorytheorem}

\begin{proof}
Multiplying by a signed monomial and absorbing coefficient signs into
the remaining monomials gives \(g=A+B U+C V\), with \(A\ge B\ge C>0\).
The signed monomials \(U,V\) act by isometries. The word \(g\) gives the
squared incumbent \(D=A^2+B^2+C^2\). We search for a nonzero multiplier
\(x\) with \(\|gx\|^2\le D\). For any \(F\in R\), the pointwise
bound \(|\sigma(F)|\le b|\sigma(g)|/A\) at all embeddings implies
\(\|Fx\|\le b\|gx\|/A\) by the Fourier expression for the coefficient
norm. If \(F\ne0\), a bound \(\|Fx\|^2\le J\) thus gives a finite
search. List nonzero integral \(y\) of squared norm at most \(J\),
form \(x=y/F\) in the field, retain the integral \(x\), and compare
\(\|gx\|^2\). There are at most \((2n+1)^{\lfloor J\rfloor}\)
candidates, since \(\|y\|_1\le\|y\|^2\).

When \(A\ge B+C\), take \(F=(1+U)^2\), which is nonzero since \(U\)
is nonconstant. Write \(u=\sigma(U), v=\sigma(V)\). As \(|1+u|\le2\),
\[
 \operatorname{Re}\sigma(g)
 =A-B-C+\tfrac B2|1+u|^2+\tfrac C2|1+v|^2
 \ \ge\ \tfrac{A+B-C}{4}|1+u|^2
 \ \ge\ \tfrac A4 |\sigma(F)|.
\]
Here \(D\le2A^2\), so \(J=32\) suffices, including the collinear
boundary \(A=B+C\).

Suppose henceforth \(A<B+C\). The rational number
\(s=(C^2-A^2-B^2)/(AB)\) lies in \((-2,-1]\).
The triangle and reverse triangle inequalities give
\[
 \left|u+u^{-1}-s\right|
 =\frac{\big|\,|A+Bu|^2-C^2\big|}{AB}
 \le \frac{A+B+C}{AB}\,|\sigma(g)|
 \le 6\,|\sigma(g)|/A ,
 \tag{*}
\]
since \(B>A/2\). To compute \(k\) exactly, use the integral multiplication
matrix \(G\) of \(g\). Test whether \(4^jG^{\mathsf T}G-A^2I\) is
positive semidefinite, for increasing \(j\) from zero. This rational
test is polynomial, for example by the coefficients of the characteristic
polynomial of the negative of this symmetric matrix. Its eigenvalues
are real, so its characteristic polynomial has all coefficients
nonnegative exactly when it has no positive root. Since
\(|\det G|\ge1\) and every singular value is at most \(3H\),
\(k=O(n\log(2H))\); computing it takes polynomial bit time.

We construct a finite list of integer polynomials. For each minimizing
\(x\), at least one polynomial in the list will send \(x\) to a word
of squared length \(O(1+k)\). The choice may depend on \(x\).
Put \(t=30(k+1)\) and \(\gamma=2^{-k}\). Starting at
\(q_{-2}=q_{-1}=0\), build a binary tree of depth \(t\). At step \(j\)
take the representative \(r\in[-1/2,1/2)\) of
\(s q_{j-1}-q_{j-2}\) modulo one. Set \(q_j=r+1\) or \(r-1\), with
respective probabilities \((1-r)/2\) and \((1+r)/2\). The algorithm
visits both branches. These probabilities give conditional mean zero,
a bound \(|q_j|\le3/2\), and probability at most \((3/4)^t\) for any
one path. Form its two polynomials
\[
 Q(Z)=\sum_{j=0}^{t-1}q_j Z^j,\qquad
 P(Z)=\sum_{j=0}^{t-1}(q_j-sq_{j-1}+q_{j-2})Z^j .
\]
The coefficients of \(P\) are integers. The product
\((1-sZ+Z^2)Q\) differs from \(P\) only in the last two terms, with
coefficients \(q_{t-2}-s q_{t-1}\) and \(q_{t-1}\).

Fix a minimizing \(x\). Conditional mean zero gives
\(\mathbb E(q_iq_j)=0\) for \(i<j\). Consequently
\(\mathbb E|Q(u)|^2\le9t/4\) at every point of the unit circle.
Averaging over embeddings and applying Markov's inequality shows that
paths of total probability at least one half satisfy
\(\|Q(U)gx\|^2\le (9t/2)\|gx\|^2\).
Partition the square of terminal states \((q_{t-2},q_{t-1})\) into at
most \(16\gamma^{-2}\) boxes of side at most \(\gamma\).
There are at least \((4/3)^t/2>16\gamma^{-2}\) good paths, so two
distinct good paths land in one box. Write \(\Delta\) for their
difference. Their first different step has coefficient difference two
in absolute value in \(\Delta P\). Thus if
\([\Q(U):\Q]\ge t\), the integral element \(F=\Delta P(U)\) is nonzero.
On the unit circle the last two terms of the difference have magnitude
at most \(4\gamma\) in total. Also
\(|1-su+u^2|=|u+u^{-1}-s|\). By \((*)\) and
\(\gamma\|x\|\le\|gx\|/A\),
\[
 \|Fx\|\le \frac6A\|\Delta Q(U)gx\|+4\gamma\|x\|
        \le \bigl(12\sqrt{9t/2}+4\bigr)\|gx\|/A .
\]
Since \(D\le3A^2\), the promised squared length follows. Try every
pair of distinct paths ending in one box, then enumerate integral
outputs through that bound and divide by \(F\). There are at most
\(4^t\) pairs. All the rational states have bit length
\(O(t\log(2H)+\log(2t))\), since their denominators divide successive
powers of the denominator of \(s\). This branch costs
\(n^{O(1+k)}\operatorname{poly}(\beta)\).

It remains to handle \([\Q(U):\Q]<t\), where polynomial
evaluation could give zero. Write \(U=\pm\zeta^a\), \(0<a<n\), and
put \(m=n/\gcd(n,a)\). Then \(U\) has order \(2m\), its field
has degree \(m\), and its underlying permutation partitions the
coefficient positions into cycles of size \(m<t\). In this branch
the polynomial construction can be skipped. Each coordinate of a multiplier
through the incumbent has magnitude at most
\(\sqrt D\,2^k/A\le\sqrt3\,2^k\). Enumerate the resulting integral
labels on each \(m\)-site block, at most \(2^{O((k+1)m)}\) per block.
Multiplication by \(V\) permutes the blocks. Within each cycle of
blocks, a residual block of \(gx\) depends only on its own label and
the preceding one, with the signs given by the original shifts.
Fix the first label, minimize the squared residual along the cycle by
dynamic programming, and include its closing contribution. A flag
records whether a nonzero label has occurred. A one-block cycle can
be priced directly. The cycles have additive costs, so the least of
their nonzero optima is the full minimum. Storing predecessors gives
a witness. This branch costs \(2^{O((1+k)^2)}\operatorname{poly}(n,\beta)\)
and applies also when \(t\) exceeds the ambient degree.

Finally we bound \(k\) by the primitive height in the strict triangle
case. Let \(\eta,\eta^{-1}\) be the roots of \(Z^2-sZ+1\), both on the
unit circle. They generate a quadratic field. Their absolute
logarithmic Weil height is at most \(\log H\), since their primitive
quadratic has leading coefficient at most \(AB\le H^2\).
Take \(N=2n\). If \(\eta\) is a root of unity, its trace \(s\) is a
rational integer, hence \(s=-1\). Its order is then three and
\(|\eta^N-1|=\sqrt3\). Otherwise choose the principal logarithm of
\(\eta\) and \(l\in\Z\) such that
\(\Lambda=N\log\eta-2l\log(-1)\) has magnitude at most \(\pi\), with
\(\log(-1)=i\pi\). This form is nonzero, and \(|2l|\le N+1\).
The two-logarithm theorem of Baker and W\"ustholz \cite{ref:decoding-theory:bakerwustholz}
gives the explicit weaker bound
\[
 \log|\Lambda|>
  -C_{\rm BW}\,(\log H+\pi)\,\pi\,\log(2N+2),
 \qquad C_{\rm BW}=18\cdot3!\cdot2^3\cdot64^4\log 8 .
\]
Indeed the degree is two, the two logarithmic height parameters may be
bounded by \(\log H+\pi\) and \(\pi\), and the integer coefficients by
\(2N+2\). Since \(|\eta^N-1|\ge2|\Lambda|/\pi\), both cases give
\(|\eta^N-1|\ge\exp[-O(\log(2H)\log(2n))]\).
For every \(N\)-th root \(u\), the difference of \(N\)-th powers yields
\(|u-\eta^{\pm1}|\ge|\eta^N-1|/N\). Thus
\[
       |u+u^{-1}-s|
       =|u-\eta|\,|u-\eta^{-1}|
       \ge (|\eta^N-1|/N)^2 .
\]
Combining this with \((*)\) bounds \(k\) by
\(O(\log(2H)\log(2n))\), as required.
\end{proof}

In degree eight, \(g=3+2X+2X^2\) has squared length 17. Independent
exact sphere enumeration gives squared minimum nine, attained by a
multiplier with five nonzero coefficients. For that word the recurrence
at depth six gives 64 paths. Direct rational summation gives
\(\mathbb E\|Q(X)gx\|^2=50571/1024\), and all 64 paths satisfy the
two-term endpoint identity above. This finite check uses a shorter tree
than the worst-case bound.

\subsection{One dominant coefficient suffices in any support size}
\hypertarget{ref:decoding-theory:sec:dominant-svp}{}\label{ref:decoding-theory:sec:dominant-svp}

Suppose a coefficient of \(g\) has magnitude \(A\) at least the sum of
the magnitudes of all its other coefficients. There can be arbitrarily
many of them, and equality is allowed. A signed rotation puts the
dominant term at the constant coefficient, with positive sign. Write
\[
 g/A=1-\sum_i p_i U_i,\qquad p_i>0,\quad
 \delta=1-\sum_i p_i\ge0,
\]
where the \(U_i\) are signed nonconstant powers of \(X\). Draw an
element \(F\) from the list \(1-U_i\) with respective probabilities
\(p_i\), taking \(F=1\) with the remaining probability \(\delta\).
Every listed element is nonzero in the field \(\Q[X]/(X^n+1)\).

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:dominant-svp}{}\label{ref:decoding-theory:prop:dominant-svp}
For a supplied nonzero rational generator with a dominant coefficient,
a deterministic algorithm lists the entire shortest shell in polynomial
bit time, uniformly in its coefficients, positions and degree.
\end{refDecodingTheoryproposition}

\begin{proof}
At each complex embedding, writing \(u_i\) for the value of \(U_i\),
\[
 \mathbb E|F|^2=\delta+\sum_i p_i|1-u_i|^2
               =2\operatorname{Re}(g/A)-\delta\le 2|g|/A.
\]
Let \(F'\) be an independent draw. The coefficient norm squared is
the average of squared absolute values over the embeddings, by
orthogonality of the powers of \(X\). Consequently
\[
 \mathbb E\|FF'x\|^2\le 4\|gx\|^2/A^2.
\]
The incumbent \(g\) has squared norm at most \(2A^2\). For each
shortest \(gx\) there is therefore a pair in the list for which
the nonzero integral word \(y=FF'x\) has squared norm at most eight.
Try all pairs and all such \(y\), form \(y/(FF')\) by rational linear
algebra, and retain it if its coefficients are integers. Evaluate each
retained word in the original metric and keep all minimizers.
There are at most \(n^2\) pairs of positive-probability choices and
\((2n+1)^8\) words, since an integer vector of squared norm at most
eight is a sum of at most eight signed coordinate vectors. The
probabilities serve only to prove coverage. The algorithm uses exact
rational arithmetic of polynomial bit length.
\end{proof}

The supplied generator itself can miss the minimum. In degrees
\(n\ge4\) take \(g=2-X-X^{-1}=(1-X)(1-X^{-1})\), of squared length
six. Both \(1-X\) and \(1+X\) generate the same ideal: their quotients
are given by the same evaluation map to \(\mathbb F_2\). Thus
\(gR=(1-X^2)R\) has a vector of squared length two, and its
properness excludes the signed monomials of squared length one.

\subsection{Arbitrary coefficient heights at all but one orbit of placements}
\hypertarget{ref:decoding-theory:sec:trinomial-placements}{}\label{ref:decoding-theory:sec:trinomial-placements}

Even without a height bound, at most one orbit of placements can escape
the quasipolynomial estimate for fixed coefficient magnitudes. Normalize
as in Theorem~\ref{ref:decoding-theory:thm:trinomial-svp} and fix \(A\ge B\ge C>0\).
A placement is the ordered pair of signed powers \((U,V)\), with
\(1,U,V\) in distinct coefficient positions. The Galois group acts by
simultaneously raising \(U,V\) to an odd power. For \(A\ge B+C\) all
placements are already covered by Proposition~\ref{ref:decoding-theory:prop:dominant-svp}.
In the strict triangle case, outside at most one orbit,
\(\min_\sigma |\sigma(g)|\ge A/(4n^2)\).
Theorem~\ref{ref:decoding-theory:thm:trinomial-svp} then gives deterministic classical time
\(\exp(O(\log^2(2n)))\operatorname{poly}(\beta)\) for a supplied
generator of arbitrary height.

Write \(\epsilon=1/(4n^2)\). In a bad embedding put
\(u=\sigma(U),v=\sigma(V)\), so \(|A+Bu+Cv|<\epsilon A\).
Both \(u,v\) are nonreal \(2n\)-th roots. Hence
\(B>A/2\) and \(|A+Bu|\ge B|\operatorname{Im}u|\ge A/n\), using
\(\sin(\pi/n)\ge2/n\). In particular \(C>A/(2n)\).
For any bad pair, inequality \((*)\) in the theorem gives
\[
 \left|u+u^{-1}-\frac{C^2-A^2-B^2}{AB}\right|<6\epsilon .
\]
Distinct values \(2\cos(j\pi/n)\), \(0\le j\le n\), differ by
at least \(4\sin^2(\pi/(2n))\ge4/n^2>12\epsilon\).
Thus the trace selects \(u\) up to complex conjugation. Conjugate a
second bad pair if necessary to give it the same \(u\). Its other
component \(v'\) then satisfies \(C|v-v'|<2\epsilon A\), so
\(|v-v'|<4n\epsilon=1/n\). Distinct \(2n\)-th roots are separated
by at least \(2\sin(\pi/(2n))\ge2/n\). Hence \(v=v'\). Pulling the
pair back under all embeddings gives at most one Galois orbit.

\subsection{Finding generators from a Gram matrix}
\hypertarget{ref:decoding-theory:sec:hidden-filters}{}\label{ref:decoding-theory:sec:hidden-filters}

The trinomial bound has a deterministic consequence when only the
invariant Gram matrix and root action are supplied. Suppose the input is
isometric, compatibly with this action and up to a positive scale, to
\(gR\) for a trinomial of primitive height at most \(H\). Try the
\(O(n^2 H^3)\) signed triples and placements after a monomial rotation,
forming the ideal \(J=gR\) for each. The determinant and
prescribed-generator test in Proposition~\ref{ref:decoding-theory:prop:hidden-chart} applies
to any one specified \(J\) in polynomial bit time. It supplies the
isometry or rules out the candidate. Apply Theorem~\ref{ref:decoding-theory:thm:trinomial-svp}
at the first match. This recognizes the promise and solves exact SVP in
deterministic classical quasipolynomial time for
\(\log(2H)=(\log n)^{O(1)}\).

\paragraph{A hidden dominant generator of arbitrary height.}
Suppose instead that some unknown compatible coordinates identify the
input with \(gR\) in the coefficient norm up to scale, where \(g\)
has a dominant coefficient. The following zero-error quantum
quasipolynomial algorithm needs neither the coordinates nor \(g\).
Clear the Gram denominators first. In the field coordinates of
Proposition~\ref{ref:decoding-theory:prop:hidden-chart}, write the given squared norm as
\(\operatorname{Tr}(\alpha x\bar x)/n\) on a known fractional ideal
\(I\). Form \(P=\alpha I\bar I\) and \(s=\N(P)^{1/n}\). The hidden
basis element \(b\) generates \(I\). Its profile
\(h=\alpha b\bar b=cg\bar g\), with \(c>0\) the scale, generates
\(P\). The ideal is integral: each coefficient of
\(\alpha x\bar y\) is an inner product of \(x\) with a translate of
\(y\), which is integral. In particular \(s\ge1\).

Write \(\operatorname{GM}\) for the geometric mean over embeddings.
Every filter in Proposition~\ref{ref:decoding-theory:prop:dominant-svp} is a nonzero
algebraic integer, so \(\operatorname{GM}(|F|^2)\ge1\). Applying
concavity of the logarithm at each embedding shows
\(\operatorname{GM}(\mathbb E|F|^2)\ge1\).
The same pointwise bound used there gives
\(\operatorname{GM}(|g|)\ge A/2\). Hence
\[
 \|h\|_1\le c\|g\|_1^2\le4cA^2\le16s,
 \qquad s=c\operatorname{GM}(|g|)^2.
\]
This last inequality makes the unknown profile accessible. Take
\(D=\lceil16s\rceil\) by exact root comparison. Independently draw
4096 atoms from the signed coefficient vectors and zero, with mean
\(h/D\), assigning probability \(|h_j|/D\) to the signed \(j\)-th
atom. The squared error of \(D\) times their empirical mean has
expectation at most \(D^2/4096\). Try all such rational targets.
One is within \(D/64\le17s/64<s/3\) of \(h\).

Apply the zero-error bounded-distance list algorithm of
\cite[Theorem~B(a)]{ref:decoding-theory:galactic} to the coefficient ideal \(P\) at each
target, with parameter three. Its minimum normalized determinant is
\(s\): the first space in the canonical filtration is invariant under
multiplication by \(X\), which acts irreducibly. The algorithm returns
at most one point and covers the ball of radius \(s/3\). A nonempty
list consists of a nearest point, of bit length polynomial in the
target and the ideal representation. Repeat flagged failures as in the
zero-error algorithm. For each candidate \(h'\), test total positivity
and \(P=h'R\). The prescribed-generator test
\cite[Theorem~1.3]{ref:decoding-theory:lenstra} on \((I,h'/\alpha)\) finds a generator
\(b'\) of that profile if one exists. In each recovered basis try
every pair of filters from
\(\{1\}\cup\{1\pm X^j:0<j<n\}\) and every output of squared
length at most eight. Map the retained words back and keep the
shortest in the input norm. Every candidate is an actual lattice
point. For the true profile, any two generators differ by a unit
\(v\) with \(v\bar v=1\), whose unit coefficient norm makes it a
signed monomial. Thus the argument of Proposition~\ref{ref:decoding-theory:prop:dominant-svp}
covers every minimum in that chart. The number of targets is at most
\((2n+1)^{4096}\), and the expected time per target is quantum
quasipolynomial in the written input. This is a promise algorithm.

\subsection{A trinomial with large shortest multipliers}
\hypertarget{ref:decoding-theory:sec:trinomial-resonance}{}\label{ref:decoding-theory:sec:trinomial-resonance}

In \(R=\Z[\zeta_{2n}]\), retain the Euclidean coefficient norm. The
following family quantifies how small a trinomial can be at one conjugate
pair and what this forces on every minimizing multiplier.

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:trinomial-resonance}{}\label{ref:decoding-theory:prop:trinomial-resonance}
For every dyadic \(n\ge8\), put \(H=n^{10n}\) and let \(b\) be the odd
integer nearest to \(2H\cos(\pi/n)\). The three coefficients of
\[
                  g=H-b\zeta_{2n}+H\zeta_{2n}^{\,2}
\]
are primitive, have \(O(n\log n)\) bits, and satisfy the strict triangle
inequalities. If \(gx\) is a shortest nonzero vector of \(gR\), then
at least \(n-1\) coefficients of \(x\) are nonzero and
\(\|x\|_\infty\ge n^{8(n-2)-1}\).
Furthermore, if \(F\in R\setminus\{0\}\) and
\(|\sigma(F)|\le L|\sigma(g)|/H\) at every embedding, then
\(L\ge n^{20}/5\).
\end{refDecodingTheoryproposition}

\begin{proof}
Write \(z=\exp(i\pi/n)\), \(f=g/H\), and
\(p_0(X)=(X-z)(X-\bar z)\). On the unit circle the values of
\(1-(b/H)X+X^2\) differ from \(p_0(X)\) by at most \(H^{-1}\).
In particular \(H<b<2H\), since \(2-2\cos(\pi/n)\ge4/n^2\)
and \(n\ge8\). As \(H\) is a power of two and \(b\) is odd, the
coefficients are coprime. The nearest odd integer can also be found by
real algebraic comparisons using the largest conjugate of \(z+\bar z\).

On the pair \(z,\bar z\) the values of \(f\) have magnitude at most
\(H^{-1}\). Every other root of \(X^n+1\) is at distance at least
\(2\sin(\pi/n)\ge4/n\) from each member of this pair. Thus all the
other conjugates of \(f\) have magnitude at least \(n^{-2}\); all its
conjugates have magnitude at most five. It follows that
\(|N(f)|\le 5^n H^{-2}\). Taking norms in the asserted filter inequality
gives \(1\le |N(F)|\le L^n |N(f)|\), proving the bound on \(L\).

The coefficient lattice \(fR\) has covolume \(|N(f)|\).
Minkowski's theorem for a centered cube gives
\(\|fx\|\le\sqrt n\,|N(f)|^{1/n}\le5\sqrt n\,H^{-2/n}\) for every
shortest multiplier \(x\). For an embedding outside the distinguished
pair, Cauchy--Schwarz gives
\[
   |\sigma(x)|\le n^2|\sigma(fx)|
           \le n^{5/2}\|fx\|
           \le 5n^3 H^{-2/n}\le n^{-16}.
\]
Because \(x\) is a nonzero algebraic integer and the two remaining
conjugates have equal magnitude, \(|x(z)|\ge n^{8(n-2)}\).
The coefficient bound follows from \(|x(z)|\le n\|x\|_\infty\).

Let \(w\) be the orthogonal projection of the coefficient vector \(x\)
onto the two real Fourier modes of the distinguished conjugate pair.
Parseval's identity and the lower bound on the other conjugates of \(f\)
give \(\|x-w\|\le n^2\|fx\|\le \varepsilon\), where
\(\varepsilon=5n^{5/2}H^{-2/n}\).
Write \(w_j=a\cos(j\pi/n)+c\sin(j\pi/n)\).
If \(x_i=x_j=0\) at two distinct positions, then
\(|w_i|,|w_j|\le\varepsilon\). The determinant of these two equations
in \(a,c\) has magnitude \(|\sin((j-i)\pi/n)|\ge2/n\).
Consequently \(|a|,|c|\le n\varepsilon\) and
\(\|x\|_\infty\le(2n+1)\varepsilon<1\), contrary to integrality and
\(x\ne0\). Thus at most one coefficient can vanish.
\end{proof}

\section{Recovering a well-conditioned coefficient basis}
\hypertarget{ref:decoding-theory:sec:hidden-window}{}\label{ref:decoding-theory:sec:hidden-window}

Let \(n\) be a power of two, \(K=\Q(\zeta_{2n})\), \(R=\Z[\zeta_{2n}]\),
and \(q_0(x)=\Tr_{K/\Q}(x\bar x)/n\).
The input is a positive definite rational Gram matrix and its integral
isometric action by \(\zeta_{2n}\), of ring rank one. The orbit of any
nonzero basis vector identifies the rational space with \(K\).
Trace duality then gives a fractional ideal \(I\) and a totally positive
\(\alpha\in K^+\) with \(q(x)=\Tr_{K/\Q}(\alpha x\bar x)/n\).
The condition number below is the ratio of the largest to the smallest
eigenvalue of a \emph{squared} metric.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:hidden-window}{}\label{ref:decoding-theory:thm:hidden-window}
Fix a rational \(1\leq\kappa<17+12\sqrt2\). There is a quantum algorithm
which decides whether \(I=aR\) for some \(a\) whose coefficient basis
\(a,\zeta_{2n}a,\ldots,\zeta_{2n}^{n-1}a\) has condition number at most
\(\kappa\). On success it recovers such a basis and all shortest vectors
in the input coordinates. The expected time is
\(\exp(O_\kappa(\log^2(2n)))\poly(\ell)\), for input bit length \(\ell\),
with zero error. The input can use any integral basis.
\end{refDecodingTheorytheorem}

The unknown weight \(h=\alpha a\bar a\) generates the computable ideal
\(V=\alpha I\bar I\). Its conjugates are the eigenvalues of the coefficient
Gram, by the unitary Fourier transform. Both \(h\in V\) and \(h^{-1}\in
V^{-1}\) are available as constraints. We use them together.

\begin{refDecodingTheorylemma}\hypertarget{ref:decoding-theory:lem:hidden-generator-window}{}\label{ref:decoding-theory:lem:hidden-generator-window}
Fix a rational \(1<u<3+2\sqrt2\). Given a fractional \(R\)-ideal \(V\)
and a rational \(s>0\), one can list every real generator \(h\) of \(V\)
whose conjugates lie in \([s/u,su]\), within the complexity of
Theorem~\ref{ref:decoding-theory:thm:hidden-window}. The list size is bounded in terms of
\(u\) alone.
\end{refDecodingTheorylemma}

\begin{proof}
For \(d\geq1\) take the Laurent polynomial module
\[
   M=\bigoplus_{j=-d}^d V^{-j} T^j,\qquad k=2d+1 .
\]
Evaluation at any generator of \(V\) maps \(M\) into \(R\).
Write \(z=T/s\), \(Y=z+z^{-1}\), \(W=u+u^{-1}-2\), and
\(C_j(Y)=T_j(2(Y-2)/W-1)\), where \(T_j\) is the Chebyshev polynomial
of the first kind. At each embedding declare the following Laurent
polynomials orthonormal:
\[
 C_0(Y),\ldots,C_d(Y),\qquad
 (z-z^{-1})C_0(Y),\ldots,(z-z^{-1})C_{d-1}(Y).
\]
Take the normalized trace of these local Hermitian metrics. On
\(1/u\leq z\leq u\) we have \(2\leq Y\leq2+W\) and \(|C_j(Y)|\leq1\).
The evaluation functional therefore has operator norm at most
\(U=(d+1+d(u-u^{-1})^2)^{1/2}\) at every embedding.

Let \(\operatorname{nd}\) denote covolume to the reciprocal of the
integer rank. In the ordinary Laurent monomial metric the coefficient
ideals of \(M\) contribute \(\prod_{j=-d}^d N(V)^{-j}=1\) to covolume,
because \(R\) has unit coefficient covolume. Changing \(T\) to \(T/s\)
also has determinant one. The leading coefficient of \(C_j\) is
\(c_j=(4/W)^j/2\) for \(j\geq1\), and \(c_0=1\).
Order the Laurent monomials by \(1,z,z^{-1},z^2,z^{-2},\ldots\).
The two basis elements at level \(j\geq1\) have leading columns
\((c_j,c_j)^{\mathsf T}\) and \((c_{j-1},-c_{j-1})^{\mathsf T}\).
The absolute determinant of the entire basis change is thus
\(2^{1-d}(4/W)^{d^2}\). Using its inverse to express lengths gives
\[
        \operatorname{nd}(M)=
           2^{(d-1)/k}(W/4)^{d^2/k}.
\]
Since \(W<4\), choose \(d=d(u)\) with \(U\operatorname{nd}(M)<1\).
The comparison is rational after taking the power \(2k\).

For completeness, let \(S\) be the first nonzero canonical filtration
term of \(M\). It is semistable, satisfies
\(\operatorname{nd}(S)\leq\operatorname{nd}(M)\), and is preserved by
the scalar isometry, hence is an \(R\)-module. If evaluation at a
qualifying \(h\) is nonzero on \(S\), its saturated kernel has a
rank-one quotient over \(R\). Semistability and multiplicativity of
covolume give this quotient normalized determinant at most
\(\operatorname{nd}(S)\) in the quotient metric. Its image is an
integral ideal in \((R,q_0)\). Its normalized determinant is at least
one, but at most \(U\operatorname{nd}(S)<1\), since the quotient map
to the image has local norm at most \(U\). This proves simultaneous
vanishing on \(S\) for every qualifying generator.

The quantum algorithm of \cite[Corollary~9.9]{ref:decoding-theory:galactic} computes the canonical filtration of
the rank-\(k\) dyadic module from its rational Gram and integral scalar
action. It returns a certified filtration or reports failure with
probability at most one half. Repeat on failure. For our fixed \(k\)
the expected quantum cost is \(\exp(O_u(\log^2(2n)))\poly(\ell)\),
where here \(\ell\) includes \(s,V\). The powers of \(V\), rational
Chebyshev basis change, normalized-trace Gram and scalar action are
computed by exact ideal arithmetic and linear algebra. All have
polynomial bit length for fixed \(d\). Pick a nonzero \(P\in S\) and
factor \(T^dP(T)\) over \(K\) in polynomial time. Test all its nonzero
linear roots for reality, the conjugate bounds and \(hR=V\).
There are at most \(2d\). The tests use exact algebraic comparisons.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ref:decoding-theory:thm:hidden-window}]
Let \(g=N(V)^{1/n}\). Any totally positive generator has geometric
mean \(g\). If its smallest and largest conjugates are \(m,M\) with
\(M/m\leq\kappa\), then \(s_* =\sqrt{mM}\) lies between
\(g/\sqrt\kappa\) and \(g\sqrt\kappa\).
Choose fixed rationals \(\sqrt\kappa<u<3+2\sqrt2\) and
\(1<t<u/\sqrt\kappa\). Compute a power of two \(g/2<s_0\leq g\) by
comparison of rational \(n\)-th powers. A constant number of rational
centers \(s=s_0t^j\) covers the indicated range within a factor \(t\),
including its two endpoints. For one center all the conjugates of \(h\)
therefore lie in \([s/u,su]\).

Apply the lemma at each center. For each retained \(h\), check the
condition number against \(\kappa\) and use the prescribed-generator
algorithm of Lenstra and Silverberg \cite[Theorem~1.3]{ref:decoding-theory:lenstra} on
\(I\) with prescribed value \(h/\alpha\). Its ideal compatibility
\((h/\alpha)R=I\bar I\) already holds. On success it returns a generator
\(a\) with \(a\bar a=h/\alpha\). If every trial fails, the required
basis does not exist. Otherwise \(q(ax)\geq m q_0(x)\) and
\(q(a)\leq M\). Thus every minimizing \(x\in R\) has
\(q_0(x)\leq\kappa\). Its coefficient \(\ell^1\) norm is at most
\(q_0(x)\), so enumerating sums of at most \(\lfloor\kappa\rfloor\)
signed monomials covers the whole shell. Minimize exactly, discard
duplicates and map back to the original basis.
\end{proof}

\begin{refDecodingTheorycorollary}\hypertarget{ref:decoding-theory:cor:hidden-window-index}{}\label{ref:decoding-theory:cor:hidden-window-index}
For fixed \(C>0\), the same expected quasipolynomial bound recognizes
and solves exact SVP on inputs admitting \(I=aJ\), where the unknown
fractional ideal \(J\) satisfies
\[
       [R:J\cap R],\ [J:J\cap R]\ \leq D=\exp(C\log^2(2n))
\]
and the weight \(\alpha a\bar a\) has condition number at most
\(\kappa\). The algorithm returns the complete minimum shell.
\end{refDecodingTheorycorollary}

\begin{proof}
Write \(J=UV^{-1}\) with \(U,V\) coprime integral ideals. Taking the
maximum of zero and each valuation of \(J\) gives \(T=J\cap R=U\).
Thus \([R:T]=N(U)\) and \([J:T]=N(V)\).
Enumerate integral ideals of norm at most \(D\). One can generate
the prime ideals in this range by scanning rational primes up to \(D\)
and factoring \(X^n+1\) over their residue fields, in time polynomial in
\(D,n\) even by deterministic finite-field factoring polynomial in the
characteristic. Form products in nondecreasing prime order with norm at
most \(D\). There are at most \(D^2\zeta_K(2)=O(D^2)\) ideals in the
list. Indeed, the unique prime above two has norm two. Every odd prime
ideal norm belongs to \(1+2n\Z\), and a given prime-power norm occurs
at most \(n\) times. Their contribution to \(\log\zeta_K(2)\) is
\(O(n\sum_{j\ge1}(1+2nj)^{-2})=O(1/n)\).
Try the \(O(D^4)\) ordered pairs from the list, retaining those with
\(U+V=R\). For each \(J=UV^{-1}\) apply basis recognition to
\(IJ^{-1}\) with the original weight \(\alpha\). On success it
supplies \(a\).

In the recovered coordinates let \(H=[R:T]\), and choose \(l\) with
\(\binom nl>H\). Two binary words of weight \(l\) coincide modulo \(T\),
giving a nonzero word in \(T\subseteq J\) of squared coefficient length
at most \(2l\). Consequently all minimizers have \(q_0(x)\leq E=2\kappa l\).
For all sufficiently large \(n\) we may take \(l=O_C(\log n)\).
In the finitely many smaller dimensions, \(H\in T\) gives the alternative
cap \(E=\kappa H^2\).

Enumerate \(J/T\) by Smith normal form. For each of its at most \(D\)
representatives \(c\), center the power-basis coefficients modulo
\(\Z\) to obtain \(b\in c+R\) of least coefficient length in that
translate, breaking half-integer ties consistently. If \(y\in c+T\)
has \(q_0(y)\leq E\), then \(q_0(b)\leq q_0(y)\), and \(w=y-b\)
belongs to \(R\) with \(q_0(w)\leq4E\).
Enumerate signed monomial sums of length at most \(\lfloor4E\rfloor\),
keep \(b+w\in c+T\), and minimize the original energy of the nonzero
vectors \(a(b+w)\). The membership test accounts for rounding in the
larger translate \(c+R\). This pays at most
\(D(2n+1)^{O(1+E)}\) trials and retains all ties.
\end{proof}

\begin{refDecodingTheorycorollary}\hypertarget{ref:decoding-theory:cor:hidden-window-outliers}{}\label{ref:decoding-theory:cor:hidden-window-outliers}
Fix rationals \(1\leq\kappa_0<17+12\sqrt2\) and \(A\geq1\).
There is an effectively computable rational \(\rho>0\) with the
following property. The same algorithms recognize and solve exact SVP
if in some coefficient chart the smallest conjugate of the weight
\(h\) is \(m>0\), its mean is at most \(Am\), and at most \(\rho n\)
of its conjugates exceed \(\kappa_0m\). This includes the unknown
fractional ideals of Corollary~\ref{ref:decoding-theory:cor:hidden-window-index}.
\end{refDecodingTheorycorollary}

\begin{proof}
Choose fixed rationals \(\sqrt{\kappa_0}<u<3+2\sqrt2\) and
\(1<t<u/\sqrt{\kappa_0}\), and keep the degree \(d\), the bound \(U\)
and the module of Lemma~\ref{ref:decoding-theory:lem:hidden-generator-window}. The scale
\(s_*=\sqrt{\kappa_0}m\) divided by the geometric mean \(g\) is between
\(\sqrt{\kappa_0}/A\) and \(\sqrt{\kappa_0}\), since \(m\leq g\leq Am\).
Use the rational grid in the theorem to reach a center \(s\) within a
factor \(t\) of \(s_*\). Write \(z_\sigma=\sigma(h)/s\).
At every embedding \(z_\sigma\geq1/u\), and the mean of the
\(z_\sigma\) is at most \(At\). At every nonexceptional embedding,
\(z_\sigma\leq u\) as well.

For \(z\geq1/u\), evaluation in the displayed Laurent basis has norm
at most \(C(1+z)^d\) for an effective fixed rational \(C\geq U\):
bound the negative powers by \(u^d\) and the nonnegative powers by
\((1+z)^d\), and sum the absolute coefficients of the basis elements.
If a fraction \(r>0\) of embeddings is exceptional, concavity of the
logarithm gives
\[
 \left(\prod_\sigma\|\mathrm{ev}_{h,\sigma}\|\right)^{1/n}
       \leq U(C/U)^r(1+At/r)^{dr}.
\]
The extra factor increases with \(r\) and tends to one as
\(r\downarrow0\). Choose \(\rho=1/j\) small enough that the right side
at \(\rho\), times \(\operatorname{nd}(M)\), is less than one.
This is an effective test by powering rational numbers.
For \(r=0\) use \(U\) directly.

The same vanishing argument applies with this geometric mean. On the
rank-one Hermitian quotient at each of the \(n/2\) complex places, the
map to the image scales lengths by at most the local evaluation norm.
It scales real area by at most its square. Multiplying these area
bounds and taking the \(n\)-th root gives precisely the geometric
mean over all \(n\) embeddings above. Thus each returned polynomial
still contains all the required roots. Filter the roots by the stated
mean and count conditions, using the actual \(m\), then perform the
same prescribed-generator test. In a free chart all shortest
coefficient words have \(q_0(x)\leq A\).

For \(T=J\cap R\) of index \(H\) in \(R\), choose \(l\) as before. On each support of
size \(l\), independent signs give expected energy \(l\) times the
diagonal Gram entry, which equals the mean of \(h\). Choose a word
on each support of at most that energy. Two coincide modulo
\(T\), and their nonzero difference has energy at most \(4lAm\) by
the triangle inequality. Thus every minimum has \(q_0(x)\leq4lA\).
The small-dimension fallback uses the word \(H\in T\) with energy
at most \(H^2Am\). Search every coset of \(J/T\) by the same centered
coefficient enumeration.
\end{proof}

\paragraph{Twelve previously frozen nonprincipal inputs.}
In degree 32 use the frozen nonprincipal module from the prime over
193, with saved power-basis model \(B\).
For eleven of the twelve metrics, this model has both commensurability
indices equal to 193 and squared-metric condition number below 32.
For seed six the model \((1+\zeta_{64}^5+\zeta_{64}^{14})B\) has
indices \(1{,}531{,}841\) and 193. In its coordinates all eigenvalues
are strictly between \(5/2\) and 80. Thus
Corollary~\ref{ref:decoding-theory:cor:hidden-window-index} covers all twelve inputs.
The classical check compares the input Gram with two rational
multiples of the coefficient Gram and computes the indices by Smith
normal form. It uses the saved coordinate models as certificates of
the hypotheses. This is a retrospective verification of coverage.
Timing the quantum basis recovery would require a separate experiment.

\paragraph{A quartic check.}
In \(\Z[\zeta_8]\) take \(I=R\), \(\alpha=2+\sqrt2\), \(s=3/2\),
and \(u=3\). Here \(d=5\) suffices. The real generators of
\(V=(2+\sqrt2)R\) in \([1/2,9/2]\) are exactly \(2\pm\sqrt2\).
Indeed \(a+b\sqrt2\) must have norm two in the real field, and
the window gives \(1\leq a\leq4\), \(|b|<2\). Both candidates
give physical bases, since their quotient is \((\sqrt2-1)^2\) in
one orientation. Direct enumeration gives squared minimum two with
24 ties. The accompanying \texttt{hidden\_window.py} also verifies
the basis-change determinant by rational elimination for 63 parameter
choices.

\paragraph{A family with minimum above twice the determinant scale.}
Here the input can have a dense coefficient Gram.
For \(m=n/2\), take Rudin--Shapiro signs \(\epsilon_0,\ldots,
\epsilon_{m-1}\). Their polynomial has supremum at most \(\sqrt{2m}\)
on the unit circle: start with \(P=Q=1\) and at length \(l\) replace
the pair by \((P+Z^lQ,P-Z^lQ)\); the sum of squared absolute values
doubles. Assign the target weights \((17+15\epsilon_j)/2\) to the
embeddings \(\zeta_{2n}\mapsto e^{(2j+1)\pi i/n}\) and their complex
conjugates. Their mean is \(17/2+O(n^{-1/2})\), and the proportions at
1 and 16 both tend to \(1/2\). Every nonconstant inverse Fourier
coefficient is \(O(n^{-1/2})\), by the same polynomial bound on the
two conjugate halves.

Round the real power-basis coefficients of these weights to multiples of
\(n^{-3}\), preserving the exact relations \(b_{n-i}=-b_i\) for
\(1\leq i<n\). Each embedding changes by \(O(n^{-2})\). This gives
a totally positive \(h\in K^+\) on \(R\), with condition number
tending to 16. Before scaling, all diagonal Gram entries equal
\(b_0=17/2+o(1)\) and every off-diagonal entry is \(O(n^{-1/2})\).
For large \(n\) any minimizer has \(q_0(x)\leq9\) by comparison with
one monomial. On that finite-energy range
\(q(x)=b_0q_0(x)+O(n^{-1/2}\|x\|_1^2)\), so only signed monomials
can minimize. The geometric mean of the eigenvalues tends to 4.
After clearing denominators the integral Grams therefore satisfy
\(\mu/(\det G)^{1/n}\to17/8\). The recognition theorem applies after
every integral change of basis.

For an example with growing condition number, add \(n/8\) to the two
weights at one conjugate pair before rounding. This adds \(1/4\) to
the mean and multiplies the geometric mean by \(1+o(1)\). Before the
rounding error the addition is positive semidefinite. Every minimum
still has \(q_0(x)\leq9\) for sufficiently large \(n\). In this range
any nonmonomial cost in the first family is at least \(17-o(1)\),
and rounding changes costs by \(O(n^{-2})\). Thus the monomial shell
persists and \(\mu/(\det G)^{1/n}\to35/16\). The displayed chart now
has condition number \(\Theta(n)\). It satisfies
Corollary~\ref{ref:decoding-theory:cor:hidden-window-outliers} with \(\kappa_0=17\),
\(A=10\), and two exceptional embeddings. In these parameters one
may take \(\rho=1/512\). Indeed, with \(u=5\), \(t=11/10\), and
\(d=64\), we have \(U<40\) and
\(U\operatorname{nd}(M)<60(4/5)^{31}\). For \(z\geq1/5\) the
Chebyshev argument has absolute value at most \(6(1+z)\). The
recurrence gives \(|T_j(x)|\leq(1+2|x|)^j\), and
\(|z-z^{-1}|\leq5(1+z)\). We may therefore take
\(C=2^{260}>\sqrt{129}\,13^{64}\). The two exceptional-place factors
are at most \(2^{260/512}<2\) and \(5633^{1/8}<4\), and
\(480(4/5)^{31}<1\).

For the canonical native ideal \(P=(p,\zeta_{2n}-\omega)\) and any
\(a\in K^\times\), put \(T'=P\cap aR\).
Proposition~\ref{ref:decoding-theory:prop:native-principal-index} applied to \(aR\) gives
\[
 [P:T'][aR:T']\ \geq\ \min(p,e^{0.210291n}/p)=\exp(\Omega(n))
 \qquad (p\asymp2^{n/4}).
\]
For \(J=a^{-1}P\), the two indices on the left are precisely those in
Corollary~\ref{ref:decoding-theory:cor:hidden-window-index}. Their product exceeds \(D^2\)
for all sufficiently large \(n\).

\section{Putting a split-prime shortest vector in a unimodular lattice}
\hypertarget{ref:decoding-theory:sec:unimodular-lift}{}\label{ref:decoding-theory:sec:unimodular-lift}

Let \(n\ge2\) be a power of two, \(R=\Z[\zeta_{2n}]\), and
\(P=(p,\zeta_{2n}-\omega)\), where \(p\) is prime and \(\omega\) has
order \(2n\) modulo \(p\). The squared norm is the sum of the squares
of the power-basis coefficients. We give a reduction to integral
unimodular lattices. Both the ring rank of the output and the level of
its theta series are bounded independently of \(p\).

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:prime-unimodular-lift}{}\label{ref:decoding-theory:thm:prime-unimodular-lift}
Put \(b=\lfloor p^{1/n}\rfloor\), \(B=nb^2\), and
\(K=B\lceil p^{2/n}\rceil\). In time polynomial in \(n,K,\log p\)
one can construct a positive integral unimodular lattice \(\Lambda\)
of ring rank two over \(\Z[\zeta_{2N}]\), with \(N=O(nK^2)\). In
specified coordinates its vectors through squared length \(B\) are
exactly those of an orthogonal sum of \(2N/n\) copies of \(P\) through
the same bound. In particular their minima coincide, and every shortest
output vector gives a shortest input vector by reading one block.

The construction is deterministic and polynomial in the written input
for every fixed \(C\) throughout \(p\le n^{Cn}\). For
\(2^{n/4}\le p<2^{1+n/4}\) it has \(N=O(n^3)\). The scalar theta
series \(\sum_{v\in\Lambda} e^{2\pi i\tau\|v\|^2}\) has level
dividing four and weight \(N\).
\end{refDecodingTheorytheorem}

\begin{proof}
The \((b+1)^n>p\) coefficient words with digits in \([0,b]\) give two
equal evaluations at \(\omega\). Their difference proves
\(\mu(P)\le B\). The Euclidean dual is \(P^\#=\bar P^{-1}\).
For nonzero \(z\in P^\#\), the inclusion \(zR\subseteq P^\#\)
implies \(|\N(z)|\ge1/p\). The arithmetic--geometric mean applied to
\(|\sigma z|^2\) gives \(\|z\|^2\ge p^{-2/n}\).

The finite group \(D=P^\#/P\) has order \(p^2\) and a perfect
bilinear pairing induced by the inner product modulo \(\Z\).
It is the direct sum of the two lines \(D_+=R/P\) and
\(D_-=(P\bar P^{-1})/P\). Indeed \(R\cap P\bar P^{-1}=P\), as
seen at the two distinct primes \(P,\bar P\). Each numerator is
integral for the coefficient pairing: the second ideal multiplied by
its complex conjugate is \(R\). Both lines pair to zero with themselves
and pair perfectly with each other. Multiplication by \(\zeta_{2n}\)
preserves both.

Choose a power of two \(t\) and a set \(S\subset\Z/t\Z\) as follows.
We need \(K+1\) elements whose ordered differences between distinct
elements occur at most once. Choose an odd prime \(l>K\) with
\(l=O(K+1)\), by trial division and Bertrand's postulate, and take
\[
      S=\{2lj+(j^2\bmod l):0\le j\le K\},\qquad t>2\max S
\]
with \(t\) the least such power of two. This is the Sidon set of
Erd\H{o}s and Tur\'an \cite{ref:decoding-theory:erdosturan}. Equality of positive
differences determines the difference of the indices from the high
digits, because the low-digit differences are strictly between
\(-l\) and \(l\). Reducing modulo \(l\) then determines the sum of
the indices modulo \(l\). Since two is invertible, the two indices
are determined individually. The choice of \(t\) preserves signed
differences modulo \(t\), and \(t=O(K^2)\).

Put \(N=nt\), \(Y=\zeta_{2N}\), and embed \(R\) by
\(\zeta_{2n}=Y^t\). In the extended power basis the blocks
\(Y^jR\), \(0\le j<t\), are orthogonal. Let \(L=P\Z[Y]\).
Its dual consists of the corresponding \(P^\#\) blocks.
The discriminant group \(L^\#/L\) splits into \(E_+\oplus E_-\)
with \(E_\pm=D_\pm^t\). The shift \(Y\) cycles the blocks and
applies the original root action on wrapping. Thus any power of \(Y\)
preserves support size and sends each nonzero block to a nonzero block.
Write \(a=\sum_{j\in S}Y^j\), whose adjoint is
\(a^*=\sum_{j\in S}Y^{-j}\).

For either sign, applying \(a\) to a word occupying \(s\) blocks,
\(1\le s\le K\), leaves at least \(s(K+2-s)>K\) nonzero blocks.
Indeed the \(s\) translates of \(S\) each meet any other one in at
most one position. Each translate has at least \(K+2-s\) positions
where its contribution is the only one. The same argument works for
\(a^*\) with \(-S\). This reasoning only uses addition and
invertibility of the block shift.

Define \(\Lambda\) as the inverse image in \((L^\#)^2\) of the
following subgroup of \((L^\#/L)^2\):
\[
       \big\{(u-a^*v,\;au+v): u\in E_+,\ v\in E_-\big\}.
\]
The plus and minus parameters can be read off the first and second
word, respectively. The subgroup therefore has order
\(|E_+||E_-|=|L^\#/L|\). Its pairing is identically zero: the only
possible terms pair opposite signs, and
\(\langle au,v\rangle=\langle u,a^*v\rangle\) cancels each one.
It follows by the index formula that \(\Lambda\) is integral of
covolume one. It contains \(L^2\), is stable under \(Y\), and has
field rank two. All the data can be written by rational basis
arithmetic. For example lift bases for \(D_+,D_-\) from their two
numerator ideals, shift them through the blocks, add the resulting
graph generators to a basis of \(L^2\), and take Hermite normal form.
The Gram matrix and action matrix then have polynomial bit length
in the claimed parameters.

At energy at most \(B\), a vector in \((L^\#)^2\) occupies at most
\(B p^{2/n}\le K\) original blocks. If its residue has \(u\ne0\),
the second word has plus projection \(au\) occupying more than \(K\)
blocks. If \(v\ne0\), the first word has minus projection \(-a^*v\)
with the same property. Thus every such vector of \(\Lambda\) belongs
to \(L^2\). Conversely every vector of \(L^2\) lies in \(\Lambda\).
At the first positive energy exactly one original block can be
nonzero, which proves recovery including ties. The theta assertion
uses the usual theta transformation theorem: for the even Gram
\(2G\) of an integral unimodular Gram \(G\),
\(4(2G)^{-1}=2G^{-1}\) is even integral \cite{ref:decoding-theory:weiltheta}.
\end{proof}

This identifies a specific remaining calculation. An algorithm obtaining
the first occupied positive coefficient of the output theta series would
give the input minimum. The level and weight bound the dimension of
the modular-form space. They do not specify the coordinates of this
particular theta series in that space. The construction supplies a Gram
matrix and a scalar action, with no minimum or initial coefficients as
advice.

In the example of degree eight at \(p=17\), \(\omega=3\), the
construction takes \(B=8\), \(K=24\) and \(t=4096\). Exact native
enumeration gives 32 words at squared minimum three. Hence the lift
has 262,144 shortest vectors in integer dimension 65,536. The replay
checks the support and adjoint calculations at that dimension. Its
independent dense Gram and isometry check uses dimension 64.

\subsection{An even unimodular lift for an arbitrary integral input}
\hypertarget{ref:decoding-theory:sec:general-unimodular-lift}{}\label{ref:decoding-theory:sec:general-unimodular-lift}

Let \(L\) be a positive definite integral lattice with a specified isometric
action of \(R=\Z[\zeta_{2n}]\), of field rank \(r\), with \(n\) a power of
two. Its Euclidean dual \(L^\#\) carries the same scalar action.
Write \(\mu\) for squared minimum.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:general-unimodular-lift}{}\label{ref:decoding-theory:thm:general-unimodular-lift}
Given the Gram matrix, scalar action, and an integer
\(K\ge\mu(L)/\mu(L^\#)\), one can construct an even unimodular lattice
\(\Lambda\) of ring rank \(16r\) over \(\Z[\zeta_{2nt}]\), where \(t\) is a
power of two of size \(O(K^2)\). Its squared minimum is \(2\mu(L)\).
In specified coordinates every shortest vector has one nonzero block
\(x\otimes e\), where \(x\) is shortest in \(L\) and \(e\) is one of the
240 roots of \(E_8\). Every such choice in every block occurs.
In particular the usual theta series
\(\sum_{z\in\Lambda}\exp(\pi i\tau\langle z,z\rangle)\) has level one,
weight \(8rnt\), and first positive exponent \(\mu(L)\).

The construction takes expected classical bit time polynomial in \(K\)
and the input length. It takes deterministic polynomial time with a
verified factorization of the odd part of the exponent of \(L^\#/L\),
or with a four-square representation specified below. A quantum factoring algorithm
can also supply a factorization, verifiable by multiplication and primality
testing.
\end{refDecodingTheorytheorem}

\begin{proof}
Put \(D=L^\#/L\) and let \(d\) be its exponent, computed by Smith normal
form (take \(d=1\) for the trivial group). Put \(E=E_8\), with
\(q_E(e)=\langle e,e\rangle/2\), and \(B=L\otimes_{\Z}E\) with the tensor
product pairing. The lattice \(B\) is even, \(B^\#=L^\#\otimes E\), and
\(B^\#/B=D\otimes E\), with the root acting on the first factor.
By Kitaoka's theorem on tensor factors of rank at most 43, the first
shell of each tensor product consists precisely of products of shortest
factors \cite{ref:decoding-theory:kit}. Scaling the rational form on \(L^\#\) to an integral
one allows the same theorem there. Thus
\(\mu(B)=2\mu(L)\) and \(\mu(B^\#)=2\mu(L^\#)\).

We construct a basis of \(E/dE\) in four hyperbolic pairs for the
\emph{half-norm} \(q_E\). Over an odd modulus \(m\mid d\) with \(d/m\)
a power of two, use ordinary Euclidean coordinates on \(E\). Its
half-integral model becomes the standard dot product modulo \(m\), since
two is invertible. For \(m>1\), choose an integral quaternion of norm
\(m-1\). Its matrix \(C\) of left multiplication satisfies
\(C^{\mathsf T}C=-I_4\bmod m\). The columns of
\[
   \binom{I_4}{C},\qquad \tfrac12\binom{I_4}{-C}
\]
form two totally isotropic bases with identity cross pairing. A
four-square representation of \(m-1\) is obtainable in unconditional
expected polynomial bit time \cite{ref:decoding-theory:pollackfour}. Alternatively, for
each supplied prime power \(p^a\Vert m\), compute
\(u^2+v^2=-1\bmod p\) by the deterministic finite-field algorithm
\cite[Theorem 6.1]{ref:decoding-theory:woestijne}. Some coordinate is nonzero modulo \(p\),
so its derivative is a unit and successive correction lifts the
solution modulo \(p^a\). Combine the pairs by the Chinese remainder
theorem and use the quaternion \((u,v,0,0)\) modulo \(m\). All operations
in this alternative have deterministic polynomial bit cost.

For \(2^a\Vert d\), \(a\ge1\), use the simple-root matrix with diagonal
two and entries \(-1\) along the chain \(0,1,\ldots,6\) and the edge
\(\{2,7\}\). In this basis the four mod-two pairs are given by their
bit masks, with bit \(i\) giving the coefficient of root \(i\),
\[
        (5,9),\quad(18,19),\quad(33,52),\quad(85,253).
\]
Substitution in \(q_E(x)=\sum x_i^2-\sum_{\{i,j\}\ {\rm edge}}x_ix_j\)
verifies zero half-norms and the hyperbolic pairings. Suppose the basis
matrix \(X\) is correct modulo \(2^j\), with desired bilinear Gram
\(H\). Replace it by \(X(I+2^jM)\). Writing \(N=HM\bmod2\), the bit
at place \(j\) in column \(i\)'s half-norm changes by \(N_{ii}\), and
in the pairing of distinct columns \(i,k\) by \(N_{ik}+N_{ki}\).
These identities follow by expansion, since \(2j\ge j+1\).
The diagonal and upper triangle of \(N\) cancel all errors with its
strict lower triangle zero. As \(H\) is invertible modulo two, this
lifts to precision \(j+1\). Combine the two bases by the Chinese
remainder theorem, ordering their columns in corresponding pairs.

The resulting halves \(D_+,D_-\) of \(D\otimes E\) are copies of \(D^4\)
preserved by the scalar, and each has zero discriminant quadratic form.
Indeed for a combination \(\sum_i z_i\otimes e_i\), with \(z_i\in L^\#\),
the half-norm has diagonal terms
\(\langle z_i,z_i\rangle q_E(e_i)\) and off-diagonal terms
\(\langle z_i,z_j\rangle\langle e_i,e_j\rangle\) for \(i<j\).
All input pairings have denominators dividing \(d\). Within one half all
the displayed \(E\)-coefficients vanish modulo \(d\). The two halves
pair perfectly with each other by unimodularity of \(E\) and perfectness
of the discriminant pairing of \(L\).

Use \(t\), the Sidon shifts \(S\), and \(a=\sum_{j\in S}Y^j\) from
Theorem~\ref{ref:decoding-theory:thm:prime-unimodular-lift} for this integer \(K\).
On \(B^t\) the isometry \(Y\) cycles the blocks and applies
\(\zeta_{2n}\) on wrapping. Since \(Y^t=\zeta_{2n}\), it defines
the claimed extended scalar action.
In two copies of \((B^\#)^t\) take the inverse image of
\[
  \{(u-a^*v,\;au+v): u\in D_+^t,\ v\in D_-^t\}.
\]
The parameters are recovered from the first plus and second minus
projection. Hence the subgroup has order \(|B^\#/B|^t\), the square
root of the order of the ambient discriminant group. Its half-norm is
zero modulo one because the cross terms sum to
\(-\langle u,a^*v\rangle+\langle au,v\rangle=0\).
The index formula therefore gives an even unimodular overlattice
of \((B^t)^2\), stable under \(Y\). The latter lattice has field rank
\(16r\), which finite index preserves. Given integer lifts of the
modular \(E\)-bases, one obtains graph generators from a basis of
\(L^\#\); Hermite normal form then gives the output basis and scalar
matrix. The block count is polynomial in \(K\), and all intermediate
integer linear algebra has polynomial bit cost in the asserted
parameters.

Every vector through \(2\mu(L)\) occupies at most \(K\) nonzero physical
blocks because each costs at least \(2\mu(L^\#)\). A nonzero glue
parameter with support at most \(K\) forces more than \(K\) nonzero
blocks on the other side by the Sidon support bound of
Theorem~\ref{ref:decoding-theory:thm:prime-unimodular-lift}, applied to the corresponding
projection. Thus this entire shell lies in \((B^t)^2\), and its shortest
vectors have exactly one occupied block and the tensor description
above. To recover \(x\), test the fixed list of roots in a basis of \(E\)
and divide the tensor along a matching primitive root, using B\'ezout
on its coordinates. The level and weight now follow from the theta
transformation law for positive even unimodular lattices
\cite{ref:decoding-theory:weiltheta}.
\end{proof}

The finite replay \texttt{experiments/unimodular\_hyperbolic.py} tests 15
moduli including \(64\), \(45\), and \(2^{16}\cdot1009\). It checks the
entire integral Gram matrix, determinant coprimality, and all 256 Boolean
half-norm identities per modulus. For \(K=2\) it also checks the two signed
shifts on all 12,560 words of support one or two over \(\Z/6\Z\) in length
32. The least output supports are respectively three and four.

\subsection{An equivalent problem for bounded numerical minima}
\hypertarget{ref:decoding-theory:sec:unimodular-cap}{}\label{ref:decoding-theory:sec:unimodular-cap}

For this statement the input is an integral positive Gram matrix with
its isometric dyadic root action, of fixed ring rank \(r\). The module
may be nonfree. Write \(S\) for the input bit length and \(\mu\) for
the squared minimum, in the supplied integral normalization. Common
integer content can be removed before applying the result.

\begin{refDecodingTheorycorollary}\hypertarget{ref:decoding-theory:cor:unimodular-cap}{}\label{ref:decoding-theory:cor:unimodular-cap}
Exact shortest-vector search on these inputs with
\(\mu\le\exp((\log(2S))^{O(1)})\) reduces in expected zero-error
quantum quasipolynomial time to exact shortest-vector search on even
unimodular dyadic lattices of fixed ring rank. The converse inclusion
holds with \(\mu\) bounded by the integer dimension. Consequently a
quasipolynomial quantum algorithm for either class yields one for the other.
\end{refDecodingTheorycorollary}

\begin{proof}
For a module of integer dimension \(d\), Theorem~B(b) of
\cite{ref:decoding-theory:galactic} supplies a nonzero lattice vector of length at most
\(F_d\lambda_1\), with \(F_d=(d+7)^2\) a convenient upper bound on
its approximation factor. Use it on the original lattice to obtain an
incumbent of squared length \(B\le F_d^2\mu\). At each stage apply it
to the current Euclidean dual to obtain \(w\).
If \(\|w\|^2<1/B\), every vector of squared length at most \(B\)
has zero pairing with \(w\) by integrality and Cauchy--Schwarz.
The same holds for all its root translates. Intersect the lattice
with the orthogonal complement of their rational span by exact linear
algebra. This preserves the entire shell through \(B\) and lowers
the ring rank. The incumbent survives, so the lattice stays nonzero.
There are at most \(r-1\) such restrictions.

On stopping we have \(\mu(L^\#)\ge1/(BF_d^2)\) and
\(\mu(L)\le B\) on the remaining lattice, where the original
dimension may be kept in \(F_d\). Apply
Theorem~\ref{ref:decoding-theory:thm:general-unimodular-lift} with
\(K=\lceil B^2 F_d^2\rceil\).
Its output size is polynomial in \(K\) and in the written data,
hence quasipolynomial in \(S\). Orthogonal restrictions, the
dual lattices and root actions use rational linear algebra at fixed
ring rank. The approximation bounds control the bit lengths of the
vectors in integer coordinates through the eigenvalue bounds on the
given rational Grams. The approximation routine reports flagged
failures; repeating it gives the stated zero-error expected bound.
In the reverse direction, a lattice of covolume one in dimension
\(d\) has squared minimum at most \(d\) by Minkowski's theorem for
a cube in orthonormal coordinates.
\end{proof}

For an integral ideal \(I\subset R\) in the coefficient norm one
can skip all dual pruning. Put \(c=\N(I)^{1/n}\). Collision of
digits in \([0,\lfloor c\rfloor]\) gives \(\mu(I)\le n\lfloor c\rfloor^2\),
and the norm argument for \(\bar I^{-1}\) gives
\(\mu(I^\#)\ge c^{-2}\). Thus every such ideal with
\(\N(I)\le n^{Cn}\), for fixed \(C\), has a polynomial-size reduction
regardless of its ideal class, prime factors or an available
factorization. For completely split prime ideals the preceding rank-two
construction gives a deterministic reduction directly.

The bound on the numerical minimum leaves a genuine restriction on
the reduction. The primitive integral Gram with two scalar blocks
\(2^n I_n,(2^n+1)I_n\) has polynomial bit length and squared
minimum \(2^n\). Its shortest vectors are immediate in the displayed
coordinates, but the quantitative bound used here is exponential on
this presentation.

\subsection{Three digits suffice for hardness in the coupled strings}
\hypertarget{ref:decoding-theory:sec:sparse-multiplier}{}\label{ref:decoding-theory:sec:sparse-multiplier}

The triangular grid also gives a sparse multiplier for the two strings in
Theorem~\ref{ref:decoding-theory:thm:two-strings}. In each of its three modulus families,
decision-CVP is NP-complete even when the unit multiplier has the form
\[
                         A=1+b^2+b^{2h}.
\]
We allow signed rational targets here. On these same graphs the word
with one input bit and its three output bits has squared length four.
Enumerating the integer vectors through that bound solves ordinary SVP
in polynomial time, even for a variable base when the three positions
are available.

\begin{proof}
Use a nonempty triangular grid mask \(S\subset[0,s]^2\) as above.
Put \(V=\{(0,0),(1,0),(0,1)\}\). Two distinct translates of \(V\)
by marked sites overlap exactly when those sites are neighbors.
Take \(n\) to be the least power of two at least \(64(s+1)^2\)
and set \(m=n/2\). For \(q=2^n\) take \(h=4(s+1)\) so that the
expanded grid \([0,s+1]^2\) embeds by \(t(i,j)=i+hj\) in
\([0,m)\). The multiplier is odd.

For either odd modulus, choose \(2\le h<m\) so that \(A\) is a
unit modulo \(q\) and \(t(i,j)\bmod m\) is injective on the same
expanded grid. These are polynomial-time tests. A collision requires
\(u+hv=0\bmod m\), with \(|u|,|v|\le s+1\) and \(v\ne0\).
Negate the relation if necessary so \(1\le v\le s+1\).
For fixed \(v\) put \(c=\gcd(v,m)\). Only multiples of \(c\)
can occur as \(u\), and each rules out \(c\) slopes. Thus this
\(v\) forbids at most \(2(s+1)+c\le3(s+1)\) choices. Summing
gives at most \(3(s+1)^2\) bad slopes. Every prime dividing
\(q\) gives \(b\) order \(2n\), as in Theorem~\ref{ref:decoding-theory:thm:two-strings};
thus \(b^2\) has order \(n\), and each prime rules out at most one
choice with \(A=0\) modulo that prime. There are fewer than \(n/4\)
such primes, since each is at least \(2n+1\) and \(q\le3^n\).
At least one permissible \(h\) remains. Use the first one so that
the lattice depends only on the box size.

Write \(t(z)=a(z)m+j(z)\) with \(0\le j(z)<m\), and put
\(\sigma(z)=(-1)^{a(z)}\). In the nonwrapping case all signs
are positive. For \(z\in S\) take input target
\(\sigma(z)(1/2+\epsilon)\) at digit \(2j(z)\), where
\(\epsilon=1/(16|S|)\). For \(z\in S+V\) take output target
\(\sigma(z)/2\) at digit \(2j(z)\). Set every other target digit
to zero.

Let \(C_0\) be the squared distance of the zero word. Relative to this
incumbent only a selected input bit can save anything, at most
\(2\epsilon\) per site. A nonzero digit at an unmarked position or a
digit outside \(\{0,\sigma(z)\}\) at a marked position costs at
least one extra unit there. Thus every optimum uses only the
indicated signed bits, since the total possible saving is at most
\(1/8\).

Each selected input bit has three translates under multiplication by
\(A\). At an output site \(z\), each contribution has sign
\(\sigma(z)\): for an odd modulus, crossing a period uses
\(b^{2m}=-1\bmod q\). The grid embedding is injective, so no
other sites are identified. Subtract the allowed output from the
translated input. Its evaluation in radix \(b^2\) now has
coefficients of absolute value at most three, including after a
collision. For the odd moduli its absolute value is at most
\(3(b^n-1)/(b^2-1)<q\). For \(q=2^n\) the same estimate gives
\(2^n-1<q\). Hence the congruence makes this integer zero.
Reduction successively modulo \(b^2\) forces every coefficient to
vanish, since \(b^2\ge4\). Thus at most one selected bit covers
each output site, which is precisely independence of the selected
set \(U\). Conversely every independent set gives a feasible output.
Its squared cost is \(C_0-2\epsilon|U|\). Comparing with
\(C_0-2\epsilon k\) decides whether \(\alpha(S)\ge k\).
All dimensions and bit lengths are polynomial.
\end{proof}

An exhaustive check of the 63 nonempty masks of a two-by-three grid
found the predicted optimum for every mask in all three modulus
families. The tests included sites with negative sign after wrapping
and sites receiving three contributions. On a separate 32-coordinate
example, direct enumeration of signed integer vectors gave squared
distance \(897/512\) and two closest points in each modulus family.

\section{Two power gadgets with a scalar multiplier}\hypertarget{ref:decoding-theory:sec:digit-pair}{}\label{ref:decoding-theory:sec:digit-pair}

For \(m\ge2\), write \(x(m)=\sum_{i=0}^{n-1}x_i m^i\).
Given \(q\mid m^n+1\), a multiplier \(A\) and a residue \(s\), consider
the integer pairs \((x,y)\) satisfying \(y(m)-A x(m)\equiv s\pmod q\).
The squared distance to a rational target \((t_x,t_y)\) is the sum of
the ordinary squared distances in the two streams.

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:digit-pair-slope}{}\label{ref:decoding-theory:prop:digit-pair-slope}
Suppose \(n\ge2\), \(q\ge2\), and put \(h=(m^n+1)/q\).
For each \(0\le j<n\), consider all coprime integers \(u,v\) with
\(v\equiv A m^j u\pmod q\). Let \(H\) be the smallest \(|u|+|v|\)
over these choices. Exact CVP, and ordinary SVP when \(s=0\), take
\(O(hn(1+H)^3)\poly(\beta)\) bit operations. The algorithm finds
the pair and rotation from the input. In particular the bound is
quasipolynomial in the input length \(\beta\) whenever
\(\log h+\log(1+H)\le(\log\beta)^{O(1)}\).
\end{refDecodingTheoryproposition}

\begin{proof}
Let \(Je_i=e_{i+1}\) for \(i<n-1\), \(Je_{n-1}=-e_0\), and
\(B=mI-J\). Substituting \(x_{\rm old}=J^j x\) replaces \(A\)
by \(A m^j\) and the first target by \(J^{-j}t_x\).
After this rotation, \(u\) is a unit modulo \(q\), since any prime
dividing both \(u\) and \(q\) would divide \(v\). Evaluation identifies
\(\Z^n/B\Z^n\) with \(\Z/(m^n+1)\Z\), by setting \(X=m\) in the
presentation \(\Z[X]/(X^n+1,m-X)\). The required pairs therefore
satisfy exactly one of the equations
\[
           uy-vx=(us+\ell q)e_0+Bz,\qquad
           0\le\ell<h,\quad z\in\Z^n .
\]
Each of the moves \(\pm Be_i\) in either stream preserves the original
congruence. Comparing a closest point with both moves gives
\(\|B^{\mathsf T}(x-t_x)\|_\infty\le(m^2+1)/2\), and likewise for
\(y\). Both \(B^{-1}\) and \(B^{-\mathsf T}\) have maximum absolute
row sum at most \(1/(m-1)\), by the geometric series in \(J/m\).
In its equation each closest point consequently satisfies
\[
 \left\|z-B^{-1}\big(ut_y-vt_x-(us+\ell q)e_0\big)\right\|_\infty
 \le \frac{(m^2+1)H}{2(m-1)^2}\le\frac52 H .
\]
For two adjacent carry values the right hand side of the site
equation \(uy_i-vx_i=c_i\) is fixed, with the signed wrap at site
zero. Bezout gives one integer solution. The others differ by
multiples of \((u,v)\) in \((x_i,y_i)\) coordinates, so one rational
rounding gives the least squared error. Each carry interval contains
at most \(5H+1\) integers. Fix the closing carry, then minimize
over each pair of successive carry intervals in order, recording
predecessors for a witness. This takes \(O(n(1+H)^3)\) transitions
per equation. The centers, local costs and comparisons have
polynomial bit length by rational arithmetic in the displayed formulas.
For SVP use
a nonzero flag and compare with the elementary candidates \(\pm Be_i\)
in either stream. Only these candidates can lose the single-move
inequality through comparison with zero. When a local line contains
zero, retain its cheapest nonzero point as a separate choice.
Finally, by doubling a height limit and testing the integer pairs in
each box, all \(n\) rotation tests take \(O(n(1+H)^2)\) trials.
\end{proof}

For example, let \(m=3\), let \(n\ge4\) be a power of two, and take
\(q=(3^n+1)/2\) and \(A=(q+5)/2\). Here \(q\) is odd and
\(q\equiv1\pmod5\), so \(A\) is a unit. The pair \((2,5)\)
gives \(H\le7\) and \(h=2\), hence polynomial time even though
\(q\) and the least positive residue of \(A\) grow exponentially.
For each rotation a primitive
pair of height at most \(H\) determines at most one \(A\bmod q\).
Thus at most \(O(nH^2)\) residues have such a description.

\section{Shortest vectors when the modulus shares factors with the base}
\hypertarget{ref:decoding-theory:sec:digit-filtration}{}\label{ref:decoding-theory:sec:digit-filtration}

Let \(b,q\ge2\), \(n,r\ge1\), and let \(A\) be any \(r\)-by-\(r\)
integer matrix. For a symbol \(z=(x,e)\in\Z^{2r}\) set
\(\phi(z)=e-Ax\) and \(D_s=\{z:\phi(z)\equiv0\pmod s\}\).
The word lattice \(\Lambda\) consists of the strings \((z_0,\ldots,z_{n-1})\)
satisfying \(\sum_{i<n}b^i\phi(z_i)\equiv0\pmod q\), with squared
norm \(\sum_i\|z_i\|^2\). Write \(\lambda_1\) for Euclidean length.
Define
\[
 q_i=\frac{q}{\gcd(q,b^i)},\qquad d_i=\gcd(q_i,b),\qquad
 g=d_{n-1},\qquad c=q_n=\frac{q_{n-1}}{g}.
\]
The recursion \(q_{i+1}=q_i/d_i\) computes these quantities by gcds.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:digit-filtration}{}\label{ref:decoding-theory:thm:digit-filtration}
Put \(\lambda=\lambda_1(D_g)\) and \(R=\lambda_1(D_{gc})\). Then
\[
           \lambda\le\lambda_1(\Lambda)\le R\le c\lambda.
\]
If \(q\mid b^n\), equality holds throughout, and every shortest word
has exactly one nonzero symbol. For general \(q\) a shortest word can
be found deterministically in
\[
         (2n(2+c))^{O(r(1+c^2))}\poly(\beta)
\]
bit operations for explicit input length \(\beta\), including the word
length. This is polynomial for bounded \(r,c\), and quasipolynomial
if both \(r\) and \(c\) are polylogarithmic in \(\beta\).
\end{refDecodingTheorytheorem}

\begin{proof}
If \(i\) is the first nonzero site of a feasible word, cancellation of
\(b^i\) gives \(\phi(z_i)+b\sum_{j>i}b^{j-i-1}\phi(z_j)\equiv0\pmod{q_i}\).
Thus \(z_i\in D_{d_i}\subseteq D_g\), since \(q_{n-1}\mid q_i\) implies
\(g\mid d_i\). This proves the lower bound. A word supported at the
last site is feasible precisely when that symbol lies in \(D_{q_{n-1}}=D_{gc}\).
Also \(cD_g\subseteq D_{gc}\), proving both upper bounds. If \(c=1\),
the first nonzero symbol alone already costs at least the attained
squared minimum \(\lambda^2\), so all its companions must vanish.
For \(n=1\) the word lattice itself is \(D_q\).

For the algorithm, compute \(\lambda\) and a last-site incumbent of
length \(R\) by exact SVP in dimension \(2r\). A basis for \(D_s\) is
given by the columns of \(\left(\begin{smallmatrix}I&0\\A&sI\end{smallmatrix}\right)\).
At a prefix ending just before site \(i\), store a residual
\(t_i\bmod q_i\) so the remaining condition reads
\(\sum_{j\ge i}b^{j-i}\phi(z_j)\equiv t_i\pmod{q_i}\), starting with
\(t_0=0\). At \(i<n-1\), a symbol admits a completion exactly when
\(\phi(z_i)\equiv t_i\pmod{d_i}\). Indeed the next residual is
\[
 t_{i+1}\equiv (b/d_i)^{-1}(t_i-\phi(z_i))/d_i\pmod{q_{i+1}}.
\]
The inverse exists as \(\gcd(b/d_i,q_{i+1})=1\); modulus one gives
the zero residual. Surjectivity of \(\phi\) supplies a completion at
the next site. At the last site require \(\phi(z_i)\equiv t_i\pmod{q_i}\).
Thus at every step the possible symbols form an explicitly known
translate of a lattice \(D_s\subseteq D_g\).

Choose a closest symbol to zero in each such translate as its default,
breaking ties deterministically. Any different symbol \(z\) satisfies
\(2\|z\|\ge\|z-z_{\rm default}\|\ge\lambda\). A word of norm at most
\(R\) can therefore deviate from its successive defaults at most
\(K=\lfloor4R^2/\lambda^2\rfloor\le4c^2\) times. All possible symbols
of norm at most \(R\) can be listed without scanning the modulus.
For \(k=2c+1\), split the translate of \(D_s\) into its \(k^{2r}\)
classes modulo \(kD_s\), using coefficient residues in the displayed
basis. Distinct points of a class are at distance at least
\(k\lambda>2R\). If a class meets the ball, its point there is the
unique closest to zero in that class. One exact CVP per class lists
every point in the ball by retaining the answers through radius \(R\).

Branch on this list, dropping prefixes of squared norm above \(R^2\)
or with more than \(K\) deviations. An empty list ends the branch;
otherwise its closest symbol serves as default. Retain the least
nonzero complete word. Every shortest word survives. A prefix is
determined by its length, its deviation positions, and the candidate
index at each deviation. There are at most
\((n+1)\sum_{j\le\min(n,K)}\binom nj(k^{2r})^j\) such prefixes.
Each local SVP or CVP costs \(2^{O(r)}\poly(\beta)\) bit operations
\cite{ref:decoding-theory:mv}; the bases, bounded residues and partial squared norms have
polynomial bit length. The prefix count and listing cost give the
claimed bound. For a sharper input-dependent bound the same proof
uses \(k=1+\lfloor2R/\lambda\rfloor\) and the displayed \(K\).
\end{proof}

For \(q=b^n\) the exact answer is \(\lambda_1(D_b)\), even for a
base supplied in binary. For \(q=3b^n\) with \(3\nmid b\), one has
\(g=b\) and \(c=3\), so fixed-rank SVP still takes polynomial time.
Several sites can now be necessary. Take \(b=4,n=2,q=48,r=1,A=5\).
Here \(\lambda_1(D_4)^2=2\) and \(\lambda_1(D_{12})^2=8\):
in the second lattice the least absolute second coordinates for first
coordinate \(0,\pm1,\pm2\) are respectively \(12\) (excluding zero),
\(5\), and \(2\).
The word \(((1,1),(0,1))\) has squared norm three and syndrome
\(-4+4=0\). A word of squared norm two would use only its first
nonzero site by the lower bound, but every one-site word belongs
there to \(D_{48}\) or \(D_{12}\). Thus the exact squared minimum is three.
When \(\gcd(q,b)=1\), all the intermediate local lattices are
\(D_1=\Z^{2r}\), and \(c=q\). In particular for moduli dividing
\(b^n+1\), divisibility of prefix evaluations alone gives no local
restriction. The input-dependent length ratio can still be small,
for example when \(A=I\) and a last-site symbol \((x,x)\) has
length \(\sqrt2\) for a unit coordinate vector \(x\).

\section{Shortest vectors in two strings of power digits}
\hypertarget{ref:decoding-theory:sec:digit-graph}{}\label{ref:decoding-theory:sec:digit-graph}

For a string \(x=(x_0,\ldots,x_{n-1})\in\Z^n\), write
\(x(m)=\sum_{j<n}x_jm^j\). The digits are unrestricted integers and
their squared cost is \(\sum_jx_j^2\). Coupling two such strings by a
public multiplier changes the scope of exact shortest-vector search.

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:digit-graph}{}\label{ref:decoding-theory:thm:digit-graph}
Fix the ring rank \(r\). An integral invariant exact-SVP instance of
rank \(r\) over \(R=\Z[\zeta]\), with \(\zeta=\zeta_{2n}\) and
dyadic \(n\ge2\), reduces in deterministic polynomial time to
\[
 \min_{(x,e)\ne0}\ \sum_{i=1}^r(\|x_i\|^2+\|e_i\|^2),
 \qquad e(m)\equiv A x(m)\pmod N .
\]
Here \(x_i,e_i\in\Z^n\), evaluation is componentwise, and
\(A\in\operatorname{GL}_r(\Z/N\Z)\). The base \(m=3^k\) has
\(k\) a power of two, \(N=(m^n+1)/2\), and each string has the
standard length \(n=\lceil\log_m N\rceil\). Every shortest output
decodes to a shortest input. At rank one there are exactly two strings
and one invertible integer multiplier.
\end{refDecodingTheorytheorem}

\begin{proof}
Use the coefficient-metric reduction to obtain a full submodule
\(L\subseteq R^r\) of index \(D\). The systematic-graph construction
computes \(U\in\operatorname{Mat}_r(\Q(\zeta))\) such that
\(L=\{x\in R^r:Ux\in R^r\}\). Its rows are obtained from
\(r\) generators of the finite dual quotient \(L^*/R^r\).
Each row image \(F_i=R+\sum_j U_{ij}R\) has \([F_i:R]\mid D\), since
\(R^r/L\) surjects onto \(F_i/R\). Any nonzero \(y\in F_i\) then has
\(\|y\|\ge D^{-1/n}\), by \(yR\subseteq F_i\) and the
arithmetic--geometric mean inequality on \(|\tau(y)|^2\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/COEFFICIENT_REDUCTION.md}{Coefficient reduction.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/DYADIC_GRAPH_LIFT.md}{Factor-free construction of the dual checks.}

Put \(g=(m-\zeta)/(1-\zeta)=1+\frac{m-1}{2}\sum_{j<n}\zeta^j\).
It evaluates to \(N\) at \(m\) and has field norm \(N\), so \(gR\)
is precisely the kernel of the surjection \(R\to\Z/N\Z\) given by
evaluation. Furthermore \(\|g^{-1}\|_{\rm op}\le2/(m-1)\) by the
embedding formula for the coefficient norm. Dividing the modulus by
two gives \(m^{n-1}<N\le m^n\). At modulus \(m^n+1\) the standard
length would be \(n+1\), and the string for \(1+X^n\) would give
a universal vector of squared length two.

Let \(B\ge1\) be an integral upper bound for the squared minimum of
\(L\), for instance a basis vector's squared norm. Round \(gU\)
coefficientwise to an integral matrix \(P\), and put \(E=P-gU\).
Then \(\|E\|_{\rm op}\le C=rn\), by the absolute coefficient sums
of its convolution blocks. For an integer \(a\ge16C(B+2)\), let
\(H=aI_r+P\), \(K_a=1+a^2\), and \(T_a=K_a(B+1/2)\).
The desired digit congruence with \(A=H(m)\bmod N\) is exactly
\(e=Hx-gz\) for some \(z\in R^r\). An \(x\in L\) has the lift
\(z=Ux\), \(e=(aI_r+E)x\), whose squared cost differs from
\(K_a\|x\|^2\) by at most \(\Delta\|x\|^2\), where
\(\Delta=2aC+C^2\) and \(\Delta(B+2)<K_a/4\).
Conversely, on every word of cost below \(T_a\),
\[
 \|Ux-z\|\le\frac{2(1+a+C)\sqrt{T_a}}{m-1}<D^{-1/n},
\]
where we choose \(m\) for the strict inequality. The row separation
forces \(z=Ux\). Every input word through \(B\) lifts below \(T_a\),
and \((K_a-\Delta)(B+1)>T_a\) puts every word below \(T_a\) in
one of these lifts. Their integral squared lengths are ordered by
disjoint intervals of radius \(K_a/4\) around successive multiples
of \(K_a\). Projection recovers a shortest vector of \(L\).

It remains to choose \(a,m\) while making \(A\) invertible.
Try the \(2kn\) consecutive values of \(a\) starting at \(16C(B+2)\).
Every prime \(p\mid N\) is odd, and \(3\) has order exactly \(2kn\)
modulo \(p\), since \(kn\) is a power of two and \(3^{kn}=-1\bmod p\).
Thus \(p\ge2kn+1\). The monic polynomial \(\det(aI_r+P(m))\)
rules out at most \(r\) candidates per prime. Their total is less
than \(2kn\) as soon as \(2\log(2kn+1)>r\log3\), because
\(\log N<kn\log3\). A gcd test finds an admissible value without
factoring \(N\). Double \(k\) from one until this size condition and
the strict separation above hold for the largest candidate \(a\).
The required lower bound on \(3^k-1\) is polynomial in
\(k,n,B,D^{1/n}\), so \(k=O_r(1+\log n+\log(B+2)+(\log D)/n)\).
All tests can use integer powers. The starting construction gives
\(B,D,U\) of polynomial bit length. Here \(\log N=O(nk)\) and
evaluation at \(m\) adds \(O(nk+\log n)\) bits to the coefficient
lengths, so the evaluations and gcd tests have polynomial bit cost.
\end{proof}

For a coefficient ideal of index \(p=2^{O(n)}\), including a native
split prime, the reduction even has \(m=n^{O(1)}\). Indeed, for
\(u=\lceil p^{1/n}\rceil\), the \((u+1)^n>p\) words in
\(\{0,\ldots,u\}^n\) give a nonzero difference in the ideal of
squared length at most \(nu^2=O(n)\). This supplies \(B\) without
finding the collision. At fixed base every two-string instance already
contains the carry \((m,-1,0,\ldots,0)\) in either string, so
enumerating through squared radius \(m^2+1\) takes
\((2rn)^{O(m^2)}\poly(\beta)\) time for input bit length \(\beta\).

Conversely, because \(N\mid m^n+1\), the coupled digit constraint is
an \(R\)-submodule of \(R^{2r}\) in its coefficient metric.
Consequently a uniform quasipolynomial algorithm for these variable-base
systems at every fixed \(r\) is equivalent to such an algorithm for
unrestricted fixed-ring-rank SVP. The fixed-base CVP hardness in
Theorem~\ref{ref:decoding-theory:thm:two-strings} concerns a different optimization problem.
For the output here \(\gcd(m,N)=1\), so the residual modulus in
Theorem~\ref{ref:decoding-theory:thm:digit-filtration} is all of \(N\). The reduction
also gives no uniform bound on the slope height in
Proposition~\ref{ref:decoding-theory:prop:digit-pair-slope}. A quasipolynomial algorithm
for these general outputs remains open.

In a degree-eight check at the split prime \(113\), the construction
used \(m=3^{32}\), \(a=2304\). The coupled minimum was
\(26{,}546{,}694\). Dividing by \(1+a^2\) and rounding gave the
native squared minimum five. Exact enumeration found 16 coupled
minimizers and 32 native ones. The projection retains a shortest
witness even when some ties separate.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coupled_digits.py}{Exact replay.}

\section{Short words and large scalar slopes in rounded split-prime graphs}
\hypertarget{ref:decoding-theory:sec:native-digit-slopes}{}\label{ref:decoding-theory:sec:native-digit-slopes}

Let \(n\) be dyadic, \(X=2^{n/4}\), and let
\(P=(p,\zeta-\omega)\) range over split prime ideals with
\(X\le p<2X\) in \(R=\Z[\zeta]\), \(\zeta^n=-1\). We apply
Theorem~\ref{ref:decoding-theory:thm:digit-graph} to \(P\) in the coefficient metric.
One may fix a single root \(\omega\) for each prime by any
deterministic rule.

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:native-digit-slopes}{}\label{ref:decoding-theory:prop:native-digit-slopes}
The construction admits a common base \(b=n^{O(1)}\) and modulus
\(N=(b^n+1)/2\) for all these inputs. Different native ideals give
different public multipliers, even if a different valid scalar
check is chosen for each. Every resulting graph has a word of
squared norm \(O(n^5)\). For a uniformly chosen split prime in this
interval, except with probability \(2^{-\Omega(n)}\), every graph
word supported on at most one site in each stream has a coefficient
of absolute value greater than \(2^{n/9}\), unless the word is zero.
\end{refDecodingTheoryproposition}

\begin{proof}
Since \(2^n>p\) for large \(n\), two Boolean words agree at \(\omega\).
Their difference gives the common native squared bound \(B=n\).
For each \(P\), select a scalar check \(U_P\) such that the annihilator
of \(U_P+R\) is \(P\); explicitly one may take
\(U_P=p^{-1}\sum_{j<n}(\omega^{-j}\bmod p)\zeta^j\).
The fractional ideal \(F_P=R+RU_P\) has \([F_P:R]=p\).
Use \(b=3^k\) with \(k\) a power of two, common rounding element
\(g=(b-\zeta)/(1-\zeta)\), and
\[
 H_P=a_P+gU_P+E_P\in R,\qquad
 \|E_P\|_2\le\sqrt n/2,\qquad A_P=H_P(b)\bmod N.
\]
Here \(E_P\) is the coefficient rounding error. All offsets \(a_P\)
are in the same interval of length \(2kn\) starting at \(16n(n+2)\).
The separation and unit conditions in Theorem~\ref{ref:decoding-theory:thm:digit-graph}
hold simultaneously for \(b\) a sufficiently large polynomial in
\(n\), since \(p^{1/n}=O(1)\). Also require
\[
       \frac{2(\sqrt n+2kn)}{b-1}<(2X)^{-2/n}.
\]
Doubling \(k\) preserves polynomial numerical size at the first
successful choice. The native vector through \(B\) lifts with
squared cost at most \((1+(a_P+n)^2)B=O(n^5)\).

If \(A_P=A_Q\), evaluation modulo \(N\) gives \(H_P-H_Q=gz\) for
some \(z\in R\). Hence \(U_P-U_Q-z\) has norm at most
\(2(\sqrt n+2kn)/(b-1)\), by the operator bound on \(g^{-1}\).
It belongs to \(F_P+F_Q\), of index at most \(p q\) over \(R\), where
\(q\) is the prime below \(Q\). A nonzero \(y\) in this fractional
ideal satisfies \(1/(pq)\le |\N(y)|\le\|y\|_2^n\). The principal
ideal \(yR\) is contained in it, and the upper bound follows from
Hadamard's inequality on the rotations of \(y\). Our choice of \(b\)
forces \(U_P-U_Q\in R\), so their annihilators coincide.

Up to rotation a two-monomial word gives
\(A b^j u\equiv v\pmod N\). Fix \(0<|u|\le H<N\) and \(0\le j<n\).
Writing \(d=\gcd(u,N)\), only multiples of \(d\) can occur as \(v\);
each gives exactly \(d\) residues \(A\). Thus \(|v|\le H\) gives at
most \(d(2\lfloor H/d\rfloor+1)\le3H\) possibilities, including
nonprimitive pairs. A word with \(u=0\) has \(N\mid v\).
Over all \(u,j\) this leaves at most \(6nH^2\) exceptional multipliers.
The Siegel--Walfisz theorem supplies \(\gg X/n^2\) split primes,
since \(2n=O(\log X)\) \cite{ref:decoding-theory:sw}. Injectivity and \(H=2^{n/9}\)
give the asserted exceptional probability. The least Euclidean norm
in these rotated charts is computable directly: for each \(j\)
Gauss-reduce the planar basis \((1,A b^j\bmod N),(0,N)\) and take
the least first-vector norm.
\end{proof}

\paragraph{Intervals and scattered supports.}
Allow each stream an independently rotated interval of \(w\) sites,
with all entries bounded by \(H\ge1\). After a common rotation its
constraint is \(A b^j f(b)\equiv h(b)\pmod N\), where \(f,h\)
have degree below \(w\). If \(f(b)\not\equiv0\pmod N\), each pair
gives at most \(\gcd(f(b),N)\le |f(b)|<H b^w\) multipliers.
There are at most
\[
               n(2H+1)^{2w} H b^w
\]
multipliers with such a word. For \(w,\log(2H)\) polylogarithmic in
\(n\), the exceptional fraction of native inputs is again
\(2^{-\Omega(n)}\). The nonzero-evaluation condition matters since
\((b,-1)\) in a single stream evaluates to zero for every multiplier.

For arbitrary positions there is a separate bound throughout the
low-energy region of Theorem~\ref{ref:decoding-theory:thm:digit-graph}. Every nonzero word
there projects to a nonzero \(x\in P\) with \(\|x\|^2\le B\).
For \(1\le s\le n\) there are at most \((1+2n\sqrt B)^s\) candidate
integer vectors on at most \(s\) positions. A fixed candidate lies in
at most \(n\log B/(2\log X)\) prime ideals in the interval, since the
product of those ideals divides \(xR\) and \(|\N(x)|\le B^{n/2}\).
This excludes polylogarithmic support in the first stream of any
minimizing word for almost all native inputs, with unrestricted
second stream. A deterministic restriction also holds for one rotated
standard dyadic subfield block: if \(x=\zeta^j u\) with \(u\) in
a subfield of degree \(d\), then \(p\) divides its subfield norm and
\(p\le\|u\|^d\le B^{d/2}\) in that subfield's coefficient basis.
These conclusions constrain sparse searches on rounded native inputs.
Finding their mixed, multisite minima in quasipolynomial time remains open.

The reduction can also impose \(b\ge n^6\), still with \(b\) polynomial
in \(n\). Its word of squared norm \(O(n^5)\) is then mixed, since
the pure minimum is \(b^2+1\) for large \(n\), as computed in
Section~\ref{ref:decoding-theory:sec:uniform-graph}. For a uniform unit at this very same
modulus, Proposition~\ref{ref:decoding-theory:prop:uniform-mixed} makes the existence
of such a word exponentially unlikely: \(M=N^{1/n}\sim b\), and
\(O(n^5)=o(\min(M^2,nM))\). The reductions therefore land
inside the exceptional set of the distributional theorem.

In a degree-eight replay, the eight roots at each of \(17,97,113\)
gave 24 distinct multipliers at the common base \(3^{16}\).
For \(p=113,\omega=35\), independent enumeration gave a graph
squared minimum of \(8{,}189{,}450\), with 16 attaining words.
The least squared norm over all rotated monomial pairs exceeded
\(10^{60}\). \href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/native_digit_slopes.py}{Exact replay.}

\section{Shortest vectors for a uniform ring multiplier}\hypertarget{ref:decoding-theory:sec:uniform-graph}{}\label{ref:decoding-theory:sec:uniform-graph}

Let \(R=\Z[\zeta]\), where \(\zeta\) has order \(2n\) and \(n\) is a
power of two. Give \(R^2\) the ordinary Euclidean coefficient norm.
For a nonzero integral ideal \(\mathfrak m\) and \(A\in R/\mathfrak m\), put
\[
 \Gamma_A(\mathfrak m)=\{(x,y)\in R^2:y\equiv Ax\pmod{\mathfrak m}\},
 \qquad M=(\N\mathfrak m)^{1/n}.
\]
Call a word mixed if both \(x\) and \(y\) are nonzero as elements of
\(R\). The probabilities below are over the public multiplier. Related
packing results use double-circulant codes \cite{ref:decoding-theory:gz} and cyclotomic
lattices constructed from codes \cite{ref:decoding-theory:moustrou}. Bi and Cheng give
lower bounds relative to a planted key for random NTRU lattices
\cite{ref:decoding-theory:bicheng}. Here we determine the entire shortest shell with high
probability on the specified uniform multiplier ensembles.
The probability calculation for a fixed word is already in
Gaborit and Zémor's Lemma~3. Lyubashevsky, Peikert and Regev group
a Gaussian sum for uniform ring equations by ideal divisors in
the proof of their Theorem~7.4 \cite{ref:decoding-theory:lprkit}. Pellet-Mary and Stehlé
use this principle for a lower bound on the Euclidean minimum with
a uniform multiplier at unramified prime modulus
\cite[Lemma~B.1]{ref:decoding-theory:pmsntru}. We use a reverse Minkowski estimate to
bound the ideal-divisor sum at a radius that reaches the
coordinate vectors.

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:uniform-mixed}{}\label{ref:decoding-theory:prop:uniform-mixed}
Fix \(C>0\) and \(0<\varepsilon<1\). Suppose \(M\le n^C\) and
\[
 T^2\le\min\{(2-\varepsilon)M^2,\,
                     (1-\varepsilon)nM/(\pi\mathrm e)\}.
\]
For uniform \(A\in R/\mathfrak m\), the probability of a mixed word
of length at most \(T\) is \(\exp(-\Omega_{C,\varepsilon}(n))\) or
smaller. This estimate also holds conditional on \(A\) being a unit.
\end{refDecodingTheoryproposition}

\begin{proof}
For fixed \(x\), write \(D=xR+\mathfrak m\), \(E=\mathfrak m D^{-1}\),
\(d=\N D\), and \(v=\N E\), so \(dv=M^n\). Multiplication by \(x\)
sends the uniform residue to the uniform distribution on
\(D/\mathfrak m\), of size \(v\). A fixed \(y\in D\) thus gives a
graph word with probability \(1/v\); other \(y\) cannot occur.
For this divisor \(D\), bound the number of possible pairs by all
pairs in \(D\oplus D\) in the ball of radius \(T\).

The determinant-one coefficient lattice \(L=d^{-1/n}D\) and its
Euclidean dual are stable: every nonzero sublattice has determinant
at least one in its span. Here are the details. In either lattice take
a sublattice of maximal rank minimizing determinant to the reciprocal
rank power. The minimum exists by discreteness of exterior powers.
For sublattices \(S,V\) the volume inequality
\(\det(S+V)\det(S\cap V)\le\det(S)\det(V)\) follows by projecting
a basis extending one for the intersection (use primitive sublattices);
the zero lattice has determinant one. Consequently the sum of two
minimizers also minimizes, and maximal rank makes the minimizing
span unique. Rotation by \(\zeta\) preserves this rational span.
Its characteristic polynomial \(X^n+1\) is irreducible, so the span
is full. The minimum is one. The dual has the same rotation symmetry
and determinant.

Write \(t=10(\log n+2)\), with logarithm base two, and
\(\rho_s(L)=\sum_{z\in L}\exp(-\pi\|z\|^2/s^2)\).
The reverse Minkowski theorem gives
\(\rho_{1/t}(L),\rho_{1/t}(L^*)\le3/2\) \cite[Theorem 1.2]{ref:decoding-theory:rsd}.
Poisson summation gives \(\rho_s(L)=s^n\rho_{1/s}(L^*)\).
For \(u=T/d^{1/n}\), the number of pairs under consideration is
therefore bounded by either of
\[
 \tfrac94\exp(\pi t^2u^2),\qquad
 \tfrac94\exp(\pi u^2/s^2)s^{2n}\quad(s\ge t).
\]
A nonzero member of \(L\) has length at least one, so a contributing
divisor must have \(u\ge\sqrt2\). Since \(v^{1/n}=Mu/T\), this implies
\(v\ge(2/(2-\varepsilon))^{n/2}\).

We will sum these bounds after dividing by \(v\). For any odd prime
ideal \(P\) the image of \(\zeta\) in its residue field has order
\(2n\), whence \(\N P\ge2n+1\). There is one dyadic prime of norm
two, and \(\mathfrak m\) has \(O_C(n)\) distinct odd prime divisors
by its norm bound. Bounding each local divisor sum by a geometric
series yields
\[
 \sum_{E\mid\mathfrak m}(\N E)^{-1/2}\le\exp(O_C(\sqrt n)),
 \qquad \sum_{E\mid\mathfrak m}(\N E)^{-1}=O_C(1).
\]
The same product bound at exponent one gives
\(\Pr[A\text{ unit}]=\prod_{P\mid\mathfrak m}(1-1/\N P)=\Omega_C(1)\).

For \(u\le n^{1/4}\) the first Gaussian bound is \(\exp(o(n))\).
One factor \(v^{-1/2}\) saves \(\exp(-\Omega_\varepsilon(n))\); sum
the other using the divisor bound. For
\(n^{1/4}<u\le t\sqrt{n/\pi}\), the second bound with \(s=t\)
is \(\exp(O(n\log\log n))\), whereas \(v\ge(u/\sqrt2)^n\).
Again use half of \(v^{-1}\) to sum the divisors.
For \(u>t\sqrt{n/\pi}\) take \(s=u\sqrt{\pi/n}\). The bound
including the probability \(1/v\) becomes
\[
    \frac{9}{4d}\left(\frac{\pi\mathrm e T^2}{nM}\right)^n
      \le\frac{9}{4d}(1-\varepsilon)^n .
\]
Summing \(1/d\) now costs \(O_C(1)\). The expected mixed count bounds
the required probability, and conditioning on units changes it by
at most a bounded factor.
\end{proof}

\begin{refDecodingTheorytheorem}\hypertarget{ref:decoding-theory:thm:uniform-rational-graph}{}\label{ref:decoding-theory:thm:uniform-rational-graph}
Fix \(0<\varepsilon<1\). For integers
\(2\le Q\le(1-\varepsilon)n/(\pi\mathrm e)\), sample \(A\) uniformly
in \(R/QR\), including nonunits. With probability
\(1-\exp(-\Omega_\varepsilon(n))\), the squared minimum is \(Q^2\)
and the shortest vectors are exactly the \(4n\) words
\((\pm Q\zeta^j,0),(0,\pm Q\zeta^j)\), \(0\le j<n\).
If \(Q\ge(2+\varepsilon)n/(\pi\mathrm e)\), every multiplier has a
word of squared norm strictly below \(Q^2\) for sufficiently large \(n\).
\end{refDecodingTheorytheorem}

\begin{proof}
Take \(M=T=Q\) in Proposition~\ref{ref:decoding-theory:prop:uniform-mixed}. A pure word
in the second row lies in \(QR\). In the first row it lies in
\(QJ^{-1}\), where \(J=AR+QR\), by taking valuations in the condition
\(Ax\in QR\). For each ideal \(E\mid QR\), the event \(E\mid J\) has
probability \(1/\N E\). Thus
\[
 \Pr[\N J\ge2^{n/4}]
 \le \sum_{\substack{E\mid QR\\\N E\ge2^{n/4}}}\frac1{\N E}
 \le 2^{-n/8}\sum_{E\mid QR}(\N E)^{-1/2}
 =\exp(-\Omega(n)).
\]
To see why this controls the pure words, take \(z\in J^{-1}\) of
length at most one. Its denominator ideal
\(B=\{a\in R:az\in R\}\) has norm at most \(\N J\).
Separate the even and odd coefficients, writing \(z=u+\zeta v\)
over \(\Q(\zeta^2)\); the squared norms add. If one component
vanishes, remove the power of \(\zeta\) and descend. For an element
of the smaller field its denominator extends to the larger field,
as is seen on prime valuations. Its denominator norm is squared on
extension, so the bound \((\N B)^{1/n}<2^{1/4}\) persists at each degree.
At a first nontrivial split in degree \(d\), let \(H\) be the current
denominator norm. Its contraction to the half-degree subring has
index at most \(H\) by injection of the quotients. Multiplying either
component by this contracted ideal gives an integral ideal. Each
nonzero component thus has absolute field norm at least \(1/H\)
and squared coefficient length at least \(H^{-4/d}\), by the
arithmetic--geometric mean in its embeddings. Two nonzero components
would have squared lengths summing to more than one. Descent must
therefore end at a rational number with positive denominator less
than \(2^{1/4}\), hence an integer. The only nonzero possibilities
of length at most one are \(\pm1\) times the removed powers of
\(\zeta\), proving the pure-shell assertion.

For the upper bound, Blichfeldt's argument in dimension \(2n\)
gives squared minimum
\[
        \lambda_1(\Lambda)^2
         \le\frac{2}{\pi}((n+1)!)^{1/n}\det(\Lambda)^{1/n}.
\]
Indeed, scale the lattice to minimum length two. For the \(h\) points
\(z_i\) of any translate in the ball of radius \(\sqrt2\), pairwise
separation gives
\(h\sum_i\|z_i\|^2\ge\sum_{i<j}\|z_i-z_j\|^2\ge2h(h-1)\).
Consequently the sum of \((1-\|z\|^2/2)_+\) over the translate is
at most one. Average over a fundamental domain. The integral of the
weight is \((2\pi)^n/(n+1)!\); rescaling gives the inequality.
Our graph has determinant \(Q^n\), since the syndrome map is onto.
Stirling's formula now gives the strict upper bound in the theorem.
\end{proof}

\paragraph{Digit moduli.}
Let \(b\ge2\), \(h=1\) or \(h=2\) with \(b\) odd in the second
case, and \(q=(b^n+1)/h\). Evaluation at \(b\) gives the cyclic
quotient \(R/\mathfrak m=\Z/q\Z\). For \(h=1\) its kernel is
\((b-\zeta)R\). For \(h=2\) it is
\((b-\zeta)(1-\zeta)^{-1}R\): the generator is integral, evaluates
to \(q\), and has field norm \(q\). For a unit multiplier both pure
rows have lattice \(\mathfrak m\). To compute its first shell, note
\[
 \|(b-\zeta)z\|^2=(b-1)^2\|z\|^2+b\|(1-\zeta)z\|^2.
\]
For nonzero integral \(z\), the last squared norm is at least two
because the coefficient sum in \((1-\zeta)R\) is even. Thus the
minimum \(b^2+1\) occurs exactly for \(z=\pm\zeta^j\). In the extra
coset for \(h=2\) all coefficients of \(z\) are half integers, since
\((1-\zeta)^{-1}=\tfrac12\sum_{j<n}\zeta^j\). There the lower bound
is \(n(b-1)^2/4+b\), greater than \(b^2+1\) for \(n\ge16\).

For \(b\le(1-\varepsilon)n/(\pi\mathrm e)\), take
\(M=q^{1/n}\) and \(T^2=b^2+1\) in Proposition~\ref{ref:decoding-theory:prop:uniform-mixed}.
Its two strict margins hold for all large \(n\), using a smaller fixed
\(\varepsilon\), since \(M/b=1+O(1/n)\). More explicitly,
\((b^2+1)/M^2\le5/4+O(1/n)\) and
\((b^2+1)/M=(b+1/b)(1+O(1/n))\).
For uniform units, with probability \(1-\exp(-\Omega_\varepsilon(n))\)
the entire shell consists of the \(4n\) signed rotations of the carry
\(b-\zeta\) in the two rows. For \(b\ge(2+\varepsilon)n/(\pi\mathrm e)\),
Blichfeldt's bound with graph determinant \(q\) forces a word strictly
shorter than the carry for every multiplier, asymptotically.

These are distributional statements. Returning a coordinate or a carry
succeeds with the stated probability and supplies no certificate of
minimality for an individual multiplier. At \(n=16,Q=2\), exactly
65,152 of 65,536 ring multipliers had squared minimum four; 57,664
had only the 64 coordinate minimizers. At \(n=16,b=2,q=65537\), exactly
11,136 of 65,536 units had only the 64 carry minimizers.

\paragraph{Why the sign in the ring relation matters.}
Conrad, Eisert and Seifert discuss the corresponding length scale
for random cyclic lattices in their study of GKP codes \cite[Section~4.3]{ref:decoding-theory:ces}.
Even the Euclidean probability changes when \(X^n+1\) is
replaced by \(X^n-1\). Fix \(0<c<1/(\pi\mathrm e)\) and take primes
\(Q\) with \(Q/n\to c\). Write \(S=1+X+\cdots+X^{n-1}\).
If \(v\equiv A(1)u\bmod Q\), then \((uS,vS)\) belongs to the cyclic
graph and has squared length \(n(u^2+v^2)\). For each primitive
integer pair with \(uv\ne0\) and \(u^2+v^2<Q^2/n\), this gives a
word shorter than \(Q\) for one residue \(A(1)\). Distinct pairs up
to simultaneous sign give distinct residues because the absolute
determinant is less than \(Q^2/n<Q\) for large \(n\); congruence
therefore forces proportionality over the rationals. By counting
primitive pairs in the disk, the number of residues obtained is
\((3/\pi+o(1))Q^2/n\). Indeed Möbius inversion in the disk of radius
\(r=Q/\sqrt n\) gives \(\pi r^2/\zeta(2)+O(r\log r)\) primitive
pairs before dividing by two. Since \(A(1)\) is uniform, a proportion
at least \(3c/\pi-o(1)\) of these cyclic graphs have a word shorter
than \(Q\). This calculation concerns ordinary Euclidean minima.

\subsection{Uniform module congruences and an exact binary test}
\hypertarget{ref:decoding-theory:sec:uniform-module-checks}{}\label{ref:decoding-theory:sec:uniform-module-checks}
Let \(H\) have \(s\) rows and \(k>s\) columns over \(R/QR\), and consider
the coefficient lattice \(\{w\in R^k:Hw=0\bmod QR\}\).
Multiples of \(Q\) are eligible nonzero vectors for its ordinary SVP.
The short integer solution problem with a length bound strictly below
\(Q\) excludes these vectors.

\begin{refDecodingTheorycorollary}\hypertarget{ref:decoding-theory:cor:uniform-module-checks}{}\label{ref:decoding-theory:cor:uniform-module-checks}
Fix \(k>s\ge1\) and \(0<\epsilon<1\). Suppose
\[
              Q^{\,2(k-s)/k}\le(1-\epsilon)\frac{kn}{2\pi\mathrm e}.
\]
Choose all entries of \(H\) independently and uniformly, or fix the
last \(s\) columns to the identity and choose the rest that way. With
probability \(1-\exp(-\Omega_{k,s,\epsilon}(n))\), the entire shortest
shell is the \(2kn\) signed coordinate multiples of \(Q\).
\end{refDecodingTheorycorollary}
\begin{proof}
In the fully uniform case put \(D=(w_1,\ldots,w_k)+QR\).
Each row sum is uniform on \(D/QR\), independently of the others.
The probability of all checks vanishing is \(v^{-s}\), where
\(v=Q^n/d\) and \(d=\N D\). With the identity columns fixed, write
\(w=(x,y)\), with \(x\) in the random columns. Take \(D\) from \(x\)
alone. An admissible \(y\) has components in \(D\), and each
prescribed \(y\) then has probability \(v^{-s}\). If \(x=0\),
every feasible word belongs to \(QR^k\).

Count words with at least two nonzero ring components through radius
\(Q\). In the notation of Proposition~\ref{ref:decoding-theory:prop:uniform-mixed},
\(u=Q/d^{1/n}\ge\sqrt2\) and \(v=u^n\). Its Gaussian estimates
apply to \(k\) copies of the normalized lattice, with
\((3/2)^k\) in place of \(9/4\). For \(u\le n^{1/4}\) the count
is at most \(\exp(o(n))\), and \(v^{-s}\le v^{-1}\).
For \(n^{1/4}<u<t\sqrt{kn/(2\pi)}\) use Gaussian width \(t\).
The count is at most \((3/2)^k\exp(kn/2)t^{kn}\), while
\(\log v\ge n\log(n)/4\). The same divisor sums apply since
\(Q\) is polynomial in \(n\). For larger \(u\) take Gaussian width
\(u\sqrt{2\pi/(kn)}\). Multiplication by \(v^{-s}\) gives at most
\[
       (3/2)^k d^{-(k-s)}
       \left(\frac{2\pi\mathrm e\,Q^{2(k-s)/k}}{kn}\right)^{kn/2}.
\]
The sum of \(d^{-(k-s)}\) is bounded because \(k-s\ge1\).
Finally, a word supported in random column \(j\) alone belongs there
to \(QJ_j^{-1}\), with \(J_j=(Q,H_{1j},\ldots,H_{sj})\).
For \(F\mid QR\), \(\Pr[F\mid J_j]=(\N F)^{-s}\). The denominator
argument of Theorem~\ref{ref:decoding-theory:thm:uniform-rational-graph}, applied in each
of the finitely many columns, leaves only signed coordinate multiples
of \(Q\). A single identity column requires a multiple of \(Q\) directly.
\end{proof}

For \(k=4,s=3\) the range includes
\(Q\le(1-\epsilon)^2(2n/(\pi\mathrm e))^2\).
For example \(Q=\lfloor n^2/25\rfloor\) satisfies the condition
with a fixed positive margin for large \(n\).
A small check at \(n=4,Q=2\) used two rows and three columns. Exactly
\(2{,}359{,}296\) of the \(16{,}777{,}216\) fully random matrices
had only the 24 coordinate minimizers. The corresponding count was
80 of the 256 systematic matrices.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/uniform_module_check.py}{Exact matrix enumeration.}

\paragraph{Every graph at modulus two.}
A deterministic test takes \(O(n)\) bit operations for every
\(A\in R/2R\). Represent \(A\) by its \(n\) binary coefficients and
take the first applicable row.
\[
\begin{array}{lll}
\toprule
\text{condition}&\text{squared minimum}&(x,y)\\
\midrule
A=0&1&(1,0)\\
A\text{ has weight one}&2&(1,A)\\
\text{both halves of }A\text{ agree}&2&(1+\zeta^{n/2},0)\\
A\text{ has weight two}&3&(1,A)\\
\text{otherwise}&4&(2,0)\\
\bottomrule
\end{array}
\]
A word of squared norm below four has at most three nonzero entries,
each \(1\) or \(-1\), so its support determines its reduction modulo
two. If \(x\) is a monomial, multiplication rotates \(A\), and the
least total weight for this \(x\) is \(1+\mathrm{wt}(A)\).
An \(x\) of weight two cannot give a \(y\) of weight one, by parity
at \(\zeta=1\bmod2\). To yield \(y=0\), it requires \(A\) to be
fixed by a nontrivial cyclic shift. Since \(n\) is a power of two,
this implies fixation by the half-shift, namely equality of the two
halves. Conversely \(1+\zeta^{n/2}\) annihilates such an \(A\)
modulo two. Weight-three \(x\) would require \(y=0\); its odd weight
makes it a unit in \(\F_2[X]/((X+1)^n)\), forcing \(A=0\).
Finally \(x=0\) gives only even \(y\). This proves the rule and
the listed integral witnesses.

\section*{Additional proofs}
\section{An explicit decoder from prime factors}\hypertarget{ref:decoding-theory:sec:decoder}{}\label{ref:decoding-theory:sec:decoder}

Write \(e_P=v_P(I)\) and
\(M=\prod_{P:e_P\ne0}p^{|e_P|}\), where \(p\Z=P\cap\Z\).
In products indexed by \(p\) below, include each supporting rational
prime once. For a fixed \(p\), take \(Q=P\cap S_p\) and set
\[
 A_p=\prod_{\substack{P\mid p\\e_P>0}}Q^{e_P},\qquad
 B_p=\prod_{\substack{P\mid p\\e_P<0}}Q^{-e_P},\qquad
 J_p=A_pB_p^{-1}.
\]
The empty product is \(S_p\). Let \(b_p\) be the largest absolute
negative exponent at \(p\), and let \(c_p\) be the largest positive
exponent there, taking each empty maximum to be zero. Set
\begin{equation}\hypertarget{ref:decoding-theory:eq:decoder-moduli}{}\label{ref:decoding-theory:eq:decoder-moduli}
 D=\prod_p p^{b_p},\qquad L=\prod_p p^{b_p+c_p}.
\end{equation}
We have \(D\mid L\) and \(L\le M\), including when a single rational
prime supports both signs. Indeed, \(b_p+c_p\le\sum_{P\mid p}|e_P|\).
Also \(p^{b_p}J_p\subseteq S_p\) and \(p^{c_p}S_p\subseteq A_p\).
These inclusions follow by comparing valuations at each prime over
\(p\), where the valuation of \(p\) is at least one, and at the
remaining primes, where all the ideals involved are units.

\begin{refDecodingTheorylemma}\hypertarget{ref:decoding-theory:lem:decoder-membership}{}\label{ref:decoding-theory:lem:decoder-membership}
The lattice \(DI\) is integral. For \(y=\sum_i y_i\zeta^i\in R\), set
\[
 y_{p,j}=\sum_{k=0}^{d_p-1} y_{j+h_pk}\xi_p^k \quad(0\le j<h_p).
\]
Then \(y\in DI\) if and only if \(y_{p,j}/p^{b_p}\in J_p\) for every
supporting \(p\) and every \(j\).
\end{refDecodingTheorylemma}

\begin{proof}
The valuation of \(D\) at \(P\mid p\) is at least \(b_p\), proving
integrality. Localize at the rational prime \(p\), by inverting the
integers prime to \(p\). Lemma~\ref{ref:decoding-theory:lem:decoder-descent} gives
\(I_{(p)}=(J_p R)_{(p)}\), since all factors of \(I\) away from \(p\)
become units. The scalar \(D/p^{b_p}\) is also a unit there. By
\eqref{ref:decoding-theory:eq:decoder-blocks}, \(y/D\in I_{(p)}\) is therefore equivalent to
\(y_{p,j}/p^{b_p}\in (J_p)_{(p)}\) for every \(j\).
Each tested element is integral away from \(p\), where \(J_p\) is the
unit ideal. Its localized membership is equivalent to membership in
\(J_p\) itself. Finally, away from the supporting rational primes,
\(I\) is locally the unit ideal and \(y/D\) is integral. These checks
account for every prime.
\end{proof}

For each \(p\), choose a set \(\Delta_p\) of representatives of the
additive quotient \(J_p/A_p\), and put \(G_p=S_p/A_p\). The sizes are
\begin{equation}\hypertarget{ref:decoding-theory:eq:decoder-width}{}\label{ref:decoding-theory:eq:decoder-width}
 |\Delta_p|=[J_p:A_p]=|S_p/B_p|,\qquad
 \prod_p|\Delta_p||G_p|
   =\prod_{p}\prod_{\substack{P\mid p\\ e_P\ne0}}
                 |S_p/(P\cap S_p)|^{|e_P|}\le M^2 .
\end{equation}
The first index follows from multiplicativity of fractional ideal norms.
Hermite and Smith forms give quotient operations and representatives.
For example \(\Delta_p\) can be enumerated as the quotient of the
integral lattices \(p^{b_p}J_p\) and \(p^{b_p}A_p\), then divided by
\(p^{b_p}\). Each representative occurs once.

Fix a \(p\)-block \(j\). A candidate \(\delta\in\Delta_p\) has power
coordinates \(\delta_k\). The block lies in \(p^{b_p}(\delta+A_p)\)
exactly when
\begin{equation}\hypertarget{ref:decoding-theory:eq:decoder-syndrome}{}\label{ref:decoding-theory:eq:decoder-syndrome}
 z_{p,i}=\frac{y_i-p^{b_p}\delta_k}{p^{b_p}}\in\Z
 \quad(i=j+h_pk),\qquad
 \sum_{i\equiv j\bmod h_p} z_{p,i}[\xi_p^{\lfloor i/h_p\rfloor}]
           =0\quad\text{in } G_p .
\end{equation}
Here brackets denote a class in \(G_p\). The first conditions test that
the translated block is in \(S_p\), and the last tests its membership in
\(A_p\). Changing \(y_i\) by a multiple of \(L\) preserves integrality
and changes \(z_{p,i}\) by a multiple of \(p^{c_p}\).
Thus the tests and the individual contributions to the sum depend only
on \(y_i\bmod L\). Every feasible block selects exactly one \(\delta\).

\subsection*{The recurrence}
Read the coefficient indices in increasing order of their bit reversals,
using precisely \(a-1\) binary digits including leading zeros. Every
class \(i\bmod h_p\) specifies a suffix of those digits. After reversal
that suffix becomes a prefix, so each block is one contiguous interval.
At each position and each \(p\), precisely one block is active.

We use a shortest-path computation in layers, as in syndrome trellis
decoding \cite{ref:decoding-theory:wolf,ref:decoding-theory:forney}. An active \(p\)-component consists of a
chosen representative \(\delta_p\in\Delta_p\) and the partial sum
\(s_p\in G_p\) in \eqref{ref:decoding-theory:eq:decoder-syndrome}.
Write \(t_i\) for the input target coordinate, taking \(t_i=0\) for SVP.
The cost of an integer lift \(v\) at index \(i\) is \((v-Dt_i)^2\).
For CVP, the admissible lifts of residue \(r\bmod L\) minimize this
cost in \(r+L\Z\). They are obtained by rounding \((Dt_i-r)/L\) and
adding \(r\) to \(L\) times the rounded integer. For SVP also keep
a Boolean flag recording whether any chosen lift is nonzero. In the
zero residue admit both the lift zero and the least-cost nonzero lifts
\(\pm L\). In all other residues the ordinary closest lifts are nonzero.

\begin{quote}
\textbf{Signed-ideal decoder.}
\begin{enumerate}
\item Initialize the empty state at cost zero, with the SVP flag false
when present.
\item For each index \(i\) in bit-reversed order, perform the following
three operations in separate layers. Whenever paths meet at a state,
keep the minimum cost and an attaining predecessor.
  \begin{enumerate}
  \item For each block starting at \(i\), initialize its component
  to \((\delta_p,0)\), trying every \(\delta_p\in\Delta_p\). Carry the
  already active components into the new layer.
  \item For each state and \(0\le r<L\), test integrality in
  \eqref{ref:decoding-theory:eq:decoder-syndrome} using \(y_i=r\). On success update all
  partial sums using that same residue. For each admissible lift \(v\),
  add its cost, attach \(v\) to the edge, and set the flag if \(v\ne0\).
  \item For each block ending at \(i\), require its updated sum to be
  zero. Discard states failing this test and erase the completed
  components from the others, retaining the flag when present.
  \end{enumerate}
\item At the final empty state require the flag to be true for SVP.
Recover the coefficients \(y_i\) on a minimum-cost path. Return
\(y/D\) and the path cost divided by \(D^2\).
\end{enumerate}
\end{quote}

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:decoder-recurrence}{}\label{ref:decoding-theory:prop:decoder-recurrence}
The recurrence returns an exact closest vector, or an exact shortest
nonzero vector. It uses \(O(nM^3)\) transitions. After preprocessing,
all vectors attaining the optimum can be enumerated with polynomial
delay in the input length.
\end{refDecodingTheoryproposition}

\begin{proof}
The block tests characterize \(DI\) by Lemma~\ref{ref:decoding-theory:lem:decoder-membership}.
For a fixed residue, replacing a coefficient by a closest lift has no
effect on any block test or subsequent choice. For SVP make this
replacement within its zero or nonzero class to preserve the flag.
Consequently every vector attaining the optimum uses admissible lifts.
Conversely, every accepting path yields a feasible vector whose squared
distance from the target equals its cost divided by \(D^2\). All future
choices and costs depend on a prefix only through its active components
and flag. Keeping the cheapest prefix to each state therefore preserves
the optimum. When \(I=R\) the products are empty and \(D=L=1\),
so the recurrence is coordinate rounding with the same flag rule.

By \eqref{ref:decoding-theory:eq:decoder-width} every layer has at most \(2M^2\) states.
For the initialization operation each new tuple has a unique restricted
tuple before the starting components were added. Hence there are at
most \(2M^2\) initialization edges in that layer. At closure each
surviving tuple has a single restriction, again giving at most
\(2M^2\) edges. These two operations are separated by merging paths at
the closed-block state, even when several blocks start immediately
after several others end. The coefficient layer has \(L\le M\) residue
choices per state and at most three lifts per choice. This proves the
transition bound.

For enumeration store every minimizing predecessor, including tied
lifts. The predecessor graph rooted at the accepted state has depth
\(O(n)\), and each backward path ends at the initial state. Enumerating
its paths by depth-first search takes \(O(n)\) pointer steps between
outputs. Given a vector, the representative of each block is uniquely
determined by that block, and its partial sums and flag are then fixed.
Thus distinct paths produce distinct vectors.
\end{proof}

\subsection*{Arithmetic and recovery of the factors}
Suppose first that the prime power factorization is available.
Contraction to \(S_p\) is an intersection of integer lattices in the
power basis. Ideal products, containment tests, quotients and quotient
group operations can all be performed by integer matrix arithmetic
in dimension polynomial in \(n\). For example, a basis of \(B_p^{-1}\)
is obtained by imposing the integral linear conditions \(uB_p\subseteq
S_p\) on the power coordinates of \(u\). Ideal products are generated
by pairwise basis products, with reduction modulo the cyclotomic
polynomial and Hermite normalization. Both \(A_p\) and \(B_p\) have
indices at most \(M^2\), and \(p^{b_p}J_p\) is integral and contains
\(p^{b_p+c_p}S_p\). These bounds give polynomial-bit Hermite bases.
Normalizing after each product or exponentiation keeps the same
index bounds for intermediate positive powers within the specified
exponents. Coset representatives can be taken as integral representatives
of \(p^{b_p}J_p\) reduced modulo \(p^{b_p}A_p\), before rescaling.
Consequently all state arithmetic uses polynomially many bit operations
in \(n,\beta,\log(2M)\).

For rational targets take a single positive denominator \(T\) for all
\(t_i\), for example the least common multiple of their denominators.
Its bit length is bounded by the sum of their input bit lengths. Use
integer costs \((Tv-DTt_i)^2\) and after traceback divide their sum by
\(T^2D^2\). Every admissible lift satisfies
\(|v-Dt_i|\le L\), including the extra SVP lifts. Each edge cost is
at most \(T^2L^2\) and a path contains \(n\) coefficient edges.
Thus comparisons, predecessors and output coordinates all have
polynomial bit complexity. Given the original rational ideal basis,
one linear solve also returns the integer coordinates of the answer
in that basis.

Finally, suppose the input consists only of a fractional ideal basis.
Compute the least positive integer \(w\) clearing its denominators, and
put \(H=[R:wI]\), obtained from an integral determinant. A rational
prime \(p\) supports \(I\) exactly when \(p\mid wH\). Indeed, if
\(p\mid w\), minimality of \(w\) implies some input basis coefficient
is nonintegral at \(p\), so \(I\) is nonintegral there. For \(p\nmid w\),
multiplication by \(w\) is a local unit and \(p\mid H\) exactly when
some valuation of \(I\) above \(p\) is positive. Both \(w\) and \(H\)
have polynomial bit length by denominator clearing and the determinant
bound. Trial division of \(wH\), removing all powers of a divisor when
it is found, finishes after trying integers at most the largest
supporting rational prime, which is at most \(M\). The case \(wH=1\)
requires no factorization.

For each resulting \(p\), factor \(X^n+1\bmod p\) by deterministic
Berlekamp factorization in time polynomial in \(n,p\). At \(p=2\)
the only factor is \(X+1\). The distinct factors \(g\) give exactly
the primes \(P=(p,g(\zeta))\). This follows from
\(R/pR=\F_p[X]/(X^n+1)\). Compute \(v_P(wI)\) by testing
\(wI\subseteq P^k\) for \(1\le k\le\lfloor\log_2 H\rfloor\), a valid
bound since \(P^k\) has index at least \(2^k\). Subtract
\(v_p(w)\) for odd \(p\), or \(n v_2(w)\) at the totally ramified
prime. The remaining nonzero exponents are the desired \(e_P\).
All containment tests use polynomial-bit integer bases, since
\(\log [R:P^k]\le kn\log p\). There are at most \(n\) primes of \(R\)
above each prime divisor of \(wH\), and each recovered \(|e_P|\) is
at most \(\log_2 H+n\log_2 w\). It follows that \(\log(2M)\) is
polynomially bounded in the input length.
This proves the claimed deterministic bit bound
\(M^{O(1)}\poly(n,\beta)\) in Theorem~\ref{ref:decoding-theory:thm:main} for an
unfactored input basis as well.

\subsection*{A faster update for one minimizing vector}

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:decoder-transform}{}\label{ref:decoding-theory:prop:decoder-transform}
Put \(G=\prod_pG_p\), \(\Delta=\prod_p\Delta_p\), and \(W=|\Delta||G|\le M^2\).
Given the local quotient data, one closest vector to a rational target
or one shortest nonzero vector can be found in \(O(nW)\) operations on quotient tuples and
polynomial-bit numbers.
\end{refDecodingTheoryproposition}

\begin{proof}
Fix \(i\) and the offset tuple \(\delta\in\Delta\). With
\(k_p=\lfloor i/h_p\rfloor\), the integrality tests
\eqref{ref:decoding-theory:eq:decoder-syndrome} force \(y_i\equiv p^{b_p}\delta_{p,k_p}\bmod
p^{b_p}\). The Chinese remainder theorem gives one residue \(r\bmod D\).
For \(y_i=r+Dk\) the syndrome increment is \(v+kg\), where
\[
 v_p=\frac{r-p^{b_p}\delta_{p,k_p}}{p^{b_p}}[\xi_p^{k_p}],
 \qquad g_p=\frac{D}{p^{b_p}}[\xi_p^{k_p}].
\]
Write \(m\) for the additive order of \(g\). On each cycle
\(s+\langle g\rangle\), let \(a_l\) be the cost at \(s+lg\), with
infinite cost at unreachable states. For \(\theta=(Dt_i-r)/D\), the
minimum at \(s+v+jg\) equals
\[
 \min_{\substack{0\le l<m\\ z\in\Z}}
       \{a_l+D^2(j-l+mz-\theta)^2\},\qquad 0\le j<m.
\]
Choose \(b\in\Z\) nearest to \(\theta/m\) and put \(\alpha=\theta-mb\).
Since \(|j-l-\alpha|<3m/2\), the three centers \(c=l+\alpha+um\),
\(u=-1,0,1\), suffice for each finite \(a_l\). Subtracting \(D^2j^2\)
leaves lines of slope \(-2D^2c\) and intercept \(a_l+D^2c^2\).
Their centers and the queries are ordered, so the lower-envelope
algorithm takes \(O(m)\) operations and stores a minimizing \((l,u)\)
at each output. The recovered coefficient is
\(r+D(j-l+m(b-u))\). See Section~\ref{ref:decoding-theory:sec:basis-trellis} for the
envelope construction \cite{ref:decoding-theory:distance}.

For SVP use this update on prefixes whose nonzero flag is true. For
fixed offsets the all-zero prefix determines every partial sum, so at
most one syndrome tuple has a reachable false flag. From that
tuple try each \(k_0\bmod m\). In \(r+Dk_0+Dm\Z\) the coefficient
zero, when present, preserves the false flag. A cheapest nonzero
coefficient leads to the true flag and is obtained by rounding,
using either neighbor \(\pm Dm\) if zero is closest. This adds \(O(m)\)
work per offset tuple.

Translation by \(v\) bijects input and output cycles. Their lengths
sum to \(|G|\), and repeated addition of \(g\) with a visited table
lists them in that many steps. Including block starts and ends thus
costs \(O(W)\) per coordinate. Since \((L/D)g=0\), the progression
spacing \(Dm\) is at most \(L\). The earlier bit bounds apply to lifts
and costs, and the envelope uses exact rational comparisons.
\end{proof}

\section{NTRU-form graphs near a subfield}\hypertarget{ref:decoding-theory:sec:graph}{}\label{ref:decoding-theory:sec:graph}

For an integer \(Q\ge2\) and \(h\in R/QR\), consider the graph
\[
 \Gamma_h(Q)=\{(x,y)\in R^2:y\equiv hx\pmod{QR}\}
\]
with squared norm \(q_0(x)+q_0(y)\). This is the dyadic NTRU lattice
form up to a signed interchange of the two coordinates \cite{ref:decoding-theory:pqgraph}.

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:graph-subfield}{}\label{ref:decoding-theory:prop:graph-subfield}
Let \(d\mid n\), \(k=n/d\), \(S=\Z[\zeta^k]\), and let
\(b\in S/QS\). Put \(U=(h-b)(R/QR)\) and \(H=|U|\). In the displayed
coordinates, given \(h,b\), deterministic exact SVP and arbitrary
rational-target CVP take \(2^{O(d)}H^{O(1)}\poly(\beta)\) bit
operations. Given only \(h,Q,d\), the same bound holds with
\(H=\min_{b\in S/QS}|(h-b)(R/QR)|\), including for composite \(Q\).
\end{refDecodingTheoryproposition}

\begin{proof}
Put \(L=\Gamma_h(Q)\), \(E=\Gamma_b(Q)\) and \(N=L\cap E\).
On each of \(L,E\) the label \((x,y)\mapsto(h-b)x\bmod Q\) is onto
\(U\), since every \(x\in R\) occurs. Its kernel in each lattice is
\(N\), so both indices equal \(H\). The power-basis decomposition
\(R=\bigoplus_{i=0}^{k-1}\zeta^i S\) is orthogonal. Since \(b\) acts
within each block, \(E\) is an orthogonal sum of \(k\) lattices \(E_i\)
of integer dimension \(2d\).

Use Smith normal forms to obtain the label maps and representatives
\(c\) of \(L/N\), including \(0\). For each \(c\) solve the closest
point problem to \(t-c\) in \(N\). In each block \(E_i\) and for
each attainable label, its inverse image is a computable translate of
\(N\cap E_i\). Exact CVP in dimension \(2d\) gives the least squared
distance to the projected target and a realizing point in
\(2^{O(d)}\poly(\beta)\) time \cite{ref:decoding-theory:mv}. A dynamic program over \(U\)
adds the block labels and their least costs. At total label zero the
block witnesses sum to a point of \(N\), and adding \(c\) gives the
candidate in \(L\). Minimize over all \(c\). For SVP take \(t=0\).
In the zero coset keep a flag recording use of a nonzero block. At
zero label the cheapest nonzero block choice is obtained by exact SVP
on \(N\cap E_i\). A nonzero label already excludes the zero vector.
All other cosets exclude zero automatically. There are at most
\(kH^2\) local searches and \(O(kH^3)\) label transitions overall.

It remains to find a comparison when only \(h\) is given. The inverse
image \(D\subset R\) of any ideal of \(R/QR\) satisfies \(QR\subseteq
D\subseteq R\). The ideal \(A=QD^{-1}\) is integral, contains \(QR\)
and has \(\N(A)=[D:QR]\). Conversely any such \(A\) gives
\(D=QA^{-1}\). For a budget \(B\), Lemma~\ref{ref:decoding-theory:lem:bounded-ideal-list}
lists every integral \(A\) of norm at most \(B\), since
\(M(A)\le\N(A)\). Retain the candidates with \(\N(A)\le B\) and
\(QR\subseteq A\subseteq R\). For each candidate, solve
\(h\in S+QA^{-1}\) by integer linear algebra using any lift of \(h\).
A solution supplies \(b\in S\) with \((h-b)(R/QR)\subseteq D/QR\).
Conversely the image ideal of every suitable \(b\) occurs in the list.
The least successful \(\N(A)\) is therefore the optimal \(H\).
Doubling \(B\) from one until success takes
\(H^{O(1)}\poly(\beta)\) time without factoring \(Q\).
\end{proof}

For a split prime \(Q=p\equiv1\bmod 2n\), the CRT identifies \(R/pR\)
with \(\F_p^n\), and \(H=p^s\) where \(s\) counts the transform slots on
which \(b\) and \(h\) differ. Given a primitive \(2n\)-th root modulo
\(p\), the best \(b\) for this \(d\) is computable in polynomial bit
time. Partition the \(n\) roots into fibres of \(\omega\mapsto\omega^k\).
Elements of \(S/pS\) are constant on each fibre, and interpolation
realizes every assignment of \(d\) fibre values. Choose a most frequent
value independently in each fibre. Thus \(d+s\log p=O(\log^2(2n))\)
gives quasipolynomial exact decoding. This recognition uses the
public multiplier in the displayed coordinates. For \(Q=2^a\), the
optimal \(H\) is also computable in polynomial bit time. The ideals
between \(QR\) and \(R\) form the chain
\((1-\zeta)^jR\), \(0\le j\le an\). Binary search for the largest \(j\)
such that \(h\in S+(1-\zeta)^jR\), giving \(H=2^{an-j}\).

For uniform \(h\in R/pR\), the fraction within \(s\) slots of such a
multiplier is at most
\[
 p^{d-n}\sum_{j=0}^s \binom{n}{j}(p-1)^j.
\]
Equality holds if \(2s<k\), since two distinct fibre assignments differ
on at least \(k\) slots and their Hamming balls are disjoint. For a
public key generated as a quotient of short polynomials, the relevant
frequency depends on its key-generation distribution.

\subsection{Two complementary slopes at an odd modulus}
\hypertarget{ref:decoding-theory:sec:slope-graphs}{}\label{ref:decoding-theory:sec:slope-graphs}

Let \(Q\ge3\) be odd and suppose \(h^2=1\) and \(\bar h=-h\) in
\(R/QR\). In each prime-power CRT component the multiplier is either
\(+1\) or \(-1\), and conjugation interchanges the choices. Write
\(\Gamma=\Gamma_h(Q)\) and \(A=(Q,h-1)\), using any integral lift of
\(h\). The ideals \(A\) and \(\bar A=(Q,h+1)\) are comaximal and
\(A\bar A=QR\). Indeed, \(h-1\) and \(h+1\) differ by a unit modulo
\(Q\), and their product vanishes modulo \(Q\).

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:two-slope-graph}{}\label{ref:decoding-theory:prop:two-slope-graph}
One can decide in deterministic polynomial time which of the following
holds for the squared minimum of \(\Gamma\).
\begin{enumerate}
\item If \(A=aR\), choose \(a\bar a=Q\) and put \(k=a^2\bmod 2R\).
If \(k\) is a monomial, then \(\Gamma\) with its metric divided by \(Q\) is cubic and its
minimum in the original metric is \(Q\). Otherwise the minimum is
\(2Q\). In both cases one can list every shortest vector in polynomial
time.
\item If \(A\) is nonprincipal, every nonzero graph word has squared
length at least \(3Q\).
\end{enumerate}
In the cubic case coordinate rounding solves arbitrary-target CVP.
For every principal \(A\), CVP reduces to two binary graph lattices
over a cyclotomic ring of half the degree.
\end{refDecodingTheoryproposition}

\begin{proof}
Form the Hadamard coordinates \(u=y-x\), \(v=y+x\). The graph
condition at the two CRT factors and the integrality of the inverse map
give precisely
\[
 u\in A,\qquad v\in\bar A,\qquad u\equiv v\pmod{2R},\qquad
 q_0(x)+q_0(y)=\tfrac12\bigl(q_0(u)+q_0(v)\bigr).
\]
Since \(A\) has odd index, \(A\cap2R=2A\), and likewise for \(\bar A\).
If both coordinates are nonzero, their average squared length is at
least \(\mu(A)=\mu(\bar A)\). If just one is nonzero, the parity
condition gives length at least \(2\mu(A)\) in the graph. This value
is attained by taking twice a shortest word in one coordinate. Hence
\(\mu(A)\le\mu(\Gamma)\le2\mu(A)\). Lemma~\ref{ref:decoding-theory:lem:selfdual-class}
applied to \((A,q_0/Q)\) gives the nonprincipal bound.

The same lemma and the prescribed-generator test on \((A,Q)\) decide
principality and produce \(a\) with \(a\bar a=Q\)
\cite[Theorem~1.3]{ref:decoding-theory:lenstra}. Set \(u=as\), \(v=\bar a t\). Both
generators are units modulo two, and \(a/\bar a\equiv a^2=k\).
Thus the remaining condition is \(t\equiv ks\pmod{2R}\), and graph
energies are \(Q/2\) times \(q_0(s)+q_0(t)\). This is the classical
binary Construction~A applied to a double circulant code \cite{ref:decoding-theory:forney}.
The map applies to arbitrary rational targets by linearity.

If \(k\) is a monomial, rotate \(t\) by its inverse. Each paired
coordinate now has equal parity, and its half-sum and half-difference
are independent integers. Their squared norm is the original graph
energy divided by \(Q\), proving cubicity and the rounding assertion.
For general \(k\), evaluation at \(X=1\) in \(\F_2\) gives \(k(1)=1\)
because \(k\) is a unit. Every word in the binary lift therefore has
even squared length. A word of length squared two must consist of one
signed coordinate unit in each half, since multiplication by \(k\)
is invertible modulo two. It exists exactly when \(k\) is a monomial. The word
\((s,t)=(2,0)\) always has squared length four. Listing integer
vectors of squared length at most four uses \(O(n^4)\) candidates and
gives the whole shortest shell after the congruence test.

Finally, squaring in characteristic two gives
\(k\in\F_2[\zeta^2]\), so the even and odd coefficient indices give
two orthogonal copies of a graph of integer dimension \(n\). More
generally, if a monomial multiple of \(k\) lies in
\(\F_2[\zeta^{n/d}]\), rotating one coordinate gives \(n/d\) blocks
of dimension \(2d\). Exact CVP then takes
\(2^{O(d)}\poly(\beta)\) time \cite{ref:decoding-theory:mv}.
\end{proof}

For a split prime \(p\), assign \(+1\) on the designated Jacobi
half-set of Theorem~\ref{ref:decoding-theory:thm:jacobi-half} and \(-1\) on its
complement. The Jacobi generator \(a=\sum_z\chi(z)\chi(1-z)\)
reduces to \(\chi(1/2)^2\) modulo two, since \(z\mapsto1-z\)
pairs every other summand. Hence the graph rounds exactly. Any
prescribed generator differs by a root of unity, which only rotates
\(k\). For a product of split prime powers one can choose a Galois
translate of the Jacobi half independently at each prime. Multiplying
the corresponding powers of their generators gives a monomial modulo two.
The algorithm itself uses only \(Q,h\) and ideal linear algebra.

For all these examples the optimal image size \(H\) in
Proposition~\ref{ref:decoding-theory:prop:graph-subfield} is \(Q^{n/2}\) for every proper
standard subfield. At each split prime power the slots \(j,j+n\)
have opposite signs, also after any odd Galois multiplier. Every
proper standard subfield gives the same value at both slots. Its
difference from \(h\) is a unit in at least one slot of each pair,
as two is invertible. Multiplying the local image sizes gives the
lower bound, and the constant multiplier \(1\) attains it.

\begin{refDecodingTheorycorollary}\hypertarget{ref:decoding-theory:cor:orthogonal-slope-graph}{}\label{ref:decoding-theory:cor:orthogonal-slope-graph}
Let \(a,b\) be coprime integers, put \(D=a^2+b^2\), and suppose
\(\gcd(abD,Q)=1\). Suppose \(h\) takes the slopes \(b/a\) and
\(-a/b\) on complementary conjugate CRT factors modulo \(Q\).
If \(A=(Q,ah-b)\) is principal, exact SVP takes
\((2n)^{\lfloor D^2/2\rfloor}\poly(\beta)\) bit operations. Thus
each fixed pair of slopes gives polynomial time for arbitrary \(Q\).
The Jacobi choices above still have optimal image size \(Q^{n/2}\),
since the two slopes differ by the unit \(D/(ab)\) modulo \(Q\).
\end{refDecodingTheorycorollary}

\begin{proof}
The prescribed-generator test supplies \(g\) with \(A=gR\) and
\(g\bar g=Q\). Put \(ay-bx=gs\) and \(ax+by=\bar g t\). The
original graph has squared metric \(Q(q_0(s)+q_0(t))/D\) on
\[
                   t\equiv ks\pmod{DR},\qquad
             k=(b/a)g/\bar g\bmod DR .
\]
Indeed the inverse transformation divides \(a\bar g t-bgs\)
and \(ags+b\bar g t\) by \(D\), and \(a\) is a unit modulo \(D\).
Here \(k\bar k=-1\bmod DR\), so \((s,t)\mapsto(-\bar t,\bar s)\)
preserves the congruence and interchanges the two squared lengths.
For the centered coefficient lift \(k_0\) of \(k\), the words
\((0,D)\) and \((1,k_0)\) give the upper bound
\(B=\min(D^2,1+q_0(k_0))\) on \(q_0(s)+q_0(t)\).
A shortest word can therefore be chosen with \(q_0(s)\le B/2\).
Keep \((0,D)\) as a candidate. For each nonzero \(s\) through this
bound, round the coefficients of \(ks\bmod DR\) to their least
absolute representatives to obtain an optimal \(t\). There are
\(O((2n)^{\lfloor B/2\rfloor})\) such \(s\), since each is a sum
of at most \(\lfloor B/2\rfloor\) signed coordinate units. Enumerating
its coefficients within the remaining squared-length budget costs
polynomial time per vector. The inverse transformation recovers the
shortest graph word.
\end{proof}

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:sparse-slope-graphs}{}\label{ref:decoding-theory:prop:sparse-slope-graphs}
Let \(h\in R/QR\) be arbitrary at an odd modulus. Suppose there is a
two-slope multiplier \(h_0\) of Proposition~\ref{ref:decoding-theory:prop:two-slope-graph}
such that \(|(h-h_0)(R/QR)|\le H\). For a cubic center
\(\Gamma_{h_0}(Q)\), exact SVP and arbitrary-target CVP in
\(\Gamma_h(Q)\) take \(H^{O(1)}\poly(\beta)\) bit operations. For a
center with principal constituent, exact SVP takes
\(H^{O(1)}(2n)^{O(\log(2H))}\poly(\beta)\). For the prescribed
orthogonal slopes of Corollary~\ref{ref:decoding-theory:cor:orthogonal-slope-graph}, the
latter exponent is \(O(D^2\log(2H))\). Each bound includes finding
the center from \(h,Q\).
\end{refDecodingTheoryproposition}

\begin{proof}
List the ideals \(QR\subseteq J\subseteq R\) of index
\([J:QR]\le H\) by enumerating the integral ideals \(QJ^{-1}\) of
norm at most \(H\), as in Proposition~\ref{ref:decoding-theory:prop:graph-subfield}.
For each, enumerate \(\delta\in J/QR\) by Smith form and test the
required slope and generator conditions on \(h_0=h-\delta\).
This takes \(H^{O(1)}\poly(\beta)\) time and includes the actual image
ideal of any admissible difference. A doubling search also works when
the budget is unknown.

Write \(L=\Gamma_h(Q)\), \(E=\Gamma_{h_0}(Q)\), and \(N=L\cap E\).
The image of \((h-h_0)x\bmod QR\) has order \(H_0=[L:N]=[E:N]\le H\).
In the cubic coordinates of \(E\), the coset and label algorithm of
Proposition~\ref{ref:decoding-theory:prop:graph-subfield} uses \(2n\) orthogonal lines
and a label group of order \(H_0\), proving the first bound.

For the principal case the rational similarity above identifies \(E\)
with a lattice \(D\Z^m\subseteq C\subseteq\Z^m\), where \(m=2n\) and
\(D=2\) for the sign slopes. Write \(N'\subset C\) for the image
of \(N\). If \(H_0\ge2^m\), exact SVP in dimension \(m\) already
takes \(H_0^{O(1)}\poly(\beta)\) time \cite{ref:decoding-theory:mv}. Otherwise put
\(l=1+\lfloor\log_2 H_0\rfloor\le m\). Two subset sums of
\(De_1,\ldots,De_l\) coincide modulo \(N'\), since \([C:N']=H_0\).
Their difference is nonzero and has squared length at most \(B=D^2l\).

Smith form supplies representatives \(c\) for the \(H_0\) cosets of
\(N'\) in the transformed \(L\). Round \(-c\) coordinatewise to
\(z\in\Z^m\). If \(c+w\) in this coset has squared length at most
\(B\), then \(w\in N'\subseteq\Z^m\) and
\(\|w-z\|\le\|w+c\|+\|z+c\|\le2\sqrt B\).
Enumerate \(w=z+v\) for integer \(v\) of squared length at most
\(4B\), test \(w\in N'\), and retain the shortest nonzero \(c+w\).
The signed-unit count in the preceding proof gives the claimed bound.
\end{proof}

\section{A rational certificate for the shell bound 1.23}
\hypertarget{ref:decoding-theory:app:certificate}{}\label{ref:decoding-theory:app:certificate}

\begin{refDecodingTheoryproposition}\hypertarget{ref:decoding-theory:prop:certified-shell}{}\label{ref:decoding-theory:prop:certified-shell}
The conclusions of Theorem~\ref{ref:decoding-theory:thm:denominator-shell} hold whenever
\([R:D]<(123/100)^n\). In particular, deleting any \(v\) checks from the
Jacobi half-set preserves all its shortest vectors if \(p^v<(123/100)^n\).
\end{refDecodingTheoryproposition}

\begin{proof}
The auxiliary-function method for small traces of totally positive
algebraic integers uses norms of integer polynomials evaluated at the
element \cite{ref:decoding-theory:smyth}. Here its denominator gives a quantitative version
of that norm constraint. Use the first mixed degree \(d\), its subfield
\(F\) of degree \(d/2\), and \(C=A(x)\cap O_F\) from
Section~\ref{ref:decoding-theory:sec:shells}. Put \(H_d=[O_{\Q(\zeta_{2d})}:A(x)]\) in this
degree and \(z=H_d^{-4/d}\). Let \(w\) be one of the two nonzero
components of \(x\) and \(b=w\bar w\). Its conjugates are positive and
have arithmetic mean \(q_F(w)\).

For an integer polynomial \(P\) of degree \(k\) with \(P(b)\ne0\),
the ideal \(P(b)(C\bar C)^k\) is integral. Indeed \(Cw\subset O_F\)
gives \(bC\bar C\subset O_F\), and \(C\bar C\) is itself integral.
Since \([O_F:C]\le H_d\), taking norms and then the \(2/d\)-th power
gives
\[
                   \operatorname{GM}|P(b)|\ \ge\ z^k .
\]
Here and below the geometric mean runs over the embeddings of \(F\).
Assume \(H_d^{1/d}<123/100\) and \(q_F(w)\le1/2\). Applying this bound
to \(P(t)=t\) excludes \(b=1/3\) because \(z>(100/123)^4>1/3\).
The quadratic \(Q(t)=5t^2-5t+1\) cannot vanish at \(b\). Either root
generates \(\Q(\sqrt5)\), which ramifies at 5, whereas the dyadic
cyclotomic field and all its subfields are unramified there.

Suppose \(b\ne1/2\). Define
\[
       h(t)=\frac{279+2t}{280},\qquad
       S(t)=\frac{t^{24}|2t-1|^4|Q(t)|\,|3t-1|}{h(t)^{7967}} .
\]
Applying the norm bound to each of the four nonvanishing factors in the
numerator gives a geometric mean of at least \(z^{24+4+2+1}=z^{31}\).
The affine function \(h\) gives
\(\operatorname{GM} h(b)\le h(q_F(w))\le h(1/2)=1\).
We obtain
\(\operatorname{GM} S(b)\ge z^{31}>(100/123)^{124}\).
We now verify the contradictory pointwise bound
\[
                       S(t)<(100/123)^{124}\qquad(t\ge0).
\]

Away from its zeros the logarithmic derivative of \(S\) is
\[
 L(t)=\frac{24}{t}+\frac{8}{2t-1}+\frac{10t-5}{Q(t)}
                 +\frac{3}{3t-1}-\frac{15934}{279+2t}.
\]
Its numerator over the common denominator has degree at most five.
Each column of the following table specifies an interval
\([a,b']=[j/10^6,(j+1)/10^6]\). The first two sign rows are evaluations
at its endpoints. Each interval avoids the poles of \(L\) and the turning
point \(1/2\) of \(Q\).
\[
 \begin{array}{c|rrrrr}
 j&229302&304458&381043&647674&816196\\ \hline
 \operatorname{sgn} L(a)&+&+&+&+&+\\
 \operatorname{sgn} L(b')&-&-&-&-&-\\
 k_j&98&47&90&96&98
 \end{array}
\]
These five disjoint sign changes exhaust the zeros of \(L\). The
function \(S\) vanishes at zero and at its numerator zeros, and tends
to zero at infinity. A positive global maximum thus belongs to one
of the five intervals. For a polynomial \(P\) put
\(M_P=\max(|P(a)|,|P(b')|)\). Each numerator factor is monotone on the
interval before taking absolute values. In each column direct rational
evaluation bounds \(S(t)\) from above by the left-hand side of
\[
  \frac{(b')^{24}M_{2t-1}^{\,4} M_Q M_{3t-1}}{h(a)^{7967}}
                  <\frac{k_j}{100}\left(\frac{100}{123}\right)^{124}.
\]
The displayed endpoints determine all entries by integer arithmetic after
clearing denominators. The accompanying script
\texttt{denominator\_auxiliary\_certificate.py} reproduces the signs
and all five upper bounds.

We conclude \(w\bar w=1/2\) whenever a component has cost at most
\(1/2\). For a mixed word of total cost at most one, both components
must therefore have cost exactly \(1/2\).
The quartic classification in Theorem~\ref{ref:decoding-theory:thm:denominator-shell} now
applies in full because its remaining numerical condition is
\(123/100<2^{3/8}\), equivalently \(123^8<8\cdot100^8\).
It gives the \(2n\) signed units and the possible \(4n\) quartic
vectors according to the same ideal-divisibility test. At a rational
endpoint the normalized denominator is an integer below \(123/100\),
so the only possibilities at positive squared length at most one are
\(\pm1\). Finally, deleting \(v\) checks gives an
odd-index overideal of index \(p^v\) after division by the Jacobi
generator, as in Proposition~\ref{ref:decoding-theory:prop:half-windows}.
\end{proof}

\clearpage
\endgroup
\begingroup
\chapter{Small Carries: algorithmic foundations and the gadget--ideal comparison}
\hypertarget{ref:small-carries}{}\label{ref:small-carries}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\g\relax
\newcommand{\g}{\mathbf g}
\let\V\relax
\newcommand{\V}{\mathcal V}
\let\ip\relax
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
\let\UnifiedDecoding\relax
\newcommand{\UnifiedDecoding}{}

\begin{quote}\small\noindent\textbf{Overview.}
An integer can have many representations modulo \(q\). Given a noisy
observation of its digits, how do we find a nearest representation
and count the ties? For binary weights \(1,2,\ldots,2^{n-1}\), with
\(n=\lceil\log_2 q\rceil\), we give an exact algorithm using
\(O(n^{3/2})\) arithmetic operations for every \(q\ge2\). Its running
time comes from a geometric fact. Once the represented integer is
fixed, each carry in a nearest word has at most six possible values.
The argument extends to any fixed base.

For an ideal in a dyadic cyclotomic ring the same question takes a
different form. We compute, from a basis, which partial congruences
the remaining coordinates can satisfy. This gives exact shortest and
closest vectors in \(\exp(O(\log^2 n))\) time, up to polynomial bit
cost, for products of \(O(\log n)\) signed prime ideal factors over
polynomial-size primes. The two search problems can behave quite
differently on the same ideal. We give a family with three-term
generators for which the closest-vector decision problem is NP-complete,
yet the signed rotations of the generator are precisely its shortest
vectors. The final sections compare the predicted search sizes with
exact computations and examine which vectors minimize for a uniformly
random ring multiplier.
\end{quote}

\noindent\textbf{Place in the reference.}
The complete shared proof fragments appear in Chapter~\ref{ref:decoding-theory}.
This chapter retains the additional algorithmic foundations and the
comparison between gadget carries and ideal residue states.

\section{What must one block tell the next?}
Imagine choosing the integer coordinates of a point nearest to a target
one at a time. A choice contributes a squared error immediately, but a
congruence may be settled only at the last coordinate. Two partial
answers can share one entry in a table if the same choices can follow
either of them with the same additional cost. Only their smaller cost
then matters. This observation underlies classical trellis decoding
\cite{ref:decoding-theory:forney}. The work in the two problems below is to find the data
that blocks must exchange and to prove a bound on their number.

Here is the form of the calculation we will use. Divide an ordered word
into adjacent intervals, starting from single blocks. A state at a cut
records what must pass between the two sides. An interval may also have
a label, for example a parity bit. Write \(D_I(a,b,h)\) for the least
cost on interval \(I\) with left and right states \(a,b\) and label \(h\).
An impossible entry has cost \(+\infty\). For adjacent intervals
\(I,J\), suppose a pair of partial solutions can be joined exactly when
their common state agrees and their labels obey a specified rule
\(\mathcal A(h_I,h_J,h)\). The cost of a join is the sum of the costs.
Then
\[
 D_{I\cup J}(a,b,h)=
   \min_{\substack{c,h_I,h_J\\\mathcal A(h_I,h_J,h)}}
       \bigl(D_I(a,c,h_I)+D_J(c,b,h_J)\bigr).
\]
Every feasible solution gives a pair on the right. Conversely an
attaining pair joins to a solution on the left. Induction from the
leaves proves the formula and stored choices recover a vector.
A chain with one fixed starting state and at most \(W\) states at each
cut costs \(O(NW^2)\) transitions for \(N\) blocks. A binary tree of
intervals costs \(O(NW^3)\) when the label alphabet has bounded size.
These counts are in addition to constructing the states and solving
the single blocks. If every representation is unique, adding the
products of child counts over tied choices also counts the minimizers.

For the power gadget we first choose the exact integer value represented
by all the digits. Within each such layer the state is an ordinary carry.
For an ideal we read blocks in an order determined by the dyadic field
tower. The state is a partial residue which the remaining blocks can
cancel. A parity label handles the prime above two. In the first
application the state bound comes from comparing a nearest point with
its neighbors. In the second it comes from indices of explicitly
computable sublattices. All stated bit bounds use rational inputs.

The same congruences lead to a distributional question. Two coupled
strings always admit the vectors coming from each string on its own.
How often does their interaction create a shorter word?
Section~\ref{ref:decoding-theory:sec:uniform-graph} counts such words by the ideal generated
by an input and its modulus. This leads to an exact answer for almost
every multiplier in a range where the modulus grows with the degree.

\paragraph{The lattice calculations used below.}
A lattice with rational basis matrix \(B\) consists of the vectors
\(Bz\) with \(z\) integral. The closest vector problem (CVP) minimizes
squared distance to a given point. The shortest vector problem (SVP)
minimizes squared distance to zero over nonzero lattice points. We use
two standard operations on integer matrices. Hermite normal form gives
a basis for the integer span of a list of columns. Smith normal form
diagonalizes an integer map by invertible integer changes of basis. It
therefore solves simultaneous integer equations, gives generators of
their kernel, and lists a finite quotient as a product of cyclic groups.
For example, to intersect two lattices with bases \(B,C\), clear
denominators and solve \(Bu=Cv\) in integers, then take the span of the
vectors \(Bu\) so obtained. These operations have polynomial bit cost.

Several blocks below are small Euclidean lattices in their own right.
The precise running times use the deterministic \(2^{O(h)}\) exact
lattice algorithm of Micciancio and Voulgaris in block dimension \(h\)
\cite{ref:decoding-theory:mv}, times a polynomial in the bit length. There is also a short
route to a quasipolynomial guarantee using ordinary basis reduction.
In a basis reduced by the Lenstra--Lenstra--Lovász algorithm \cite{ref:small-carries:lll} with parameter \(3/4\), the perpendicular
Gram--Schmidt vectors satisfy
\(\|b_i^*\|^2\le 2^{j-i}\|b_j^*\|^2\) for \(i\le j\).
In a prefix of length \(j\), project the target onto its span.
Rounding its coefficients successively from the last perpendicular
direction gives a point at squared distance at most
\(\tfrac14\sum_{i\le j}\|b_i^*\|^2\). The last integer coefficient
of any optimum must then be within \(2^{j/2}\) of its projected real
coefficient. Try those integers and solve the remaining prefix for
each shifted target, using a fresh rounding bound. For SVP at zero,
use \(\|b_1\|\) as the incumbent and require a nonzero prefix when
the suffix is zero. The same coefficient count applies. The product
over the levels is \(2^{O(h^2)}\), with polynomial-sized rational
arithmetic. This elementary substitute preserves quasipolynomial time
for polylogarithmic block dimensions. The sharper exponents stated
below use the cited bound.










\section{One lattice seen both ways}
Take a power of two \(n\ge2\), an integer \(b\ge2\), and \(q=b^n+1\).
Put \(R=\Z[X]/(X^n+1)\) and let \(\zeta\) be the class of \(X\). Here we use \(n\) digits, one fewer than the standard length for this modulus.
Evaluation at \(b\) induces an isomorphism
\[
                 R/(b-\zeta)R \ \simeq\ \Z/q\Z .
\]
Indeed, setting \(X=b\) in the presentation leaves the single integer
relation \(b^n+1=0\). Thus the gadget with residue zero is exactly
the ideal \((b-\zeta)R\) in the same Euclidean coefficient coordinates.

In the original digits, every interior cut has all \(q\) partial
residues. Each nonempty side contains a power of \(b\), a unit modulo
\(q\), and can attain any prescribed residue. For the same target and
ideal one can use at most six carry values per site. Let \(U\) be the
signed shift given by multiplication by \(\zeta\), put \(B=bI-U\),
and take \(u=s e_0\) for residue \(s\). A word is
\(u+Bz\) for an integer vector \(z\). Its continuous center in these
coordinates is \(c=B^{-1}(t-u)\). Comparing an optimum with \(z\pm e_i\)
gives \(\|B^{\mathsf T}B(z-c)\|_\infty\le(b^2+1)/2\).
The diagonal is \(b^2+1\), and the absolute off-diagonal row sum is
at most \(2b\). The argument of Lemma~\ref{ref:decoding-theory:lem:box} gives
\(\|z-c\|_\infty\le5/2\). Each squared digit error depends only on
two consecutive carries, including the signed wrap at the end.
Fixing the closing carry and running the chain therefore costs \(O(n)\)
arithmetic operations. The center itself takes \(O(n)\) operations by
solving the first-order cyclic recurrence. For \(b=2\) the original
residue table grows as \(2^n+1\).

For a general ideal such a binomial basis need not be available.
The next construction starts with the basis the reader is given and
computes the number of residue classes at every block boundary.

\section{Which ideals can we decode?}
Suppose an integer vector must satisfy a congruence modulo \(p\). To find the closest admissible vector to a target, one can read the coordinates in order and keep the cheapest partial answer for each of the \(p\) possible sums. A single prime ideal can impose many such congruences. The naive table then has one entry for every element of the whole residue field. Our starting question is how many of those entries can still matter halfway through the calculation.

Let \(n\ge2\) be a power of two and put
\[
  \zeta=e^{\pi i/n},\qquad R=\Z[\zeta]=\Z[X]/(X^n+1),\qquad K=\Q(\zeta).
\]
An ideal is a lattice of coefficient vectors closed under the signed shift given by multiplication by \(X\). We allow any full fractional ideal, given by a rational basis in these coordinates. The squared length of \(x=\sum_{j<n}x_j\zeta^j\) is \(q(x)=\sum_{j<n}x_j^2\). It also equals \(\Tr_{K/\Q}(x\bar x)/n\) because \(\Tr(\zeta^{i-j})=0\) when \(0<|i-j|<n\). The shortest vector problem (SVP) asks for a shortest nonzero vector. The closest vector problem (CVP) asks for a point minimizing \(q(x-t)\) for the given rational target \(t\). Throughout, \(\beta\) is the bit length of the basis and target. Quasipolynomial means \(\exp((\log\beta)^{O(1)})\).

Each fractional ideal has a unique product expansion in prime ideals, with signed integer exponents. The exponent \(v_P(I)\) records how many copies of \(P\) occur. A negative exponent means an inverse ideal. For an integral ideal its norm is its index in the ring. A prime over the ordinary prime \(p\) has norm \(p^f\), where \(f\) is its residue degree. To compare two fractional ideals it suffices to compare every prime exponent. Working locally at \(p\) means testing only the exponents over \(p\). An ideal \(J\) in a smaller field gives the ideal \(JR\) generated by its elements in \(R\); we say it \emph{extends} to \(JR\). Such an extension is easy to recognize geometrically in the standard subfields because its coefficient vectors are independent copies of \(J\). The next theorem allows additional congruences to link all the copies.

A prime ideal over \(p\) and its inverse both take \(p^{O(1)}\poly(\beta)\) time, for every splitting type. A fixed number of factors over primes of size \(n^{O(1)}\) takes polynomial time. With \(O(\log n)\) such factors, counted with multiplicity, the time is \(\exp(O(\log^2 n))\poly(\beta)\). In the last statement one may also multiply by \emph{any} ideal extended from degree \(O(\log^2 n)\) and any signed power of \(\pi\). The factors may overlap at the same prime.

One can describe a large class using rational primes alone. In degrees \(n\ge32\), allow arbitrary signed powers of every prime ideal above every odd \(p\) except
\[
                       p\equiv 1,31,63\pmod {64}.
\]
This is the degree-16 parent test. A degree-32 parent also covers the entire
class \(31\bmod64\). The degree-64 test covers 125 of the 128 odd classes
modulo 256. In each case the permitted primes have unrestricted size and
multiplicity. Add any power at two and further odd factors of cost \(X\).
Decoding takes \(X^{O(1)}\poly(\beta)\) at these fixed parent degrees.
For example, at \(n=1024\) one additional prime over \(12289\) breaks
the stabilizer of a product from the 29 classes and costs only \(12289\)
in \(X\). Section~\ref{ref:decoding-theory:sec:cost} proves the congruence criterion.

\paragraph{What earlier algorithms give.}
Pan, Xu, Wadleigh and Cheng descend a prime ideal to a smaller field and also treat ideals extended from one common subfield. Their statements include CVP \cite[Theorems 5 and 6, Remarks 4 and 6]{ref:decoding-theory:pan}. Porter, Mendelsohn and Ling develop common-subfield descent in more general cyclotomic fields \cite{ref:decoding-theory:porter}. The families above with no exceptional factors and no ramified remainder include the corresponding common standard-subfield cases in the dyadic tower. A single split check modulo \(p\) can also be decoded by the classical dynamic program on \(p\) partial sums \cite{ref:decoding-theory:forney}. The question here is what to do when one prime needs a large subfield, another needs a different grouping of coordinates, and the joint quotient is too large to list. One order of the coefficients makes all the local partitions contiguous. For each prime only the unfinished part of a single group of coefficients can contribute to the state. The binary condition at two admits an exact recursion in the same order.

Prime ideals and their inverses occur in worst-case to average-case reductions for ideal SVP \cite{ref:decoding-theory:felderhoff}. Those distributions use \emph{absolute ideal norm}. Our guarantee uses rational prime sizes and the variation of valuations. The two parameters differ already for a prime ideal of residue degree \(f\), whose norm is \(p^f\). Occurrence in a particular cryptographic distribution requires a separate argument. Liu, Feng and Pan prove that unrestricted exact decision-CVP is NP-complete even for principal ideals in this coefficient metric \cite{ref:decoding-theory:liu}. A uniform quasipolynomial bound for exact SVP on unrestricted fixed-rank dyadic cyclotomic modules remains open. Even on a single completely split prime of size \(2^{\Theta(n)}\), the algorithm below gives only an exponential worst-case bound.


\paragraph{All subsets of primes above one split prime.}
Write \(R=O_K\), let \(E\) be the standard subfield of degree \(2\le d<n\),
and fix \(P\) above a completely split rational prime \(p\).
Suppose \((f)=PJR\) for a fractional ideal \(J\) of \(E\), with
\(\big||\sigma f|^2/|N_{K/\mathbb Q} f|^{2/n}-1\big|\le 2^{-n-6}\)
at every embedding.
For every subset \(S\) of the Galois group, the coefficient basis of
\(I=\prod_{\sigma\in S}\sigma P\) suffices to recover all shortest words
and the complete ball about any rational target through squared radius
\(\eta\mu(I)\), for every fixed rational \(\eta\ge0\), in deterministic
\(n^{O_\eta(1)}2^{O_\eta(d)}\poly(\beta)\) time per ideal.
Indeed \(I=cAR\) with \(c=\prod_{\sigma\in S}\sigma f\) and
\(A=\prod_{\sigma\in S}(\sigma J)^{-1}\).
For a generator \(\tau\) of \(\operatorname{Gal}(K/E)\), put \(D=I/\tau I\).
Let \(t=c/\tau c\), so \(D=tR\). The hypothesis forces each
conjugate of \(t\bar t\) within \(4n2^{-n-6}\) of one. Each is a
product of at most \(n\) ratios of two numbers in
\([1-2^{-n-6},1+2^{-n-6}]\). In the real lattice
\(U=(D\bar D)\cap K^+\) every nonzero element has length at least
one. Indeed \(N(D\bar D)=1\); if \(b\in U\) is nonzero, then
\((b)\subseteq D\bar D\) gives \(|N(b)|\ge1\). The arithmetic and
geometric mean inequality gives the length bound in coefficient norm.
In a \(3/4\)-LLL-reduced basis of this rank-\(n/2\) lattice, every
Gram--Schmidt length is at least \(2^{-(n/2-1)/2}\) times the shortest
length. This follows by iterating the LLL inequality between adjacent
squared Gram--Schmidt lengths, starting at the first basis vector.
The above error is less than half this lower bound, so successive
nearest-integer rounding at target \(1\) returns \(t\bar t\).

For its return \(b\), check total positivity and \(bR=D\bar D\).
\href{https://arxiv.org/pdf/1706.07373\#page=2}{Lenstra and Silverberg,
Theorem~1.3} then decides in deterministic polynomial time whether
\(D=uR\) with \(u\bar u=b\), and supplies one such \(u\) if it exists.
Its associates with this absolute square differ by the \(2n\) roots
of unity. For each of those choices solve \(w=u\tau w\) by rational
linear algebra. For the true choice \(w=c\) is a solution, and the
ratio of any two nonzero solutions lies in \(E\). Check from the
basis that \(I=w A'R\), with \(A'=(I/w)\cap E\), and verify that
the ratios between the largest and smallest conjugates of \(w\bar w\)
above each embedding of \(E\) are bounded by \(C=2\).
The true choice passes because changing \(w\) by a scalar of \(E\)
rescales each fiber by a constant, and the original \(c\) is a
product of at most \(n\) factors with the displayed distortion.

Here is why the recovered coordinates give a complete list at an
arbitrary target. Average \(w\bar w\) over the embeddings above each
embedding of \(E\). The resulting metric on \(A'R\) is an orthogonal sum
of \(n/d\) copies of a rank-\(d\) lattice because the relative trace kills
the products between different powers of \(\zeta\). Call its squared
minimum \(\mu_0\). The measured bound on each fiber places the
original squared length, after multiplying back by \(w\), between
\(1/C\) and \(C\) times this reference length. A reference ball of
squared radius \(T\mu_0\), \(T=\eta C^2\), therefore contains the
entire requested physical ball after dividing the target by \(w\).
Use \(\eta=1\) at the origin first to compute the physical minimum.
Given a target, fix one nearest point in each reference block.
In any block where a candidate differs from that point, the triangle
inequality forces the candidate's squared distance from the target
block to be at least \(\mu_0/4\). At most \(\lfloor4T\rfloor\) blocks
can differ. Try their positions. In each, solve closest-vector problems
in the classes modulo \(1+\lfloor2\sqrt T\rfloor\) times the block
lattice. The distance between two distinct members of one class exceeds
the ball diameter. Thus the list includes every boundary point.
Multiply back by \(w\), compute the actual squared distances, and keep
precisely the points within the requested radius. For fixed \(T\) the
choices of positions cost a polynomial in \(n\), and the block
searches cost \(2^{O_T(d)}\poly(\beta)\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/STOPPING_THE_SCALAR_SEARCH_ON_AN_INVERSE_SPLIT_PRIME.md#all-masks-above-one-prepared-prime}{Construction at arbitrarily large primes.}

A separate density calculation concerns the frequency of shared
coordinates. Fix constants \(a>0\) and \(C,K_0>1\). It counts split
primes for which the lower ideal is integral with \(N_EJ\le e^{ad}\),
\(q(f)\le K_0p^{2/n}\), and the within-fiber distortion is at most
\(C\) for every subset product. For \(d=O(\log^2 n)\) the relative density among split primes in \([X,2X]\) is \(n^{-n}\exp(O_C(n))\), as \(X\to\infty\) at each fixed field before taking the limit in \(n\). The decoding
argument above is per ideal and uses no density estimate.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/NARROW_ARCHIMEDEAN_SPLIT_PRIME_SAMPLING.md#density-of-one-chart-for-every-mask}{Prime distribution and density calculation.}




\paragraph{Use of AI.} OpenAI Codex assisted with the mathematical arguments, literature comparisons, exact computation programs and preparation of the text.

\clearpage
\endgroup
\begingroup
\chapter{Values and lines in short cyclotomic lattice balls}
\hypertarget{ref:cyclotomic-balls}{}\label{ref:cyclotomic-balls}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\C\relax
\newcommand{\C}{\mathbb C}
\let\E\relax
\newcommand{\E}{\mathbb E}
\let\cE\relax
\newcommand{\cE}{\mathcal E}
\let\Jfun\relax
\newcommand{\Jfun}{\mathcal J}
\let\norm\relax
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}

\begin{quote}\small\noindent\textbf{Overview.}
For a rank-one lattice over \(\Z[\zeta_{2n}]\), with \(n\) a power of two, we give a quantum algorithm listing every nonzero vector of squared length at most \(1.733615\,(\det G)^{1/n}\). The input consists of the integral Gram matrix \(G\) and the matrix of the cyclotomic action. The running time is \(n^{O(\log n)}\) times a polynomial in the input bit length. One search recovers the Hermitian value of a word, and a second recovers its line over the half-degree field. Their sufficient conditions are complementary near the extremal measure for the ordinary Laguerre trace bound. An explicit stability estimate and an effective finite family of polynomial metrics allow the two searches to cover the entire ball, for every ideal class and every invariant metric.
\end{quote}

\section{The short ball}

When a lattice has enough symmetry, it can be easier to locate a shortest vector in stages. Suppose that multiplication by a primitive \(2n\)-th root of unity is given as an isometry of an \(n\)-dimensional lattice. A nonzero vector \(x\) then determines two objects of smaller complexity. Its squared length is the average of the conjugates of a totally positive number \(b\), called its Hermitian value. Its multiples by the half-degree subfield form a rational space of dimension \(n/2\). We give separate algorithms for finding these two objects and prove that at least one succeeds for every word in the following range.

\begin{refCyclotomicBallstheorem}\hypertarget{ref:cyclotomic-balls:thm:main}{}\label{ref:cyclotomic-balls:thm:main}
Let \(n\) be a power of two. In a \(\Z\)-basis of a rank-one \(\Z[\zeta_{2n}]\)-module let \(G\) be a positive definite integral Gram matrix, and let \(J\) be the integral isometry giving multiplication by \(\zeta_{2n}\). Write
\[
       g=(\det G)^{1/n},\qquad C=\frac{1733615}{1000000}.
\]
There is a bounded-error quantum algorithm that lists exactly the nonzero \(x\in\Z^n\) with \(x^{\mathsf T}Gx\le Cg\) in \(n^{O(\log n)}\operatorname{poly}(\beta)\) time, where \(\beta\) is the input bit length. In particular, if the squared minimum is at most \(Cg\), it returns every shortest vector. The construction also has a zero-error expected-time version with the same bound.
\end{refCyclotomicBallstheorem}

The module may be nonprincipal and the invariant metric may be arbitrary. A rank-one lattice in this setting can have squared minimum of order \(ng\). The theorem covers a fixed determinant range. Its immediate predecessor in this project is the ordinary scalar interpolation argument, whose optimized Laguerre parameter gives every fixed constant below \(1.7336105169846\ldots\). A shifted argument gives \(1.7342\) when the rational energy cap belongs to the real ideal of Hermitian values. Theorem~\ref{ref:cyclotomic-balls:thm:main} imposes no cap-membership condition. The numerical increase over the ordinary bound is about \(4.48\cdot10^{-6}\). The mechanism is that the line search succeeds near the equality case of the scalar estimate. We use the quantum canonical-filtration algorithm of \cite{ref:cyclotomic-balls:galactic}. The Laguerre equilibrium measure and its density are classical \cite{ref:cyclotomic-balls:cmoss}. The earlier interpolation bounds are from the working notes \cite{ref:cyclotomic-balls:trace,ref:cyclotomic-balls:shift}.

\subsection{Ideal coordinates and two tests}

Put \(K=\Q(\zeta_{2n})\), \(R=O_K=\Z[\zeta_{2n}]\), and let the bar denote complex conjugation. In the power basis, the normalized trace metric \(\av(z\bar z)=n^{-1}\Tr_{K/\Q}(z\bar z)\) is the ordinary squared coefficient length. Taking the powers of the given isometry on any nonzero rational vector supplies a field chart with physical lattice a fractional ideal \(I\). Invariance of the rational pairing gives \((ax,y)=(x,\bar a y)\) first for powers of \(\zeta_{2n}\), then for all \(a\in K\). The nondegenerate trace pairing therefore gives, by rational linear algebra, a totally positive \(\alpha\in K^+\) with
\[
  q(x)=\av(\alpha x\bar x),\quad b=\alpha x\bar x,\quad
  V=\alpha I\bar I,\quad g=(NV)^{1/n}.
\]
Here \(N\) on ideals means absolute ideal norm. The last equality follows by changing the power-basis covolume by \(NI\) and scaling each embedding metric by \(\sigma\alpha\). For \(A=(x)I^{-1}\) one has \((b)=VA\bar A\). The empirical law \(\mu\) of \(X=\sigma b/g\) over the \(n\) embeddings satisfies
\begin{equation}
             \E X\le C,\qquad \E\log X=\tfrac2n\log NA\ge0
             \quad\text{if }0<q(x)\le Cg.                    \hypertarget{ref:cyclotomic-balls:eq:moments}{}\label{ref:cyclotomic-balls:eq:moments}
\end{equation}
For independent draws \(X,X'\) from a probability law on the positive line define
\[
       \cE(\mu)=\E\log|X-X'|,\qquad
       \Jfun(\mu)=\E\log\max(X,X').
\]
An atom makes \(\cE=-\infty\). Every finite list of conjugates is atomic, but the degrees in the theorem are unbounded. A uniform algorithm requires tests that also cover the possible limits of these empirical laws.

Section~\ref{ref:cyclotomic-balls:sec:scalar} constructs scalar tests covering a neighborhood of each law of negative energy. Section~\ref{ref:cyclotomic-balls:sec:lines} lists half-degree lines when \(\Jfun<\log 2\) with fixed slack. Section~\ref{ref:cyclotomic-balls:sec:measure} proves a quantitative alternative under \eqref{ref:cyclotomic-balls:eq:moments}. The final section makes the cover effective and completes the lattice search.

\subsection{A filtration bound for polynomial evaluations}

For a Euclidean lattice \(M\) write \(\nd(M)=\operatorname{covol}(M)^{1/\operatorname{rank}_{\Z}M}\). The first nonzero term \(S\) of the canonical lattice filtration is saturated and semistable, with \(\nd(S)\le\nd(M)\). Semistability means that every nonzero sublattice of \(S\) has normalized determinant at least \(\nd(S)\). The filtration is invariant under all lattice isometries. On a marked dyadic module of fixed ring rank, Corollary~9.9 of \cite{ref:cyclotomic-balls:galactic}, with Lemma~9.6(c) and Corollary~1.5 there, computes the filtration and a certificate or reports failure. Each call succeeds with probability at least \(1/2\) and costs \(n^{O(\log n)}\operatorname{poly}(\beta)\). Positive rational Grams can be cleared of denominators without changing the filtration.

\begin{refCyclotomicBallslemma}[Evaluation]\hypertarget{ref:cyclotomic-balls:lem:eval}{}\label{ref:cyclotomic-balls:lem:eval}
Let \(M\) have a Hermitian coefficient metric over \(K\), averaged over its embeddings. Suppose a \(K\)-linear functional \(e\) sends \(M\) into a fractional ideal \(H\), and its embeddingwise operator norms are at most \(u_\sigma\) with the usual absolute value on the image. If
\[
                \nd(M)\,\GM_\sigma u_\sigma <(NH)^{1/n},
\]
then \(e\) vanishes on the entire first canonical term of \(M\).
\end{refCyclotomicBallslemma}
\begin{proof}
The scalar rotation preserves \(S\), so \(S\) is an \(R\)-module. If \(e(S)\ne0\), take the quotient by its saturated kernel with the orthogonal quotient metric. The quotient has field rank one and normalized determinant at most \(\nd(S)\) by semistability and multiplicativity of covolumes. On each one-dimensional embedding space the map scales lengths by at most \(u_\sigma\). Thus \(\nd(e(S))\le\nd(M)\GM u_\sigma\). But \(e(S)\) is a nonzero subideal of \(H\), of normalized determinant at least \((NH)^{1/n}\) in coefficient metric.
\end{proof}

\section{Finding a Hermitian value by interpolation}\hypertarget{ref:cyclotomic-balls:sec:scalar}{}\label{ref:cyclotomic-balls:sec:scalar}

Choose \(d=k+1\) distinct nonnegative rational nodes \(a_1,\ldots,a_d\). Write
\[
 P_i(t)=\prod_{j\ne i}(t-a_j),\qquad
 \Delta=\prod_{i<j}|a_i-a_j|,\qquad
 f(t)=\log\left(\sum_{i=1}^d P_i(t)^2\right)^{1/2}.
\]
The polynomials have no common zero. Thus \(f\) is continuous on \([0,\infty)\), is bounded below and grows as \(k\log t+O(1)\) at infinity. Our scalar test for this tuple is
\begin{equation}
                 H_{\mathbf a}(\mu):=-d^{-1}\log\Delta
                                 +\int f\,d\mu <0 .               \hypertarget{ref:cyclotomic-balls:eq:scalartest}{}\label{ref:cyclotomic-balls:eq:scalartest}
\end{equation}

\begin{refCyclotomicBallslemma}\hypertarget{ref:cyclotomic-balls:lem:scalaralgorithm}{}\label{ref:cyclotomic-balls:lem:scalaralgorithm}
For each fixed tuple and fixed slack in \eqref{ref:cyclotomic-balls:eq:scalartest}, a single canonical filtration gives a polynomial of degree at most \(k\) whose roots include every eligible scalar \(b\in V\).
\end{refCyclotomicBallslemma}
\begin{proof}
Use the module \(M=\bigoplus_{j=0}^k V^{-j}T^j\). Evaluation at \(b\in V\) lands in \(R\). Choose a positive rational approximation \(s\) to \(g\). At each embedding make the \(d\) polynomials \(P_i(T/s)\) orthonormal, then average the resulting squared norms. Evaluating the \(P_i\) at the nodes gives a diagonal matrix of absolute determinant \(\Delta^2\). The monomial evaluation matrix has absolute determinant \(\Delta\). Thus the coefficient determinant of the \(P_i\) has absolute value \(\Delta\). Including the powers of \(s\) and the ideal norms gives
\[
           \nd(M)=(s/g)^{k/2}\Delta^{-1/d},\qquad
           \log u_\sigma=f(\sigma b/s).
\]
At \(s=g\) the logarithm in Lemma~\ref{ref:cyclotomic-balls:lem:eval} is precisely \(H_{\mathbf a}(\mu)\). For the rational replacement, \(t f'(t)\) is bounded on \([0,\infty)\): it is a rational function with no pole there and limit \(k\). A bound can be computed by polynomial arithmetic. Consequently a fixed sufficiently small \(|\log(s/g)|\) preserves the slack uniformly in \(b\). Rational root comparisons give such an \(s\) with polynomially many bits. A nonzero polynomial from the first filtration term vanishes at every required \(b\). Factor over the given number field \cite{ref:cyclotomic-balls:landau} and retain the totally positive linear roots in \(V\) satisfying the mean bound.
\end{proof}

\begin{refCyclotomicBallsproposition}\hypertarget{ref:cyclotomic-balls:prop:negative}{}\label{ref:cyclotomic-balls:prop:negative}
Every law \(\mu\) on \([0,\infty)\) of bounded first moment and negative logarithmic energy has a tuple of distinct nonnegative rational nodes satisfying \eqref{ref:cyclotomic-balls:eq:scalartest}. Each tuple works on an open set of laws within a class of uniformly bounded mean.
\end{refCyclotomicBallsproposition}
\begin{proof}
Smooth \(\mu\) by adding an independent uniform variable on \([0,\epsilon]\), and denote the new law by \(\nu\). Write \(\cE(\mu,\nu)=\iint\log|x-y|\,d\mu(x)d\nu(y)\). We first claim
\begin{equation}
          \limsup_{\epsilon\downarrow0}
              \bigl(2\cE(\mu,\nu)-\cE(\nu)\bigr)\le\cE(\mu).
                                                                   \hypertarget{ref:cyclotomic-balls:eq:smooth}{}\label{ref:cyclotomic-balls:eq:smooth}
\end{equation}
At a fixed difference \(t=x-x'\), the two smoothed kernels are the averages of \(\log|t-\epsilon U|\) and \(\log|t+\epsilon(U-U')|\) for independent uniforms on \([0,1]\). Each differs from \(\log\max(|t|,\epsilon)\) by a bounded absolute constant. For \(|t|\le2\epsilon\) this follows by scaling and integration of the logarithmic singularity against a bounded density. Outside that interval the arguments are within constant factors of \(|t|\). Twice the first average minus the second converges to \(\log|t|\), including the value \(-\infty\) at zero. For \(0<\epsilon\le1\) an integrable upper bound is a constant plus \(\log(1+x+x')\). Reverse Fatou proves \eqref{ref:cyclotomic-balls:eq:smooth}. All smoothed energies are finite because \(\nu\) has density at most \(1/\epsilon\).

Choose \(\epsilon\) for which the expression in parentheses is negative. Draw \(a_1,\ldots,a_d\) independently from \(\nu\). They are almost surely distinct. The expected determinant term in \eqref{ref:cyclotomic-balls:eq:scalartest} is \(-(d-1)\cE(\nu)/2\). At \(t\) the largest product \(|P_i(t)|\) omits the nearest node. With \(D_t=\min_j|t-a_j|\),
\[
  f(t)\le\tfrac12\log d+\sum_j\log|t-a_j|+(-\log D_t)_+ .
\]
The exceptional event \(D_t=0\) has probability zero for fixed \(t\). The probability that \(D_t<r\) is at most \(\min(1,2dr/\epsilon)\), so integration bounds the last expectation by \(1+\log^+(2d/\epsilon)\). It follows that the expected objective is
\[
 \le d\bigl(\cE(\mu,\nu)-\tfrac12\cE(\nu)\bigr)
                     +O_{\epsilon,\mu}(\log(d+1)).
\]
It is negative for some finite \(d\). A nearby rational tuple still works. On a small compact neighborhood of distinct nodes, \(f(t)\) is uniformly bounded below, locally continuous in all variables and uniformly \(O(1+\log(1+t))\). These estimates justify the perturbation by dominated convergence. For fixed nodes the same bounds make \(\int f\,d\mu\) continuous under weak convergence with uniformly bounded means: the logarithmic upper tail tends to zero uniformly.
\end{proof}

\section{Finding a line without its Hermitian value}\hypertarget{ref:cyclotomic-balls:sec:lines}{}\label{ref:cyclotomic-balls:sec:lines}

Suppose \(n\ge4\). Let \(\tau\zeta=-\zeta\) and \(F=K^\tau=\Q(\zeta^2)\). The relative quotient \(a=x/\tau x\) determines \(xF\). In particular \(z=a\tau z\) defines just that line. Both the odd part of its denominator and its size at the complex embeddings depend on the unknown \(x\). The following test pays for the denominator without guessing an ideal.

For \(A=(x)I^{-1}\) set \(U=I/(\tau I)\), \(D=(\tau A)/(A+\tau A)\), and \(\delta=(ND)^{1/n}\). Ideal quotients here are products with the inverse. By taking valuations,
\begin{equation}
    NU=1,\qquad (a)=U\,\frac{\tau D}{D},\qquad D+\tau D=R .
                                                                  \hypertarget{ref:cyclotomic-balls:eq:ratioideal}{}\label{ref:cyclotomic-balls:eq:ratioideal}
\end{equation}
In particular \(D\) is integral and prime to 2. For a uniform embedding \(\sigma\), put \(Z=\log\sigma(b/\tau b)\), and let \(Z'\) be an independent copy. Its mean is zero. The quantity
\[
                P(xF)=\delta^2\exp\bigl(\tfrac14\E|Z-Z'|\bigr)
\]
depends only on the line: multiplication of \(x\) by \(f\in F^\times\) scales \(A,\tau A\) by the same ideal and \(b,\tau b\) by the same number. The mean absolute pairwise difference in this formula is often called the Gini mean difference.

\begin{refCyclotomicBallsproposition}\hypertarget{ref:cyclotomic-balls:prop:line}{}\label{ref:cyclotomic-balls:prop:line}
For each fixed \(c<2\) the marked input produces a bounded list containing every \(F\)-line with \(P(xF)\le c\). Moreover,
\begin{equation}
                         \log P(xF)\le\Jfun(\mu).                 \hypertarget{ref:cyclotomic-balls:eq:linebridge}{}\label{ref:cyclotomic-balls:eq:linebridge}
\end{equation}
The list is computed using finitely many fixed-rank filtrations in \(n^{O_c(\log n)}\operatorname{poly}(\beta)\) expected time.
\end{refCyclotomicBallsproposition}
\begin{proof}
We first construct two possible residues for \(a\). At the unique prime \(\mathfrak p=(\pi)\) above 2, \(\pi=1-\zeta\), one has \(U_{\mathfrak p}=R_{\mathfrak p}\). The automorphism \(\tau\) acts identically modulo \(2R_{\mathfrak p}\) by the power basis and localization. Thus \(a\equiv(\pi/\tau\pi)^v\bmod2R_{\mathfrak p}\), where \(v=v_{\mathfrak p}(x)\). The global unit \(\pi/\tau\pi\) squares to one modulo 2, since \(\pi^2-(\tau\pi)^2=-4\zeta\). Try the two parities of \(v\). Take an odd integer \(b_0>0\) clearing denominators of \(U\). Since \(b_0U+2R=R\), solve \(s\in b_0U\), \(s\equiv b_0(\pi/\tau\pi)^v\bmod 2R\), by integer linear algebra, and put \(r=s/b_0\). At \(\mathfrak p\) we have the chosen residue. At every odd prime, \(2\) is a unit and \eqref{ref:cyclotomic-balls:eq:ratioideal} shows \(a,r\in UD^{-1}\). Globally,
\begin{equation}
                          a-r\in2UD^{-1}                         \hypertarget{ref:cyclotomic-balls:eq:affine}{}\label{ref:cyclotomic-balls:eq:affine}
\end{equation}
on one public trial.

For \(k\ge1\) put \(d=k+1\) and \(M=\bigoplus_{j=0}^k(2U)^{-j}(T-r)^j\). Equation~\eqref{ref:cyclotomic-balls:eq:affine} puts \(M(a)\) in \(D^{-k}\), and constructing \(M\) only requires \(U,r\). Let \(m\in K^+\) be totally positive of geometric mean one. Use positive rational weights \(w_j\) and give \(P=\sum c_jT^j\) squared norm \(\av_\sigma\sum_j|\sigma c_j|^2(\sigma m)^j/w_j\). This is a rational trace metric. Translation by \(r\) has triangular determinant one and \(N((2U)^{-j})=2^{-nj}\). Thus
\[
   \nd(M)^2=2^{-k}\Big(\prod_jw_j\Big)^{-1/d},
   \qquad u_\sigma^2=\sum_jw_j e^{jL_\sigma},\qquad
   L_\sigma=\log\bigl(|\sigma a|^2/\sigma m\bigr).
\]
Lemma~\ref{ref:cyclotomic-balls:lem:eval} annihilates \(a\) when
\begin{equation}
  2\log\delta-\log2+
     k^{-1}\left(\E\log\sum_{j=0}^k w_j e^{jL}
                        -d^{-1}\sum_{j=0}^k\log w_j\right)<0.      \hypertarget{ref:cyclotomic-balls:eq:lineeval}{}\label{ref:cyclotomic-balls:eq:lineeval}
\end{equation}
Choose \(m=(\tau\alpha)/\alpha\), so that \(L=Z\) at the unknown word.

Let \(Q(u)\) be the increasing quantile function of \(Z\), \(0<u<1\). Ideal weights would have \(t_0=0\), \(t_j=\log w_j=-\sum_{i=1}^j Q(i/d)\). For each \(u\) the index \(j(u)=\lfloor du\rfloor\) maximizes \(t_j+jQ(u)\), since successive lines cross at the ordered quantiles. Ties cause no difficulty, and each index is used on a set of measure \(1/d\). Replacing the logarithm of the sum in \eqref{ref:cyclotomic-balls:eq:lineeval} by its largest exponent plus \(\log d\) therefore bounds the normalized bracket by
\begin{equation}
 \frac{\log d}{k}+\int_0^1\frac{j(u)}{k}Q(u)\,du
 \ \le\ \frac{\log d+\E|Z|}{k}+\tfrac14\E|Z-Z'|.                \hypertarget{ref:cyclotomic-balls:eq:gini}{}\label{ref:cyclotomic-balls:eq:gini}
\end{equation}
Indeed \(|j(u)/k-u|\le1/k\). Integrating \(Q(u)-Q(v)\) over \(v<u\) and using \(\int Q=0\) gives \(\int uQ(u)\,du=\E|Z-Z'|/4\).

The weights can be tried without a sample from \(Z\). On a qualifying line, Jensen gives \(\E|Z|\le\E|Z-Z'|\le4\log2\). Hence every interior quantile used above has absolute value at most \(4d\log2\) by Markov's inequality on either tail. Choose fixed \(k\) with \((\log d+4\log2)/k <\tfrac12\log(2/c)\), taking \(1<c<2\) without loss. We have \(|t_j|\le4kd\log2\). A fixed finite grid of positive dyadic rationals covers this range in logarithmic coordinates within \(k\log(2/c)/8\). Such perturbations change the normalized bracket by at most \(\log(2/c)/4\), so some tuple passes \eqref{ref:cyclotomic-balls:eq:lineeval}. Factor one nonzero polynomial from each first term and retain roots \(a\ne0\) satisfying \(a\tau a=1\). The kernel is spanned by \(1+a\) over \(F\) when \(a\ne-1\), and by \(\zeta\) otherwise. There are at most \(k\) roots per trial. Saturating each line inside \(I\) gives its full lattice of words.

Finally put \(T_\sigma=\log\sigma b\). Independent uniform \(\sigma,\rho\) give
\[
 \E|Z-Z'|\le\E|T_\sigma-T_\rho|+\E|T_{\sigma\tau}-T_{\rho\tau}|
            =2\E|T_\sigma-T_\rho|.
\]
Since \(ND\le NA\) and \((NA)^{2/n}=\exp(\E T_\sigma)/g\), the identity \(\max(s,t)=(s+t+|s-t|)/2\) proves \eqref{ref:cyclotomic-balls:eq:linebridge}. No independence of the two partners of one embedding is required.
\end{proof}

\begin{refCyclotomicBallscorollary}[Completing a prescribed value]\hypertarget{ref:cyclotomic-balls:cor:complete}{}\label{ref:cyclotomic-balls:cor:complete}
Let \(h\in K^+\) be totally positive. Set \(X_0=|N_{K/\Q}h|^{1/2}/NI\). If \(X_0^{2/n}\le c<2\) at a fixed \(c\), the same filtration procedure lists every \(x\in I\) satisfying \(x\bar x=h\) in expected \(n^{O_c(\log n)}\operatorname{poly}(\beta)\) quantum time.
\end{refCyclotomicBallscorollary}
\begin{proof}
At any solution \(NA=X_0\). Now take \(m=h/(\tau h)\) and \(w_j=1\), which gives \(L=0\) at every embedding. The sufficient inequality becomes \(d(\delta^2/2)^k<1\); fixed \(k\) suffices since \(\delta^2\le X_0^{2/n}\). Retain only roots with \(a\bar a=m\). On a resulting line \(wF\) take \(I'=w^{-1}I\cap F\) and \(h'=h/(w\bar w)\), checking \(h'\in F^+\). For a solution \(x=wf\), the new cofactor \(A'=(f)(I')^{-1}\) satisfies \((A')^{-1}=A^{-1}\cap F\), so \(A'R\) divides \(A\). Consequently \((N_FA')^{2/[F:\Q]}\le(NA)^{2/n}\). Enforce the same computable normalized cap on the putative cofactor at every child, including branches without solutions. Continue to degree two, where the Gaussian ideal is principal and an ordinary Gaussian norm equation finishes. Its required integer norm is at most \(c\). The search has constant branching and logarithmic depth. Apply the bit-length argument of Section~\ref{ref:cyclotomic-balls:sec:algorithm} with metric \(\av(z\bar z/h)\) and cap one.
\end{proof}

\section{The two tests cover every feasible distribution}\hypertarget{ref:cyclotomic-balls:sec:measure}{}\label{ref:cyclotomic-balls:sec:measure}

\begin{refCyclotomicBallstheorem}\hypertarget{ref:cyclotomic-balls:thm:law}{}\label{ref:cyclotomic-balls:thm:law}
If a probability law \(\mu\) on \([0,\infty)\) has \(\int x\,d\mu\le C=1.733615\) and \(\mathcal L(\mu):=\int\log x\,d\mu\ge0\), then
\[
           \cE(\mu)<-10^{-8}\quad\text{or}\quad
           \Jfun(\mu)<\log2-1/2500 .
\]
\end{refCyclotomicBallstheorem}

The extremal law for the ordinary trace bound has energy zero, but its maximum-log statistic is strictly below \(\log 2\). We quantify how much this statistic can move when the mean cap increases. Finite mean controls all positive logarithmic tails, and the log constraint bounds the absolute logarithmic moment. We may assume \(\cE(\mu)>-\infty\) throughout the proof.

\subsection{A weighted equilibrium estimate}

Let
\[
 c(v)=\sqrt e\,(1+v)^{(1-v)/2}v^{v^2/(2(1+v))},\qquad
 u=\arg\max_{v>0}c(v),\quad c_*=c(u).
\]
For \(\ell(v)=\log c(v)\) one has \(\ell''(v)=\log v/(1+v)^3\); the first derivative starts at \(1/2\), is negative at 1 and tends to zero from below. Thus the maximizer is unique. Set \(y=1/(1+u)\), \(s=\sqrt y\), \(\lambda=(1+u)/c_*\), and \(a=c_*(1-s)^2,\ b_+=c_*(1+s)^2\). Let \(\rho\) be the probability measure with density
\[
          \frac{\lambda}{2\pi x}\sqrt{(b_+-x)(x-a)}
                       \quad (a<x<b_+).
\]
This is the Laguerre equilibrium density, or the law of \(c_*\) times a mean-one Marchenko--Pastur variable of aspect \(y\) \cite[Section 5.2]{ref:cyclotomic-balls:cmoss}. It describes a deterministic extremal problem. The lattice input has no randomness assumption.

Write \(U(x)=\int\log|x-t|\,d\rho(t)\), and let \(\Psi(x)=2U(x)-\lambda x+u\log x\). The Cauchy transform is
\begin{equation}
       \int\frac{d\rho(t)}{z-t}
          =\frac{\lambda z-u-\lambda\sqrt{(z-a)(z-b_+)}}{2z},       \hypertarget{ref:cyclotomic-balls:eq:cauchy}{}\label{ref:cyclotomic-balls:eq:cauchy}
\end{equation}
with the square root asymptotic to \(z\) at infinity. Its jump gives the displayed density, the apparent pole at zero is removable, and its expansion begins with \(z^{-1}+c_*z^{-2}\). This verifies normalization and mean. The real boundary value of \eqref{ref:cyclotomic-balls:eq:cauchy} gives \(2U'(x)=\lambda-u/x\) in the support interior. Hence \(\Psi\) is constant there, say \(q_0\), and is continuous at the endpoints. Off the support its derivative is \(-\lambda\sqrt{(x-a)(x-b_+)}/x\) with the same branch. This is positive below \(a\) and negative above \(b_+\). Therefore
\[
             Q(x)=q_0-\Psi(x)\ge0,\qquad Q=0\quad\text{on }[a,b_+] .
\]

For the exact normalization of this estimate put \(x_\theta=c_*(1+y-2s\cos\theta)\) on \(0\le\theta\le\pi\). The measure becomes \(2\sin^2\theta\,d\theta/(\pi(1+y-2s\cos\theta))\). The Poisson kernel series gives its cosine moments
\[
 m_1=s/2,\qquad m_j=-(1-y)s^{j-2}/2\quad(j\ge2).
\]
Indeed its angular density is \((1-\cos2\theta)/[\pi(1-2s\cos\theta+s^2)]\). Expanding the logarithm of \(|x_\theta-x_\phi|\) by the Fourier series of \(\log|2\sin(t/2)|\) yields
\[
 U(x_\theta)=\log(c_*s)-2\sum_{j\ge1}m_j\cos(j\theta)/j,\quad
 \log x_\theta=\log c_*-2\sum_{j\ge1}s^j\cos(j\theta)/j .
\]
Abel regularization justifies the kernel expansion at a logarithmic singularity. The angular density is bounded, and the integrated series converges absolutely. Integrating once more gives
\begin{align*}
  \mathcal L(\rho)&=\log c_*-1-u\log(1-y),\\
  \cE(\rho)&=\log(c_*s)-y/2+(u^2/2)\bigl(\log(1-y)+y\bigr).
\end{align*}
Substitution of \(c(u)\) shows \(\cE(\rho)+u\mathcal L(\rho)=0\). In fact \(\mathcal L(\rho)=-(1+u)\ell'(u)=0\), so each term vanishes.

For \(\sigma=\mu-\rho\) put \(D=-\cE(\sigma)\), using the signed logarithmic energy. The cross-energy is finite since \(\rho\) has bounded, compactly supported density. Expanding \(D\), then integrating \(Q\), now gives the identity
\begin{equation}
    D+\cE(\mu)+\int Q\,d\mu
        =\lambda\left(\int x\,d\mu-c_*\right)-u\mathcal L(\mu).
                                                                   \hypertarget{ref:cyclotomic-balls:eq:variational}{}\label{ref:cyclotomic-balls:eq:variational}
\end{equation}
For \(x>b_+\), equation~\eqref{ref:cyclotomic-balls:eq:cauchy} also gives \(Q'(x)=\lambda\sqrt{(x-a)(x-b_+)}/x\). The numerical bounds below give \(b_+<6.2,\ \lambda>0.75\). Thus at \(x\ge9\), \(Q'(x)\ge\lambda(x-b_+)/x>2/x\), and
\begin{equation}
                          2\log^+(x/9)\le Q(x).                   \hypertarget{ref:cyclotomic-balls:eq:guard}{}\label{ref:cyclotomic-balls:eq:guard}
\end{equation}

\subsection{Controlling the larger of two embeddings}

Set \(K_0(x,z)=\log\max(x,z)\). This is the logarithmic interaction of the two radii after independent uniform rotations in the complex plane. For signed measures of total mass zero and finite absolute logarithmic moment, define \(\langle\omega,\eta\rangle_0=-\iint K_0\,d\omega\,d\eta\). It is a positive semidefinite form. In log-radius coordinates, the linear terms of \(\max(v,w)=(v+w+|v-w|)/2\) cancel. The remaining form is \(\int F_\omega(t)F_\eta(t)\,dt\), where the two functions are the cumulative signed masses in log-radius coordinates. This follows by integrating the indicator that \(t\) lies between \(v\) and \(w\).

Moreover \(D_0=\langle\sigma,\sigma\rangle_0\le D\). Indeed for \(v=\log x,w=\log z\),
\[
           K_0(x,z)-\log|x-z|
              =\sum_{j\ge1} e^{-j|v-w|}/j .
\]
Each summand is positive semidefinite on signed measures, because the Fourier transform of \(e^{-j|v|}\) is \(2j/(j^2+\xi^2)\). The series is integrable against \((\mu+\rho)^{\otimes2}\) by the finite energies and absolute log moments. Integration against \(\sigma^{\otimes2}\) proves the claim, including \(D\ge0\).

Take \(R_0=9>b_+\) and \(\eta=\rho-\delta_{R_0}\), where \(\delta_{R_0}\) is a point mass at that radius. Its squared norm is \(\log R_0-\Jfun(\rho)\). Expansion of \(\Jfun(\mu)\) at \(\rho\), followed by Cauchy--Schwarz, gives
\begin{align*}
 \Jfun(\mu)
 &=\Jfun(\rho)-2\langle\sigma,\eta\rangle_0-D_0
                        +2\int\log^+(x/R_0)\,d\mu(x)\\
 &\le \Jfun(\rho)+2\sqrt{D(\log 9-\Jfun(\rho))}+\int Q\,d\mu .
\end{align*}
Here the positive tail is controlled by \eqref{ref:cyclotomic-balls:eq:guard}. If \(\cE(\mu)\ge-10^{-8}\), equation~\eqref{ref:cyclotomic-balls:eq:variational} gives \(D+\int Q\,d\mu\le S=\lambda(C-c_*)+10^{-8}\). Therefore
\begin{equation}
     \Jfun(\mu)\le \Jfun(\rho)+2\sqrt{S(\log9-\Jfun(\rho))}+S .   \hypertarget{ref:cyclotomic-balls:eq:stable}{}\label{ref:cyclotomic-balls:eq:stable}
\end{equation}

\subsection{A reproducible enclosure}

The following bounds suffice for \eqref{ref:cyclotomic-balls:eq:stable}. The accompanying program \texttt{certificate.py} verifies them by outward-rounded ball arithmetic using Arb \cite{ref:cyclotomic-balls:arb}.
\[
\begin{array}{c@{\qquad}c}
1.73361051698<c_*<1.73361051699&
 0.75<\lambda<0.76\\
1/50<a<b_+<6.2&
 0.6879719657<\Jfun(\rho)<0.6880398527 .
\end{array}
\]
The derivative of \(\ell\) has opposite signs at \(0.31448086940763459\) and \(0.31448086940763460\). The program evaluates \(c(u)\) on that entire interval. To enclose \(\Jfun(\rho)\), divide \([0,\pi]\) into \(2^{19}\) equal cells. On each one enclose \(\log x_\theta\) and its mass \(p_i\) using the angular density above, evaluated with
\(1+y-2s\cos\theta=(1-s)^2+4s\sin^2(\theta/2)\).
The probability that the larger of two draws lies in cell \(i\) is \(p_i(p_i+2\sum_{j<i}p_j)\) since \(x_\theta\) is increasing. Summation of the interval products encloses the full double integral, including both draws in the same cell. The program uses 100-bit precision. In \eqref{ref:cyclotomic-balls:eq:stable} it even suffices to use \(0.6879<\Jfun(\rho)<0.6881\), putting the larger endpoint in the leading term and the smaller under the square root. The verified upper endpoint is below \(\log2-1/2500\). This proves Theorem~\ref{ref:cyclotomic-balls:thm:law}.

\section{A uniform algorithm for the full ball}\hypertarget{ref:cyclotomic-balls:sec:algorithm}{}\label{ref:cyclotomic-balls:sec:algorithm}

\subsection{Computing a finite family of tests}

Let \(\mathcal K_C\) be the laws on \([0,\infty)\) satisfying \eqref{ref:cyclotomic-balls:eq:moments}. This set is compact in the weak topology. Bounded mean gives tightness and passes to weak limits by lower semicontinuity. The log moment is upper semicontinuous on this class: truncate the logarithm from below at the origin and use the mean to control its positive tail uniformly. In particular the constraint \(\mathcal L\ge0\) passes to limits and rules out an atom at zero. The same argument on product measures shows that \(\Jfun\) is upper semicontinuous. Each scalar objective \(H_{\mathbf a}\) in \eqref{ref:cyclotomic-balls:eq:scalartest} is continuous there.

By Theorem~\ref{ref:cyclotomic-balls:thm:law} and Proposition~\ref{ref:cyclotomic-balls:prop:negative}, the open sets
\[
  \bigl\{\Jfun<\log2-1/5000\bigr\},\qquad
  \bigl\{ H_{\mathbf a}<0\bigr\}
       \quad (\mathbf a\text{ a tuple of distinct nonnegative rationals})
\]
cover \(\mathcal K_C\). Compactness gives a finite subcover. It can be chosen with common positive slack. To see this, for the chosen finite tuple family the minimum of the scalar objectives and \(\Jfun-\log2+1/5000\) is upper semicontinuous and negative everywhere on the compact set. Its maximum is therefore strictly negative.

\begin{refCyclotomicBallsproposition}\hypertarget{ref:cyclotomic-balls:prop:effective}{}\label{ref:cyclotomic-balls:prop:effective}
One can find such a family and certified positive margins by a finite computation independent of \(n\) and the input Gram matrix.
\end{refCyclotomicBallsproposition}
\begin{proof}
Enumerate finite rational tuple families and dyadic margins \(\gamma>0\). For each proposal seek a certificate that no law in \(\mathcal K_C\) satisfies all the failure inequalities
\begin{equation}
       \Jfun(\mu)\ge\log2-1/5000-\gamma,\qquad
               H_{\mathbf a}(\mu)\ge-\gamma
                         \quad\text{for every proposed tuple}.     \hypertarget{ref:cyclotomic-balls:eq:fail}{}\label{ref:cyclotomic-balls:eq:fail}
\end{equation}
The finite cover just obtained excludes all such laws for some family and some positive \(\gamma\).

For a certificate, clip a variable with law \(\mu\) to \([\eta,R_1]\), where \(0<\eta<1<R_1\), then round to a rational grid of mesh at most \(h\) in that interval. The new mean is at most \(C+\eta+h\). Lower clipping only increases the log and max-log integrals. Upper clipping decreases the log integral by at most \(C/(eR_1)\), from \(\log^+(x/R_1)\le x/(eR_1)\). Twice this bound works for the max-log integral. Rounding on the interval changes either by at most \(h/\eta\). Thus every original counterexample induces an atomic law satisfying outward rational relaxations of the mean, log and max-log inequalities.

The scalar tests have effective errors in both directions. For a fixed tuple \(f\) is smooth on \([0,\infty)\) with computable bounds on \(|f'|\) on compact intervals, since the polynomial \(\sum P_i^2\) has no common-root zero there. Lower clipping changes \(f\) by \(O_{\mathbf a}(\eta)\), and interior rounding can be made arbitrarily precise. For \(t\ge1\), effective constants give \(|f(t)|\le A+k\log(1+t)\). The mean bound controls both the removed tail integral and its replacement by \(f(R_1)\), by \(O_{\mathbf a,C}((1+\log(1+R_1))/R_1)\). Let \(\eta\downarrow0,\ R_1\uparrow\infty\), and choose \(h\) small enough that all rounding errors tend to zero. This is an effective sequence for any fixed finite tuple family.

On a finite grid, masses form a real simplex. The mean, log and scalar objectives are linear in the masses and the max-log objective is quadratic. Approximate their computable coefficients outwards by rationals, including all clipping and rounding errors just given. Real quantifier elimination decides whether this relaxed simplex contains a counterexample. If it is empty, the proposed cover is sound. If there were relaxed counterexamples at arbitrarily fine precisions for a family with strict slack in \eqref{ref:cyclotomic-balls:eq:fail}, the atomic laws themselves would have a weakly convergent subsequence of limiting mean at most \(C\). Upper semicontinuity preserves the lower bounds on the two log statistics, and continuity preserves the lower bounds on the scalar objectives. The limit would satisfy \eqref{ref:cyclotomic-balls:eq:fail}, a contradiction. Taking \(\gamma\) smaller than the subcover slack and dovetailing the searches therefore terminates. The resulting fixed degrees and search cost may be very large. Their computability makes the algorithm uniform.
\end{proof}

\subsection{Restriction, verification and running time}

Given \(G,J\), take the integer cap \(B=\lfloor Cg\rfloor\) by exact integer root comparisons. A smaller rational cap also works. At each node recompute the field chart, \(I,\alpha,V,g\) for the restriction of the original metric. Run every scalar test in the computed family and the line algorithm at a fixed rational \(c<2\) exceeding \(\exp(\log2-1/5000)\). The latter choice covers the line alternative in \eqref{ref:cyclotomic-balls:eq:fail}. For a scalar linear root \(b\), check \(b\in V\cap K^+\), strict total positivity and \(\av b\le B\). Apply Corollary~\ref{ref:cyclotomic-balls:cor:complete} to \(h=b/\alpha\). Indeed the cofactor scale there equals \(\GM(b)/g\le B/g\le C<2\). All completions of the scalar are recovered. For a line root with span \(wF\), take \(I'=w^{-1}I\cap F\) and use the restricted Hermitian weight \(\alpha'=(\alpha w\bar w+\tau(\alpha w\bar w))/2\). The squared energy of each child word is its original energy.

The squared determinant scale of every such child satisfies \(g_{\rm child}\ge g_{\rm parent}\). To see this, the rank-one parent's first canonical term is invariant under multiplication by the primitive root, whose rational action is irreducible. The term therefore spans the parent, and saturation gives the entire parent. Semistability then applies to every integer sublattice. Thus \(B/g_{\rm child}\le C\) at the same physical cap. At degree two the field is Gaussian and every invariant metric is a scalar multiple of the coefficient metric in a principal chart. Euclidean ideal reduction and a disk search give the full cap there, with normalized squared radius \(B/g_{\rm child}\le C\). Degree one is immediate. By induction and Proposition~\ref{ref:cyclotomic-balls:prop:effective}, each word under the cap is obtained by scalar completion or on a recursively searched line. Filter all outputs by exact original membership and energy and remove duplicates.

It remains to bound bit lengths at successive levels. Discard any saturated child with \(g_{\rm child}>B\), which contains no nonzero word through \(B\) by semistability. In a scaled integral original Gram the retained integer rank-\(m\) child has Gram determinant at most \(B^m\). For an LLL-reduced basis each integral prefix Gram determinant is at least one. Writing \(s_i\) for the squared Gram--Schmidt lengths, the LLL inequalities give \(s_{i+j}\ge2^{-j}s_i\). Thus the full determinant is at least \(2^{-m^2}s_i^{m-i+1}\). Size reduction bounds the actual basis lengths in terms of these \(s_i\), and the inverse original Gram bounds their coordinates in the original input basis. Recompute the restricted chart and its action from this reduced, saturated lattice. All retained data therefore have bit length polynomial in the original input, with a fixed exponent independent of the depth. In a prescribed-norm subtree use the fixed metric \(\av(z\bar z/h)\) at its root and cap one, clearing denominators once; valid children inherit this metric. At a node obtained by \(a\bar a=h/\tau h\) the restricted reciprocal weight gives exactly \(1/h'\). Hence that subtree admits the same refresh from its own originating node. There is at most one transfer from the original tree to a prescribed-norm subtree along a path.

The number of polynomial metrics, their ring ranks and degrees, and the branching at any vertex are absolute constants. Each edge halves the field degree, so the entire tree, including prescribed-norm subtrees, has polynomially many vertices. Construct each module by rational field arithmetic and ideal-basis operations (integer normal forms). At fixed degree of interpolation the required powers, basis changes and positive rational Grams have polynomial bit length. A returned filtration and its polynomial have length bounded by the source call's step bound, and number-field factorization costs a polynomial in that written size. The basis refresh prevents these costs from compounding down a path. Repeating each filtration call until it returns a certificate gives zero output error and expected \(n^{O(\log n)}\operatorname{poly}(\beta)\) total time. Alternatively allow \(O(\log(2n))\) independent attempts per vertex, with the constant chosen for the fixed polynomial node bound. Return failure if all attempts at some vertex fail. A union bound proves the bounded-error statement of Theorem~\ref{ref:cyclotomic-balls:thm:main}.

\subsection{What happens at cap two}

In \(I=R\) with the coefficient metric, the words \(1+\zeta^j\) for odd \(1\le j<n\) all have squared length two. Their values \(2+\zeta^j+\zeta^{-j}\) are pairwise distinct, since the corresponding cosines are strictly decreasing. Their relative ratios \((1+\zeta^j)/(1-\zeta^j)\) are also distinct, so the words occupy pairwise distinct half-degree lines. Covering these words by their literal values and lines requires at least \(n/2\) entries in total. This locates a limit of the bounded-list first stage used here. The example itself has an elementary coefficient decoder.

\section*{Additional proofs}
\section{The ordinary Laguerre cutoff}\hypertarget{ref:cyclotomic-balls:sec:laguerre}{}\label{ref:cyclotomic-balls:sec:laguerre}

The comparison constant \(c_*\) has a direct interpretation in the scalar search. Fix a rational positive cap \(B\), choose integers \(k\ge1,\ h\ge0\), and write \(d=k+1,\ s=k+h\). On the module \(\bigoplus_{j=0}^k V^{-j}T^j\) use the embedding metric in which the scaled associated Laguerre polynomials
\[
             \sqrt{j!/(j+h)!}\,L_j^{(h)}(sT/B),\qquad 0\le j\le k,
\]
are orthonormal. The Gram is rational since the square normalizations are rational. The leading coefficient of \(L_j^{(h)}(t)\) is \((-1)^j/j!\). Hence the squared normalized determinant is
\[
      \left(\frac{B}{s g}\right)^k
                     \left(\prod_{j=0}^k j!(j+h)!\right)^{1/d}.
\]
For \(t\ge0\), the bound
\[
 e^{-t/2}t^{h/2}\sqrt{j!/(j+h)!}\,|L_j^{(h)}(t)|\le1
\]
follows from Cauchy--Schwarz. Indeed the monomials \(z^j/\sqrt{j!}\) are orthonormal in standard complex Gaussian measure. The map \(f(z)\mapsto e^{-|v|^2/2+\bar v z}f(z-v)\) is unitary there on the holomorphic subspace. Expanding its coefficient between monomials of degrees \(j\) and \(j+h\) gives the displayed expression in modulus with \(t=|v|^2\). At a positive scalar of mean at most \(B\), the argument \(t=s\,\sigma b/B\) has mean at most \(s\) and geometric mean at least \(sg/B\). The square of the left side of the evaluation criterion with image \(R\) is therefore at most
\[
       d e^s\left(\frac{B}{sg}\right)^{k+h}
                      \left(\prod_{j=0}^k j!(j+h)!\right)^{1/d}.
\]
Let \(h/k\to v>0\) with \(B/g=c\). By Stirling's formula, the logarithm of this expression divided by \(k\) tends to
\[
  (1+v)\log\frac{c}{1+v}
   +\int_0^1\!\big[t\log t+(t+v)\log(t+v)\big]\,dt
         =(1+v)\log\frac{c}{c(v)} .
\]
Thus every fixed \(c<\max_v c(v)=c_*\) gives a scalar-only test of fixed degree. The comparison in the introduction concerns this unshifted one-parameter estimate. The new proof covers its equality case by the line test and quantifies the range beyond it.

\clearpage
\endgroup
\begingroup
\chapter{Code lattices without coordinates}
\hypertarget{ref:code-lattices}{}\label{ref:code-lattices}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}

\begin{quote}\small\noindent\textbf{Overview.}
A linear code defines a lattice by prescribing the residues of its integer coordinates modulo a prime \(p\). Given two Gram matrices for the same lattice, we find an isometry between their bases even when the coordinates and the prime are hidden. For a uniformly random code of any specified dimension over any prime field, the quantum algorithm has zero error and expected quasipolynomial running time, with polynomial dependence on the input bit length. A deterministic classical algorithm for the same problem takes \(2^{O(N)}\) time on average over the code, up to polynomial bit factors. The two presentations share one random code in both bounds. Its hull determines a finite space of possible ambient cubes. We search jointly for a cube and a set of coordinates that reduces signed code equivalence to graph isomorphism. From one Gram matrix we find every shortest vector and vectors attaining all successive minima when \(p^2=O(\log N)\) in the same average time. At larger primes an explicit family of indecomposable half-rate lattices has polynomially growing normalized squared minimum and admits exact shortest-vector search from the Gram matrix alone.
\end{quote}

\section{The two search problems}
Let \(C\) be a \(k\)-dimensional linear subspace of \(\F_p^N\) with the standard dot product. Its Construction A lattice is
\[
  \Lambda(C)=\{x\in\Z^N:x\bmod p\in C\}.
\]
A presentation is a rational Gram matrix \(G=cB^{\mathsf T}B\), where the columns of the unknown \(B\) form an integral basis of \(\Lambda(C)\) and \(c>0\) is a rational squared scale. In the two-input search lattice isomorphism problem (Search-LIP), we seek an integral change of basis carrying one Gram matrix to the other. The code, its coordinate axes, and its hull \(H=C\cap C^\perp\) are hidden. Write \(h=\dim H\) and \(K_p(h)=\prod_{i=1}^h(1+p^i)\), with empty product one.

\begin{refCodeLatticestheorem}\hypertarget{ref:code-lattices:thm:code-isometry}{}\label{ref:code-lattices:thm:code-isometry}
Let \(p\) be a supplied prime. Suppose \(G_1,G_2\) present lattices
isometric to the lift of the same code \(C\subseteq\F_p^N\), at a
common positive rational squared scale. A Las Vegas quantum algorithm
returns \(U\in\mathrm{GL}_N(\Z)\) with \(U^{\mathsf T}G_2U=G_1\).
On each promised input of hull dimension \(h\) its expected time is at most
\[
 \sqrt{K_p(h)\binom Nh}\,
       \exp((\log(2N))^{O(1)})\operatorname{poly}(S+\log p),
\]
where \(S\) is the bit length of the two Grams. For a uniform
\(k\)-dimensional \(C\), the expectation over that one code and the
algorithm is \(\exp((\log(2N))^{O(1)})\operatorname{poly}(S_{\max}+\log p)\),
uniformly in \(k,p\), for any common bound \(S_{\max}\) on presentation
size. Corollary~\ref{ref:code-lattices:cor:omit-code-prime} also handles an omitted prime.
\end{refCodeLatticestheorem}

Biasse, Hostetler and Jaindungarwal give a \(2^{O(N)}\operatorname{poly}(\log p)\)-time Monte Carlo algorithm for this random-code problem with success probability tending to one. They ask whether one can obtain a Las Vegas average bound \cite[Corollary~4 and \S7]{ref:code-lattices:bhj}. A Las Vegas algorithm always returns a correct answer and has random running time. Corollary~\ref{ref:code-lattices:cor:classical-isom} gives their requested \(2^{O(N)}\) average bound with a deterministic classical algorithm. Theorem~\ref{ref:code-lattices:thm:code-isometry} gives the quasipolynomial quantum bound. Every returned isometry satisfies the exact Gram identity, and the algorithm has finite expected running time on every promised input. No distribution on the two changes of basis is required. We use the construction of the lattice hull by Ducas and Gibbons \cite{ref:code-lattices:dugas}, quantum cube recognition \cite{ref:code-lattices:galactic}, and a signed code-equivalence test in Section~\ref{ref:code-lattices:sec:code-isometry}.

For codes with trivial hull, the earlier quantum quasipolynomial result already compares a Construction A lattice with an arbitrary target, even over a composite modulus \cite[Corollary~42.6(a)]{ref:code-lattices:galactic}. Its part (b) also proves that the hull vanishes with high probability for a random half-rate code at sufficiently large primes. Our search theorem allows a nontrivial hull, treats fixed small primes and every rate, and bounds the cost of exceptional codes in the average. Its zero-error time bound is for inputs promised isometric.

From one presentation we ask for every shortest nonzero integer column \(u\) in the written basis, with squared length \(u^{\mathsf T}Gu\), and for independent vectors attaining the successive minima. The \(i\)th successive minimum is the least radius containing \(i\) independent lattice vectors.
\begin{refCodeLatticescorollary}\hypertarget{ref:code-lattices:thm:main}{}\label{ref:code-lattices:thm:main}
For a supplied prime \(p\), a Las Vegas quantum algorithm gives both one-input outputs. For hull dimension \(h\) its expected running time is at most
\[
 \bigl(\sqrt{K_p(h)}\,N^{O(\log(2N))}+(2N+1)^{p^2}\bigr)
       \operatorname{poly}(S+\log p).
\]
For a uniform \(k\)-dimensional code and \(p^2=O(\log(2N))\) the expected time is \(N^{O(\log(2N))}\operatorname{poly}(S_{\max}+\log p)\). This includes binary and ternary codes at every dimension and rate. For any fixed prime, \(h=O(\log(2N))\) gives a quasipolynomial bound on each presentation.
\end{refCodeLatticescorollary}
For growing primes, Section~\ref{ref:code-lattices:sec:guarded-fibers} gives a different family. Congruences on whole fibers bound the number of occupied coefficient blocks, and a run of further checks forces every shortest vector into one block of fixed size. The normalized squared minimum is at least \((2N)^{1/16}\) on an infinite family. Normalization divides the squared minimum by \((\det G)^{1/N}\).

\section{Using one recovered cube}

Let \(L\) denote the input lattice. Its dual \(L^\#\) consists of vectors pairing integrally with every element of \(L\) in the input metric. Then \(L+cpL^\#\) is the native lift of \(C+C^\perp\). Indeed, the unscaled dual of \(\Lambda(C)\), multiplied by \(p\), consists of the integral vectors whose residues annihilate \(C\). For a code with complementary dual (an LCD code), \(C+C^\perp=\F_p^N\). We obtain the ambient cube \(\Z^N\) in the written rational vector space. At rate one half, \((\det G)^{1/N}=cp\), so the sum can be computed before finding \(p\) or \(c\). The rational content of a matrix is the positive generator of the additive group spanned by its entries. The cube Gram has content \(c\), since a basis Gram for the ordinary cube is integral unimodular.

We use the quantum algorithm for finding a basis of a lattice isometric to \(\Z^N\) \cite[Theorem~1.1]{ref:code-lattices:galactic}. Given an integral Gram of such a lattice, it returns an exactly verifiable orthonormal basis in expected \(N^{O(\log N)}\operatorname{poly}(S)\) time. Any such basis differs from the native axes by signs and a permutation.

\begin{refCodeLatticeslemma}\hypertarget{ref:code-lattices:lem:sparse}{}\label{ref:code-lattices:lem:sparse}
Suppose a compatible cube basis has been recovered and every shortest vector has at most \(t\) nonzero coordinates in it. The entire shortest shell can be returned in \(N^{O(t)}\operatorname{poly}(S)\) classical time. If one shortest vector satisfies this bound, the calculation returns a shortest vector.
\end{refCodeLatticeslemma}
\begin{proof}
Intersect each coordinate \(t\)-space with \(L\) by integral linear algebra. Compute the minimum in each intersection and keep the smallest answer. For all ties, enumerate the shortest shell of every intersection attaining this minimum. One can use exact closest-vector search on each nonzero class modulo twice the intersection. Two shortest vectors in the same class must be antipodes. Otherwise their half-sum and half-difference are both nonzero lattice vectors whose squared lengths add to the minimum. Exact lattice algorithms in rank \(t\) cost \(2^{O(t)}\operatorname{poly}(S)\) \cite{ref:code-lattices:mv}. Include both signs of every returned minimizer, take the union in the original basis and delete duplicates.
\end{proof}

For every \(p\), a compatible chart gives the following finite search. The independent vectors \(pe_i\) all belong to the lattice, so all successive minima occur by squared length \(cp^2\). Any integral word in this coefficient ball has \(\ell_1\) norm at most \(p^2\). Enumerate its signed unit coordinates with repetitions, test membership in \(L\), and retain only words inside the ball. At most \((2N+1)^{p^2}\) trials suffice. The first positive length gives the entire shortest shell, and selecting independent words in order of length realizes the successive minima.

\section{Recovering a cube through the code hull}\hypertarget{ref:code-lattices:sec:hull}{}\label{ref:code-lattices:sec:hull}

A cube here means a lattice with an orthonormal integer basis in the scale under consideration. There can be several. Take the binary repetition code \(C=\{0000,1111\}\) at scale one. Its hull is \(C\), and \(M=L+2L^\vee\) is the lattice of integer vectors with even coordinate sum. Its dual modulo \(M\) has four elements. Adjoining \((1,0,0,0)\) to \(M\) gives the original integer cube. Adjoining \((1,1,1,1)/2\) gives another cube, whose four axes can be taken to be the rows of a Hadamard matrix of order four divided by two, with first row all ones. Changing the sign of the first coordinate gives the third cube. The problem is to find one compatible cube for one input, or two that correspond under an isometry for two inputs.

\begin{refCodeLatticestheorem}\hypertarget{ref:code-lattices:thm:hull-search}{}\label{ref:code-lattices:thm:hull-search}
For any supplied prime \(p\), a Las Vegas quantum algorithm finds a compatible cube from the Gram matrix in expected time \(\sqrt{K_p(h)}\,N^{O(\log(2N))}\operatorname{poly}(S+\log p)\). It returns a verified Construction~A presentation, possibly at a different valid squared scale.
\end{refCodeLatticestheorem}

\begin{proof}
For the correct squared scale \(c\), take duals in the metric \(G/c\)
and put \(M=L+pL^\vee\). In cube coordinates \(pL^\vee\) is the integer
lift of \(C^\perp\). Hence \(M\) lifts \(H^\perp\), has index \(p^h\)
in the cube, and \(pM^\vee\) lifts \(H\subseteq H^\perp\). The group
\(V=M^\vee/M\) is therefore a \(2h\)-dimensional \(\F_p\)-space with
nondegenerate symmetric pairing
\[
                    B(\bar u,\bar v)=p\langle u,v\rangle\bmod p .
\]
The radical is zero because a vector pairing integrally with all of
\(M^\vee\) belongs to \(M\). Smith and Hermite forms compute these data.
An intermediate lattice \(M\subseteq A\subseteq M^\vee\) is integral
precisely when \(A/M\) is totally isotropic. Its determinant is one
precisely when \(\dim(A/M)=h\). The original cube is one such \(A\).

Lemma~\ref{ref:code-lattices:lem:hull-enumeration} supplies the candidate count and a reversible index for each \(A\). Choose an index uniformly from the smallest covering power of two, rejecting excess indices. Check \(pA\subseteq L\subseteq A\). Use search ZLIP on the integral Gram of \(A\), stopping after twice its uniform expected time bound on cube Grams of this bit length. Accept only a verified orthonormal basis related to the given basis of \(A\) by a unimodular matrix. The original cube is chosen with probability at least \(1/(2K_p(h))\), and on it the cutoff succeeds with probability at least one half. Smith and Hermite forms bound the bit lengths of lifted bases polynomially in \(S+\log p\). Storing random choices and deferring measurements makes the bounded trial and its inverse available to amplitude amplification with unknown success probability \cite{ref:code-lattices:code-amplification}. It returns a verified cube in \(O(\sqrt{K_p(h)})\) expected trials.

If \(s\) is the rational content of \(G\), dovetail the three possible squared scales \(s,s/p,s/p^2\). Indeed \(s/c\) is an integer dividing \(p^2\) by the norms of \(pe_i\). Discard branches failing integrality or \(pM^\vee\subseteq M\subseteq M^\vee\). Also discard an odd discriminant dimension or absence of a half-dimensional isotropic space. Only a checked cube and the lattice inclusions terminate the search. Dovetailing charges at most a constant times the cost of the true branch. The coefficient enumeration above gives the individual bound of Corollary~\ref{ref:code-lattices:thm:main}.

\end{proof}

\begin{refCodeLatticeslemma}\hypertarget{ref:code-lattices:lem:hull-enumeration}{}\label{ref:code-lattices:lem:hull-enumeration}
In a \(2h\)-dimensional nondegenerate symmetric space over \(\F_p\), there are at most \(K_p(h)\) totally isotropic \(h\)-spaces. After Las Vegas preprocessing of expected bit cost polynomial in \(h+\log p\), their exact number and deterministic random-access indexing are available, with polynomial bit cost per index.
\end{refCodeLatticeslemma}

\begin{proof}
In odd characteristic split off a hyperbolic pair \(e,f\), with \(B(e,f)=1\) and both self-pairings zero. After diagonalization an isotropic vector in dimension at least three can be found on a conic \(ax^2+by^2=-d\), with \(abd\ne0\). This conic has \(p-1\) or \(p+1\) points because, up to scale, it is a nonzero norm fiber in a split or quadratic field algebra. A uniform \(x\) gives a solvable \(y^2=(-d-ax^2)/b\) with probability at least \((p-1)/(2p)\). Quadratic residuosity and verified finite-field square roots take expected polynomial bit time in \(\log p\), also giving the test in dimension two. A nonzero isotropic \(e\) extends to the pair by linear algebra. An anisotropic residual precludes an \(h\)-space. In the alternating case obtain the pair by row
operations. Let \(V'=\langle e,f\rangle^\perp\).

For each recursively produced maximal space \(W'\) in \(V'\), output
\(\langle e\rangle+W'\). For spaces omitting \(e\), take each functional
\(\ell\) on \(W'\) and extend \(\{u+\ell(u)e:u\in W'\}\) by the vector
\(f+y+te\), where \(B(y,u)=-\ell(u)\) for \(u\in W'\). Fix a representative
of the unique possible class of \(y\) modulo \(W'\). For odd \(p\) take
\(t=-B(y,y)/2\). For an alternating form every \(t\) works. Conversely,
a maximal space equals its perpendicular, so one omitting \(e\)
contains a vector pairing to one with \(e\). Its intersection with
\(e^\perp\) determines \(W'\) and \(\ell\), and fixing \(y\) then determines
\(t\). This lists each space once. Each recursive output has
\(1+p^{h-1}\) lifts in the odd symmetric case and \(1+p^h\) in the
alternating case. There is one recursive instance per level. The base case \(h=0\) has one output. Lift counts depend only on dimension and type. Mixed-radix division recovers the lower-space index and the choice of lift. A fixed echelon basis enumerates the functionals and final coefficient, and Gaussian elimination fixes \(y\). All hyperbolic pairs are precomputed, so indexing has a deterministic polynomial-time circuit.

For a nonalternating form over \(\F_2\), compute the nonzero vector \(a\)
satisfying \(B(a,v)=B(v,v)\). Every sought space \(W=W^\perp\) contains
\(a\), since \(W\subseteq a^\perp\). If \(a\notin a^\perp\) there are no
outputs. Otherwise pass to the nondegenerate alternating space
\(a^\perp/\langle a\rangle\) and lift its maximal spaces. The product
bound and indexing follow in all cases.
\end{proof}

\begin{refCodeLatticestheorem}\hypertarget{ref:code-lattices:thm:random-hull}{}\label{ref:code-lattices:thm:random-hull}
For a uniform \(k\)-subspace of \(\F_p^N\) uniformly in
\(k,N\) and the prime \(p\), one has
\[
 \Pr(h\ge t)=O(p^{-t(t+1)/2}), \qquad
                  \mathbb E[K_p(h)]=O(N+1),\qquad \mathbb E[\sqrt{K_p(h)}]=O(1).
\]
In particular the average cube-search cost is \(N^{O(\log(2N))}\operatorname{poly}(S_{\max}+\log p)\).
\end{refCodeLatticestheorem}

\begin{proof}
Sendrier gives exact hull counts \cite{ref:code-lattices:sendrier}. For the uniform tail,
the event requires a totally isotropic \(t\)-space \(U\) with
\(U\subseteq C\subseteq U^\perp\). The event is empty if \(t>\min(k,N-k)\).
For each fixed \(U\) the probability is
\[
 \frac{\genfrac{[}{]}{0pt}{}{N-2t}{k-t}_{p}}{\genfrac{[}{]}{0pt}{}{N}{k}_{p}}=O(p^{-tN+t^2})
\]
by the Gaussian binomial product, whose denominator factors have product at least \(\prod_{j\ge1}(1-2^{-j})>0\). We bound the number of eligible
\(U\) by \(O(p^{tN-t^2-t(t+1)/2})\).

For odd \(p\), after \(i\) independent isotropic basis vectors, their
span \(U_i\) leaves a nondegenerate quotient \(U_i^\perp/U_i\) of
dimension \(d=N-2i\). Its quadratic form has at most
\(p^{d-1}(1+(p-1)p^{-d/2})\) zeros. Indeed, expand the zero indicator in
additive characters and diagonalize. Each nontrivial character sum is
a product of \(d\) quadratic Gauss sums of absolute value \(\sqrt p\).
The last identity follows by squaring the absolute value and using the
sum and difference of the two arguments. Each quotient vector has
\(p^i\) lifts. The successive \(d\)'s decrease by two and stay at least two, so the correction product is at most \(\prod_{j\ge1}(1+(p-1)p^{-j})\le e\), uniformly in \(p\). Divide the ordered count by \(|\mathrm{GL}_t(\F_p)|\gg p^{t^2}\), using the same positive product bound.

For \(p=2\), put \(a=(1,\ldots,1)\). Every isotropic vector belongs to
\(a^\perp\). If \(a\notin U\), the \(i\)th span leaves at most
\(2^{N-i-1}\) choices in \(U_i^\perp\cap a^\perp\). If \(a\in U\),
then \(N\) is even and \(U/\langle a\rangle\) is a totally isotropic
\((t-1)\)-space in the alternating space \(a^\perp/\langle a\rangle\)
of dimension \(N-2\). Successive orthogonality and division by the
ordered basis count give exponent at most
\[
 (t-1)(N-2)-(t-1)(t-2)/2-(t-1)^2
       =tN-t^2-t(t+1)/2+2t-N .
\]
Since \(2t\le N\), both cases yield the stated count. A union bound
proves the tail. Finally \(K_p(t)\le e\,p^{t(t+1)/2}\). Summing \(K_p(t)\Pr(h\ge t)\) through \(N/2\) bounds its expectation by \(O(N+1)\). For its square root the corresponding sum is \(O(\sum_{t\ge0}2^{-t(t+1)/4})=O(1)\). Combining this with the coefficient enumeration proves the average assertion of Corollary~\ref{ref:code-lattices:thm:main}.
\end{proof}

\section{Finding an isometry between two presentations}\hypertarget{ref:code-lattices:sec:code-isometry}{}\label{ref:code-lattices:sec:code-isometry}

\begin{refCodeLatticeslemma}\hypertarget{ref:code-lattices:lem:signed-code-pivots}{}\label{ref:code-lattices:lem:signed-code-pivots}
For two length-\(N\) codes over a supplied prime field, signed permutation equivalence can be decided, and an equivalence found, using at most \(\binom Nh\) colored graph isomorphism tests on graphs of size polynomial in \(N\), with polynomial overhead in \(N+\log p\) per test. Here \(h\) is the common hull dimension. Unequal hull dimensions rule out equivalence.
\end{refCodeLatticeslemma}
\begin{proof}
Fix \(h\) coordinates \(S\) on which restriction from the first hull \(H=C\cap C^\perp\) is invertible. Such a set is called an information set for the hull. Append one copy of each coordinate of \(S\) to every word of \(C\), obtaining \(\widetilde C\) of length \(N+h\). This code is LCD. Indeed, \(C=H\oplus D\), where \(D=\{x\in C:x|_S=0\}\). The old form is nondegenerate on \(D\), since a vector in its radical lies also in \(H\). Appending the copies leaves that form unchanged, keeps the two summands orthogonal, and gives \(H\) the nondegenerate dot product on \(\F_p^S\).

For a generator matrix \(U\) of \(\widetilde C\) in row convention, the symmetric projector \(P=U^{\mathsf T}(UU^{\mathsf T})^{-1}U\) determines the code. Use two vertices \((i,+),(i,-)\) for each position, marking originals and copies by vertex color and recording \(P_{ii}\). Distinguish the edge joining each antipodal pair. For distinct positions color the edge from \((i,\epsilon)\) to \((j,\eta)\) by \(\epsilon\eta P_{ij}\). Add a separate color tag to the two edges joining the equal orientations of each original position in \(S\) and its copy. An isomorphism of these colored graphs is exactly a signed permutation intertwining the two projectors, preserving originals and coupling each copy to its original with the same sign. The assertion follows directly from the edge colors, also in characteristic two where the formal orientations still specify integer signs.

Try every \(h\)-subset of target coordinates on which its hull restricts invertibly, appending and coloring in the same way. Any equivalence carries \(S\) to one of these subsets and extends to a graph isomorphism. Conversely, projecting a graph isomorphism to the original positions gives the sought equivalence. At \(h=0\) this uses a single projector test. Relabel observed colors jointly across both graphs, so their number is polynomial in \(N\) even for large \(p\). Colored graph isomorphism and witness recovery reduce in polynomial time to ordinary graph isomorphism \cite{ref:code-lattices:code-babai}. Bardet--Otmani--Saeed-Taha give the projector reduction and a shortening algorithm for permutation equivalence at nonzero hull dimension \cite{ref:code-lattices:bardet}. Ducas--Gibbons treat signed equivalence by doubling at trivial hull \cite{ref:code-lattices:dugas}. The signed projector graph is also used explicitly in the proof of Corollary~42.6(a) of \cite{ref:code-lattices:galactic}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ref:code-lattices:thm:code-isometry}]
On the correct prime and scale branch, form the two intrinsic lattices \(M_i\) of Section~\ref{ref:code-lattices:sec:hull}. Obtain any verified cube \(A_1\) for \(G_1\) by the one-cube algorithm restricted to this scale. Fix a hull information set in those coordinates. On the
second input choose jointly a candidate ambient lattice and an
\(h\)-subset of its \(N\) coordinate positions. Use the smallest
power-of-two range covering the product, rejecting excess indices.
Binomial coefficients unrank the subset one position at a time.
Check the lattice inclusions and run search ZLIP with a cutoff of twice
its uniform expected time on cube Grams of the bit lengths here.
Check the orthonormal basis exactly. In a verified cube \(A_2\), recover
the two codes in their respective axes. Their hull dimensions agree on
the correct branch. In each compatible cube \(A_i\) the lattice
\(M_i\) lifts the perpendicular of its code hull, and
\([A_i:M_i]=p^h\). Use the guessed subset for one graph test of
Lemma~\ref{ref:code-lattices:lem:signed-code-pivots}. A test and its witness recovery cost \(\exp((\log(2N))^{O(1)})\operatorname{poly}(\log p)\) \cite{ref:code-lattices:code-babai}. Transport the result to the written bases and check its integrality,
determinant \(\pm1\), and the Gram identity.

A promised lattice isometry carries \(A_1\) to a candidate \(A_2\),
since it carries \(M_1\) and its dual to \(M_2\) and its dual. For that
index every returned cube basis yields signed-equivalent codes and
at least one successful target subset. The cube computation is independent
of that subset and its cutoff succeeds there with probability at least
\(1/2\). The joint trial thus succeeds with probability at least
\(1/(4K_p(h)\binom Nh)\). The entire trial has
a fixed time bound. By storing random choices and deferring intermediate
measurements it gives a circuit and its inverse, with a flag for an
exactly verified isometry. Amplitude amplification for unknown success
probability returns a witness in \(O(\sqrt{K_p(h)\binom Nh})\) expected trials
\cite{ref:code-lattices:code-amplification}. Interleave complete branches for the three common-scale guesses from
the first Gram content. Only a checked isometry terminates the search.

Using \(\binom Nt\le N^t\),
Theorem~\ref{ref:code-lattices:thm:random-hull} and completion of the square give
\[
 \mathbb E\sqrt{K_p(h)\binom Nh}
 \ll\sum_{t=0}^{\lfloor N/2\rfloor}p^{-t(t+1)/4}N^{t/2}
 \le (N+1)\exp\!\left(\frac{\log^2 N}{4\log p}\right).
\]
This proves the ensemble bound for arbitrary presentations within the
stated size bound.
\end{proof}
\begin{refCodeLatticescorollary}\hypertarget{ref:code-lattices:cor:classical-isom}{}\label{ref:code-lattices:cor:classical-isom}
For any supplied prime \(p\), Search-LIP under the promise of Theorem~\ref{ref:code-lattices:thm:code-isometry} has a deterministic classical algorithm of cost \(K_p(h)\,2^{O(N)}\operatorname{poly}(S+\log p)\) on each input. For any uniform \(k\)-dimensional code its average is \(2^{O(N)}\operatorname{poly}(S_{\max}+\log p)\).
\end{refCodeLatticescorollary}
\begin{proof}
Test each integral unimodular candidate \(A\) classically. Find a shortest point in each nonzero class modulo \(2A\) by exact closest-vector search. A class containing a squared-norm-one point has minimum one by integrality. Two such points in that class must be antipodes by the parallelogram identity. Keeping both signs gives the full unit shell in \(2^{O(N)}\operatorname{poly}(S+\log p)\) bit operations \cite{ref:code-lattices:mv}. Distinct nonantipodal units are orthogonal. Thus \(N\) antipodal pairs yield an orthonormal basis, whose unimodular determinant can also be checked.

Find one compatible cube on the first input. On the second, list all candidate ambient lattices and apply this unit test. For each compatible cube, try all \(\binom Nh\le2^N\) target information sets. Each graph test costs \(\exp((\log(2N))^{O(1)})\operatorname{poly}(\log p)=2^{O(N)}\operatorname{poly}(\log p)\). An isometry carries the chosen first cube to a candidate in the second list, so a verified answer is found. The two lists are processed successively, for at most \(2K_p(h)\) ambient tests on the true scale branch. Dovetail scale guesses as above. For \(h>0\), tabulate one square root of each quadratic residue by enumerating \(\F_p\). A scan then finds each required conic point deterministically. The total preprocessing cost \(p\,\operatorname{poly}(N+\log p)\) is absorbed by \(K_p(h)\ge p\). At \(h=0\) no hyperbolic pair or table is needed. Dovetail this preprocessing together with every other step on the scale branches. The uniform expectation \(\mathbb E K_p(h)=O(N+1)\) proves the average bound.
\end{proof}

\begin{refCodeLatticescorollary}\hypertarget{ref:code-lattices:cor:omit-code-prime}{}\label{ref:code-lattices:cor:omit-code-prime}
The isometry and both time bounds of Theorem~\ref{ref:code-lattices:thm:code-isometry}
hold from the two Gram matrices alone, for an arbitrary omitted prime.
The deterministic classical bound of Corollary~\ref{ref:code-lattices:cor:classical-isom} holds as well. The polynomial bit factor uses only the Gram input size.
\end{refCodeLatticescorollary}
\begin{proof}
Let \(s\) be the positive rational content of \(G_1\), also the content
of \(G_2\) by unimodular congruence. Put \(W=\det(G_1/s)\in\Z_{>0}\).
The native lift has index \(p^{N-k}\) in \(\Z^N\). Its Gram content
\(s/c\) divides \(p^2\) because it contains every \(pe_i\). Hence
\[
             W=p^{\,2(N-k)-jN},\qquad s/c=p^j,\quad j\in\{0,1,2\}.
\]
If \(W>1\), the largest \(d\le 2N\) for which \(W\) is an integer
\(d\)th power gives \(p=W^{1/d}\). Exact integer roots suffice, and
\(\log W\) has polynomial size in the Gram input. Apply the theorem.

If \(W=1\), \(j=0,2\) force respectively \(k=N,0\), and both
normalized Grams \(G_i/s\) present cubes. In the remaining case
\(j=1\), \(k=N/2\) and \(p\) divides every native pairing. Reduction
modulo \(p\) gives \(C\subseteq C^\perp\), hence \(C=C^\perp\)
and \(h=N/2\).
Interleave search ZLIP on the two normalized Grams with the deterministic
general isometry algorithm of Haviv--Regev
\cite[Theorem~1.1]{ref:code-lattices:code-haviv-regev}. The first procedure composes two
verified cube identifications. The second finds all isometries in
\(N^{O(N)}\operatorname{poly}(S)\) time. Its rational basis input
model also handles rational Grams. A rational \(LDL^{\mathsf T}\) reduces
their realization to positive diagonal entries \(a/b\). The binary
expansion of \(ab\) writes \(a/b\) as polynomially many rational
squares, since each power of two is one square or two equal squares.
Use independent rows for the diagonal entries and clear a common
denominator across both bases. The lattice rank remains \(N\).
Return the first checked isometry in the written bases.
On cubes the expected time is quasipolynomial. Otherwise
\(\sqrt{K_p(N/2)}\ge 2^{N^2/16}\), which absorbs the general
algorithm's \(N^{O(N)}\) for all sufficiently large \(N\).
The per-input estimate of the theorem therefore applies in every case,
and its ensemble estimate follows by the same averaging. For the classical version use the deterministic unit-vector test of Corollary~\ref{ref:code-lattices:cor:classical-isom} in place of quantum cube recognition. This costs \(2^{O(N)}\) on cubes, and in the self-dual case \(K_p(N/2)\) absorbs the general isometry search.
\end{proof}

\section{Half-rate lattices with a growing minimum}
\hypertarget{ref:code-lattices:sec:guarded-fibers}{}\label{ref:code-lattices:sec:guarded-fibers}

A shortest vector can use very few coefficient positions even when its squared length grows faster than any polylogarithm. We construct half-rate negacyclic codes for which every shortest vector occupies one block of fixed size. The coefficients within that block can grow with the modulus.

Let \(n\) be a power of two, \(p\equiv1\bmod 2n\) a prime, and \(R=\Z[X]/(X^n+1)\) with squared coefficient norm \(q\). Checking a root \(r\in\F_p\) means requiring \(f(r)=0\) modulo \(p\). Fix a power of two \(m\mid n\), put \(e=n/m\), and write \(Y=X^e\). Each root \(\beta\) of \(Y^m+1\) has \(e\) lifts under \(r\mapsto r^e\). Fix an even integer \(0<b<m/2\). Select \(k=m/2-b\) lower roots closed under inversion and check all their lifts. Select \(b\) further disjoint reciprocal pairs \(\{\beta,\beta^{-1}\}\). Above each such pair, choose exactly \(e/2\) of the \(e\) reciprocal pairs of lifts and check both members. All remaining roots are free. The resulting ideal \(pR\subset J\subset R\) has \(ke+be=n/2\) checks and index \(p^{n/2}\). Inversion preserves its zeros, so \(\bar J=J\) and its code is LCD \cite{ref:code-lattices:zhu}.

In \(R_m=\Z[Y]/(Y^m+1)\), let \(D_0\) impose the \(k\) full-fiber lower checks, and let \(D\) impose all \(k+2b\) chosen lower roots. Write \(\mu\) for squared minimum, \(\operatorname{Min}\) for its nonzero minimizers, and put
\[
       \mu_0=\mu(D_0),\qquad E=\mu(D),\qquad T=\lfloor E/\mu_0\rfloor .
\]
Order a fiber as \(r_i=r_0\theta^i\), \(0\le i<e\), where \(\theta\) has order \(e\).

\begin{refCodeLatticestheorem}\hypertarget{ref:code-lattices:thm:guarded-fibers}{}\label{ref:code-lattices:thm:guarded-fibers}
If each variable pair has \(T\) consecutive selected lifts on one side, then
\[
                 \operatorname{Min}(J)
                    =\bigcup_{j=0}^{e-1} X^j\operatorname{Min}(D),
              \qquad \frac{\mu(J)}{p}=\Theta_m(p^{2b/m}).
\]
Here a lower word is evaluated at \(Y=X^e\), and \(p\) is the squared determinant scale of \(J\). For fixed \(b,m,L\), \(p\le n^L\), and \(m>4bL\), the run prescription is feasible for all sufficiently large \(n\). It includes \(2^{\Theta(n)}\) ordinarily indecomposable lattices of pairwise distinct Euclidean similarity types. Every shortest vector can be found in deterministic polynomial time from the marked Gram matrix at unknown rational scale, and in expected quantum quasipolynomial time from the Gram matrix alone.
\end{refCodeLatticestheorem}

\begin{proof}
A lower ideal defined by \(t\) distinct checks has index \(p^t\). The field norm of each nonzero element is divisible by \(p^t\), and the arithmetic--geometric mean inequality on its squared conjugates gives squared length at least \(p^{2t/m}\). Conversely, two distinct coefficient words over \(0,\ldots,\lceil p^{t/m}\rceil\) agree modulo the ideal, so the squared minimum is at most \(m\lceil p^{t/m}\rceil^2\). Thus \(E=\Theta_m(p^{1+2b/m})\) and \(T=O_m(p^{4b/m})=o(e)\) under the stated hypothesis.

Write \(x=\sum_{j<e}X^jx_j(Y)\). The full fibers put each \(x_j\) in \(D_0\). Evaluation over the entire fiber gives an invertible length-\(e\) Fourier matrix on the \(x_j(\beta)\). The blocks are orthogonal, so \(q(x)\le E\) leaves at most \(T\) nonzero blocks. Within a variable fiber,
\[
                  x(r_i)=\sum_{j<e}r_0^j x_j(\beta)(\theta^j)^i .
\]
If \(s>0\) coefficients are nonzero, \(s\) consecutive zero evaluations would give an invertible Vandermonde system on their distinct \(\theta^j\). The prescribed run therefore forces \(x_j(\beta)=0\) for every \(j\). The inverse lifts form a reverse run and give the same conclusion at \(\beta^{-1}\). All blocks lie in \(D\). Conversely, any word built of \(D\)-blocks passes the checks, and a nonzero one through \(E\) has exactly one occupied block, attaining \(E\).

For the marked algorithm take the orbit of a nonzero rational vector under \(X\) as a field basis. The lattice becomes a fractional ideal \(I=zJ\) in \(\Q[X]/(X^n+1)\), and the trace pairing determines its metric multiplier \(\alpha\), with \(\alpha z\bar z=c\) the unknown squared scale. The ideal \(V=\alpha I\bar I=cJ^2\) and \(g=(\det G)^{1/n}=cp\) are intrinsic. The valuations of \(V/g\) above \(p\) are \(+1\) at checked and \(-1\) at unchecked places, so \(J=R\cap(V/g)\), \(J\cap\Z=p\Z\), and \(c=g/p\). Lenstra--Silverberg recover a generator of \(IJ^{-1}\) with prescribed relative norm \(c/\alpha\), giving the isometry by division \cite{ref:code-lattices:ls}. With \(p\le n^L\) one can read all checks by evaluation, and use the coefficient bound above to enumerate \(D_0,D\) through their first shells in fixed dimension \(m\). Transport the resulting words back to the written basis. With no mark, each minimizer uses at most \(m\) axes of the intrinsic Construction A cube, so the Gram-only sparse search applies.

For indecomposability, prescribe the first \(T\) lifts in each variable pair and also exclude the antipode of the first one in a single pair. The number of allowed masks is
\[
        \binom{e-T-1}{e/2-T}\binom{e-T}{e/2-T}^{\,b-1}
             =2^{\Theta(n)} .
\]
The excluded antipode gives \(\sigma J\ne J\) for \(\sigma(X)=-X\). If \(J\) decomposed orthogonally, \(X\) would permute its unique indecomposable summands transitively by rational irreducibility \cite[Satz~2]{ref:code-lattices:eichler} \cite{ref:code-lattices:indecomp}. Their number would be an even divisor of \(2n\). Alternating signs around the cycle would give an isometry anticommuting with \(X\), hence of the form \(u\sigma\) with \(u\bar u=1\). Then \(J\bar J=\sigma(J\bar J)\). Since \(J=\bar J\), unique ideal factorization forces \(J=\sigma J\).

Distinct masks give distinct marked similarities by the formula recovering \(J\). For fixed \(n,p\), equal covolumes make ordinary similarities isometries. The cube \(J+pJ^*=\Z^n\) is intrinsic because the code and its dual span \(\F_p^n\). The automorphism group acts faithfully on its \(2n\) signed axes, and each admissible marking acts there as a full cycle. In a degree-\(2n\) permutation group there are polynomially many conjugacy classes of regular cyclic subgroups \cite{ref:code-lattices:bases}, each with at most \(2n\) generators. Conjugate markings give the same marked class. Dividing the mask count by this polynomial leaves \(2^{\Theta(n)}\) ordinary similarity types.
\end{proof}

If each variable pair instead chooses a uniform half of the sites, the same shell formula holds with probability at least
\[
          1-2b(1+ep)^T\,2^{-\lfloor e/T\rfloor}
          \ \ge\ 1-\exp\{-\Omega_{m,b,L}(n^{1-4bL/m})\}
          \qquad(m>8bL).
\]
Indeed, a nonzero fiber coefficient vector supported on at most \(T\) sites has a nonzero evaluation in each disjoint interval of \(T\) consecutive lifts. A uniformly chosen half misses \(s\) specified sites with probability at most \(2^{-s}\), by sampling without replacement. Union bound over padded lists of \(T\) position--value pairs and the \(2b\) fibers gives the first bound. For the second, \(T\log(ep)=o(e/T)\). This probability is over the choice of masks. Prescribed runs certify an individual input.

Linnik's theorem gives such a prime \(p\le n^6\) for every sufficiently large dyadic \(n\) \cite{ref:code-lattices:linnik}. Taking \(b=2,m=64\) in the deterministic construction gives \(\mu(J)/p\ge p^{1/16}>(2n)^{1/16}\). Taking \(m=128\) gives exponent \(1/32\) and also the random-mask guarantee.

Full-law bounds depend on the mask distribution and on the target.
In supplied coefficient coordinates, let \(p\le n^L\) split completely.
At lower degree \(m=\Theta(\log n)\) with sufficiently large constant,
a fixed number of independent partial fibers gives polynomial mean time
for the entire first shell and each closed rational-target list through
\(\eta\mu\), with fixed \(\eta>0\). Every draw costs at most
\(2^{O(\log^2 n)}\operatorname{poly}(S)\). The same bounds hold for independent fair
signed switches with protected checks: first decode the integral
translates, then use their shifted syndromes to decode the added checks.
At fixed \(m>8bL\) for \(b\) lower pairs, the iid fair model gives polynomial mean time for affine
lists under the proved pre-mask cap and constant target-excess tests.
A polynomial or quasipolynomial mean for the unrestricted fair fixed-degree first-shell search remains open.
Without protected checks a fixed-rank signed module still admits the
polynomial mean at logarithmic lower degree when the integrality and
positive rows each have fixed positive marginal probability and are
independent across sites within each fiber. The two stages use all
integrality rows and then all positive rows. The
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/VANDERMONDE_SWITCH_SHELLS.md#signed-switches-and-affine-targets}{signed-mask proof}
gives the biased, limited-independence and affine excess hypotheses, and the
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/PAIRED_SWITCH_PLACEMENT.md#successive-child-ideals-through-a-fixed-search-radius}{successive child-ideal test}
certifies prescribed runs for every completion. At \(m=\Theta(\log^2 n)\)
the independent partial-fiber model with growing \(t\) retains the
expected quasipolynomial bound when \(t\log p=O(\log n\log\log n)\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/VANDERMONDE_SWITCH_SHELLS.md#complete-affine-lists-on-independent-partial-fibers}{Proof, including exceptional draws}.

\section{Other structured lattices}
The proof above starts from ordinary Gram matrices. Some other code
families admit a different route to their shortest words when the
input supplies a symmetry or the coordinates used to build the code.
We start with two examples in given coordinates: a Reed--Muller code,
where a linear projection preserves a shortest word, and Craig's
lattice, where a pair of polynomial fibers constructs one.

A \emph{dyadic mark} gives the integral matrix for multiplication by
\(X\) in \(R=\mathbb Z[X]/(X^d+1)\), where \(d\) is a power of two.
The action preserves the input pairing. For example,
\((x_1,x_2)\mapsto(-x_2,x_1)\) preserves the code line
\(\langle(1,2)\rangle\) over \(\mathbb F_5\). With the first choice of
axes in our five-symbol example its matrix in the input basis is
\(\left(\begin{smallmatrix}1&2\\-1&-1\end{smallmatrix}\right)\).
Its square is \(-I\). In a marked input that matrix is given along with
the Gram matrix. Write \(r=N/d\) for the rank over the cyclotomic field.

The first application uses a separate result about marked lattices.
For a rank-\(k\) sublattice, \(\det(B^{\mathsf T}GB)\) is the square
of its covolume, where the columns of \(B\) are an integer basis in
the input coordinates. Define
\[
       s_1(L)=\min_{k,B}\det(B^{\mathsf T}GB)^{1/k},
\]
taking all \(k\ge1\) and integer matrices with \(k\) independent
columns. The \href{https://github.com/sashakolpakov/hooiwagen/blob/d13b9cc7b77756fad3a4669641f3067b5208b95f/notes/research-audits/dyadic-single-row/COMPLETE_AFFINE_BALLS_IN_EVERY_FIXED_CYCLOTOMIC_MODULE_RANK.md}{fixed-radius list theorem}
states that for fixed \(r\) and fixed positive rational \(C\), given a
marked lattice, a rational center \(z\), and a rational squared radius
\(0\le T\le C s_1(L)\), one can list every word at squared distance at
most \(T\) from \(z\). Boundary points and empty lists are included.
The algorithm has zero error and expected quantum running time
\(2^{O_{r,C}(\log^2(2d))}\operatorname{poly}_{r,C}(S)\), where \(S\)
is the input bit length. Its homogeneous corollary, at center zero,
computes the required radius from the mark and Gram. Applying it to
shortest-vector search therefore requires a geometric proof that the
ball contains a nonzero word. The next paragraph gives that proof
for bounded moduli.

Suppose the input carries an isometric dyadic mark of fixed native rank and, for a fixed integer \(q\), lies between an unknown scaled cube and its multiple by \(q\). Let \(\gamma\) be the squared length of a cube axis. Every sublattice of the cube has squared determinant slope at least \(\gamma\), by integrality of its unscaled Gram determinant. The lattice contains all \(q\)-axes, so its minimum is at most \(q^2\gamma\le q^2s_1\), where \(s_1\) is the first canonical squared slope. The certified fixed-radius list therefore returns the complete first shell in zero-error expected quantum time \(2^{O_q(\log^2(2N))}\operatorname{poly}(S)\) at fixed native rank. The center is zero and a rational upper approximation to \(q^2s_1\) within a factor two suffices. This covers marked Construction~A at bounded composite moduli as well.

In the supplied evaluation coordinates of a prime-field Reed--Muller code of length \(N=p^m\), every order admits deterministic classical exact SVP in \(p^{O(p^2)}\operatorname{poly}(N)\) time. For order \(j\), membership requires the integer word to annihilate every monomial of degree below \(m(p-1)-j\) modulo \(p\). A shortest word has squared length at most \(p^2\) by the modulus axes, hence at most \(p^2\) nonzero coordinates. For \(m>4\), some linear map to \(\mathbb F_p^4\) separates that support, since the expected number of collisions is at most \(\binom{p^2}{2}/p^4<1\). Summing over its fibers preserves the norm of this word and all the required moments by polynomial pullback. Conversely, extension by zero on a fixed four-flat preserves the same tests. The algorithm consequently solves just the model on \(\min(m,4)\) variables with the original degree threshold, and embeds its answer. Enumerating at most \(p^2\) signed unit steps there covers every candidate. The affine projection argument also appears in \href{https://arxiv.org/abs/2612.06746}{Lou, Li and Wang, Lemma~3.1}.

\paragraph{Moment checks in Craig's lattices.}
In the standard coordinates indexed by \(\F_p\), Craig's lattice
\(A_{p-1}^{(s)}\) consists of integer words of sum zero whose moments
of degrees \(1,\ldots,s-1\) vanish modulo the odd prime \(p\).
If \(s\mid p+1\) and \(h=(p+1)/s\ge4\), a shortest word of squared
length \(2s\) can be constructed in polynomial time. Indeed, a shorter
nonzero word would give disjoint positive and negative multisets of the
same size \(t=\|v\|_1/2<s\). Their first \(t\) power sums agree.
Since \(t<p\), Newton's identities give identical root polynomials,
contradicting disjointness. To attain the bound, scan the fibers of the
monic Dickson polynomial \(D_s(X,a)\) for a nonsquare \(a\in\F_p\).
The norm-one subgroup construction gives at least \(\lfloor h/2\rfloor\)
fibers of size \(s\). The root polynomials of two such fibers differ
only in their constant terms, so subtracting their indicators satisfies
every moment check.\footnote{\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/CRAIG_LATTICE_MINIMA.md}{Full fiber proof and secant bound} and
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/craig_coset_collision.py}{construction and verifier}.}

Here is why the scan finds two full fibers. The recurrence
\(D_0=2,\ D_1=X,\ D_j=XD_{j-1}-aD_{j-2}\) gives
\(D_s(z+a/z,a)=z^s+(a/z)^s\). In \(\mathbb F_{p^2}^\times\), choose
a generator \(g\) and put \(v=g^{p-1}\), of order \(p+1\). Write
\(a=(g^{p+1})^e\), with \(e\) odd because \(a\) is a nonsquare.
Every \(z_i=g^e v^i\) has norm \(a\), so
\(a/z_i=z_i^p=z_{e-i}\) and \(z_i+a/z_i\) belongs to \(\mathbb F_p\).
The powers \(z_i^s\) take \(h=(p+1)/s\) values indexed by
\(i\bmod h\), each with \(s\) preimages. Conjugation pairs the indices
\(i,e-i\). Since \(e\) is odd, \(2i=e\bmod h\) has no solution if \(h\) is even and one if \(h\) is odd. This leaves \(\lfloor h/2\rfloor\) pairs of distinct indices.
Each pair gives \(2s\) values of \(z_i\) and hence \(s\) distinct traces
\(z_i+a/z_i\), since a trace \(x\) determines the two conjugate roots of \(Z^2-xZ+a\).
All these traces map to the same Dickson value. Different pairs give
different values because the two powers in a pair have product \(a^s\)
and their sum determines them as an unordered pair. Being monic of degree \(s\),
\(D_s\) has no other roots in such a fiber. The extension field is used
only for this count. The computation scans the \(p\) elements of \(\mathbb F_p\).

Binary evaluation uses \(D_{2j}=D_j^2-2a^j\) and
\(D_{2j+1}=D_jD_{j+1}-a^jX\), taking \(O(p\log s)\) field operations
for the scan. We compared it with the defining two-term recurrence at
all \(p\) sites, using the same least nonsquare and the same two fibers.
Both methods returned identical value tables and words. Each checked
the integer sum, squared norm and all \(s\) field moments. The entries
below give the median construction, verification and total times in
milliseconds over six interleaved runs per method on an Apple M5.
Compilation, startup and common parameter selection are excluded.
\[
\begin{array}{rrr@{\qquad}rrr@{\qquad}rrr}
\toprule
 p&s&\mu&\multicolumn{3}{c}{\text{Recurrence}}&
             \multicolumn{3}{c}{\text{Binary evaluation}}\\
 &&&\text{Build}&\text{Check}&\text{Total}&\text{Build}&\text{Check}&\text{Total}\\
\midrule
1{,}009&202&404&1.655&0.095&1.748&0.067&0.091&0.158\\
10{,}009&2{,}002&4{,}004&254.36&16.14&272.46&1.852&24.65&26.46\\
\bottomrule
\end{array}
\]
At \(p=10{,}009\) the verified word also lies in the depth-\(2{,}001\)
lattice. The lower bound and the even squared length of every zero-sum
word then leave two values, \(4{,}002\) and \(4{,}004\).
One might try to attain \(4{,}002\) by deleting a point \(c\) from a full
fiber of \(f=D_{2002}(X,a)\). The quotient \((f(X)-f(c))/(X-c)\)
has the required \(2{,}001\) zeros. Each nonzero fiber, however, gives
intersections of the graph of \(f\) with a nonhorizontal line and has
at most eight points.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/craig_dickson_compare.cpp}{Matched C++ construction and checks}
and \href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/craig_dickson_compare.json}{individual timings and operation counts}.

\paragraph{Small-index Barnes--Wall sublattices.}
Let \(L\) have index \(I\le N^K\) in a supplied, rationally scaled Barnes--Wall model \(B\) of real rank \(N=2D\), where \(D=2^s\) and \(K\) is fixed. The complete first shell of \(L\) can be found deterministically in \(2^{O_K(\log^2(2N))}\operatorname{poly}(S)\) classical time. Normalize \(\mu(B)=D\). For fixed \(t>K\), the vectors
\((1+i)^t{\bf1}_{\operatorname{graph}(A)}\), for binary linear maps \(A:\mathbb F_2^{s-t}\to\mathbb F_2^t\), are Barnes--Wall minima by the Reed--Muller inclusion in \href{https://arxiv.org/pdf/1112.1994\#page=10}{Grigorescu--Peikert, Facts~2.7--2.8}. Two graphs meet over \(\ker(A-A')\), of size \(2^{s-t-\operatorname{rank}(A-A')}\ge 2^{s-2t}\), so their words differ by squared length at most \(2(1-2^{-t})D\). In growing dimension there are \(2^{t(s-t)}>I\) graphs. Computing \(I+1\) labels modulo \(L\) gives a nonzero collision difference in this ball. Bounded dimensions use exact SVP directly.

To list the whole origin ball through \(2(1-\delta)D\) for fixed \(\delta=2^{-t}\), try all \(D^2-1\) Pauli splittings. Their mean squared imbalance for a word of squared length \(q\) is \(q^2/(D+1)\). One split gives halves of squared lengths at most \((1-\delta)D\) and \((1-\delta)D+\sqrt D\), respectively. Recursively list the lighter half once in dimension \(D/2\). Given it, the partner lies in its coset modulo \((1+i)B_{s-1}\), of squared minimum \(D\) for the difference lattice. At sufficiently large \(D\), the partner's cap is at most \((1-\delta/2)D\), where all-center decoding is polynomial. Trying both orders and the polynomially many splittings costs a polynomial factor per level. Undo each split and filter by exact membership in \(L\). See \href{https://arxiv.org/html/2610.15288v1}{Cao--Hu--Huang--Yang, Sections~3--4}, and \href{https://arxiv.org/abs/1112.1994}{Grigorescu--Peikert, Theorems~1.2 and~1.4}.

For a hidden ambient model and odd \(I\le N^K\), try all odd indices through \(N^K\) and test the only possible rational squared scale from the Gram determinant. In the resulting integral normalization the odd part of \(L^\#/L\) has order \(I^2\), since the standard model has power-of-two discriminant. Test subgroups of order \(I\) by enumerating at most \(\lfloor\log_2 I\rfloor\) generators. This costs \(\exp(O(\log^2(2I)))\operatorname{poly}(S)\) and includes \(B/L\). Run bounded isometry trials on the integral overlattices and repeat complete passes until an integral unimodular basis change gives exact Gram equality. This gives zero-error expected quantum time of the same order in \(N\) on the promised inputs. Rank \(4^j\) needs only the Gram. Rank \(2\cdot4^j\) also requires the transported standard complex structure and verification that the isometry preserves it \cite[Theorem~31.7(c) and Remark~41.7]{ref:code-lattices:galactic}.

The supplied \href{https://arxiv.org/abs/1805.01196}{Hu--Nebe models} also give the complete first shell, even at large index. In either sandwich \(2B^\#\subseteq\Gamma\subseteq B\) or \(B\subseteq\Lambda\subseteq B^\#\), 2-modularity makes the inner minimum twice the outer minimum. List the outer lattice through this closed endpoint and filter. For the worst all-center list size \(L_s(C)\) at squared radius \(CD\), orient the closer half first. Its normalized cost \(a\le C\) and the partner's coset cost \(b\) satisfy \(a/2+b\le C\). Splitting at \(a=2C/3\) gives \(L_s(C)\le4L_{s-1}(C)L_{s-1}(2C/3)\). Two iterations in the radius argument take \(2\) to \(8/9\), where the list is polynomial. The recurrence and the output-sensitive decoder give \(2^{O(\log^3(2N))}\operatorname{poly}(S)\) classical time. See also the \href{https://arxiv.org/abs/2001.05907}{two-thirds split of Corlay--Boutros--Ciblat--Brunel}.

There is a separate polynomial bound for sections of unbounded index. In a supplied standard Barnes--Wall frame, suppose the rational section is the direct sum of local spaces of rank at most \(u\) on parallel blocks (cosets of a binary subspace). A shortest word exists on at most three blocks. Indeed, four occupied block labels can be sent bijectively to \(\mathbb F_2^2\) by an affine map: prescribe it on an affine basis of the four points, respecting the parallelogram relation if there is one. Each cell indicator is quadratic on the binary coordinates, so its sign change preserves the Barnes--Wall lattice. Subtracting the sign-changed word puts twice its projection in the original section. If all four cells are occupied these four nonzero words have total squared norm four times the shortest grade, hence all four are shortest. Each has fewer occupied blocks. Enumerating triples of blocks and solving exact SVP on their saturated sections therefore finds one shortest word in \(2^{O(u)}\operatorname{poly}(S)\) time. This applies to the displayed parallel partition and includes the case of three occupied blocks.

From an ordinary rational Gram alone, a designated standard integral
Barnes--Wall tensor factor of rank \(4^j\ge4\) can also be recovered in
zero-error expected quantum time \(2^{O(\log^2(2N))}\operatorname{poly}(S)\), for
arbitrary cofactor rank and discriminant. The recovered chart is checked
by a Gram identity and unimodularity. If every indecomposable component
has residual rank at most \(b\) after removing such factors, the complete
shortest shell costs \(2^{O(\log^2(2N)+b)}\operatorname{poly}(S)\). The argument uses
purity of minima in these tensor products.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/HIDDEN_RATIONAL_TENSOR_FACTORS.md#a-barneswall-factor-from-the-ordinary-gram}{Factor recovery, cancellation and shell proof.}

\paragraph{A shortest generator on a supplied evaluation grid.}
Let the \(i\)th coordinate range over \(n_i=2\) or \(3\) points, starting
at zero, and let \(N=\prod_i n_i\). Use \(1,x\) on two points and
\(1,x-1,\binom{x}{2}\) on three. Their products \(b_u\), indexed by
\(0\le u_i<n_i\), form a unimodular integer basis of the evaluation
vectors. Assign each product a positive integer scale \(s(u)\) from one
divisibility chain. Assume successive ratios are odd whenever the grid
has a three-point coordinate. For \(M=\sum_u\Z s(u)b_u\),
\[
      \mu(M)=\min_u s(u)^2\prod_i(n_i-u_i).
\]
Each displayed cost is attained since the nonzero entries of \(b_u\)
are signed units. For the lower bound divide a nonzero word by the
largest chain value \(s\) dividing all its coefficients in this basis.
If \(s\) is the last value, integrality alone gives squared length
at least \(s^2\), and the basis contains a single-site word of cost
at most \(s^2\). Otherwise choose a prime in the next ratio at
which the divided coefficients have insufficient common valuation.
Remove that common prime power and reduce. This leaves a nonzero
polynomial using only indices with \(s(u)\le s\). Successive univariate
root bounds give at least \(\prod_i(n_i-u_i)\) occupied sites for its
lexicographically leading index \(u\). Each occupied site cost at least
\(s^2\) in the original word.

Scanning the generators thus finds a shortest vector in classical
polynomial time.

Enumerating all equality cases costs
\(2^{O(\log^4(2N))}\operatorname{poly}(S)\). On a binary grid with
power-of-two scales, a Barnes--Wall lattice containing \(M\) has the
same minimum, so listing its first shell and filtering reduces this to
\(2^{O(\log^2(2N))}\operatorname{poly}(S)\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/HIDDEN_RATIONAL_TENSOR_FACTORS.md#signed-newton-grids-and-tensor-purity}{Equality cases, shell enumeration and tensor products.}

\section{Exact classical checks}
For the two-input problem we tested a ternary code of length 16, dimension 6 and hull dimension 4. We independently changed the integer bases and gave the search only the two Gram matrices. At the original scale each input had exactly two compatible cubes. The first target cube failed a signed-permutation test. On one side a coordinate was absent from every word with exactly five or six nonzero coordinates. On the other every coordinate occurred in at least one such word. The second target cube gave an integral map \(U\) with \(\det U=-1\) and \(U^{\mathsf T}G_2U=G_1\) exactly. Thus comparing the first recovered cube on each side can miss a lattice isometry. Here exact length-one enumeration and exhaustive signed comparison stood in for the quantum subroutines and the graph test.

The replay also recovered an isometry on a four-dimensional binary input with three compatible cubes at its original scale, and on an eight-dimensional ternary input with eight. A binary pair with equal Gram determinants \(64\) and different minima gave a negative control.

In dimension eight a scrambled binary input with a two-dimensional hull gave a four-dimensional discriminant space over \(\F_2\). Of 35 planes, 15 were maximal isotropic. Nine corresponding integral unimodular neighbors were cubes. The other six had no unit vectors. The recovered charts gave precisely the 48 shortest vectors of squared length \(44/13\) found by independent enumeration in the original Gram. In the small tests, exhaustive unit-vector enumeration stood in for quantum cube recognition.

For the two large examples the prime is 65,537 and \(b=2\). Exact rational enumeration gave the lower minima. Theorem~\ref{ref:code-lattices:thm:guarded-fibers} then gave the entire parent shell for every completion of the guards.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
\(n\)& \(m\)& \(\mu_0\)& \(T\)& squared minimum \(E\)& shortest vectors\\
\midrule
8,192&32&42,170&16&678,721&16,384\\
32,768&16&6,370&261&1,666,332&65,536\\
\bottomrule
\end{tabular}
\end{center}
The second row covers \(\binom{1787}{763}^2>2^{3507}\) balanced masks with the guards alone fixed. For one concrete mask in each row we also checked a lifted minimum at all 4,096 and 16,384 original roots respectively. These are coefficient-space certificates. A separate blind test in dimensions 16 and 32 recovered the marked coordinates and compared the complete transported shell with exact search in the supplied Gram. The degree-32 case recovered the omitted prime 193, squared scale \(17/15\), and all 128 minimizers of squared length \(51/5\). No experiment used a quantum computer.

To reproduce the classical checks, run these commands from the repository root.
\begin{verbatim}
gp -q -f -s 256000000 code/experiments/hidden_hull_isometry.gp
pkg=code/working-papers/hidden-code-lattices/announcement-package
gp -q -f -s 256000000 "$pkg/experiments/small_hull_cube.gp"
gp -q -f -s 256000000 code/experiments/reversible_hidden_chart.gp
gp -q -f -s 256000000 code/experiments/reversible_guarded_shell.gp
\end{verbatim}

A general concealed code may have a large hull, and for growing \(p\) its shortest vector may use many axes even after coordinates have been recovered. The finite bilinear-space search and the support bound address these distinct difficulties. A uniform quasipolynomial algorithm for exact SVP on arbitrary fixed-ring-rank dyadic modules remains open.

\clearpage
\endgroup
\begingroup
\chapter{Inside a random principal ideal}
\hypertarget{ref:random-principal-ideals}{}\label{ref:random-principal-ideals}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}
\let\Rring\relax
\newcommand{\Rring}{\mathbb Z[\zeta]}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}

\begin{quote}\small\noindent\textbf{Overview.}
How can we find the shortest multiples of a polynomial when we know
only a basis of the lattice they form? We consider multiplication
modulo \(X^n+1\), with \(n\) a power of two, and measure length by the
Euclidean norm of the coefficients. Suppose the hidden polynomial is
drawn with independent coefficients from a fixed centered, bounded,
nonconstant integer distribution. On a fraction \(1-o(1)\) of draws,
a quantum algorithm finds every shortest nonzero vector in expected
\(n^{O(\log n)}\operatorname{poly}(\beta)\) time with zero output error,
where \(\beta\) is the input bit length. An arbitrary ideal basis
suffices, as does a Gram matrix together with the action of \(X\).
The proof pairs the squared absolute values of the hidden polynomial
at opposite roots \(\omega,-\omega\). From the lattice data we recover
candidates for their ratio and sum, then use a verified generator
basis to enumerate every tie.
For sparse ternary coefficients of density \(\theta\), separate
algorithms have running times averaged over all nonzero draws.
Up to polynomial factors these are \(\exp(O(n\sqrt\theta))\)
classically for the entire shell and \(\exp(O(n\theta^{2/3}))\)
quantumly for one shortest vector with bounded error.
\end{quote}

\section{The problem}
Consider integer polynomials with the rule \(X^4=-1\). Multiplication
by \(X\) rotates the four coefficients and changes the sign of the
coefficient that wraps around. Let \(v=2+X\) and \(w=Xv\). The four
rotations of \(v\) form a basis for the set of all its multiples.
Someone giving us that lattice can replace its first two basis vectors
by \(v+Mw\) and \(v+(M+1)w\) for any integer \(M\). The new columns
span the same lattice because their difference is \(w\), and subtracting
\(Mw\) from the first gives \(v\). Both displayed columns can be very
long. How can we recover \emph{all} the shortest vectors from such a
basis?

In degree \(n\) we use \(R=\mathbb Z[X]/(X^n+1)\). The unknown polynomial
\(f\) generates the ideal \(fR=\{fg:g\in R\}\), the lattice of all
its multiples. The input may give their coefficients in a basis, or it
may give just two matrices in that basis. The Gram matrix \(G\) tells
us the squared length \(u^{\mathsf T}Gu\) of an integer column \(u\).
The matrix \(J\) tells us which column represents its rotation by \(X\).
For every nonzero \(u\), its \(n\) rotations are independent over
\(\mathbb Q\), since a dependence would yield a nonzero polynomial of degree
less than \(n\) that annihilates \(u\) in the field
\(\mathbb Q[X]/(X^n+1)\). The rotations also have the same length.
Consequently one shortest vector gives \(n\) independent vectors of
that length. Other shortest vectors can still occur, and the algorithm
must find those as well.

Why should a random generator help when we are never given its
coefficients? Evaluate each lattice word at the \(n\) complex roots
\(\omega\) of \(X^n+1\). In these coordinates multiplication by \(f\)
multiplies the value at \(\omega\) by \(f(\omega)\). A basis made from
the rotations of \(f\) therefore has a geometry governed by the \(n\)
numbers \(|f(\omega)|^2\). On typical draws this geometry makes a
complete search affordable. The problem is to find a generator with
that property using only the input lattice. The quantum steps below
produce candidates. A classical computation checks each candidate and
enumerates the lattice points through a squared length already
attained by a nonzero word. This last step proves shortestness and
counts every tie.

Write \(\zeta=\exp(\pi i/n)\), \(K=\mathbb Q(\zeta)\) and \(R=\Rring\). For \(u=\sum_{j<n}u_j\zeta^j\) put \(\|u\|_0^2=\sum_j u_j^2=\av(u\bar u)\), where \(\av\) is the average over all embeddings of \(K\). Write \(\GM\) for geometric mean of positive conjugates. The \emph{shortest shell} is the set of all nonzero vectors attaining the least squared length.
\begin{refRandomPrincipalIdealstheorem}\hypertarget{ref:random-principal-ideals:thm:main}{}\label{ref:random-principal-ideals:thm:main}
Let \(n\) grow through powers of two. Draw \(f_j\) independently from the same fixed centered bounded integer distribution of positive variance. Present \(fR\) in its coefficient metric, up to an arbitrary positive rational scale, by an ideal basis, or by a Gram matrix \(G\) and the matrix \(J\) of multiplication by \(\zeta\) in an arbitrary integral basis. On a fraction tending to one of the draws, the algorithm finds the complete shortest shell and witnesses for all successive minima in zero-output-error expected quantum time \(n^{O(\log n)}\operatorname{poly}(\beta)\), where \(\beta\) is the written input length.
\end{refRandomPrincipalIdealstheorem}
The probability concerns the draw of \(f\). For each good draw, the expected time concerns the algorithm's randomness and is uniform over changes of basis. Fair signs and uniform ternary coefficients are examples of the fixed-law theorem. Its time bound applies to the good draws. Section~\ref{ref:random-principal-ideals:sec:sparse-ternary} separately bounds the mean over every nonzero draw from the sparse ternary law. The solver never needs the sampled coefficients or their variance. An ideal basis gives \(G,J\) by rational linear algebra. Any nonzero vector and its first \(n-1\) rotations are independent, so a shortest vector yields witnesses at all successive minima.

The short-generator problem provides a comparison. Cramer, Ducas, Peikert and Regev recover a short generator from another generator differing by a cyclotomic unit under a logarithmic concentration hypothesis \cite[Theorem 4.1]{ref:random-principal-ideals:cdpr}. Conjugate quotients and subfield reduction also appear in earlier principal-ideal algorithms \cite[Section 3]{ref:random-principal-ideals:subfield}. Here we start from the marked Gram and verify shortestness among all vectors. We use the canonical-filtration and ball-listing theorems of \cite{ref:random-principal-ideals:galactic}, prescribed-generator recognition of Lenstra and Silverberg \cite{ref:random-principal-ideals:lensil}, and classical enumeration \cite{ref:random-principal-ideals:fp}. The new step is the use of a dyadic residue and the statistics of two conjugates to recover the missing Hermitian value.

\section{What the marked input determines}
The matrix \(J\) lets us recover polynomial coordinates, even when
the input gives only matrices. Choose any nonzero column
\(e\in\mathbb Z^n\) and form \(T=(e,Je,\ldots,J^{n-1}e)\).
The independence argument in the opening gives \(\det T\ne0\).
Identify a column \(a\in\mathbb Q^n\) with
\(\sum_{j<n}a_j\zeta^j\in K\). The vector with polynomial coordinates
\(a\) has original coordinates \(Ta\), and applying \(J\) corresponds
to multiplying \(a\) by \(\zeta\). The vectors of the input lattice
correspond exactly to \(I=T^{-1}\mathbb Z^n\). This is a
\emph{fractional ideal} because it is closed under multiplication by \(R\),
and one common integer denominator puts it inside \(R\).

The metric must be transferred as well. Write
\(\langle u,v\rangle=u^{\mathsf T}Gv\) for the pairing in input
coordinates and \(q(u)=\langle u,u\rangle\) for squared length. The element
\[
   \alpha=\sum_{k=0}^{n-1}\langle e,J^ke\rangle\zeta^k
\]
satisfies \(\langle Ta,Tb\rangle=\av(\alpha a\bar b)\), where the
bar denotes complex conjugation. Indeed, \(\av(t\zeta^{-k})\)
extracts coefficient \(k\) of \(t\) because the average of the conjugates
of \(\zeta^j\) vanishes for \(0<|j|<n\). The definition of \(\alpha\)
gives the claimed identity for \(a=1,b=\zeta^k\). Rotation invariance
and bilinearity then give it for all \(a,b\). Symmetry gives
\(\bar\alpha=\alpha\), since
\(\langle e,J^{n-k}e\rangle=-\langle e,J^ke\rangle\) for \(0<k<n\).
Positive definiteness says that every real conjugate of \(\alpha\)
is positive.

For input basis columns \(u_i,u_j\), the same calculation recovers
every coefficient of
\(\alpha(T^{-1}u_i)\overline{(T^{-1}u_j)}\)
as \(\langle u_i,J^k u_j\rangle\). The integer span of these field elements is the
\emph{value ideal} \(V=\alpha I\bar I\). A basis for \(V\) is
computed by clearing denominators and reducing the coefficient
matrix to integer column Hermite normal form. These operations take
polynomial time in the written bit length.

The ideal arithmetic below also uses inverses and norms. The inverse
\(A^{-1}\) consists of the \(t\in K\) for which \(tA\subseteq R\),
a condition that can be imposed on a basis of \(A\). The absolute
ideal norm \(N(A)\) is the covolume of \(A\) divided by that of \(R\)
in the power basis. For integral \(A\) this is the index \([R:A]\).
Working locally at a prime ideal means allowing denominators outside
that prime. This permits the residue calculation at the prime over two
to be made separately from all odd primes.

In the hidden presentation \(I=vR\), so \(V=hR\) with \(h=\alpha v\bar v\). Up to the common scale the conjugates of \(h\) are \(|f(\zeta^a)|^2\) for odd \(a\bmod 2n\). The ideal \(V\) is known. The particular generator \(h\) is the quantity we seek. Its mean divided by its geometric mean tends in probability to \(e^{\gamma_{\rm E}}=1.78107\ldots\), where \(\gamma_{\rm E}\) is Euler's constant. The ratio and sum below have limiting geometric-mean bounds that permit recovery from their ideals.
\section{Recovering a generator from its conjugate ratio and sum}
\hypertarget{ref:random-principal-ideals:sec:acquisition}{}\label{ref:random-principal-ideals:sec:acquisition}

Take \(n\ge4\), let \(\tau(\zeta)=-\zeta\), and retain \(I,\alpha,V=hR\) from the previous section. The ratio \(y=h/\tau h\) need not belong to the ring of integers. Its ideal and a congruence class in that ideal can nevertheless be computed.

\subsection{A congruence for the ratio}

The known ideal \(A=V(\tau V)^{-1}\) equals \(yR\) and has absolute norm one. Let \(\mathfrak p=(\pi)\), \(\pi=1-\zeta\), be the unique prime over two, with \(v_{\mathfrak p}(2)=n\). On \(R\) the automorphism \(\tau\) is the identity modulo \(2R\), as one sees on the power basis. This congruence extends to the localization \(R_{\mathfrak p}\). Write \(h=\pi^m u\) there with \(u\) a local unit. Since \(K/K^+\) is totally ramified at two and \(h\in K^+\), the integer \(m\) is even, including for fractional \(V\). The global unit \(\pi/\tau\pi\) differs from one by an element of \(\mathfrak p^{n-1}\), because \(\pi-\tau\pi=-2\zeta\). Its square is one modulo \(2R\). It follows that
\[
    y=(\pi/\tau\pi)^m u/(\tau u)\equiv1\pmod{2R_{\mathfrak p}} .
\]

We can therefore compute \(r\in A\) such that \(y\in r+2A\). Indeed \(A_{\mathfrak p}=R_{\mathfrak p}\), so an odd integer \(D>0\) clears the denominators of \(A\). The integral ideal \(DA\) is coprime to \(2R\). Solve \(s\in DA,\ s-D\in2R\) by integer linear algebra and take \(r=s/D\). Then \(y-r\) belongs to \(2A\) at \(\mathfrak p\), and at every other prime this follows from \(y,r\in A\). The same \(r\) works for every totally positive generator of \(V\).

\subsection{A polynomial that vanishes at the ratio}

For a Euclidean lattice \(L\), write \(\nd(L)=\det(L)^{1/\operatorname{rank}L}\), where \(\det(L)\) is its covolume. The first nonzero term \(S\) of the canonical lattice filtration is semistable, with \(\nd(S)\le\nd(L)\). Semistability means that every nonzero sublattice of \(S\) has normalized determinant at least \(\nd(S)\). The filtration is invariant under isometries. For a marked dyadic module of fixed ring rank, Corollary~9.9 of \cite{ref:random-principal-ideals:galactic} computes it with a verifiable certificate in expected \(2^{O(\log^2(2n))}\) times a polynomial in the input bit length. We use these facts as follows.

\begin{refRandomPrincipalIdealslemma}\hypertarget{ref:random-principal-ideals:lem:acq-evaluation}{}\label{ref:random-principal-ideals:lem:acq-evaluation}
Let \(M\) be a marked \(R\)-lattice with a Hermitian metric at each embedding. Suppose a \(K\)-linear functional on its span maps \(M\) into \(R\) and has operator norm at most \(U_\sigma\) at \(\sigma\), using the coefficient norm on the target. If \(\nd(M)\GM_\sigma U_\sigma<1\), the functional vanishes on the first nonzero filtration term of \(M\).
\end{refRandomPrincipalIdealslemma}
\begin{proof}
The term \(S\) is preserved by the isometry \(\zeta\), so its rational span is a \(K\)-space. If the restriction were nonzero, divide \(S\) by its saturated kernel and use the orthogonal quotient metric. Covolumes multiply across this quotient. Semistability of \(S\) thus gives \(\nd(S/\ker)\le\nd(S)\), also when the kernel is zero. The quotient has field rank one. Its map to \(K\) scales the normalized determinant by at most \(\GM_\sigma U_\sigma\), since the volume multiplier on each complex line is the square of its length multiplier. The image is a nonzero integral ideal and has normalized determinant at least one in the coefficient norm. This contradicts the hypothesis.
\end{proof}

\begin{refRandomPrincipalIdealsproposition}\hypertarget{ref:random-principal-ideals:prop:acq-ratio}{}\label{ref:random-principal-ideals:prop:acq-ratio}
Fix an integer \(d\ge2\). A single filtration computation at ring rank \(d\) yields a polynomial of degree at most \(d-1\) vanishing at all ratios \(y=h/\tau h\) that satisfy
\begin{equation}\hypertarget{ref:random-principal-ideals:eq:acq-ratio-bound}{}\label{ref:random-principal-ideals:eq:acq-ratio-bound}
       \sqrt d\left(\frac{\GM_\sigma(1+\sigma y)}
                          {2^{3/2-1/d}}\right)^{d-1}<1 .
\end{equation}
\end{refRandomPrincipalIdealsproposition}
\begin{proof}
Use the lattice of polynomials
\[
        M=\bigoplus_{j=0}^{d-1}(2A)^{-j}(T-r)^j .
\]
At \(T=y\) every term takes an integral value. To choose a metric, let \(C_j\) be the Chebyshev polynomial \(C_j(\cos t)=\cos(jt)\). Make the following rational polynomials orthonormal at every embedding:
\[
   Q_j(T)=(1+T)^{d-1}C_j\!\left(\frac{2T}{1+T}-1\right),
       \qquad 0\le j<d .
\]
The substitution \(P(U)\mapsto(1+T)^{d-1}P(T/(1+T))\) is triangular of determinant one in monomial coordinates. The leading coefficient of \(C_j(2U-1)\) is \(2^{2j-1}\) for \(j\ge1\), and \(C_0=1\). The coefficient determinant of the \(Q_j\) is consequently \(2^{(d-1)^2}\) in absolute value. On the lattice side translation by \(r\) has determinant one, and \(N(2A)=2^n\). Taking the \(nd\)-th root of the covolume in the chosen metric gives
\[
              \nd(M)=2^{-(d-1)/2}\,2^{-(d-1)^2/d}.
\]
For every \(t>0\) the Chebyshev argument lies in \([-1,1]\). Hence the evaluation norm \((\sum_j |Q_j(t)|^2)^{1/2}\) is at most \(\sqrt d(1+t)^{d-1}\). Lemma~\ref{ref:random-principal-ideals:lem:acq-evaluation} gives the claim for any nonzero polynomial of the first filtration term.
\end{proof}

Factor the returned polynomial over \(K\) and retain its totally positive real roots \(y\) satisfying \(y\tau y=1\), \(yR=A\) and \(y-r\in2A\). We take \(d=128\). When \(\log\GM_\sigma(1+\sigma y)\) tends to one, the logarithm of the left side of \eqref{ref:random-principal-ideals:eq:acq-ratio-bound} tends to
\(\tfrac12\log128+127[1-(3/2-1/128)\log2]<-1.93\).

\subsection{Decoding the sum in the smaller field}

Put \(K_0=\mathbf Q(\zeta^2)=K^\tau\), \(R_0=\mathcal O_{K_0}\). For each candidate ratio form the fractional ideals
\[
             W=(1+1/y)V,\qquad W_0=W\cap K_0 .
\]
Contraction is an intersection of rational lattices. On the true branch \(z=h+\tau h\) belongs to \(K_0\), and \(W=zR\). It follows that \(W_0=zR_0\). In particular \(g=N_{K_0/\mathbf Q}(W_0)^{\,2/n}\) equals \(\GM_\sigma\sigma z\), whether the average is taken in \(K_0\) or \(K\). This equality preserves the scale of the actual sum throughout the degree reduction.

\begin{refRandomPrincipalIdealsproposition}\hypertarget{ref:random-principal-ideals:prop:acq-sum}{}\label{ref:random-principal-ideals:prop:acq-sum}
Choose a rational \(b\) with \(|b-4g/3|\le g/n\) by rational root approximation. A rank-one list-decoding call over \(R_0\) includes the true \(z\) whenever
\[
                   \bigl(\av_\sigma|\sigma z-b|^2\bigr)^{1/2}
                            \le 20g/21 .
\]
\end{refRandomPrincipalIdealsproposition}
\begin{proof}
Multiplication by \(\zeta^2\) is an isometry of \(W_0\) in coefficient norm and acts irreducibly over \(\mathbf Q\). Its first canonical filtration term must therefore have full rank and, being saturated, equals \(W_0\). The least normalized determinant among its nonzero sublattices is \(\nd(W_0)=g\). The arbitrary-center decoder of \cite[Theorem~B(a)]{ref:random-principal-ideals:galactic}, with parameter \(21/20\) and target \(b\), has guaranteed radius at least \(20g/21\) and a constant list bound.
\end{proof}

For our filter distribution, \eqref{ref:random-principal-ideals:eq:filter-spectrum} gives the conjugates of \(z\), divided by a common positive number, limiting mean \(2\), variance \(2\), and geometric mean \(g_*=\exp(1-\gamma)\), where \(\gamma\) is Euler's constant. It also gives \(\log\GM_\sigma(1+\sigma y)\to 1\), since \(1+y=z/(\tau h)\). The limiting distance from the chosen center divided by \(g\) is then
\[
             \sqrt{2/g_*^2+(2/g_*-4/3)^2}<0.927<20/21 .
\]
For every returned sum require total positivity and \(zR_0=W_0\), then set \(h'=z/(1+1/y)\). Test \(h'R=V\) and use \cite[Theorem~1.3]{ref:random-principal-ideals:lensil} on \(I\) to find \(v'\) with \(v'R=I\) and \(v'\bar v'=h'/\alpha\), when one exists. Both identities are checked in the original ideal. The rotations of a verified \(v'\) give an integral basis for the physical enumeration of Section~\ref{ref:random-principal-ideals:sec:random-principal-probability} \cite{ref:random-principal-ideals:fp}. All ideal operations, factorizations and Gram constructions cost polynomial time in their written data at fixed \(d\). There are at most 127 ratio roots and one fixed-parameter decoding call per root. The quantum routines may report failure and can be repeated. The successful lists and the subsequent basis checks thus give the stated fixed-rank time bound without assuming that a candidate generator itself is shortest.

\section{The typical spectrum and the cost of exact enumeration}
\hypertarget{ref:random-principal-ideals:sec:random-principal-probability}{}\label{ref:random-principal-ideals:sec:random-principal-probability}

Write $f=\sum_{a=0}^{n-1}\xi_a X^a$, where $n$ is a power of two and
the $\xi_a$ are independent copies of a bounded, centered integer
variable with variance $v>0$. At each root $\omega$ of $X^n+1$ put
$Z_\omega=f(\omega)/\sqrt{nv}$, $w_\omega=|Z_\omega|^2$ and
$s_\omega=w_\omega+w_{-\omega}$. Averages below run over all $n$ roots.
With natural logarithms, the empirical moments satisfy
\begin{equation}
\hypertarget{ref:random-principal-ideals:eq:filter-spectrum}{}\label{ref:random-principal-ideals:eq:filter-spectrum}
\begin{gathered}
 \av\log w\longrightarrow-\gamma,\qquad
 \av\log s\longrightarrow1-\gamma,\qquad
 \av s\longrightarrow2,\qquad \av s^2\longrightarrow6,\\
 \av w\longrightarrow1,\qquad
 (\av w^{-1})/\log n\longrightarrow1 .
\end{gathered}
\end{equation}
in probability, where $\gamma$ is Euler's constant. The exceptional event $f=0$ is
included in the failure probability.

\paragraph{Small values of a Fourier coefficient.}
Uniformly in $\omega$ and $n^{-1}\le u\le1$,
\begin{equation}
 \Pr(|Z_\omega|\le u)\le C u^2.                         \hypertarget{ref:random-principal-ideals:eq:filter-disk}{}\label{ref:random-principal-ideals:eq:filter-disk}
\end{equation}
All unspecified constants depend only on the coefficient law.
For $Y=\xi_0/\sqrt v$ choose two atoms a distance $b>0$ apart.
Expanding $|\mathbf E e^{itY}|^2$ using an independent copy gives
\[
 |\mathbf E e^{itY}|\le\exp[-c\,\operatorname{dist}(bt,2\pi\mathbf Z)^2].
\]
For the planar characteristic function $\phi$ of $Z_\omega$ the
arguments of these factors are $q\cos\theta_a$, where
$q=|\eta|/\sqrt n$ and the $\theta_a$ form an equally spaced grid
modulo $\pi$. Indeed every odd exponent of a $2n$th root is coprime to
$n$. For $q\le q_0$ with $bq_0<1$, the identity
$\sum_a\cos^2\theta_a=n/2$ gives $|\phi(\eta)|\le e^{-c|\eta|^2}$.
For $q_0\le q\le3\sqrt n$, an interval next to a perpendicular
direction has $q|\cos\theta|\in[q_0/4,q_0/2]$. Its length is at least
$q_0/(4q)$, so it contains at least $c n/q$ grid points for large $n$.
Their factors give $|\phi(\eta)|\le e^{-c\sqrt n}$.
The product of $(\sin t/t)^2$ in the two real coordinates majorizes a
positive constant on the unit disk and has bounded Fourier transform
supported in $[-2,2]^2$. Scaling and Fourier inversion bound the
probability in \eqref{ref:random-principal-ideals:eq:filter-disk} by
$C u^2\int_{|\eta|\le3/u}|\phi(\eta)|\,d\eta$. The integral is
bounded by the preceding estimates.

\paragraph{The sum at two embeddings.}
For any fixed number of distinct frequencies modulo complex
conjugation, the corresponding real and imaginary coordinates converge
jointly to independent normals of variance $1/2$. Their covariance
matrix is exactly $I/2$ by Fourier orthogonality, and the independent
summands have size $O(n^{-1/2})$, so the triangular-array central limit
theorem applies along every sequence of such frequencies. For $n\ge4$,
$\omega$ and $-\omega$ are distinct modulo conjugation. For a bounded
continuous function of $(w_\omega,w_{-\omega})$, its empirical average
therefore converges in probability to its expectation on two
independent mean-one exponentials. Indeed, in the variance sum all
but $O(n)$ of the $n^2$ pairs of summands use disjoint conjugacy classes
and have covariance $o(1)$ uniformly.

The normalized real and imaginary sums have uniform Gaussian tail
bounds by boundedness and independence. This controls all fixed
positive moments. For the lower logarithmic tail, \eqref{ref:random-principal-ideals:eq:filter-disk}
gives $\Pr(\min_\omega w_\omega<n^{-2})=O(n^{-1})$.
Above this cutoff, the expected contribution of the negative logarithm
in excess of $L$ is bounded by $\int_L^{2\log n}Ce^{-u}\,du$.
The same bound applies to $s\ge w$. Truncation now permits the
logarithms and second moments in \eqref{ref:random-principal-ideals:eq:filter-spectrum}. The sum of
two mean-one exponentials has density $xe^{-x}$ on $x>0$. Integration
against this density and against $e^{-x}$ gives the four limits in
the first line. Parseval gives $\av w=\sum_a\xi_a^2/(nv)\to1$.
In particular $\av\log(1+w_\omega/w_{-\omega})\to1$.
The empirical law of $w_\omega/s_\omega$ tends weakly in probability
to the uniform law on $[0,1]$, by the ratio of one exponential to
the sum of the two. The only discontinuity is at the origin, a set of
limiting probability zero. For $z=h+\tau h$
with $h=c f\bar f$ and $g=\GM(z)$ this gives
$g/(cnv)\to g_*=e^{1-\gamma}$ and $\av z/g\to2/g_*<1.32$.
The squared distance from $z$ to the rationally approximable center
$4g/3$, divided by $g^2$, converges to
$2/g_*^2+(2/g_*-4/3)^2<(20/21)^2$.

\paragraph{The reciprocal moment.}
Let $S_t=\av e^{-t w_\omega}$ and $T=n/(\log n)^2$.
To control its integral, collect either one Fourier value or two
distinct nonconjugate values in a real vector of dimension $m=2$ or
$4$. For $|\eta|\le c_0\sqrt n$ its characteristic function differs
from $e^{-|\eta|^2/4}$ by at most
$C n^{-1/2}|\eta|^3e^{-c|\eta|^2}$. Indeed the sum of the cubic
remainders in the logarithms of the individual factors is at most
$C|\eta|^3/\sqrt n$. For small fixed $c_0$ the real parts of both
logarithms are at most $-c|\eta|^2$ by orthogonality. Integrating the
exponential along the segment between the logarithms gives the bound.
The Fourier transform of $e^{-t|x|^2}$ is a constant times
$t^{-m/2}e^{-|\eta|^2/(4t)}$. Its mass outside this disk is
$O(e^{-c n/t})$ for $1\le t\le T$. Inside, the preceding error is
integrable. Thus
\[
 \mathbf E S_t=(1+t)^{-1}+O(n^{-1/2}/t+e^{-cn/t}),\qquad
 \operatorname{Var}S_t=O\bigl((nt)^{-1}+n^{-1/2}t^{-2}+e^{-cn/t}\bigr).
\]
For the variance, the four-dimensional Gaussian has independent
blocks, so a nonconjugate pair contributes error
$O(n^{-1/2}t^{-2}+e^{-cn/t})$. The at most $2n$ remaining pairs each
contribute $O(1/t)$. The $L^2$ triangle inequality bounds the standard
deviation of $\int_1^T S_t\,dt$ by
$O(\sqrt{T/n}+n^{-1/4}\log T+T e^{-cn/(2T)})=o(1)$. Its mean is
$\log T+O(1)$.

Set $b_n=1/(n\log n)$. With probability $1-O(1/\log n)$ every
$w_\omega\ge b_n$ by \eqref{ref:random-principal-ideals:eq:filter-disk}. To recover
$1/w=\int_0^\infty e^{-tw}\,dt$, the range $[0,1]$ costs at most one.
The expected remaining tail $e^{-Tw}/w$ on $w\ge b_n$ is
$O(1+\log(1/(Tb_n)))=O(\log\log n)$ per frequency. To see this, use
\eqref{ref:random-principal-ideals:eq:filter-disk} on successive doubling intervals starting at
$b_n$ up to $1/T$. Above $1/T$ the interval contributions up to $1$
decay as $O(e^{-2^j})$, and $w\ge1$ costs at most one. Markov's
inequality at $\epsilon\log n$ for each fixed $\epsilon>0$ proves the
last limit in \eqref{ref:random-principal-ideals:eq:filter-spectrum}.

\paragraph{Counting the exact search.}
In the recovered rotation basis let $H$ be the rational Gram matrix.
Its diagonal is constant $a$, and that of $H^{-1}$ is constant $b$.
The spectral formula gives $ab=(\av w)(\av w^{-1})$, independent of
the common scale. The dual coordinate covector has norm $\sqrt b$,
vanishes on the preceding basis vectors and takes value one on the
current vector. Thus each squared Gram--Schmidt length is at least $1/b$.
In exact Fincke--Pohst enumeration through squared radius $a$, moving
$j\ne0$ integers away from the nearest choice at a coordinate costs
at least $(|j|-1/2)^2/b\ge |j|/(4b)$. Fix a tie convention.
Every feasible prefix is specified by its level and at most
$\lfloor4ab\rfloor$ signed unit displacements at named coordinates.
Padding with a null symbol bounds their number by
$(n+1)(2n+1)^{\lfloor4ab\rfloor}$. Rational square completion and
integer interval endpoints cost polynomially many bit operations per
prefix in the written input size. The cap contains a full basis.
Sorting the output by squared length gives the whole first shell and
independent witnesses for all successive minima. By
\eqref{ref:random-principal-ideals:eq:filter-spectrum}, $ab\le3\lceil\log_2(2n)\rceil$ with
probability tending to one. On each input passing this computable
test the enumeration costs $\exp(O(\log^2(2n)))$ times a polynomial
in the input length.

\paragraph{Completion of Theorem~\ref{ref:random-principal-ideals:thm:main}.}
The spectral limits put the true ratio inside the strict filtration bound and the true sum inside the guaranteed list radius with probability tending to one. On the same event the physical enumeration passes its product bound. Make a bounded quantum trial for the first filtration and for the smaller-field decoding problem associated to each of the at most 127 candidate ratios. If none gives a basis satisfying the checks, repeat the pass. The correct branch succeeds with constant probability and every accepted answer is exact by complete enumeration. Thus the expected number of passes on a good input is bounded by an absolute constant. A fixed number of passes suffices for a bounded-error version. This proof charges failed branches as well as the successful branch. The finite dimensions \(n<4\) can be solved by ordinary fixed-dimensional lattice algorithms.
\begin{refRandomPrincipalIdealscorollary}
Theorem~\ref{ref:random-principal-ideals:thm:main} also holds for independent discrete Gaussian coefficients \(\Pr(f_j=b)\propto\exp(-\pi b^2/s_n^2)\) at any widths \(s_n\ge s_0>0\), with constants depending on \(s_0\).
\end{refRandomPrincipalIdealscorollary}
\begin{proof}
After division by their standard deviation the coefficients have uniformly bounded moments and uniformly subgaussian tails. For large widths this follows by comparison of the sums with Gaussian integrals, bounding the variance below using the integers in \([s_n/2,s_n]\). On a compact interval of widths the same bounds follow by continuity. For these normalized variables the characteristic function \(\phi\) satisfies \(|\phi(v)|\le\exp(-c v^2)\) for \(|v|\le c_0\), uniformly, by the third-moment Taylor estimate and unit variance. This replaces the bounded-coefficient estimate in the disk proof: in the intermediate-frequency range it uses only factors whose projected arguments lie in a fixed subinterval of \((0,c_0)\). The two-frequency heat estimate uses the same uniform third moment. Subgaussian tails justify the moment truncations for the sum. The rest of the probability proof and the exact algorithm are unchanged.
\end{proof}
\section{Sparse ternary filters}\hypertarget{ref:random-principal-ideals:sec:sparse-ternary}{}\label{ref:random-principal-ideals:sec:sparse-ternary}

\begin{refRandomPrincipalIdealstheorem}\hypertarget{ref:random-principal-ideals:thm:sparse-ternary}{}\label{ref:random-principal-ideals:thm:sparse-ternary}
Suppose the coefficients of \(f\in\Rring\) independently take the values
\(1,-1,0\) with probabilities \(\theta/2,\theta/2,1-\theta\).
Uniformly over \(0<\theta\le1\), conditional on \(f\ne0\), a fraction
\(1-o(1)\) of these filters admit recovery of the full shortest shell and
witnesses for all successive minima from the marked Gram matrix, even when
the planted metric is multiplied by an unknown common positive rational scale. On each such input the
algorithm has zero output error and expected quantum bit complexity
\(\exp(O(\log^3(2n)))\operatorname{poly}(\text{input bits})\).
It does not require \(\theta\).
\end{refRandomPrincipalIdealstheorem}

\begin{proof}
Put \(k=n\theta\) and first suppose \(k\ge\log^2 n\).
For every primitive root \(\omega=e^{a\pi i/n}\), the normalized sum
\(Z=f(\omega)/\sqrt{k}\) satisfies
\[
  \Pr(|Z-z|\le s)\le Cs^2
       \qquad(z\in\mathbb C,\quad n^{-1}\le s\le1)
\]
with an absolute constant. To prove this, write \(u=|\xi|/\sqrt{k}\) and
\(F_j=u\cos(aj\pi/n-\phi)\) in the Fourier direction \(\phi\).
Each characteristic-function factor \(1-\theta+\theta\cos F_j\)
has modulus at most \(\exp(-c\theta\,\operatorname{dist}
(F_j,\pi\mathbb Z)^2)\). For \(u\le1\), summing squared cosines bounds
the product by \(e^{-c|\xi|^2}\).
For \(1\le u\le n/(8\pi)\), choose a shift \(h\) so the amplitude of
\(F_{j+h}-F_j\) lies in \([1/8,1/4]\). The available amplitudes include
\(2u\sin(\pi l/(2n))\) for \(0\le l\le n\), since \(a\) is odd, and successive
values differ by at most \(1/8\).
The mean square of this difference is half its squared amplitude. By the
triangle inequality modulo \(\pi\), it is at most four times the mean
squared distance of \(F_j\) to \(\pi\mathbb Z\), averaging over \(2n\)
sites. The latter average agrees over \(n\) sites by sign symmetry.
Hence the product is at most \(e^{-c'k}\). Smoothing the disk indicator by
two scaled squared sinc factors bounds its probability by \(Cs^2\) times
the integral of the absolute characteristic function over
\(|\xi|\le3/s\). The Gaussian part contributes \(O(1)\) and the rest
\(O(n^2e^{-c'k})\).

Put \(H=|Z|^2\) and let \(\tau\) flip the root sign. At two sign-flipped roots the Fourier sums converge
jointly to independent standard circular Gaussians. Distinct pairs
disjoint up to conjugation also have independent joint limits. Fourier
orthogonality gives real covariance \(I/2\), and the fixed-dimensional
Lindeberg condition follows from the \(O(k^{-1/2})\) summand bound.
These limits hold along any admissible sequence of roots. Only \(O(n)\)
ordered pairs of pairs overlap up to conjugation, so empirical averages
of bounded continuous pair tests converge in probability by their
variances. With probability \(1-O(1/n)\) every \(H\ge n^{-2}\).
After clipping there, the preceding small-ball bound gives expected
negative-log tail \(O((1+L)e^{-L})\) above cutoff \(L\), also for the
paired sum. Bounded first moments control upper log tails. Thus
\(\av\log H\to-\gamma\) and \(\av\log(H+\tau H)\to1-\gamma\) in
probability, while \(\av H=\#\operatorname{supp}(f)/k\to1\).
The ratio-to-sum acquisition therefore applies. Integrating the same bound
gives \(\mathbb E\min(n^2,H^{-1})=O(\log n)\). Markov's inequality and the
simultaneous clipping event bound the measured trace product by
\(O(\log^2 n)\) with probability \(1-o(1)\). Enumeration in a verified
chart through the common axis energy then has the stated cost \cite{ref:random-principal-ideals:fp}.

For \(k<\log^2 n\), set \(s=\lceil 10\log^2(2n)\rceil\).
The binomial upper tail is at most \((ek/s)^s\). Conditioning on \(f\ne0\)
divides this bound by at least \(1-e^{-1}\) if \(k\ge1\) and by at least
\(k/2\) otherwise, so support at most \(s\) suffices uniformly.
Try every nonzero ternary \(g\) on at most \(s\) sites. From its model
Gram \(G_g\) and the input Gram \(G\), test the required rational scale
\(c=(\det G/\det G_g)^{1/n}\). In the input ideal chart \((I,q_\alpha)\)
test \(I\bar I=w\Rring\) for \(w=cg\bar g/\alpha\), then compute a
generator \(v\) with \(v\bar v=w\) by \cite[Theorem~1.3]{ref:random-principal-ideals:lensil}.
Any verified match suffices. Enumerate ordinary integer coefficient words
of squared norm at most \(\|g\|^2\), test membership in \(g\Rring\),
and transport the answers through the isometry. This ball contains
\(n\) independent rotations of \(g\). Both the template list and the
ambient ball cost \(n^{O(s)}\), since every word in the ball uses at most
\(s\) signed unit-coordinate increments. Dovetail this deterministic
search with the spectral algorithm.
\end{proof}

\paragraph{Expectation over every nonzero draw.}
Let \(K=|\operatorname{supp} f|\) and
\(B_n(j)=\#\{z\in\mathbb Z^n:\|z\|^2\le j\}\).
Continuing the verified classical template search by increasing support
returns the full first shell by level \(K\), in polynomial bit overhead
times \(B_n(K)\). Every tried template is in that ball, and each feasible
enumeration prefix extends by zeros. For one first and its independent
rotations, \href{https://arxiv.org/abs/quant-ph/9607014}{Dürr--Høyer
minimum finding} costs polynomial overhead times \(\sqrt{B_n(K)}\) in
expectation, with success at least \(2/3\) on each input. Index templates
by subsets and signs, amplify each finite search to miss probability
\(2^{-100n}\), and verify matches. After all misses use the classical
search. The true level contains a match, so the probability of paying
any later costs is at most \(2^{-100n}\), and their worst size is
polynomial overhead times \(B_n(n)+3^n<2\cdot12^n\). Rank the final
ball by the integer recurrence
\(B_s(j)=\sum_{a^2\le j}B_{s-1}(j-a^2)\), then minimize over its actual
nonzero ideal members, retaining the template as an incumbent.

For \(\alpha=1,1/2\), use
\(B_n(j)\le2^j\binom{n+j}{j}\le(4n)^j/j!\) and
\(\Pr(K=j)\le(n\theta)^j/j!\).
Writing \(x=n\theta(4n)^\alpha\), the positive-index sum for
\(\mathbb E[B_n(K)^\alpha\mathbf1_{K>0}]\) is at most
\(x\exp((1+\alpha)x^{1/(1+\alpha)})\) by the exponential series.
Division by \(\Pr(K>0)\ge\min(1,n\theta)/2\) gives full conditional
means of \(\exp(O(n\sqrt\theta))\) classically and
\(\exp(O(n\theta^{2/3}))\) quantumly, times a fixed polynomial in \(n\)
and the maximum written input length. Thus the respective strict
quasipolynomial ranges are \(\theta=O(\log^4(2n)/n^2)\) and
\(\theta=O(\log^3(2n)/n^{3/2})\).

\section{Finite checks and the boundary of the argument}
We tested the two arithmetic steps on 48 inputs. For each degree we used eight sign polynomials and eight uniform ternary polynomials. The input ideal determines the candidate residue and the metric of the first-stage polynomial lattice. The planted value was used to score the sufficient inequalities. The following counts use the rank-128 Chebyshev bound, the specified rank-one ball in the smaller field, and the final enumeration bound.
\begin{center}
\begin{tabular}{rrrr}\toprule
Degree & Inputs & Ratio inequality passed & All three passed\\\midrule
8 & 16 & 11 & 9\\
16 & 16 & 6 & 4\\
32 & 16 & 11 & 9\\\midrule
Total & 48 & 28 & 22\\\bottomrule
\end{tabular}
\end{center}
The congruence and the reconstructed sum ideal held in all 48 cases. On the 32 inputs of degrees eight and sixteen a separate classical experiment took short polynomials from LLL-reduced bases in ranks two and three. Their roots included the planted ratio in 16 cases. These experiments measure finite-dimensional coverage and provide checks on the ideal arithmetic. They used ordinary classical arithmetic. The running-time assertion uses the quantum theorems cited above.

The method recovers a basis from the value of a generator. To see why
it does not immediately extend to a search for the value of an
arbitrary short vector, take \(0\ne x\in I\) and form
\(C=(x)I^{-1}\), where \((x)=xR\). This is an integral ideal since
\(xR\subseteq I\). Its conjugate \(\bar C\) gives
\[
    (\alpha x\bar x)= (\alpha I\bar I)\,C\bar C=V\,C\bar C .
\]
When \(x\) generates \(I\), the factor \(C\bar C\) is the unit ideal
\(R\). In general the ideal of the ratio for \(x\) is
\((V/\tau V)(C\bar C/\tau(C\bar C))\), whose second factor is unknown.
This is the step at which a search starting from an arbitrary short
vector would need further information. For a related result on
recovering a Hermitian value when its rational ray is already known,
see the
\href{https://github.com/sashakolpakov/hooiwagen/blob/d13b9cc7b77756fad3a4669641f3067b5208b95f/notes/advent-2026-working/FINITE_CAP_ARITHMETIC_CERTIFICATES_AND_ORIGINAL_WORD_RECOVERY.md#19-integral-content-supplies-a-second-cap-test}{companion reference, Chapter~47, Section~19}.

\clearpage
\endgroup
\begingroup
\chapter{Reading a cyclotomic filter from its ideal}
\hypertarget{ref:cyclotomic-filters}{}\label{ref:cyclotomic-filters}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}

Suppose we know how to measure a lattice vector and to rotate it, but
the basis in which it splits into two shorter blocks is hidden. Can we
recover the blocks and tell which vectors have least length? We study
this question in a tower of cyclotomic fields.

For a power of two \(n\), let \(K_n=\mathbb Q(\zeta_{2n})\), where
\(\zeta_{2n}\) has order \(2n\). The marked input consists of a positive
integral Gram matrix \(G\) and the matrix for multiplication by
\(\zeta_{2n}\) on the same lattice. We seek every nonzero vector of
least squared length \(x^{t}Gx\). Write \(\operatorname{av}\) for the
average over the embeddings of the field. Choosing a rational field
basis identifies the lattice with a fractional ideal \(I\) and its
squared length with \(\operatorname{av}(\alpha x\bar x)\) for a totally
positive \(\alpha\). Multiplying the metric by a filter means
multiplying this \(\alpha\) by the indicated field element.

At a binary step of degree \(m\), a positive filter of the form \[
  f=A+B\theta_a,\qquad \theta_a=\zeta_{2m}^{\,a}+\zeta_{2m}^{-a}
\] couples the even and odd coefficient blocks. The problem here is to
recover the entire sequence of these filters from the marked Gram. The
integer coefficients, their bit lengths and the odd exponents may differ
at every step. The test below reads the coefficient ratio using ordinary
integer rational reconstruction. Its cost is polynomial in the written
input length.

Write \(X_m=\zeta_{2n}^{\,n/m}\) and \(R_m=\mathbb Z[X_m]\) for each
power of two \(m\) dividing \(n\). At every step down the tower the new
generator is \(X_m^2\). The precise promise is as follows. For some
dyadic \(e\leq d\), there are a fractional ideal \(J\) of \(R_e\), a
nonzero \(c\in K_n\) and a totally positive real element
\(\beta\in K_e\) such that \[
 I=cJR_n,\qquad
 \alpha c\bar c=\beta\!
 \prod_{m=2e,4e,\ldots,n}
 \bigl(A_m+B_m(X_m^{a_m}+X_m^{-a_m})\bigr).
\] Here \(JR_n\) consists of sums of products of an element of \(J\) and
an element of \(R_n\); a fractional ideal is an ideal after
multiplication by a common integer denominator. Total positivity means
that every real conjugate is positive. The unknown \(c\) accounts for
the choice of coordinates. The matrices tell us how to take an inner
product and how to rotate a vector. They need not tell us a basis of
\(J\), any of the factors, or even the degree \(e\).

\textbf{Theorem.} Under this promise, suppose each outer filter has
\(B_m\ne0\) and \(A_m\ge3|B_m|\). A deterministic classical algorithm
finds the complete shortest shell in \[
                  2^{O(d)}\operatorname{poly}(\text{written bits}).
\] It needs only the Gram and scalar action, and may use an upper bound
on \(d\). One may absorb common positive rational factors in the base
metric, so normalize each pair to coprime integers with \(A>0\). The
small levels through degree eight can be absorbed in the base at
constant cost. The case \(d=O(\log n)\) gives polynomial time, and
\(d=O(\log^2 n)\) gives the literal bound
\(n^{O(\log n)}\operatorname{poly}(\text{written bits})\). At the
boundary \(A=3|B|\), mixed-block minimizers must be retained; the proof
below enumerates them with polynomial overhead. The theorem still
requires the stated tower structure and does not cover arbitrary
invariant metrics.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/HIDDEN_TRINOMIAL_TOWER_SVP.md}{Fixed-coefficient
theorem} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/RECURSIVE_NEAR_ISOMETRY.md}{Earlier
quantum descent}

\section{An integer congruence from an
ideal}\hypertarget{ref:cyclotomic-filters:an-integer-congruence-from-an-ideal}{}\label{ref:cyclotomic-filters:an-integer-congruence-from-an-ideal}

Write \(X=\zeta_{2n}\), let \(S\) be its supplied matrix and put
\(\langle b,c\rangle=b^tGc\). Each pair of input basis vectors gives an
element of \(R_n=\mathbb Z[X]/(X^n+1)\) by the formula \[
 h_{ij}=\sum_{k=0}^{n-1}\langle e_i,S^ke_j\rangle X^k.
\] To see what the calculation measures, choose any nonzero rational
vector \(b\) and identify \(S^k b\) with \(X^k\) for \(0\le k<n\). These
vectors are a rational basis because \(X^n+1\) is irreducible. Writing
the input lattice in this basis gives the fractional ideal \(I\), a full
integer lattice in \(K_n\) stable under multiplication by \(X\). If
\(e_i\) maps to \(x_i\), then \(h_{ij}=\alpha x_i\bar x_j\). Indeed the
average of \(X^j\) vanishes for \(0<|j|<n\), so
\(\operatorname{av}(tX^{-k})\) extracts the coefficient of \(X^k\) in
\(t\). Applying this to \(t=\alpha x_i\bar x_j\) gives precisely the
displayed inner product. The integer span of all these products is
\(V=\alpha I\bar I\), since the \(x_i\) form an integer basis of \(I\).
Thus the coefficient columns of the \(h_{ij}\) give a basis for \(V\) by
Hermite normal form, even when a generator of \(I\) is unknown. The
ideal quotient \(U/W\) consists of those field elements \(t\) for which
\(tW\subseteq U\). At a promised outer level \(V=(f)W\) with
\(\tau W=W\), since the remaining value ideal extends from the field
fixed by \(\tau\). Thus \(W\) cancels in \(V/\tau V\).

At degree \(m\) put \(R=O_{K_m}\) and let \(\tau\) negate
\(\zeta_{2m}\). Initially the public value ideal is
\(V=\alpha I\bar I\); at subsequent levels use the contracted ideal
defined below. On a true level \(V/\tau V=(f)/(\tau f)\). Put
\(D_0=V/\tau V\) and \(P=(R+D_0^{-1})^{-1}=R\cap D_0\), its integral
numerator in lowest terms. These are lattice operations on fractional
ideals. At an odd prime dividing both \(f\) and \(\tau f\), their sum
and difference would give \(A=B\theta_a=0\) in the residue field. But
\(\theta_a\) is a unit away from two, as \(1+\zeta_{2m}^{2a}\) has only
dyadic divisors. Coprimality excludes this possibility. At the dyadic
prime \(\mathfrak p=(1-\zeta_{2m})\), \(\theta_a\) has valuation two.
Since \(m\ge16\), the common valuation of \(f,\tau f\) is \(\delta=0\)
when \(A\) is odd and \(\delta=2\) when it is even. Thus
\(P=(f)\mathfrak p^{-\delta}\).

At degree \(m\ge16\), write \(x=X_m\). The ring is \(\mathbb Z[x]\) with
\(x^m=-1\). Modulo \(1-x\) this gives \(\mathbb F_2\). Moreover
\(2=\prod_{j\ {\rm odd},\,1\le j<2m}(1-x^j)\). Every factor has norm two
and belongs to \((1-x)\), so each generates that same prime ideal. For
odd \(a\), \(\theta_a=x^{-a}(1+x^{2a})\). The exponent \(m+2a\) is twice
an odd integer, so \(1+x^{2a}=1-x^{m+2a}\) generates the same ideal as
\(1-x^2\). Indeed these are conjugates in the half field, where each
generates the unique prime over two by the preceding product argument.
Now \(1-x^2=(1-x)(1+x)\) has valuation two upstairs. This explains
exactly the dyadic factor removed from the integral numerator when \(A\)
is even. The real subring is also explicit. Comparing coefficients under
conjugation expresses any real integer as an integer combination of
\(1\) and \(x^j+x^{-j}\). These sums are polynomials in \(x+x^{-1}\) by
the recurrence \(t_{j+1}=t_1t_j-t_{j-1}\). An odd winding is a field
automorphism, so the same description holds with \(x^a+x^{-a}\).

In the real field \(T=\mathbb Q(\theta_a)\), \(P\) is extended from
\(P_+=(f)(\mathfrak p\cap O_T)^{-\delta/2}\). The quotient \(O_T/P_+\)
is generated by ordinary integers as a ring. Indeed \(B\) is invertible
modulo its cardinality, since a prime dividing \(B\) cannot divide
\(f\). In the quotient \(\theta_a=-A/B\), and
\(O_T=\mathbb Z[\theta_a]\). Therefore its cardinality is exactly the
positive generator \(D\) of \(P\cap\mathbb Z\). In particular \[
 D=N_T(f)/2^{\delta/2}\ \ge\ (\sqrt5 A/3)^{m/2}/2
                                      >(A/2)^{m/2}/2.
\] Indeed \(\tau\) pairs \(\theta_a\) with \(-\theta_a\), so the paired
product divided by \(A^2\) is at least \(1-4B^2/A^2\ge5/9\). This
geometric-mean bound replaces the stronger pointwise bound used at
\(A\ge4|B|\). On a false input the algorithm can test that \(P_+R=P\)
and the quotient has order \(D\) before using the reconstruction. On all
inputs it verifies the final ideal equality.

\section{Reconstructing and distinguishing the
filters}\hypertarget{ref:cyclotomic-filters:reconstructing-and-distinguishing-the-filters}{}\label{ref:cyclotomic-filters:reconstructing-and-distinguishing-the-filters}

For every odd \(a\) modulo sign, compute the residue of \(-\theta_a\) as
an integer \(r\bmod D\) by integer linear algebra. If it has no such
representation, reject. Set \(H=\lfloor2(2D)^{2/m}\rfloor\), computed by
integer powers. A genuine pair satisfies \(A,|B|\le H\) and
\(A\equiv rB\bmod D\). Since \(A\ge3\) and \(m\ge16\), the preceding
bound gives \(D\ge625/2\), hence \(D\ge313\). Thus
\(2H^2\le8(2D)^{1/4}<D\). Enforce these inequalities or reject. Ordinary
continued fractions find the sole reduced fraction in this box:
\((rB-A)/(DB)\) differs from \(r/D\) by \(|A|/(D|B|)<1/(2B^2)\), so its
reduced form is a convergent. Its denominator is \(|B|\) because
\(\gcd(A,B)=1\). Test signs against the normalization, the dominance
inequality, and the exact equality
\((f^{\prime})/(\tau f^{\prime})=V/(\tau V)\) for the proposed filter
\(f^{\prime}\). The search is polynomial in \(\log D\), including failed
exponents.

Even different exponents and coefficient pairs cannot produce two
distinct passing field elements. For two passing filters their principal
ideals differ only by \(\mathfrak p^{\delta'-\delta}\). Orient the
quotient \(\gamma=f'/f\) to be integral, so \(N_K\gamma\) is 1 or 4. All
its embeddings are positive. Choose real \(s\) with \[
 \frac BA=\frac{s}{1+s^2},\qquad
 q=|s|\le q_0=\frac{3-\sqrt5}{2},\qquad
 f=\frac{A}{1+q^2}|1+s\zeta_{2m}^{\,a}|^2.
\] For the \(m\) roots \(z^m=-1\), the convergent geometric series gives
the finite Poisson identity \[
 \operatorname{av}_{z^m=-1}\frac{z^j}{|1+sz|^2}
   =\frac{(-s)^j-(-s)^{m-j}}{(1-q^2)(1+q^m)}
                  \qquad(0\le j<m).
\] The constant coefficient is at most \(1/(1-q^2)\). Every other
numerator has absolute value at most \(q\). Also \[
             \operatorname{GM}(f)
                =\frac{A}{1+q^2}(1+q^m)^{2/m}.
\] An odd winding permutes these roots. Reindex so the first filter has
winding one, and write \(q'\) for the analogous parameter of the second
filter. The constant and odd Fourier coefficients, followed by the norm
comparison, give \[
 \begin{aligned}
 \operatorname{av}(\gamma)
 &\le (N_K\gamma)^{1/m}
       \left(\frac{1+q^m}{1+(q')^m}\right)^{2/m}
       \frac{1+(q')^2+2qq'}{1-q^2}\\
 &\le 4^{1/m}(1+q_0^m)^{2/m}
       \frac{1+3q_0^2}{1-q_0^2}
       \le1.835631619<2 \qquad(m\ge16).
 \end{aligned}
\] The strict bound does not depend on numerical quadrature: use
\(q_0^2<73/500\), \(4^{1/m}<11/10\), and
\((1+q_0^m)^{2/m}<1000001/1000000\). Their product with \(719/427\) is
less than two. The normalized trace of an algebraic integer in this
dyadic power basis is its integer constant coefficient. Thus
\(\operatorname{av}(\gamma)=1\); AM--GM and \(N_K\gamma\ge1\) force
\(\gamma=1\). Merge identical field elements returned by different
parameter conventions.

Divide \(V\) by the recovered principal ideal, contract to the
half-field and verify extension back. There are \(O(n)\) odd-winding
comparisons in total. For the bit bound start with integral \(V\) after
clearing the Gram denominator. If \(W=V/(f)\) passes the extension
check, then \(W=\tau W\) and \(W=\mathfrak p^{-\delta}(V+\tau V)\). At
odd primes its valuations stay nonnegative. Its dyadic valuation in the
next field is \((v_{\mathfrak p}V-\delta)/2\) and stays at least \(-2\).
Each contracted ideal still contains the original rational integer ideal
\(V_{\rm initial}\cap\mathbb Z\): division by an integral principal
ideal only enlarges an ideal. These inclusions give polynomial-bit HNF
bases throughout, including failed terminal trials. The accumulated
product has polynomial bit length since each coefficient bound comes
from such an ideal and field heights add under multiplication. The
stopping degree can be enlarged to eight if necessary.

\section{From the recovered factors to all
minimizers}\hypertarget{ref:cyclotomic-filters:from-the-recovered-factors-to-all-minimizers}{}\label{ref:cyclotomic-filters:from-the-recovered-factors-to-all-minimizers}

At a proposed outer level, the candidate \(f'\) must satisfy the exact
test \((f')/(\tau f')=V/(\tau V)\). Retain the current degree as a
possible base before trying to remove the next filter. After a
successful test save the factor and pass to \((V/(f'))\cap K_{m/2}\),
checking that its extension equals \(V/(f')\). Stop this scan at the
first failure or at degree eight. For \(n\leq8\) use the input lattice
directly. The uniqueness argument above permits only one path. A useful
bound on the arithmetic is obtained by taking \(N\) to be the positive
generator of \(V_{\rm initial}\cap\mathbb Z\). At every saved level the
valuation bounds give \(NR_m\subseteq V_m\subseteq \tfrac12 R_m\). Hence
\(2N\tau V_m\subseteq NR_m\subseteq V_m\), so the reconstruction modulus
\(D\) divides \(2N\).

Try the saved degrees in increasing order. At degree \(s=n\) the base is
the whole input. At a trial degree \(s<n\) put \(E=K_s\), let
\(\alpha_0\) be \(\alpha\) divided by the product of the recovered
factors above \(E\), and use \(\sigma(X_n)=X_n^{1+2s}\). This generates
the group fixing \(E\). For \(s\ge2\), repeated squaring of \(1+2s\)
increases the power of two dividing its difference from one by exactly
one each time, giving order \(n/s\) modulo \(2n\). Set
\(J'=I/(\sigma I)\) and \(w=\sigma(\alpha_0)/\alpha_0\). Check
\(J'\overline{J'}=wR_n\) first. For this totally positive \(w\),
\href{https://arxiv.org/pdf/1706.07373\#page=2}{Lenstra and Silverberg,
Theorem 1.3} decide in deterministic polynomial time whether
\(J'=uR_n,\ u\bar u=w\), and return such a \(u\) if it exists. Failure
rules out this trial degree. For each root-of-unity multiple \(u\) of
the returned generator, solve \(x=u\sigma x\) by rational linear
algebra. Discard the trial multiplier if the solution space is zero.
Otherwise choose one nonzero solution \(l\). The ratio of any two
nonzero solutions is fixed by \(\sigma\), so the space is precisely
\(lE\). Since \(l/\sigma l=u\), the quantity \(\alpha_0l\bar l\) is
fixed by \(\sigma\). Intersect this space with \(I\) by integer linear
algebra. Check that the intersection and its first \(n/s-1\) rotations
are pairwise orthogonal in the new metric and together span \(I\) over
the integers.

For a promised trial, write \(I=cJR_n\) in the true base field. Then
\(c/\sigma c\) generates \(J'\) with the required absolute square. All
other such generators differ by an algebraic unit of absolute value one
at every embedding. Such a unit is a root of unity: its powers have
monic integer minimal polynomials of bounded degree and bounded
coefficients, so only finitely many powers are distinct. Try all \(2n\)
roots of unity as multipliers of the returned generator. The true choice
fixes \(cE\); the coefficient blocks \(X_n^j cJ\) then span \(I\) and
are orthogonal, since the relative trace of \(X_n^{i-j}\) vanishes for
\(0<|i-j|<[K_n:E]\). Any trial passing those same two checks gives an
actual decomposition on which the ascent below is valid.

Only after these checks does the algorithm enumerate vectors in the
base. The true base passes, with the levels through eight absorbed when
necessary. Thus the first successful degree is at most \(\max(8,e)\).
\href{https://cseweb.ucsd.edu/~daniele/papers/Voronoi.pdf\#page=8}{Micciancio
and Voulgaris, Theorem 3.1 and Corollary 3.2} compute the vectors
defining the Voronoi cell in time \(2^{O(s)}\) up to polynomial bit
cost. Every shortest vector \(v\) defines a facet: at \(v/2\) the origin
and \(v\) are the only nearest points, by the triangle inequality and
its equality case. Keeping all least-length entries therefore gives the
full base shell. Throughout the ascent retain vectors in the input
coordinates. In these coordinates multiplication by \(X_m\) is the known
matrix \(S^{n/m}\), so each retained \(u+X_m v\) can be returned
directly.

Reinsert the filters one level at a time. Put \(X=\zeta_{2m}\),
\(Y=X^2\), \(a=2h+1\), \(\epsilon=\operatorname{sign}(B)\), and let
\(q_-\) be the preceding child metric, with minimum \(\mu_-\). Write a
word as \(x=u+Xv\). The two child rotations \(U=Y^{h+1}\) and
\(W=Y^{-h}\) are distinct isometries, and completing squares gives \[
 \begin{aligned}
 q_f(u+Xv)={}&(A-2|B|)\bigl(q_-(u)+q_-(v)\bigr)\\
 &+|B|\bigl(q_-(u+\epsilon Uv)+q_-(u+\epsilon Wv)\bigr).
 \end{aligned}
\] If both blocks are nonzero, their first two energies sum to at least
\(2\mu_-\). At least one of the last two words is nonzero because
\((U-W)v\ne0\). Hence \[
                 q_f(u+Xv)\ge(2A-3|B|)\mu_-\ge A\mu_-.
\] Pure child minima have energy \(A\mu_-\). If \(A>3|B|\), only those
two pure positions minimize. At \(A=3|B|\), equality requires
\(q_-(u)=q_-(v)=\mu_-\) and either \(u=-\epsilon Uv\) or
\(u=-\epsilon Wv\). For every listed child minimum \(v\), test these two
partners at the exact physical energy. Together with the two pure
positions there are at most four candidates per child minimum. Through
the tower the shell grows by at most \([K_n:E]^2\), so listing all mixed
ties fits the claimed complexity.

The boundary is sharp for the pure-block conclusion. In the degree-eight
child take \((1-Y)O_{K_8}\) with coefficient metric, whose minimum is
two. At degree sixteen take winding \(a=1\). The mixed word
\((X-1)(1+X^2)\) then has energy \(4A-6B\) for \(B>0\), while the pure
minimum is \(2A\). It ties when \(A=3B\) and is shorter when
\(2B<A<3B\). This is not a lower bound against other algorithms below
the stated dominance condition.

\section{Scope, prior work and
checks}\hypertarget{ref:cyclotomic-filters:scope-prior-work-and-checks}{}\label{ref:cyclotomic-filters:scope-prior-work-and-checks}

Write \(g=(\det G)^{1/n}\) for the squared determinant scale, \(\mu\)
for the squared minimum, and \(d_E=[E:\mathbb Q]\) for the actual base
degree. The choice \((A,B)=(4,1)\) at every level already gives a family
whose normalized minimum grows as \((n/d_E)^{0.10003\ldots}\) times the
normalized base minimum. The older quantum algorithm and this growth
calculation are in the repository. Its per-level hypotheses also cover
arbitrary-height factors with \(A\ge4|B|\). The fixed-coefficient
classical theorem already supplies the hidden-base recovery, and earlier
hidden-band recognition handles a single narrow free profile of
arbitrary height. Here the ideal quotient isolates each filter, rational
reconstruction reads its unknown coefficients, and uniqueness across
windings prevents branches from accumulating. The additional
\(A\ge3|B|\) argument prices the mixed boundary ties.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/RECURSIVE_NEAR_ISOMETRY.md}{Earlier
quantum theorem} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/HIDDEN_TRINOMIAL_TOWER_SVP.md}{Fixed-coefficient
classical theorem} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/HIDDEN_BAND_METRIC_RECOVERY.md}{Hidden-band
recognition}

For the constant \((3,1)\) tower, the minimum multiplier is three and
the determinant-scale multiplier at degree \(m\) is \[
 \frac{3+\sqrt5}{2}(1+q_0^m)^{2/m}.
\] The product of the correction factors is bounded independently of the
tower length. Consequently \[
 \frac\mu g\asymp
 \left(\frac n{d_E}\right)^{\log_2(6/(3+\sqrt5))}
 \frac{\mu_{\rm base}}{g_{\rm base}},\qquad
 \log_2\frac6{3+\sqrt5}=0.19647867346\ldots .
\] This is an unbounded normalized-minimum family under the stated
structural promise, not a universal determinant-ratio guarantee.

The original four marked-input checks in degrees 16 and 32 recovered
primitive coefficients of up to 259 bits. Of 48 winding trials, eight
reached a bounded rational lift and four passed all checks. A separate
full-Gram replay checked the complete signed shells on two
fixed-coefficient towers. The arbitrary-height checks exercise
coefficient recognition; the general prescribed-generator step and
arbitrary nonprincipal-base guarantee rest on the proof.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/dyadic_winding_reconstruction.gp}{Original
recognition replay} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/dyadic_metric_cascade.gp}{Fixed-coefficient
shell replay}

Four further cases were frozen for the \(A\ge3|B|\) extension before
their outcomes: two boundary filters, including negative \(B\), and two
with 128-bit \(B\) and \(A=3B+1\). All four recovered the correct field
element, using 48 winding trials, eight bounded rational lifts and four
acceptances. Only the dominance gate of the original recognizer was
changed. An independent replication of the degree-sixteen boundary above
found squared minimum six and exactly 256 signed minimizers: 112 pure
even, 112 pure odd and 32 mixed. Direct physical enumeration and PARI
agreed on the entire signed set. Of 112 even child roots, 16 had two
mixed partners and 96 had none. The frozen archive retains the original
source, protocol, failed trials and results; these are classical checks,
not a run of a quantum algorithm.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/hidden-trinomial-tower/three-boundary/README.md}{Frozen
extension archive and replay}

\clearpage
\endgroup
\backmatter


\begin{thebibliography}{999}
\bibitem{ref:decoding-theory:bicheng}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 J. Bi and Q. Cheng. \emph{Lower bounds of shortest vector lengths in random NTRU lattices}. Theoretical Computer Science 560 (2014), 121--130. \href{https://eprint.iacr.org/2011/153}{Preprint}.
\endgroup
\bibitem{ref:decoding-theory:gz}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 P. Gaborit and G. Zémor. \emph{On the construction of dense lattices with a given automorphisms group}. Annales de l'Institut Fourier 57 (2007), 1051--1062. \href{https://www.numdam.org/item/AIF_2007__57_4_1051_0/}{Article}.
\endgroup
\bibitem{ref:decoding-theory:moustrou}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 P. Moustrou. \emph{On the density of cyclotomic lattices constructed from codes}. International Journal of Number Theory 13 (2017). \href{https://doi.org/10.1142/S1793042117500695}{Article}.
\endgroup
\bibitem{ref:decoding-theory:rsd}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 O. Regev and N. Stephens-Davidowitz. \emph{A reverse Minkowski theorem}. Annals of Mathematics 199 (2024), 1--49. \href{https://annals.math.princeton.edu/2024/199-1/p01}{Article}.
\endgroup
\bibitem{ref:decoding-theory:lprkit}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 V. Lyubashevsky, C. Peikert and O. Regev. \emph{A toolkit for Ring-LWE cryptography}. EUROCRYPT 2013. \href{https://web.eecs.umich.edu/~cpeikert/pubs/toolkit.pdf}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:pmsntru}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 A. Pellet-Mary and D. Stehlé. \emph{On the hardness of the NTRU problem}. ASIACRYPT 2021. \href{https://eprint.iacr.org/2021/821}{Full version}.
\endgroup
\bibitem{ref:decoding-theory:ces}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 J. Conrad, J. Eisert and J.-P. Seifert. \emph{Good Gottesman--Kitaev--Preskill codes from the NTRU cryptosystem}. \href{https://arxiv.org/abs/2303.02432}{Paper}, 2024 version.
\endgroup
\bibitem{ref:decoding-theory:bakerwustholz}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 A. Baker and G. W\"ustholz. \emph{Logarithmic forms and group varieties}. Journal f\"ur die reine und angewandte Mathematik 442 (1993), 19--62. \href{https://doi.org/10.1515/crll.1993.442.19}{Article}.
\endgroup
\bibitem{ref:decoding-theory:ordroth}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 E. Ordentlich and R. M. Roth. \emph{Two-dimensional maximum-likelihood sequence detection is NP hard}. IEEE Transactions on Information Theory 57 (2011), 7661--7670. \href{https://ronny.cswp.cs.technion.ac.il/wp-content/uploads/sites/54/2016/05/isi.pdf}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:erdosturan}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 P. Erd\H{o}s and P. Tur\'an. \emph{On a problem of Sidon in additive number theory, and on some related problems}. Journal of the London Mathematical Society 16 (1941), 212--215. \href{https://users.renyi.hu/~p_erdos/1941-01.pdf}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:weiltheta}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 N. R. Scheithauer. \emph{The Weil representation of \(\mathrm{SL}_2(\mathbb Z)\) and some applications}. International Mathematics Research Notices (2009), 1488--1545. \href{https://www2.mathematik.tu-darmstadt.de/~scheithauer/papers/weil.pdf}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:pollackfour}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 P. Pollack and E. Trevi\~no. \emph{Finding the four squares in Lagrange's theorem}. Integers 18A (2018), A15. \href{https://math.colgate.edu/~integers/sjs15/sjs15.pdf}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:woestijne}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 C. van de Woestijne. \emph{Deterministic equation solving over finite fields}. ISSAC 2005, Theorem 6.1. \href{https://www.opt.math.tugraz.at/~cvdwoest/maths/issac2005.pdf}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:galactic}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 Anthropic. \emph{Galactic quasi-polynomial quantum algorithms for integral and module lattices}. 2026, Corollary 9.9 and Theorem B(a). \href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{Paper and formalization}.
\endgroup
\bibitem{ref:decoding-theory:bakshi}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 G. K. Bakshi and M. Raka. \emph{A class of constacyclic codes over a finite field}. Finite Fields and Their Applications 18 (2012), 362--377.
\href{https://www.sciencedirect.com/science/article/pii/S1071579711000839}{Article}.
\endgroup
\bibitem{ref:decoding-theory:bayer}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 E. Bayer-Fluckiger. \emph{Definite unimodular lattices having an automorphism of given characteristic polynomial}. Commentarii Mathematici Helvetici 59 (1984), 509--538. \href{https://doi.org/10.1007/BF02566364}{Article}.
\endgroup
\bibitem{ref:decoding-theory:boxall}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 J. Boxall and D. Gruenewald. \emph{Heuristics on pairing-friendly abelian varieties}. LMS Journal of Computation and Mathematics 18 (2015), 419--443. \href{https://doi.org/10.1112/S1461157015000091}{Article}.
\endgroup
\bibitem{ref:decoding-theory:cycloclass}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 H. Knospe. \emph{Ideal lattices, class groups and parameter security for Ring-LWE}. Table of class numbers of power-of-two cyclotomic fields. \href{https://www.nt.th-koeln.de/fachgebiete/mathe/knospe/Ideal-Lattices-Class-Groups-RLWE-article.pdf}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:lauder}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 A. G. B. Lauder and K. G. Paterson. \emph{Computing the error linear complexity spectrum of a binary sequence of period \(2^n\)}. IEEE Transactions on Information Theory 49 (2003). See Section~V-B. \href{https://doi.org/10.1109/TIT.2002.806136}{Article}.
\endgroup
\bibitem{ref:decoding-theory:masley}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 J. M. Masley and H. L. Montgomery. \emph{Cyclotomic fields with unique factorization}. Journal f\"ur die reine und angewandte Mathematik 286/287 (1976), 248--256. \href{https://doi.org/10.1515/crll.1976.286-287.248}{Article}.
\endgroup
\bibitem{ref:decoding-theory:massey}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 J. L. Massey, D. J. Costello and J. Justesen. \emph{Polynomial weights and code constructions}. IEEE Transactions on Information Theory 19 (1973), 101--110. \href{https://doi.org/10.1109/TIT.1973.1054936}{Article}.
\endgroup
\bibitem{ref:decoding-theory:mihailescu}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 P. Mih\u ailescu. \emph{Cyclotomy primality proofs and their certificates}. Section~5.1. \href{https://arxiv.org/abs/0709.4112}{arXiv:0709.4112}.
\endgroup
\bibitem{ref:decoding-theory:roots}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 N. D. Elkies. \emph{Positive-definite integral lattices generated by vectors of norm at most 2}. \href{https://people.math.harvard.edu/~elkies/M272.19/sep30.pdf}{Lecture notes}.
\endgroup
\bibitem{ref:decoding-theory:salagean}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 A. S\u al\u agean. \emph{On the computation of the linear complexity and the \(k\)-error linear complexity of binary sequences with period a power of two}. IEEE Transactions on Information Theory 51 (2005), 1145--1150. \href{https://doi.org/10.1109/TIT.2004.842769}{Article}.
\endgroup
\bibitem{ref:decoding-theory:stickelberger}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 O. Bernard and R. Ku\v cera. \emph{A short basis of the Stickelberger ideal of a cyclotomic field}. \href{https://arxiv.org/abs/2109.13329}{arXiv:2109.13329}.
\endgroup
\bibitem{ref:decoding-theory:thorner}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 J. Thorner and A. Zaman. \emph{An explicit bound for the least prime ideal in the Chebotarev density theorem}. \href{https://arxiv.org/abs/1604.01750}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:units}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 D. S. Dummit, E. P. Dummit and H. Kisilevsky. \emph{Signature ranks of units in cyclotomic extensions of abelian number fields}. Pacific Journal of Mathematics 298 (2019). \href{https://arxiv.org/abs/1809.02185}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:weber}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 H. Yokoi. \emph{On the class number of a relatively cyclic number field}. Introduction, for Weber's odd class number theorem and divisibility of class numbers in the cyclotomic tower.
\href{https://doi.org/10.1017/S0027763000024119}{Article}.
\endgroup
\bibitem{ref:decoding-theory:bernard}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 O. Bernard, A. Lesavourey, T.-H. Nguyen and A. Roux-Langlois.
\emph{Log-\(\mathcal S\)-unit lattices using explicit Stickelberger generators to solve Approx Ideal-SVP}.
Cryptology ePrint Archive, 2021/1384. \href{https://eprint.iacr.org/2021/1384}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:blake}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 I. F. Blake and V. Tarokh.
\emph{On the trellis complexity of the densest lattice packings in \(\mathbb R^n\)}.
SIAM Journal on Discrete Mathematics 9 (1996), 597--601.
\href{https://doi.org/10.1137/S0895480195283348}{Article}.
\endgroup
\bibitem{ref:decoding-theory:bgp}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 K. Boudgoust, E. Gachon and A. Pellet-Mary.
\emph{Some easy instances of Ideal-SVP and implications on the partial Vandermonde knapsack problem}.
CRYPTO 2022. \href{https://eprint.iacr.org/2022/709}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:buhler}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 J. Buhler and N. Koblitz.
\emph{Lattice basis reduction, Jacobi sums and hyperelliptic cryptosystems}.
Bulletin of the Australian Mathematical Society (1998).
\href{https://doi.org/10.1017/S000497270003207X}{Article}.
\endgroup
\bibitem{ref:decoding-theory:conrad}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 K. Conrad. \emph{Gauss and Jacobi sums on finite fields and \(\Z/m\Z\)}.
\href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/Gauss-Jacobi-sums.pdf}{Expository notes}.
\endgroup
\bibitem{ref:decoding-theory:fermat}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 K. Conrad. \emph{Fermat numbers and their factors}.
\href{https://kconrad.math.uconn.edu/blurbs/ugradnumthy/fermat-numbers-and-factors.pdf}{Expository notes}.
\endgroup
\bibitem{ref:decoding-theory:cui}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 G. Cui, J. Li and J. Zhuang.
\emph{Principal ideal problem and ideal shortest vector over rational primes in power-of-two cyclotomic fields}.
\href{https://arxiv.org/abs/2601.07511}{arXiv:2601.07511}, 2026.
\endgroup
\bibitem{ref:decoding-theory:distance}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 P. F. Felzenszwalb and D. P. Huttenlocher.
\emph{Distance transforms of sampled functions}. Theory of Computing 8 (2012), 415--428.
\href{https://theoryofcomputing.org/articles/v008a019/}{Article}.
\endgroup
\bibitem{ref:decoding-theory:felderhoff}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 J. Felderhoff, A. Pellet-Mary, D. Stehlé and B. Wesolowski.
\emph{Ideal-SVP is hard for small-norm uniform prime ideals}. TCC 2023.
\href{https://eprint.iacr.org/2023/1370}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:forney}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 G. D. Forney, Jr.
\emph{Coset codes. I. Introduction and geometrical classification} and
\emph{II. Binary lattices and related codes}.
IEEE Transactions on Information Theory 34 (1988), 1123--1151 and 1152--1187.
\href{https://www2.ensc.sfu.ca/people/faculty/cavers/ENSC805/readings/34it05-forney-a.pdf}{Part I} and
\href{https://www2.ensc.sfu.ca/people/faculty/cavers/ENSC805/readings/34it05-forney-b.pdf}{Part II}.
\endgroup
\bibitem{ref:decoding-theory:height}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 M. I. M. Ishak, M. J. Mossinghoff, C. Pinner and B. Wiles.
\emph{Lower bounds for heights in cyclotomic extensions}. See Theorem 1.
\href{https://www.math.ksu.edu/about/personal/pinner/RevisedAmoroso.pdf}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:sw}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 K. S. Kedlaya. \emph{Notes on analytic number theory}, chapter 11.
\href{https://kskedlaya.org/ant/chapter-11.html}{Error bounds for primes in arithmetic progressions}.
\endgroup
\bibitem{ref:decoding-theory:lenstra}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 H. W. Lenstra, Jr. and A. Silverberg.
\emph{Testing isomorphism of lattices over CM-orders}. See Theorem 1.3.
\href{https://arxiv.org/abs/1706.07373}{arXiv:1706.07373}.
\endgroup
\bibitem{ref:decoding-theory:liu}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 J. Liu, Y. Feng and Y. Pan.
\emph{CVP is NP-complete for principal cyclotomic ideals}.
\href{https://arxiv.org/abs/2608.23828v2}{arXiv:2608.23828v2}, 2026.
\endgroup
\bibitem{ref:decoding-theory:mv}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 D. Micciancio and P. Voulgaris.
\emph{A deterministic single exponential time algorithm for most lattice problems based on Voronoi cell computations}. STOC 2010.
\href{https://cseweb.ucsd.edu/~daniele/papers/Voronoi.pdf}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:pan}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 Y. Pan, J. Xu, N. Wadleigh and Q. Cheng.
\emph{On the ideal shortest vector problem over random rational primes}. EUROCRYPT 2021.
\href{https://arxiv.org/abs/2004.10278}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:pqgraph}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 P.-A. Fouque et al. \emph{Falcon: Fast-Fourier lattice-based compact signatures over NTRU}. Specification, version 1.2, 2020, sections 3.2--3.4.
\href{https://falcon-sign.info/falcon.pdf}{Specification}.
\endgroup
\bibitem{ref:decoding-theory:porter}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 C. Porter, A. Mendelsohn and C. Ling.
\emph{Subfield algorithms for Ideal- and Module-SVP based on the decomposition group}.
Cryptology ePrint Archive, 2021/600. \href{https://eprint.iacr.org/2021/600}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:smyth}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 C. J. Smyth. \emph{Totally positive algebraic integers of small trace}.
Annales de l'Institut Fourier 34 (1984), no.~3, 1--28.
\href{https://www.numdam.org/article/AIF_1984__34_3_1_0.pdf}{Article}.
\endgroup
\bibitem{ref:decoding-theory:tal}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 Y. Tal. \emph{Computing modular factorials below the square-root barrier}.
\href{https://eccc.weizmann.ac.il/report/2026/211/}{ECCC TR26-211}, 2026.
\endgroup
\bibitem{ref:decoding-theory:wolf}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 J. K. Wolf. \emph{Efficient maximum likelihood decoding of linear block codes using a trellis}.
IEEE Transactions on Information Theory 24 (1978), 76--80.
\href{https://doi.org/10.1109/TIT.1978.1055821}{Article}.
\endgroup
\bibitem{ref:decoding-theory:linnik}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 T. Xylouris. \emph{On Linnik's constant}.
\href{https://arxiv.org/abs/0906.2749}{arXiv:0906.2749}, 2009.
\endgroup
\bibitem{ref:decoding-theory:gmp}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 N. Genise, D. Micciancio and Y. Polyakov. \emph{Building an efficient lattice gadget toolkit: subgaussian sampling and more}. EUROCRYPT 2019. \href{https://eprint.iacr.org/2018/946}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:kit}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 Y. Kitaoka. \emph{Arithmetic of quadratic forms}. Cambridge University Press, 1993, Theorem 7.1.1. See also G. Ivanyos, Á. Lelkes and L. Rónyai, \href{https://arxiv.org/abs/1211.1356}{Theorem 1}.
\endgroup
\bibitem{ref:decoding-theory:mic}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 D. Micciancio. \emph{The closest vector problem on gadget lattices: efficient algorithms and Voronoi geometry}. November 2026. \href{https://eprint.iacr.org/2026/2833}{ePrint 2026/2833}.
\endgroup
\bibitem{ref:decoding-theory:mp}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 D. Micciancio and C. Peikert. \emph{Trapdoors for lattices: simpler, tighter, faster, smaller}. EUROCRYPT 2012. \href{https://eprint.iacr.org/2011/501}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:karp}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 R. M. Karp.
\emph{Reducibility among combinatorial problems}. In Complexity of Computer Computations (1972), 85--103.
\href{https://doi.org/10.1007/978-1-4684-2001-2_9}{Chapter}.
\endgroup
\bibitem{ref:decoding-theory:cvpp}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 D. Micciancio.
\emph{The hardness of the closest vector problem with preprocessing}.
IEEE Transactions on Information Theory 47 (2001), 1212--1215.
\href{https://cseweb.ucsd.edu/~daniele/papers/CVPP.pdf}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:matsui}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 T. Matsui. \emph{NP-completeness of arithmetical restorations}.
Journal of Information Processing 21 (2013), 402--404.
\href{https://doi.org/10.2197/ipsjjip.21.402}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:valiant}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 L. G. Valiant. \emph{The complexity of computing the permanent}.
Theoretical Computer Science 8 (1979), 189--201. \href{https://doi.org/10.1016/0304-3975(79)90044-6}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:triangular}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 K. Bringmann, S. Cabello and M. T. M. Emmerich.
\emph{Maximum volume subset selection for anchored boxes}.
SoCG 2017, 22:1--22:15. \href{https://doi.org/10.4230/LIPIcs.SoCG.2017.22}{Article}.
\endgroup
\bibitem{ref:decoding-theory:berlekampLee}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 E. R. Berlekamp. \emph{Negacyclic codes for the Lee metric}.
\href{https://repository.lib.ncsu.edu/bitstreams/985bf59c-bb87-477f-95f4-1cb9a8e787c9/download}{Paper}.
\endgroup
\bibitem{ref:decoding-theory:reversibleLee}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\ord\relax
\newcommand{\ord}{\operatorname{ord}}
\let\gm\relax
\newcommand{\gm}{\operatorname{GM}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
 S. Zhu, B. Pang and Z. Sun. \emph{The reversible negacyclic codes over finite fields}.
Journal of Systems Science and Complexity 31 (2018), 1065--1077.
\href{https://arxiv.org/abs/1610.08206}{Paper}.
\endgroup
\bibitem{ref:small-carries:sw}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\g\relax
\newcommand{\g}{\mathbf g}
\let\V\relax
\newcommand{\V}{\mathcal V}
\let\ip\relax
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
\let\UnifiedDecoding\relax
\newcommand{\UnifiedDecoding}{}
 K. S. Kedlaya. \emph{Notes on analytic number theory}, chapter 11.
\href{https://kskedlaya.org/ant/chap-errorbounds2.html}{Error bounds for primes in arithmetic progressions}.
\endgroup
\bibitem{ref:small-carries:lll}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\F\relax
\newcommand{\F}{\mathbb F}
\let\N\relax
\newcommand{\N}{\mathrm N}
\let\g\relax
\newcommand{\g}{\mathbf g}
\let\V\relax
\newcommand{\V}{\mathcal V}
\let\ip\relax
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
\let\poly\relax
\newcommand{\poly}{\operatorname{poly}}
\let\UnifiedDecoding\relax
\newcommand{\UnifiedDecoding}{}
 A. K. Lenstra, H. W. Lenstra, Jr., and L. Lovász. \emph{Factoring polynomials with rational coefficients}. Math. Ann. 261 (1982), 515--534. \href{https://doi.org/10.1007/BF01457454}{Article}.
\endgroup
\bibitem{ref:cyclotomic-balls:galactic}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\C\relax
\newcommand{\C}{\mathbb C}
\let\E\relax
\newcommand{\E}{\mathbb E}
\let\cE\relax
\newcommand{\cE}{\mathcal E}
\let\Jfun\relax
\newcommand{\Jfun}{\mathcal J}
\let\norm\relax
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
 Anthropic. \emph{Galactic quasi-polynomial quantum algorithms for integral and module lattices}, 2026. Corollaries 1.5 and 9.9, Lemma 9.6(c). \href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{Pinned paper}.
\endgroup
\bibitem{ref:cyclotomic-balls:cmoss}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\C\relax
\newcommand{\C}{\mathbb C}
\let\E\relax
\newcommand{\E}{\mathbb E}
\let\cE\relax
\newcommand{\cE}{\mathcal E}
\let\Jfun\relax
\newcommand{\Jfun}{\mathcal J}
\let\norm\relax
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
 F.~D. Cunden, F. Mezzadri, N. O'Connell and N. Simm. Moments of random matrices and hypergeometric orthogonal polynomials. \emph{Commun. Math. Phys.} 369 (2019), 1091--1145. Section 5.2. \href{https://doi.org/10.1007/s00220-019-03323-9}{DOI}.
\endgroup
\bibitem{ref:cyclotomic-balls:landau}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\C\relax
\newcommand{\C}{\mathbb C}
\let\E\relax
\newcommand{\E}{\mathbb E}
\let\cE\relax
\newcommand{\cE}{\mathcal E}
\let\Jfun\relax
\newcommand{\Jfun}{\mathcal J}
\let\norm\relax
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
 S. Landau. Factoring polynomials over algebraic number fields. \emph{SIAM J. Comput.} 14 (1985), 184--195. \href{https://doi.org/10.1137/0214015}{DOI}.
\endgroup
\bibitem{ref:cyclotomic-balls:arb}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\C\relax
\newcommand{\C}{\mathbb C}
\let\E\relax
\newcommand{\E}{\mathbb E}
\let\cE\relax
\newcommand{\cE}{\mathcal E}
\let\Jfun\relax
\newcommand{\Jfun}{\mathcal J}
\let\norm\relax
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
 F. Johansson. Arb: efficient arbitrary-precision midpoint-radius interval arithmetic. \emph{IEEE Trans. Comput.} 66 (2017), 1281--1292. \href{https://doi.org/10.1109/TC.2017.2690633}{DOI}.
\endgroup
\bibitem{ref:cyclotomic-balls:trace}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\C\relax
\newcommand{\C}{\mathbb C}
\let\E\relax
\newcommand{\E}{\mathbb E}
\let\cE\relax
\newcommand{\cE}{\mathcal E}
\let\Jfun\relax
\newcommand{\Jfun}{\mathcal J}
\let\norm\relax
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
 \emph{Exact rank-one SVP at a fixed determinant ratio} and \emph{A small improvement by optimizing the existing trace parameter}. Project working notes, 2026.
\endgroup
\bibitem{ref:cyclotomic-balls:shift}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\R\relax
\newcommand{\R}{\mathbb R}
\let\C\relax
\newcommand{\C}{\mathbb C}
\let\E\relax
\newcommand{\E}{\mathbb E}
\let\cE\relax
\newcommand{\cE}{\mathcal E}
\let\Jfun\relax
\newcommand{\Jfun}{\mathcal J}
\let\norm\relax
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\Tr\relax
\newcommand{\Tr}{\operatorname{Tr}}
 \emph{A rational shift in the Hermitian value ideal}. Project working note, 2026.
\endgroup
\bibitem{ref:code-lattices:galactic}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 Anthropic. \emph{Galactic quasi-polynomial quantum algorithms for integral and module lattices}. November 2026, Theorem 1.1. \href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{Manuscript}.
\endgroup
\bibitem{ref:code-lattices:bhj}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 J.-F. Biasse, A. Hostetler and A. Jaindungarwal. \emph{On the hull attacks against Construction A lattices}. Selected Areas in Cryptography, 2026, Corollary 4. \href{https://sacworkshop.org/SAC26/preproceedings/SAC2026_1-final42.pdf}{Preproceedings}.
\endgroup
\bibitem{ref:code-lattices:dugas}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 L. Ducas and S. Gibbons. \emph{Hull attacks on the lattice isomorphism problem}. PKC, 2023, Lemma 4 and Section 5.1. \href{https://eprint.iacr.org/2023/194}{Preprint}.
\endgroup
\bibitem{ref:code-lattices:eichler}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 M. Eichler. \emph{Note zur Theorie der Kristallgitter}. Mathematische Annalen 125 (1952), 51--55, Satz~2. \href{https://doi.org/10.1007/BF01343106}{Article}.
\endgroup
\bibitem{ref:code-lattices:indecomp}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 M. Kneser. \emph{Zur Theorie der Kristallgitter}. Mathematische Annalen 127 (1954), 105--106. \href{https://doi.org/10.1007/BF01361112}{Article}.
\endgroup
\bibitem{ref:code-lattices:ls}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 H. W. Lenstra, Jr., and A. Silverberg. \emph{Testing isomorphism of lattices over CM-orders}. SIAM Journal on Computing, Theorem 1.3. \href{https://arxiv.org/abs/1706.07373}{Preprint}.
\endgroup
\bibitem{ref:code-lattices:mv}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 D. Micciancio and P. Voulgaris. \emph{A deterministic single exponential time algorithm for most lattice problems based on Voronoi cell computations}. STOC, 2010. \href{https://cseweb.ucsd.edu/~daniele/papers/Voronoi.pdf}{Paper}.
\endgroup
\bibitem{ref:code-lattices:bases}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 M. Muzychuk and I. Ponomarenko. \emph{Finding a cycle base of a permutation group}. Theorem 1.1. \href{https://arxiv.org/abs/1702.05292}{Preprint}.
\endgroup
\bibitem{ref:code-lattices:sendrier}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 N. Sendrier. \emph{On the dimension of the hull}. SIAM Journal on Discrete Mathematics, 1997. \href{https://doi.org/10.1137/S0895480195294027}{Article}.
\endgroup
\bibitem{ref:code-lattices:linnik}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 T. Xylouris. \emph{On Linnik's constant}. \href{https://arxiv.org/abs/0906.2749}{Preprint}, 2009.
\endgroup
\bibitem{ref:code-lattices:zhu}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 S. Zhu, B. Pang and Z. Sun. \emph{The reversible negacyclic codes over finite fields}. Theorem 3.2. \href{https://arxiv.org/abs/1610.08206}{Preprint}.
\endgroup
\bibitem{ref:code-lattices:bardet}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 M. Bardet, A. Otmani and M. Saeed-Taha.
\emph{Permutation code equivalence is not harder than graph isomorphism when hulls are trivial}.
IEEE International Symposium on Information Theory, 2019.
\href{https://arxiv.org/abs/1905.00073}{Full version}.
\endgroup
\bibitem{ref:code-lattices:code-babai}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 L. Babai. \emph{Graph isomorphism in quasipolynomial time}.
STOC, 2016. \href{https://arxiv.org/abs/1512.03547}{Full version}.
\endgroup
\bibitem{ref:code-lattices:code-amplification}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 G. Brassard, P. H{\o}yer, M. Mosca and A. Tapp.
\emph{Quantum amplitude amplification and estimation}.
Contemporary Mathematics 305 (2002), 53--74.
\href{https://doi.org/10.1090/conm/305/05215}{Article}.
\endgroup
\bibitem{ref:code-lattices:code-haviv-regev}
\begingroup
\let\Z\relax
\newcommand{\Z}{\mathbb Z}
\let\Q\relax
\newcommand{\Q}{\mathbb Q}
\let\F\relax
\newcommand{\F}{\mathbb F}
 I. Haviv and O. Regev.
\emph{On the lattice isomorphism problem}. SODA, 2014, Theorem~1.1.
\href{https://arxiv.org/abs/1311.0366}{Full version}.
\endgroup
\bibitem{ref:random-principal-ideals:galactic}
\begingroup
\let\Rring\relax
\newcommand{\Rring}{\mathbb Z[\zeta]}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
 Anthropic. \emph{Galactic quasi-polynomial quantum algorithms for integral and module lattices}, 2026. Corollaries 1.5, 9.9, Lemma 9.6(c) and Theorem B(a). \href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{Paper}.
\endgroup
\bibitem{ref:random-principal-ideals:subfield}
\begingroup
\let\Rring\relax
\newcommand{\Rring}{\mathbb Z[\zeta]}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
 J.-F. Biasse, T. Espitau, P.-A. Fouque, A. G\'elin and P. Kirchner. \emph{Computing generator in cyclotomic integer rings}. EUROCRYPT 2017. \href{https://eprint.iacr.org/2017/142}{Preprint}.
\endgroup
\bibitem{ref:random-principal-ideals:cdpr}
\begingroup
\let\Rring\relax
\newcommand{\Rring}{\mathbb Z[\zeta]}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
 R. Cramer, L. Ducas, C. Peikert and O. Regev. \emph{Recovering short generators of principal ideals in cyclotomic rings}. EUROCRYPT 2016. \href{https://web.eecs.umich.edu/~cpeikert/pubs/logunit.pdf}{Paper}.
\endgroup
\bibitem{ref:random-principal-ideals:fp}
\begingroup
\let\Rring\relax
\newcommand{\Rring}{\mathbb Z[\zeta]}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
 U. Fincke and M. Pohst. \emph{Improved methods for calculating vectors of short length in a lattice, including a complexity analysis}. Math. Comp. 44 (1985), 463--471. \href{https://doi.org/10.1090/S0025-5718-1985-0777278-8}{DOI}.
\endgroup
\bibitem{ref:random-principal-ideals:lensil}
\begingroup
\let\Rring\relax
\newcommand{\Rring}{\mathbb Z[\zeta]}
\let\av\relax
\newcommand{\av}{\operatorname{av}}
\let\GM\relax
\newcommand{\GM}{\operatorname{GM}}
\let\nd\relax
\newcommand{\nd}{\operatorname{nd}}
 H. W. Lenstra, Jr. and A. Silverberg. \emph{Testing isomorphism of lattices over CM-orders}. \href{https://arxiv.org/abs/1706.07373}{Preprint}, Theorem 1.3.
\endgroup
\end{thebibliography}
\end{document}